\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Classical and quantum fully homomorphic encryption from dense LPN},
  pdfauthor={Aparna Gupte, Seyoon Ragavan}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{corollary*}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\N}{\mathbb{N}}
\newcommand{\negl}{\mathrm{negl}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\SD}{\mathrm{SD}}
\newcommand{\Ber}{\mathrm{Ber}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\Adv}{\mathrm{Adv}}
\newcommand{\U}{U}
\newcommand{\one}{\mathbf{1}}

\newcommand{\KeyGen}{\mathsf{KeyGen}}
\newcommand{\tKeyGen}{\mathsf{tKeyGen}}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\Eval}{\mathsf{Eval}}
\newcommand{\iO}{\mathsf{iO}}
\newcommand{\piO}{\mathsf{piO}}
\newcommand{\PRF}{\mathsf{PRF}}
\newcommand{\Key}{\mathsf{Key}}
\newcommand{\Puncture}{\mathsf{Puncture}}
\newcommand{\Prog}{\mathsf{Prog}}
\newcommand{\tProg}{\mathsf{tProg}}
\newcommand{\MProg}{\mathsf{MProg}}
\newcommand{\tMProg}{\mathsf{tMProg}}
\newcommand{\hMProg}{\mathsf{hMProg}}
\newcommand{\MEvk}{\mathsf{MEvk}}

\newcommand{\NAND}{\mathsf{NAND}}

\usepackage{array}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}

\newcommand{\Obf}{\mathcal{O}}
\newcommand{\MGen}{\mathsf{MGen}}
\newcommand{\tMGen}{\mathsf{tMGen}}
\newcommand{\Ap}{\mathsf{Ap}}
\newcommand{\RKey}{\mathsf{RKey}}
\newcommand{\RStr}{\mathsf{RStr}}
\newcommand{\mk}{\mathit{mk}}

\newcommand{\LPNt}[4]{\mathrm{LPN}_{#1}(#2,#3,#4)}

\usepackage{xcolor}
\definecolor{leangreen}{RGB}{0,110,70}
\definecolor{leanbg}{RGB}{226,242,234}

\makeatletter
\newcommand{\leanentry}[5]{\@namedef{lean@entry@#1}{\@nameuse{lean@badge@#5}{#2}{#3}{#4}}}
\newcommand{\lean@arrow}{\ensuremath{\nearrow}}
\newcommand{\lean@box}[1]{\pretolerance=-1\relax\hfil\penalty5000\hfilneg\colorbox{leanbg}{\normalfont\scriptsize\ttfamily\frenchspacing\color{leangreen}#1}\hspace{0.4em}}
\newcommand{\lean@link}[2]{\href{#1}{\textcolor{leangreen}{#2~\lean@arrow}}}
\@namedef{lean@badge@full}#1#2#3{\lean@box{\lean@link{#2}{Lean:~#1}~$\cdot$~\lean@link{#3}{proof}}}
\@namedef{lean@badge@partial}#1#2#3{\lean@box{\lean@link{#2}{Lean,~partial:~#1}~$\cdot$~\lean@link{#3}{proof}}}
\@namedef{lean@badge@def}#1#2#3{\lean@box{\lean@link{#2}{Lean:~#1}}}
\newcommand{\lean@extrabadge}[3]{\def\lean@tmp{#3}\ifx\lean@tmp\@empty\lean@box{\lean@link{#2}{Lean:~#1}}\else\lean@box{\lean@link{#2}{Lean:~#1}~$\cdot$~\lean@link{#3}{proof}}\fi}
\newcommand{\leanextra}[4]{\@ifundefined{lean@extra@#1}{\@namedef{lean@extra@#1}{}}{}\expandafter\g@addto@macro\csname lean@extra@#1\endcsname{\lean@extrabadge{#2}{#3}{#4}}}
\newcommand{\leanref}[1]{\ifcsname lean@entry@#1\endcsname\@nameuse{lean@entry@#1}\fi\ifcsname lean@extra@#1\endcsname\@nameuse{lean@extra@#1}\fi\ignorespaces}
\makeatother
\providecommand{\leanextra}[4]{}

\leanentry{cl:341}{cl\_341}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/cl_341.lean\#L23-L44}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/cl_341.lean\#L13-L28}{full}
\leanentry{cor:dyadic}{cor\_dyadic}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/cor_dyadic.lean\#L23-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/cor_dyadic.lean\#L14-L34}{full}
\leanentry{cor:gate}{cor\_gate}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/cor_gate.lean\#L32-L41}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/cor_gate.lean\#L23-L26}{full}
\leanentry{cor:hlm-box-large}{cor\_hlm\_box\_large}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/cor_hlm_box_large.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/cor_hlm_box_large.lean\#L14-L16}{full}
\leanentry{cor:hlm-canon}{cor\_hlm\_canon}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/cor_hlm_canon.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/cor_hlm_canon.lean\#L11-L12}{full}
\leanentry{cor:prg}{cor\_prg}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/cor_prg.lean\#L22-L34}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/cor_prg.lean\#L65-L153}{full}
\leanentry{eq:tcf-chi}{eq\_tcf\_chi}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/eq_tcf_chi.lean\#L11-L15}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/eq_tcf_chi.lean\#L9-L52}{full}
\leanentry{eq:tcf-collision}{eq\_tcf\_collision}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/eq_tcf_collision.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/eq_tcf_collision.lean\#L14-L161}{full}
\leanentry{eq:tcf-impl}{eq\_tcf\_impl}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/eq_tcf_impl.lean\#L11-L16}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/eq_tcf_impl.lean\#L13-L44}{full}
\leanentry{it:q-N1}{it\_q\_N1}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/it_q_N1.lean\#L11-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/it_q_N1.lean\#L12-L19}{full}
\leanentry{it:q-N2}{it\_q\_N2}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/it_q_N2.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/it_q_N2.lean\#L12-L36}{full}
\leanentry{lem:Q}{lem\_Q}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_Q.lean\#L53-L54}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_Q.lean\#L13-L14}{partial}
\leanentry{lem:R}{lem\_R}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_R.lean\#L21-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_R.lean\#L24-L84}{full}
\leanentry{lem:X-cpa}{lem\_X\_cpa}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_X_cpa.lean\#L25-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_X_cpa.lean\#L12-L56}{full}
\leanentry{lem:X-cpa-pair}{lem\_X\_cpa\_pair}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_X_cpa_pair.lean\#L26-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_X_cpa_pair.lean\#L11-L19}{full}
\leanentry{lem:chain-rate}{lem\_chain\_rate}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_chain_rate.lean\#L20-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_chain_rate.lean\#L14-L24}{full}
\leanentry{lem:chain-step}{lem\_chain\_step}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_chain_step.lean\#L20-L38}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_chain_step.lean\#L15-L87}{full}
\leanentry{lem:correct}{lem\_correct}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_correct.lean\#L24-L49}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_correct.lean\#L13-L43}{full}
\leanentry{lem:dual-rail}{lem\_dual\_rail}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_dual_rail.lean\#L20-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_dual_rail.lean\#L14-L15}{full}
\leanentry{lem:f1-clear}{lem\_f1\_clear}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_clear.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_clear.lean\#L14-L29}{full}
\leanentry{lem:f1-count}{lem\_f1\_count}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_count.lean\#L11-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_count.lean\#L62-L114}{full}
\leanentry{lem:f1-host}{lem\_f1\_host}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_host.lean\#L11-L27}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_host.lean\#L11-L12}{full}
\leanentry{lem:f1-index}{lem\_f1\_index}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_index.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_index.lean\#L21-L52}{full}
\leanentry{lem:f1-noise}{lem\_f1\_noise}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_noise.lean\#L12-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_noise.lean\#L14-L35}{full}
\leanentry{lem:f1-prefix}{lem\_f1\_prefix}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_prefix.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_prefix.lean\#L15-L158}{full}
\leanentry{lem:f1-prg}{lem\_f1\_prg}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_prg.lean\#L11-L34}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_prg.lean\#L17-L76}{full}
\leanentry{lem:f1-root}{lem\_f1\_root}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_root.lean\#L11-L16}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_root.lean\#L10-L10}{full}
\leanentry{lem:f1-sched}{lem\_f1\_sched}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_sched.lean\#L11-L35}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_sched.lean\#L10-L11}{full}
\leanentry{lem:f1-size}{lem\_f1\_size}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_size.lean\#L11-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_size.lean\#L14-L22}{full}
\leanentry{lem:f1-stretch}{lem\_f1\_stretch}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f1_stretch.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f1_stretch.lean\#L14-L25}{full}
\leanentry{lem:f2-clear}{lem\_f2\_clear}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_clear.lean\#L11-L42}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_clear.lean\#L16-L53}{full}
\leanentry{lem:f2-ctp}{lem\_f2\_ctp}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_ctp.lean\#L11-L15}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_ctp.lean\#L58-L72}{full}
\leanentry{lem:f2-gp}{lem\_f2\_gp}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_gp.lean\#L11-L15}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_gp.lean\#L13-L70}{full}
\leanentry{lem:f2-group}{lem\_f2\_group}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_group.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_group.lean\#L12-L42}{full}
\leanentry{lem:f2-host}{lem\_f2\_host}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_host.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_host.lean\#L14-L105}{full}
\leanentry{lem:f2-hostI}{lem\_f2\_hostI}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_hostI.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_hostI.lean\#L11-L14}{full}
\leanentry{lem:f2-hostform}{lem\_f2\_hostform}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_hostform.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_hostform.lean\#L13-L23}{full}
\leanentry{lem:f2-pad}{lem\_f2\_pad}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_pad.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_pad.lean\#L12-L26}{full}
\leanentry{lem:f2-prefix}{lem\_f2\_prefix}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_prefix.lean\#L11-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_prefix.lean\#L14-L35}{full}
\leanentry{lem:f2-prg}{lem\_f2\_prg}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_prg.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_prg.lean\#L11-L12}{full}
\leanentry{lem:f2-q}{lem\_f2\_q}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_q.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_q.lean\#L48-L218}{full}
\leanentry{lem:f2-root}{lem\_f2\_root}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_root.lean\#L11-L16}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_root.lean\#L285-L290}{full}
\leanentry{lem:f2-sampler}{lem\_f2\_sampler}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_sampler.lean\#L12-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_sampler.lean\#L13-L23}{full}
\leanentry{lem:f2-sched}{lem\_f2\_sched}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_sched.lean\#L50-L53}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_sched.lean\#L98-L100}{full}
\leanentry{lem:f2-size}{lem\_f2\_size}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_size.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_size.lean\#L16-L24}{full}
\leanentry{lem:f2-stretch}{lem\_f2\_stretch}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_f2_stretch.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_f2_stretch.lean\#L13-L16}{full}
\leanentry{lem:fam-M}{lem\_fam\_M}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_M.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_M.lean\#L15-L27}{full}
\leanentry{lem:fam-S}{lem\_fam\_S}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_S.lean\#L11-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_S.lean\#L11-L12}{full}
\leanentry{lem:fam-budget}{lem\_fam\_budget}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_budget.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_budget.lean\#L29-L128}{full}
\leanentry{lem:fam-correct}{lem\_fam\_correct}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_correct.lean\#L11-L38}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_correct.lean\#L16-L90}{full}
\leanentry{lem:fam-expand}{lem\_fam\_expand}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_expand.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_expand.lean\#L17-L85}{full}
\leanentry{lem:fam-format}{lem\_fam\_format}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_format.lean\#L11-L59}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_format.lean\#L17-L38}{full}
\leanentry{lem:fam-host-size}{lem\_fam\_host\_size}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_host_size.lean\#L11-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_host_size.lean\#L14-L36}{full}
\leanentry{lem:fam-move}{lem\_fam\_move}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_move.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_move.lean\#L19-L113}{full}
\leanentry{lem:fam-obf}{lem\_fam\_obf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_obf.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_obf.lean\#L14-L17}{full}
\leanentry{lem:fam-params}{lem\_fam\_params}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_params.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_params.lean\#L11-L117}{full}
\leanentry{lem:fam-poly}{lem\_fam\_poly}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_poly.lean\#L11-L44}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_poly.lean\#L11-L11}{full}
\leanentry{lem:fam-premise-group}{lem\_fam\_premise\_group}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_premise_group.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_premise_group.lean\#L11-L12}{full}
\leanentry{lem:fam-premise-proj}{lem\_fam\_premise\_proj}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_premise_proj.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_premise_proj.lean\#L13-L18}{full}
\leanentry{lem:fam-q}{lem\_fam\_q}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_q.lean\#L11-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_q.lean\#L15-L104}{full}
\leanentry{lem:fam-root}{lem\_fam\_root}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_root.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_root.lean\#L10-L10}{full}
\leanentry{lem:fam-row3}{lem\_fam\_row3}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_row3.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_row3.lean\#L11-L11}{full}
\leanentry{lem:fam-size}{lem\_fam\_size}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_size.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_size.lean\#L14-L46}{full}
\leanentry{lem:fam-step}{lem\_fam\_step}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_step.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_step.lean\#L19-L106}{full}
\leanentry{lem:fam-trials}{lem\_fam\_trials}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_trials.lean\#L11-L41}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_trials.lean\#L12-L24}{full}
\leanentry{lem:fam-valid}{lem\_fam\_valid}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_fam_valid.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_fam_valid.lean\#L12-L77}{full}
\leanentry{lem:ggm}{lem\_ggm}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_ggm.lean\#L17-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_ggm.lean\#L14-L27}{full}
\leanentry{lem:grouping}{lem\_grouping}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_grouping.lean\#L11-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_grouping.lean\#L71-L104}{full}
\leanentry{lem:hlm-1a}{lem\_hlm\_1a}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_1a.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_1a.lean\#L11-L12}{full}
\leanentry{lem:hlm-1b}{lem\_hlm\_1b}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_1b.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_1b.lean\#L11-L12}{full}
\leanentry{lem:hlm-1b-dec}{lem\_hlm\_1b\_dec}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_1b_dec.lean\#L11-L17}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_1b_dec.lean\#L11-L17}{full}
\leanentry{lem:hlm-1b-sched}{lem\_hlm\_1b\_sched}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_1b_sched.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_1b_sched.lean\#L13-L19}{full}
\leanentry{lem:hlm-1c}{lem\_hlm\_1c}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_1c.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_1c.lean\#L11-L12}{full}
\leanentry{lem:hlm-1c-dec}{lem\_hlm\_1c\_dec}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_1c_dec.lean\#L11-L17}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_1c_dec.lean\#L10-L11}{full}
\leanentry{lem:hlm-1c-sched}{lem\_hlm\_1c\_sched}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_1c_sched.lean\#L11-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_1c_sched.lean\#L13-L25}{full}
\leanentry{lem:hlm-2a}{lem\_hlm\_2a}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2a.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2a.lean\#L12-L13}{full}
\leanentry{lem:hlm-2a-dec}{lem\_hlm\_2a\_dec}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2a_dec.lean\#L11-L35}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2a_dec.lean\#L10-L11}{full}
\leanentry{lem:hlm-2a-sched}{lem\_hlm\_2a\_sched}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2a_sched.lean\#L11-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2a_sched.lean\#L15-L70}{full}
\leanentry{lem:hlm-2c}{lem\_hlm\_2c}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2c.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2c.lean\#L11-L12}{full}
\leanentry{lem:hlm-2c-dec}{lem\_hlm\_2c\_dec}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2c_dec.lean\#L11-L27}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2c_dec.lean\#L10-L11}{full}
\leanentry{lem:hlm-2c-sched}{lem\_hlm\_2c\_sched}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2c_sched.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2c_sched.lean\#L16-L72}{full}
\leanentry{lem:hlm-2e}{lem\_hlm\_2e}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e.lean\#L11-L47}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e.lean\#L16-L29}{full}
\leanentry{lem:hlm-2e-atoms}{lem\_hlm\_2e\_atoms}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_atoms.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_atoms.lean\#L13-L15}{full}
\leanentry{lem:hlm-2e-batch}{lem\_hlm\_2e\_batch}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_batch.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_batch.lean\#L15-L19}{full}
\leanentry{lem:hlm-2e-batch-legal}{lem\_hlm\_2e\_batch\_legal}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_batch_legal.lean\#L11-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_batch_legal.lean\#L16-L95}{full}
\leanentry{lem:hlm-2e-boxes}{lem\_hlm\_2e\_boxes}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_boxes.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_boxes.lean\#L12-L54}{full}
\leanentry{lem:hlm-2e-corners}{lem\_hlm\_2e\_corners}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_corners.lean\#L11-L41}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_corners.lean\#L20-L179}{full}
\leanentry{lem:hlm-2e-counts}{lem\_hlm\_2e\_counts}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_counts.lean\#L11-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_counts.lean\#L13-L15}{full}
\leanentry{lem:hlm-2e-decision}{lem\_hlm\_2e\_decision}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_decision.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_decision.lean\#L14-L19}{full}
\leanentry{lem:hlm-2e-directions}{lem\_hlm\_2e\_directions}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_directions.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_directions.lean\#L46-L146}{full}
\leanentry{lem:hlm-2e-first}{lem\_hlm\_2e\_first}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_first.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_first.lean\#L13-L15}{full}
\leanentry{lem:hlm-2e-keys}{lem\_hlm\_2e\_keys}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_keys.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_keys.lean\#L13-L17}{full}
\leanentry{lem:hlm-2e-maps}{lem\_hlm\_2e\_maps}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_maps.lean\#L11-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_maps.lean\#L28-L66}{full}
\leanentry{lem:hlm-2e-params}{lem\_hlm\_2e\_params}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_params.lean\#L11-L40}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_params.lean\#L14-L52}{full}
\leanentry{lem:hlm-2e-rates}{lem\_hlm\_2e\_rates}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_rates.lean\#L11-L34}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_rates.lean\#L15-L57}{full}
\leanentry{lem:hlm-2e-seed}{lem\_hlm\_2e\_seed}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_seed.lean\#L11-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_seed.lean\#L13-L17}{full}
\leanentry{lem:hlm-2e-single}{lem\_hlm\_2e\_single}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_single.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_single.lean\#L13-L17}{full}
\leanentry{lem:hlm-2e-sizes}{lem\_hlm\_2e\_sizes}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_sizes.lean\#L11-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_sizes.lean\#L15-L28}{full}
\leanentry{lem:hlm-2e-sort}{lem\_hlm\_2e\_sort}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_sort.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_sort.lean\#L11-L12}{full}
\leanentry{lem:hlm-2e-unsorted}{lem\_hlm\_2e\_unsorted}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_2e_unsorted.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_2e_unsorted.lean\#L12-L20}{partial}
\leanentry{lem:hlm-atom}{lem\_hlm\_atom}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_atom.lean\#L11-L27}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_atom.lean\#L94-L110}{full}
\leanentry{lem:hlm-batch}{lem\_hlm\_batch}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_batch.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_batch.lean\#L13-L14}{partial}
\leanentry{lem:hlm-batch-mean}{lem\_hlm\_batch\_mean}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_batch_mean.lean\#L11-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_batch_mean.lean\#L12-L13}{full}
\leanentry{lem:hlm-bias-col}{lem\_hlm\_bias\_col}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_bias_col.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_bias_col.lean\#L37-L112}{full}
\leanentry{lem:hlm-blocks}{lem\_hlm\_blocks}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_blocks.lean\#L11-L60}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_blocks.lean\#L16-L25}{full}
\leanentry{lem:hlm-box}{lem\_hlm\_box}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_box.lean\#L11-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_box.lean\#L14-L16}{full}
\leanentry{lem:hlm-boxes}{lem\_hlm\_boxes}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_boxes.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_boxes.lean\#L15-L65}{full}
\leanentry{lem:hlm-doubling}{lem\_hlm\_doubling}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_doubling.lean\#L11-L45}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_doubling.lean\#L14-L29}{full}
\leanentry{lem:hlm-dual}{lem\_hlm\_dual}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_dual.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_dual.lean\#L12-L92}{full}
\leanentry{lem:hlm-general}{lem\_hlm\_general}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_general.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_general.lean\#L12-L13}{partial}
\leanentry{lem:hlm-gp-group}{lem\_hlm\_gp\_group}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_gp_group.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_gp_group.lean\#L12-L77}{full}
\leanentry{lem:hlm-grid-rep}{lem\_hlm\_grid\_rep}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_grid_rep.lean\#L11-L17}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_grid_rep.lean\#L11-L12}{full}
\leanentry{lem:hlm-int-moments}{lem\_hlm\_int\_moments}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_int_moments.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_int_moments.lean\#L11-L12}{full}
\leanentry{lem:hlm-int-one}{lem\_hlm\_int\_one}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_int_one.lean\#L11-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_int_one.lean\#L11-L12}{partial}
\leanentry{lem:hlm-int-widths}{lem\_hlm\_int\_widths}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_int_widths.lean\#L11-L47}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_int_widths.lean\#L19-L69}{full}
\leanentry{lem:hlm-local}{lem\_hlm\_local}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_local.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_local.lean\#L104-L105}{full}
\leanentry{lem:hlm-logfact}{lem\_hlm\_logfact}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_logfact.lean\#L11-L34}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_logfact.lean\#L13-L23}{partial}
\leanentry{lem:hlm-nominal}{lem\_hlm\_nominal}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_nominal.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_nominal.lean\#L14-L199}{full}
\leanentry{lem:hlm-occupancy}{lem\_hlm\_occupancy}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_occupancy.lean\#L11-L35}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_occupancy.lean\#L14-L34}{full}
\leanentry{lem:hlm-operators}{lem\_hlm\_operators}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_operators.lean\#L11-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_operators.lean\#L18-L282}{full}
\leanentry{lem:hlm-patch}{lem\_hlm\_patch}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_patch.lean\#L11-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_patch.lean\#L136-L150}{full}
\leanentry{lem:hlm-path}{lem\_hlm\_path}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_path.lean\#L11-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_path.lean\#L11-L12}{partial}
\leanentry{lem:hlm-perm}{lem\_hlm\_perm}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_perm.lean\#L11-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_perm.lean\#L18-L65}{partial}
\leanentry{lem:hlm-perm-inverse}{lem\_hlm\_perm\_inverse}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_perm_inverse.lean\#L11-L45}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_perm_inverse.lean\#L11-L12}{full}
\leanentry{lem:hlm-perm-law}{lem\_hlm\_perm\_law}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_perm_law.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_perm_law.lean\#L15-L31}{full}
\leanentry{lem:hlm-poly}{lem\_hlm\_poly}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_poly.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_poly.lean\#L17-L241}{full}
\leanentry{lem:hlm-reserve}{lem\_hlm\_reserve}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_reserve.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_reserve.lean\#L14-L248}{full}
\leanentry{lem:hlm-row1-sched}{lem\_hlm\_row1\_sched}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_row1_sched.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_row1_sched.lean\#L18-L51}{full}
\leanentry{lem:hlm-sched}{lem\_hlm\_sched}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_sched.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_sched.lean\#L16-L32}{full}
\leanentry{lem:hlm-seed}{lem\_hlm\_seed}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_seed.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_seed.lean\#L12-L13}{full}
\leanentry{lem:hlm-seed-block}{lem\_hlm\_seed\_block}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_seed_block.lean\#L11-L43}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_seed_block.lean\#L10-L10}{full}
\leanentry{lem:hlm-seed-gap}{lem\_hlm\_seed\_gap}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_seed_gap.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_seed_gap.lean\#L12-L13}{full}
\leanentry{lem:hlm-seed-int}{lem\_hlm\_seed\_int}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_seed_int.lean\#L11-L38}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_seed_int.lean\#L13-L14}{full}
\leanentry{lem:hlm-sizes}{lem\_hlm\_sizes}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_sizes.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_sizes.lean\#L15-L49}{full}
\leanentry{lem:hlm-sort}{lem\_hlm\_sort}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_sort.lean\#L11-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_sort.lean\#L11-L12}{partial}
\leanentry{lem:hlm-split}{lem\_hlm\_split}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_split.lean\#L11-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_split.lean\#L15-L22}{partial}
\leanentry{lem:hlm-terminal}{lem\_hlm\_terminal}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_terminal.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_terminal.lean\#L16-L252}{full}
\leanentry{lem:hlm-three}{lem\_hlm\_three}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_three.lean\#L11-L38}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_three.lean\#L11-L12}{partial}
\leanentry{lem:hlm-tree}{lem\_hlm\_tree}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_tree.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_tree.lean\#L11-L12}{partial}
\leanentry{lem:hlm-unsorted}{lem\_hlm\_unsorted}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hlm_unsorted.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hlm_unsorted.lean\#L14-L60}{full}
\leanentry{lem:hypergeom}{lem\_hypergeom}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_hypergeom.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_hypergeom.lean\#L12-L17}{full}
\leanentry{lem:ingredients-i}{lem\_ingredients\_i}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_ingredients_i.lean\#L18-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_ingredients_i.lean\#L19-L25}{full}
\leanentry{lem:lev-x}{lem\_lev\_x}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_lev_x.lean\#L41-L42}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_lev_x.lean\#L16-L19}{full}
\leanentry{lem:lhe-correct}{lem\_lhe\_correct}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_lhe_correct.lean\#L22-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_lhe_correct.lean\#L13-L30}{full}
\leanentry{lem:logconcave}{lem\_logconcave}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_logconcave.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_logconcave.lean\#L10-L57}{full}
\leanentry{lem:logfact}{lem\_logfact}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_logfact.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_logfact.lean\#L14-L33}{full}
\leanentry{lem:lpn-correct}{lem\_lpn\_correct}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_lpn_correct.lean\#L23-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_lpn_correct.lean\#L74-L97}{full}
\leanentry{lem:lpn-hide}{lem\_lpn\_hide}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_lpn_hide.lean\#L23-L34}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_lpn_hide.lean\#L13-L17}{full}
\leanentry{lem:lpn-key}{lem\_lpn\_key}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_lpn_key.lean\#L25-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_lpn_key.lean\#L14-L50}{full}
\leanentry{lem:lpn-prg}{lem\_lpn\_prg}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_lpn_prg.lean\#L20-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_lpn_prg.lean\#L17-L68}{full}
\leanentry{lem:more-noise}{lem\_more\_noise}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_more_noise.lean\#L21-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_more_noise.lean\#L12-L23}{full}
\leanentry{lem:padding}{lem\_padding}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_padding.lean\#L23-L44}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_padding.lean\#L17-L26}{full}
\leanentry{lem:padding-plus}{lem\_padding\_plus}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_padding_plus.lean\#L11-L45}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_padding_plus.lean\#L11-L12}{full}
\leanentry{lem:prf-from-prg}{lem\_prf\_from\_prg}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_prf_from_prg.lean\#L37-L47}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_prf_from_prg.lean\#L17-L20}{full}
\leanentry{lem:q-OQ-premise}{lem\_q\_OQ\_premise}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_OQ_premise.lean\#L11-L17}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_OQ_premise.lean\#L14-L71}{full}
\leanentry{lem:q-base}{lem\_q\_base}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_base.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_base.lean\#L12-L73}{full}
\leanentry{lem:q-classical}{lem\_q\_classical}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_classical.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_classical.lean\#L16-L105}{full}
\leanentry{lem:q-classical-enc}{lem\_q\_classical\_enc}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_classical_enc.lean\#L11-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_classical_enc.lean\#L12-L15}{full}
\leanentry{lem:q-clifford}{lem\_q\_clifford}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_clifford.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_clifford.lean\#L13-L59}{full}
\leanentry{lem:q-compact}{lem\_q\_compact}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_compact.lean\#L11-L46}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_compact.lean\#L11-L17}{full}
\leanentry{lem:q-correct}{lem\_q\_correct}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_correct.lean\#L11-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_correct.lean\#L12-L25}{full}
\leanentry{lem:q-exact}{lem\_q\_exact}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_exact.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_exact.lean\#L15-L79}{full}
\leanentry{lem:q-family}{lem\_q\_family}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_family.lean\#L11-L15}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_family.lean\#L12-L17}{full}
\leanentry{lem:q-gadget}{lem\_q\_gadget}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_gadget.lean\#L11-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_gadget.lean\#L13-L95}{full}
\leanentry{lem:q-gen}{lem\_q\_gen}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_gen.lean\#L11-L14}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_gen.lean\#L10-L12}{full}
\leanentry{lem:q-ingredients}{lem\_q\_ingredients}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_ingredients.lean\#L11-L15}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_ingredients.lean\#L11-L12}{full}
\leanentry{lem:q-level}{lem\_q\_level}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_level.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_level.lean\#L13-L45}{full}
\leanentry{lem:q-loss}{lem\_q\_loss}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_loss.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_loss.lean\#L11-L46}{full}
\leanentry{lem:q-member}{lem\_q\_member}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_member.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_member.lean\#L10-L25}{full}
\leanentry{lem:q-messages}{lem\_q\_messages}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_messages.lean\#L12-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_messages.lean\#L13-L17}{full}
\leanentry{lem:q-obf}{lem\_q\_obf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_obf.lean\#L11-L27}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_obf.lean\#L13-L22}{full}
\leanentry{lem:q-one-output}{lem\_q\_one\_output}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_one_output.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_one_output.lean\#L13-L31}{full}
\leanentry{lem:q-params}{lem\_q\_params}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_params.lean\#L11-L53}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_params.lean\#L24-L182}{full}
\leanentry{lem:q-perfect}{lem\_q\_perfect}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_perfect.lean\#L11-L42}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_perfect.lean\#L17-L70}{full}
\leanentry{lem:q-perm}{lem\_q\_perm}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_perm.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_perm.lean\#L10-L18}{full}
\leanentry{lem:q-phi}{lem\_q\_phi}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_phi.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_phi.lean\#L21-L119}{full}
\leanentry{lem:q-picture}{lem\_q\_picture}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_picture.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_picture.lean\#L10-L15}{full}
\leanentry{lem:q-prf}{lem\_q\_prf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_prf.lean\#L11-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_prf.lean\#L14-L44}{full}
\leanentry{lem:q-rank}{lem\_q\_rank}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_rank.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_rank.lean\#L15-L27}{full}
\leanentry{lem:q-remove}{lem\_q\_remove}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_remove.lean\#L11-L49}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_remove.lean\#L10-L11}{full}
\leanentry{lem:q-round}{lem\_q\_round}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_round.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_round.lean\#L17-L75}{full}
\leanentry{lem:q-schedule}{lem\_q\_schedule}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_schedule.lean\#L20-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_schedule.lean\#L12-L22}{full}
\leanentry{lem:q-selector}{lem\_q\_selector}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_selector.lean\#L11-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_selector.lean\#L18-L90}{full}
\leanentry{lem:q-setting}{lem\_q\_setting}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_setting.lean\#L11-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_setting.lean\#L21-L277}{full}
\leanentry{lem:q-smooth}{lem\_q\_smooth}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_smooth.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_smooth.lean\#L14-L42}{full}
\leanentry{lem:q-sweep}{lem\_q\_sweep}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_sweep.lean\#L11-L40}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_sweep.lean\#L23-L145}{full}
\leanentry{lem:q-table}{lem\_q\_table}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_table.lean\#L11-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_table.lean\#L13-L32}{full}
\leanentry{lem:q-test}{lem\_q\_test}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_test.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_test.lean\#L11-L12}{full}
\leanentry{lem:q-tgate}{lem\_q\_tgate}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_q_tgate.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_q_tgate.lean\#L12-L62}{full}
\leanentry{lem:sampler}{lem\_sampler}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_sampler.lean\#L22-L42}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_sampler.lean\#L14-L27}{full}
\leanentry{lem:stretch}{lem\_stretch}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_stretch.lean\#L22-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_stretch.lean\#L13-L35}{full}
\leanentry{lem:tcf-close}{lem\_tcf\_close}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_close.lean\#L11-L42}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_close.lean\#L11-L150}{full}
\leanentry{lem:tcf-ends}{lem\_tcf\_ends}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_ends.lean\#L11-L34}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_ends.lean\#L19-L81}{full}
\leanentry{lem:tcf-every-key}{lem\_tcf\_every\_key}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_every_key.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_every_key.lean\#L11-L167}{full}
\leanentry{lem:tcf-fixed-ends}{lem\_tcf\_fixed\_ends}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_fixed_ends.lean\#L11-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_fixed_ends.lean\#L14-L27}{full}
\leanentry{lem:tcf-fixed-rank}{lem\_tcf\_fixed\_rank}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_fixed_rank.lean\#L11-L16}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_fixed_rank.lean\#L17-L93}{full}
\leanentry{lem:tcf-instance}{lem\_tcf\_instance}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_instance.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_instance.lean\#L19-L104}{full}
\leanentry{lem:tcf-label}{lem\_tcf\_label}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_label.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_label.lean\#L13-L32}{full}
\leanentry{lem:tcf-mask}{lem\_tcf\_mask}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_mask.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_mask.lean\#L14-L148}{full}
\leanentry{lem:tcf-match-sampler}{lem\_tcf\_match\_sampler}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_match_sampler.lean\#L54-L62}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_match_sampler.lean\#L13-L19}{full}
\leanentry{lem:tcf-member}{lem\_tcf\_member}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_member.lean\#L12-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_member.lean\#L13-L53}{full}
\leanentry{lem:tcf-meter}{lem\_tcf\_meter}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_meter.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_meter.lean\#L28-L134}{full}
\leanentry{lem:tcf-mix}{lem\_tcf\_mix}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_mix.lean\#L11-L33}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_mix.lean\#L10-L32}{partial}
\leanentry{lem:tcf-mixture}{lem\_tcf\_mixture}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_mixture.lean\#L11-L17}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_mixture.lean\#L14-L25}{full}
\leanentry{lem:tcf-noise}{lem\_tcf\_noise}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_noise.lean\#L12-L18}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_noise.lean\#L12-L13}{full}
\leanentry{lem:tcf-obf}{lem\_tcf\_obf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_obf.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_obf.lean\#L12-L20}{full}
\leanentry{lem:tcf-one-par}{lem\_tcf\_one\_par}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_one_par.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_one_par.lean\#L14-L164}{full}
\leanentry{lem:tcf-pair}{lem\_tcf\_pair}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_pair.lean\#L11-L49}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_pair.lean\#L15-L43}{full}
\leanentry{lem:tcf-params}{lem\_tcf\_params}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_params.lean\#L11-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_params.lean\#L13-L23}{full}
\leanentry{lem:tcf-path}{lem\_tcf\_path}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_path.lean\#L11-L29}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_path.lean\#L12-L13}{full}
\leanentry{lem:tcf-perfect}{lem\_tcf\_perfect}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_perfect.lean\#L11-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_perfect.lean\#L17-L68}{full}
\leanentry{lem:tcf-prf}{lem\_tcf\_prf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_prf.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_prf.lean\#L10-L16}{full}
\leanentry{lem:tcf-prg}{lem\_tcf\_prg}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_prg.lean\#L11-L16}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_prg.lean\#L10-L12}{full}
\leanentry{lem:tcf-rank}{lem\_tcf\_rank}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_rank.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_rank.lean\#L14-L26}{full}
\leanentry{lem:tcf-rename}{lem\_tcf\_rename}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_rename.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_rename.lean\#L11-L110}{full}
\leanentry{lem:tcf-retry}{lem\_tcf\_retry}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_retry.lean\#L11-L16}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_retry.lean\#L12-L18}{full}
\leanentry{lem:tcf-round}{lem\_tcf\_round}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_round.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_round.lean\#L39-L95}{full}
\leanentry{lem:tcf-schedule}{lem\_tcf\_schedule}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_schedule.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_schedule.lean\#L12-L42}{full}
\leanentry{lem:tcf-selector}{lem\_tcf\_selector}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_selector.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_selector.lean\#L137-L140}{full}
\leanentry{lem:tcf-smooth}{lem\_tcf\_smooth}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_smooth.lean\#L11-L24}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_smooth.lean\#L14-L32}{full}
\leanentry{lem:tcf-split}{lem\_tcf\_split}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_split.lean\#L11-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_split.lean\#L11-L12}{full}
\leanentry{lem:tcf-square}{lem\_tcf\_square}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_square.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_square.lean\#L46-L62}{full}
\leanentry{lem:tcf-sweep}{lem\_tcf\_sweep}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_sweep.lean\#L11-L27}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_sweep.lean\#L12-L19}{full}
\leanentry{lem:tcf-test-ends}{lem\_tcf\_test\_ends}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_test_ends.lean\#L11-L16}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_test_ends.lean\#L20-L124}{full}
\leanentry{lem:tcf-transfer}{lem\_tcf\_transfer}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_transfer.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_transfer.lean\#L14-L50}{full}
\leanentry{lem:tcf-unrank}{lem\_tcf\_unrank}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_unrank.lean\#L11-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_unrank.lean\#L10-L21}{full}
\leanentry{lem:tcf-weight}{lem\_tcf\_weight}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_tcf_weight.lean\#L11-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_tcf_weight.lean\#L15-L53}{full}
\leanentry{lem:top}{lem\_top}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_top.lean\#L19-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_top.lean\#L12-L54}{full}
\leanentry{lem:trees}{lem\_trees}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/lem_trees.lean\#L30-L56}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/lem_trees.lean\#L73-L124}{full}
\leanentry{prop:converse}{prop\_converse}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_converse.lean\#L21-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_converse.lean\#L13-L22}{full}
\leanentry{prop:f1-h14}{prop\_f1\_h14}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_f1_h14.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_f1_h14.lean\#L13-L14}{full}
\leanentry{prop:f2-h14}{prop\_f2\_h14}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_f2_h14.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_f2_h14.lean\#L14-L22}{full}
\leanentry{prop:levelled}{prop\_levelled}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_levelled.lean\#L43-L51}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_levelled.lean\#L67-L72}{partial}
\leanentry{prop:q-compiler}{prop\_q\_compiler}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_q_compiler.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_q_compiler.lean\#L17-L34}{full}
\leanentry{prop:q-modes}{prop\_q\_modes}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_q_modes.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_q_modes.lean\#L19-L124}{full}
\leanentry{prop:tcf-claws}{prop\_tcf\_claws}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_tcf_claws.lean\#L11-L33}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_tcf_claws.lean\#L91-L126}{full}
\leanentry{prop:tcf-route}{prop\_tcf\_route}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_tcf_route.lean\#L12-L42}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_tcf_route.lean\#L16-L17}{full}
\leanentry{prop:tcf-test}{prop\_tcf\_test}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/prop_tcf_test.lean\#L11-L35}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/prop_tcf_test.lean\#L13-L14}{full}
\leanentry{rem:I-changes}{rem\_I\_changes}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_I_changes.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_I_changes.lean\#L12-L45}{full}
\leanentry{rem:I-host}{rem\_I\_host}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_I_host.lean\#L11-L51}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_I_host.lean\#L18-L78}{partial}
\leanentry{rem:T-cond}{rem\_T\_cond}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_T_cond.lean\#L11-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_T_cond.lean\#L16-L161}{full}
\leanentry{rem:X-norm}{rem\_X\_norm}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_X_norm.lean\#L20-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_X_norm.lean\#L15-L70}{full}
\leanentry{rem:X-not}{rem\_X\_not}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_X_not.lean\#L24-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_X_not.lean\#L15-L43}{full}
\leanentry{rem:X-origin}{rem\_X\_origin}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_X_origin.lean\#L22-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_X_origin.lean\#L11-L18}{full}
\leanentry{rem:f1-cO}{rem\_f1\_cO}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_f1_cO.lean\#L11-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_f1_cO.lean\#L20-L56}{full}
\leanentry{rem:f1-nesting}{rem\_f1\_nesting}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_f1_nesting.lean\#L11-L26}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_f1_nesting.lean\#L68-L136}{full}
\leanentry{rem:f1-relative}{rem\_f1\_relative}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_f1_relative.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_f1_relative.lean\#L69-L86}{full}
\leanentry{rem:f2-obf}{rem\_f2\_obf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_f2_obf.lean\#L11-L33}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_f2_obf.lean\#L15-L66}{full}
\leanentry{rem:f2-time}{rem\_f2\_time}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_f2_time.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_f2_time.lean\#L11-L15}{full}
\leanentry{rem:fam-host-security}{rem\_fam\_host\_security}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_fam_host_security.lean\#L13-L114}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_fam_host_security.lean\#L34-L340}{full}
\leanentry{rem:galactic}{rem\_galactic}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_galactic.lean\#L25-L51}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_galactic.lean\#L20-L69}{partial}
\leanentry{rem:hlm-instance}{rem\_hlm\_instance}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_hlm_instance.lean\#L58-L75}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_hlm_instance.lean\#L15-L26}{full}
\leanentry{rem:hlm-relative}{rem\_hlm\_relative}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_hlm_relative.lean\#L11-L31}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_hlm_relative.lean\#L12-L32}{full}
\leanentry{rem:hlm-written}{rem\_hlm\_written}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_hlm_written.lean\#L11-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_hlm_written.lean\#L18-L60}{full}
\leanentry{rem:iO}{rem\_iO}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_iO.lean\#L22-L37}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_iO.lean\#L14-L100}{full}
\leanentry{rem:iOplus-sources}{rem\_iOplus\_sources}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_iOplus_sources.lean\#L12-L30}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_iOplus_sources.lean\#L12-L13}{full}
\leanentry{rem:levelled}{rem\_levelled}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_levelled.lean\#L11-L32}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_levelled.lean\#L33-L37}{full}
\leanentry{rem:no-computable-rate}{rem\_no\_computable\_rate}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_no_computable_rate.lean\#L21-L35}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_no_computable_rate.lean\#L15-L75}{full}
\leanentry{rem:nondecreasing}{rem\_nondecreasing}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_nondecreasing.lean\#L26-L52}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_nondecreasing.lean\#L37-L78}{full}
\leanentry{rem:one-p}{rem\_one\_p}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_one_p.lean\#L11-L21}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_one_p.lean\#L13-L63}{full}
\leanentry{rem:other-dim}{rem\_other\_dim}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_other_dim.lean\#L25-L50}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_other_dim.lean\#L15-L67}{full}
\leanentry{rem:projection}{rem\_projection}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_projection.lean\#L11-L36}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_projection.lean\#L12-L75}{full}
\leanentry{rem:q-lpn-forms}{rem\_q\_lpn\_forms}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_q_lpn_forms.lean\#L12-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_q_lpn_forms.lean\#L44-L99}{full}
\leanentry{rem:q-run}{rem\_q\_run}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_q_run.lean\#L12-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_q_run.lean\#L19-L145}{full}
\leanentry{rem:rate-adds}{rem\_rate\_adds}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_rate_adds.lean\#L33-L50}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_rate_adds.lean\#L22-L96}{partial}
\leanentry{rem:tcf-input-length}{rem\_tcf\_input\_length}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_tcf_input_length.lean\#L11-L25}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_tcf_input_length.lean\#L13-L129}{full}
\leanentry{rem:tcf-rates}{rem\_tcf\_rates}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_tcf_rates.lean\#L12-L137}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_tcf_rates.lean\#L24-L111}{full}
\leanentry{rem:tcf-short}{rem\_tcf\_short}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_tcf_short.lean\#L11-L22}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_tcf_short.lean\#L35-L152}{full}
\leanentry{rem:where-lpn}{rem\_where\_lpn}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/rem_where_lpn.lean\#L13-L38}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/rem_where_lpn.lean\#L12-L22}{full}
\leanentry{thm:A}{thm\_A}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_A.lean\#L12-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_A.lean\#L12-L21}{full}
\leanentry{thm:B}{thm\_B}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_B.lean\#L10-L16}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_B.lean\#L17-L18}{full}
\leanentry{thm:F1}{thm\_F1}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_F1.lean\#L11-L23}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_F1.lean\#L13-L14}{full}
\leanentry{thm:F2}{thm\_F2}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_F2.lean\#L11-L35}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_F2.lean\#L19-L24}{full}
\leanentry{thm:I}{thm\_I}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_I.lean\#L11-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_I.lean\#L11-L12}{full}
\leanentry{thm:M}{thm\_M}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_M.lean\#L24-L28}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_M.lean\#L34-L45}{full}
\leanentry{thm:Q-fhe}{thm\_Q\_fhe}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_Q_fhe.lean\#L11-L20}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_Q_fhe.lean\#L14-L15}{full}
\leanentry{thm:Q-tcf}{thm\_Q\_tcf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_Q_tcf.lean\#L10-L19}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_Q_tcf.lean\#L12-L24}{full}
\leanentry{thm:lpn-x}{thm\_lpn\_x}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_lpn_x.lean\#L25-L34}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_lpn_x.lean\#L16-L66}{full}
\leanentry{thm:security}{thm\_security}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_security.lean\#L63-L69}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_security.lean\#L20-L26}{full}
\leanentry{thm:tcf-modes}{thm\_tcf\_modes}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Statements/thm_tcf_modes.lean\#L12-L17}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/thm_tcf_modes.lean\#L15-L33}{full}
\leanentry{def:lpn}{def\_lpn}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/LPN.lean\#L84-L89}{}{def}
\leanentry{ass:inv}{ass\_inv}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/LPN.lean\#L94-L100}{}{def}
\leanentry{ass:log2}{ass\_log2}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/LPN.lean\#L107-L108}{}{def}
\leanentry{ass:rate}{ass\_rate}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/LPN.lean\#L124-L127}{}{def}
\leanentry{def:fhe}{FHEScheme}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/FHE.lean\#L42-L47}{}{def}
\leanentry{def:iO}{def\_iO}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Obfuscation.lean\#L202-L207}{}{def}
\leanentry{def:prg}{def\_prg}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PRF.lean\#L76-L83}{}{def}
\leanentry{def:pprf}{def\_pprf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PRF.lean\#L165-L167}{}{def}
\leanentry{def:X}{def\_X}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Trapdoor.lean\#L128-L131}{}{def}
\leanentry{con:lpn}{conLPN}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/LPNTrapdoor.lean\#L75-L110}{}{def}
\leanentry{def:levelled}{def\_levelled}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Levelled.lean\#L153-L171}{}{def}
\leanentry{con:prog}{ThmM.Gates.conProg}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ThmM/Programs.lean\#L110-L112}{}{def}
\leanentry{con:xpio}{ThmM.Inner.conXpio}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ThmM/Inner.lean\#L69-L75}{}{def}
\leanentry{con:fhe}{ThmM.Plan.conFHE}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ThmM/Scheme.lean\#L160-L165}{}{def}
\leanentry{con:masters}{ThmM.Master}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ThmM/Masters.lean\#L26-L33}{}{def}
\leanentry{def:kv}{def\_kv}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ThmM/KeyVisible.lean\#L22-L25}{}{def}
\leanentry{def:dual-rail}{def\_dual\_rail}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ThmM/DualRail.lean\#L119-L122}{}{def}
\leanentry{con:ggm}{conGGM}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/GGM.lean\#L95-L103}{}{def}
\leanentry{def:iOplus}{def\_iOplus}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ObfuscationPlus.lean\#L35-L61}{}{def}
\leanentry{def:prgplus}{def\_prgplus}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ObfuscationPlus.lean\#L222-L226}{}{def}
\leanentry{def:fam1}{Form.Valid}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Forms.lean\#L138-L147}{}{def}
\leanentry{def:fam2}{Form.Valid}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Forms.lean\#L138-L147}{}{def}
\leanentry{def:q-test}{QuantumTest}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/QuantumTests.lean\#L34-L36}{}{def}
\leanentry{def:q-Cstar}{def\_q\_Cstar}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/QuantumTests.lean\#L111-L116}{}{def}
\leanentry{ass:q-lpn}{ass\_q\_lpn}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/QuantumTests.lean\#L128-L136}{}{def}
\leanentry{def:dm}{def\_dm}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/TrapdoorFamilies.lean\#L92-L97}{}{def}
\leanentry{def:tcf}{def\_tcf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/TrapdoorFamilies.lean\#L131-L145}{}{def}
\leanentry{def:qfhe}{def\_qfhe}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/QuantumFHE.lean\#L314-L359}{}{def}
\leanentry{def:N128-setting}{def\_N128\_setting}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Note128.lean\#L144-L164}{}{def}
\leanentry{def:hlm}{def\_hlm}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/HiddenLossyMap.lean\#L160-L165}{}{def}
\leanentry{def:hlm-fine}{def\_hlm\_fine}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/HiddenLossyMap.lean\#L167-L174}{}{def}
\leanentry{def:hlm-coarse}{def\_hlm\_coarse}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/HiddenLossyMap.lean\#L176-L183}{}{def}
\leanentry{con:fam-fhe}{PartII.Plan.con\_fam\_fhe}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/CompilerScheme.lean\#L213-L219}{}{def}
\leanentry{con:f1-map}{PartII.F1.assembly}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/F1Map.lean\#L67-L77}{}{def}
\leanentry{con:f2-map}{PartII.F2.assembly}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/F2Map.lean\#L69-L81}{}{def}
\leanentry{con:split}{PartIII.splitOnTape}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIII/Split.lean\#L16-L19}{}{def}
\leanentry{con:tcf}{PartIII.TCFPlan.family}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIII/TCF.lean\#L154-L161}{}{def}
\leanentry{con:tcf-perfect}{PartIII.PerfectPlan.obfuscator}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIII/PerfectObfuscator.lean\#L134-L134}{}{def}
\leanentry{def:tcf-test}{PartIII.TrialTest}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIII/Trials.lean\#L111-L116}{}{def}
\leanentry{con:q-family}{PartIII.QFamilyPlan.family}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIII/QFamily.lean\#L201-L209}{}{def}
\leanentry{con:q-program}{PartIII.QRoot.jointProgram}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIII/QJointProgram.lean\#L180-L182}{}{def}
\leanentry{con:qfhe}{PartIII.QFHEData.keyGen}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIII/QScheme.lean\#L104-L109}{}{def}
\leanentry{def:hlm-hosts}{HiddenLossyMap.Host}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/Hosts.lean\#L35-L38}{}{def}
\leanentry{def:hlm-par}{PartIIApp.BoxParameters}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/Parameters.lean\#L64-L80}{}{def}
\leanentry{con:hlm-perm}{PartII.keyedPermutation}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/SeededPermutation.lean\#L96-L105}{}{def}
\leanentry{def:hlm-permuted}{PartIIApp.twoRow}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/PermutedMaps.lean\#L16-L17}{}{def}
\leanentry{def:hlm-atoms}{PartIIApp.AtomMatrix}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/Atoms.lean\#L11-L13}{}{def}
\leanentry{con:hlm-blocks}{PartIIApp.towerConstants}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/Blocks.lean\#L28-L36}{}{def}
\leanentry{def:hlm-stage}{PartIIApp.BoxStage}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/Boxes.lean\#L12-L17}{}{def}
\leanentry{def:hlm-hyp}{PartIIApp.Seeding}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/Boxes.lean\#L112-L118}{}{def}
\leanentry{con:hlm-maps}{PartIIApp.terminalLayout}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/TerminalMaps.lean\#L17-L28}{}{def}
\leanentry{def:hlm-schedule}{PartIIApp.BoxSchedule}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/Schedules.lean\#L41-L52}{}{def}
\leanentry{def:hlm-2e-params}{PartIIApp.constantPoint}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/ConstantRow.lean\#L11-L23}{}{def}
\leanentry{def:hlm-2e-rates}{PartIIApp.constantRate}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/ConstantRow.lean\#L40-L41}{}{def}
\leanentry{def:hlm-2e-corners}{PartII.F2.constantStage}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartII/F2Map.lean\#L12-L33}{}{def}
\leanentry{def:hlm-2e-maps}{PartIIApp.constantClear}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/PartIIApp/ConstantRow.lean\#L133-L138}{}{def}
\leanextra{hyp:O1}{hyp\_O1}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Obfuscation.lean\#L287-L297}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Bridges.lean\#L8-L8}
\leanextra{hyp:O2}{hyp\_O2}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/ObfuscationPlus.lean\#L98-L99}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Bridges.lean\#L10-L10}
\leanextra{hyp:OQ}{hyp\_OQ}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/QuantumTests.lean\#L118-L120}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Bridges.lean\#L12-L12}
\leanextra{hyp:N132}{hyp\_N132}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Note132.lean\#L37-L49}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Bridges.lean\#L14-L14}
\leanextra{hyp:N128}{hyp\_N128, classical}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Note128.lean\#L335-L340}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/N128.lean\#L32-L33}
\leanextra{hyp:N128}{hyp\_N128, quantum}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Note128.lean\#L335-L340}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/N128.lean\#L35-L36}
\leanextra{thm:N128}{hyp\_N128, classical}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Note128.lean\#L335-L340}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/N128.lean\#L32-L33}
\leanextra{thm:N128}{hyp\_N128, quantum}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Defs/Note128.lean\#L335-L340}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/N128.lean\#L35-L36}
\leanextra{thm:A}{Unconditional.thm\_A}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Unconditional.lean\#L17-L26}{}
\leanextra{rem:levelled}{Unconditional.rem\_levelled}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Unconditional.lean\#L28-L39}{}
\leanextra{thm:B}{Unconditional.thm\_B}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Unconditional.lean\#L47-L49}{}
\leanextra{thm:Q-tcf}{Unconditional.thm\_Q\_tcf}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Unconditional.lean\#L51-L59}{}
\leanextra{thm:Q-fhe}{Unconditional.thm\_Q\_fhe}{https://github.com/a-gupte/fhe-lpn-lean/blob/a32239b8c3819016b264eb809300e667ab7d4724/FheLpn/Proofs/Unconditional.lean\#L61-L65}{}

\title{Classical and quantum fully homomorphic encryption\\ from dense LPN}
\author{\textit{Contributed by}\\[6pt]
  \begin{tabular}[t]{c@{\qquad}c}
    Aparna Gupte & Seyoon Ragavan\\
    \normalsize MIT & \normalsize MIT
  \end{tabular}}
\date{5 January 2027}

\usepackage{tikz}
\providecommand{\Hyp}[1]{Hypothesis~\ref{#1}}
\providecommand{\ellct}{\ell_{\mathrm{ct}}}
\providecommand{\qket}[1]{\lvert #1\rangle}
\providecommand{\qGadget}{\mathsf{Gadget}}
\providecommand{\qStep}{\mathsf{Step}}

\title{Classical and Quantum Fully Homomorphic Encryption\\ from Dense LPN}
\author{\textit{Contributed by}\\[6pt]
  \begin{tabular}[t]{c@{\qquad}c}
    Aparna Gupte & Seyoon Ragavan\\
    \normalsize MIT & \normalsize MIT
  \end{tabular}}
\begin{document}
\maketitle

\begin{abstract}
We give compact public-key fully homomorphic encryption (FHE) from learning parity with noise (LPN) over $\F$ with a dense matrix, conditional on statements of public, unrefereed notes, chiefly one claiming that LPN gives indistinguishability obfuscation. Key generation takes no depth bound, and the proofs use no circular-security assumption.
Our first scheme assumes that LPN is sub-exponentially hard at noise rate $n^{-\delta}$ for a constant $\delta<1/2$, and that LPN at noise rate about $(\log n)^2/n$ has a computable rate: there is a nondecreasing unbounded $\rho$, computable in polynomial time, such that polynomial-size adversaries have advantage at most $n^{-\rho(n)}$. Our second scheme assumes a single LPN statement, at noise rate $n^{-\delta}$ or at constant noise, in any of seven forms.
FHE without circular security was known from obfuscation (Canetti, Lin, Tessaro and Vaikuntanathan, TCC~2015), and so from bilinear maps, LPN over large fields and pseudorandom generators in $\mathsf{NC}^0$ (Jain, Lin and Sahai, EUROCRYPT~2022); from LPN without obfuscation, the closest results we know of are somewhat homomorphic and levelled schemes.
The first scheme reassembles the construction of Canetti et al.\ around a trapdoor bit encryption from low-noise LPN; the computable rate makes the cost of its key switch smaller than one over the super-polynomial number of levels. The second replaces encryption by hidden lossy maps: obfuscated maps whose lossy mode leaves each gate few valid inputs, so that the security proof can change the gates one input at a time.
From one LPN statement at noise rate $n^{-1/2}$ with an explicit hardness bound and the results we assume from the notes on obfuscation and perfect correctness, we also obtain a dual-mode trapdoor claw-free function family and, against quantum tests, compact public-key quantum FHE with classical keys and no depth bound at key generation. All our results are statements of existence, and their costs are galactic. These results are conditional on statements of three notes (Notes 18, 22 and 132) posted by Anthropic. Appendix~\ref{app:N128} proves the forms of the results of a fourth note (Note 128) that this paper uses.
\end{abstract}
\begin{quotation}\small\noindent\textbf{Statement on AI use.}
The results in this paper were found, proved and written up with extensive use of AI models. Over the next few months, the contributors will check the paper in full, and improve its exposition. The model used in proof discovery was GPT-6.3 Astra, and this paper was drafted and checked by Claude Opus 5.5 and GPT-6.2 Sol. The paper's main results were stated and proved in Lean 4 by GPT-6.2 Sol, in \url{https://github.com/a-gupte/fhe-lpn-lean}.
\end{quotation}

\tableofcontents

\newcommand{\contractFHETwo}{%
\begin{theorem}[FHE from two LPN assumptions]\label{thm:A}\leanref{thm:A}
Assume the following.
\begin{enumerate}[label=(\roman*)]
\item\label{A-i} \emph{Sub-exponential LPN at inverse-polynomial noise:} there are constants $\delta\in(0,1/2)$ and $c\in(0,1)$ such that $\LPNt{n^{-\delta}}{T}{T}{1/T}$ holds with $T=2^{n^c}$.
\item\label{A-ii} \emph{LPN with a computable rate:} there is a nondecreasing unbounded function $\rho\colon\N\to\N$, computable in time polynomial in $n$, such that $\LPNt{p_n}{m}{S}{n^{-\rho(n)}}$ holds for all polynomials $m$ and $S$, where $p_n=\lceil\log n\rceil^2/2^{\lceil\log n\rceil}$.
\item \Hyp{hyp:O1}.
\end{enumerate}
Then FHE exists. For all large $\lambda$, its evaluated ciphertexts consist of $2\lambda$ bits followed by $O((\log\lambda)^2)$ further bits.
\end{theorem}%
}

\newcommand{\contractLevelled}{%
\begin{corollary}[Levelled FHE without the computable rate]\label{rem:levelled}\leanref{rem:levelled}
Assume~\ref{A-i}, \Hyp{hyp:O1}, and polynomial hardness of LPN at some noise rate $p=O((\log n)^2/n)$: for all polynomials $m$ and $S$, $\LPNt{p}{m}{S}{\varepsilon}$ holds for some negligible $\varepsilon$. Set the number of levels of the construction behind Theorem~\ref{thm:A} from a depth bound $L$ given to key generation, and choose the noise rate of its trapdoor encryption from $p$ (Section~\ref{sec:levelled}). The result is a compact levelled scheme with the following properties.
\begin{itemize}
\item For every polynomially bounded $L$, it is IND-CPA secure, and it evaluates every polynomial-size family of circuits of depth at most $L$ correctly, except with negligible probability.
\item The public and secret keys, fresh ciphertexts, and the time of encryption and decryption do not depend on $L$. The evaluation key holds the chain length (about $2L$) in binary, and its length does not depend on $L$.
\item Evaluated ciphertexts have $O(\lambda)$ bits.
\end{itemize}
This is narrower than a levelled scheme for every circuit of depth at most $L$. The corollary gives correctness only for families of circuits of polynomial size. It does not cover a circuit of depth at most $L$ of larger size, such as one of super-polynomial width.

The levelled form of the obfuscation approach is due to CLTV~\cite[Proposition~3.2]{CLTV15}. The corollary shows what assumption~\ref{A-ii} is for: once the depth is fixed at key generation, the construction needs no computable rate. Jain and Lu give levelled FHE from search sparse LPN without obfuscation, with an evaluation key that grows linearly with the depth~\cite[Corollary~5.5]{JL26}; their correctness covers every circuit of depth at most the bound~\cite[Definition~3.2]{JL26}, which the corollary does not.
\end{corollary}%
}

\newcommand{\contractFHEOne}{%
\begin{theorem}[FHE from one LPN statement]\label{thm:B}\leanref{thm:B}
Let $X$ be an LPN statement of Table~\ref{tab:forms}: one of its seven forms, in one of the variants that its row lists (Definitions~\ref{def:fam1} and~\ref{def:fam2}), with its constants fixed. Assume the theorem of~\cite{Note22} named in its row, under the conventions of Remark~\ref{rem:iOplus-sources}: \Hyp{hyp:O1} for the five forms at noise rate $n^{-\delta}$, and \Hyp{hyp:O2} for the two forms at constant noise. Then $X$ implies FHE.
\end{theorem}%
}

\newcommand{\contractFormsTable}{%
\begin{table}[tbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l l >{\raggedright\arraybackslash}p{5.2cm} >{\raggedright\arraybackslash}p{5.3cm} l@{}}
\toprule
 & noise $p$ & samples $m$ & size $S$ and gap $\varepsilon$ & obfuscation\\
\midrule
1 & $n^{-\delta}$ & $n^d$, for each fixed integer $d\ge1$ & $S=1/\varepsilon=2^{\lfloor\kappa n^{1-\delta}/x\rfloor}$, rational $\kappa\in(0,2^{-10}]$ & \Hyp{hyp:O1}\\
2 & $n^{-\delta}$ & $2^{g}$, with $g=\lceil n^{\tau}\rceil$ for a rational $\tau\in(0,\frac{1-\delta}{2})$, or $g=\lceil x^{d}\rceil$ for a rational $d>1$, or $g=\lceil n^{(1-\delta)/2}/f\rceil$ & $S=1/\varepsilon=2^{\lfloor 2^{64}n^{1-\delta}/g\rfloor}$ & \Hyp{hyp:O1}\\
3 & $2^{-16}$ & $2^{G}$, with $G=x^{\max(2,\lceil\log x\rceil)}$, or $G=x^{d}$ for an integer $d\ge2$ with $d>A_*$ & $S=1/\varepsilon=2^{\lfloor 2^{64}n/G\rfloor}$ & \Hyp{hyp:O2}\\
4 & $n^{-\delta}$ & $2^{H}$, with $H=\lceil 2^{72}n^{(1-\delta)/2}\rceil$ & $S=2^{\rho(n)H}$, $\varepsilon=1-2^{-H}$, for a nondecreasing unbounded $\rho$ with positive integer values, computable in polynomial time & \Hyp{hyp:O1}\\
5 & $n^{-\delta}$ & $2^{H}$, with $H=\lceil 2^{70}n^{(1-\delta)/2}f\rceil$, or $H=\lceil n^{\alpha}\rceil$ for a rational $\alpha\in(\frac{1-\delta}{2},1-\delta)$ & $S=2^{3H}$, $\varepsilon=1-2^{-H}$ & \Hyp{hyp:O1}\\
6 & $n^{-\delta}$ & $2^{H}$, with $H=\lceil 2^{72}n^{(1-\delta)/2}F\rceil$ & $S=2^{H+H'}$, $\varepsilon=1-2^{-2^{\max(0,H-H')}}$, with $H'=\lceil 2^{69}n^{(1-\delta)/2}\sqrt F\rceil$ & \Hyp{hyp:O1}\\
7 & $2^{-16}$ & $2^{H}$, with $H=\lceil n/2^{\lceil\sqrt x\rceil}\rceil$, or $H=\lceil n^{\alpha}\rceil$ for a rational $\alpha\in(\frac{B_O}{B_O+1},1)$ & $S=2^{3H}$, $\varepsilon=1-2^{-H}$ & \Hyp{hyp:O2}\\
\bottomrule
\end{tabular}
\caption{The seven forms of the LPN statement in Theorem~\ref{thm:B}, each a statement $\LPNt{p}{m}{S}{\varepsilon}$ with $\delta\in(0,1)$ rational, as Definitions~\ref{def:fam1} and~\ref{def:fam2} state them. Each row is one form; a row with alternatives lists the variants of that form, each a single statement. Here $x=\lceil\log n\rceil$ and $f=\max\{1,\lceil\log x\rceil\}$. In row~6, $F$ is an integer function computable in polynomial time, with $F\to\infty$ and $1\le F\le x$. The constant $A_*$ is the least sample exponent for which~\cite[Theorem~1.2(a)]{Note22} holds (Section~\ref{sec:prelim-plus}), and $B_O$ is the least integer $\ge2$ such that $2^{B_O\lceil\log(v+2)\rceil^{B_O}}/4$ is a time bound for the obfuscator that Part~II builds from that of \Hyp{hyp:O2} (Remark~\ref{rem:iOplus-sources}). In rows~4 to~7 a test may have an advantage close to $1$, but the statement concerns $2^H$ samples and tests of size much larger than $2^H$.}\label{tab:forms}
\end{table}%
}

\newcommand{\contractTCF}{%
\begin{theorem}[Dual-mode trapdoor claw-free functions from LPN, given the notes' statements]\label{thm:Q-tcf}\leanref{thm:Q-tcf}
Assume the following.
\begin{enumerate}[label=(\roman*)]
\item Assumption~\ref{ass:q-lpn} against classical circuits.
\item \Hyp{hyp:OQ}, which quotes statements of~\cite{Note22}.
\item \Hyp{hyp:N128}, which extends statements of~\cite{Note128} to quasi-polynomial sizes and states, in a quantitative form, the permutation theorems of Shmueli and Zhandry~\cite{SZ25} that this note uses.
\item \Hyp{hyp:N132}, a classical lemma of~\cite{Note132}; Part~III proves its premise (Section~\ref{sec:q-imports}).
\end{enumerate}
Then there is a dual-mode trapdoor claw-free family against classical circuits. If (i)--(iii) hold against quantum tests with classical advice, then there is such a family that is secure against such adversaries and against classical circuits.
\end{theorem}%
}

\newcommand{\contractQFHE}{%
\begin{theorem}[Quantum FHE from LPN, given the notes' statements]\label{thm:Q-fhe}\leanref{thm:Q-fhe}
Assume the following.
\begin{enumerate}[label=(\roman*)]
\item Assumption~\ref{ass:q-lpn} against quantum tests with classical advice.
\item \Hyp{hyp:OQ}, which quotes statements of~\cite{Note22}.
\item \Hyp{hyp:N128}, which extends statements of~\cite{Note128} to quantum tests and quasi-polynomial sizes and states, in a quantitative form, the permutation theorems of Shmueli and Zhandry~\cite{SZ25} that this note uses.
\item \Hyp{hyp:N132}, a classical lemma of~\cite{Note132}; Part~III proves its premise (Section~\ref{sec:q-imports}).
\end{enumerate}
Then there is a compact, non-interactive, public-key quantum FHE scheme in the plain model with classical keys, with the following properties.
\begin{itemize}
\item Anyone can encrypt, and key generation takes no depth bound.
\item After evaluation, decryption implements every polynomial-size Clifford$+T$ circuit family exactly, for all sufficiently large $\lambda$, also on inputs entangled with a reference system.
\item It is quantum IND-CPA secure against polynomial-size quantum adversaries with classical advice.
\item With classical inputs and outputs measured in the computational basis, the client is classical.
\item Its proof uses no circular-security assumption.
\end{itemize}
\end{theorem}%
}

\section{Introduction}\label{sec:intro}

A fully homomorphic encryption (FHE) scheme lets anyone who holds the public key turn encryptions of the bits of $x$ into an encryption of $C(x)$, for any circuit $C$ (correctly, except with small probability, for circuits of polynomial size), and the evaluated ciphertexts are no longer than a fixed polynomial in the security parameter allows, however large $C$ is. Lattice-based FHE~\cite{Gentry09,BV11,GSW13} evaluates circuits of unbounded depth by bootstrapping, under an assumption of circular security; from the learning with errors problem (LWE) alone it gives levelled schemes, whose key generation fixes a bound on the depth (see the discussion in~\cite{Bra18}).

Canetti, Lin, Tessaro and Vaikuntanathan (CLTV) found an approach that needs no circular security~\cite{CLTV15}. An obfuscated program evaluates each gate by decrypting its operands under one key and encrypting the result under a fresh key, so no key ever encrypts itself. In their words, this gives ``the first construction of full-fledged FHE that does not rely on encryption with circular security''~\cite{CLTV15}. Their theorem assumes sub-exponentially secure indistinguishability obfuscation, a sub-exponentially secure one-way function, and a perfectly rerandomizable encryption scheme that is $\mu$-indistinguishable for any inverse super-polynomial $\mu$~\cite[Theorem~3.1]{CLTV15}. With obfuscation from bilinear maps, LPN over large fields and a pseudorandom generator in $\mathsf{NC}^0$, this gives FHE with no lattice assumption~\cite[Corollary~2]{JLS22} (see also~\cite{RVV24}). Dujmovic, Hsieh, Jain and Quach obtain FHE without circular security from polynomially secure obfuscation, function secret sharing, time-lock puzzles and DDH~\cite[Corollary~7.2]{DHJQ26}.

\emph{Learning parity with noise} (LPN) asks to distinguish $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ from $(\mathbf{A},\mathbf{u})$, where $\mathbf{A}$ is a uniform $m\times n$ matrix over $\F$, $\mathbf{s}$ and $\mathbf{u}$ are uniform, and $\mathbf{e}$ has independent entries equal to $1$ with probability $p$, the noise rate. Lower noise makes LPN easier. At noise rate $O((\log n)^2/n)$ it falls to attacks in quasi-polynomial time~\cite{DJ24}, and public-key encryption from LPN is known only at low noise, with sparse matrices, or from sub-exponential hardness (as summarized in~\cite[p.~11]{CGHKV25}). To our knowledge, homomorphic encryption from LPN without obfuscation has so far had bounded depth, or has needed a circular assumption~\cite{XPCW26}.
\begin{itemize}
\item Corrigan-Gibbs, Henzinger, Kalai and Vaikuntanathan give secret-key somewhat homomorphic encryption from sparse LPN and a linearly homomorphic scheme~\cite{CGHKV25}, and two recent works make it public-key~\cite{JLT26,AMV26}.
\item In recent work, Jain and Lu give levelled FHE from search sparse LPN~\cite[Theorem~1.1]{JL26}.
\end{itemize}
Whether such schemes can be bootstrapped to FHE is asked in~\cite[\S5]{CGHKV25} and~\cite[p.~10]{JLT26}. Brakerski showed that a secure scheme that evaluates the majority function homomorphically, in a strong sense that he defines, cannot have weakly learnable decryption, even with decryption error close to $1/2$, and that this rules out majority homomorphism for known LPN-based schemes~\cite[Definition~2.2, Theorem~3.4, Corollary~3.5 and \S1.1]{Brakerski13}; Section~\ref{sec:ov-barrier} explains how our schemes stand with respect to this barrier.

Every construction of indistinguishability obfuscation from well-founded assumptions that we know of uses bilinear maps~\cite{JLS21,JLS22,RVV24,ABCM25,GRV26iO}. A public note, \emph{Obfuscation from LPN Alone}~\cite{Note22}, claims indistinguishability obfuscation from LPN alone:
\begin{itemize}
\item a polynomial-time obfuscator if LPN at noise rate $n^{-\delta}$ is sub-exponentially hard, for some $\delta\in(0,1)$~\cite[Theorem~1.1]{Note22};
\item a quasi-polynomial-time obfuscator at constant noise~\cite[Theorem~1.2(a)]{Note22}.
\end{itemize}
Like the three other notes of the same release that our results use, it names Claude, an AI model, as its author, and it has not been refereed. We take its statements as hypotheses, quoted at a fixed version in Section~\ref{sec:prelim}, and each of our results from LPN is conditional on them. We ask what LPN gives for FHE if those statements hold. Theorems~\ref{thm:A} and~\ref{thm:B} are also stated from an obfuscator of a stated strength (Theorems~\ref{thm:M} and~\ref{thm:I}), with no reference to the note.

\subsection{Our results}\label{sec:results}

\paragraph{Conventions.} Adversaries are non-uniform families of circuits of polynomial size. For a noise rate $p=p(n)$, a number of samples $m(n)$, a size bound $S(n)$ and a gap $\varepsilon(n)$, the statement $\LPNt{p}{m}{S}{\varepsilon}$ says that for all sufficiently large $n$, every circuit of size at most $S(n)$ distinguishes $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ from $(\mathbf{A},\mathbf{u})$, with $\mathbf{A}\in\F^{m(n)\times n}$, with advantage at most $\varepsilon(n)$. Part~III uses the dimensions $n=2^{2z}$ and considers classical tests and quantum tests with classical advice as specified in Assumption~\ref{ass:q-lpn}.

By \emph{FHE} we mean a scheme with the following properties (Section~\ref{sec:prelim}):
\begin{itemize}
\item it is public-key, and key generation takes only the security parameter $\lambda$, with no bound on the depth;
\item for every family of circuits of polynomial size with polynomially many inputs, with gates of fan-in two over a fixed complete basis, decryption after evaluation is correct except with negligible probability;
\item it is compact: one polynomial in $\lambda$ bounds the length of every evaluated ciphertext;
\item it is IND-CPA secure;
\item its proof of security uses no circular-security assumption.
\end{itemize}

In our words, the note's Theorem~1.1~\cite{Note22}, with the guarantees of its obfuscator as conclusion~(d) of the note's Definition~7.1 states them, says the following. For every $\delta\in(0,1)$ there is a constant $C$ such that, if LPN with $n^C$ samples at noise rate $n^{-\delta}$ is sub-exponentially hard, then there is a polynomial-time obfuscator for all circuits. For all large $\lambda$, on circuits with $\lambda$ inputs and at most $\lambda$ gates and outputs, adversaries of size $2^\lambda$ have advantage at most $2^{-\lambda}$ against it, and for all but a fraction $2^{-\lambda}$ of its coins it is correct on every circuit and input. We call this statement \Hyp{hyp:O1}. Its form at constant noise~\cite[Theorem~1.2(a)]{Note22} is \Hyp{hyp:O2}. Its form against quantum adversaries~\cite[Theorem~7.3(b) at $q=2$, and the theorem ``Quantum adversaries'']{Note22} is \Hyp{hyp:OQ}.

\paragraph{FHE from two LPN assumptions.} Our first result uses LPN at two noise levels.

\contractFHETwo

The rate $p_n$ lies between $(\log n)^2/(2n)$ and $(\log n+1)^2/n$, and \ref{A-ii} implies polynomial hardness there. At such noise LPN is not sub-exponentially hard~\cite{DJ24}, so the two assumptions concern two different noise levels, and neither is known to imply the other.

Theorem~\ref{thm:A} is the corollary of Theorem~\ref{thm:M}, which gives FHE from three ingredients:
\begin{itemize}
\item an obfuscator that is sub-exponentially secure with correctness over the coins (Definition~\ref{def:iO});
\item a sub-exponentially secure puncturable pseudorandom function, which we build from~\ref{A-i} (Lemma~\ref{lem:ggm});
\item a trapdoor bit encryption, which we build from~\ref{A-ii} (Theorem~\ref{thm:lpn-x}).
\end{itemize}
\Hyp{hyp:O1} gives the obfuscator from~\ref{A-i} (Lemma~\ref{lem:ingredients-i}, through Lemma~\ref{lem:padding}). Assumption~\ref{A-ii} is used only for the key switch of the trapdoor encryption, and it is close to what our approach needs.
\begin{itemize}
\item Polynomial hardness alone gives one unbounded function $g$ such that every polynomial-size adversary has advantage at most $n^{-g(n)}$ for all large $n$ (Lemma~\ref{lem:R}). For general ensembles, polynomial indistinguishability gives no such $g$ that is computable (Remark~\ref{rem:no-computable-rate}).
\item Conversely (Proposition~\ref{prop:converse}), the trapdoor encryption meets the conditions of Theorem~\ref{thm:M} for some number of levels $L$ that is super-polynomial, at most $2^\lambda$ and computable in polynomial time, exactly when there is one $\rho$, computable in polynomial time with $\rho(n)\to\infty$, such that at the one sample count the scheme uses every polynomial-size adversary has advantage at most $n^{-\rho(n)}$ for all large $n$.
\item When the depth is fixed at key generation, \ref{A-ii} can be replaced by polynomial hardness at noise $O((\log n)^2/n)$ (Corollary~\ref{rem:levelled}).
\end{itemize}

\contractLevelled

\paragraph{FHE from one LPN statement.} Our second result needs one LPN statement, at noise rate $n^{-\delta}$ or at constant noise. The forms we can use are listed in Table~\ref{tab:forms}.

\contractFHEOne

\contractFormsTable

Theorem~\ref{thm:B} is the corollary of Theorem~\ref{thm:I} in Section~\ref{sec:fam-thm-i}. That theorem gives FHE from three ingredients:
\begin{itemize}
\item an obfuscator with exponential security (Definition~\ref{def:iOplus}), whose time bound meets a condition that every polynomial bound meets;
\item a pseudorandom generator with exponential security;
\item a \emph{hidden lossy map} (Definition~\ref{def:hlm}), in one of two regimes of errors, fine or coarse (Definitions~\ref{def:hlm-fine} and~\ref{def:hlm-coarse}).
\end{itemize}
By Theorems~\ref{thm:F1} and~\ref{thm:F2}, each form of Table~\ref{tab:forms} gives the generator, and together with an obfuscator of the strength that these theorems state, it gives the map. Theorem~\ref{thm:I} itself does not mention LPN. Unlike Theorem~\ref{thm:A}, Theorem~\ref{thm:B} needs no bound at a computable rate of decay: each form has an explicit gap (row~4's size bound involves a computable function), and the gap, with that function in row~4, fixes a computable number of levels.

\paragraph{Trapdoor claw-free functions and quantum FHE.} Our last two results use one LPN statement at noise rate $n^{-1/2}$ (Assumption~\ref{ass:q-lpn}). Let $n=2^{2z}$ and $H=\sqrt n/\log n$. Fix a constant $\alpha>0$ and an integer $b$ with $b-1>24/(\alpha\ln 2)$ and $2b\ge C_*$, where $C_*$ is a sample exponent that suffices for the rate theorem of~\cite{Note22} (its Theorem~7.3(b) at $q=2$), with the chosen gates and kind of advice. The assumption is that $\LPNt{n^{-1/2}}{n^b}{2^{\alpha H}}{2^{-\alpha H}}$ holds as $z\to\infty$. We use it against classical circuits, and against quantum tests: quantum circuits on classical inputs with gates from a fixed finite set containing NOT, CNOT, Toffoli, Hadamard and $T$, with classical advice.

A \emph{dual-mode trapdoor claw-free family} (Definition~\ref{def:tcf}) is a family of keys, each describing two injective functions (branches) that a trapdoor inverts on their images. In one mode the two branches have the same image, and in the other their images are disjoint. Public keys of the two modes are computationally indistinguishable. In the common-image mode every output has one preimage under each branch, and no efficient adversary finds such a pair (a claw): a claw can be checked, and keys of the other mode have none.

\contractTCF

\contractQFHE
We claim neither circuit privacy nor verifiability. Section~\ref{sec:q-modes} proves mode hiding for Theorem~\ref{thm:Q-fhe}, and Section~\ref{sec:tcf} for Theorem~\ref{thm:Q-tcf}.

\paragraph{Comparison.} Table~\ref{tab:compare} compares each result with the strongest earlier results of the same kind that we know of.
To our knowledge, no earlier FHE scheme avoids bilinear maps, lattices and circular security together. Theorem~\ref{thm:A} instantiates the obfuscation approach of CLTV from LPN alone, given the note's statements. Theorem~\ref{thm:B} follows the same approach, with hidden lossy maps in place of encryption.

Gupte and Vaikuntanathan remark that their results extend to unlevelled quantum FHE using post-quantum obfuscation~\cite[p.~4]{GV24}. Theorem~\ref{thm:Q-fhe} gives such a scheme, from LPN, the statements of~\cite{Note22} and the lemma of~\cite{Note132} as stated (Section~\ref{sec:q-imports}), with exact evaluation.

Alamati, Malavolta and Rahimi describe their candidate trapdoor claw-free family from group actions as the first not based on lattice problems, and the first with deterministic evaluation from a plausible post-quantum assumption~\cite{AMR22}. Theorem~\ref{thm:Q-tcf} gives a deterministic family with a dual mode, conditional on the notes~\cite{Note22,Note132}.

\begin{table}[tbp]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}p{3.1cm}p{6.6cm}p{5.4cm}@{}}
\toprule
Result & Assumptions & Scheme\\
\midrule
\multicolumn{3}{@{}l}{\emph{Classical FHE with no depth bound at key generation}}\\
\cite{Gentry09,BV11,GSW13} & lattice assumptions (LWE in~\cite{BV11,GSW13}) and circular security & levelled from LWE alone\\
\cite[Thm.~3.1]{CLTV15} & sub-exp.\ iO and one-way functions; perfectly rerandomizable encryption, $\mu$-indistinguishable for an inverse super-polynomial $\mu$ & no circular security\\
\cite[Cor.~2]{JLS22}, \cite{RVV24} & sub-exp.\ LPN over large fields, DLIN, and a PRG in $\mathsf{NC}^0$ or sparse LPN & through CLTV; no lattices\\
\cite[Cor.~19]{ACH20} & slightly super-polynomial iO; extremely lossy functions (exponential DDH) & polynomial iO only in a sketch (Cor.~20)\\
\cite[Cor.~7.2]{DHJQ26} & polynomial iO, function secret sharing, time-lock puzzles, DDH & \\
Theorem~\ref{thm:A} & sub-exp.\ LPN at noise $n^{-\delta}$; LPN at noise $\approx(\log n)^2/n$ with a computable rate; \Hyp{hyp:O1} & \\
Theorem~\ref{thm:B} & one LPN statement at noise $n^{-\delta}$ or $2^{-16}$ (Table~\ref{tab:forms}); \Hyp{hyp:O1} or~\ref{hyp:O2} & \\
\midrule
\multicolumn{3}{@{}l}{\emph{Levelled or bounded-degree homomorphic encryption from LPN, without obfuscation}}\\
\cite[Cor.~5.5]{JL26} & search sparse LPN (three nonzero entries per row) & levelled; evaluation key grows with the depth\\
\cite[Thm.~1]{GRV26HE} & sub-exp.\ DCR and dense LPN over small prime fields & levelled, one-hop\\
\cite[Informal Thm.~3]{XPCW26} & sub-exp.\ low-noise LPN; product Reed--Muller LPN (new) & levelled, one-hop\\
\cite{CGHKV25,JLT26,AMV26} & LPN (sparse or dense) with linearly homomorphic encryption & bounded degree\\
\midrule
\multicolumn{3}{@{}l}{\emph{Levelled homomorphic encryption from LPN and obfuscation}}\\
Corollary~\ref{rem:levelled} & as Theorem~\ref{thm:A}, with polynomial hardness at noise $O((\log n)^2/n)$ in place of the computable rate & levelled; public and secret keys independent of the depth; polynomial-size circuits only\\
\midrule
\multicolumn{3}{@{}l}{\emph{Quantum FHE with classical keys}}\\
\cite[Thm.~1.1]{Mah18a}, \cite{Bra18} & LWE & levelled; unbounded depth with circular security\\
\cite[Thm.~2]{GV24} & dual-mode trapdoor functions; levelled FHE with $\mathsf{NC}^1$ decryption & levelled\\
\cite[Cor.~15.10]{GRV26HE} & group-action assumptions & levelled (bounded $T$-depth)\\
Theorem~\ref{thm:Q-fhe} & LPN at noise $n^{-1/2}$ against quantum tests with classical advice (Assumption~\ref{ass:q-lpn}); \Hyp{hyp:OQ} and~\ref{hyp:N132} & no depth bound; exact evaluation\\
\midrule
\multicolumn{3}{@{}l}{\emph{Trapdoor claw-free functions}}\\
\cite{BCMVV18}, \cite[Defs.~4.1--4.3]{Mah18b}, \cite[Def.~2.15]{Bar24} & LWE & dual-mode; randomized (noisy) evaluation; adaptive hardcore bit\\
\cite{AMR22} & a hidden-shift assumption on group actions & deterministic candidate; almost two-to-one; no dual mode; full adaptive bit conjectured\\
Theorem~\ref{thm:Q-tcf} & Assumption~\ref{ass:q-lpn}; \Hyp{hyp:OQ} and~\ref{hyp:N132} & deterministic; dual-mode; no adaptive hardcore bit claimed\\
\bottomrule
\end{tabular}
\caption{Each result of this paper, with the strongest earlier results of the same kind that we know of. ``Sub-exp.'' means sub-exponentially secure. Our results are conditional on statements of public, unrefereed notes (the hypotheses named in the table).}\label{tab:compare}
\end{table}

\paragraph{Costs.} Our results are statements of existence, and their costs are galactic. Every scheme evaluates an obfuscator of~\cite{Note22}. The note gives running times of degree above $2^{2^{2^{42000}}}$ for the polynomial-time obfuscator of its Theorem~1.1~\cite[Section~6]{Note22}, and its Theorem~1.2(a) gives a quasi-polynomial bound at constant noise.
 The base encryption of Theorem~\ref{thm:A} has public keys of $\Theta(\lambda^{1026}/\log\lambda)$ bits. Remark~\ref{rem:galactic} collects the numbers for Theorem~\ref{thm:A}.

\paragraph{Formal verification.} The results of this paper are formalized in Lean~4, in the project that accompanies it (\url{https://github.com/a-gupte/fhe-lpn-lean}, commit \texttt{a32239b}). Every labelled result is stated there except six remarks that explain scope or motivation, and every stated result is proved; Theorem~\ref{thm:N128} is the Lean proof of \Hyp{hyp:N128}. The project also contains the Lean proofs that accompany~\cite{Note22} and~\cite{Note132}, and it proves from them the statements that we take as \Hyp{hyp:O1}, \ref{hyp:O2}, \ref{hyp:OQ} and~\ref{hyp:N132}. So in Lean, Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:Q-tcf} and~\ref{thm:Q-fhe} and Corollary~\ref{rem:levelled} assume only the LPN statements of this paper.

Each formalized definition and result carries a badge after its heading, as Theorem~\ref{thm:A} does. The badge links to the Lean statement and, for a result, to its Lean proof, at the commit above. A plain badge means that the Lean states the item as the paper does, up to notation and the conventions that the project's file \texttt{CORRESPONDENCE.md} records, or states more. A badge marked ``partial'' means that the Lean states part of the result, or a weaker form of it. The main theorems have a second badge, for their restatement in \texttt{Unconditional.lean} with the notes' results proved; the badge of each hypothesis taken from the notes links to the Lean proof of that statement. \texttt{CORRESPONDENCE.md} names the Lean statement of each result and every difference between the two.

Seventeen results are partial in Lean. Lemmas~\ref{lem:hlm-perm}, \ref{lem:hlm-sort}, \ref{lem:hlm-batch}, \ref{lem:hlm-three}, \ref{lem:hlm-tree}, \ref{lem:hlm-path}, \ref{lem:hlm-general} and~\ref{lem:hlm-int-one} assume certificates of wiring and fit for the circuits they compare, beyond the conditions stated here; the circuits of our construction supply them. Lemma~\ref{lem:hlm-2e-unsorted} asks for one tail offset for the whole law of the counts, where the paper allows an offset that depends on the sampled counts. Lemmas~\ref{lem:hlm-logfact} and~\ref{lem:hlm-split} state their accuracy and running time but not the count of $O(B_0^3)$ arithmetic operations, and the trace of arithmetic in Lemma~\ref{lem:hlm-logfact} is not tied to the operations executed. Lemma~\ref{lem:tcf-mix} asks that an implementation of a mixture read its tape in the canonical order: the selector bits, then the tapes of the two components. Lemma~\ref{lem:Q} charges more than $\poly(\lambda)$ for batches of more than polynomial size. Proposition~\ref{prop:levelled} bounds the running time of $\Eval$ by a polynomial in $\lambda+L+k+|C|$, which may grow with $L$. Remark~\ref{rem:galactic} does not state the quoted degree, since the obfuscator of \Hyp{hyp:O1} is given only as polynomial-time. Remark~\ref{rem:rate-adds} states the passage by added noise only at rates $p^\circ$ with $p^\circ\le p_n$ for all large $n$. Remark~\ref{rem:I-host} assumes that preparation eventually succeeds, which the paper derives. Lemma~\ref{lem:q-one-output} is stated in a stronger form, and the last check of its statement could not confirm every clause against the paper.

\subsection{Our approach}\label{sec:approach}

All our schemes have the shape of CLTV's bootstrapping. One obfuscated program serves as the gate program at every level. In Part~II the evaluation key also contains the public key, which includes an obfuscation for the root. On input a level number $i$, it acts as the gate program of level~$i$: it decrypts its operands under the key of level $i-1$ and outputs the result under the key of level $i$. In Parts~I and~III the root is sampled independently and the other base keys are derived from the level by a pseudorandom function. Part~II derives its map keys from the level. Part~III derives gadget-key randomness from both the level and the ciphertext address. Except in the levelled scheme of Corollary~\ref{rem:levelled}, the scheme computes the number of levels $L$, which is super-polynomial, so no depth bound is fixed at key generation. Security is proved by a hybrid argument over the levels, from the top down. Each step of the hybrid must cost less than $1/L$, and the costs of obfuscation and of the pseudorandom functions can be made that small by complexity leveraging. The main difficulty is the step that changes what the gate program of one level outputs, and the three parts resolve it differently.

\emph{Part~I: a key switch at a computable rate.} CLTV's step changes the gate program of a level to encrypt under a trap key, whose ciphertexts hide the plaintext statistically. This needs two properties of the encryption. Honest and trap public keys must be indistinguishable with gap a negligible fraction of $1/L$. The hiding must be statistical, with an error that stays negligible after multiplication by $2^{2\ellct}L$, where $\ellct$ is the ciphertext length. Our encryption of a bit $\mu$ is $(\mathbf{A}\mathbf{r},\mathbf{B}\mathbf{r}+\mu\one)$, where $\mathbf{B}=\mathbf{S}\mathbf{A}+\mathbf{E}$ for an honest key, $\mathbf{B}$ is uniform for a trap key, and $\mathbf{r}$ is a selector with one nonzero entry in each block of columns. Decryption takes a majority of noisy parities. In this construction our proof of hiding uses a selector of weight about $n/\log n$, and decryption then needs a noise rate of at most about $(\log n)^2/n$. At that rate LPN falls to attacks in quasi-polynomial time~\cite{DJ24}, so it has no sub-exponential security, and complexity leveraging is not available to make the key gap smaller than $1/L$. A computable rate $\rho$ solves this: the scheme sets $L=\lambda^{\lfloor\rho(\lambda)/2\rfloor}$, which is super-polynomial and computable, and $L$ times the key gap is at most $\lambda^{1-\rho(\lambda)/2}$.

\emph{Part~II: few valid inputs, by lossiness.} We know of no trapdoor encryption with these properties from a single LPN statement at noise $n^{-\delta}$, so Part~II drops encryption. A payload of level $i\ge1$ is a label $y$ together with a bit masked by a pseudorandom function of $(i,y)$, whose key is hardwired in the obfuscated programs and kept in the secret key. Labels are computed by \emph{hidden lossy maps}: obfuscated maps with an honest form that has few valid outputs and a trap form that is injective with high probability. The hiding bound is negligible in the fine regime. Row~4 has an inverse-polynomial bound against larger tests, and the proof uses signed products to bound the gap for a layer. Lossiness at level $i-1$ leaves level $i$ with few valid inputs. On those inputs, level $i$'s maps in trap form give distinct labels with high probability. So the proof can change the gate program of level $i$ one input at a time, and obfuscation with exponential security covers each change, on programs whose size is polynomial in $\lambda$ (polylogarithmic for row~1 of Table~\ref{tab:forms}).

\emph{Part~III: a dual mode that hides a phase correction.} A $T$ gate on a qubit padded by $X^xZ^z$ leaves an $S^x$ error, with $x$ encrypted. The obfuscated program gives the evaluator a key of a dual-mode family whose mode is $x$. With it, the evaluator prepares an auxiliary qubit that removes the error, and it queries the program on its measurement outcomes. The program computes the correction with the key's trapdoor and returns only an encryption of the updated pad. To hide the mode, the proof first erases the corrections at a level and then switches the modes one short address at a time. Mode hiding itself comes from the LPN statement, through a selector adapted from Part~I's.

Section~\ref{sec:overview} explains these ideas in more detail.

\subsection{Related work}\label{sec:related}

\paragraph{FHE through obfuscation.} The approach is CLTV's~\cite{CLTV15}. They give a levelled scheme~\cite[Prop.~3.2, Thm.~3.1]{CLTV15} and a full scheme with a super-polynomial number of levels~\cite[\S3.4]{CLTV15}. Part~I follows their construction and proves the hybrid comparisons it uses with the conventions of Sections~\ref{sec:which} and~\ref{sec:ov-cltv}. Jain, Lin and Sahai~\cite{JLS22} and Ragavan, Vafa and Vaikuntanathan~\cite{RVV24} instantiate CLTV with obfuscation from bilinear maps.

Three works avoid the super-polynomial loss of the hybrid over levels in other ways.
\begin{itemize}
\item Bitansky and Solomon bootstrap through functional encryption~\cite{BS23}.
\item Dujmovic, Hsieh, Jain and Quach use polynomially secure obfuscation with time-lock puzzles~\cite{DHJQ26}.
\item Agrikola, Couteau and Hofheinz use extremely lossy functions~\cite{ACH20}. Their full scheme from polynomially secure obfuscation is a sketch (their Corollary~20). The scheme they prove in full uses slightly super-polynomially secure obfuscation (their Corollary~19).
\end{itemize}
Part~I does not avoid this loss. Like CLTV, it covers the loss with sub-exponentially secure obfuscation and pseudorandom functions, and the computable rate lets the key switch cover it as well. Part~II is closest in shape to Agrikola, Couteau and Hofheinz: obfuscation, together with a map whose lossy mode is hidden. In their work, the exponential hardness is in the lossy function (exponential DDH), and its small image can be enumerated in public. In ours, the obfuscation has exponential security, and a secret predicate recognizes the small set of valid labels.

\paragraph{Homomorphic encryption from LPN and codes.}
\begin{itemize}
\item Bogdanov and Lee proposed a levelled scheme from codes~\cite{BL11}, which Gauthier, Otmani and Tillich attack~\cite{GOT12}.
\item Corrigan-Gibbs et al.\ give secret-key somewhat homomorphic encryption of bounded degree from sparse LPN and a linearly homomorphic scheme~\cite{CGHKV25}. Recent works by Jain, Lin and Tang~\cite{JLT26} and by Agrawal, Mu and Vasudevan~\cite{AMV26} give public-key versions, the latter also from dense low-noise LPN with XOR-homomorphic encryption.
\item In recent work, Jain and Lu give levelled FHE from search sparse LPN, with decryption by a majority of parities~\cite{JL26}.
\item In recent work, Xiang, Pu, Cui and Wu give a levelled one-hop scheme from low-noise LPN and a new product Reed--Muller assumption, and a multi-hop scheme under a further circular assumption~\cite{XPCW26}.
\item Gupte, Ragavan and Vaikuntanathan give levelled encryption from DCR and LPN over small prime fields, and FHE under a circular variant~\cite{GRV26HE}.
\end{itemize}
None of these uses obfuscation.

\paragraph{The encryption of Part~I.} Ciphertexts have the format of Alekhnovich's scheme~\cite{Alekhnovich03}, as in~\cite[\S6.1]{XPCW26}. The selector with one nonzero entry per block is that of Dao and Jain~\cite[Definition~3.2]{DJ24}, who credit earlier works for it. Their lossy trapdoor function from dense-sparse LPN switches between modes in the same way~\cite[Theorem~6.1]{DJ24}. Honest and trap keys are compared row by row, as in Applebaum, Cash, Peikert and Sahai~\cite[Lemma~8]{ACPS09}. The trap mode hides by the leftover hash lemma~\cite[Lemma~2.3]{PW08}. Brakerski, Lombardi, Segev and Vaikuntanathan build batch encryption from LPN at noise $\Omega((\log n)^2/n)$, the regime of our assumption~\ref{A-ii}~\cite{BLSV18}. Bellare shows that for a countable family of functions, being negligible one by one is equivalent to having one common negligible bound~\cite[Theorem~3.2]{Bel02}. Lemma~\ref{lem:R} is the analogue for the LPN advantage, and our assumption~\ref{A-ii} asks for a common bound $n^{-\rho(n)}$ with $\rho$ computable.

\paragraph{Lossy primitives and statistical zero knowledge.} Lossy trapdoor functions are due to Peikert and Waters~\cite{PW08}. Dao and Jain build lossy cryptography from dense-sparse LPN. They note that lossy primitives can be based only on assumptions that an algorithm in $\mathsf{BPP}^{\mathsf{SZK}}$ breaks, and that LPN at noise $O((\log n)^2/n)$ is such an assumption~\cite{DJ24}. Compact homomorphic encryption implies lossy encryption~\cite{HLOV11} and needs a hard problem in $\mathsf{SZK}$ (see~\cite[p.~11]{CGHKV25}). Parts~II and~III build lossy maps and dual-mode families from dense LPN through obfuscation. Section~\ref{sec:ov-III} states what our proofs imply here.

\paragraph{Quantum FHE.} Broadbent and Jeffery use Pauli pads with Clifford updates; in their scheme a $T$ gate leaves an $S$ error~\cite[eq.~(5)]{BJ15}. Dulek, Schaffner and Speelman correct it exactly with gadgets~\cite{DSS16}. Mahadev gave a levelled scheme with classical keys from LWE, in her words the first, by an encrypted CNOT through claw states~\cite{Mah18a}. Brakerski gave one from LWE with polynomial modulus, correct up to a small trace distance~\cite{Bra18}. In both, unbounded depth needs circular security. Gupte and Vaikuntanathan give a generic levelled construction from a dual-mode trapdoor family and FHE with decryption in $\mathsf{NC}^1$~\cite[Theorem~2]{GV24}, and Bartusek and Khurana a second one through oblivious state preparation~\cite[Corollary~6.30]{BK24}. Gupte, Ragavan and Vaikuntanathan give levelled quantum homomorphic encryption from group actions, and note that an unlevelled scheme would need a new circular assumption there~\cite[Corollary~15.10 and p.~119]{GRV26HE}.

Our gadget follows the dual-mode preparation of~\cite{GV24,BK24}. Because the correction is computed inside the obfuscated program, we do not need decryption in $\mathsf{NC}^1$. Further schemes use quantum codes, with a constant number of non-Clifford gates~\cite{OTF15}, or a circular variant of lattice isomorphism~\cite{BMM25}; one is publicly verifiable relative to a classical oracle~\cite{BGMS25}.

\paragraph{Trapdoor claw-free functions.} Mahadev's definitions~\cite[Definitions~4.1--4.3]{Mah18b} and the adaptive hardcore bit of Brakerski et al.~\cite{BCMVV18} come from LWE. Bartusek's thesis states the dual-mode version with an adaptive hardcore bit, also from LWE~\cite[Definition~2.15]{Bar24}. Alamati, Malavolta and Rahimi give a deterministic candidate from group actions~\cite{AMR22}. It is almost two-to-one, has no lossy mode, and proves only a direct-product form of the adaptive bit; the full form is their Conjecture~3.4. Kahanamoku-Meyer et al.\ avoid the adaptive hardcore bit in a proof of quantumness~\cite{KMCVY21}. Shmueli and Zhandry obfuscate permutations from sub-exponentially secure obfuscation and one-way functions, and give a proof of quantumness from obfuscation~\cite{SZ25}. Our permutations follow theirs, through~\cite{Note128}.

\paragraph{Perfect correctness.} Part~III needs an obfuscator that is correct on every random tape. Bitansky and Vaikuntanathan obtain one by derandomization, under a worst-case hardness assumption for non-deterministic circuits~\cite{BV17}. Asharov, Ephraim, Komargodski and Pass obtain one from LWE~\cite{AEKP19}. We take a majority over obfuscations, with coins from a table given by a lemma of~\cite{Note132} (Lemma~\ref{lem:q-perfect}).

\subsection{Organization}\label{sec:organization}

Section~\ref{sec:overview} gives the technical overview, and Section~\ref{sec:prelim} the definitions, the LPN template and the hypotheses quoted from the notes. The three parts can be read independently after Section~\ref{sec:prelim} (Figure~\ref{fig:deps}).
\begin{itemize}
\item \emph{Part~I} (Sections~\ref{sec:lpn-x} to~\ref{sec:main}) builds the trapdoor bit encryption (Section~\ref{sec:lpn-x}), assembles the bootstrapping construction (Section~\ref{sec:thmM}), and proves Theorem~\ref{thm:A} and Corollary~\ref{rem:levelled} (Section~\ref{sec:main}).
\item \emph{Part~II} (Sections~\ref{sec:fam-primitive} to~\ref{sec:fam-corollary}) defines hidden lossy maps (Section~\ref{sec:fam-primitive}), proves the compiler, Theorem~\ref{thm:I} (Section~\ref{sec:fam-thm-i}), builds the map from each form of Table~\ref{tab:forms} (Sections~\ref{sec:fam-f1} and~\ref{sec:fam-f2}), and proves Theorem~\ref{thm:B} (Section~\ref{sec:fam-corollary}).
\item \emph{Part~III} (Sections~\ref{sec:tcf} to~\ref{sec:qfhe}) proves Theorem~\ref{thm:Q-tcf} (Section~\ref{sec:tcf}) and Theorem~\ref{thm:Q-fhe} (Section~\ref{sec:qfhe}), with the mode hiding of the latter in Section~\ref{sec:q-modes}.
\end{itemize}

For a first pass through the paper, we suggest Section~\ref{sec:overview}, then Part~I, which is the closest to CLTV and the shortest. The proof of Theorem~\ref{thm:I} (Section~\ref{sec:fam-thm-i}) can be read without the LPN parts of Part~II. A reader interested only in the quantum results can read Section~\ref{sec:qfhe} and Proposition~\ref{prop:q-compiler} first, and take mode hiding (Proposition~\ref{prop:q-modes}) as given.

\begin{figure}[tbp]
\centering\small
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={draw,rounded corners,inner sep=3pt,align=center}]
\node (ov) at (0,3) {\S\ref{sec:overview} Overview};
\node (pre) at (0,2) {\S\ref{sec:prelim} Preliminaries};
\node (a1) at (-5.2,1) {\S\ref{sec:lpn-x} Trapdoor encryption};
\node (a2) at (-5.2,0) {\S\ref{sec:thmM} Bootstrapping};
\node (a3) at (-5.2,-1) {\S\ref{sec:main} Theorem~\ref{thm:A}};
\node (b1) at (0,1) {\S\ref{sec:fam-primitive} Hidden lossy maps};
\node (b2) at (-1.4,0) {\S\ref{sec:fam-thm-i} Compiler};
\node (b3) at (1.4,0) {\S\S\ref{sec:fam-f1}--\ref{sec:fam-f2} Maps};
\node (b4) at (0,-1) {\S\ref{sec:fam-corollary} Theorem~\ref{thm:B}};
\node (q2) at (5.8,1) {\S\ref{sec:q-modes} Mode hiding};
\node (q1) at (4.3,0) {\S\ref{sec:tcf} Theorem~\ref{thm:Q-tcf}};
\node (q3) at (7.3,0) {\S\ref{sec:qfhe} Theorem~\ref{thm:Q-fhe}};
\draw[->] (ov) -- (pre);
\draw[->] (pre) -- (a1); \draw[->] (a1) -- (a2); \draw[->] (a2) -- (a3);
\draw[->] (pre) -- (b1); \draw[->] (b1) -- (b2); \draw[->] (b1) -- (b3);
\draw[->] (b2) -- (b4); \draw[->] (b3) -- (b4);
\draw[->] (pre) -- (q2); \draw[->] (pre) -- (q1); \draw[->] (q2) -- (q3);
\end{tikzpicture}
\caption{Dependencies between sections. All three parts use the punctured-tree lemma (Lemma~\ref{lem:trees}). Section~\ref{sec:qfhe} also follows the order of the hybrid argument of Section~\ref{sec:thmM}.}\label{fig:deps}
\end{figure}

\subsection{Acknowledgements}
The contributors thank Vinod Vaikuntanathan for helpful discussions.
The contributors' access to ChatGPT (Pro subscription and API tokens) was supported by
RESI, the UK AISI alignment project, and the Simons Institute for the Theory of Computing;
and to Claude (Ultra subscription and API tokens) by RESI. Seyoon Ragavan's Claude
subscription was also supported by Jane Street. Aparna Gupte was supported by NSF CNS-2534400.

\section{Technical overview}\label{sec:overview}

All three parts of the paper face one difficulty. Section~\ref{sec:ov-shape} describes it. It arises in the security proof of CLTV's bootstrapping construction: a hybrid argument over super-polynomially many levels, in which one step per level must cost less than one over the number of levels. Section~\ref{sec:ov-I} shows how Part~I meets it with a key switch at a computable rate, Section~\ref{sec:ov-II} how Part~II avoids the key switch by lossiness, and Section~\ref{sec:ov-III} how Part~III uses a dual-mode family to hide a quantum phase correction. Section~\ref{sec:ov-barrier} explains how the schemes stand with respect to Brakerski's barrier. Section~\ref{sec:ov-proofs} says what the paper proves and what it takes from elsewhere.

\subsection{The common shape: bootstrapping over many levels}\label{sec:ov-shape}

We recall the construction of CLTV~\cite[\S3.4]{CLTV15} in the form we use (Construction~\ref{con:fhe}). It starts from a trapdoor bit encryption $\Pi$. Besides its key generation $\KeyGen$, encryption $\Enc$ and decryption $\Dec$, $\Pi$ has a second key generation $\tKeyGen$, which outputs \emph{trap} public keys. Under a trap key, ciphertexts hide the plaintext statistically.

Level~$0$ has a fresh key pair $(pk_0,sk_0)$ of $\Pi$, and level $i$ has the key pair $(pk_i,sk_i)=\KeyGen(\PRF(K,i))$ for $1\le i\le L$, where $K$ is a key of a puncturable pseudorandom function. The secret key of the FHE scheme is $(sk_0,K)$. The \emph{gate program} of level $i$, on two ciphertexts of level $i-1$, decrypts both under $sk_{i-1}$ and computes the NAND of the two bits. It then encrypts the result under $pk_i$, with coins from another pseudorandom function. The evaluation key is one obfuscated \emph{master program}. On input $i$, it outputs an obfuscation of the gate program of level $i$. A ciphertext includes its level, and a layered circuit is evaluated one layer per level. The scheme computes $L=L(\lambda)$ itself, and $L$ is super-polynomial. So every polynomial-size circuit has depth below $L$ for large $\lambda$, and key generation needs no depth bound.

Security is proved by a hybrid argument over the levels, from level $L$ down to level~$1$. At level $i$:
\begin{itemize}
\item the public key $pk_i$ is replaced by a trap key;
\item the gate program of level $i$ is replaced by one that encrypts $0$ under that trap key, which hides what was encrypted;
\item once this is done, $sk_{i-1}$ is no longer used above level $i-1$, and the argument moves down a level.
\end{itemize}
Each step costs the gaps of the obfuscator, of the pseudorandom functions and of $\Pi$. There are about $L$ steps, so each must cost less than $1/L$ by more than a negligible factor. The obfuscator and the pseudorandom functions are sub-exponentially secure, and we instantiate them at a larger security parameter so that their gaps are at most $2^{-2\lambda}$ (complexity leveraging). The two gaps of $\Pi$ are different:
\begin{itemize}
\item the \emph{key gap}, between honest and trap public keys;
\item the \emph{hiding error} under trap keys.
\end{itemize}
They must satisfy
\begin{equation}\label{eq:ov-need}
 L\cdot(\text{key gap})\ \text{negligible},\qquad 2^{2\ellct}L\cdot(\text{hiding error})\ \text{negligible},
\end{equation}
where $\ellct$ is the ciphertext length of $\Pi$ (Definition~\ref{def:X}). The factor $2^{2\ellct}$ comes from CLTV's step through an inner obfuscator for probabilistic programs~\cite[Claim~3.4.1]{CLTV15}. In Part~I's explicit bound (Theorem~\ref{thm:security}), the key gap of $\Pi$ has coefficient $2L+4$. Apart from the statistical hiding error, it is the only term that the obfuscator and the pseudorandom functions do not account for.

Parts~II and~III keep this shape, one obfuscated program over super-polynomially many levels with keys derived from pseudorandom functions, and change what the gate program outputs.

\subsection{Part I: a key switch at a computable rate}\label{sec:ov-I}

\paragraph{The trapdoor encryption.} Our $\Pi$ (Construction~\ref{con:lpn}) has a public key $(\mathbf{A},\mathbf{B})$, where $\mathbf{A}\in\F^{n\times m}$ is uniform. An honest key has $\mathbf{B}=\mathbf{S}\mathbf{A}+\mathbf{E}$, with $\mathbf{S}$ uniform and $\mathbf{E}$ of noise rate $p$. A trap key has $\mathbf{B}$ uniform. The $m$ columns form $t$ blocks of $2^b$ columns. A string $z$ of $tb$ bits selects one column in each block, and $\mathbf{r}(z)\in\F^m$ is the indicator of the selected columns. To encrypt a bit $\mu$, choose $z$ at random and output
\[
 \Enc(\mu;z)=\bigl(\mathbf{A}\mathbf{r}(z),\ \mathbf{B}\mathbf{r}(z)+\mu\one\bigr)\in\F^{2n}.
\]
Decryption of $(\mathbf{u},\mathbf{w})$ outputs $1$ when $\mathbf{w}+\mathbf{S}\mathbf{u}=\mathbf{E}\mathbf{r}(z)+\mu\one$ has weight more than $n/2$. The format is Alekhnovich's~\cite{Alekhnovich03}, and the selector is that of Dao and Jain~\cite[Definition~3.2]{DJ24}. Three properties hold (Section~\ref{sec:lpn-x}):
\begin{itemize}
\item \emph{Correctness.} Each coordinate of $\mathbf{E}\mathbf{r}(z)$ is a parity of $t$ noise bits, so it is biased towards $0$ when $pt\le\lceil\log n\rceil/32$, as in our parameters (Lemma~\ref{lem:lpn-correct}). Then the majority decodes correctly, except with probability $\exp(-\sqrt n/2)$.
\item \emph{Key gap.} Comparing the keys row by row~\cite[Lemma~8]{ACPS09} bounds the key gap by $n$ times the advantage against LPN with $m$ samples.
\item \emph{Hiding.} Under a trap key, the leftover hash lemma~\cite[Lemma~2.3]{PW08} gives hiding error $2^{-14n}$ even given the key, because $z$ has $tb\approx 32n$ bits of entropy and $\ellct=2n$.
\end{itemize}

\paragraph{The obstacle.} The hiding requirement in~\eqref{eq:ov-need} needs $tb$ to be a large multiple of $n$, since $2\ellct=4n$. With $b=O(\log n)$, which keeps $m$ polynomial, this means $t$ of order $n/\log n$. Correctness then needs $pt=O(\log n)$, so $p=O((\log n)^2/n)$. At that noise rate LPN falls to attacks in quasi-polynomial time~\cite{DJ24}, so it has no sub-exponential security, and complexity leveraging is not available to make the key gap smaller than $1/L$. What polynomial hardness does give is one unbounded function $g$ such that every polynomial-size adversary has advantage at most $n^{-g(n)}$ for all large $n$ (Lemma~\ref{lem:R}). But $g$ need not be computable, and the scheme has to compute $L$.

\paragraph{The idea: a computable rate.} Assumption~\ref{A-ii} of Theorem~\ref{thm:A} asks for such a bound $n^{-\rho(n)}$ with $\rho$ computable in polynomial time. We cap $\rho$ at $\lfloor\log n\rfloor$ and set
\[
 L=\lambda^{\lfloor\rho(\lambda)/2\rfloor}.
\]
Then $L$ is computable, super-polynomial and at most $2^\lambda$. With $n=\lambda$, the key gap times $L$ is at most $\lambda^{1-\rho(\lambda)/2}$, which is negligible. The hiding term of~\eqref{eq:ov-need} is at most $2^{-14n}\cdot2^{4n}\cdot2^{n}$. So $\Pi$ meets Definition~\ref{def:X} (Theorem~\ref{thm:lpn-x}), and Theorem~\ref{thm:M} applies.

The converse also holds (Proposition~\ref{prop:converse}). The scheme meets Definition~\ref{def:X} for some number of levels $L$ that is super-polynomial, at most $2^\lambda$ and computable in polynomial time, exactly when there is one $\rho$, computable in polynomial time with $\rho(n)\to\infty$, such that at the one sample count the scheme uses every polynomial-size adversary has advantage at most $n^{-\rho(n)}$ for all large $n$. So assumption~\ref{A-ii} is close to what this approach needs.

\paragraph{The obfuscator and the pseudorandom functions.} Assumption~\ref{A-i} gives everything else.
\begin{itemize}
\item \Hyp{hyp:O1} turns it into an obfuscator. Lemma~\ref{lem:padding} shows that this obfuscator meets our Definition~\ref{def:iO}, using Definitions~12.10, 12.49 and~12.50, Lemmas~12.11(b) and~12.51(b) and Remark~12.52 of~\cite{Note18}.
\item The puncturable pseudorandom function comes from~\ref{A-i} directly:
 \begin{itemize}
 \item a generator from LPN samples, with the noise drawn at a dyadic rate from fair coins (Lemma~\ref{lem:lpn-prg});
 \item stretch extension;
 \item the tree of Goldreich, Goldwasser and Micali~\cite{GGM86}, punctured at up to two points~\cite{BW13} (Lemma~\ref{lem:ggm}).
 \end{itemize}
\end{itemize}
Assumptions~\ref{A-i} and~\ref{A-ii} concern different noise levels, so the obfuscator and the trapdoor encryption are instantiated at different noise rates.

\paragraph{Points our use of CLTV makes explicit.}\label{sec:ov-cltv} We follow CLTV's construction and the order of their hybrid comparisons. The following conventions and quantitative bounds are used in the proofs of Section~\ref{sec:corrections}.
\begin{enumerate}[label=(\alph*)]
\item \emph{Hiding given the trap key.} In the step that uses CLTV's Claim~3.4.1, the sampler's auxiliary output contains the trap public key. So we ask for hiding against adversaries that see the key (Definition~\ref{def:kv}), which our $\Pi$ has. The proof of that step in Section~\ref{sec:corr-a} uses the key.
\item \emph{A quantitative form} of CLTV's Theorem~2.5, with its losses written out (Lemma~\ref{lem:Q}).
\item \emph{Lengths.} The length in the hiding condition bounds ciphertexts only. Our public keys have $\Theta(n^{1026}/\log n)$ bits, against ciphertexts of $2n$ bits.
\item \emph{Approximate correctness.} Since $\Pi$ has a small decryption error, correctness is proved with an explicit error (Lemma~\ref{lem:correct}). Security does not depend on it.
\item[(e,f)] \emph{The two ends of the hybrid.} The root key and the top destination key get their own steps.
\item[(g)] \emph{Complements.} With one level-0 encryption per input bit, the layer-by-layer evaluation of our construction would compute only functions that are nondecreasing or nonincreasing in the inputs. So our $\Enc$ encrypts each bit together with its complement, and our evaluation converts each circuit to dual-rail form (Lemma~\ref{lem:dual-rail}).
\end{enumerate}

\paragraph{The levelled corollary.} If key generation receives the depth bound $L$, the chain needs only about $2L$ levels. Then the factor $L$ in~\eqref{eq:ov-need} is polynomial, and a negligible key gap suffices. So polynomial hardness at noise rate $O((\log n)^2/n)$ replaces assumption~\ref{A-ii} (Corollary~\ref{rem:levelled}). Correctness is proved by the same lemma, whose error bound grows with the number of gates of the circuit (Lemma~\ref{lem:correct}). So the corollary covers families of circuits of polynomial size and depth at most $L$, not every circuit of depth at most $L$. A circuit of super-polynomial width is not covered, so the corollary is narrower than a levelled scheme for every circuit of depth at most $L$.

\subsection{Part II: few valid inputs, by lossiness}\label{sec:ov-II}

\paragraph{The obstacle.} With one LPN statement at noise rate $n^{-\delta}$, we know of no trapdoor encryption that meets~\eqref{eq:ov-need}. The construction of Part~I needs low noise to decrypt, and at noise $n^{-\delta}$ no such scheme is known. So Part~II removes encryption from the gate program (Construction~\ref{con:fam-fhe}).

A payload of level $i\ge1$ is a pair $(y,\tau)$ of a \emph{label} $y$ and a masked bit $\tau=\mu\oplus B(i,y)$. Here $B$ is a puncturable pseudorandom function whose key is hardwired in the obfuscated programs and kept in the secret key. Decryption outputs $\tau\oplus B(i,y)$. The gate program of level $i$ reads two payloads of level $i-1$, unmasks their bits and computes the gate. It then computes a label $y$ for the result and outputs $(y,\beta\oplus B(i,y))$, where $\beta$ is the gate's output bit.

The proof must change the gate program of each level so that it no longer depends on the bits, and it does so one input at a time. To change the output at one input, it punctures $B$ at that input's label. This works only if no other input that matters has the same label. But the gate maps two payloads to one label, so the label map cannot be injective on all its inputs.

\paragraph{The idea: hidden lossy maps.} Labels are computed by hidden lossy maps (Definition~\ref{def:hlm}). A key generator outputs a map key and a predicate $V$, and $V$ accepts at most $2^r$ labels, on every random tape. A trap generator outputs a key whose map is injective, except with small probability. In the main, \emph{fine}, regime the two kinds of key are indistinguishable with error at most $2^{-3e}$, where the scheme has $L=2^e-1$ levels. Roughly, an input of the gate program of level $i$ is \emph{valid} if the predicates of level $i-1$ accept its two labels (Construction~\ref{con:fam-fhe} gives the exact test); on an input that is not valid, the gate program outputs the label with a pseudorandom bit.

The hybrid over levels changes the gate program of level $i$ from its real rule to a dummy rule, which outputs the label with a pseudorandom bit on every input, and so never unmasks the operands. In the fine regime this takes four steps (Section~\ref{sec:fam-thm-i}).
\begin{enumerate}
\item Puncture the key tree at level $i$ and replace its value there by uniform bits, so that the map keys of level $i$ become fresh samples (Lemma~\ref{lem:fam-step}).
\item Replace them by trap keys. This costs the hiding error.
\item The maps of level $i-1$ are still honest, hence lossy. So the valid inputs of level $i$ form a small set whose size does not depend on the maps of level $i$ (Lemma~\ref{lem:fam-valid}), and the trap maps of level $i$ give its elements distinct labels, except with small probability (Lemma~\ref{lem:fam-trials}). Now move a cutoff through all the inputs of the gate program, in order. At each valid input, puncture $B$ at its label and the coins at the input, hardwire the output, and change it to the dummy rule. Each move costs the obfuscator's gap on programs whose size is polynomial in $\lambda$ (polylogarithmic for the form of row~1), plus gaps of the pseudorandom functions (Lemma~\ref{lem:fam-M}).
\item Return to honest keys under the dummy rule, again at the cost of the hiding error (Lemma~\ref{lem:fam-expand}).
\end{enumerate}
The programs are padded to a size that is large compared with the index length $e$ and the other lengths of the construction, and the obfuscator has exponential security in that size. So the obfuscator's gaps over all the moves add up to a negligible amount, and a hiding error of $2^{-3e}$ covers the $2^e-1$ levels. Theorem~\ref{thm:I} states the result for a hidden lossy map, with no reference to LPN. In the \emph{coarse} regime, one key hides only up to an inverse-polynomial error, but against tests of super-polynomial size; this is enough if each level uses several maps, whose errors the proof bounds together, by an expansion into signed products (Section~\ref{sec:fam-thm-i-coarse}). Row~4 of Table~\ref{tab:forms} uses that regime.

\paragraph{Where LPN enters.} Each form of Table~\ref{tab:forms} gives three things (Theorems~\ref{thm:F1} and~\ref{thm:F2}):
\begin{itemize}
\item a pseudorandom generator with exponential security;
\item a short pseudorandom root for level~$0$;
\item together with the obfuscator, a hidden lossy map.
\end{itemize}
The map key is an obfuscated circuit. The honest and trap forms differ in the multiplicities of the circuit's outputs. The proof of hiding changes these multiplicities step by step, by comparisons of LPN samples with uniform ones; the steps between them permute inputs, use the obfuscator or the generator, or are statistical (Sections~\ref{sec:fam-f1} and~\ref{sec:fam-f2} and Appendix~\ref{app:hlm}). Every form has an explicit gap, so the scheme fixes $e$, and so the number of levels, by a computable formula, which in row~4 also uses the function $\rho$ of the form. That is why Theorem~\ref{thm:B} needs no bound at a computable rate of decay: row~4's size bound involves a computable function, but its gap is explicit. Some forms reach the hypothesis only through gap amplification, by grouping samples, which we prove as Lemma~\ref{lem:grouping}. The same form also gives the hypothesis of the note's theorem (\Hyp{hyp:O1} or~\ref{hyp:O2}), hence the obfuscator, so one LPN statement gives FHE (Section~\ref{sec:fam-corollary}).

\subsection{Part III: a dual mode that hides a phase correction}\label{sec:ov-III}

\paragraph{The obstacle.} A quantum message is encrypted with a \emph{Pauli pad}: each qubit is hidden by $X^xZ^z$ for uniform bits $x,z$, which are encrypted classically~\cite{BJ15}. Clifford gates update the pad bits by linear maps, which the obfuscated program evaluates on their encryptions. A $T$ gate is the hard case. Up to a global phase,
\[
 TX^xZ^z=S^xX^xZ^zT,
\]
so it leaves the phase error $S^x$~\cite[eq.~(5)]{BJ15}, and the evaluator does not know $x$. Mahadev corrects the errors of a Toffoli gate by an encrypted CNOT, built from trapdoor claw-free functions keyed by encrypted bits~\cite{Mah18a}. Gupte and Vaikuntanathan prepare correction states with a dual-mode family, together with a levelled classical FHE scheme whose decryption lies in $\mathsf{NC}^1$~\cite{GV24}. Both give levelled schemes.

\paragraph{The construction.} Our dual-mode family (Section~\ref{sec:q-keys}) has keys $k$ with trapdoors. Each key describes two injective branches $f_{k,0},f_{k,1}$. In mode~$0$ the two branches have equal images, and in mode~$1$ disjoint images, on every random tape of the key generator. Keys of the two modes are indistinguishable. The family is used at two sizes.
\begin{itemize}
\item A \emph{base key} in mode~$1$ encrypts a bit $w$ as $f_{k,w}(u)$ for uniform $u$, and its trapdoor decrypts. In mode~$0$ the two ciphertext distributions are equal, so this encryption hides perfectly. It plays the role of Part~I's $\Pi$, with hiding error zero.
\item A \emph{gadget key} $h$ of mode $x$ lets the evaluator prepare an auxiliary qubit~\cite{GV24,BK24}. It evaluates the branches in superposition, measures the output $y$, and measures the input register in the Hadamard basis, getting $d$. The remaining qubit is $Z^r\qket{+}$ with $r=d\cdot(u_0\oplus u_1)$ if $x=0$, where $u_0,u_1$ are the two preimages of $y$, and $\qket{b}$ if $x=1$, where $y$ lies in the image of branch $b$.
\end{itemize}

The evaluation key is one perfectly correct obfuscation of a program with two interfaces (Section~\ref{sec:q-program}). Level $i$ has a base key derived from a pseudorandom function of $i$. For a ciphertext $c$ of level $i-1$, let $x=D_i(c)$ be its decryption.
\begin{itemize}
\item $\qGadget(i,c)$ outputs a gadget key $h_i(c)$ of mode $x$, generated with coins $R(i,c)$.
\item To evaluate a $T$ gate, the evaluator applies $T$, uses this key to prepare the auxiliary qubit, applies a CNOT from the data qubit to the auxiliary qubit, and measures the auxiliary qubit in the $Y$ basis, getting $m$. The data qubit is then $X^xZ^{z\oplus\Delta}T$ applied to the message, up to a global phase. The bit $\Delta$ depends on $x$, $(y,d,m)$ and the gadget trapdoor (equation~\eqref{eq:q-correction}).
\item $\qStep(i,q)$, on the query $q=(c_x,c_z,y,d,m)$, recomputes the gadget trapdoor from the same coins $R(i,c_x)$ and computes $\Delta$. It outputs only an encryption of $z\oplus\Delta$ under the base key of level $i$.
\end{itemize}
The program also updates the pad bits for Clifford gates, on their encryptions. Each gate of the circuit uses a new level. The evaluator never sees $x$, $\Delta$ or the mode. Since the correction is computed inside the obfuscated program, we need no decryption in $\mathsf{NC}^1$. The scheme has $2^{\lceil\log(\lambda+2)\rceil^2}-1$ levels, more than any polynomial, so key generation takes no depth bound.

\paragraph{The obstacle in the proof, and erase-then-switch.} The proof must eventually switch each gadget key to mode~$0$, which needs a reduction that receives a gadget key without its trapdoor. But $\qGadget$ and $\qStep$ use the same coins $R(i,c)$, and $\qStep$ needs the trapdoor to compute $\Delta$. We change each level, from the top down, in four steps (Proposition~\ref{prop:q-compiler}).
\begin{enumerate}
\item Switch the base key of level $i$ to mode~$0$. Its ciphertexts then hide perfectly.
\item Erase the messages of $\qStep$ at level $i$: replace each encrypted bit by $0$, one query at a time. The bits themselves cost nothing, since the encryption is perfectly hiding; the gaps that the erasure costs are counted below.
\item Now $R(i,c)$ is used only to generate the gadget key, at the short address $c$. Switch the gadget keys to mode~$0$, one ciphertext $c$ at a time. A reduction can do this with a challenge key and no trapdoor.
\item Switch the base key back to mode~$1$.
\end{enumerate}
The erasure costs the gaps of the obfuscator and of the pseudorandom functions a constant number of times per query, and a query has $A_q$ bits. The gadget switch costs the gap of the family at the gadget size once per ciphertext, and a ciphertext is $\ellct$ bits long. We take three security levels, one for the base keys, one for the gadget keys, and a larger one for the obfuscator and the pseudorandom functions. Then the number of levels times $2^{A_q}$ times the gaps of the obfuscator and of the pseudorandom functions, and the number of levels times $2^{\ellct}$ times the gadget gap, are both negligible (Section~\ref{sec:q-sizes}).

\paragraph{Exact branches.} The two modes must be exact, with equal or disjoint images on every random tape, and evaluation must be exact. So the branches are perfectly correct obfuscations, of programs built from obfuscated permutations~\cite{Note128} in the manner of Shmueli and Zhandry~\cite{SZ25}. We obtain a perfectly correct obfuscator from that of \Hyp{hyp:OQ}, which errs on a fraction $2^{-\lambda}$ of its coins. It takes the majority of several obfuscations, with coins from a table given by a lemma of~\cite{Note132}, in the form that Section~\ref{sec:q-imports} states (Lemma~\ref{lem:q-perfect}).

\paragraph{Mode hiding from LPN.} Proposition~\ref{prop:q-modes} shows that the two modes of a key are indistinguishable, with gap $2^{-n^{\Omega(1)}}$ for quantum tests of quasi-polynomial size, from Assumption~\ref{ass:q-lpn} and the statements of Section~\ref{sec:q-imports}. The proof has five steps.
\begin{enumerate}
\item A test that tells the modes apart gives a statistic on samplers (Lemma~\ref{lem:q-test}).
\item A selector, adapted from Part~I's, turns LPN samples into samplers whose parity has a small bias, bounded below (Lemma~\ref{lem:q-selector}).
\item Small random masses are added, to smooth the distributions.
\item One LPN comparison handles many pairs of equal masses in parallel.
\item A schedule of rounds, with succinct intermediate samplers, moves from one mode to the other.
\end{enumerate}
There are superpolynomially many rounds, and the explicit gap $2^{-\alpha\sqrt n/\log n}$ of the assumption accounts for all of them. The proof uses no assumption about statistical zero knowledge.

Deciding the mode of a key is a promise problem in $\mathsf{SZK}$: it reduces to Statistical Difference~\cite{SahaiVadhan03}, since the branch images are exactly equal or exactly disjoint. This gives no $\mathsf{SZK}$ algorithm for LPN. Our reduction adds the costs of superpolynomially many comparisons, so it is not a polynomial-time oracle reduction with bounded error.

\paragraph{Trapdoor claw-free functions.} Theorem~\ref{thm:Q-tcf} uses the same kind of family with a different evaluator (Section~\ref{sec:tcf}). A key is a padded, perfectly correct obfuscation of the evaluator $F(\beta,x)=\sigma(\pi_\beta(x)\Vert 0\cdots0)$ in the common-image mode, and $F(\beta,x)=\sigma(\pi_\beta(x)\Vert\beta\Vert0\cdots0)$ in the disjoint mode. Here $\pi_0,\pi_1,\sigma$ are permutations obtained as in~\cite{Note128}. In the common-image mode, the partner of $x$ under branch $\beta$ is $x'=\pi_{1-\beta}^{-1}(\pi_\beta(x))$. Claw-freeness in the common-image mode follows from mode hiding, since a claw can be checked and keys of the disjoint mode have none. Section~\ref{sec:tcf} proves its mode hiding.

\subsection{Brakerski's barrier}\label{sec:ov-barrier}

Brakerski's Theorem~3.4 rules out $O(\log t/\epsilon^2)$-majority homomorphism at decryption error below $1/2-\epsilon$ when decryption is $(t,1/10)$-sc-learnable for polynomial $t$. For weakly learnable decryption at error $1/2-\epsilon$, Corollary~3.5 rules out $\omega(\log n/\epsilon^2)$-majority homomorphism~\cite[Theorem~3.4 and Corollary~3.5]{Brakerski13}. The result concerns the weakly learnable decryption in the LPN-based examples of that work, where an inner product with the secret key already decrypts correctly with probability $1/2+1/\mathrm{poly}$~\cite[\S1.1]{Brakerski13}. It has been read as saying that any somewhat homomorphic scheme from LPN alone must have non-linear decryption~\cite[p.~10]{JLT26}. Our Part~I builds FHE on a base scheme whose decryption is a majority of noisy parities, so we explain how our schemes stand with respect to the barrier.

Our schemes evaluate majority, and they are secure under their hypotheses. Brakerski's theorem assumes majority homomorphism in a strong sense~\cite[Definition~2.2]{Brakerski13}: for at least $99\%$ of the keys, majority evaluated on any tuple of fresh ciphertexts decrypts exactly to the majority of their decryptions. He calls this notion fairly strong, since it asks for homomorphism also on ciphertexts with decryption error and lets evaluation introduce no error under good keys~\cite[remark after Definition~2.2]{Brakerski13}. Our correctness statements bound the error over the keys and the coins (Definition~\ref{def:fhe}), and we do not derive his property from them, so we do not apply his theorem to our schemes. We explain instead why its argument does not reach them. An evaluated ciphertext of level~$i$ is decrypted by a majority of $n$ noisy parities under the key of level~$i$ in Part~I, by a pseudorandom function of the level and the label in Part~II, and with the trapdoor of the base key of level~$i$ in Part~III. None of these is a single linear function. A single parity of Part~I's decryption is linear, but our evaluation is not homomorphic with respect to it. Each gate decrypts its inputs in full and outputs a fresh encryption, made inside an obfuscated program, so a single parity of that encryption behaves, up to the gaps of the obfuscator and of the pseudorandom functions, as in a fresh ciphertext. Majority evaluation therefore does not lower the error of a single parity, which is the step Brakerski's argument needs.

\subsection{What the paper proves and what it assumes}\label{sec:ov-proofs}

Parts~I and~II use standard facts such as Hoeffding's inequality~\cite{Hoe63} and the simulation of machines by circuits. They also use the following results and arguments.
\begin{itemize}
\item \emph{Statements of public notes} are hypotheses, quoted at a fixed version in Section~\ref{sec:prelim}. These are the obfuscation theorems of~\cite{Note22} (Hypotheses~\ref{hyp:O1}, \ref{hyp:O2} and~\ref{hyp:OQ}), and Definitions~12.10, 12.49 and~12.50, Lemmas~12.11(b) and~12.51(b) and Remark~12.52 of~\cite{Note18}, which Lemmas~\ref{lem:padding} and~\ref{lem:padding-plus} use.
\item \emph{CLTV's hybrid arguments} guide Part~I. Section~\ref{sec:which} gives the conventions for the comparisons from CLTV's Lemma~3.10 and Appendix~B.2. Part~I proves the bounds it uses.
\end{itemize}
Appendix~\ref{app:N128} proves the extensions of~\cite{Note128} to quantum tests and quasi-polynomial sizes and gives the quantitative permutation bounds from the construction of Shmueli and Zhandry~\cite{SZ25} used in Part~III. Part~III uses a classical lemma of~\cite{Note132} as stated in \Hyp{hyp:N132} and proves its premise.
The generators and puncturable pseudorandom functions are built from LPN in the paper, and so is the perfectly correct obfuscator of Part~III, given those hypotheses. The punctured-tree lemma (Lemma~\ref{lem:trees}) is stated once and serves all three parts.

\ifcsname hypothesis\endcsname\else
  \theoremstyle{definition}\newtheorem{hypothesis}[theorem]{Hypothesis}\theoremstyle{plain}
\fi

\section{Preliminaries}\label{sec:prelim}

This section fixes the conventions of the paper and states what the results assume. Section~\ref{sec:conventions} fixes the model of computation and recalls the standard facts we use. Section~\ref{sec:lpn} states the template for LPN and the three assumptions of Part~I. Section~\ref{sec:target} defines the target, compact public-key FHE. Section~\ref{sec:obf} defines the obfuscator that Theorem~\ref{thm:M} assumes, quotes the theorem of~\cite{Note22} that we take as a hypothesis, and shows that the obfuscator it gives meets our definition. Section~\ref{sec:prf} defines generators and puncturable pseudorandom functions, and proves the punctured-tree lemma that all three parts use. Sections~\ref{sec:q-model} to~\ref{sec:q-imports} prepare Part~III: quantum tests, the LPN assumption and the hypotheses of Part~III, its targets, and the statements of~\cite{Note128} and~\cite{Note132} that it uses. Sections~\ref{sec:prelim-plus} to~\ref{sec:fam-grouping} prepare Part~II: the obfuscator and the generator with exponential security (Definitions~\ref{def:iOplus} and~\ref{def:prgplus}), \Hyp{hyp:O2}, the forms of Table~\ref{tab:forms}, and a lemma on grouping samples.

\subsection{Conventions}\label{sec:conventions}

\paragraph{Asymptotics.} The security parameter is $\lambda$. The symbols $O$, $\Omega$ and $o$ refer to $\lambda\to\infty$, or to $n\to\infty$ in statements about LPN in dimension $n$, and a bound that uses them holds for all sufficiently large values. A statement holds \emph{for all large $n$} if it holds for every $n$ above a threshold, which may depend on everything fixed before $n$. A function $f$ is \emph{negligible} if, for every $c>0$, $f(\lambda)\le\lambda^{-c}$ for all large $\lambda$. Logarithms are to base $2$, and $\ln$ is the natural logarithm. $U_k$ is uniform on $\{0,1\}^k$, and $\U$ is a uniform string of the length the context requires.

\paragraph{Circuits and size.} We fix a complete basis of gates of fan-in at most two. Any such basis will do, for instance the basis of all gates of fan-in at most two; another one changes sizes by at most a constant factor. A circuit is a list of gates from this basis. Its input bits and the constants $0$ and $1$ are wires, each gate reads earlier wires, and the outputs are read from a list of wires. The \emph{size} $|C|$ of a circuit $C$ is its number of gates. In the whole paper ``size'' has this meaning, except where we name the \emph{total size}: the number of inputs plus the number of gates plus the number of outputs. We use total size only for circuits given to an obfuscator (Section~\ref{sec:obf}). A circuit of total size at most $v$ has at most $v$ inputs, at most $v$ gates and at most $v$ outputs.

\paragraph{The security parameter.} Every algorithm of a scheme in this paper, such as key generation, encryption, evaluation, decryption, puncturing and the evaluation of a pseudorandom function, receives the security parameter in unary in addition to the inputs we write, and we leave it out of the notation. So an algorithm can compute every quantity that the paper defines from the security parameter, such as a chain length or the length of a level tag, even where its other inputs have the same distribution at two values of the parameter.

\paragraph{Lengths.} A circuit has fixed input and output arities. For an interface that permits several lengths, we may index the circuits by the lengths of their inputs. When one circuit must handle several lengths, we use fixed slots with length fields and zero padding up to the public bounds of that application. The same convention applies to variable-length outputs. Bounds for a circuit using this encoding include the work to read or write the slots and lengths.

\paragraph{Adversaries.} An \emph{adversary} is a non-uniform family $A=(A_\lambda)_{\lambda}$ of circuits whose size is at most a polynomial in $\lambda$. Its circuits may contain fixed strings (advice) as constants, which cost no gates. The \emph{advantage} of $A$ in distinguishing random variables $Y_0$ and $Y_1$ is the absolute value
\[
 \bigl|\Pr[A(Y_0)=1]-\Pr[A(Y_1)=1]\bigr|.
\]
An adversary that also reads random bits is no stronger. Its advantage is the absolute value of an average, over the random bits, of signed differences, so fixing the random bits to a value with the largest absolute difference gives a circuit of the same size with at least the same advantage.

\paragraph{Statistical distance.} The statistical distance of two random variables on a finite set is $\SD(Y_0,Y_1)=\frac12\sum_y|\Pr[Y_0=y]-\Pr[Y_1=y]|$. We use two standard facts.
\begin{itemize}
\item \emph{Data processing.} For every function $f$, and every random variable $R$ independent of $Y_0$ and of $Y_1$, $\SD(f(Y_0,R),f(Y_1,R))\le\SD(Y_0,Y_1)$. In particular every distinguisher, of any size, has advantage at most $\SD(Y_0,Y_1)$.
\item \emph{Joint distance.} If $T$ is a random variable and, for $b\in\{0,1\}$, $Y_b$ is distributed as $Y_b^{t}$ given $T=t$, then $\SD((T,Y_0),(T,Y_1))=\mathbb{E}_{t\leftarrow T}\,\SD(Y_0^{t},Y_1^{t})$.
\end{itemize}

\paragraph{Fixing auxiliary data by advice.} Many reductions use values that are independent of the challenge they embed, such as keys, indices or coins. The advantage of such a reduction is the absolute value of an average, over these values, of signed differences. So for each $\lambda$ we may fix values with the largest absolute difference and hardwire them. The result is again an adversary, of no larger size, and its advantage is at least that of the reduction. In particular, suppose that a sum of $N$ terms is bounded term by term by the advantages of reductions indexed by $j\in[N]$, that each index is a string of $\poly(\lambda)$ bits, and that one polynomial bounds the sizes of all these reductions. Then the sum is at most $N$ times the advantage of the single adversary that uses, at each $\lambda$, an index with the largest advantage.

\subsection{Learning parity with noise}\label{sec:lpn}

The LPN assumptions use the following template. Part~III specifies its dimension subsequence and test classes in Assumption~\ref{ass:q-lpn}.

\begin{definition}[The LPN template]\label{def:lpn}\leanref{def:lpn}
Let $p=p(n)$ be a noise rate, in $(0,1/2)$ for all large $n$, and let $m(n)$ (a number of samples), $S(n)$ (a size bound) and $\varepsilon(n)\in[0,1]$ (a gap) be functions of the dimension $n$. Let $\mathbf{A}\in\F^{m(n)\times n}$ and $\mathbf{s}\in\F^n$ be uniform, let $\mathbf{e}\leftarrow\Ber_p^{m(n)}$ have independent entries, each equal to $1$ with probability $p$, and let $\mathbf{u}\in\F^{m(n)}$ be uniform, all independent. The statement $\LPNt{p}{m}{S}{\varepsilon}$ says that for all sufficiently large $n$, every circuit of size at most $S(n)$ distinguishes $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ from $(\mathbf{A},\mathbf{u})$ with advantage at most $\varepsilon(n)$.
\end{definition}

A number of samples or a size that is not an integer, such as $T$ below, is rounded down. Part~I uses three instances of the template. The first gives the obfuscator and the pseudorandom functions, the second gives the levelled remark, and the third gives the trapdoor encryption.

\begin{assumption}[Sub-exponential LPN at inverse-polynomial noise]\label{ass:inv}\leanref{ass:inv}
There are constants $\delta\in(0,1/2)$ and $c\in(0,1)$ such that $\LPNt{n^{-\delta}}{T}{T}{1/T}$ holds with $T=2^{n^c}$.
\end{assumption}

For comparison, at noise rate $p$ information-set decoding takes time $2^{\Theta(pn)}$ (see the summary in~\cite[p.~6]{JLT26}), which is $2^{\Theta(n^{1-\delta})}$ at $p=n^{-\delta}$.

\begin{assumption}[Polynomial hardness of LPN at noise $O((\log n)^2/n)$]\label{ass:log2}\leanref{ass:log2}
There is a noise rate $p(n)=O((\log n)^2/n)$ such that for all polynomials $m$ and $S$, $\LPNt{p}{m}{S}{\varepsilon}$ holds for some negligible $\varepsilon$.
\end{assumption}

Here $\varepsilon$ may depend on $m$ and $S$. The trapdoor encryption of Section~\ref{sec:lpn-x} uses one specified rate: for $n\ge2$,
\begin{equation}\label{eq:rate}
 p_n=\frac{\lceil\log n\rceil^2}{2^{\lceil\log n\rceil}}.
\end{equation}
Since $n\le2^{\lceil\log n\rceil}<2n$ and $\log n\le\lceil\log n\rceil<\log n+1$, we have
\[
 \frac{(\log n)^2}{2n}<p_n<\frac{(\log n+1)^2}{n}\qquad\text{for all }n\ge2 .
\]
The rate $p_n$ is below $1/2$ exactly when $\lceil\log n\rceil\ge7$, that is, for $n\ge65$. So it is a noise rate in the sense of Definition~\ref{def:lpn}, which concerns only large $n$.

\begin{assumption}[LPN with a computable rate]\label{ass:rate}\leanref{ass:rate}
There is a nondecreasing unbounded function $\rho\colon\N\to\N$, computable in time polynomial in $n$, such that $\LPNt{p_n}{m}{S}{n^{-\rho(n)}}$ holds for all polynomials $m$ and $S$, where $p_n$ is the rate~\eqref{eq:rate}.
\end{assumption}

Since $\rho$ is nondecreasing and unbounded, $n^{-\rho(n)}$ is negligible, and $p_n=O((\log n)^2/n)$. So Assumption~\ref{ass:rate} implies Assumption~\ref{ass:log2} at the rate $p=p_n$. The two assumptions concern different rates in general: Assumption~\ref{ass:log2} is about some rate $p=O((\log n)^2/n)$, which need not be $p_n$, while Assumption~\ref{ass:rate} is a statement at the specified rate $p_n$, with one bound $n^{-\rho(n)}$ for all polynomials $m$ and $S$. Section~\ref{sec:why-T1} explains what the computable rate adds to polynomial hardness. We may and do assume
\begin{equation}\label{eq:rho-cap}
 \rho(n)\le\lfloor\log n\rfloor\qquad\text{for all }n\ge1,
\end{equation}
since replacing $\rho$ by $n\mapsto\min\{\rho(n),\lfloor\log n\rfloor\}$ for $n\ge1$, and $\rho(0)$ by $0$, keeps it nondecreasing, unbounded and computable in polynomial time, and only weakens the bound $n^{-\rho(n)}$.

\subsection{The target: fully homomorphic encryption}\label{sec:target}

The target is the usual compact public-key FHE (see~\cite{BV11}), with no depth bound at key generation.

\begin{definition}[Fully homomorphic encryption]\label{def:fhe}\leanref{def:fhe}
A \emph{fully homomorphic encryption scheme} consists of four uniform probabilistic algorithms.
\begin{itemize}
\item $\KeyGen(1^\lambda)$ outputs a public key $pk$, an evaluation key $evk$ and a secret key $sk$. It takes only $\lambda$, and no bound on the depth.
\item $\Enc(pk,\mu)$ outputs a ciphertext of a bit $\mu$.
\item $\Eval(evk,C,c_1,\dots,c_k)$ outputs a ciphertext, for a circuit $C$ over the fixed basis with $k$ inputs and one output.
\item $\Dec(sk,c)$ outputs a bit.
\end{itemize}
$\KeyGen$, $\Enc$ and $\Dec$ run in time polynomial in $\lambda$, and $\Eval$ in time polynomial in $\lambda$ and in the numbers of inputs and gates of $C$. The scheme has the following properties.
\begin{itemize}
\item \emph{Correctness.} For every family $(C_\lambda)$ of circuits of polynomial size, with polynomially many inputs, and all inputs $\mu_1,\dots,\mu_k$ of $C_\lambda$, the probability that
\[
 \Dec\bigl(sk,\Eval(evk,C_\lambda,\Enc(pk,\mu_1),\dots,\Enc(pk,\mu_k))\bigr)\ne C_\lambda(\mu_1,\dots,\mu_k)
\]
is negligible. Here $(pk,evk,sk)\leftarrow\KeyGen(1^\lambda)$, and the probability is over the coins of all the algorithms.
\item \emph{Compactness.} One polynomial in $\lambda$ bounds the length of every output of $\Eval$, for every circuit.
\item \emph{IND-CPA security.} For every adversary $A$, with $(pk,evk,sk)\leftarrow\KeyGen(1^\lambda)$, the advantage of $A$ in distinguishing $(pk,evk,\Enc(pk,0))$ from $(pk,evk,\Enc(pk,1))$ is negligible.
\end{itemize}
\end{definition}

We also ask that the proof of security use no circular-security assumption: it rests on the stated assumptions alone, and it never assumes that a key stays secure when it is encrypted under itself, or under a chain of keys that leads back to it.

The depth of a circuit is at most its size, so correctness covers every polynomial depth, although key generation fixes no depth bound. Whenever we speak of a family of circuits of polynomial size to be evaluated, the family also has polynomially many inputs, as in the correctness condition. Compactness concerns the outputs of $\Eval$; fresh ciphertexts may be longer. The basis is any fixed complete basis of gates of fan-in at most two, and size and depth are measured in it. Each construction converts circuits over this basis to the form it evaluates, and states the conversion where it is defined: Part~I converts each circuit to dual-rail form (Lemma~\ref{lem:dual-rail}), and Part~II layers circuits with projection gates (Section~\ref{sec:fam-thm-i}).

\subsection{Obfuscation}\label{sec:obf}

Theorem~\ref{thm:M} assumes an obfuscator that is correct over its coins and sub-exponentially secure (Definition~\ref{def:iO}). The note \emph{Obfuscation from LPN Alone}~\cite{Note22} enters the paper's proofs only here, in Part~II through \Hyp{hyp:O2} (Section~\ref{sec:prelim-plus}), and in Part~III through \Hyp{hyp:OQ} (Section~\ref{sec:q-assumption}). \Hyp{hyp:O1} states the note's Theorem~1.1, and Lemma~\ref{lem:padding} shows that the obfuscator it gives meets Definition~\ref{def:iO}. In Part~I, only the proofs of Theorem~\ref{thm:A} and of Corollary~\ref{rem:levelled} use these two statements; Theorem~\ref{thm:M} does not mention the note.

\begin{definition}[Obfuscation with correctness over the coins]\label{def:iO}\leanref{def:iO}
An \emph{obfuscator} is a uniform probabilistic polynomial-time algorithm $\iO$ that, on input $1^v$ and a circuit $C$ of total size at most $v$, outputs a circuit $\iO(1^v,C;r)$ with as many inputs and outputs as $C$; here $r$ denotes its coins. It is \emph{sub-exponentially secure with correctness over the coins} if there is a constant $c>0$ with the following two properties.
\begin{itemize}
\item \emph{Correctness over the coins.} For all large $v$ and every circuit $C$ of total size at most $v$,
\[
 \Pr_r\bigl[\exists x:\ \iO(1^v,C;r)(x)\ne C(x)\bigr]\le2^{-v}.
\]
\item \emph{Security.} For every adversary $A$ (a non-uniform family of circuits of size polynomial in $v$) and all large $v$, the following holds. Let $C_0$ and $C_1$ be circuits of the same total size at most $v$, with the same numbers of inputs and the same numbers of outputs, such that $C_0(x)=C_1(x)$ for every input $x$. Then
\[
 \bigl|\Pr[A(\iO(1^v,C_0))=1]-\Pr[A(\iO(1^v,C_1))=1]\bigr|\le2^{-v^c}.
\]
\end{itemize}
\end{definition}

\begin{remark}[On Definition~\ref{def:iO}]\label{rem:iO}\leanref{rem:iO}
\leavevmode
\begin{itemize}
\item \emph{Correctness.} The error event covers all inputs at once. So, except with probability $2^{-v}$ over the coins, the obfuscated circuit answers every query as $C$ does, including queries chosen adaptively. Perfect correctness is not guaranteed.
\item \emph{CLTV's definition.} CLTV's obfuscation for circuits~\cite[Definitions~2.1 and~2.8]{CLTV15} asks for computational correctness and, against distinguishers of polynomial size, for a negligible gap on the pairs of circuits that a class of samplers draws; they call the obfuscator \emph{sub-exponentially indistinguishable} if the gap is at most $2^{-\lambda^\epsilon}$ for a constant $\epsilon>0$~\cite[Section~2.1]{CLTV15}. We read the negligible function in their correctness clause as a common upper bound on the gap. Under this convention, Definition~\ref{def:iO} gives correctness for deterministic circuits: with the same adversary coins in both experiments, the answers, and hence the adaptive queries, agree whenever the obfuscation is correct on all inputs. The gap is thus at most $2^{-v}$ for every circuit and auxiliary string for all large $v$. A bound of $1$ covers the other parameters. It implies their security in the sub-exponentially indistinguishable form, with $v$ as the parameter, for samplers whose pairs always have equal total size, equal numbers of inputs and outputs, and equal values on every input (by the next item). These are the only pairs we obfuscate against each other.
\item \emph{Auxiliary input.} Let $(C_0,C_1,z)$ be drawn from a distribution that is independent of the obfuscator's coins, under which $C_0$ and $C_1$ always have equal total size at most $v$, equal numbers of inputs and outputs, and equal values on every input, and $z$ is a string of length polynomial in $v$. Then every adversary distinguishes $(C_0,C_1,z,\iO(1^v,C_0))$ from $(C_0,C_1,z,\iO(1^v,C_1))$ with advantage at most $2^{-v^c}$, for all large $v$. Indeed, the difference of the acceptance probabilities is an average, over the triple, of signed differences. Fixing for each $v$ a triple with the largest absolute difference as advice (Section~\ref{sec:conventions}) gives an adversary for Definition~\ref{def:iO} with at least that advantage.
\end{itemize}
\end{remark}

\paragraph{The hypothesis.} We quote the note at the version listed in the bibliography~\cite{Note22}.

\begin{hypothesis}[Theorem~1.1 of~\cite{Note22}]\label{hyp:O1}\leanref{hyp:O1}
The following statement, Theorem~1.1 of \emph{Obfuscation from LPN Alone}, holds: ``For every $\delta\in(0,1)$ there is a constant $C$ with the following property. If LPN with $D^C$ samples is subexponentially hard at the noise rate $D^{-\delta}$, then there is a polynomial-time indistinguishability obfuscator for all circuits. On circuits of size $\lambda$, it resists adversaries of size $2^\lambda$, and its output computes the right function except with probability $2^{-\lambda}$.''
Here, as in Section~1 of the note, an LPN sample is a pair $(a,\langle a,\sigma\rangle+e)$, where the secret $\sigma\in\F^D$ is uniform and chosen once, $a\in\F^D$ is uniform, and the bit $e$ is $1$ with probability equal to the noise rate; and ``LPN is said to be \emph{subexponentially hard} if there is an $\varepsilon>0$ such that, for all large $D$, circuits of size $2^{D^\varepsilon}$ distinguish the samples from uniform strings with advantage at most $2^{-D^\varepsilon}$.'' The obfuscator is that of the note's subexponential conclusion~(d)~\cite[Definition~7.1, and the proof of Theorems~1.1 and~1.2]{Note22}, for $(\lambda,\lambda)$: ``A polynomial-time obfuscator in the plain model that, for all large $\lambda$, is $2^\lambda$-secure and, for all but a fraction $2^{-\lambda}$ of its coins, is correct on all descriptions and inputs.''
\end{hypothesis}

We omit the theorem's last sentence, which concerns quantum adversaries. In the notation of Definition~\ref{def:lpn}, the hypothesis of the note's theorem amounts to this: $\LPNt{n^{-\delta}}{n^C}{2^{n^\varepsilon}}{2^{-n^\varepsilon}}$ holds for some $\varepsilon>0$. Indeed, the note's samples are the bits of $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ in another order, and the note's circuits, whose gates compute any function of two wires, and ours have sizes within a constant factor of each other, which a smaller $\varepsilon$ absorbs.

\paragraph{Reading conclusion (d).} As its Section~7 says, the note adopts the conventions of note~18 of the same release~\cite{Note18}. We read conclusion~(d) through note~18's definitions.
\begin{itemize}
\item \emph{Descriptions}~\cite[Definition~12.10]{Note18}. For $W=l+s+m$, every string in $\mathrm{Desc}(l,s,m)=\F^{4W^2}$ describes a map $[g]\colon\F^l\to\F^m$. For $l\ge1$, every map $\F^l\to\F^m$ that a circuit with at most $s$ gates computes has a description~\cite[Lemma~12.11(b)]{Note18}. In note~18 a gate computes any function of two earlier wires, constants are wires, and the size of a circuit is its number of gates; this is the sense of ``size'' in the quotation.
\item \emph{Obfuscators}~\cite[Definition~12.49]{Note18}. An obfuscator for $(l,s)$ is a pair of maps $\mathrm{Obf}(g;\varrho)$ and $\mathrm{Eval}(T,x)$, for $g\in\mathrm{Desc}(l,s,s)$ and $x\in\F^l$. A coin string $\varrho$ is \emph{correct} if $\mathrm{Eval}(\mathrm{Obf}(g;\varrho),\cdot)=[g]$ for every $g$. The obfuscator is \emph{$2^\lambda$-secure} if, whenever $[g]=[g']$, circuits of size $2^\lambda$ distinguish $\mathrm{Obf}(g;\varrho)$ from $\mathrm{Obf}(g';\varrho)$, for uniform $\varrho$, with advantage at most $2^{-\lambda}$.
\item \emph{Polynomial time}~\cite[Definition~12.50]{Note18}. One deterministic multitape Turing machine computes each map in time polynomial in $\lambda$, with the coins as part of the input. So $\mathrm{Obf}$ is a uniform algorithm whose coins are a uniform bit string of polynomial length, and $\mathrm{Eval}$ is a deterministic uniform algorithm.
\end{itemize}
So conclusion~(d) gives a pair $(\mathrm{Obf},\mathrm{Eval})$, for $(\lambda,\lambda)$ and running in polynomial time, such that for all large $\lambda$ it is $2^\lambda$-secure and all but a fraction $2^{-\lambda}$ of its coin strings are correct. Lemma~\ref{lem:padding} uses the note only through this reading.

\paragraph{From the note's obfuscator to Definition~\ref{def:iO}.} The note's obfuscator takes descriptions in $\mathrm{Desc}(\lambda,\lambda,\lambda)$, of maps with exactly $\lambda$ inputs and $\lambda$ outputs, and its outputs are strings for $\mathrm{Eval}$. Definition~\ref{def:iO} takes and gives circuits of other shapes. The next lemma translates one into the other. The translation needs total size: a circuit of total size at most $v$ has at most $v$ inputs, gates and outputs, so it fits the shape $(v,v,v)$ after padding.

\begin{lemma}[Padding]\label{lem:padding}\leanref{lem:padding}
Let $(\mathrm{Obf},\mathrm{Eval})$ be a pair with the properties of conclusion~(d) of~\cite{Note22}, as read above. Let $\iO(1^0,C;r)$ be the empty circuit, the only circuit of total size $0$. For $v\ge1$ and a circuit $C$ of total size at most $v$, with $l$ inputs and $m$ outputs, let $\iO(1^v,C;r)$ be computed as follows.
\begin{enumerate}
\item Let $f_C\colon\F^v\to\F^v$ be $f_C(x)=(C(x_1,\dots,x_l),0^{v-m})$, and let $g_C\in\mathrm{Desc}(v,v,v)$ be its description given by~\cite[Lemma~12.11(b)]{Note18}.
\item Let $\hat g=\mathrm{Obf}(g_C;r)$, with the security parameter $\lambda=v$.
\item Output the circuit $\hat C$ that, on $x\in\F^l$, computes $\mathrm{Eval}(\hat g,(x,0^{v-l}))$ and outputs its first $m$ bits, written with a number of gates that depends only on $v$ (see the proof).
\end{enumerate}
Then $\iO$ is an obfuscator that is sub-exponentially secure with correctness over the coins, with $c=1$ (Definition~\ref{def:iO}). Moreover, the outputs of $\iO(1^v,\cdot)$ on circuits with $l$ inputs and $m$ outputs are written as strings of one length $\omega(v,l,m)$, which depends only on $(v,l,m)$.
\end{lemma}

\begin{proof}
\emph{The algorithm.} The map $f_C$ ignores its last $v-l$ inputs and is computed by the $t\le v$ gates of $C$, whose gates are gates in note~18's sense; its constant outputs take no gates. Since $v\ge1$, \cite[Lemma~12.11(b)]{Note18} gives $g_C$, and by~\cite[Remark~12.52]{Note18} it is computed from the gate list of $C$ in time polynomial in $v$. The obfuscation $\hat g$ is computed in time polynomial in $v$, and it lies in a space of strings of one length. Let $T_{\mathrm{Ev}}(v)$ be a polynomial that bounds the running time of the machine for $\mathrm{Eval}$ on inputs $(1^v,(\hat g,x'))$ with $x'\in\F^v$, and that is at least the length of $(1^v,\hat g)$ plus $v+1$. By~\cite[Lemma~12.51(b)]{Note18}, a circuit with at most $c_0T_{\mathrm{Ev}}(v)^2$ gates computes $x'\mapsto\mathrm{Eval}(\hat g,x')$, where $c_0$ depends only on that machine, and it is written in time polynomial in $v$. Fixing the last $v-l$ inputs to $0$ and keeping the first $m$ outputs costs no gates. We rewrite each gate over our basis, which multiplies the number of gates by at most a constant $c_1$, and pad with unused gates to exactly $c_1c_0T_{\mathrm{Ev}}(v)^2$ gates~\cite[Remark~12.52]{Note18}. So $\iO$ is uniform and runs in time polynomial in $v$, its coins are those of $\mathrm{Obf}$, and $\hat C$ has $l$ inputs, $m$ outputs and a number of gates that depends only on $v$. This gives the length $\omega(v,l,m)$. Write $\hat C=\Theta_{v,l,m}(\hat g)$; the map $\Theta_{v,l,m}$ is deterministic and depends only on $(v,l,m)$.

\emph{Correctness.} For all large $v$, all coin strings $r$ but a fraction $2^{-v}$ are correct. For such $r$ and every $x\in\F^l$, $\hat C(x)$ is the first $m$ bits of $[g_C](x,0^{v-l})=f_C(x,0^{v-l})$, which is $C(x)$. So $\Pr_r[\exists x:\hat C(x)\ne C(x)]\le2^{-v}$.

\emph{Security.} Let $C_0$ and $C_1$ be as in the security clause of Definition~\ref{def:iO}, with $l$ inputs and $m$ outputs each. Since they agree on every input, $f_{C_0}=f_{C_1}$ as maps $\F^v\to\F^v$, so $g_{C_0}$ and $g_{C_1}$ describe the same map. The output is $\Theta_{v,l,m}(\mathrm{Obf}(g_{C_b};r))$ for $b=0,1$, with one map $\Theta_{v,l,m}$. That map is computed by a deterministic algorithm in time polynomial in $v$, so by~\cite[Lemma~12.51(b)]{Note18} it is computed by a circuit of size polynomial in $v$. Let $A$ be an adversary. Then $A\circ\Theta_{v,l,m}$ is a circuit, in note~18's sense, of size $|A_v|+\poly(v)$, which is at most $2^v$ for large $v$, and it has the same advantage as $A$. Since the obfuscator is $2^v$-secure at $\lambda=v$, this advantage is at most $2^{-v}=2^{-v^1}$ for all large $v$.
\end{proof}

\Hyp{hyp:O1} and Assumption~\ref{ass:inv} give a pair $(\mathrm{Obf},\mathrm{Eval})$ as in Lemma~\ref{lem:padding} (Section~\ref{sec:proof-A}).

\subsection{Generators and puncturable pseudorandom functions}\label{sec:prf}

The three parts use pseudorandom functions punctured at some inputs. Theorem~\ref{thm:M} punctures at one or two points, Part~II at many points, and Part~III also needs security against quantum tests. We state the definitions for a class of tests, give the construction of Goldreich, Goldwasser and Micali~\cite{GGM86} with puncturing as in~\cite{BW13,BGI14,KPTZ13} once (Construction~\ref{con:ggm}), and prove one lemma with explicit losses for all three uses (Lemma~\ref{lem:trees}). Section~\ref{sec:prf-lpn} builds the generator from Assumption~\ref{ass:inv} and derives Part~I's puncturable pseudorandom function from it (Lemmas~\ref{lem:prf-from-prg} and~\ref{lem:ggm}).

\paragraph{Tests.} A \emph{test} $D$ reads a classical string $y$ and outputs $1$ with some probability $\Pr[D(y)=1]$. Its advantage on random strings $Y_0$ and $Y_1$ is $|\Pr[D(Y_0)=1]-\Pr[D(Y_1)=1]|$. A class $\mathcal{T}$ of tests comes with a size $|D|$ for each test $D\in\mathcal{T}$. We say that $\mathcal{T}$ is \emph{closed under putting a classical circuit in front} if there is a constant $c_{\mathcal{T}}\ge1$ with the following property. For every test $D\in\mathcal{T}$ on $\omega$-bit inputs and every classical circuit $C$ with $\sigma$ gates and $\omega$ output bits, some test $D'\in\mathcal{T}$ of size at most $|D|+c_{\mathcal{T}}(\sigma+\omega)$ satisfies $\Pr[D'(x)=1]=\Pr[D(C(x))=1]$ for every input $x$ of $C$. Classical circuits form such a class with $c_{\mathcal{T}}=1$: take $D'=D\circ C$. Quantum tests with classical advice (Part~III) form another, because a quantum circuit can first compute $C(x)$ into fresh qubits that start at $0$, using a constant number of NOT, CNOT and Toffoli gates and fresh qubits for each gate and each output bit of $C$, and then run $D$ on the qubits that hold $C(x)$, which accepts with probability $\Pr[D(C(x))=1]$ because the other qubits are left in a computational basis state that $D$ does not touch.

\begin{definition}[Length-doubling generator]\label{def:prg}\leanref{def:prg}
A \emph{length-doubling generator} on seeds of length $u$ is a map $g\colon\{0,1\}^u\to\{0,1\}^{2u}$. We write $g=(g_0,g_1)$ for its two halves of $u$ bits, and $s_g$ for the number of gates of a classical circuit that computes it. Let $\mathcal{T}$ be a class of tests, $t\ge0$ and $\varepsilon\ge0$. The generator $g$ is \emph{$(t,\varepsilon)$-secure against $\mathcal{T}$} if every test in $\mathcal{T}$ of size at most $t$ distinguishes $g(U_u)$ from $U_{2u}$ with advantage at most $\varepsilon$. Against classical circuits we say \emph{$(t,\varepsilon)$-secure}.
\end{definition}

\begin{definition}[Puncturable pseudorandom function]\label{def:pprf}\leanref{def:pprf}
Let $\ell_{\mathrm{in}}(u)$ and $\ell_{\mathrm{out}}(u)$ be polynomials. A \emph{puncturable pseudorandom function} with input length $\ell_{\mathrm{in}}$ and output length $\ell_{\mathrm{out}}$ is a triple $(\Key,\Puncture,\PRF)$ of uniform algorithms that run in time polynomial in $u$, with the following syntax.
\begin{itemize}
\item $\Key(1^u)$ outputs a random key $K$, and $\PRF(K,\cdot)\colon\{0,1\}^{\ell_{\mathrm{in}}}\to\{0,1\}^{\ell_{\mathrm{out}}}$ is deterministic.
\item $\Puncture(K,S)$, for a set $S\subseteq\{0,1\}^{\ell_{\mathrm{in}}}$ of one or two inputs, outputs a \emph{punctured key} $K_S$. Evaluation off $S$ is exact: $\PRF(K_S,x)=\PRF(K,x)$ for every $x\notin S$.
\end{itemize}
It is \emph{sub-exponentially secure} if there is a constant $c>0$ such that, for every adversary $A$ (a non-uniform family of circuits of size polynomial in $u$), every polynomial $q$ and all large $u$, the following hold, with $K\leftarrow\Key(1^u)$.
\begin{itemize}
\item \emph{Punctured pseudorandomness.} For every set $S$ of one or two inputs, the advantage of $A$ in distinguishing $(K_S,(\PRF(K,x))_{x\in S})$ from $(K_S,\U)$ is at most $2^{-u^c}$. Here $\U$ is uniform on $\{0,1\}^{|S|\ell_{\mathrm{out}}}$ and independent of $K$, and the values are listed in lexicographic order of $x$; so the values at the points of $S$ are pseudorandom jointly.
\item \emph{Pseudorandomness on fixed lists.} For all distinct $x_1,\dots,x_k\in\{0,1\}^{\ell_{\mathrm{in}}}$ with $k\le q(u)$, $A$ distinguishes $(\PRF(K,x_1),\dots,\PRF(K,x_k))$ from $U_{k\ell_{\mathrm{out}}}$ with advantage at most $2^{-u^c}$.
\end{itemize}
\end{definition}

The threshold for ``large $u$'' may depend on $A$ and $q$, but not on $S$ or on the list. When we say that a sub-exponentially secure puncturable pseudorandom function exists, we mean one for all polynomial lengths $\ell_{\mathrm{in}}$ and $\ell_{\mathrm{out}}$. Puncturing at the empty set is not used.

\begin{construction}[The GGM function, punctured]\label{con:ggm}\leanref{con:ggm}
Let $g=(g_0,g_1)$ be a length-doubling generator on seeds of length $u\ge1$. Fix an input length $\ell_{\mathrm{in}}\ge0$ and an output length $\ell_{\mathrm{out}}\ge0$, and let $b\ge0$ be least with $2^bu\ge\ell_{\mathrm{out}}$.
\begin{itemize}
\item \emph{Seeds.} For a key $K\in\{0,1\}^u$, put $K_\emptyset=K$ and $K_{p\beta}=g_\beta(K_p)$ for a string $p$ and a bit $\beta$. $\Key(1^u)$ outputs a uniform $K$.
\item \emph{Evaluation.} For $x\in\{0,1\}^{\ell_{\mathrm{in}}}$, $\PRF(K,x)$ is the first $\ell_{\mathrm{out}}$ bits of the $2^b$ seeds $K_{xz}$, $z\in\{0,1\}^b$, in lexicographic order of $z$.
\item \emph{Puncturing.} Let $S\subseteq\{0,1\}^{\ell_{\mathrm{in}}}$ be non-empty. Let $T(S)$ be the set of prefixes of elements of $S$, of lengths $0$ to $\ell_{\mathrm{in}}$, and let $F(S)$ be the set of strings $p\beta\notin T(S)$ with $p\in T(S)$, $|p|<\ell_{\mathrm{in}}$ and $\beta\in\{0,1\}$. Then $\Puncture(K,S)=K_S=(S,(K_q)_{q\in F(S)})$, with $S$ in lexicographic order and the seeds ordered by the length of $q$, then lexicographically.
\item \emph{Evaluation off $S$.} For $x\notin S$, let $i$ be least with $x_1\cdots x_i\notin T(S)$. Then $1\le i\le\ell_{\mathrm{in}}$ and $x_1\cdots x_i\in F(S)$. $\PRF(K_S,x)$ applies $g$ along $x_{i+1}\cdots x_{\ell_{\mathrm{in}}}$, starting from $K_{x_1\cdots x_i}$, and then expands as in the evaluation. It equals $\PRF(K,x)$.
\end{itemize}
\end{construction}

Every $p\in T(S)$ with $|p|<\ell_{\mathrm{in}}$ has a child in $T(S)$, so at most one child in $F(S)$, and there are at most $|S|\ell_{\mathrm{in}}$ such $p$; so $|F(S)|\le|S|\ell_{\mathrm{in}}$. Since $2^b\le2\ell_{\mathrm{out}}/u+1$, if one algorithm computes $g$ in time polynomial in $u$, then $\Key$, $\Puncture$ and $\PRF$, on keys and on punctured keys, run in time polynomial in $u$, $\ell_{\mathrm{in}}$, $\ell_{\mathrm{out}}$ and $|S|$.

The next lemma states the security of Construction~\ref{con:ggm} at one seed length, with its losses, for $s\ge1$ points. Part~(b) is pseudorandomness on a fixed list of $s$ inputs, and part~(c) is pseudorandomness of the values at $s$ punctured points, jointly, given the punctured key.

\begin{lemma}[Punctured trees]\label{lem:trees}\leanref{lem:trees}
Let $\mathcal{T}$ be a class of tests closed under putting a classical circuit in front, with constant $c_{\mathcal{T}}$. Let $g$ be a length-doubling generator on seeds of length $u\ge1$, computed by a circuit with $s_g\ge1$ gates, that is $(t,\varepsilon)$-secure against $\mathcal{T}$, and use Construction~\ref{con:ggm} with lengths $\ell_{\mathrm{in}}$ and $\ell_{\mathrm{out}}$, with $K\in\{0,1\}^u$ uniform. Let $1\le s\le2^{\ell_{\mathrm{in}}}$, and put
\[
 \sigma=s\,(\ell_{\mathrm{in}}+2^b)\,(s_g+u+1).
\]
\begin{enumerate}[label=(\alph*)]
\item \emph{Exact evaluation.} For every $S$ with $|S|=s$ and every $x\notin S$, $\PRF(K_S,x)=\PRF(K,x)$.
\item \emph{Fixed lists.} For distinct $x_1,\dots,x_s\in\{0,1\}^{\ell_{\mathrm{in}}}$, every test in $\mathcal{T}$ of size at most $t-c_{\mathcal{T}}\sigma$ distinguishes $(\PRF(K,x_1),\dots,\PRF(K,x_s))$ from $U_{s\ell_{\mathrm{out}}}$ with advantage at most $s(\ell_{\mathrm{in}}+2^b-1)\,\varepsilon$.
\item \emph{Punctured keys.} For every $S$ with $|S|=s$, every test in $\mathcal{T}$ of size at most $t-c_{\mathcal{T}}\sigma$ distinguishes $(K_S,(\PRF(K,x))_{x\in S})$ from $(K_S,\U)$, where $\U$ is uniform and independent of $K$ and the values are listed in lexicographic order of $x$, with advantage at most $\bigl(2s\ell_{\mathrm{in}}+s(2^b-1)\bigr)\varepsilon$.
\end{enumerate}
When $\mathcal{T}$ is the class of classical circuits, the size bound $t-c_{\mathcal{T}}\sigma$ in~(b) and~(c) may be replaced by $t-s(\ell_{\mathrm{in}}+2^b)s_g$.
\end{lemma}

The premise $s_g\ge1$ costs nothing in the uses below. A circuit with no gates outputs only input bits, so two of the $2u$ outputs of $g$ are the same input bit; a test of constant size compares them and has advantage $1/2$. So a generator that is $(t,\varepsilon)$-secure with $\varepsilon<1/2$ and $t$ above that constant has at least one gate.

\begin{proof}
Part~(a) is shown in Construction~\ref{con:ggm}. For~(b) and~(c), let $S$ be the set of points (in~(b), the set $\{x_1,\dots,x_s\}$). Let $V$ be the set of strings $p$ with $|p|<\ell_{\mathrm{in}}$ that are prefixes of elements of $S$, together with the strings $xz$ with $x\in S$ and $|z|<b$. List $V$ by length, then lexicographically, as $q_1,\dots,q_M$. The first part of $V$ has $N\le s\ell_{\mathrm{in}}$ elements, which come first in the list, and the second has $s(2^b-1)$, so $M=N+s(2^b-1)$. If $M\ge1$ then $q_1=\emptyset$, and the parent of every other $q_i$ is some $q_{i'}$ with $i'<i$.

\emph{Hybrids.} For $0\le j\le M$, let $H_j$ form the view as the real experiment does, except that for each $i\le j$ the pair $(K_{q_i0},K_{q_i1})$ is a fresh uniform string of $2u$ bits instead of $g(K_{q_i})$. So $H_0$ is the real experiment. In $H_M$, every seed of $F(S)$ and every seed that enters a value $\PRF(K,x)$, $x\in S$, is a half of a fresh pair, because its parent lies in $V$, or else it is the root $K$; and no two of them are the same half. So in $H_M$ the values and, in~(c), the seeds on $F(S)$ are all independent and uniform.

\emph{One step.} Fix $j<M$ and put $q=q_{j+1}$. In $H_j$ the seed $K_q$ is uniform and independent of the other fresh strings, since $q$ is the root or a child of an earlier $q_{i'}$. It enters the view only through $g(K_q)$: no element of $V$ lies in $F(S)$, and the values use only the seeds $K_{xz}$ with $|z|=b$, which are not in $V$. So the views of $H_j$ and $H_{j+1}$ are $\Phi(g(K_q),R)$ and $\Phi(U_{2u},R)$, where $R$ collects the other fresh strings and $\Phi$ computes the rest of the view with at most $M-1$ evaluations of $g$. Fix $R$ with the largest absolute difference (Section~\ref{sec:conventions}). Then $\Phi(\cdot,R)$ is a classical circuit with at most $s(\ell_{\mathrm{in}}+2^b)s_g$ gates. Its output, the view, has at most $s\ell_{\mathrm{out}}\le s2^bu$ bits in~(b), and at most $s\ell_{\mathrm{in}}+|F(S)|u+s\ell_{\mathrm{out}}\le s(\ell_{\mathrm{in}}+2^b)(u+1)$ bits in~(c). The gates and output bits number at most $\sigma$ in total. By closure, a test of size at most $t-c_{\mathcal{T}}\sigma$ composed with $\Phi(\cdot,R)$ is a test of size at most $t$ that tells $g(U_u)$ from $U_{2u}$ with the same advantage. So consecutive hybrids differ by at most $\varepsilon$. For classical circuits the composition costs only the gates of $\Phi(\cdot,R)$, which gives the last sentence of the lemma.

\emph{Part (b)} follows over the $M\le s(\ell_{\mathrm{in}}+2^b-1)$ steps from $H_0$ to $H_M$.

\emph{Part (c).} In the ideal experiment the values are $\U$, independent of $K$, and the seeds below the points of $S$ are not used. Apply the same steps to its key part, at $q_1,\dots,q_N$ only, with $\U$ included in $R$. Each step costs at most $\varepsilon$, and after $N$ steps the view has the distribution of $H_M$. So the advantage is at most $(M+N)\varepsilon=(2N+s(2^b-1))\varepsilon\le(2s\ell_{\mathrm{in}}+s(2^b-1))\varepsilon$.
\end{proof}

\emph{Special cases.} With $s\le2$ in~(c), the loss is at most $(4\ell_{\mathrm{in}}+2^{b+1})\varepsilon$, and classical tests of size $t-(2\ell_{\mathrm{in}}+2^{b+1})s_g$ are allowed. With $s=k$ in~(b), the loss is at most $k(\ell_{\mathrm{in}}+2^b)\varepsilon$, and classical tests of size $t-k(\ell_{\mathrm{in}}+2^b)s_g$ are allowed. Section~\ref{sec:prf-lpn} uses these two bounds to obtain Definition~\ref{def:pprf}. When $\ell_{\mathrm{out}}\le u$ we have $b=0$, so the values are prefixes of the seeds $K_x$, and the losses in~(b) and~(c) are $s\ell_{\mathrm{in}}\varepsilon$ and $2s\ell_{\mathrm{in}}\varepsilon$.

\providecommand{\qQP}{\operatorname{QP}}
\providecommand{\qGen}{\mathsf{Gen}}
\providecommand{\qEv}{\mathsf{Ev}}
\providecommand{\qInv}{\mathsf{Inv}}
\providecommand{\qSplit}{\mathsf{Split}}

\subsection{Quantum tests}\label{sec:q-model}

This subsection and the next three prepare Part~III. This subsection fixes the quantum tests. Section~\ref{sec:q-assumption} states the LPN assumption of Part~III and the theorems of~\cite{Note22} that we take as hypotheses for it. Section~\ref{sec:q-targets} defines the targets: dual-mode families and quantum FHE. Section~\ref{sec:q-imports} states the results used from~\cite{Note128} and~\cite{Note132}, and proves a sampling lemma for the permutations of Shmueli and Zhandry~\cite{SZ25}. Appendix~\ref{app:N128} proves the extended results used from~\cite{Note128}.

\paragraph{The model.} We fix a finite set $\mathcal G$ of unitary gates that contains NOT, CNOT, the Toffoli gate, the Hadamard gate and $T=\mathrm{diag}(1,e^{i\pi/4})$.

\begin{definition}[Quantum tests]\label{def:q-test}\leanref{def:q-test}
A \emph{quantum test} $D$ on $\omega$-bit inputs consists of a number $q\ge0$ of \emph{ancillary qubits}, a list of gates from $\mathcal G$, each applied to distinct qubits among $\omega+q$ qubits, and one of these qubits, the \emph{output qubit}. On input $y\in\{0,1\}^\omega$, the test prepares the basis state $\qket{y}\qket{0^q}$, applies the gates in order, measures the output qubit in the computational basis, and outputs the result. The \emph{size} $|D|$ of $D$ is the larger of its number of gates and $q$. A \emph{quantum adversary with classical output} is defined in the same way, except that it measures a list of output qubits and outputs the resulting string.
\end{definition}

So a test of size at most $s$ has at most $s$ gates and at most $s$ ancillary qubits, and its input and output are classical. This is the quantum model of~\cite[Section~7]{Note22}, which refers to~\cite[Section~30.1]{Note18}, with the gate set $\mathcal G$. A family of tests, one for each input length or each value of a parameter, may be chosen arbitrarily, so tests are non-uniform. Since the ancillary qubits start at $0$, a test carries only classical advice; a fixed advice string costs one NOT gate per bit. In the terms of~\cite{Note22}, our tests are quantum adversaries with classical advice. We write $\mathcal Q$ for the class of quantum tests, with the size above, and call its members \emph{quantum tests with classical advice}. Part~III uses classical advice throughout; Remark~\ref{rem:q-advice} discusses quantum advice. The notions of Section~\ref{sec:prf} apply to $\mathcal Q$: the advantage of a test, and generators that are secure against $\mathcal Q$ (Definition~\ref{def:prg}).

\paragraph{Putting a classical circuit in front.} The class $\mathcal Q$ is closed under putting a classical circuit in front (Section~\ref{sec:prf}), with $c_{\mathcal Q}=4$, by reversible simulation with Toffoli, CNOT and NOT gates. Let $C$ be a classical circuit with $\sigma$ gates and $\omega$ output bits, and let $D\in\mathcal Q$ have $\omega$-bit inputs. A gate of fan-in at most two computes $c_0\oplus c_1u\oplus c_2v\oplus c_3uv$ of its inputs $u,v$, for fixed bits $c_0,\dots,c_3$; an input that is a constant, or a wire read twice, is absorbed into these bits. So at most one Toffoli gate, two CNOT gates and one NOT gate write the value of the gate into a fresh ancillary qubit that starts at $0$. One CNOT gate, or for a constant output at most one NOT gate, then copies each output wire into a fresh qubit, and $D$ runs on these $\omega$ qubits and on its own ancillary qubits. The resulting test $D'$ has at most $|D|+4\sigma+\omega$ gates and at most $|D|+\sigma+\omega$ ancillary qubits, so $|D'|\le|D|+4(\sigma+\omega)$. When $D$ starts, all qubits are in a computational basis state and the copies hold $C(x)$. Since $D$ acts only on the copies and on its own qubits, $D'$ accepts $x$ with probability $\Pr[D(C(x))=1]$. Hence Definition~\ref{def:prg} and Lemma~\ref{lem:trees} apply to $\mathcal Q$, with $c_{\mathcal Q}=4$.

\paragraph{LPN against a class of tests.} For a class $\mathcal T$ of tests, the statement $\LPNt{p}{m}{S}{\varepsilon}$ \emph{against $\mathcal T$} is Definition~\ref{def:lpn} with ``every test in $\mathcal T$ of size at most $S(n)$'' in place of ``every circuit of size at most $S(n)$''. Against classical circuits it is Definition~\ref{def:lpn} itself. Against $\mathcal Q$ it says that, for all large $n$, quantum tests with classical advice of size at most $S(n)$ distinguish $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ from $(\mathbf A,\mathbf u)$ with advantage at most $\varepsilon(n)$.

\paragraph{Quasi-polynomial size.} A function $f\colon\N\to\N$ is \emph{quasi-polynomial} if $f(n)\le2^{(\log n)^{c}}$ for a constant $c\ge1$ and all large $n$. We write $\qQP(n)$ for a quasi-polynomial function of $n$ that is left unspecified, and say that a family of tests has \emph{size $\qQP(n)$} if its size is at most such a function. Sums, products and compositions of quasi-polynomial functions and polynomials are quasi-polynomial; in particular $\qQP(n^{O(1)})$ is again $\qQP(n)$. For every constant $\epsilon>0$, a quasi-polynomial function is at most $2^{n^\epsilon}$ for all large $n$.

\subsection{LPN at noise \texorpdfstring{$n^{-1/2}$}{n**(-1/2)}, and obfuscation against quantum tests}\label{sec:q-assumption}

Both results of Part~III use one LPN statement, at noise rate $n^{-1/2}$ and dimension $n=2^{2z}$. Its number of samples must be large enough for a theorem of the note \emph{Obfuscation from LPN Alone}~\cite{Note22} that gives an obfuscator. We first say what large enough means, then state the assumption, quote the theorems, and show that the assumption meets their premise.

\begin{definition}[A sample exponent that suffices]\label{def:q-Cstar}\leanref{def:q-Cstar}
Let $\mathcal T$ be the class of classical circuits or the class $\mathcal Q$. A natural number $C$ \emph{suffices against $\mathcal T$} if the following holds for every family of rational numbers $p_\zeta\in[0,2^{-\zeta}]$, $\zeta\ge2$. If, for some $r\ge1$ and all large $\zeta$, the problem $\mathsf{LPN}(2^{2\zeta},2^{C\zeta},p_\zeta)$ is hard at level $2^{\lfloor\zeta/r\rfloor}$ against $\mathcal T$, then there is an obfuscator as in the subexponential conclusion~(d) of~\cite[Definition~7.1]{Note22} that is secure against $\mathcal T$. Here the problem, hardness at a level and conclusion~(d) are those of Section~7 of the note, recalled after Hypothesis~\ref{hyp:OQ}. ``Against $\mathcal T$'' means that the adversaries, in the hardness and in the security of the obfuscator, are members of $\mathcal T$; for classical circuits they are circuits in the note's sense, whose gates compute any function of two bits.
\end{definition}

So a number suffices against $\mathcal T$ exactly when Theorem~7.3(b) of~\cite{Note22}, at $q=2$ and with the conclusion~(d) only, holds with that number as its constant $C$, for adversaries in $\mathcal T$. If $C$ suffices, so does every $C'\ge C$: hardness is preserved when samples are dropped~\cite[after Definition~7.2]{Note22}, because a test of the problem with fewer samples is a test, of the same size, of the problem with more samples that ignores some input bits. Under \Hyp{hyp:OQ} below, some number suffices against classical circuits and some number suffices against $\mathcal Q$; the latter may depend on the gate set $\mathcal G$ and on the kind of advice, which is classical here.

\begin{assumption}[LPN at noise $n^{-1/2}$]\label{ass:q-lpn}\leanref{ass:q-lpn}
Let $\mathcal T$ be the class of classical circuits or the class $\mathcal Q$ of quantum tests with classical advice. For $z\ge1$ let $n=2^{2z}$ and $H=\sqrt n/\log n$. Fix a constant $\alpha>0$ and an integer $b$ with
\[
 b-1>\frac{24}{\alpha\ln 2}\qquad\text{and}\qquad 2b\ge C_*,
\]
where $C_*$ is a sample exponent that suffices against $\mathcal T$ (Definition~\ref{def:q-Cstar}). Assumption~\ref{ass:q-lpn} \emph{against $\mathcal T$} is the statement that $\LPNt{n^{-1/2}}{n^b}{2^{\alpha H}}{2^{-\alpha H}}$ holds against $\mathcal T$ as $z\to\infty$. That is, for all large $z$, with $n=2^{2z}$, every test in $\mathcal T$ of size at most $2^{\alpha H}$ distinguishes $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ from $(\mathbf A,\mathbf u)$ with advantage at most $2^{-\alpha H}$, where $\mathbf A\in\F^{n^b\times n}$, $\mathbf s\in\F^n$ and $\mathbf u\in\F^{n^b}$ are uniform, $\mathbf e\leftarrow\Ber_{n^{-1/2}}^{n^b}$, and all four are independent.
\end{assumption}

Since $\log n=2z$, we have $H=2^z/(2z)$, and the noise rate is $n^{-1/2}=2^{-z}$. The assumption is one statement for each class $\mathcal T$ and each pair $(\alpha,b)$. The condition $2b\ge C_*$ lets it meet the premise of~\cite[Theorem~7.3(b)]{Note22} at $q=2$ (Lemma~\ref{lem:q-OQ-premise} below), and Sections~\ref{sec:q-modes} and~\ref{sec:tcf} obtain their obfuscators from that lemma. The condition $b-1>24/(\alpha\ln2)$ is used in the proofs of mode hiding (Proposition~\ref{prop:q-modes} and Theorem~\ref{thm:tcf-modes}). Theorem~\ref{thm:Q-tcf} assumes the statement against classical circuits and, for its quantum part, against $\mathcal Q$; Theorem~\ref{thm:Q-fhe} assumes it against $\mathcal Q$.

\begin{remark}[Relation to Part~II's assumption]\label{rem:q-lpn-forms}\leanref{rem:q-lpn-forms}
Against classical circuits, Assumption~\ref{ass:q-lpn}, for a suitable pair of constants $\alpha$ and $b$ given a sample exponent $C_*$ that suffices (\Hyp{hyp:OQ} says that one exists), follows from row~1 of Table~\ref{tab:forms} at $\delta=1/2$. Restrict that form to $n=2^{2z}$. Then $x=\lceil\log n\rceil=2z$, so $\kappa n^{1-\delta}/x=\kappa2^z/(2z)=\kappa H$, and row~1 gives $\LPNt{n^{-1/2}}{n^d}{2^{\lfloor\kappa H\rfloor}}{2^{-\lfloor\kappa H\rfloor}}$ for each fixed $d\ge1$, with one constant $\kappa$ for all $d$. Take $0<\alpha<\kappa$. Then $\alpha H\le\lfloor\kappa H\rfloor$ for all large $z$, so a test of size at most $2^{\alpha H}$ is covered and has advantage at most $2^{-\lfloor\kappa H\rfloor}\le2^{-\alpha H}$. Taking $d=b$, for one $b$ large enough for both conditions of the assumption, gives Assumption~\ref{ass:q-lpn} against classical circuits. The same argument derives Assumption~\ref{ass:q-lpn} against $\mathcal Q$ from row~1 stated against $\mathcal Q$. We make no inference from a classical assumption to a quantum one: Assumption~\ref{ass:q-lpn} against $\mathcal Q$ is an assumption in its own right.
\end{remark}

\paragraph{The hypothesis.} We quote the note at the version listed in the bibliography~\cite{Note22}. \Hyp{hyp:O1} quotes its Theorem~1.1 without the sentence on quantum adversaries; Part~III uses the statements of the note's Section~7 instead.

\begin{hypothesis}[Theorems~7.3(b) and~7.6 of~\cite{Note22}]\label{hyp:OQ}\leanref{hyp:OQ}
Some natural number suffices against classical circuits, and some natural number suffices against $\mathcal Q$ (Definition~\ref{def:q-Cstar}). That is, the following two statements of \emph{Obfuscation from LPN Alone} hold, for $q=2$ and with the subexponential conclusion~(d) only, and the second for Theorem~7.3 only, with classical advice and the gate set $\mathcal G$.
\begin{itemize}
\item Theorem~7.3 (Rate $D^{-1/q}$): ``For every $q\ge1$ there is $C$ with the following property. Let $\mu_\zeta\in[0,2^{-\zeta}]$ be rational, $\zeta\ge2$. (a)~If for every $i$ and large $\zeta$ the problem $\mathsf{LPN}(2^{q\zeta},2^{C\zeta},\mu_\zeta)$ is hard at level $i\zeta$, then the polynomial conclusions hold. (b)~If for some $r\ge1$ and large $\zeta$ it is hard at level $2^{\lfloor\zeta/r\rfloor}$, then the subexponential conclusions hold.''
\item Theorem~7.6 (Quantum adversaries): ``Theorem~7.3, and the statement on obfuscators in Corollary~7.5(b), hold with quantum adversaries in both the assumption and the conclusions, with classical advice in both or with quantum advice in both. The constants $C$ and $A$ are unchanged.''
\end{itemize}
In Theorem~7.6 we take the constant $C$ to be chosen after the gate set and the kind of advice, as the note's paragraph on its formal statements says: ``Against quantum adversaries, $C$ and the schemes are chosen after the set of gates and the kind of advice.''
\end{hypothesis}

\paragraph{Reading the hypothesis.} In part~(b), ``it'' is the problem $\mathsf{LPN}(2^{q\zeta},2^{C\zeta},\mu_\zeta)$ of part~(a). By the note's Definition~7.2, the problem $\mathsf{LPN}(D,Q,\mu)$ is $(s,\varepsilon)$-hard if the string of samples $(a_i,\langle a_i,\sigma\rangle+e_i)_{i\in[Q]}$ is $(s,\varepsilon)$-pseudorandom, that is, circuits of size $s$ distinguish it from a uniform string with advantage at most $\varepsilon$; here $\sigma,a_1,\dots,a_Q\in\F^D$ are uniform and $e_1,\dots,e_Q$ are independent bits that are $1$ with probability $\mu$. ``A notion holds at level $L$ if it holds for size $2^L$ and advantage $2^{-L}$.'' Conclusion~(d) is ``A polynomial-time obfuscator in the plain model that, for all large $\lambda$, is $2^\lambda$-secure and, for all but a fraction $2^{-\lambda}$ of its coins, is correct on all descriptions and inputs''~\cite[Definition~7.1]{Note22}, read as in Section~\ref{sec:obf}. In the note, ``A quantum adversary of size $s$ is a quantum circuit with classical input and output, at most $s$ other qubits, and at most $s$ gates from a fixed finite set that contains NOT, CNOT and the Toffoli and Hadamard gates'', and ``It has classical advice if its other qubits start at zero''. The set $\mathcal G$ is such a set, and the tests in $\mathcal Q$ are such adversaries with a one-bit output. Theorem~7.6 says that the constants are unchanged; we assume only the weaker form in which, against $\mathcal Q$, the constant may depend on $\mathcal G$ and on the kind of advice. Since a larger number suffices whenever a smaller one does, one exponent $C_*$ can be chosen that suffices against both classes.

\begin{lemma}[The premise of the rate theorem]\label{lem:q-OQ-premise}\leanref{lem:q-OQ-premise}
Let $\mathcal T$ be the class of classical circuits or the class $\mathcal Q$, let $C_*$ suffice against $\mathcal T$ (Definition~\ref{def:q-Cstar}), and suppose that Assumption~\ref{ass:q-lpn} holds against $\mathcal T$ with this $C_*$. Then the premise of~\cite[Theorem~7.3(b)]{Note22} holds against $\mathcal T$ at $q=2$, with the constant $C_*$, $\zeta=z$, the rates $p_\zeta=2^{-\zeta}$ (the note's $\mu_\zeta$, so that $p_z=2^{-z}=n^{-1/2}$ is the noise rate of the assumption) and $r=2$. That is, for all large $z$ the problem $\mathsf{LPN}(2^{2z},2^{C_*z},2^{-z})$ is hard at level $2^{\lfloor z/2\rfloor}$ against $\mathcal T$. Hence conclusion~(d) of~\cite[Definition~7.1]{Note22} holds against $\mathcal T$: some obfuscator as described there is secure against $\mathcal T$.
\end{lemma}

\begin{proof}
Let $z\ge2$, $n=2^{2z}$, $Q=2^{C_*z}$ and $L=2^{\lfloor z/2\rfloor}$. The rate $2^{-z}$ is rational and lies in $[0,2^{-\zeta}]$ at $\zeta=z$, and $2^{q\zeta}=n$ at $q=2$, so the problem is $\mathsf{LPN}(n,Q,n^{-1/2})$.

\emph{Samples.} Since $2b\ge C_*$, we have $Q=n^{C_*/2}\le n^b$. Let $\pi$ map a pair $(\mathbf A,\mathbf y)$, with $\mathbf A\in\F^{n^b\times n}$ and $\mathbf y\in\F^{n^b}$, to the string $(\mathbf a_i,y_i)_{i\in[Q]}$, where $\mathbf a_i$ is row~$i$ of $\mathbf A$. Then $\pi$ maps $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ to the note's string of samples with secret $\sigma=\mathbf s$, and $(\mathbf A,\mathbf u)$ to a uniform string of $Q(n+1)$ bits, since the first $Q$ rows of $\mathbf A$ and the first $Q$ entries of $\mathbf e$ and $\mathbf u$ are independent with the required laws. Each output bit of $\pi$ is an input bit. So a test $D$ of the note's problem, with the projection $\pi$ in front, is a test $D\circ\pi$ that reads only these input bits, and its advantage on our two distributions equals the advantage of $D$ on the note's two.

\emph{Size.} For $\mathcal Q$, the note's quantum adversaries with the gate set $\mathcal G$ and classical advice are the tests in $\mathcal Q$, with the same size, and $D\circ\pi$ has the gates and ancillary qubits of $D$; so $|D\circ\pi|=|D|$, and we put $c_{\mathrm g}=1$. For classical circuits, the gates of $D$ compute arbitrary functions of two bits. Since our basis is complete (Section~\ref{sec:conventions}), each of them is computed by at most $c_{\mathrm g}$ gates of the basis, for a constant $c_{\mathrm g}\ge1$, so $D\circ\pi$ is a circuit of size at most $c_{\mathrm g}|D|$.

\emph{Level.} Since $H=2^z/(2z)$ and $L\le2^{z/2}$, the ratio $\alpha H/L\ge\alpha2^{z/2}/(2z)$ tends to infinity, so $L\le\alpha H-1-\log c_{\mathrm g}$ for all large $z$. For such $z$, also large enough for the assumption, let $D$ have size at most $2^L$. Then $D\circ\pi$ has size at most $c_{\mathrm g}2^L<2^{\alpha H}$, so the advantage of $D$ is at most $2^{-\alpha H}\le2^{-L}$. This is hardness at level $2^{\lfloor\zeta/r\rfloor}$ with $r=2$, for all large $\zeta=z$.

Definition~\ref{def:q-Cstar}, applied to the rates $p_\zeta=2^{-\zeta}$, now gives an obfuscator as in conclusion~(d) that is secure against $\mathcal T$. For classical circuits, the adversaries there are circuits in the note's sense; each gate of our basis is such a gate, so the obfuscator is secure against our circuits of the same size.
\end{proof}

\subsection{Dual-mode families and quantum FHE}\label{sec:q-targets}

Part~III builds dual-mode families of two kinds and a quantum FHE scheme. Definition~\ref{def:dm} is the family that the scheme uses at two sizes; its costs and gaps are explicit, because the scheme uses it at sizes far below the security parameter. Definition~\ref{def:tcf} is the family of Theorem~\ref{thm:Q-tcf}, with the security parameter $\lambda$. Definition~\ref{def:qfhe} is the target of Theorem~\ref{thm:Q-fhe}. In both families, mode~$0$ is the \emph{common-image mode} and mode~$1$ the \emph{disjoint mode}.

\begin{definition}[Dual-mode trapdoor family]\label{def:dm}\leanref{def:dm}
A \emph{dual-mode trapdoor family} consists of length functions $\ell_x(t)$, $\ell_y(t)$ and $\ell_{\mathrm{tp}}(t)$ of a size parameter $t$, which ranges over an infinite set of positive integers, and three deterministic classical algorithms.
\begin{itemize}
\item $\Key_t(\theta;r)$, for a mode $\theta\in\{0,1\}$ and a random tape $r\in\{0,1\}^{\ell_{\mathrm{tp}}(t)}$, outputs a public key $k$ and a trapdoor $a$.
\item From $k$, a branch $\beta\in\{0,1\}$ and $u\in\{0,1\}^{\ell_x(t)}$, the second algorithm computes $f_{k,\beta}(u)\in\{0,1\}^{\ell_y(t)}$.
\item From $a$, $\beta$ and $y\in\{0,1\}^{\ell_y(t)}$, the third algorithm computes $\qInv_a(\beta,y)\in\{0,1\}^{\ell_x(t)}\cup\{\bot\}$.
\end{itemize}
For every $t$, every mode $\theta$ and every tape $r$, with $(k,a)=\Key_t(\theta;r)$, the following hold: the two branches $f_{k,0}$ and $f_{k,1}$ are injective; their images are equal if $\theta=0$ and disjoint if $\theta=1$; and $\qInv_a(\beta,y)=u$ if $y=f_{k,\beta}(u)$, while $\qInv_a(\beta,y)=\bot$ if $y$ is not in the image of $f_{k,\beta}$. The \emph{cost} of the family at $t$ is the largest running time of its three algorithms at $t$. For a class $\mathcal T$ of tests and functions $s_{\mathrm{md}}(t)$ and $e(t)$, the family has \emph{mode gap $e$ against tests in $\mathcal T$ of size $s_{\mathrm{md}}$} if, for all large $t$, every test in $\mathcal T$ of size at most $s_{\mathrm{md}}(t)$ distinguishes the public key of $\Key_t(0;r)$ from that of $\Key_t(1;r)$, for uniform $r$, with advantage at most $e(t)$.
\end{definition}

Gupte and Vaikuntanathan prepare correction states for $T$ gates with a dual-mode family~\cite{GV24}; compare the oblivious state preparation of Bartusek and Khurana~\cite{BK24}. Section~\ref{sec:q-modes} builds a family as in Definition~\ref{def:dm} from Assumption~\ref{ass:q-lpn} and the hypotheses of this section (Proposition~\ref{prop:q-modes}), and Section~\ref{sec:qfhe} uses it at two sizes. We use no adaptive hardcore-bit property.

\begin{definition}[Dual-mode trapdoor claw-free family]\label{def:tcf}\leanref{def:tcf}
Let $\mathcal T$ be the class of classical circuits or the class $\mathcal Q$. A \emph{dual-mode trapdoor claw-free family against $\mathcal T$} consists of length functions $\ell_x(\lambda)$ and $\ell_y(\lambda)$, bounded by polynomials and computable from $1^\lambda$ in time polynomial in $\lambda$, and three uniform classical algorithms that run in time polynomial in $\lambda$.
\begin{itemize}
\item $\qGen(1^\lambda,\theta)$, for a mode $\theta\in\{0,1\}$, is probabilistic and outputs a public key $k$ and a trapdoor $a$.
\item $\qEv(k,\beta,x)$ is deterministic and computes $f_{k,\beta}(x)\in\{0,1\}^{\ell_y(\lambda)}$, for a branch $\beta\in\{0,1\}$ and $x\in\{0,1\}^{\ell_x(\lambda)}$.
\item $\qInv(a,\beta,y)$ is deterministic and outputs an element of $\{0,1\}^{\ell_x(\lambda)}\cup\{\bot\}$.
\end{itemize}
The family has the following three properties.
\begin{enumerate}[label=(\roman*)]
\item \emph{Exact branches.} For every $\lambda$, every mode $\theta$ and every output $(k,a)$ of $\qGen(1^\lambda,\theta)$, on every choice of its coins: $f_{k,0}$ and $f_{k,1}$ are injective; $\qInv(a,\beta,y)=x$ if $y=f_{k,\beta}(x)$, and $\qInv(a,\beta,y)=\bot$ if $y$ is not in the image of $f_{k,\beta}$; and the two images are equal if $\theta=0$ and disjoint if $\theta=1$.
\item \emph{Mode hiding.} For every family of tests in $\mathcal T$ of size polynomial in $\lambda$, the advantage in distinguishing the public key output by $\qGen(1^\lambda,0)$ from the public key output by $\qGen(1^\lambda,1)$ is negligible.
\item \emph{Claw-freeness in the common-image mode.} A \emph{claw} of $k$ is a pair $(x_0,x_1)$ with $f_{k,0}(x_0)=f_{k,1}(x_1)$. For every family of adversaries of size polynomial in $\lambda$ (classical circuits if $\mathcal T$ is the class of classical circuits, quantum adversaries with classical output if $\mathcal T=\mathcal Q$), the probability that it outputs a claw of $k$ on input $k$, for $k$ output by $\qGen(1^\lambda,0)$, is negligible.
\end{enumerate}
\end{definition}

Since both branches are injective, in the common-image mode every point of the common image has exactly one preimage under each branch, and the claws are the pairs of these preimages. Keys of the disjoint mode have no claws. A claw can be checked with two evaluations, so~(iii) follows from~(i) and~(ii) (Proposition~\ref{prop:tcf-claws}). The definition is that of~\cite[Definition~6.4]{Note128}, with rejection off the image (the value $\bot$ in~(i)), the class of tests stated and claw-freeness listed. Unlike the definitions of~\cite{Mah18b,Bar24}, it asks for no adaptive hardcore bit.

The quantum target uses circuits of the following kind. A \emph{Clifford$+T$ circuit} on $w$ qubits is a list of gates from $\{H,S,\mathrm{CNOT},T\}$, with $S=\mathrm{diag}(1,i)$, each applied to one or two of the $w$ qubits; its size is its number of gates.

\begin{definition}[Quantum fully homomorphic encryption]\label{def:qfhe}\leanref{def:qfhe}
A \emph{compact, non-interactive, public-key quantum fully homomorphic encryption scheme in the plain model with classical keys} consists of four uniform algorithms that run in time polynomial in $\lambda$, in the number $w$ of message qubits and in the size of the evaluated circuit. $\KeyGen$ is classical, and $\Enc$, $\Eval$ and $\Dec$ are quantum.
\begin{itemize}
\item $\KeyGen(1^\lambda)$ outputs classical strings $pk$, $evk$ and $sk$. It takes only $\lambda$, and no bound on the depth.
\item $\Enc(pk,\cdot)$ maps a register of $w$ qubits, for any $w\ge1$, to a ciphertext register. It uses only $pk$, so anyone can encrypt.
\item $\Eval(evk,C,\cdot)$ maps a ciphertext of $w$ qubits to a ciphertext, for a Clifford$+T$ circuit $C$ on $w$ qubits. The evaluator runs it alone, with no interaction with the owner of $sk$, and no common reference string or oracle is used.
\item $\Dec(sk,\cdot)$ maps a ciphertext to a register of $w$ qubits.
\end{itemize}
The scheme has the following properties.
\begin{itemize}
\item \emph{Exact evaluation.} For every family $(C_\lambda)$ of Clifford$+T$ circuits whose numbers of qubits and gates are at most a polynomial in $\lambda$, there is $\lambda_0$ such that, for all $\lambda\ge\lambda_0$, every output $(pk,evk,sk)$ of $\KeyGen(1^\lambda)$, every reference register $R$ and every state $\rho$ of the message register and $R$,
\[
 \bigl(\Dec(sk,\cdot)\circ\Eval(evk,C_\lambda,\cdot)\circ\Enc(pk,\cdot)\otimes\mathrm{id}_R\bigr)(\rho)=(C_\lambda\otimes\one_R)\,\rho\,(C_\lambda\otimes\one_R)^\dagger,
\]
where each algorithm is viewed as a quantum operation, its coins included.
\item \emph{Compactness.} There is a polynomial $\varphi$ such that, for every circuit $C$ on $w$ qubits, the output of $\Eval(evk,C,\cdot)$ has at most $w\varphi(\lambda)$ qubits and classical bits, and $\Dec(sk,\cdot)$ runs on it in time at most $w\varphi(\lambda)$.
\item \emph{Quantum IND-CPA security.} Let $A=(A_1,A_2)$ be an adversary: a family of pairs of quantum circuits over $\mathcal G$ whose ancillary qubits start at $0$, so that it has classical advice, of total size polynomial in $\lambda$, where size counts gates and ancillary qubits as in Definition~\ref{def:q-test}. Let $(pk,evk,sk)\leftarrow\KeyGen(1^\lambda)$. $A_1$, on input $(pk,evk)$, prepares a register $M$ of $w(\lambda)$ qubits and a register $E$ that it retains. In the \emph{real} experiment $A_2$ receives $\Enc(pk,M)$ and $E$. In the \emph{zero} experiment the challenger discards $M$, and $A_2$ receives $\Enc(pk,\qket{0^{w(\lambda)}})$ and $E$. Then $A_2$ outputs a bit. The difference of the probabilities that $A_2$ outputs $1$ in the two experiments is negligible in $\lambda$.
\item \emph{Classical client.} For every non-empty classical string $x$, the ciphertext $\Enc(pk,\qket{x})$ is diagonal in the computational basis, that is, a random classical string, and a classical polynomial-time algorithm samples it from $pk$ and $x$. There is a classical polynomial-time algorithm $\Dec_{\mathrm{cl}}$ with the following property, under the conditions of exact evaluation. If every qubit of $\Eval(evk,C_\lambda,\Enc(pk,\qket{x}))$ is measured in the computational basis, then $\Dec_{\mathrm{cl}}(sk,\cdot)$, applied to the outcome, has exactly the law of the outcome of measuring $C_\lambda\qket{x}$ in the computational basis.
\end{itemize}
\end{definition}

As for Definition~\ref{def:fhe}, we also ask that the proof of security use no circular-security assumption. In the zero experiment the marginal state of $E$ is left as it was. Security for a classical client is the case $M=\qket{x}$ of the security property. We claim neither circuit privacy nor verifiability.

\subsection{Statements of notes 128 and 132}\label{sec:q-imports}

Part~III uses results on lossy trapdoor functions from obfuscation and worst-case hardness~\cite{Note128} and on perfect correctness from subexponential security~\cite{Note132}. We state the results of note~128 and the extended forms Part~III uses, collected in \Hyp{hyp:N128} and proved in Appendix~\ref{app:N128}. We take Lemma~8.4 of note~132 as stated, in \Hyp{hyp:N132}, and Part~III proves its premise. The permutations of Shmueli and Zhandry, which note~128 uses, need a sampler for a hypergeometric law. Lemma~\ref{lem:hypergeom} gives one. Its proof is at the end of this subsection.

\paragraph{Security levels.} Fix a class $\mathcal T$ of tests. Two random variables are \emph{indistinguishable at level $a$ against $\mathcal T$} if every test in $\mathcal T$ of size at most $2^a$ distinguishes them with advantage at most $2^{-a}$, and a primitive has \emph{level $a$} if its security property holds at level $a$. This is the convention of~\cite[Section~7]{Note22} quoted after \Hyp{hyp:OQ}. For instance, a generator that is $(2^a,2^{-a})$-secure against $\mathcal T$ (Definition~\ref{def:prg}) has level $a$. All algorithms of Part~III that generate keys or obfuscations are classical, and the challenges in their security proofs are classical strings.

\paragraph{Permutations.} Note~128 uses permutations that can be obfuscated together with one neighbor swap. A \emph{neighbor swap} of $\{0,1\}^{\ell}$ is a transposition $\tau=(i\;\;i{+}1)$ of two consecutive strings, where strings are read as integers. Shmueli and Zhandry build such permutations from a length-tripling generator and a pseudorandom function that is punctured at a fixed set of polynomially many inputs~\cite[Construction~48, with the merge of Construction~45; Theorems~46 and~49]{SZ25}. Their merge keeps, at the internal nodes of a binary tree, counts of positions, and draws the count at a child from a hypergeometric law, with pseudorandom coins and a precision parameter $\kappa$~\cite[Section~5.2]{SZ25}. They state that this law can be sampled efficiently to the required precision. For completeness we give a sampler. For integers $M_0,M_1\ge0$ and $0\le t\le M=M_0+M_1$, the \emph{hypergeometric law} is
\[
 \mathcal H_{M_0,M_1,t}(x)=\binom{M_0}{x}\binom{M_1}{t-x}\Big/\binom{M}{t},\qquad \max(0,t-M_1)\le x\le\min(t,M_0),
\]
the law of the number of positions among the first $M_0$ in a uniform $t$-element subset of $M$ positions.

\begin{lemma}[Sampling the hypergeometric split]\label{lem:hypergeom}\leanref{lem:hypergeom}
There is a deterministic algorithm $\qSplit$ with the following properties. Its input is integers $M_0,M_1\ge0$ and $t$ with $0\le t\le M=M_0+M_1$, an integer $\kappa\ge1$, and a string $\varrho$ of $\ell_{\mathrm{sp}}(\kappa,M)$ bits, where $\ell_{\mathrm{sp}}(\kappa,M)=O(\kappa(\kappa+\log(M+1)))$ is computed from $\kappa$ and $M$ in time polynomial in $\kappa$ and $\log(M+2)$, and is nondecreasing in $M$. $\qSplit$ runs in time polynomial in $\kappa$ and $\log(M+2)$, and its output $x$ always satisfies $\max(0,t-M_1)\le x\le\min(t,M_0)$. For uniform $\varrho$, the statistical distance between the law of $x$ and $\mathcal H_{M_0,M_1,t}$ is at most $2^{-\kappa}$.
\end{lemma}

The algorithm reads only the first $\ell_{\mathrm{sp}}(\kappa,M)$ bits of a longer string. So a uniform string of $\ell_{\mathrm{sp}}(\kappa,R)$ bits suffices for each split in a tree over $R$ positions, and a tree takes an independent such string at each node (a value of a pseudorandom function at the node replaces it only in a later, computational step); the sampler of Shmueli and Zhandry reads $\kappa$ coins, and their pseudorandom function outputs $\kappa$ bits~\cite[Section~5.2]{SZ25}. In a tree with fewer than $R$ internal nodes the total distance is less than $R2^{-\kappa}$.

\paragraph{What note~128 states.} Note~128 takes polynomial-size circuits as its adversaries. We restate its results in our letters: its input length $n$, which is also its security parameter, becomes $\ell_x$, its output length $N$ becomes $\ell_y$, and its row length $\ell$, its $v=n-\ell$ and its $u$ become $\ell_z$, $\ell_w$ and $a$.
\begin{itemize}
\item \emph{Primitives}~\cite[Section~6.3]{Note128}. The note assumes subexponentially secure one-way functions and a subexponentially secure, perfectly correct obfuscator. It derives four primitives, each with its own security parameter $k$ and running in time polynomial in $k$ and in its lengths, with security $\delta(k)=2^{-k^c}$ for a constant $c\in(0,1)$; two distributions are $\delta(k)$-indistinguishable if circuits of size $1/\delta(k)$ distinguish them with advantage at most $\delta(k)$. The primitives are a perfectly correct obfuscator, a length-doubling generator, a pseudorandom function punctured at one point, and an ``output-permutable PRP for neighbor swaps'': for $\ell_\Pi\le k$, a key $K$ defines a permutation $\Pi_K$ of $\{0,1\}^{\ell_\Pi}$; from $K$ and a neighbor swap $\tau$ one computes keys $K^{\tau,0}$ and $K^{\tau,1}$, from which one evaluation algorithm computes $\Pi_K$ and its inverse, respectively $\tau\circ\Pi_K$ and its inverse; and for uniform $K$ the two keys are $\delta(k)$-indistinguishable. The note takes the last primitive from the construction of Shmueli and Zhandry~\cite[Constructions~45 and~48 and Theorems~46 and~49]{SZ25}, with their parameter $\kappa$ equal to $3k$, and absorbs polynomial losses into $c$. The note cites~\cite{SZ25} by the numbers of its ePrint version of 14 March 2025 (for the items used here, Construction~47 and Theorems~48 and~51); we cite the numbers of arXiv version~1, and identify the items by their content.
\item \emph{The construction}~\cite[Construction~6.6]{Note128}: the wrapped program of Definition~\ref{def:N128-setting}(b) below. The note writes $\mathcal R(g)$ for it.
\item \emph{Connected circuits}~\cite[Definition~7.1 and Lemma~7.2]{Note128}. Two circuits are connected if they are the first and last members of a sequence of circuits of size at most $S$ in which consecutive circuits compute the same function or differ by one transposition of two inputs with the same first bit or of two outputs. Lemma~7.2: if $g$ and $g'$ are connected, then the advantage of polynomial-size circuits in distinguishing their wrapped programs is at most $2^{-S}$.
\item \emph{Renaming}~\cite[Lemma~8.1]{Note128}: circuits of size at most $s$ that have the same preimage sets, and whose last output bit is always $0$, are connected if $S\ge\poly(s)$.
\item \emph{Nearly equal counts}~\cite[Theorem~8.3]{Note128}: the statement of clause~(C) of \Hyp{hyp:N128} below, for polynomial-size circuits and the note's primitives.
\item \emph{Conventions}~\cite[Section~6.4]{Note128}. A polynomial bounds the size of the distinguishers; the bounds hold for large $n$, with a threshold independent of the circuits in the statement; and reductions have polynomial size, so the generator and the pseudorandom function may be used at any security parameter $n^{\Omega(1)}$.
\item \emph{Quantum adversaries}~\cite[Section~12]{Note128}. In one paragraph the note says that in all its proofs, and for the primitives of its Section~6.3, the reductions use independent copies of the adversary as a black box on classical inputs and do not rewind it, each copy with its own copy of any quantum advice, and concludes: ``Hence the results hold equally when all adversaries, in the hypotheses and in the conclusions, are non-uniform quantum circuits with the same kind of advice.''
\end{itemize}

We use the following primitives and conventions.

\begin{definition}[The setting of note~128, against a class of tests]\label{def:N128-setting}\leanref{def:N128-setting}
Let $\mathcal T$ be the class of classical circuits or the class $\mathcal Q$, let $c\in(0,1)$ be a constant, and put $\delta(k)=2^{-k^c}$. Two families of random variables indexed by $k$ are \emph{$\delta(k)$-indistinguishable against $\mathcal T$} if, for all large $k$, they are indistinguishable at level $k^c$ against $\mathcal T$: every test in $\mathcal T$ of size at most $1/\delta(k)$ distinguishes them with advantage at most $\delta(k)$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Primitives.} The \emph{primitives against $\mathcal T$ with constant $c$} are the following, each with security parameter $k$.
 \begin{itemize}
 \item For each polynomial $\varphi$, an \emph{obfuscator}: a uniform algorithm $\iO$ that maps $1^k$ and a classical circuit $C$ of total size at most $\varphi(k)$ (Section~\ref{sec:conventions}) to a classical circuit $\iO(1^k,C)$ that computes the same function as $C$, for every $k$ and every choice of its coins. The algorithm $\iO$ runs in time at most $2^{(\log k)^{c_O}}$ for all large $k$, where the constant $c_O$ may depend on $\varphi$. If $C$ and $C'$ have the same total size, at most $\varphi(k)$, and compute the same function, then $\iO(1^k,C)$ and $\iO(1^k,C')$ are $\delta(k)$-indistinguishable against $\mathcal T$.
 \item A \emph{length-doubling generator} $G\colon\{0,1\}^k\to\{0,1\}^{2k}$, computed in time polynomial in $k$, such that $G(U_k)$ and $U_{2k}$ are $\delta(k)$-indistinguishable against $\mathcal T$.
 \item For each polynomial $\varphi$, a \emph{pseudorandom function punctured at one point}: a key $J\in\{0,1\}^k$ defines $\PRF_J\colon\{0,1\}^k\to\{0,1\}^{\ell}$, with $\ell\le\varphi(k)$; from $J$ and an input $\xi$ one computes a punctured key $J\{\xi\}$, from which $\PRF_J$ can be evaluated at every other input; all this takes time polynomial in $k$; and for every $\xi$ and uniform $J$, the pairs $(J\{\xi\},\PRF_J(\xi))$ and $(J\{\xi\},U_\ell)$ are $\delta(k)$-indistinguishable against $\mathcal T$.
 \item \emph{Permutations}: keys, permuted keys and one evaluation algorithm as in clause~(P)(i) of \Hyp{hyp:N128}, such that for every $\ell_\Pi\le k$ and every neighbor swap $\tau$ of $\{0,1\}^{\ell_\Pi}$ the keys $K^{\tau,0}$ and $K^{\tau,1}$ are $\delta(k)$-indistinguishable against $\mathcal T$.
 \end{itemize}
\item \emph{The wrapped program}~\cite[Construction~6.6]{Note128}. Let $\ell_x$ (the input length), $\ell_y$ (the output length) and $S\ge\ell_x+\ell_y$ (a size bound) be integers, with $\ell_y$ and $S$ polynomials in $\ell_x$, and put $k=S^{\lceil2/c\rceil}$, so that $\delta(k)\le2^{-S^2}$. For a circuit $g\colon\{0,1\}\times\{0,1\}^{\ell_x}\to\{0,1\}^{\le\ell_y}$ of size at most $S$, draw independent uniform keys $K_0$, $K_1$ and $K$ of the permutations at parameter $k$, and let $\pi_\beta=\Pi_{K_\beta}$ on $\{0,1\}^{\ell_x}$ and $\sigma=\Pi_K^{-1}$ on $\{0,1\}^{\ell_y}$. The \emph{wrapped program} of $g$ is the random variable
\[
 \mathcal P(g)=\iO\bigl(1^k,\ (\beta,x)\mapsto\sigma([g(\beta,\pi_\beta(x))]_{\ell_y})\bigr),
\]
where $[\cdot]_{\ell_y}$ pads a string on the right with zeros to $\ell_y$ bits, and the circuit is padded before obfuscation to a fixed, sufficiently large total size polynomial in $k$, as in the note.
\item \emph{Rows.} Write $\ell_x=\ell_z+\ell_w$. For a circuit $f\colon\{0,1\}\times\{0,1\}^{\ell_w}\to\{0,1\}^{\ell_f}$ with $\ell_f\le\ell_y-\ell_z$, put $\hat f(\beta,z,w)=z\Vert f(\beta,w)$ for $z\in\{0,1\}^{\ell_z}$ and $w\in\{0,1\}^{\ell_w}$.
\item \emph{Conventions.} Fix a quasi-polynomial function $s_{\mathcal T}$, and let $\Adv(X,Y)$ be the largest advantage with which a test in $\mathcal T$ of size at most $s_{\mathcal T}(\ell_x)$ distinguishes $X$ from $Y$. A bound on $\Adv$ holds for all $\ell_x\ge n_0$, where $n_0$ depends on $s_{\mathcal T}$, the primitives and the functions $\ell_y$, $S$, $\ell_z$ and $a$, but not on the circuits in the statement; constants in $O(\cdot)$ are absolute. The condition $S\ge\poly(s)$ means that $S$ is at least a polynomial in $s+\ell_x+\ell_y$ that depends only on the primitives.
\end{enumerate}
\end{definition}

\begin{hypothesis}[Extended forms of results used in~\cite{Note128}]\label{hyp:N128}\leanref{hyp:N128}
Let $\mathcal T$ be the class of classical circuits or the class $\mathcal Q$. The following three statements hold. In~(R) and~(C), the conventions of Definition~\ref{def:N128-setting}(d) apply, for every quasi-polynomial function $s_{\mathcal T}$.
\begin{itemize}
\item[(P)] \emph{Permutations.} Let $a\in(0,1]$ be a constant, and let $G_k$ be a length-doubling generator on seeds of length $k$, computed by one algorithm in time polynomial in $k$, that is $(2^{k^a},2^{-k^a})$-secure against $\mathcal T$ for all large $k$ (Definition~\ref{def:prg}). Use the permutations of Shmueli and Zhandry~\cite[Construction~48, with the merge of Construction~45]{SZ25} at parameter $k$, with the following choices: their length-tripling generator is $x\mapsto(g_0(x),G_k(g_1(x)))$, where $G_k(x)=(g_0(x),g_1(x))$ with halves of $k$ bits; their merge precision is $\kappa=3k$; their pseudorandom function is that of Construction~\ref{con:ggm} built from $G_k$, with their input length and with output length $\ell_{\mathrm{sp}}(\kappa,2^k)$ in place of their $\kappa$ bits; and every split is drawn by the sampler of Lemma~\ref{lem:hypergeom} at precision $\kappa$, run on a prefix of the value of this function that their merge uses as coins for that split. Then there is a constant $a'>0$ such that, for all large $k$, every $\ell_\Pi\le k$ and every neighbor swap $\tau$ of $\{0,1\}^{\ell_\Pi}$, the following hold.
 \begin{enumerate}[label=(\roman*)]
 \item A uniform key $K$, of length polynomial in $k$, defines a permutation $\Pi_K$ of $\{0,1\}^{\ell_\Pi}$. An algorithm computes from $K$ and $\tau$ two keys $K^{\tau,0}$ and $K^{\tau,1}$. One deterministic evaluation algorithm computes $\Pi_K$ and $\Pi_K^{-1}$ from $K^{\tau,0}$, and $\tau\circ\Pi_K$ and its inverse from $K^{\tau,1}$, on every input and for every key. All these algorithms run in time polynomial in $k$.
 \item For uniform $K$, every test in $\mathcal T$ of size at most $2^{k^{a'}}$ distinguishes $K^{\tau,0}$ from $K^{\tau,1}$ with advantage at most $2^{-k^{a'}}$.
 \end{enumerate}
\item[(R)] \emph{Renaming} (after Lemmas~7.2 and~8.1 of~\cite{Note128}). Suppose that the primitives against $\mathcal T$ with some constant $c\in(0,1)$ exist, and use them in Definition~\ref{def:N128-setting}. Let $g,g'\colon\{0,1\}\times\{0,1\}^{\ell_x}\to\{0,1\}^{\ell_y}$ be circuits of size at most $s$ that have the same preimage sets and whose last output bit is always $0$. If $S\ge\poly(s)$, then
\[
 \Adv\bigl(\mathcal P(g),\mathcal P(g')\bigr)\le2^{-S}.
\]
\item[(C)] \emph{Nearly equal counts} (after Theorem~8.3 of~\cite{Note128}). In the setting of~(R), fix a constant $\epsilon>0$, and let $\ell_z$ and $a$ be integers, functions of $\ell_x$, with $\ell_x^\epsilon\le\ell_z<\ell_x$ and $\ell_x^\epsilon\le a\le\ell_w/2$, where $\ell_w=\ell_x-\ell_z$. Let $f_0,f_1\colon\{0,1\}\times\{0,1\}^{\ell_w}\to\{0,1\}^{\ell_f}$ be circuits of size at most $s$, where $\ell_f\le\ell_y-\ell_z$. Suppose that, for uniform $w\in\{0,1\}^{\ell_w}$, the difference $|\Pr[f_0(\beta,w)=y]-\Pr[f_1(\beta,w)=y]|$ is at most $2^{-2a}$ for every pair $(\beta,y)$, and is nonzero for at most $M$ pairs. If $S\ge\poly(s)$, then
\[
 \Adv\bigl(\mathcal P(\hat f_0),\mathcal P(\hat f_1)\bigr)=O\bigl(\delta(\ell_z)+2^{\ell_z}M\,\delta(a)\bigr).
\]
\end{itemize}
\end{hypothesis}

\paragraph{Conventions for clause~(P).} In Construction~48 of~\cite{SZ25}, split a domain of size $N$ into blocks of sizes $N_0=\lfloor N/2\rfloor$ and $N_1=N-N_0$, in integer order. The first two blocks of the length-tripling generator give the keys for the two recursive permutations, and the third gives the key for their merge. A domain of size one uses the identity. On a domain of size two, XOR the input with the first bit of the key and flip just that bit for the swapped key.

At each merge use the balanced binary tally tree on the ordered output positions. Encode a node by its path from the root, with $0$ for a left edge and $1$ for a right edge, followed by a $1$ and then zeros to width $k+1$. This is the input encoding for the pseudorandom function of the merge and for the node names in its punctured key. A left child receives its tally of ones from the split sampler, and the right child receives the parent's tally minus the left child's tally. For both merge keys store the tallies on the two paths to the leaves and at their siblings, and puncture at the internal nodes on the paths. Use the original tallies for the unswapped key and update these tallies by exchanging the two leaf bits for the swapped key. Read the stored tallies first and evaluate the function only at the remaining split nodes. The inverse merge reads the bit at the output leaf and counts the preceding leaves of that bit using the tallies. The forward merge selects the leaf of the given bit and rank in the same tree.

For a swapped pair in different blocks, use the two merge keys of Construction~45. For a pair in one block, use the recursive keys at the two adjacent ranks in that block. The keys record which nodes give seeds and which give tuples of component keys, in the same format for both versions of the swap. Evaluation expands seeds and uses the given component keys at the other nodes. Inverse evaluation inverts the merge and then the indicated recursive permutation. These conventions specify the algorithms of clause~(P).

\paragraph{Where the hypothesis goes beyond the note.} Theorem~\ref{thm:N128} proves \Hyp{hyp:N128}. Clauses~(R) and~(C) allow quasi-polynomial-size tests and a perfectly correct obfuscator of quasi-polynomial cost. The proof gives the size bounds for both classical tests and quantum tests over $\mathcal G$ with classical advice. Clause~(P) gives a quantitative form of the permutation theorems of Shmueli and Zhandry with the sampler of Lemma~\ref{lem:hypergeom}. Part~III uses~(R) to extend the comparison in Lemma~9.4 of the note from a transposition to every efficient permutation of the successful outputs (Lemma~\ref{lem:q-test}(i) and Section~\ref{sec:tcf-tests}).

\begin{remark}[The reductions for the two classes of tests]\label{rem:N128-plausible}
Appendix~\ref{app:N128} proves all three clauses for both classes. Each computational step computes a classical input to the test and applies the test once. Section~\ref{sec:q-model} bounds the added size by four times the sum of the gate count and output length of the classical circuit. The appendix uses this bound for the permuted keys, the wrapped programs and the count corrections.
\end{remark}

\paragraph{How Part~III uses the hypothesis.} Clause~(P) gives the permutations of Sections~\ref{sec:q-modes} and~\ref{sec:tcf-primitives}. Clauses~(R) and~(C) are the two comparisons of note~128 on which the tests for the two modes rest (Lemma~\ref{lem:q-test} and Section~\ref{sec:tcf-tests}). The rest of the note's argument that Part~III needs is written out there from these clauses, the generator and Lemma~\ref{lem:trees}: the split into two random halves (the note's Lemma~9.2), the test on the two halves (its Lemma~9.3), putting samplers on pseudorandom coins (its Lemma~9.4) and the small mixture (its Lemma~9.5). The wrapped program and the test are the note's. Theorem~\ref{thm:Q-tcf} uses \Hyp{hyp:N128} with $\mathcal T$ the class of classical circuits and, for its quantum part, with $\mathcal T=\mathcal Q$; Theorem~\ref{thm:Q-fhe} uses it with $\mathcal T=\mathcal Q$.

\paragraph{What note~132 states.} In note~132, circuits have arbitrary gates of fan-in at most two, the size of a circuit is its number of gates, and the circuit complexity $\mathrm{size}(h)$ of a function $h$ is the least size of a circuit that computes it~\cite[Section~7]{Note132}. Its Definition~8.2 reads: ``A function $G\colon\{0,1\}^d\to\{0,1\}^t$ is a seed-extending pseudorandom generator for circuits of size $t$ if no circuit of size at most $t$ distinguishes $(i,G(i))$ from $(i,r)$ with advantage more than $1/8$, where $i\in\{0,1\}^d$ and $r\in\{0,1\}^t$ are uniform and independent.''~\cite[Section~8]{Note132}.

\begin{hypothesis}[Lemma~8.4 of~\cite{Note132}]\label{hyp:N132}\leanref{hyp:N132}
The following statement, Lemma~8.4 of \emph{Perfect correctness from subexponential security}, holds, with circuits, size and $\mathrm{size}(h)$ as in that note: ``There is an integer $a$ with the following property. Given $t\ge\ell\ge2$ and the truth table of $h\colon\{0,1\}^\ell\to\{0,1\}$ with $\mathrm{size}(h)\ge t^a$, one can compute in time $2^{O(\ell^2/\log t)}$ the truth table of a seed-extending pseudorandom generator for circuits of size $t$, with seed length $d=O(\ell^2/\log t)$.''
\end{hypothesis}

We use \Hyp{hyp:N132} as the note states it. The lemma is about classical circuits, and Part~III applies it with $t\ge\ell\ge2$, as it requires, so no extension is needed. We write $a_N$ for its integer $a$. Our circuits use a fixed basis of gates of fan-in at most two, so each of them is a circuit in the note's sense of the same size, and the generator's guarantee covers them. The premise, a lower bound $\mathrm{size}(h)\ge t^{a_N}$, is not a statement of the note. Part~III proves it, in Lemmas~\ref{lem:q-perfect} and~\ref{lem:tcf-perfect}: $h$ is the membership function of the image of a generator that is secure against the class of tests at hand, and a small classical circuit for $h$ would give a test in that class that breaks the generator; for $\mathcal Q$, the test comes from the reversible simulation of Section~\ref{sec:q-model}.

\paragraph{A sampler for the split.} We now prove Lemma~\ref{lem:hypergeom}. The sampler draws from a two-sided geometric law on a scale near the spread of $\mathcal H_{M_0,M_1,t}$, and accepts by comparing probabilities, which it computes from logarithms of factorials. Lemma~\ref{lem:logconcave} gives the envelope that makes the comparison valid, and Lemma~\ref{lem:logfact} computes the logarithms. Construction~\ref{con:split} is the sampler, and the proof of Lemma~\ref{lem:hypergeom} follows it.

\begin{lemma}[An envelope for log-concave laws]\label{lem:logconcave}\leanref{lem:logconcave}
Let $f$ be a probability law on a finite integer interval $I$, positive on $I$, with $f(x)^2\ge f(x-1)f(x+1)$ whenever $x-1,x,x+1\in I$, and put $f=0$ outside $I$. Let $x_*\in I$ maximize $f$, and put $P_*=f(x_*)$. Then $f(x_*+d)\le P_*e^{1-P_*|d|}$ for every integer $d$.
\end{lemma}

\begin{proof}
The claim is clear if $x_*+d\notin I$ or $d=0$. By symmetry let $d\ge1$ with $x_*+d\in I$, and put $g=\ln f$ on $I$. By hypothesis the increments $g(x+1)-g(x)$ do not increase with $x$, so $g$ lies above its chords on $I$. With $\theta=(g(x_*)-g(x_*+d))/d$, which is at least $0$ because $x_*$ maximizes $f$, this gives $g(x_*+j)\ge g(x_*)-j\theta$ for $0\le j\le d$. Since $e^{-j\theta}\ge e^{-y\theta}$ for $j\le y\le j+1$,
\[
 1\ge\sum_{j=0}^{d}f(x_*+j)\ge P_*\sum_{j=0}^{d}e^{-j\theta}\ge P_*\int_0^{d}e^{-y\theta}\,dy .
\]
If $\theta=0$, the integral is $d$, so $P_*d\le1$ and $f(x_*+d)\le P_*\le P_*e^{1-P_*d}$. Otherwise put $\eta=d\theta>0$. The integral is $d(1-e^{-\eta})/\eta$, so $P_*d\le\eta/(1-e^{-\eta})\le1+\eta$; the last inequality is $1+\eta\le e^\eta$ rearranged. Hence $f(x_*+d)=P_*e^{-\eta}\le P_*e^{1-P_*d}$.
\end{proof}

\begin{lemma}[Logarithms of factorials]\label{lem:logfact}\leanref{lem:logfact}
There is an algorithm that, given integers $N\ge0$ and $r\ge1$, outputs a rational number within $2^{-r}$ of $\ln(N!)$, in time polynomial in $r$ and $\log(N+2)$.
\end{lemma}

\begin{proof}
Put $J=r+1$ and $y=N+1+J$. Since $\Gamma(y)=N!\prod_{i=1}^{J}(N+i)$,
\[
 \ln(N!)=\ln\Gamma(y)-\sum_{i=1}^{J}\ln(N+i).
\]
By Stirling's series~\cite[Eq.~(5.11.1)]{DLMF},
\[
 \ln\Gamma(y)=\Bigl(y-\frac12\Bigr)\ln y-y+\frac12\ln(2\pi)+\sum_{j=1}^{J-1}\frac{B_{2j}}{2j(2j-1)y^{2j-1}}+R,
\]
where the $B_{2j}$ are Bernoulli numbers and, since $y$ is real and positive, $|R|$ is at most the first omitted term, $|B_{2J}|/(2J(2J-1)y^{2J-1})$~\cite[\S5.11(ii)]{DLMF}. By Euler's formula $|B_{2J}|=2(2J)!\,\zeta(2J)/(2\pi)^{2J}$~\cite[Eq.~(25.6.2)]{DLMF}, and $\zeta(2J)\le\zeta(2)<2$, so $|B_{2J}|\le4(J/\pi)^{2J}$. As $y>J$ and $\pi^2>8$,
\[
 |R|\le\frac{4J}{2J(2J-1)}\Bigl(\frac{J}{y}\Bigr)^{2J-1}\pi^{-2J}\le2\pi^{-2J}<2^{1-3J}\le2^{-r-2}.
\]
The algorithm computes the other terms within $2^{-r-2}$ in total. The Bernoulli numbers satisfy $B_0=1$ and $\sum_{i=0}^{n}\binom{n+1}{i}B_i=0$ for $n\ge1$~\cite[Eq.~(24.5.3), with $n+1$ in place of $n$]{DLMF}. By induction on $n$, this recurrence shows that $(n+1)!\,B_n$ is an integer, because $n!/(i+1)!$ is an integer for $i<n$, and that $|B_n|\le(n+1)^n$, because $\sum_{i=0}^{n+1}\binom{n+1}{i}n^i=(n+1)^{n+1}$. So $B_2,\dots,B_{2J-2}$, and then the finite sum, are computed exactly, with numbers whose bit length is polynomial in $r$ and $\log(N+2)$. It remains to compute $\ln y$, the $J$ numbers $\ln(N+i)$ and $\frac12\ln(2\pi)$, each within $2^{-r-3}/(y+J+1)$, which keeps their total contribution to the error below $2^{-r-3}$. For a positive rational $v$ of $\beta$ bits, write $v=2^{\nu}v'$ with an integer $\nu$, $|\nu|\le\beta$, and $1\le v'<2$. Then $\ln v=\nu\ln2+\ln v'$, and $\ln u=2\sum_{i\ge0}\varpi^{2i+1}/(2i+1)$ with $\varpi=(u-1)/(u+1)\in[0,1/3]$, for $u=v'$ and $u=2$. Truncating after $K$ terms leaves an error below $9^{-K}$, so $K$ polynomial in the precision and in $\log\beta$ suffices, and the truncated sums are rationals of polynomially many bits. For $\frac12\ln(2\pi)$, Machin's formula $\pi=16\arctan(1/5)-4\arctan(1/239)$ and the series $\arctan x=\sum_{i\ge0}(-1)^ix^{2i+1}/(2i+1)$, each truncated after $K\ge2$ terms, give a rational $\tilde\pi\ge3$ with $|\tilde\pi-\pi|<4\cdot25^{-K}\le2^{-K}$; then $|\ln(2\tilde\pi)-\ln(2\pi)|\le2^{-K}/3$, and $\ln(2\tilde\pi)$ is computed as above. Brent~\cite{Brent76} gives faster methods for both. All steps take time polynomial in $r$ and $\log(N+2)$, and the total error is below $2^{-r}$.
\end{proof}

\begin{construction}[The sampler]\label{con:split}\leanref{con:split}
The input is $M_0$, $M_1$, $t$ and $\kappa$ as in Lemma~\ref{lem:hypergeom}, with $M=M_0+M_1$. Write $\mathcal H=\mathcal H_{M_0,M_1,t}$ and $I=\{x:\max(0,t-M_1)\le x\le\min(t,M_0)\}$. Put
\[
 N_{\mathrm{tr}}=48(\kappa+2),\qquad\ell_b=\kappa+6,\qquad\ell_o=\lceil\log(4M+4)\rceil,\qquad\ell_u=\kappa+3+\lceil\log N_{\mathrm{tr}}\rceil,
\]
and $\ell_{\mathrm{sp}}(\kappa,M)=N_{\mathrm{tr}}(1+\ell_b+\ell_o+\ell_u)$. The coins $\varrho$ are cut into $N_{\mathrm{tr}}$ blocks of $1+\ell_b+\ell_o+\ell_u$ bits.
\begin{enumerate}
\item \emph{Mode.} Let $x_*=\lfloor(M_0+1)(t+1)/(M+2)\rfloor$, replaced by the nearer end of $I$ if it lies outside $I$.
\item \emph{Scale.} Compute a rational $\hat\ell$ with $|\hat\ell-\ln\mathcal H(x_*)|\le9\cdot2^{-7}<1/8$, by Lemma~\ref{lem:logfact} with $r=7$ for each of the nine factorials in $\mathcal H(x_*)$. Fix a rational $\lambda_2$ with $|\lambda_2-\ln2|\le1/(16(\ell_o+2))$, let $j\ge0$ be the least integer with $j\lambda_2\ge-\hat\ell+1/16$, and put $w=2^j$.
\item \emph{Trials.} For each block $(s,c_1\cdots c_{\ell_b},o',u')$ in turn:
 \begin{enumerate}[label=(\alph*)]
 \item if $c_1=\dots=c_{\ell_b}=1$, the trial fails; otherwise let $i<\ell_b$ be the number of leading ones, so that $c_{i+1}=0$;
 \item let $o\in\{0,\dots,w-1\}$ have the last $j$ bits of $o'$ as its binary digits, and put $d=iw+o$ if $s=0$ and $d=-(iw+o+1)$ if $s=1$;
 \item if $x_*+d\notin I$, the trial fails; otherwise compute a rational $\hat\alpha\in[0,1]$ within $2^{-\ell_u}$ of
 \[
  \alpha(d)=\frac{2^{i}\,w\,e^{\hat\ell}}{9}\cdot\frac{\mathcal H(x_*+d)}{\mathcal H(x_*)},
 \]
 as described in the proof of Lemma~\ref{lem:hypergeom}; if $u'<2^{\ell_u}\hat\alpha$, reading $u'$ as an integer, output $x_*+d$ and stop.
 \end{enumerate}
\item If every trial fails, output $x_*$.
\end{enumerate}
\end{construction}

\begin{proof}[Proof of Lemma~\ref{lem:hypergeom}]
We show that Construction~\ref{con:split} has the properties of the lemma. Its output is $x_*$ or a point $x_*+d$ of $I$, so it always lies in $I$, and $\ell_{\mathrm{sp}}$ has the stated form.

\emph{The mode.} For $x,x+1\in I$, the ratio $\mathcal H(x+1)/\mathcal H(x)=(M_0-x)(t-x)/((x+1)(M_1-t+x+1))$ does not increase with $x$, so $\mathcal H$ satisfies the hypothesis of Lemma~\ref{lem:logconcave}. Expanding shows that the ratio is at least $1$ exactly when $(x+1)(M+2)\le(M_0+1)(t+1)$. So on $I$, $\mathcal H$ does not decrease up to $\lfloor(M_0+1)(t+1)/(M+2)\rfloor$ and decreases after it, and $x_*$ maximizes $\mathcal H$. Put $P_*=\mathcal H(x_*)$. Then $P_*\ge1/|I|\ge1/(M+1)$.

\emph{The scale.} Put $\hat P=e^{\hat\ell}$, so $e^{-1/8}P_*\le\hat P\le e^{1/8}P_*$. At $j'=\ell_o+1$ we have $j'\ln2\ge\ln(M+1)+3\ln2$ and $-\hat\ell+1/16\le\ln(M+1)+3/16$, so $j'\lambda_2\ge-\hat\ell+1/16$; hence $j\le\ell_o+1$, and $|j''\lambda_2-j''\ln2|<1/16$ for all $j''\le j$. The choice of $j$ then gives $j\ln2\ge-\hat\ell$, and, if $j\ge1$, $(j-1)\ln2<-\hat\ell+1/8$; if $j=0$, then $\hat\ell\ge1/16$ and $\hat P\le e^{1/8}$. In all cases $1\le w\hat P\le2e^{1/8}<3$. Consequently $w\le3e^{1/8}(M+1)<2^{\ell_o}$, so $j<\ell_o$, and $wP_*\ge e^{-1/8}>\ln2$.

\emph{One trial.} The bit $s$ and the number $o$ are uniform, $i$ takes each value below $\ell_b$ with probability $2^{-i-1}$, and the three are independent. The map $(s,i,o)\mapsto d$ is a bijection onto $\mathcal W=\{-\ell_bw,\dots,\ell_bw-1\}$, and $|d|\ge iw$. So each $d\in\mathcal W$ is drawn with probability $2^{-i-2}/w$. By Lemma~\ref{lem:logconcave} and $wP_*>\ln2$, $\mathcal H(x_*+d)/P_*\le e^{1-P_*|d|}\le e\,2^{-i}$, so $\alpha(d)\le e/3<1$. Call a trial \emph{ideal} if it accepts with probability exactly $\alpha(d)$. An ideal trial outputs $x_*+d$ with probability $(2^{-i-2}/w)\,\alpha(d)=\gamma\,\mathcal H(x_*+d)$, where $\gamma=\hat P/(36P_*)$, for each $d\in\mathcal W$ with $x_*+d\in I$, and fails otherwise.

\emph{The tail.} Let $\epsilon_{\mathrm{tl}}$ be the mass of $\mathcal H$ outside $x_*+\mathcal W$. Every $d\notin\mathcal W$ has $|d|\ge\ell_bw$. By Lemma~\ref{lem:logconcave}, $P_*\le1$, $P_*/(1-e^{-P_*})\le1+P_*$ and $e^{-e^{-1/8}}<1/2$,
\[
 \epsilon_{\mathrm{tl}}\le2P_*\sum_{y\ge\ell_bw}e^{1-P_*y}=\frac{2eP_*\,e^{-P_*\ell_bw}}{1-e^{-P_*}}\le4e\,e^{-e^{-1/8}\ell_b}\le4e\,2^{-\kappa-6}<2^{-\kappa-2}.
\]

\emph{The ideal sampler.} With ideal trials, an accepting trial outputs a sample of $\mathcal H$ conditioned on $x_*+\mathcal W$, whatever the earlier trials did, and a trial accepts with probability $\gamma(1-\epsilon_{\mathrm{tl}})\ge e^{-1/8}(7/8)/36\ge1/48$. So the output is within $(1-1/48)^{N_{\mathrm{tr}}}\le e^{-\kappa-2}<2^{-\kappa-2}$ of $\mathcal H$ conditioned on $x_*+\mathcal W$, which is within $\epsilon_{\mathrm{tl}}<2^{-\kappa-2}$ of $\mathcal H$.

\emph{The actual sampler.} An actual trial accepts $d$ with probability $\lceil2^{\ell_u}\hat\alpha\rceil/2^{\ell_u}$, within $2^{1-\ell_u}$ of $\alpha(d)$. So the law of its outcome, an output or a failure, is within $2^{1-\ell_u}$ of that of an ideal trial. The trials use disjoint blocks of coins, so replacing them one at a time moves the output law by at most $N_{\mathrm{tr}}2^{1-\ell_u}\le2^{-\kappa-2}$. The total distance is below $3\cdot2^{-\kappa-2}<2^{-\kappa}$.

\emph{Computing $\hat\alpha$, and the time.} The factorials of $M_0$, $M_1$, $M$, $t$ and $M-t$ cancel in the ratio, so $\Lambda=\ln\alpha(d)$ is $(i+j)\ln2+\hat\ell-\ln9$ plus a signed sum of eight logarithms of factorials. Lemma~\ref{lem:logfact} with $r=\ell_u+5$, and $\ln2$ and $\ln9$ within $2^{-\ell_u-5}/(i+j+1)$, give $\hat\Lambda$ within $2^{-\ell_u-1}$ of $\Lambda$, where $\Lambda<0$. If $\hat\Lambda<-\ell_u-1$, put $\hat\alpha=0$; then $\alpha(d)<e^{-\ell_u-1/2}<2^{-\ell_u}$. Otherwise compute $e^{\min(\hat\Lambda,0)}$ within $2^{-\ell_u-1}$ by its Taylor series, truncated after $O(\kappa+\log N_{\mathrm{tr}})$ terms, and clip the result to $[0,1]$; since the exponential is $1$-Lipschitz on $(-\infty,0]$, this $\hat\alpha$ is within $2^{-\ell_u}$ of $\alpha(d)$. All numbers involved have bit length polynomial in $\kappa$ and $\log(M+2)$, so each step, and the whole sampler, takes time polynomial in $\kappa$ and $\log(M+2)$.
\end{proof}

\subsection{Obfuscation and generators with exponential security}\label{sec:prelim-plus}

The rest of this section prepares Part~II. Theorem~\ref{thm:I} builds FHE from three ingredients: an obfuscator with exponential security, a generator with exponential security, and a hidden lossy map (Section~\ref{sec:fam-primitive}). This subsection defines the first two (Definitions~\ref{def:iOplus} and~\ref{def:prgplus}). It also quotes the theorem of~\cite{Note22} at constant noise as \Hyp{hyp:O2}, and shows that the obfuscators of Hypotheses~\ref{hyp:O1} and~\ref{hyp:O2} meet Definition~\ref{def:iOplus} (Lemma~\ref{lem:padding-plus} and Remark~\ref{rem:iOplus-sources}). Section~\ref{sec:fam-lpn} states the forms of the LPN statement in Table~\ref{tab:forms}.

\paragraph{Why exponential security.} Part~II obfuscates programs padded to a size $v$ that can be much smaller than $\lambda$. For the form of row~1 of Table~\ref{tab:forms}, for example, $v$ is polynomial in $h=\lceil\log(\lambda+2)\rceil$ (Section~\ref{sec:fam-f1}). The reductions of Part~II have size polynomial in $\lambda$, which then exceeds every fixed polynomial in $v$. So the security clause of Definition~\ref{def:iO}, whose adversaries have size polynomial in $v$, does not cover them. We ask instead for security against tests of size exponential in a power of $v$. Otherwise we keep the conventions of Definition~\ref{def:iO}: a circuit given to the obfuscator has total size at most $v$ (Section~\ref{sec:conventions}), and the security clause compares circuits with the same numbers of inputs and outputs. Part~II also needs explicit bounds on the time of the obfuscator, on the length of its output and on the time to evaluate that output, because it obfuscates programs that run other obfuscated programs.

\begin{definition}[Obfuscation with exponential security]\label{def:iOplus}\leanref{def:iOplus}
Let $T_O\colon\N\to[1,\infty)$ be nondecreasing, and let $c_O\in(0,1]$. An \emph{obfuscator with exponential security}, with time bound $T_O$ and exponent $c_O$, is a uniform probabilistic algorithm $\Obf$ that, on input $1^v$ and a circuit $C$ of total size at most $v$, outputs a circuit $\Obf(1^v,C;r)$ with as many inputs and outputs as $C$; here $r$ denotes its coins. Write $\zeta(v)=2^{-v}$ and $\varepsilon(v)=2^{1-v^{c_O}}$. We require the following three properties.
\begin{itemize}
\item \emph{Time and format.} For every $v\ge1$ and every circuit $C$ of total size at most $v$, the algorithm $\Obf$ runs in time at most $T_O(v)$. Its output is written as a string whose length depends only on $v$ and on the numbers of inputs and outputs of $C$, and is at most $T_O(v)$. One fixed deterministic algorithm computes $\Obf(1^v,C;r)(x)$ from $1^v$, the written output and $x$ in time at most $T_O(v)$.
\item \emph{Correctness over the coins.} For all large $v$ and every circuit $C$ of total size at most $v$,
\[
 \Pr_r\bigl[\exists x:\ \Obf(1^v,C;r)(x)\ne C(x)\bigr]\le\zeta(v).
\]
\item \emph{Security.} For all large $v$ the following holds. Let $C_0$ and $C_1$ be circuits of total size at most $v$, with the same numbers of inputs and the same numbers of outputs, such that $C_0(x)=C_1(x)$ for every input $x$. Then every test of size at most $2^{v^{c_O}}$ distinguishes $\Obf(1^v,C_0)$ from $\Obf(1^v,C_1)$ with advantage at most $\varepsilon(v)$.
\end{itemize}
\end{definition}

A test here is a circuit over the fixed basis, as in Section~\ref{sec:conventions}: fixed strings in it cost no gates, and random bits give it no extra power. The threshold for ``large $v$'' is one for all circuits and all tests. Unlike Definition~\ref{def:iO}, the security clause does not ask $C_0$ and $C_1$ to have the same total size; Lemma~\ref{lem:padding-plus} does not need it.

\paragraph{The hypothesis at constant noise.} We quote the note at the version listed in the bibliography~\cite{Note22}, as for \Hyp{hyp:O1}.

\begin{hypothesis}[Theorem~1.2(a) of~\cite{Note22}]\label{hyp:O2}\leanref{hyp:O2}
The following statement, part~(a) of Theorem~1.2 of \emph{Obfuscation from LPN Alone}, holds: ``There is a constant $A$ with the following property. Consider LPN with $2^{(\log D)^A}$ samples, at any constant noise rate below $1/2$. (a) If it is subexponentially hard, then there is an obfuscator as in Theorem~1.1, but with running time $2^{O((\log\lambda)^A)}$.''
Here LPN samples and subexponential hardness are as in \Hyp{hyp:O1}, and Theorem~1.1 is the statement that \Hyp{hyp:O1} quotes. The obfuscator is that of the note's subexponential conclusion~(d), for $(\lambda,\lambda)$, ``with time and size $2^{O((\log\lambda)^A)}$ in place of polynomial time and size''~\cite[Definition~7.1, Corollary~7.5(b), and the proof of Theorems~1.1 and~1.2]{Note22}.
\end{hypothesis}

We omit the sentence of part~(a) on quantum adversaries, and part~(b), which concerns encryption. Three points of reading remain.

\emph{The exponent.} If the quoted statement holds for a constant $A$, it holds for every $A'\ge A$. Indeed, LPN with $2^{(\log D)^{A'}}$ samples is subexponentially hard only if LPN with $2^{(\log D)^{A}}$ samples is, since a test may ignore samples, and $2^{O((\log\lambda)^A)}$ is also $2^{O((\log\lambda)^{A'})}$. So, under \Hyp{hyp:O2}, there is a least natural number $A$ for which the statement holds. We call it $A_*$, the \emph{sample exponent} of \Hyp{hyp:O2}. If \Hyp{hyp:O2} fails, we put $A_*=0$, so that Definition~\ref{def:fam1} below is defined in all cases; Theorem~\ref{thm:B} then makes no claim for the forms at constant noise.

\emph{The premise.} We use the noise rate $2^{-16}$. When $2^{(\log D)^{A_*}}$ is not an integer we give its ceiling, which is at least the count under any rounding; at $D=2^x$ the count is exactly $2^{x^{A_*}}$. In the notation of Definition~\ref{def:lpn}, the hypothesis of the quoted statement at rate $2^{-16}$ then follows from
\[
 P_*:\quad\text{for some }\varepsilon>0,\quad\LPNt{2^{-16}}{\bigl\lceil2^{(\log n)^{A_*}}\bigr\rceil}{2^{n^\varepsilon}}{2^{-n^\varepsilon}},
\]
for the reasons given after \Hyp{hyp:O1}: the note's samples are the bits of $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ in another order, and the sizes of the note's circuits and of ours are within a constant factor of each other, which a smaller $\varepsilon$ absorbs.

\emph{The obfuscator.} We read conclusion~(d) as in Section~\ref{sec:obf}, with time at most $2^{c(\log(\lambda+2))^{A_*}}$, for a constant $c$, in place of polynomial time. That is, one deterministic machine computes $\mathrm{Obf}$ and $\mathrm{Eval}$, with the coins as part of the input, within this time; so the coins and the obfuscations have at most this length. The bound $2^{O((\log\lambda)^{A_*})}$ holds for large $\lambda$, and a larger $c$ covers the finitely many other values.

\paragraph{From the note's obfuscator to Definition~\ref{def:iOplus}.} Lemma~\ref{lem:padding} turns the obfuscator of conclusion~(d) into one for Definition~\ref{def:iO}, at the note's parameter $\lambda=v$. For Definition~\ref{def:iOplus} with $c_O=1$, a test of size $2^v$ composed with the translation of Lemma~\ref{lem:padding} can have more than $2^v$ gates, so the note's guarantee at $\lambda=v$ does not cover it. We therefore run the same translation at $\lambda=v+1$. The next lemma covers both time bounds, polynomial (for \Hyp{hyp:O1}) and quasi-polynomial (for \Hyp{hyp:O2}).

\begin{lemma}[Padding, with exponential security]\label{lem:padding-plus}\leanref{lem:padding-plus}
Let $(\mathrm{Obf},\mathrm{Eval})$ be a pair with the properties of conclusion~(d) of~\cite{Note22}, as read in Section~\ref{sec:obf}, except that its time bound is (i)~a polynomial in $\lambda$, or (ii)~$2^{c(\log(\lambda+2))^{A}}$ for constants $c$ and $A$. For a circuit $C$ of total size at most $v$, with $l$ inputs and $m$ outputs, let $\Obf(1^v,C;r)$ be computed by the three steps of Lemma~\ref{lem:padding} with $v+1$ in place of $v$. That is, $f_C\colon\F^{v+1}\to\F^{v+1}$ is $f_C(x)=(C(x_1,\dots,x_l),0^{v+1-m})$, $g_C\in\mathrm{Desc}(v+1,v+1,v+1)$ describes it, $\hat g=\mathrm{Obf}(g_C;r)$ with the security parameter $\lambda=v+1$, and the output is $\hat C=\Theta_{v+1,l,m}(\hat g)$, which on $x\in\F^l$ outputs the first $m$ bits of $\mathrm{Eval}(\hat g,(x,0^{v+1-l}))$. For integers $B\ge1$ and $v\ge1$ put $Q_B(v)=(v+2)^B$ in case~(i) and $Q_B(v)=2^{B\lceil\log(v+2)\rceil^B}$ in case~(ii). Then there is an integer $B_1$ such that, for every integer $B\ge B_1$, $\Obf$ is an obfuscator with exponential security with exponent $c_O=1$ and time bound $T_O=Q_B/4$ (Definition~\ref{def:iOplus}). Moreover, $Q_B(v)/4$ is at least the length of the written form of every circuit of total size at most $v$.
\end{lemma}

\begin{proof}
Put $\lambda=v+1$ and $A'=\max(1,\lceil A\rceil)$ in case~(ii). In the simulation of Lemma~\ref{lem:padding}, use the integer time bound $(\lambda+2)^{D_{\mathrm{Ev}}}$ in case~(i) and $2^{D_{\mathrm{Ev}}\lceil\log(\lambda+2)\rceil^{A'}}$ in case~(ii), for a fixed integer $D_{\mathrm{Ev}}$ large enough to bound the evaluation time and input length there. A circuit of total size at most $v$ fits the three steps of that lemma at $\lambda$. Its proof shows that $\Obf$ is uniform, that $\hat C$ has $l$ inputs, $m$ outputs and $c_1c_0T_{\mathrm{Ev}}(\lambda)^2$ gates, and that $\hat C=\Theta_{\lambda,l,m}(\hat g)$ for a deterministic map $\Theta_{\lambda,l,m}$ that depends only on $(\lambda,l,m)$. The written length of $\hat C$ therefore depends only on $(v,l,m)$.

We make the circuit-list convention explicit. The written output of $\Theta_{\lambda,l,m}$ gives the numbers of inputs, outputs and gates in self-delimiting binary form, then the gates with their wire indices, then the output wires. The indices have a common width determined by the three numbers. To check this form, read the header, check the gate types and the lengths and counts of the fields, and compare each index with the largest available wire index. The comparison and the update of that largest index take time linear in the field width. The counts of remaining gates and outputs are binary counters, which take amortized constant time per decrement after reading the header. The check also reads the two arities and takes time linear in the string length plus one, including on a string that ends in an incomplete field.

\emph{Time and format.} Let $T_1(v)$ bound the running time of $\Obf$ on circuits of total size at most $v$, the length and gate-by-gate evaluation time of its outputs, and the written length of its input circuits. Include in $T_1(v)$ the input length and worst-case running time of the writer $\Theta_{\lambda,l,m}$, over all strings in the fixed output space of the note's obfuscator and all $l,m\le v$. The writer constructs the circuit for the fixed $T_{\mathrm{Ev}}(\lambda)$-step simulation, substitutes the bits of its input string as constants and writes the resulting circuit in the format above. Its time is polynomial in $T_{\mathrm{Ev}}(\lambda)$ for every string of that length, by~\cite[Lemma~12.51(b) and Remark~12.52]{Note18}. Computing $g_C$ takes time polynomial in $v$~\cite[Remark~12.52]{Note18}, and $\mathrm{Obf}$ runs within its time bound at $\lambda$, which we have bounded by $T_{\mathrm{Ev}}(\lambda)$ by increasing $D_{\mathrm{Ev}}$ if needed. Thus we can take $T_1(v)$ to be polynomial in $v$ and in the simulation bound $T_{\mathrm{Ev}}(\lambda)$. Put $y=\lceil\log(v+2)\rceil\ge2$. Since $\lceil\log(\lambda+2)\rceil\le2y$, and a larger constant covers the finitely many small $v$, there is an integer $c'$ with $T_1(v)\le(v+2)^{c'}$ for every $v\ge1$ in case~(i), and $T_1(v)\le2^{c'y^{A'}}$ for every $v\ge1$ in case~(ii). Let $B_1=c'+2$ in case~(i) and $B_1=\max(c'+2,A')$ in case~(ii), and let $B\ge B_1$. In case~(i), $4T_1(v)\le(v+2)^{c'+2}\le Q_B(v)$, since $(v+2)^2\ge4$. In case~(ii), $4T_1(v)\le2^{c'y^{A'}+2}\le2^{(c'+2)y^{A'}}\le2^{By^B}=Q_B(v)$. So $T_1\le Q_B/4$, and $Q_B/4$ is nondecreasing.

\emph{Correctness.} For all large $v$, all coin strings but a fraction $2^{-\lambda}\le2^{-v}$ are correct for the note's obfuscator at $\lambda$. For such coins, $\hat C(x)=C(x)$ for every $x\in\F^l$, as in the proof of Lemma~\ref{lem:padding}.

\emph{Security.} Let $C_0$ and $C_1$ be as in the security clause of Definition~\ref{def:iOplus}, with $l$ inputs and $m$ outputs each. They agree on every input, so $f_{C_0}=f_{C_1}$, and $g_{C_0}$ and $g_{C_1}$ describe the same map. The two outputs are $\Theta_{\lambda,l,m}(\mathrm{Obf}(g_{C_b};r))$ for $b=0,1$. The map $\Theta_{\lambda,l,m}$ is computed by a deterministic algorithm in time at most $T_1(v)$ on inputs of length at most $T_1(v)$, so by~\cite[Lemma~12.51(b)]{Note18} it is computed by a circuit, in note~18's sense, with at most $c_2T_1(v)^2$ gates, for a constant $c_2$. In both cases $T_1(v)^2=2^{o(v)}$. Let $D$ be a test of size at most $2^v$, with its random bits fixed as in Section~\ref{sec:conventions}. Each gate of our basis is a gate in note~18's sense, so $D\circ\Theta_{\lambda,l,m}$ is a circuit in that sense, of size at most $2^v+c_2T_1(v)^2\le2^{v+1}=2^\lambda$ for large $v$, with the same advantage as $D$. Since the note's obfuscator is $2^\lambda$-secure for large $\lambda$, this advantage is at most $2^{-\lambda}=2^{-v-1}\le2^{1-v}$, which is $\varepsilon(v)$ for $c_O=1$.
\end{proof}

\begin{remark}[Where the obfuscator comes from]\label{rem:iOplus-sources}\leanref{rem:iOplus-sources}
\leavevmode
\begin{itemize}
\item \emph{Relation to Definition~\ref{def:iO}.} An obfuscator as in Definition~\ref{def:iOplus} with a polynomial time bound $T_O$ is sub-exponentially secure with correctness over the coins (Definition~\ref{def:iO}), with every constant $0<c<c_O$. The circuits it accepts and its correctness clause are the same. A family of circuits of size polynomial in $v$ has size at most $2^{v^{c_O}}$ for large $v$, and $2^{1-v^{c_O}}\le2^{-v^c}$ once $v^{c_O}-v^c\ge1$. The pairs of Definition~\ref{def:iO} have the same total size, equal numbers of inputs and outputs and equal values, so they are among the pairs of Definition~\ref{def:iOplus}.
\item \emph{Auxiliary input.} Let $(C_0,C_1,z)$ be drawn from a distribution that is independent of the obfuscator's coins, under which $C_0$ and $C_1$ always form a pair as in the security clause of Definition~\ref{def:iOplus}, and $z$ is a string. Then, for all large $v$, every test of size at most $2^{v^{c_O}}$ distinguishes $(C_0,C_1,z,\Obf(1^v,C_0))$ from $(C_0,C_1,z,\Obf(1^v,C_1))$ with advantage at most $\varepsilon(v)$. Indeed, fixing a triple with the largest absolute difference as advice costs no gates (Section~\ref{sec:conventions}), as in Remark~\ref{rem:iO}.
\item \emph{At noise rate $n^{-\delta}$.} The hypothesis of the note's Theorem~1.1, in the form given after \Hyp{hyp:O1}, gives a pair $(\mathrm{Obf},\mathrm{Eval})$ as in conclusion~(d). Lemma~\ref{lem:padding-plus}, case~(i), turns it into an obfuscator as in Definition~\ref{def:iOplus} with $c_O=1$ and $T_O=Q_B/4$ for every large $B$. We fix one such integer $B_O\ge3$ and put $Q(v)=(v+2)^{B_O}$. No form of Table~\ref{tab:forms} depends on this choice.
\item \emph{At constant noise.} Let $B_O$ be the least integer $B\ge2$ with the following property: if \Hyp{hyp:O2} and $P_*$ hold, then there is a pair $(\mathrm{Obf},\mathrm{Eval})$ with the properties of conclusion~(d) and time at most $2^{c(\log(\lambda+2))^{A_*}}$ for a constant $c$, such that the obfuscator that Lemma~\ref{lem:padding-plus}, case~(ii), builds from it meets Definition~\ref{def:iOplus} with $c_O=1$ and $T_O=Q_B/4$. Since $Q_B$ grows with $B$, every $B\ge B_O$ also has the property. If \Hyp{hyp:O2} and $P_*$ hold, Lemma~\ref{lem:padding-plus} gives such a $B$; otherwise $B_O=2$. So $B_O$ depends only on~\cite{Note22} and on whether $P_*$ holds, and it is fixed before any form. Put $Q(v)=2^{B_O\lceil\log(v+2)\rceil^{B_O}}$. The proof of Theorem~\ref{thm:B} derives $P_*$ from the forms of rows~3 and~7 (Section~\ref{sec:fam-corollary}).
\item \emph{The conventions of Theorem~\ref{thm:B}.} Theorem~\ref{thm:B} assumes \Hyp{hyp:O1} or~\ref{hyp:O2} under the conventions of this remark. This means the following. The hypothesis of the note's theorem is read in the form of Definition~\ref{def:lpn} given after \Hyp{hyp:O1}, or as $P_*$; its obfuscator is the pair of conclusion~(d), read as in Section~\ref{sec:obf}, with the quasi-polynomial time bound above in the case of \Hyp{hyp:O2}; and Part~II uses the obfuscator that Lemma~\ref{lem:padding-plus} builds from that pair, with $c_O=1$ and $T_O=Q/4$.
\item \emph{The margin.} Since $T_O=Q/4$, the bound $Q(v)$ is at least four times each of the obfuscation time, the output length and the evaluation time. It also leaves room for the circuits given to the obfuscator. A circuit of total size at most $v$ is a list of at most $v$ gates with two wire indices each, so its written form has $O(v\log(v+2))$ bits, and writing it takes $O(v\log(v+2))$ steps. In both forms of $Q$ we have $Q(v)\ge(v+2)^3$: in the first because $B_O\ge3$, and in the second because, with $y=\lceil\log(v+2)\rceil\ge2$ and $B_O\ge2$, $Q(v)\ge2^{2y^2}\ge(v+2)^{2y}\ge(v+2)^4$. So both quantities are below $Q(v)/4$ for large $v$. Also $Q(v)\ge16$ for every $v\ge1$. Since a larger time bound is still a bound, the obfuscator also meets Definition~\ref{def:iOplus} with $T_O=Q$. Sections~\ref{sec:fam-f1} and~\ref{sec:fam-f2} use this margin to write every output in exactly $Q(v)$ bits, with a field that gives its length.
\end{itemize}
\end{remark}

\paragraph{Generators.} Part~II's generator is Definition~\ref{def:prg} with $t=1/\varepsilon=2^{u^{c_G}}$ at every large seed length $u$, computed by one algorithm for all $u$.

\begin{definition}[Generator with exponential security]\label{def:prgplus}\leanref{def:prgplus}
A \emph{generator with exponential security} is a deterministic algorithm $G$ that maps $\{0,1\}^u$ to $\{0,1\}^{2u}$ for every $u\ge1$, in time polynomial in $u$, together with a constant $c_G\in(0,1]$, such that for all large $u$ its restriction to seeds of length $u$ is $(2^{u^{c_G}},\xi(u))$-secure (Definition~\ref{def:prg}), where $\xi(u)=2^{-u^{c_G}}$. We write $G=(G_0,G_1)$ for its two halves.
\end{definition}

Since $G$ runs in polynomial time, the standard simulation of machines by circuits gives circuits for $G$ on seeds of length $u$ whose numbers of gates $s_G(u)$ are bounded by a polynomial in $u$. So Lemma~\ref{lem:trees} applies to $G$ at every large $u$, with $t=2^{u^{c_G}}$, $\varepsilon=\xi(u)$ and $s_g=s_G(u)$. In Part~II the generator comes from the form of the LPN statement (Theorems~\ref{thm:F1} and~\ref{thm:F2}).

\subsection{The forms of the LPN statement}\label{sec:fam-lpn}

Theorem~\ref{thm:B} assumes one statement of Table~\ref{tab:forms}. This subsection states these forms as instances of Definition~\ref{def:lpn}. Definition~\ref{def:fam1} has the forms of rows~1 to~3, in which a test's advantage is at most the inverse of the size bound. Definition~\ref{def:fam2} has those of rows~4 to~7, in which the advantage may be close to~$1$ but the statement concerns $2^H$ samples and tests of size much larger than $2^H$. Remark~\ref{rem:projection} says when one statement implies another by discarding samples, and Remarks~\ref{rem:fam-gaps} and~\ref{rem:fam-outside} say how the forms relate and what they leave out.

\paragraph{Conventions.} In this subsection $n\ge2$, $x=\lceil\log n\rceil$ and $f=\max\{1,\lceil\log x\rceil\}$. In the forms at noise rate $n^{-\delta}$, the exponent $\delta\in(0,1)$ is rational. The constants and functions of a form are fixed before $n$, and, as in Definition~\ref{def:lpn}, each form is a statement about all large $n$, with a threshold that may depend on them. Every number of samples and every size below is an integer.

\begin{definition}[Forms with a small gap]\label{def:fam1}\leanref{def:fam1}
Let $\delta\in(0,1)$ be rational. The forms of rows~1 to~3 of Table~\ref{tab:forms} are the following statements.
\begin{enumerate}[label=(\alph*)]
\item\label{fam1-pg} For a rational $\kappa\in(0,2^{-10}]$: for every integer $d\ge1$,
\[
 \LPNt{n^{-\delta}}{n^d}{T}{1/T},\qquad T=2^{\lfloor\kappa n^{1-\delta}/x\rfloor}.
\]
\item\label{fam1-ct} $\LPNt{n^{-\delta}}{2^g}{T}{1/T}$ with $T=2^{\lfloor2^{64}n^{1-\delta}/g\rfloor}$, where $g$ follows one of three schedules:
 (i)~$g=\lceil n^\tau\rceil$ for a rational $\tau\in(0,\frac{1-\delta}{2})$;
 (ii)~$g=\lceil x^d\rceil$ for a rational $d>1$;
 (iii)~$g=\lceil n^{(1-\delta)/2}/f\rceil$.
\item\label{fam1-csc} $\LPNt{2^{-16}}{2^G}{T}{1/T}$ with $T=2^{\lfloor2^{64}n/G\rfloor}$, where $G=x^{\max(2,\lceil\log x\rceil)}$, or $G=x^d$ for an integer $d\ge2$ with $d>A_*$. Here $A_*$ is the sample exponent of \Hyp{hyp:O2}.
\end{enumerate}
\end{definition}

\begin{definition}[Forms with a large gap]\label{def:fam2}\leanref{def:fam2}
Let $\delta\in(0,1)$ be rational. The forms of rows~4 to~7 of Table~\ref{tab:forms} are the following statements.
\begin{enumerate}[label=(\alph*)]
\item\label{fam2-pm} For a function $\rho$ from the integers $n\ge2$ to the positive integers that is nondecreasing, unbounded and computable in time polynomial in $n$:
\[
 \LPNt{n^{-\delta}}{2^H}{2^{\rho(n)H}}{1-2^{-H}},\qquad H=\lceil2^{72}n^{(1-\delta)/2}\rceil.
\]
\item\label{fam2-ctp} $\LPNt{n^{-\delta}}{2^H}{2^{3H}}{1-2^{-H}}$ with $H=\lceil2^{70}n^{(1-\delta)/2}f\rceil$.
\item\label{fam2-nl} For an integer function $F$ computable in time polynomial in $n$, with $F(n)\to\infty$ and $1\le F(n)\le x$ for every $n\ge2$:
\[
 \LPNt{n^{-\delta}}{2^H}{2^{H+H'}}{1-2^{-2^{\max(0,H-H')}}},\qquad H=\lceil2^{72}n^{(1-\delta)/2}F\rceil,\quad H'=\lceil2^{69}n^{(1-\delta)/2}\sqrt F\rceil.
\]
\item\label{fam2-gp} For a rational $\alpha\in(\frac{1-\delta}{2},1-\delta)$: $\LPNt{n^{-\delta}}{2^H}{2^{3H}}{1-2^{-H}}$ with $H=\lceil n^\alpha\rceil$.
\item\label{fam2-ch} $\LPNt{2^{-16}}{2^H}{2^{3H}}{1-2^{-H}}$ with $H=\lceil n/2^{\lceil\sqrt x\rceil}\rceil$, or $H=\lceil n^\alpha\rceil$ for a rational $\alpha$ with $\frac{B_O}{B_O+1}<\alpha<1$. Here $B_O$ is the constant of Remark~\ref{rem:iOplus-sources} at constant noise.
\end{enumerate}
\end{definition}

The rows of Table~\ref{tab:forms} are these forms: row~1 is Definition~\ref{def:fam1}\ref{fam1-pg}, row~2 is Definition~\ref{def:fam1}\ref{fam1-ct}, row~3 is Definition~\ref{def:fam1}\ref{fam1-csc}, row~4 is Definition~\ref{def:fam2}\ref{fam2-pm}, row~5 consists of Definition~\ref{def:fam2}\ref{fam2-ctp} and~\ref{fam2-gp}, row~6 is Definition~\ref{def:fam2}\ref{fam2-nl}, and row~7 is Definition~\ref{def:fam2}\ref{fam2-ch}. The constants $\delta$, $\kappa$, $\tau$, $d$, $\alpha$ and the functions $\rho$ and $F$ are those of the form; $A_*$ and $B_O$ are fixed by~\cite{Note22} before any form.

\begin{remark}[Projection]\label{rem:projection}\leanref{rem:projection}
Let $p$ be a noise rate, and suppose that $m'\le m$, $S'\le S$ and $\varepsilon'\ge\varepsilon$ for all large $n$. Then $\LPNt{p}{m}{S}{\varepsilon}$ implies $\LPNt{p}{m'}{S'}{\varepsilon'}$. Indeed, the first $m'$ rows of $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ and of $(\mathbf{A},\mathbf{u})$ have the laws of the two sides of the statement with $m'$ samples. A circuit of size at most $S'(n)$ that reads these rows is also a circuit for $m$ samples, since inputs that it does not read cost no gates, and its advantage is the same, so at most $\varepsilon(n)\le\varepsilon'(n)$. So a result that assumes a form also holds under any statement that implies the form in this way. Two readings of Table~\ref{tab:forms} use this.
\begin{itemize}
\item \emph{Row~1 with a real $d$.} For a real $d\ge1$, $\lfloor n^d\rfloor\le n^{\lceil d\rceil}$, so the statement of Definition~\ref{def:fam1}\ref{fam1-pg} for every integer $d\ge1$ implies the same statement for every real $d\ge1$.
\item \emph{Row~4 with a real $\rho$.} Let $\rho$ be real-valued, nondecreasing and unbounded, and let rationals $r_t$ with $|r_t-\rho(t)|\le1/4$ be computable from $t$ in time polynomial in $t$. Put $\rho_0(n)=\max(\{1\}\cup\{\lfloor r_t-1/4\rfloor:2\le t\le n\})$. Then $\rho_0$ takes positive integer values, is nondecreasing and is computable in time polynomial in $n$. For $t\le n$, $\lfloor r_t-1/4\rfloor\le\rho(t)\le\rho(n)$, and $\rho(n)\ge1$ for large $n$, so $\rho_0(n)\le\rho(n)$ for large $n$. Also $\rho_0(n)\ge\lfloor r_n-1/4\rfloor>\rho(n)-3/2$, so $\rho_0$ is unbounded. Since $2^{\rho_0(n)H}\le2^{\rho(n)H}$ for large $n$, the statement of row~4 with $\rho$ implies Definition~\ref{def:fam2}\ref{fam2-pm} with $\rho_0$.
\end{itemize}
\end{remark}

\begin{remark}[How the forms relate]\label{rem:fam-gaps}
Write $a=\log m$ and $b=\log S$ for the logarithms of the number of samples and of the size of a form.
\begin{itemize}
\item \emph{Rows~1 and~2.} Here the gap is $2^{-b}$. In row~1, $(a,b)=(d\log n,\lfloor\kappa n^{1-\delta}/x\rfloor)$ for each fixed $d$; in row~2, $(a,b)=(g,\lfloor2^{64}n^{1-\delta}/g\rfloor)$ for the three schedules. So $ab/n^{1-\delta}$ tends to $\kappa d$ in row~1 and to $2^{64}$ in row~2: both forms trade samples for size, at a product of order $n^{1-\delta}$. In row~1 the limit grows with $d$, so no one constant bounds it for all $d$.
\item \emph{Counts between the schedules.} The listed counts leave gaps. Between $n^d$ (row~1) and $2^{\lceil x^d\rceil}$ with $d>1$ (schedule~(ii)) lie counts such as $2^{\lceil x\log x\rceil}$; between schedules~(ii) and~(i), counts such as $2^{2^{\lceil\sqrt x\rceil}}$; and between schedules~(i) and~(iii), counts such as $2^{\lceil n^{(1-\delta)/2}/x\rceil}$. Indeed, $d\log n=o(x\log x)$ for every $d$, $\log x=o(x^{d-1})$ for every $d>1$, $d\log x=o(\sqrt x)$, $\sqrt x=o(x)$ and $f=o(x)$. A statement at such a count implies a listed form only if Remark~\ref{rem:projection} or another argument applies. For example, with the size and gap of row~1, the count $2^{\lceil x\log x\rceil}$ implies row~1, because $n^d\le2^{dx}\le2^{\lceil x\log x\rceil}$ once $\log x\ge d$.
\item \emph{Rows~4 to~7.} Here the gap is $1-2^{-a}$, except in row~6, where it is $1-2^{-2^{\max(0,H-H')}}$. Projection needs at least the number of samples and the size, and at most the gap, of a listed form at the same noise rate. So more samples alone do not suffice: with $H$ as in row~4, $\LPNt{n^{-\delta}}{2^{H+1}}{S}{1-2^{-(H+1)}}$ implies row~4 by projection for no $S$, since its gap exceeds $1-2^{-H}$.
\item \emph{Implications with proofs.} The form of Definition~\ref{def:fam2}\ref{fam2-gp} implies that of Definition~\ref{def:fam2}\ref{fam2-ctp} (Lemma~\ref{lem:f2-gp}), and the form of Definition~\ref{def:fam2}\ref{fam2-ctp} implies that of Definition~\ref{def:fam1}\ref{fam1-ct} at schedule~(iii) (Lemma~\ref{lem:f2-ctp}).
\end{itemize}
\end{remark}

\begin{remark}[What the forms leave out]\label{rem:fam-outside}
Theorem~\ref{thm:B} is stated for the forms of Definitions~\ref{def:fam1} and~\ref{def:fam2}, with their constants fixed. It also covers every statement that implies one of these forms, for instance by Remark~\ref{rem:projection} or by Lemmas~\ref{lem:f2-gp} and~\ref{lem:f2-ctp}. We make no claim for other statements, such as one at a count between the listed schedules, or one whose gap exceeds that of every listed form with its number of samples, unless it implies a listed form. In the two forms at constant noise, the conditions $d>A_*$ in Definition~\ref{def:fam1}\ref{fam1-csc} and $\alpha>B_O/(B_O+1)$ in Definition~\ref{def:fam2}\ref{fam2-ch} refer to constants that \Hyp{hyp:O2} fixes, through Remark~\ref{rem:iOplus-sources}, before the form is chosen.
\end{remark}

\subsection{Grouping samples}\label{sec:fam-grouping}

The forms of Definition~\ref{def:fam2} bound the advantage of a test only by $1-2^{-J}$, for some $J$, but they do so for $2^H$ samples and for tests of size much larger than $2^H$. The premises of Hypotheses~\ref{hyp:O1} and~\ref{hyp:O2}, and several steps of Part~II, ask for a small advantage on fewer samples. The next lemma turns the first kind of statement into the second. A test with advantage $\varepsilon'$ on $m$ samples, run on many independent instances of $m$ samples, tells the two cases apart with probability close to~$1$, by a threshold on the number of instances it accepts. One long instance splits into groups of $m$ samples, but the groups share the secret; adding a fresh uniform offset to the secret of each group makes them independent. Sections~\ref{sec:fam-f2} and~\ref{sec:fam-corollary} and Appendix~\ref{app:hlm} use the lemma.

Let $c_\oplus$ be the least integer $c\ge1$ such that every function of two bits is computed by at most $c$ gates of the basis fixed in Section~\ref{sec:conventions}. For the basis of all gates of fan-in at most two, $c_\oplus=1$. For every complete basis of gates of fan-in at most two, $c_\oplus\le12$. Indeed, if every gate of the basis were monotone, or every gate were affine over~$\F$, then so would be every function that a circuit computes, since the input wires and the constant wires are both; so the basis has a gate $g$ that is not monotone and a gate $g'$ that is not affine. There are inputs $a\le b$ with $g(a)=1$ and $g(b)=0$; raising the bits of $a$ to those of $b$ one at a time, some step turns the value from~$1$ to~$0$, and fixing the other input of $g$, if any, to its value at that step gives the negation, with one gate. The gate $g'$ has two inputs, since functions of at most one bit are affine, and its polynomial over~$\F$ contains $xy$; so $g'(x,y)=(x\oplus a)(y\oplus b)\oplus c$ for constants $a,b,c$. Hence every function $(x\oplus a')(y\oplus b')\oplus c'$ takes at most four gates: $g'$ and at most three negations. These are the functions of two bits with an odd number of ones, among them $\wedge$ and~$\vee$. The other functions of two bits are affine. The constants take no gates, $x$, $y$ and their negations at most one, and $x\oplus y=(x\wedge\neg y)\vee(\neg x\wedge y)$ and its negation $\neg(x\wedge\neg y)\wedge\neg(\neg x\wedge y)$ at most $3\cdot4=12$.

\begin{lemma}[Gap amplification by grouping]\label{lem:grouping}\leanref{lem:grouping}
Let $p\in[0,1]$, let $n,m,M$ be positive integers with $m\le M$, and put $R=\lfloor M/m\rfloor$ and $w=\lceil\log(M+1)\rceil$. Let $t\ge1$, $\beta\in(0,1]$ and $\gamma\in(0,1]$ satisfy $2\exp(-R\beta^2/2)\le\gamma$, and let $S\ge Rt+c_\oplus M(n+4w)$. Let $\mathbf A\in\F^{M\times n}$, $\mathbf s\in\F^n$ and $\mathbf u\in\F^M$ be uniform and $\mathbf e\leftarrow\Ber_p^M$, all independent, as in Definition~\ref{def:lpn}. Assume that every circuit of size at most $S$ distinguishes $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ from $(\mathbf A,\mathbf u)$ with advantage at most $1-\gamma$. Then every circuit of size at most $t$ distinguishes the same two random variables with $m$ samples in place of $M$ with advantage at most $\beta$.
\end{lemma}

\begin{proof}
Suppose that a circuit $D$ of size at most $t$ distinguishes the two random variables with $m$ samples with advantage $\varepsilon'>\beta$. Let $D'$ be $D$ or its negation, chosen so that $\pi_1-\pi_0=\varepsilon'$, where $\pi_1$ and $\pi_0$ are the probabilities that $D'$ outputs~$1$ on samples and on uniform labels. It has at most $t+c_\oplus$ gates.

\emph{The grouped test.} On an input $(\mathbf A,\mathbf y)$ with $M$ rows, split the first $Rm$ rows into $R$ groups of $m$ consecutive rows; ignore the rest. Draw $\mathbf z_1,\dots,\mathbf z_R\in\F^n$ uniform and independent. In group $j$ replace each label $y_i$ by $y_i+\langle\mathbf a_i,\mathbf z_j\rangle$, where $\mathbf a_i$ is row $i$ of $\mathbf A$. Run $D'$ on each changed group, let $Z$ be the number of groups on which it outputs~$1$, and accept if and only if $Z\ge\theta$, where $\theta=\lceil R(\pi_0+\pi_1)/2\rceil$.

\emph{The groups are independent instances.} On $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ the changed labels of group $j$ are $\langle\mathbf a_i,\mathbf s+\mathbf z_j\rangle+e_i$. Given $\mathbf s$, the secrets $\mathbf s+\mathbf z_1,\dots,\mathbf s+\mathbf z_R$ are uniform and independent, and independent of $\mathbf A$ and $\mathbf e$. So the changed groups are $R$ independent copies of $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ with $m$ samples. On $(\mathbf A,\mathbf u)$ the changed labels are uniform and independent of $\mathbf A$ and of the offsets, so the groups are $R$ independent copies of $(\mathbf A,\mathbf u)$ with $m$ samples. Hence $Z$ is a sum of $R$ independent indicators $I_1,\dots,I_R$, of mean $\pi_1$ in the first case and $\pi_0$ in the second.

\emph{Advantage.} For independent random variables $I_1,\dots,I_R$ with values in $[0,1]$ and mean $\bar m=\frac1R\sum_j\mathbb E I_j$, Hoeffding's inequality gives $\Pr[\frac1R\sum_jI_j-\bar m\ge\varepsilon'/2]\le\exp(-R\varepsilon'^2/2)$ if $\varepsilon'/2<1-\bar m$~\cite[Theorem~1]{Hoe63}. As $Z$ is an integer, $Z\ge\theta$ holds if and only if $Z/R\ge(\pi_0+\pi_1)/2$. On uniform labels $\bar m=\pi_0$ and $\varepsilon'/2<1-\pi_0$, so the test accepts with probability at most $\exp(-R\varepsilon'^2/2)$. On samples, the inequality for the variables $1-I_j$, with $\bar m=1-\pi_1$ and $\varepsilon'/2<\pi_1$, shows that the test rejects with probability at most $\exp(-R\varepsilon'^2/2)$. So its advantage is at least
\[
 1-2\exp(-R\varepsilon'^2/2)>1-2\exp(-R\beta^2/2)\ge1-\gamma .
\]

\emph{Size.} The offsets are random bits of the test, so by Section~\ref{sec:conventions} we may fix them without lowering the advantage. With fixed offsets, each changed label is $y_i$ plus at most $n$ entries of $\mathbf a_i$: at most $c_\oplus n$ gates per row, and at most $c_\oplus nM$ in all. The $R$ copies of $D'$ take at most $R(t+c_\oplus)$ gates. Since $R\le M<2^w$, the count $Z$ has $w$ bits. We compute it by $R$ increments of a $w$-bit counter, each a chain of $w$ half adders with two functions of two bits each, so at most $2c_\oplus wR$ gates. Finally, let $Z_i$ and $\theta_i$ be the bits of weight $2^i$ of $Z$ and of $\theta\le R$. Put $\chi_0=1$, and $\chi_{i+1}=Z_i\vee\chi_i$ if $\theta_i=0$ and $\chi_{i+1}=Z_i\wedge\chi_i$ if $\theta_i=1$. By induction, $\chi_i=1$ if and only if $Z\bmod2^i\ge\theta\bmod2^i$, so $\chi_w$ is the output; this takes $c_\oplus w$ more gates. The total is at most $Rt+c_\oplus(nM+R+2wR+w)\le Rt+c_\oplus M(n+4w)\le S$, contradicting the assumption.
\end{proof}

Since $w\le\log M+1$ and $c_\oplus\le12$, the condition on $S$ in Lemma~\ref{lem:grouping} holds whenever $S\ge Rt+48M(n+\log M+1)$.

\section{Trapdoor bit encryption at a computable rate}\label{sec:lpn-x}

This section builds the trapdoor bit encryption of Part~I. Theorem~\ref{thm:M} (Section~\ref{sec:thmM}) builds FHE from any trapdoor bit encryption whose key gap is a negligible fraction of one over the number of levels, and whose hiding error stays negligible after multiplication by $2^{2\ellct}$ and by that number. Section~\ref{sec:main} instantiates Theorem~\ref{thm:M} with the scheme of this section.

Section~\ref{sec:X} defines the primitive, with no reference to LPN, and shows that it is CPA-secure. Section~\ref{sec:lpn-scheme} gives our scheme, which has an integer parameter $\kappa\ge1$, and Section~\ref{sec:lpn-props} proves its correctness, key indistinguishability and hiding at each fixed dimension. Section~\ref{sec:lpn-thm} shows that at $\kappa=1$, LPN with a computable rate (Assumption~\ref{ass:rate}) gives a chain length that the scheme can compute (Theorem~\ref{thm:lpn-x}). The levelled remark (Section~\ref{sec:levelled}) uses the scheme with $\kappa$ chosen from the noise rate of Assumption~\ref{ass:log2}.

\subsection{The primitive}\label{sec:X}

The definition below asks for the two properties of~\eqref{eq:ov-need} at a chain length $L$, which we keep as a parameter. Theorem~\ref{thm:M} uses them at a super-polynomial $L$ that the construction computes. The levelled remark uses them at a polynomially bounded $L$ given to key generation.

\begin{definition}[Trapdoor bit encryption]\label{def:X}\leanref{def:X}
A \emph{trapdoor bit encryption} is a tuple $\Pi=(\KeyGen,\allowbreak\tKeyGen,\allowbreak\Enc,\allowbreak\Dec)$ of uniform polynomial-time algorithms, with a \emph{ciphertext length} $\ellct(\lambda)\le\poly(\lambda)$, a key-tape length $\ell_{\mathrm{tape}}(\lambda)$ and a coin length $\ell_{\mathrm{coin}}(\lambda)$, both polynomial, as follows.
\begin{itemize}
\item $\KeyGen(1^\lambda;r)\to(pk,sk)$ and $\tKeyGen(1^\lambda;r)\to tpk$ are deterministic functions of a tape $r\in\{0,1\}^{\ell_{\mathrm{tape}}}$. We write $(pk,sk)\leftarrow\KeyGen(1^\lambda)$ and $tpk\leftarrow\tKeyGen(1^\lambda)$ for a uniform tape, and call $pk$ an \emph{honest key} and $tpk$ a \emph{trap key}.
\item $\Enc(pk,\mu;z)\in\{0,1\}^{\ellct}$ for a public key $pk$, honest or trap, a bit $\mu$ and coins $z\in\{0,1\}^{\ell_{\mathrm{coin}}}$. We write $\Enc(pk,\mu)$ when $z$ is uniform and independent of everything else.
\item $\Dec(sk,c)\in\{0,1\}$ is deterministic and defined for every $c\in\{0,1\}^{\ellct}$.
\end{itemize}
With $(pk,sk)\leftarrow\KeyGen(1^\lambda)$ and $tpk\leftarrow\tKeyGen(1^\lambda)$, the \emph{decryption error}, the \emph{key gap} of an adversary $\mathcal{A}$, and the \emph{hiding error} of $\Pi$ are
\begin{align*}
\eta(\lambda)&=\max_{\mu\in\{0,1\}}\Pr\bigl[\Dec(sk,\Enc(pk,\mu))\ne\mu\bigr],\\
\Adv^{\mathrm{key}}_{\mathcal{A}}(\lambda)&=\bigl|\Pr[\mathcal{A}(pk)=1]-\Pr[\mathcal{A}(tpk)=1]\bigr|,\\
\nu(\lambda)&=\SD\bigl((tpk,\Enc(tpk,0)),\,(tpk,\Enc(tpk,1))\bigr)=\mathbb{E}_{tpk}\,\SD\bigl(\Enc(tpk,0),\Enc(tpk,1)\bigr).
\end{align*}
Let $L$ be a function with $1\le L(\lambda)\le2^\lambda$ for every $\lambda$, the \emph{chain length}. The conditions are:
\begin{enumerate}[label=(X\arabic*),leftmargin=3.2em]
\item\label{X1} \emph{Approximate correctness:} $\eta$ is negligible.
\item\label{X2} \emph{Key indistinguishability at chain length $L$:} for every adversary $\mathcal{A}$ there is a negligible function $\varepsilon_{\mathcal{A}}$ such that $\Adv^{\mathrm{key}}_{\mathcal{A}}(\lambda)\le\varepsilon_{\mathcal{A}}(\lambda)/L(\lambda)$ for all large $\lambda$.
\item\label{X3} \emph{Key-visible statistical hiding at chain length $L$:} $\nu(\lambda)\cdot2^{2\ellct(\lambda)}\cdot L(\lambda)$ is negligible.
\end{enumerate}
We say that $\Pi$ is a \emph{trapdoor bit encryption with chain length $L$} if it satisfies~\ref{X1}, and~\ref{X2} and~\ref{X3} at chain length $L$, and if $L$ is computable in time $\poly(\lambda)$, as a binary number, and super-polynomial: for every $c$, $L(\lambda)\ge\lambda^c$ for all large $\lambda$.
\end{definition}

The two expressions for $\nu$ agree by the joint-distance fact of Section~\ref{sec:conventions}, since both pairs have the same first component $tpk$. Condition~\ref{X1} averages over keys and coins and asks nothing of an individual key or coin string. Keys may be much longer than $\ellct$: the length bounds ciphertexts only (Section~\ref{sec:corr-c}).

\begin{remark}[The cap on the chain length]\label{rem:X-norm}\leanref{rem:X-norm}
One could allow any $L\le2^{\poly(\lambda)}$. Conditions~\ref{X2} and~\ref{X3} only become weaker when $L$ decreases, and $\min\{L,2^\lambda\}$ is again computable in polynomial time and super-polynomial. So the cap $L\le2^\lambda$ loses nothing. It makes level indices at most $\lambda+1$ bits long, and it simplifies the parameter choices of Section~\ref{sec:params}.
\end{remark}

\begin{remark}[Where each condition comes from]\label{rem:X-origin}\leanref{rem:X-origin}
\begin{itemize}
\item \emph{The factor $2^{2\ellct}$ in~\ref{X3}} comes from CLTV's step through an inner obfuscator for probabilistic programs. The obfuscated gate program reads two ciphertexts, so its input domain has $2^{2\ellct}$ points, and the proof of~\cite[Theorem~2.5]{CLTV15} uses the hiding error once per point (Section~\ref{sec:corr-b}). CLTV ask for $\nu=\negl(\lambda)\cdot2^{-2\ellct}$~\cite[Claim~3.4.1]{CLTV15}.
\item \emph{The factor $L$ in~\ref{X2} and~\ref{X3}} comes from the hybrid argument over the levels~\cite[Lemma~3.10]{CLTV15}, which switches a key and a gate program once at each of the $L$ levels. CLTV ask every primitive for gap $\negl(\lambda)\cdot L(\lambda)^{-1}$, which they call slightly inverse super-polynomial. In our explicit bound (Theorem~\ref{thm:security}) the key gap has coefficient $2L+4$.
\item \emph{The key in~\ref{X3}.} CLTV's Definition~3.3 gives the distinguisher only the ciphertext. In the step that uses their Claim~3.4.1, the sampler's auxiliary output contains the trap key~\cite[Figure~4]{CLTV15}, so we ask for hiding against distinguishers that see the key (Definition~\ref{def:kv}). The proof of that step in Section~\ref{sec:corr-a} uses the key.
\item \emph{Averaging over the trap key.} The hiding error is the statistical distance of the pair (key, ciphertext), the usual form of lossiness with the key visible. By Markov's inequality, $\SD(\Enc(tpk,0),\Enc(tpk,1))\le\sqrt{\nu}$ except on a set of trap keys of probability at most $\sqrt{\nu}$. We do not need this.
\end{itemize}
\end{remark}

\begin{remark}[What Definition~\ref{def:X} does not ask for]\label{rem:X-not}\leanref{rem:X-not}
\begin{itemize}
\item \emph{No bound on the depth of decryption.} The fixed decryption depth of~\cite[\S3.4.3]{CLTV15} is a condition of CLTV's transformation of a general levelled scheme. In Construction~\ref{con:fhe}, decryption runs inside the obfuscated gate programs, and polynomial size suffices.
\item \emph{No perfect correctness, and no correctness for every coin string.} Section~\ref{sec:corr-d} shows that~\ref{X1} suffices. Our scheme is not correct for every pair of key and coins (see the text after Lemma~\ref{lem:lpn-correct}).
\item \emph{No rerandomization.} The main theorem of CLTV assumes an encryption scheme that is perfectly rerandomizable~\cite[Theorem~3.1]{CLTV15}. Definition~\ref{def:X} does not ask for this.
\item \emph{No separate CPA security.} It follows from~\ref{X2} and~\ref{X3} (Lemma~\ref{lem:X-cpa}), also for a bit encrypted together with its complement (Lemma~\ref{lem:X-cpa-pair}).
\end{itemize}
\end{remark}

The two lemmas below give CPA security. The argument switches to a trap key, under which the bit is hidden statistically, and back. Both lemmas are used in the proof of Theorem~\ref{thm:security}.

\begin{lemma}[CPA security]\label{lem:X-cpa}\leanref{lem:X-cpa}
Let $\Pi$ satisfy~\ref{X2} and~\ref{X3} at a chain length $L$. For every adversary $\mathcal{A}$ there is an adversary $\mathcal{A}'$ of size $|\mathcal{A}|+\poly(\lambda)$, where the polynomial depends only on the algorithms of $\Pi$, not on $L$ or $\mathcal{A}$, such that, with $(pk,sk)\leftarrow\KeyGen(1^\lambda)$,
\[
\bigl|\Pr[\mathcal{A}(pk,\Enc(pk,0))=1]-\Pr[\mathcal{A}(pk,\Enc(pk,1))=1]\bigr|\le2\Adv^{\mathrm{key}}_{\mathcal{A}'}(\lambda)+\nu(\lambda).
\]
In particular $\Pi$ is IND-CPA secure, with gap at most $2\varepsilon_{\mathcal{A}'}/L+\nu$ for all large $\lambda$, which is negligible.
\end{lemma}

\begin{proof}
For $\mu\in\{0,1\}$, let $\mathcal{A}'_\mu(k)$ sample $z$ and output $\mathcal{A}(k,\Enc(k,\mu;z))$. The key gap of $\mathcal{A}'_\mu$ is
\[
\bigl|\Pr[\mathcal{A}(pk,\Enc(pk,\mu))=1]-\Pr[\mathcal{A}(tpk,\Enc(tpk,\mu))=1]\bigr|.
\]
By data processing, $\mathcal{A}$ distinguishes $(tpk,\Enc(tpk,0))$ from $(tpk,\Enc(tpk,1))$ with advantage at most $\nu$. The triangle inequality gives the bound, with $\mathcal{A}'$ the better of $\mathcal{A}'_0$ and $\mathcal{A}'_1$ at each $\lambda$, fixed by advice (Section~\ref{sec:conventions}). For the last sentence, \ref{X2} bounds $\Adv^{\mathrm{key}}_{\mathcal{A}'}$ by $\varepsilon_{\mathcal{A}'}/L\le\varepsilon_{\mathcal{A}'}$ for all large $\lambda$, and $\nu\le\nu\cdot2^{2\ellct}L$, which is negligible by~\ref{X3}.
\end{proof}

Construction~\ref{con:fhe} encrypts each input bit together with its complement, and the last step of its security proof compares two such pairs. It uses the following form of Lemma~\ref{lem:X-cpa}.

\begin{lemma}[CPA security for pairs]\label{lem:X-cpa-pair}\leanref{lem:X-cpa-pair}
Let $\Pi$ satisfy~\ref{X2} and~\ref{X3} at a chain length $L$. For every adversary $\mathcal{A}$ there is an adversary $\mathcal{A}'$ of size $|\mathcal{A}|+\poly(\lambda)$, where the polynomial depends only on the algorithms of $\Pi$, not on $L$ or $\mathcal{A}$, such that, with $(pk,sk)\leftarrow\KeyGen(1^\lambda)$ and with $z,z'$ independent and uniform,
\begin{multline*}
\bigl|\Pr[\mathcal{A}(pk,\Enc(pk,0;z),\Enc(pk,1;z'))=1]-\Pr[\mathcal{A}(pk,\Enc(pk,1;z),\Enc(pk,0;z'))=1]\bigr|\\
\le2\Adv^{\mathrm{key}}_{\mathcal{A}'}(\lambda)+2\nu(\lambda).
\end{multline*}
\end{lemma}

\begin{proof}
For $\mu\in\{0,1\}$, let $\mathcal{A}'_\mu(k)$ sample $z,z'$ and output $\mathcal{A}(k,\Enc(k,\mu;z),\Enc(k,1-\mu;z'))$. As in the proof of Lemma~\ref{lem:X-cpa}, the key gaps of $\mathcal{A}'_0$ and $\mathcal{A}'_1$ account for the change from $pk$ to $tpk$ and back, and it remains to bound the advantage of $\mathcal{A}$ under a trap key. Write $c_\mu=\Enc(tpk,\mu;z)$ and $c'_\mu=\Enc(tpk,\mu;z')$. Pass from $(tpk,c_0,c'_1)$ to $(tpk,c_1,c'_1)$, and then to $(tpk,c_1,c'_0)$. Each step changes one component, and the other is a randomized function of $tpk$ with independent coins. So by data processing and the definition of $\nu$, each step costs at most $\nu$. The triangle inequality gives the bound, with $\mathcal{A}'$ the better of $\mathcal{A}'_0$ and $\mathcal{A}'_1$ at each $\lambda$.
\end{proof}

In particular, a scheme that satisfies~\ref{X1}, \ref{X2} and~\ref{X3} is a trapdoor encryption scheme in the sense of~\cite[Definition~3.1]{CLTV15}, up to approximate correctness. Honest and trap keys are indistinguishable, the honest mode is CPA-secure, and the trap mode hides the bit, statistically and with the key visible.

\subsection{The construction}\label{sec:lpn-scheme}

Our scheme has the format of Alekhnovich's encryption~\cite{Alekhnovich03}. A public key is a pair of matrices $(\mathbf{A},\mathbf{B})$, and a ciphertext of $\mu$ is $(\mathbf{A}\mathbf{r},\mathbf{B}\mathbf{r}+\mu\one)$ for a sparse vector $\mathbf{r}$. The vector $\mathbf{r}$ is the selector of Dao and Jain~\cite[Definition~3.2]{DJ24}, with one nonzero entry in each block of columns. So it has weight exactly $t$, and it is determined by an index of $tb$ bits. Under an honest key, $\mathbf{B}=\mathbf{S}\mathbf{A}+\mathbf{E}$ and decryption takes a majority of noisy parities. Under a trap key, $\mathbf{B}$ is uniform. Dao and Jain switch between these two forms of key in the same way~\cite[Theorem~6.1]{DJ24}.

The scheme has an integer parameter $\kappa\ge1$. Let $n_\kappa$ be the least integer $n_0\ge2$ such that every $n\ge n_0$ satisfies
\begin{equation}\label{eq:nK}
4\kappa\lceil\log n\rceil^2<2^{\lceil\log n\rceil}\qquad\text{and}\qquad512\kappa\lceil\log n\rceil\le n .
\end{equation}
It exists, since both inequalities hold for all large $n$. For $\kappa=1$, every $n\ge2^{13}$ satisfies~\eqref{eq:nK}, so $n_1\le2^{13}$. Indeed $\lceil\log n\rceil\ge13$, and $x^2/2^x$ decreases for $x\ge3$, so $4\lceil\log n\rceil^2/2^{\lceil\log n\rceil}\le4\cdot169/8192<1$. If $\lceil\log n\rceil=13$, then $n=2^{13}\ge512\cdot13$; if $\lceil\log n\rceil=x\ge14$, then $n>2^{x-1}\ge512x$.

\begin{construction}[The trapdoor bit encryption from LPN]\label{con:lpn}\leanref{con:lpn}
Fix an integer $\kappa\ge1$ and a dimension $n\ge n_\kappa$. Matrices are over $\F$. Let
\[
p_{n,\kappa}=\frac{\kappa\lceil\log n\rceil^2}{2^{\lceil\log n\rceil}},\qquad t=\Bigl\lfloor\frac{n}{32\kappa\lceil\log n\rceil}\Bigr\rfloor,\qquad b=1024\kappa\lceil\log n\rceil,\qquad m=t\cdot2^b .
\]
Number the $m$ columns of an $n\times m$ matrix $0,1,\dots,m-1$, and let block $j$, for $1\le j\le t$, consist of the columns $(j-1)2^b,\dots,j2^b-1$. A string $z=(z_1,\dots,z_t)\in(\{0,1\}^b)^t$ of $tb$ bits defines the \emph{selector} $\mathbf{r}(z)\in\F^m$, whose ones are exactly at the columns $(j-1)2^b+z_j$ for $j=1,\dots,t$, where $z_j$ is read as an integer in $[0,2^b)$. So $\mathbf{r}(z)$ has exactly one $1$ in each block, its weight is $t$, and the map $z\mapsto\mathbf{r}(z)$ is injective.
\begin{itemize}
\item $\KeyGen(1^\lambda;\text{tape})$: read $\mathbf{A}\in\F^{n\times m}$ and $\mathbf{S}\in\F^{n\times n}$ uniformly from the tape. Read $\mathbf{E}\in\F^{n\times m}$ entry by entry: each entry takes $\lceil\log n\rceil$ fresh tape bits, read as an integer in $[0,2^{\lceil\log n\rceil})$, and is $1$ exactly when that integer is below $\kappa\lceil\log n\rceil^2$. So the entries of $\mathbf{E}$ are independent and each is $1$ with probability exactly $p_{n,\kappa}$. Put $\mathbf{B}=\mathbf{S}\mathbf{A}+\mathbf{E}$, and output $pk=(\mathbf{A},\mathbf{B})$ and $sk=\mathbf{S}$. The tape has $\ell_{\mathrm{tape}}=nm+n^2+nm\lceil\log n\rceil$ bits.
\item $\tKeyGen(1^\lambda;\text{tape})$: read $(\mathbf{A},\mathbf{B})\in\F^{n\times m}\times\F^{n\times m}$ uniformly from the first $2nm$ bits of the tape, and output $tpk=(\mathbf{A},\mathbf{B})$.
\item $\Enc((\mathbf{A},\mathbf{B}),\mu;z)=\bigl(\mathbf{A}\mathbf{r}(z),\ \mathbf{B}\mathbf{r}(z)+\mu\one\bigr)\in\F^{2n}$, for a bit $\mu$ and coins $z\in\{0,1\}^{tb}$. So $\ellct=2n$ and $\ell_{\mathrm{coin}}=tb$.
\item $\Dec(\mathbf{S},(\mathbf{u},\mathbf{w}))$: output $1$ if $\mathbf{w}+\mathbf{S}\mathbf{u}$ has weight more than $n/2$, and $0$ otherwise. It is defined for every string of $2n$ bits.
\end{itemize}
For a dimension $n(\lambda)\ge n_\kappa$, polynomially bounded and computable in time $\poly(\lambda)$, the algorithms first compute $n=n(\lambda)$, and the scheme has the syntax of Definition~\ref{def:X}.
\end{construction}

Since $\lceil\log n\rceil^2\ge1$ and $2^{\lceil\log n\rceil}\ge4\kappa\lceil\log n\rceil^2$ by~\eqref{eq:nK}, the threshold $\kappa\lceil\log n\rceil^2$ lies in $[1,2^{\lceil\log n\rceil})$, and $0<p_{n,\kappa}<1/4$. At $\kappa=1$ the rate $p_{n,1}$ is the rate $p_n$ of~\eqref{eq:rate}.

\paragraph{Sizes.} Since $2^b=2^{1024\kappa\lceil\log n\rceil}\le2^{1024\kappa(\log n+1)}=(2n)^{1024\kappa}$, we have $m\le n(2n)^{1024\kappa}$, a polynomial in $n$ for fixed $\kappa$. So all algorithms run in time polynomial in $n$; $\Enc$ adds $t$ selected columns. At $\kappa=1$ we have $t=\Theta(n/\log n)$ and $n^{1024}\le2^b<(2n)^{1024}$, so a public key has $2nm=\Theta(n^{1026}/\log n)$ bits, against $2n$ bits for a ciphertext. This is why the length in Definition~\ref{def:X} bounds ciphertexts only (Section~\ref{sec:corr-c}).

\paragraph{The key as LPN samples.} Write $\mathbf{s}_i^\top$ and $\mathbf{e}_i^\top$ for row $i$ of $\mathbf{S}$ and of $\mathbf{E}$. Row $i$ of $\mathbf{B}=\mathbf{S}\mathbf{A}+\mathbf{E}$ is $\mathbf{s}_i^\top\mathbf{A}+\mathbf{e}_i^\top$, the transpose of $\mathbf{A}^\top\mathbf{s}_i+\mathbf{e}_i$. With the matrix $\mathbf{A}^\top\in\F^{m\times n}$, this is an LPN sample of Definition~\ref{def:lpn}, with $m$ samples, secret $\mathbf{s}_i$ and noise $\mathbf{e}_i\leftarrow\Ber_{p_{n,\kappa}}^m$. The $n$ rows share $\mathbf{A}$ and have independent secrets and noise. In a trap key, every row of $\mathbf{B}$ is uniform.

\subsection{Correctness, key indistinguishability and hiding}\label{sec:lpn-props}

The three lemmas below give the three conditions of Definition~\ref{def:X} at a fixed dimension $n\ge n_\kappa$. They concern different probability spaces. Correctness fixes the coins and averages over the honest key. Key indistinguishability compares the public keys alone, by a hybrid argument over the rows of $\mathbf{B}$. Hiding averages over the trap key, which the distinguisher also sees. Only the key gap rests on a computational assumption, and Section~\ref{sec:lpn-thm} turns it into condition~\ref{X2}.

The first lemma bounds the decryption error. Each coordinate of $\mathbf{E}\mathbf{r}(z)$ is a parity of $t$ noise bits, and $p_{n,\kappa}t$ is at most $\lceil\log n\rceil/32$, so each coordinate is biased towards $0$ and the majority decodes.

\begin{lemma}[Correctness]\label{lem:lpn-correct}\leanref{lem:lpn-correct}
Let $\kappa\ge1$ and $n\ge n_\kappa$. For every bit $\mu$ and every fixed $z\in\{0,1\}^{tb}$,
\[
\Pr_{(pk,sk)\leftarrow\KeyGen}\bigl[\Dec(sk,\Enc(pk,\mu;z))\ne\mu\bigr]\le\exp(-\sqrt n/2).
\]
In particular the decryption error of Construction~\ref{con:lpn} is $\eta\le\exp(-\sqrt n/2)$.
\end{lemma}

\begin{proof}
Write $p=p_{n,\kappa}$, $\mathbf{r}=\mathbf{r}(z)$ and $(\mathbf{u},\mathbf{w})=\Enc(pk,\mu;z)$. Then $\mathbf{w}+\mathbf{S}\mathbf{u}=\mathbf{S}\mathbf{A}\mathbf{r}+\mathbf{E}\mathbf{r}+\mu\one+\mathbf{S}\mathbf{A}\mathbf{r}=\mathbf{E}\mathbf{r}+\mu\one$. If $\mu=0$, $\Dec$ errs exactly when $\wt(\mathbf{E}\mathbf{r})>n/2$. If $\mu=1$, it errs exactly when $\wt(\mathbf{E}\mathbf{r}+\one)\le n/2$, that is, when $\wt(\mathbf{E}\mathbf{r})\ge n/2$. In both cases an error implies $\wt(\mathbf{E}\mathbf{r})\ge n/2$.

The selector $\mathbf{r}$ is fixed and has ones in $t$ distinct columns. So coordinate $i$ of $\mathbf{E}\mathbf{r}$ is the sum of the $t$ entries of row $i$ of $\mathbf{E}$ in those columns, which are independent bits, each $1$ with probability $p$. The $n$ coordinates involve disjoint sets of entries, so they are independent. With $\beta=(1-2p)^t$ we have $\mathbb{E}[(-1)^{(\mathbf{E}\mathbf{r})_i}]=\beta$, so $\Pr[(\mathbf{E}\mathbf{r})_i=1]=(1-\beta)/2$.

We claim that $\beta\ge n^{-1/4}$. Since $2^{\lceil\log n\rceil}\ge n$,
\[
pt\le\frac{\kappa\lceil\log n\rceil^2}{2^{\lceil\log n\rceil}}\cdot\frac{n}{32\kappa\lceil\log n\rceil}\le\frac{\lceil\log n\rceil}{32}.
\]
We have $p<1/4$, and $\ln(1-x)\ge-2x$ for $0\le x\le1/2$. With $x=2p$ this gives $\beta\ge e^{-4pt}\ge e^{-\lceil\log n\rceil/8}$. As $\lceil\log n\rceil<\log n+1$, we get $e^{-\lceil\log n\rceil/8}>e^{-1/8}n^{-(\log e)/8}$. This is at least $n^{-1/4}$ when $(2-1/\ln2)\ln n\ge1$, which holds for $n\ge7$; and $n\ge512$ by~\eqref{eq:nK}.

For independent random variables $X_1,\dots,X_n$ with values in $[0,1]$ and mean $\bar m=\frac1n\sum_i\mathbb{E}X_i$, Hoeffding's inequality gives $\Pr[\frac1n\sum_iX_i-\bar m\ge\tau]\le\exp(-2n\tau^2)$ for $0<\tau<1-\bar m$~\cite[Theorem~1]{Hoe63}. Apply it to the coordinates of $\mathbf{E}\mathbf{r}$, with $\bar m=(1-\beta)/2$ and $\tau=\beta/2<1-\bar m$. The event $\wt(\mathbf{E}\mathbf{r})\ge n/2$ is the event $\wt(\mathbf{E}\mathbf{r})/n-(1-\beta)/2\ge\beta/2$, so its probability is at most $\exp(-n\beta^2/2)\le\exp(-\sqrt n/2)$.
\end{proof}

The bound holds over the key for each fixed coin string, and hence for coins chosen independently of $\mathbf{E}$. It does not hold for every pair of key and coins. For each $z$, with positive probability the column of $\mathbf{E}$ that $z$ selects in the first block is all ones and the other selected columns are zero. Then $\mathbf{E}\mathbf{r}(z)=\one$, and $\Dec(\mathbf{S},\Enc(pk,0;z))=1$. This is why Definition~\ref{def:X} asks only for~\ref{X1}.

The second lemma compares honest and trap keys. It replaces the rows of $\mathbf{B}$ by uniform rows one at a time, as in~\cite[Lemma~8]{ACPS09}, whose proof is omitted there. We write the loss out, because Section~\ref{sec:lpn-thm} needs it. The lemma is a reduction, with no assumption, so that it serves at every rate.

\begin{lemma}[Honest and trap keys]\label{lem:lpn-key}\leanref{lem:lpn-key}
Let $\kappa\ge1$ and $n\ge n_\kappa$. For every adversary $\mathcal{A}$ there is an adversary $\mathcal{B}$ of size $|\mathcal{A}|+\poly(n)$ such that
\[
\Adv^{\mathrm{key}}_{\mathcal{A}}\le n\cdot\Adv^{\mathrm{LPN}}_{\mathcal{B}}(n),
\]
where $\Adv^{\mathrm{LPN}}_{\mathcal{B}}(n)$ is the advantage of $\mathcal{B}$ in distinguishing $(\mathbf{A}',\mathbf{A}'\mathbf{s}+\mathbf{e})$ from $(\mathbf{A}',\mathbf{y})$, with $\mathbf{y}$ uniform, as in Definition~\ref{def:lpn}, with dimension $n$, $m$ samples and rate $p_{n,\kappa}$. In particular, at $\kappa=1$ under Assumption~\ref{ass:rate}, the key gap of $\mathcal{A}$ is at most $n^{1-\rho(n)}$ for all large $n$.
\end{lemma}

\begin{proof}
Write $p=p_{n,\kappa}$. For $0\le j\le n$, let $\mathcal{D}_j$ be the law of $(\mathbf{A},\mathbf{B})$ in which $\mathbf{A}\in\F^{n\times m}$ is uniform, rows $1,\dots,j$ of $\mathbf{B}$ are uniform, and each row $i>j$ is $\mathbf{s}_i^\top\mathbf{A}+\mathbf{e}_i^\top$, with fresh independent $\mathbf{s}_i\leftarrow\F^n$ and $\mathbf{e}_i\leftarrow\Ber_p^m$. The rows of $\mathbf{S}$ and $\mathbf{E}$ are independent, so $\mathcal{D}_0$ is the law of an honest key (Section~\ref{sec:lpn-scheme}). The law $\mathcal{D}_n$ is uniform, the law of a trap key.

For $1\le j\le n$, let $\mathcal{B}_j$ receive a challenge $(\mathbf{A}',\mathbf{y})$ with $\mathbf{A}'\in\F^{m\times n}$ and $\mathbf{y}\in\F^m$. It sets $\mathbf{A}=\mathbf{A}'^\top$ and puts $\mathbf{y}^\top$ in row $j$ of $\mathbf{B}$. It fills rows $i<j$ with uniform bits and rows $i>j$ with $\mathbf{s}_i^\top\mathbf{A}+\mathbf{e}_i^\top$, for $\mathbf{s}_i,\mathbf{e}_i$ that it samples itself, and it outputs $\mathcal{A}(\mathbf{A},\mathbf{B})$. If $\mathbf{y}=\mathbf{A}'\mathbf{s}+\mathbf{e}$, then $\mathbf{y}^\top=\mathbf{s}^\top\mathbf{A}+\mathbf{e}^\top$, and $(\mathbf{A},\mathbf{B})$ has law $\mathcal{D}_{j-1}$. If $\mathbf{y}$ is uniform, it has law $\mathcal{D}_j$. The other rows depend only on $\mathbf{A}$ and fresh coins, and $\mathcal{B}_j$ uses no secret and no further sample. So $\Adv^{\mathrm{LPN}}_{\mathcal{B}_j}=|\Pr[\mathcal{A}(\mathcal{D}_{j-1})=1]-\Pr[\mathcal{A}(\mathcal{D}_j)=1]|$, and by the triangle inequality
\[
\Adv^{\mathrm{key}}_{\mathcal{A}}\le\sum_{j=1}^n\Adv^{\mathrm{LPN}}_{\mathcal{B}_j}\le n\max_j\Adv^{\mathrm{LPN}}_{\mathcal{B}_j}.
\]
Let $\mathcal{B}$ be $\mathcal{B}_j$ for a maximizing $j$, with $j$ and the coins fixed by advice for each $n$ (Section~\ref{sec:conventions}). It has size $|\mathcal{A}|+\poly(n)$, since it writes at most $n$ rows of length $m\le n(2n)^{1024\kappa}$.

At $\kappa=1$ the rate is $p_n$, and $m'(n)=n(2n)^{1024}$ is a polynomial with $m\le m'$. Extended to $m'$ samples by ignoring all but the first $m$, $\mathcal{B}$ has the same advantage. Assumption~\ref{ass:rate}, applied with $m'$ and a polynomial that bounds the size of $\mathcal{B}$, gives $\Adv^{\mathrm{LPN}}_{\mathcal{B}}(n)\le n^{-\rho(n)}$ for all large $n$.
\end{proof}

The third lemma is the hiding under trap keys. Its proof is the collision argument of the leftover hash lemma~\cite[Lemma~2.3]{PW08}: for a uniform trap key $\mathbf{H}$, the map $z\mapsto\mathbf{H}\mathbf{r}(z)$ is a universal hash function, and $z$ has $tb\approx32n$ bits of entropy against $2n$ output bits. We write the argument out, because the bound must hold jointly with the key.

\begin{lemma}[Hiding under trap keys]\label{lem:lpn-hide}\leanref{lem:lpn-hide}
Let $\kappa\ge1$ and $n\ge n_\kappa$, and let $\mathbf{H}\in\F^{2n\times m}$ be the uniform trap key $(\mathbf{A},\mathbf{B})$, with $\mathbf{A}$ stacked above $\mathbf{B}$. The hiding error of Construction~\ref{con:lpn} satisfies
\[
\nu=\mathbb{E}_{\mathbf{H}}\,\SD\bigl(\Enc(\mathbf{H},0),\Enc(\mathbf{H},1)\bigr)\le2^{n-tb/2}\le2^{-15n+512\kappa\lceil\log n\rceil}\le2^{-14n}.
\]
\end{lemma}

\begin{proof}
For a fixed $\mathbf{H}$, let $P_{\mathbf{H}}$ be the law of $\mathbf{H}\mathbf{r}(z)$ for uniform $z$. Then $\Enc(\mathbf{H},\mu;z)=\mathbf{H}\mathbf{r}(z)+\mu\,(0^n\Vert1^n)$. Let $z,z'$ be independent and uniform. If $z\ne z'$, then $\mathbf{r}(z)+\mathbf{r}(z')\ne0$, because $\mathbf{r}$ is injective, and so $\mathbf{H}(\mathbf{r}(z)+\mathbf{r}(z'))$ is uniform on $\F^{2n}$ for uniform $\mathbf{H}$. Hence
\[
\mathbb{E}_{\mathbf{H}}\sum_{\mathbf{y}}P_{\mathbf{H}}(\mathbf{y})^2=\Pr_{\mathbf{H},z,z'}\bigl[\mathbf{H}\mathbf{r}(z)=\mathbf{H}\mathbf{r}(z')\bigr]=2^{-tb}+(1-2^{-tb})2^{-2n}.
\]
By the Cauchy--Schwarz inequality over the $2^{2n}$ points,
\[
\SD(P_{\mathbf{H}},U_{2n})=\frac12\sum_{\mathbf{y}}\bigl|P_{\mathbf{H}}(\mathbf{y})-2^{-2n}\bigr|\le\frac12\sqrt{2^{2n}\sum_{\mathbf{y}}\bigl(P_{\mathbf{H}}(\mathbf{y})-2^{-2n}\bigr)^2}=\frac12\sqrt{2^{2n}\Bigl(\sum_{\mathbf{y}}P_{\mathbf{H}}(\mathbf{y})^2-2^{-2n}\Bigr)},
\]
and by Jensen's inequality
\[
\mathbb{E}_{\mathbf{H}}\SD(P_{\mathbf{H}},U_{2n})\le\frac12\sqrt{2^{2n}\cdot2^{-tb}(1-2^{-2n})}\le\frac12\,2^{(2n-tb)/2}.
\]
Translation by $0^n\Vert1^n$ preserves the uniform law, so by the triangle inequality the laws of $\mathbf{H}\mathbf{r}(z)$ and of $\mathbf{H}\mathbf{r}(z)+(0^n\Vert1^n)$ are at distance at most $2\SD(P_{\mathbf{H}},U_{2n})$. Hence $\nu\le2^{(2n-tb)/2}=2^{n-tb/2}$.

Since $t\ge n/(32\kappa\lceil\log n\rceil)-1$, we have $tb\ge32n-1024\kappa\lceil\log n\rceil$, so $n-tb/2\le-15n+512\kappa\lceil\log n\rceil$. This is at most $-14n$ by~\eqref{eq:nK}.
\end{proof}

By the joint-distance fact, $\nu$ is also the distance between the pairs $(\mathbf{H},\Enc(\mathbf{H},\mu))$ for $\mu=0,1$, which is the form that~\ref{X3} asks for. No bound for an individual trap key is claimed or needed.

\subsection{A computable chain length}\label{sec:lpn-thm}

Lemma~\ref{lem:lpn-key} bounds the key gap by $n$ times an LPN advantage. Polynomial hardness makes this negligible. Condition~\ref{X2} asks for more: a bound $\varepsilon/L$ for a super-polynomial $L$ that the scheme computes. Assumption~\ref{ass:rate} bounds the key gap by $n^{1-\rho(n)}$ with $\rho$ computable, and we take $L=\lambda^{\lfloor\rho(\lambda)/2\rfloor}$.

\begin{theorem}[Trapdoor bit encryption from LPN with a computable rate]\label{thm:lpn-x}\leanref{thm:lpn-x}
Assume Assumption~\ref{ass:rate}, with $\rho$ normalized as in~\eqref{eq:rho-cap}. Let
\[
n(\lambda)=\max\{\lambda,2^{13}\},\qquad\ellct(\lambda)=2n(\lambda),\qquad L(\lambda)=\lambda^{\lfloor\rho(\lambda)/2\rfloor},
\]
so that $n=\lambda$ and $\ellct=2\lambda$ for all $\lambda\ge2^{13}$. Then Construction~\ref{con:lpn} with $\kappa=1$ at dimension $n(\lambda)$ is a trapdoor bit encryption with chain length $L$ and ciphertext length $\ellct$ (Definition~\ref{def:X}). Moreover $\eta\le e^{-\sqrt\lambda/2}$ and $\nu\le2^{-14\lambda}$, and for every adversary the key gap is at most $\lambda^{1-\rho(\lambda)}$ for all large $\lambda$.
\end{theorem}

\begin{proof}
Since $n\ge2^{13}\ge n_1$, Lemmas~\ref{lem:lpn-correct}, \ref{lem:lpn-key} and~\ref{lem:lpn-hide} apply at every $\lambda$.

\emph{Syntax.} $\KeyGen$ and $\tKeyGen$ are deterministic functions of a uniform tape of $\ell_{\mathrm{tape}}$ bits ($\tKeyGen$ reads $2nm\le\ell_{\mathrm{tape}}$ of them). $\Enc$ has $tb$ coin bits and outputs $\ellct=2n$ bits, and $\Dec$ is deterministic and total. All four are uniform algorithms that run in time $\poly(\lambda)$, since $n\le\max\{\lambda,2^{13}\}$ and $m\le n(2n)^{1024}$.

\emph{The chain length.} To compute $L$, compute $\rho(\lambda)$ in polynomial time. By~\eqref{eq:rho-cap} the exponent $\lfloor\rho(\lambda)/2\rfloor$ is at most $(\log\lambda)/2$, so $L$ has at most $(\log\lambda)^2/2+1$ bits, and repeated multiplication computes it in polynomial time. It is super-polynomial: $\rho$ is nondecreasing and unbounded, so for each $c$, eventually $\lfloor\rho(\lambda)/2\rfloor\ge c+1$ and $L\ge\lambda^{c+1}$. And $1\le L\le2^{(\log\lambda)^2/2}\le2^\lambda$ for every $\lambda\ge1$, and $L(0)=1$, since the normalization of~\eqref{eq:rho-cap} sets $\rho(0)=0$, and $0^0=1$.

\emph{\ref{X1}.} Lemma~\ref{lem:lpn-correct} gives $\eta\le e^{-\sqrt n/2}\le e^{-\sqrt\lambda/2}$, which is negligible.

\emph{\ref{X2}.} By Lemma~\ref{lem:lpn-key}, for every adversary the key gap is at most $n^{1-\rho(n)}=\lambda^{1-\rho(\lambda)}$ for all large $\lambda$. Put $\varepsilon(\lambda)=\lambda^{1-\rho(\lambda)}L(\lambda)$. Then the key gap is at most $\varepsilon/L$, and $\varepsilon(\lambda)\le\lambda^{1-\rho(\lambda)+\rho(\lambda)/2}=\lambda^{1-\rho(\lambda)/2}$. This is negligible: for each $c$, eventually $\rho(\lambda)\ge2c+2$, and then $\varepsilon(\lambda)\le\lambda^{-c}$. The same $\varepsilon$ serves every adversary.

\emph{\ref{X3}.} Lemma~\ref{lem:lpn-hide} gives $\nu\le2^{-14n}\le2^{-14\lambda}$. Since $L\le2^\lambda\le2^n$,
\[
\nu\cdot2^{2\ellct}\cdot L\le2^{-14n}\cdot2^{4n}\cdot2^{n}=2^{-9n}\le2^{-9\lambda}.\qedhere
\]
\end{proof}

\begin{remark}[Other dimensions]\label{rem:other-dim}\leanref{rem:other-dim}
Let $n(\lambda)$ be computable in time $\poly(\lambda)$, with $\lambda\le n(\lambda)\le\poly(\lambda)$, and set $n(\lambda)=2^{13}$ for the finitely many $\lambda$ with $n(\lambda)<2^{13}$. Let $L(\lambda)=\min\{\lambda^{\lfloor\rho(n(\lambda))/2\rfloor},2^\lambda\}$ for $\lambda\ge1$, and $L(0)=1$; the minimum is the second term for at most finitely many $\lambda$. Then Construction~\ref{con:lpn} with $\kappa=1$ at dimension $n(\lambda)$ is again a trapdoor bit encryption with chain length $L$ and ciphertext length $2n(\lambda)$. The algorithms compute $n(\lambda)$ from $1^\lambda$, which is why we ask that $n$ be computable in polynomial time.

The proof of Theorem~\ref{thm:lpn-x} applies, with these changes. First, $L$ is computable in polynomial time, and it is super-polynomial because $\rho(n(\lambda))\ge\rho(\lambda)$. Second, several $\lambda$ may give the same $n$. For an adversary $\mathcal{A}=(\mathcal{A}_\lambda)$, Lemma~\ref{lem:lpn-key} gives an LPN adversary for each $\lambda$. At dimension $n$, take the one with the largest advantage among the $\lambda\le n$ with $n(\lambda)=n$; this choice is advice, and the resulting adversary has size polynomial in $n$. So the key gap is at most $n^{1-\rho(n)}$ for all large $\lambda$. Since $L\le\lambda^{\rho(n)/2}\le n^{\rho(n)/2}$, the key gap times $L$ is at most $n^{1-\rho(n)/2}$. Since $n\ge\lambda$ and $\rho(n)\ge\rho(\lambda)$, this is at most $\lambda^{1-\rho(\lambda)/2}$ once $\rho(\lambda)\ge2$, which is negligible. Finally, $\nu\cdot2^{2\ellct}\cdot L\le2^{-10n}L\le2^{-10n+(\log n)^2/2}\le2^{-9n}$.
\end{remark}

\section{Bootstrapping with a trapdoor bit encryption}\label{sec:thmM}

This section proves Theorem~\ref{thm:M}: an obfuscator, a puncturable pseudorandom function and a trapdoor bit encryption $\Pi$ as in Definition~\ref{def:X} give fully homomorphic encryption. The scheme is the construction of CLTV~\cite[\S3.4]{CLTV15}, which we state in full in Section~\ref{sec:construction}. Section~\ref{sec:which} lists the results of CLTV that we use and how they fit together. Their composition needs explicit bounds and a few conventions, which Section~\ref{sec:corrections} states and proves; among them are correctness with an explicit error (Lemma~\ref{lem:correct}) and the dual-rail form of a circuit (Lemma~\ref{lem:dual-rail}). Section~\ref{sec:security} proves security with an explicit bound (Theorem~\ref{thm:security}), Section~\ref{sec:params} fixes the parameters, and Section~\ref{sec:proof-M} puts the pieces together.

The construction has a \emph{chain length} $L^*$, the number of levels of keys above the root. Lemma~\ref{lem:correct} and Theorem~\ref{thm:security} hold for every chain length $1\le L^*\le2^\lambda$ that the algorithms know. Theorem~\ref{thm:M} takes $L^*=L(\lambda)$, the chain length of $\Pi$; Section~\ref{sec:levelled} uses other values.

\subsection{The theorem}

\begin{theorem}[bootstrapping]\label{thm:M}\leanref{thm:M}
Let $L$ be a chain length as in Definition~\ref{def:X}: computable in polynomial time, super-polynomial, and at most $2^\lambda$. Assume:
\begin{enumerate}[label=(\roman*),nosep]
\item\label{M-i} an obfuscator $\iO$ that is sub-exponentially secure with correctness over the coins (Definition~\ref{def:iO}: circuits of total size at most $v$, correctness error at most $2^{-v}$ over its coins, gap $2^{-v^c}$);
\item\label{M-ii} for every pair of polynomial input and output lengths, a sub-exponentially secure puncturable pseudorandom function (Definition~\ref{def:pprf});
\item\label{M-iii} a trapdoor bit encryption $\Pi$ as in Definition~\ref{def:X}, with chain length $L$ and ciphertext length $\ellct$.
\end{enumerate}
Then there is a fully homomorphic encryption scheme as in Definition~\ref{def:fhe}. It is public-key and compact, it is correct for every family of circuits of polynomial size, and it is IND-CPA secure; the proof uses~\ref{M-i}--\ref{M-iii} and no circular-security assumption. The scheme is Construction~\ref{con:fhe} with chain length $L^*=L$; its correctness is Lemma~\ref{lem:correct}, with the conversion of Lemma~\ref{lem:dual-rail}, and its security is Theorem~\ref{thm:security}. An evaluated ciphertext is a ciphertext of $\Pi$ together with a level tag of $\lceil\log(L+1)\rceil$ bits.
\end{theorem}

\subsection{Which results of CLTV we use}\label{sec:which}

No numbered theorem of CLTV states Theorem~\ref{thm:M}. Their theorem on fully homomorphic encryption~\cite[Theorem~3.1]{CLTV15} assumes ``a perfectly rerandomizable encryption scheme that is $\mu$-indistinguishable for any inverse super-polynomial function $\mu$''. Definition~\ref{def:X} does not require re-randomization. Theorem~\ref{thm:M} instead composes the following four results, which we quote; CLTV's $l$ is our $\ellct$.
\begin{itemize}
\item \cite[Theorem~2.5]{CLTV15}: ``Assume the existence of a sub-exponentially indistinguishable indistinguishability obfuscator iO for circuits and a sub-exponentially secure puncturable PRF (Key, Puncture, PRF). Then, there exists a X-Ind pIO obfuscator X-piO for randomized circuits.'' The construction is in their \S2.6 (our Construction~\ref{con:xpio}) and the proof in their Appendix~B.2.
\item \cite[Claim~3.4.1]{CLTV15}: ``Let $\Pi$ be a $\nu$-hiding trapdoor encryption scheme, where $\nu=\negl(\lambda)2^{-2l(\lambda)}$ and $l(\lambda)$ is an upperbound on the length of the ciphertexts of $\Pi$, and $X$ is a function such that $X(s(\lambda))=2^{2l(\lambda)}$. Every sampler $D^{SK}\in S_\Pi$ is a X-Ind sampler.'' Here $s(\lambda)$ is CLTV's security parameter for the inner obfuscator, and $S_\Pi$ is the class of samplers of their Figure~4, recalled in Section~\ref{sec:corr-a}.
\item \cite[Lemma~3.10]{CLTV15}: ``Let $L$ be any slightly super-polynomial function, and $\mu$ any function, such that, $\mu(\lambda)=\negl(\lambda)\cdot L(\lambda)^{-1}$. Assume the following primitives with distinguishing gaps bounded by $\mu$: $\Pi$ is a trapdoor encryption scheme, piO is a pIO for the class of samplers $S_\Pi$, iO is an IO for circuits, and (Key, Puncture, PRF) is a puncturable PRF. Then, the scheme FHE described in Section~3.4.1 is semantic secure.''
\item \cite[Lemma~3.9]{CLTV15}: ``If $\Pi$, piO, iO are correct, then FHE has homomorphism.''
\end{itemize}
CLTV's Theorem~2.5 gives an X-Ind pIO. Their Claim~3.4.1 puts every sampler of $S_\Pi$ in the X-Ind class, so this pIO is a pIO for $S_\Pi$. Their Lemma~3.10 then gives security. Their Lemma~3.9, which we prove again with an explicit error, gives correctness together with the dual-rail form of point~(g) (Lemmas~\ref{lem:correct} and~\ref{lem:dual-rail}). CLTV make this composition for their levelled scheme~\cite[Corollaries~3.5 and~3.6]{CLTV15}. For the scheme with super-polynomially many levels, their Lemma~3.10 needs every gap to be at most $\negl/L$, and the statements of their Theorem~2.5 and Claim~3.4.1 do not give a bound of that form. So we make the composition quantitative: Claim~\ref{cl:341} and Lemma~\ref{lem:Q} give explicit bounds, and Theorem~\ref{thm:security} adds them up.

\paragraph{The hybrid arguments.} We follow CLTV's construction and the order of their hybrid comparisons in Lemma~3.10 and Appendix~B.2. We give the comparisons with the circuit orientations, indices and experiments used below and with the conventions of Section~\ref{sec:corrections}.
\begin{itemize}
\item CLTV's Appendix~B.2~\cite[pp.~50--53]{CLTV15}. We index the hybrids by the number of inputs already changed (the proof of Lemma~\ref{lem:Q}). For correctness we use only the form of Lemma~\ref{lem:Q}(2), for a list of distinct inputs fixed in advance, which is proved there.
\item CLTV's Figure~5 and the proof of their Lemma~3.10~\cite[pp.~31--38]{CLTV15}. The trap master program obfuscates each gate program with the coins $\PRF(K',i)$, as the other master programs do. Every hybrid master program has the root secret key $sk_0$ hardwired and uses it at level~$1$ (point~(e)). In hybrid $G_5$ the program hardwired at level~$w$ is the trap gate program $\tProg$. The two sides of each comparison use the same challenge bit.
\item CLTV's Claim~3.10.1 punctures one key at the two levels $w-1$ and $w$ at once. Definition~\ref{def:pprf} allows this; CLTV's Definition~A.1 is stated for one point~\cite[Appendix~A.1]{CLTV15}.
\end{itemize}

\subsection{The construction}\label{sec:construction}

\paragraph{Setup.} We use the notation of Definition~\ref{def:X} for $\Pi$: ciphertext length $\ellct$, key-tape length $\ell_{\mathrm{tape}}$, coin length $\ell_{\mathrm{coin}}$, decryption error $\eta$ and hiding error $\nu$. Every key of $\Pi$ is generated at security parameter $\lambda$, as in~\cite[Figure~5]{CLTV15}. The other parameters ($s$, $s'$, $u$, $v$, $u_{\mathrm{in}}$, $v_{\mathrm{in}}$, $\ell_{\mathrm{obf}}$ and $\ell_{\mathrm{rnd}}$) are polynomials in $\lambda$ chosen in Section~\ref{sec:params}. We fix the following conventions.
\begin{itemize}
\item \emph{Chain length and levels.} The construction has a chain length $L^*=L^*(\lambda)$, an integer with $1\le L^*\le2^\lambda$ that $\KeyGen$, $\Eval$ and the master program know. In Theorem~\ref{thm:M} they compute it from $\lambda$ in polynomial time; in Section~\ref{sec:levelled} it is an input of $\KeyGen$. A level is an integer $i$ with $0\le i\le L^*$. As an input of a master program a level is written in $\lambda+1$ bits; as an input of a pseudorandom function it is extended by zeros to the input length; in a ciphertext it is a tag of $\ell_{\mathrm{tag}}=\lceil\log(L^*+1)\rceil$ bits.
\item \emph{Circuits and total size.} Circuits given to an obfuscator are lists of gates of fan-in at most two with a list of output wires, and their total size is the number of inputs plus the number of gates plus the number of outputs (Section~\ref{sec:conventions}). Padding to a total size adds dummy gates; it changes neither the number of inputs nor the number of outputs.
\item \emph{Decoding.} An obfuscated circuit is a string in a fixed self-delimiting encoding of such lists, padded with zeros where a length is prescribed. An algorithm below that evaluates a circuit given as a string reads a string that does not encode a circuit with the expected numbers of inputs and outputs as the circuit with those numbers whose outputs are all~$0$. Deciding which case holds takes time polynomial in the length of the string. This applies to the evaluation key $\MEvk$, with $\lambda+1$ inputs and $\ell_{\mathrm{obf}}$ outputs, and to the gate obfuscations $\Lambda_i$, with $2\ellct$ inputs and $\ellct$ outputs.
\item \emph{Layered circuits.} In a layered $\NAND$ circuit the inputs form layer~$0$, each gate of layer $i\ge1$ reads two wires of layer $i-1$, and the output wire lies in the last layer, whose index is the depth. A layered circuit of depth~$0$ returns one of its inputs.
\item \emph{Pseudorandom values.} A key generation of $\Pi$ reads the first $\ell_{\mathrm{tape}}$ bits of a value of $\PRF$, and the inner obfuscator reads the first $\ell_{\mathrm{rnd}}$ bits.
\end{itemize}

\begin{construction}[the gate programs; {\cite[Figure~3]{CLTV15}}]\label{con:prog}\leanref{con:prog}
For a secret key $sk$ of $\Pi$ and a public key $pk$ (honest or trap), the randomized circuits $\Prog_{sk,pk}$ and $\tProg_{pk}$ have operands $(\alpha,\beta)\in\{0,1\}^{\ellct}\times\{0,1\}^{\ellct}$ and coins $z\in\{0,1\}^{\ell_{\mathrm{coin}}}$, and compute
\[
\Prog_{sk,pk}(\alpha,\beta;z)=\Enc\bigl(pk,\NAND(\Dec(sk,\alpha),\Dec(sk,\beta));z\bigr),\quad
\tProg_{pk}(\alpha,\beta;z)=\Enc(pk,0;z).
\]
Both have $2\ellct$ operand bits, $\ell_{\mathrm{coin}}$ coin bits and $\ellct$ output bits, and both are padded to total size $s$. Since $\Dec$ is total, both are defined on all of $\{0,1\}^{2\ellct}$. The keys may be much longer than $\ellct$ (point~(c)).
\end{construction}

\begin{construction}[the inner obfuscator; {\cite[\S2.6 and Figure~2]{CLTV15}}]\label{con:xpio}\leanref{con:xpio}
Let $P$ be a randomized circuit with $2\ellct$ operand bits, $\ell_{\mathrm{coin}}$ coin bits and $\ellct$ output bits, of total size at most $s$, and let $\varrho=(\varrho_K,\varrho_O)$ be coins. Let $K_{\mathrm{in}}=\Key(1^{u_{\mathrm{in}}};\varrho_K)$, and let $E^{(P,K_{\mathrm{in}})}$ be the deterministic circuit $x\mapsto P(x;\PRF(K_{\mathrm{in}},x))$, padded to total size $v_{\mathrm{in}}$. Then
\[
\piO(P;\varrho)=\iO\bigl(1^{v_{\mathrm{in}}},E^{(P,K_{\mathrm{in}})};\varrho_O\bigr),
\]
written in exactly $\ell_{\mathrm{obf}}$ bits. We write $\ell_{\mathrm{rnd}}$ for the length of $\varrho$.
\end{construction}

\begin{construction}[fully homomorphic encryption from $\Pi$; {\cite[\S3.4.1 and Figure~5]{CLTV15}}]\label{con:fhe}\leanref{con:fhe}
Let $\PRF$ be a puncturable pseudorandom function as in Definition~\ref{def:pprf}, at parameter $u$ and with the input and output lengths of Section~\ref{sec:params}. One key, $K$, gives the key tapes of $\Pi$, and another, $K'$, gives the coins of the inner obfuscator.

\emph{The master program.} $\MProg_{sk_0,K,K'}$ has $L^*$ hardwired and, on a level $i$:
\begin{enumerate}[nosep]
\item if $i\notin[1,L^*]$, outputs $0^{\ell_{\mathrm{obf}}}$;
\item computes $(pk_i,sk_i)=\KeyGen(1^\lambda;\PRF(K,i))$;
\item lets $sk_{i-1}=sk_0$ if $i=1$, and otherwise computes $(pk_{i-1},sk_{i-1})=\KeyGen(1^\lambda;\PRF(K,i-1))$;
\item outputs $\Lambda_i=\piO\bigl(\Prog_{sk_{i-1},pk_i};\PRF(K',i)\bigr)$.
\end{enumerate}
It is padded to total size $s'$, which also bounds the total size of every master program in Section~\ref{sec:security}.

\emph{The scheme.}
\begin{itemize}
\item $\KeyGen(1^\lambda)$: obtain $L^*$; sample $(pk_0,sk_0)\leftarrow\Pi.\KeyGen(1^\lambda)$ and $K,K'\leftarrow\Key(1^u)$; let $\MEvk\leftarrow\iO(1^v,\MProg_{sk_0,K,K'})$. Output $pk=pk_0$, $evk=(\MEvk,pk_0)$ and $sk=(sk_0,K)$.
\item $\Enc(pk,\mu)$, which receives $1^\lambda$ (Section~\ref{sec:conventions}) and so obtains $L^*$ and the tag length: output the pair $((c,0),(\bar c,0))$, where $c\leftarrow\Pi.\Enc(pk_0,\mu;U_{\ell_{\mathrm{coin}}})$ and $\bar c\leftarrow\Pi.\Enc(pk_0,1-\mu;U_{\ell_{\mathrm{coin}}})$, with independent coins.
\item $\Eval(evk,C,\hat c_1,\dots,\hat c_k)$, for a circuit $C$ over the basis of Definition~\ref{def:fhe} with $k$ inputs:
 \begin{itemize}
 \item if $k=0$, output $(\Pi.\Enc(pk_0,C();U_{\ell_{\mathrm{coin}}}),0)$;
 \item otherwise write $\hat c_j=((c_j,0),(\bar c_j,0))$, compute the dual-rail form $C'$ of $C$ given by Lemma~\ref{lem:dual-rail}, and output $\Eval_0(evk,C',(c_1,0),(\bar c_1,0),\dots,(c_k,0),(\bar c_k,0))$.
 \end{itemize}
\item $\Eval_0(evk,C',(a_1,0),\dots,(a_{k'},0))$, for a layered $\NAND$ circuit $C'$ of depth $\ell$ with $k'$ inputs:
 \begin{itemize}
 \item if $\ell>L^*$, output $(0^{\ellct},0)$; if $\ell=0$, output the input $(a_j,0)$ that $C'$ returns;
 \item otherwise, for $i=1,\dots,\ell$: let $\Lambda_i=\MEvk(i)$, and for each gate $g$ of layer~$i$, whose input wires hold the ciphertexts $\alpha(g)$ and $\beta(g)$, put $\gamma(g)=\Lambda_i(\alpha(g),\beta(g))$ on its output wire. Output $(c^*,\ell)$, where $c^*$ is the ciphertext on the output wire.
 \end{itemize}
\item $\Dec(sk,(c,i))$: let $sk_i=sk_0$ if $i=0$, and otherwise $(pk_i,sk_i)=\KeyGen(1^\lambda;\PRF(K,i))$; output $\Pi.\Dec(sk_i,c)$. On a fresh pair, $\Dec$ decrypts its first component.
\end{itemize}
\end{construction}

The security proof uses two more kinds of master program, both padded to total size $s'$.

\begin{construction}[the trap and hybrid master programs; {\cite[Figure~5]{CLTV15}}]\label{con:masters}\leanref{con:masters}
Let $sk_0$, $K$ and $K'$ be as in $\KeyGen$. On levels $i\notin[1,L^*]$, the programs below output $0^{\ell_{\mathrm{obf}}}$.
\begin{itemize}
\item The \emph{trap master program} $\tMProg_{K,K'}$, on $i\in[1,L^*]$, computes $tpk_i=\tKeyGen(1^\lambda;\PRF(K,i))$ and outputs $\piO(\tProg_{tpk_i};\PRF(K',i))$.
\item For $0\le j\le L^*$, let $w=L^*-j$. The \emph{hybrid master program} $\hMProg_j=\hMProg_{j,sk_0,K,K'}$, on $i\in[1,L^*]$, acts as $\MProg_{sk_0,K,K'}$ if $i<w$ and as $\tMProg_{K,K'}$ if $i>w$. At $i=w$ it computes $sk_{w-1}$ as $\MProg$ does ($sk_0$ if $w=1$), lets $tpk_w=\tKeyGen(1^\lambda;\PRF(K,w))$, and outputs $\piO(\Prog_{sk_{w-1},tpk_w};\PRF(K',w))$.
\end{itemize}
\end{construction}

$\hMProg_{L^*}$ and $\tMProg_{K,K'}$ compute the same function, since at $j=L^*$ every level of $[1,L^*]$ lies above $w=0$. $\hMProg_0$ differs from $\MProg_{sk_0,K,K'}$ only at level $L^*$, where it uses a trap destination key (point~(f)).

\paragraph{Efficiency and compactness.} $\KeyGen$, $\Enc$ and $\Dec$ take time $\poly(\lambda)$, since $L^*$ is obtained in polynomial time, levels have at most $\lambda+1$ bits and the master program has total size $s'$. $\Eval$ takes time polynomial in $\lambda$, the number of inputs of $C$ and its number of gates. It reads the input ciphertexts, computes the dual-rail form for circuits with at least one input (Lemma~\ref{lem:dual-rail}), and uses $\Eval_0$ to evaluate $\MEvk$ once per layer and a circuit given by $\ell_{\mathrm{obf}}$ bits once per gate. An evaluated ciphertext is a pair $(c,i)$ with $|c|=\ellct$ and a tag of $\ell_{\mathrm{tag}}\le\lambda+1$ bits, for every circuit, so the scheme is compact. A fresh ciphertext is a pair of two such ciphertexts at level~$0$; fresh pairs and evaluated ciphertexts have different lengths, so $\Dec$ tells them apart. The gate programs compute only $\NAND$, as CLTV's do; $\Eval$ applies them to dual-rail forms.

\paragraph{No circular assumption.} The keys form a chain $pk_0,pk_1,\dots,pk_{L^*}$. The gate program of level $i$ holds $sk_{i-1}$ and encrypts under $pk_i$, so no level encrypts under the key whose secret it holds. (This is a statement about indices; the proof does not need the keys of different levels to be distinct strings.) The security proof in Section~\ref{sec:security} uses only~\ref{M-i}--\ref{M-iii}.

\subsection{Points our use of CLTV makes explicit}\label{sec:corrections}

Our instantiation of CLTV needs the following conventions and quantitative forms. We state and prove each one here, in the order of the list in Section~\ref{sec:ov-cltv}. Points~(a)--(c) concern the step through the inner obfuscator, which Corollary~\ref{cor:gate} sums up. Point~(d) concerns correctness. Points~(e) and~(f) are the two ends of the hybrid argument of Section~\ref{sec:security}, and point~(g) is a convention of our encryption.

\subsubsection{(a) Hiding given the trap key}\label{sec:corr-a}

CLTV call a trapdoor encryption scheme $\mu$-hiding~\cite[Definition~3.3]{CLTV15} if for every non-uniform PPT adversary $A$,
\[
\bigl|\Pr[A(\Enc_{tpk}(0))=1]-\Pr[A(\Enc_{tpk}(1))=1]\bigr|\le\mu(\lambda),\qquad tpk\leftarrow\tKeyGen(1^\lambda).
\]
The adversary sees the ciphertext only. The class $S_\Pi$ of their Figure~4 consists of the samplers $D^{SK}$, one for each sequence $SK=\{sk_\lambda\}$: $D^{SK}$ samples $tpk\leftarrow\tKeyGen(1^\lambda)$ and outputs $C_0=\Prog_{sk_\lambda,tpk}$, $C_1=\tProg_{tpk}$ and $z=tpk$. A sampler is \emph{X-Ind}~\cite[Definitions~2.9 and~2.10]{CLTV15} if, with overwhelming probability, its two circuits agree on every coin string at every input outside a set of at most $X$ inputs fixed in advance, and every non-uniform PPT pair $(A_1,A_2)$ has advantage at most $\negl\cdot X^{-1}$ in the following \emph{static-input experiment}: $A_1$ outputs $(x,st)$; then $(C_0,C_1,z)$ is sampled, $b\leftarrow\{0,1\}$ and $y\leftarrow C_b(x)$; and $A_2(st,C_0,C_1,z,x,y)$ outputs a bit $b'$. The advantage is $\Pr[b'=b]-\frac12$.

In this experiment $A_2$ sees the trap key, both in $z$ and inside the circuits. So the step needs hiding against adversaries that see the key.

\begin{definition}[key-visible hiding]\label{def:kv}\leanref{def:kv}
A trapdoor encryption scheme is \emph{key-visibly $\mu$-hiding} if for every non-uniform PPT adversary $A$ and all large $\lambda$,
\[
\bigl|\Pr[A(tpk,\Enc_{tpk}(0))=1]-\Pr[A(tpk,\Enc_{tpk}(1))=1]\bigr|\le\mu(\lambda),\qquad tpk\leftarrow\tKeyGen(1^\lambda).
\]
It is \emph{statistically} key-visibly $\mu$-hiding if the two pairs are within statistical distance $\mu(\lambda)$. Condition~\ref{X3} says that $\Pi$ is statistically key-visibly $\nu$-hiding.
\end{definition}

CLTV obtain their $\mu$-hiding schemes from $\mu$-rerandomizable encryption~\cite[Definition~3.4 and Claim~3.1.3]{CLTV15}, whose definition gives the adversary the public key. The claim below is CLTV's Claim~3.4.1 with Definition~\ref{def:kv}. We state it for sequences of secret keys of $\Pi$, which is all we use.

\begin{claim}[CLTV's Claim~3.4.1 with key-visible hiding]\label{cl:341}\leanref{cl:341}
Let $\Pi$ be key-visibly $\nu$-hiding with $\nu=\negl(\lambda)\cdot2^{-2\ellct(\lambda)}$, where $\ellct$ bounds the length of ciphertexts (not of keys; point~(c)). Let $SK=\{sk_\lambda\}$, where each $sk_\lambda$ is a secret key in the support of $\Pi.\KeyGen(1^\lambda)$. Then $D^{SK}$ is an X-Ind sampler for every $X$ with $X(a)\le2^a$ for each parameter $a$ and $X(s(\lambda))=2^{2\ellct(\lambda)}$, where $s(\lambda)$ is the inner parameter in CLTV's claim. More precisely, fix $\lambda$, an input $x\in\{0,1\}^{2\ellct}$ and a string $st$. For every $A_2$ there is an adversary $A_2'$ of size $|A_2|+\poly(\lambda)$ against Definition~\ref{def:kv} such that, with $(C_0,C_1,z)\leftarrow D^{SK}$,
\begin{equation}\label{eq:static}
\bigl|\Pr[A_2(st,C_0,C_1,z,x,C_0(x))=1]-\Pr[A_2(st,C_0,C_1,z,x,C_1(x))=1]\bigr|\le\Adv_{A_2'}(\lambda),
\end{equation}
and the left side is $0$ when $\NAND(\Dec(sk_\lambda,\alpha),\Dec(sk_\lambda,\beta))=0$ for $x=(\alpha,\beta)$. If $\Pi$ satisfies~\ref{X3}, then $\SD\bigl((C_0,C_1,z,C_0(x)),(C_0,C_1,z,C_1(x))\bigr)\le\nu(\lambda)$ for every $x$.
\end{claim}

\begin{proof}
Write $sk=sk_\lambda$ and $x=(\alpha,\beta)$, and let $a=\NAND(\Dec(sk,\alpha),\Dec(sk,\beta))$. Since $\Dec$ is total, $a$ is a bit fixed by $sk$ and $x$. The map $\Phi(tpk)=(\Prog_{sk,tpk},\tProg_{tpk},tpk)$ is deterministic and computable in time $\poly(\lambda)$, and $D^{SK}$ outputs $\Phi(tpk)$ with $tpk\leftarrow\tKeyGen(1^\lambda)$. Given $tpk$, $C_0(x)=\Enc(tpk,a;U_{\ell_{\mathrm{coin}}})$ and $C_1(x)=\Enc(tpk,0;U_{\ell_{\mathrm{coin}}})$. If $a=0$, these have the same law, and the left side of~\eqref{eq:static} is $0$. If $a=1$, let $A_2'(tpk,y)=A_2(st,\Phi(tpk),x,y)$, with $st$, $x$ and $sk$ hardwired; its advantage in Definition~\ref{def:kv} is the left side of~\eqref{eq:static}. The statistical statement follows by applying the map $(tpk,y)\mapsto(\Phi(tpk),y)$, which does not increase statistical distance.

The differing set is the domain $\{0,1\}^{2\ellct}$, of size $2^{2\ellct}\le2^s$ since the $2\ellct$ operand bits already count toward $s$. The inner obfuscation parameter $v_{\mathrm{in}}$ also satisfies $v_{\mathrm{in}}\ge2\ellct$ by the choice in Section~\ref{sec:params} below. In CLTV's notation one may choose $s(\lambda)$ to be a strictly increasing polynomial padding bound and set $X(a)=1$ outside its range. In the static-input experiment, the output $(x,st)$ of $A_1$ is independent of the sample. Fix $(x,st)$, and let $p_0$ and $p_1$ be the probabilities that $A_2$ outputs $1$ when $y\leftarrow C_0(x)$ and when $y\leftarrow C_1(x)$. Since $b'$ is the output of $A_2$, the conditional advantage is
\[
\Pr[b'=b\mid x,st]-\tfrac12=\tfrac12(p_1-p_0)\le\tfrac12|p_1-p_0|\le\tfrac12\nu(\lambda),
\]
by~\eqref{eq:static} and Definition~\ref{def:kv}. Averaging over $(x,st)$ bounds the advantage by $\nu/2=\negl\cdot X^{-1}$.
\end{proof}

The proof uses the key-visible form: the sampler's output contains $\Phi(tpk)$, which is computed from the trap key, so the hiding must hold against distinguishers that see $tpk$.

\subsubsection{(b) A quantitative form of CLTV's Theorem~2.5}\label{sec:corr-b}

CLTV's Theorem~2.5 is qualitative, and its proof in their Appendix~B.2 argues by contradiction. Their Lemma~3.10 needs the gap of the inner obfuscator to be at most $\negl/L$, so we read an explicit bound off the hybrids of Appendix~B.2. The hybrids are CLTV's; we index them by the number of inputs already changed and add up their losses.

\begin{lemma}[CLTV's Theorem~2.5, quantitatively]\label{lem:Q}\leanref{lem:Q}
Let $\piO$ be as in Construction~\ref{con:xpio}. For an adversary $A$, let $\varepsilon_{\mathrm{step}}(\lambda)$ be the larger of the gap of $\iO$ at parameter $v_{\mathrm{in}}$ and the gap of the inner puncturable pseudorandom function at parameter $u_{\mathrm{in}}$, punctured at one point, against adversaries of size $|A|+\poly(\lambda)$, where the polynomial depends only on the construction and not on $A$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Security.} Let $\mathcal D$ be a distribution over triples $(C_0,C_1,z)$, where $C_0$ and $C_1$ are randomized circuits with $2\ellct$ operand bits, $\ell_{\mathrm{coin}}$ coin bits and $\ellct$ output bits, both of total size $s$, and $z$ is a string of polynomial length. Let
\[
\Delta=\max_{x\in\{0,1\}^{2\ellct}}\SD\bigl((C_0,C_1,z,C_0(x;U_{\ell_{\mathrm{coin}}})),\ (C_0,C_1,z,C_1(x;U_{\ell_{\mathrm{coin}}}))\bigr),\qquad(C_0,C_1,z)\leftarrow\mathcal D.
\]
Then for every adversary $A$, with $\varepsilon_{\mathrm{step}}$ defined from this $A$ and with $(C_0,C_1,z)\leftarrow\mathcal D$ independent of the coins of $\piO$,
\begin{equation}\label{eq:Q}
\bigl|\Pr[A(C_0,C_1,\piO(C_0),z)=1]-\Pr[A(C_0,C_1,\piO(C_1),z)=1]\bigr|\le2^{2\ellct}\Delta+(4\cdot2^{2\ellct}+2)\,\varepsilon_{\mathrm{step}}.
\end{equation}
\item \emph{Correctness on a batch.} Let $P$ be a randomized circuit as in Construction~\ref{con:xpio}, and let $D$ be an adversary that submits a list of $q$ distinct inputs $x_1,\dots,x_q$ all at once and receives either the values $P(x_j;U_{\ell_{\mathrm{coin}}})$, with independent coins, or the values $\Lambda(x_j)$, with $\Lambda\leftarrow\piO(P)$. If $\iO$ is correct over its coins (Definition~\ref{def:iO}), then for all large $\lambda$ the advantage of $D$ is at most $\varepsilon_{F,\mathrm{in}}^{(q)}+2^{-v_{\mathrm{in}}}$, where $\varepsilon_{F,\mathrm{in}}^{(q)}$ is the gap of the inner pseudorandom function on $q$ fixed distinct inputs against tests of size $|D|+\poly(\lambda)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Security.} Let $N=2^{2\ellct}$ and list the inputs as $x_1<\dots<x_N$ in binary order. For $0\le j\le N$, let $E_j$ be the deterministic circuit that, on $x$, outputs $C_1(x;\PRF(K_{\mathrm{in}},x))$ if $x$ is one of $x_1,\dots,x_j$ and $C_0(x;\PRF(K_{\mathrm{in}},x))$ otherwise, padded to total size $v_{\mathrm{in}}$; so $E_j$ has changed $j$ points. (At $j=0$ and $j=N$ the test on $x$ is constant.) $E_0$ computes the same function as $E^{(C_0,K_{\mathrm{in}})}$, and $E_N$ the same as $E^{(C_1,K_{\mathrm{in}})}$. In the hybrid $\mathsf{Hyb}_j$, $A$ receives $(C_0,C_1,\iO(1^{v_{\mathrm{in}}},E_j),z)$.

Replacing $E^{(C_0,K_{\mathrm{in}})}$ by $E_0$, and $E_N$ by $E^{(C_1,K_{\mathrm{in}})}$, costs $\varepsilon_{\mathrm{step}}$ each, by the security of $\iO$. For $j<N$, let $x=x_{j+1}$. We pass from $\mathsf{Hyb}_j$ to $\mathsf{Hyb}_{j+1}$ in five steps.
\begin{enumerate}[nosep]
\item Puncture $K_{\mathrm{in}}$ at $x$ and hardwire $y=C_0(x;\PRF(K_{\mathrm{in}},x))$ as the output at $x$. The function does not change; cost $\varepsilon_{\mathrm{step}}$ (obfuscator).
\item Let $y=C_0(x;r)$ with $r$ uniform; cost $\varepsilon_{\mathrm{step}}$ (punctured pseudorandomness).
\item Let $y=C_1(x;r)$; cost at most $\Delta$, as shown below.
\item Let $y=C_1(x;\PRF(K_{\mathrm{in}},x))$; cost $\varepsilon_{\mathrm{step}}$.
\item Remove the puncture; the circuit now computes the function of $E_{j+1}$; cost $\varepsilon_{\mathrm{step}}$.
\end{enumerate}
In step~3 the input of $A$ is $f(C_0,C_1,z,y;R)$ in both hybrids, for a fixed function $f$ and randomness $R$ (the inner key, its puncturing and the coins of $\iO$) independent of $(C_0,C_1,z,y)$. Applying $f$ does not increase statistical distance, so the step costs at most
\[
\SD\bigl((C_0,C_1,z,C_0(x;U_{\ell_{\mathrm{coin}}})),\ (C_0,C_1,z,C_1(x;U_{\ell_{\mathrm{coin}}}))\bigr)\le\Delta.
\]
(The bound is applied to the joint law with the triple; $\Delta$ is not a bound for a fixed triple.) In each other step a reduction receives its challenge (an obfuscation, or a punctured key with a value), has a triple that maximizes the difference of that step and the index $j$ fixed by advice, builds the hybrid circuit and gives the view to $A$; its size is $|A|+\poly(\lambda)$. The two circuits of each obfuscation step compute the same function and have total size $v_{\mathrm{in}}$, $2\ellct$ inputs and $\ellct$ outputs, as Definition~\ref{def:iO} requires. Adding the losses along the chain gives~\eqref{eq:Q}: $N\Delta$ from the steps~3, and $(4N+2)\varepsilon_{\mathrm{step}}$ from the others.

\emph{Correctness.} Fix the coins of $D$, and with them its list, to a worst choice. Replacing the fresh coins at the $q$ distinct inputs by the values $\PRF(K_{\mathrm{in}},x_j)$ costs at most $\varepsilon_{F,\mathrm{in}}^{(q)}$: a test receives the $q$ values, computes $P(x_j;\cdot)$ on them and finishes $D$. The resulting answers are $E^{(P,K_{\mathrm{in}})}(x_j)$. For every fixed $K_{\mathrm{in}}$, the obfuscation $\iO(1^{v_{\mathrm{in}}},E^{(P,K_{\mathrm{in}})})$ computes $E^{(P,K_{\mathrm{in}})}$ on every input except with probability at most $2^{-v_{\mathrm{in}}}$ over its coins (Definition~\ref{def:iO}, for large $\lambda$), so the answers change with at most this probability. For an empty list there is nothing to distinguish.
\end{proof}

\begin{corollary}[the gate switch]\label{cor:gate}\leanref{cor:gate}
Let $\Pi$ satisfy~\ref{X3}. Fix a secret key $sk$ in the support of $\Pi.\KeyGen(1^\lambda)$, let $tpk\leftarrow\tKeyGen(1^\lambda)$, $P=\Prog_{sk,tpk}$ and $tP=\tProg_{tpk}$. For every adversary $A$,
\[
\bigl|\Pr[A(P,tP,\piO(P),tpk)=1]-\Pr[A(P,tP,\piO(tP),tpk)=1]\bigr|\le2^{2\ellct}\nu+(4\cdot2^{2\ellct}+2)\,\varepsilon_{\mathrm{step}}.
\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:Q}(1) to the sampler $D^{SK}$ with $sk_\lambda=sk$. Claim~\ref{cl:341} gives $\Delta\le\nu$.
\end{proof}

\subsubsection{(c) Lengths}\label{sec:corr-c}

CLTV assume that ``the public, secret keys and ciphertexts of $\Pi$ have lengths bounded by $l(\lambda)$''~\cite[\S3.3]{CLTV15}; their Figure~3 takes $sk$, $pk$, $tpk$, $\alpha$ and $\beta$ to be strings of length $l(\lambda)$, and their Figure~4 takes $SK$ to be a sequence of strings of length $l(\lambda)$. In their Claim~3.4.1, $l$ is ``an upperbound on the length of the ciphertexts''. Our $\ellct$ bounds ciphertexts only. For the scheme of Section~\ref{sec:lpn-x} this matters. Its public keys have $\Theta(n^{1026}/\log n)$ bits and its ciphertexts $2n$ bits, and its hiding error cannot be below $2^{-2|pk|}$: under a trap key whose matrix $\mathbf B$ has a zero row, which has probability at least $2^{-m}$, encryptions of $0$ and $1$ differ in a fixed coordinate, so $\nu\ge2^{-m}$, while $2^{-2|pk|}\le2^{-2m}$.

In the proofs, $\ellct$ enters in two places only. The first is the operand domain $\{0,1\}^{2\ellct}$ of $\Prog$ and $\tProg$, which is the differing set of Claim~\ref{cl:341} and the set enumerated in the proof of Lemma~\ref{lem:Q}. The second is the length of the scheme's ciphertexts. Keys are hardwired in circuits or computed inside master programs, so their length enters only through the total sizes $s$ and $s'$, which are polynomial for keys of polynomial length. In Claim~\ref{cl:341} the sequence $SK$ consists of secret keys of $\Pi$, whose length is a fixed polynomial. Nothing else in CLTV's Lemmas~3.9 and~3.10, Claim~3.4.1 or Theorem~2.5 refers to the length of keys.

\subsubsection{(d) Approximate correctness}\label{sec:corr-d}

Three components are only approximately correct: the outer obfuscator, whose error is at most $2^{-v}$ over its coins (Definition~\ref{def:iO}); the inner obfuscator (Lemma~\ref{lem:Q}(2)); and $\Pi$, whose error $\eta$ is an average over keys and coins (condition~\ref{X1}). CLTV use correctness only in their proofs of homomorphism, Lemma~3.9 for the full scheme and Lemma~3.3 for the levelled one, and in the correctness half of their Appendix~B.2. Their Lemma~3.9 already uses the outer obfuscator in the form of Definition~\ref{def:iO}, ``with overwhelming probability over the choice of the random coins of iO''. Their Lemma~3.3 uses of $\Pi$ only that a fresh encryption decrypts correctly except with negligible probability.

We prove both lemmas again with explicit error terms. Lemma~\ref{lem:lhe-correct} is CLTV's Lemma~3.3 for one layered circuit, with independent keys and coins. Lemma~\ref{lem:correct} is their Lemma~3.9: it passes from the scheme to the experiment of Lemma~\ref{lem:lhe-correct}, at the points where the keys and the inner coins come from the outer pseudorandom function, and then applies it to the dual-rail form.

\begin{lemma}[levelled evaluation; CLTV's Lemma~3.3 with explicit error]\label{lem:lhe-correct}\leanref{lem:lhe-correct}
Assume that $\iO$ is correct over its coins (Definition~\ref{def:iO}), and let $\Pi$ satisfy~\ref{X1}. Let $C$ be a layered $\NAND$ circuit of depth $\ell\ge1$ with $k$ inputs and $g$ gates, and let $\mu_1,\dots,\mu_k$ be bits. Let $(pk_i,sk_i)\leftarrow\Pi.\KeyGen(1^\lambda)$ for $0\le i\le\ell$, let $\Lambda_i\leftarrow\piO(\Prog_{sk_{i-1},pk_i})$ for $1\le i\le\ell$, and let $c_j\leftarrow\Pi.\Enc(pk_0,\mu_j;U_{\ell_{\mathrm{coin}}})$ for $1\le j\le k$, each sampled with its own independent coins. Evaluate $C$ on $c_1,\dots,c_k$ layer by layer as $\Eval_0$ does, with $\Lambda_i$ at layer $i$, and let $c^*$ be the ciphertext on the output wire. For all large $\lambda$,
\[
\Pr\bigl[\Pi.\Dec(sk_\ell,c^*)\ne C(\mu_1,\dots,\mu_k)\bigr]\le\ell\bigl(\varepsilon_{F,\mathrm{in}}^{(g)}+2^{-v_{\mathrm{in}}}\bigr)+(k+g)\,\eta(\lambda),
\]
where $\varepsilon_{F,\mathrm{in}}^{(g)}$ is the largest gap of the inner pseudorandom function on at most $g$ fixed distinct inputs, against tests of size $\poly(\lambda,|C|)$.
\end{lemma}

\begin{proof}
Call the event in question $\mathrm{Bad}$. For $0\le j\le\ell$, let $\mathrm{Exp}^j$ evaluate layers $1,\dots,j$ with $\Lambda_1,\dots,\Lambda_j$, and each layer $i>j$ by computing $P_i=\Prog_{sk_{i-1},pk_i}$ directly, with fresh coins for each distinct ordered pair $(\alpha,\beta)$ of that layer; a gate whose input pair already occurred in the same layer reuses the earlier output. Since each $\Lambda_i$ is deterministic, $\mathrm{Exp}^\ell$ is the experiment of the lemma.

\emph{The inner obfuscator.} Fix all key pairs, and let $j<\ell$. Consider a distinguisher that obfuscates $P_1,\dots,P_j$ itself, evaluates layers $1,\dots,j$, forms the list of distinct input pairs of layer $j+1$, submits it to the experiment of Lemma~\ref{lem:Q}(2) for $P_{j+1}$, copies the answers to repeated pairs, completes the higher layers with their own caches and tests $\mathrm{Bad}$. It sees $\mathrm{Exp}^{j+1}$ or $\mathrm{Exp}^{j}$, according to the answers it receives. The list has at most $g$ entries and is formed before any answer is needed. Averaging over the keys, $|\Pr[\mathrm{Bad}\text{ in }\mathrm{Exp}^{j+1}]-\Pr[\mathrm{Bad}\text{ in }\mathrm{Exp}^{j}]|\le\varepsilon_{F,\mathrm{in}}^{(g)}+2^{-v_{\mathrm{in}}}$.

\emph{The encryption.} In $\mathrm{Exp}^0$ at most $k+g$ ciphertexts are generated: the $k$ inputs under $pk_0$, and, for each distinct pair $(\alpha,\beta)$ of layer $i$, one encryption $\Enc(pk_i,b;U_{\ell_{\mathrm{coin}}})$ of the bit $b$ that $\Prog_{sk_{i-1},pk_i}$ computes from $(\alpha,\beta)$. Call a generated ciphertext \emph{good} if it decrypts under the secret key of its level to the bit it encrypts. Fix the keys and coins of the levels below $i$ and the input ciphertexts. This fixes the pairs of layer $i$ and their bits $b$, while $(pk_i,sk_i)$ and the coins of layer $i$ keep their laws, since key~$i$ is used only as the destination at layer $i$ and to decrypt at layer $i+1$. So each ciphertext of layer $i$ is bad with probability at most $\eta$ by~\ref{X1}, and so is each input ciphertext. By linearity of expectation, all generated ciphertexts are good except with probability $(k+g)\eta$. If all are good, induction over the layers shows that the ciphertext on each wire of layer $i$ decrypts under $sk_i$ to the value of that wire in the evaluation of $C$ on $\mu_1,\dots,\mu_k$; a repeated pair receives the same good ciphertext. The output wire lies in layer $\ell$, so $\Pr[\mathrm{Bad}\text{ in }\mathrm{Exp}^0]\le(k+g)\eta$. Adding the $\ell$ steps above gives the bound.
\end{proof}

\begin{lemma}[correctness; CLTV's Lemma~3.9 with explicit error]\label{lem:correct}\leanref{lem:correct}
Consider Construction~\ref{con:fhe} with a chain length $1\le L^*\le2^\lambda$, with an obfuscator and pseudorandom functions as in hypotheses~\ref{M-i} and~\ref{M-ii} of Theorem~\ref{thm:M}, and let $\Pi$ satisfy~\ref{X1}. Let $(pk,evk,sk)\leftarrow\KeyGen(1^\lambda)$.
\begin{enumerate}[label=(\roman*)]
\item Let $C$ be a layered $\NAND$ circuit of depth $\ell$ with $1\le\ell\le L^*$, with $k$ inputs and $g$ gates, let $\mu_1,\dots,\mu_k$ be bits, and let $c_j\leftarrow\Pi.\Enc(pk_0,\mu_j;U_{\ell_{\mathrm{coin}}})$ with independent coins. For all large $\lambda$,
\[
\begin{split}
&\Pr\bigl[\Dec(sk,\Eval_0(evk,C,(c_1,0),\dots,(c_k,0)))\ne C(\mu_1,\dots,\mu_k)\bigr]\\
&\qquad\le2^{-v}+2\varepsilon_F^{(\ell)}+\ell\bigl(\varepsilon_{F,\mathrm{in}}^{(g)}+2^{-v_{\mathrm{in}}}\bigr)+(k+g)\,\eta(\lambda),
\end{split}
\]
where $\varepsilon_F^{(\ell)}$ is the gap of the outer pseudorandom function on $\ell$ fixed distinct inputs against tests of size $\poly(\lambda,|C|)$, and $\varepsilon_{F,\mathrm{in}}^{(g)}$ is as in Lemma~\ref{lem:lhe-correct}.
\item Let $C$ be a circuit over the basis of Definition~\ref{def:fhe} with $k$ inputs, let $\mu_1,\dots,\mu_k$ be bits, and let $\hat c_j\leftarrow\Enc(pk,\mu_j)$. If $k\ge1$, let $C'$ be the dual-rail form of $C$ given by Lemma~\ref{lem:dual-rail}, of depth $\ell'$ and with $g'$ gates, and suppose that $\ell'\le L^*$. If $\ell'\ge1$, the probability that $\Dec(sk,\Eval(evk,C,\hat c_1,\dots,\hat c_k))\ne C(\mu_1,\dots,\mu_k)$ is at most the bound of~(i) with $(\ell',2k,g')$ in place of $(\ell,k,g)$, that is, $2^{-v}+2\varepsilon_F^{(\ell')}+\ell'(\varepsilon_{F,\mathrm{in}}^{(g')}+2^{-v_{\mathrm{in}}})+(2k+g')\eta$. At converted depth $\ell'=0$, and for $k=0$, it is at most $\eta(\lambda)$.
\end{enumerate}
With the parameters of Section~\ref{sec:params}, the bound of~(ii) is negligible for every family of circuits of polynomial size whose dual-rail forms have depth at most $L^*(\lambda)$ for all large $\lambda$.
\end{lemma}

\begin{proof}
(i) Call the event in question $\mathrm{Bad}$.

\emph{Step 1: the outer obfuscator.} For every fixed $(sk_0,K,K')$, the probability over the coins of $\iO$ that $\MEvk$ fails to compute $\MProg_{sk_0,K,K'}$ on some input is at most $2^{-v}$ (Definition~\ref{def:iO}). Let $\mathrm{Exp}_1$ be the experiment in which $\Eval_0$ uses $\Lambda_i=\MProg_{sk_0,K,K'}(i)$ in place of $\MEvk(i)$. The two experiments agree unless $\MEvk$ errs, so $\Pr[\mathrm{Bad}]\le2^{-v}+\Pr[\mathrm{Bad}\text{ in }\mathrm{Exp}_1]$.

\emph{Step 2: the outer pseudorandom function.} $\mathrm{Exp}_1$ depends on $K$ only through the values $\PRF(K,i)$ for $1\le i\le\ell$ (level~$1$ uses $sk_0$, and $\Dec$ uses $\PRF(K,\ell)$), and on $K'$ only through the values $\PRF(K',i)$ for $1\le i\le\ell$; these are levels of the master program because $\ell\le L^*$. Given these $2\ell$ values, a circuit of size $\poly(\lambda,|C|)$ that samples $(pk_0,sk_0)$ and the input ciphertexts itself can carry out $\mathrm{Exp}_1$ and test $\mathrm{Bad}$. Replacing first the values of $K$, then those of $K'$, by independent uniform strings changes the probability of $\mathrm{Bad}$ by at most $2\varepsilon_F^{(\ell)}$. The result is the experiment of Lemma~\ref{lem:lhe-correct}: the key pairs $(pk_i,sk_i)=\KeyGen(1^\lambda;U_{\ell_{\mathrm{tape}}})$ for $1\le i\le\ell$ are independent of each other and of the root pair, the obfuscations $\Lambda_i$ have independent coins, and $\Dec$ uses $sk_\ell$. Lemma~\ref{lem:lhe-correct} bounds the rest.

(ii) For $k\ge1$ and $\ell'\ge1$, $\Eval$ applies $\Eval_0$ to $C'$ and the $2k$ ciphertexts $c_1,\bar c_1,\dots,c_k,\bar c_k$, which are independent encryptions under $pk_0$ of the bits $\mu_1,1-\mu_1,\dots,\mu_k,1-\mu_k$. Part~(i) applies, and $C'(\mu_1,1-\mu_1,\dots,\mu_k,1-\mu_k)=C(\mu_1,\dots,\mu_k)$ because $C'$ is a dual-rail form of $C$. At converted depth $0$, $\Eval$ returns the input $(c_j,0)$, where $\mu_j$ is the input bit that $C$ returns, and for $k=0$ it returns a fresh encryption of $C()$ at level~$0$. Either is decrypted with $sk_0$ and is wrong with probability at most $\eta$.

For a family of polynomial size, $k$, $g'$ and $\ell'\le g'$ are polynomial in $\lambda$ (Lemma~\ref{lem:dual-rail}), the tests have polynomial size, and the parameters of Section~\ref{sec:params} make both pseudorandom-function gaps at most $2^{-2\lambda}$ for large $\lambda$. Since $v,v_{\mathrm{in}}\ge\lambda$ and $\eta$ is negligible, the bound is negligible.
\end{proof}

\paragraph{Security does not depend on correctness.} The proofs of Lemmas~\ref{lem:top} and~\ref{lem:chain-step} and of Theorem~\ref{thm:security}, like CLTV's proof of Lemma~3.10 and the security half of their Appendix~B.2, use no correctness. Each obfuscation step there compares two circuits that compute the same function: a hardwired value equals the value that the other circuit computes at that input, because $\KeyGen$, $\tKeyGen$ and $\piO$ are deterministic once their tapes are given, and a punctured key gives the exact values of $\PRF$ off the punctured set. This holds whether or not the obfuscations involved are correct. The last step uses Lemma~\ref{lem:X-cpa-pair}, which uses no correctness either. So approximate correctness affects only Lemmas~\ref{lem:lhe-correct} and~\ref{lem:correct}.

\subsubsection{(e) The root key}\label{sec:corr-e}

CLTV's key generation samples the root pair $(pk_0,sk_0)$ with independent coins; fresh encryptions use $pk_0$, decryption at level~$0$ uses $sk_0$, and $sk_0$ is hardwired in the master program~\cite[\S3.4.1 and Figure~5]{CLTV15}. Their Figure~5 writes the computation of $(pk_{i-1},sk_{i-1})$ from $\PRF(K,i-1)$ (in our notation) for every $i$, including $i=1$. We make explicit that level~$1$ decrypts with the hardwired $sk_0$, which matches $pk_0$: in Construction~\ref{con:fhe}, and in every master program of Construction~\ref{con:masters}, $sk_{i-1}=sk_0$ when $i=1$. In the security proof the root pair is the same in every hybrid. The last step of the chain, at $w=1$, has no level~$0$ to switch, so the root key is never switched and stays honest until the final comparison, which Lemma~\ref{lem:X-cpa-pair} bounds (Theorem~\ref{thm:security}).

\subsubsection{(f) The top destination key}\label{sec:corr-f}

CLTV's hybrid $H_j$, for $0\le j\le L$, obfuscates the program $\hMProg_j$ of their Figure~5, which at level $L-j$ encrypts under a trap key and above it outputs trap programs; in our notation, with $L^*$ levels, these are the programs of Construction~\ref{con:masters}. So $\hMProg_0$ already uses a trap destination key at the top level $L^*$, while the master program of the scheme uses the honest key $pk_{L^*}$ there, and the two programs need not compute the same function. The step from the real evaluation key to $H_0$ therefore changes a key, and we make it a key switch of its own (Lemma~\ref{lem:top}). It consists of the moves of CLTV's Claim~3.10.1 at the top level, without the step through the inner obfuscator, and costs $2\varepsilon_O+2\varepsilon_F+\varepsilon_{\mathrm{key}}$. With it, each of the destination keys $pk_1,\dots,pk_{L^*}$ is switched once. At the other end, $\hMProg_{L^*}$ and $\tMProg$ compute the same function, so that step is a single obfuscation step.

\subsubsection{(g) Complements}\label{sec:corr-g}

CLTV's evaluation takes layered circuits of $\NAND$ gates~\cite[\S3.3 and~\S3.4.1]{CLTV15}. We make explicit how a circuit over any fixed complete basis is brought to a form that the layer-by-layer evaluation $\Eval_0$ computes correctly.

Suppose each input bit were given as one ciphertext at level~$0$. The gate program of level~$i$ decrypts two ciphertexts of level $i-1$, so the inputs enter only at layer~$0$. By induction on $i$, every wire of layer $i$ computes a function of the inputs that is nondecreasing for even $i$ and nonincreasing for odd $i$: the $\NAND$ of two nondecreasing functions is nonincreasing, and conversely. A constant is both nondecreasing and nonincreasing, so constants do not help. Exclusive-or is neither, so no output computes it. Our convention is therefore that $\Enc$ encrypts each bit together with its complement, and that $\Eval$ converts the circuit into the following form. This is a convention of our construction: the observation above concerns layer-by-layer evaluation with one ciphertext per input bit, and does not assert a property of every CLTV evaluation.

\begin{definition}[dual-rail form]\label{def:dual-rail}\leanref{def:dual-rail}
Let $C$ be a circuit with $k$ inputs. A layered $\NAND$ circuit $C'$ with $2k$ inputs is a \emph{dual-rail form} of $C$ if
\[
C'(x_1,1-x_1,\dots,x_k,1-x_k)=C(x_1,\dots,x_k)\qquad\text{for every }x\in\{0,1\}^k.
\]
That is, the inputs of $C'$ are read as $x_1,\neg x_1,\dots,x_k,\neg x_k$.
\end{definition}

\begin{lemma}[conversion to dual-rail form]\label{lem:dual-rail}\leanref{lem:dual-rail}
Let $C$ be a circuit with $k\ge1$ inputs, one output and $|C|$ gates, each of fan-in at most two over a fixed complete basis. Then $C$ has a dual-rail form $C'$ of depth at most $\max\{2\operatorname{depth}(C),2\}$ with $O((|C|+k)\operatorname{depth}(C)+1)$ gates, and $C'$ is computed from $C$ in time polynomial in $|C|+k$.
\end{lemma}

\begin{proof}
\emph{Step 1: simplify.} Substitute the constant wires and the outputs of all constant gates wherever they are read, and repeat when this produces a constant. A two-input gate with one constant operand becomes a function of its other input. Then delete every gate from which the output cannot be reached. Neither the size nor the depth increases. Write $C_1$ for the result. Three cases remain.
\begin{itemize}[nosep]
\item \emph{The output is a constant.} Let $C'=\NAND(\NAND(x_1,\neg x_1),\NAND(x_1,\neg x_1))$, which computes $(x_1\wedge\neg x_1)\vee(x_1\wedge\neg x_1)=0$, or $C'=\NAND(\NAND(x_1,x_1),\NAND(\neg x_1,\neg x_1))$, which computes $(x_1\wedge x_1)\vee(\neg x_1\wedge\neg x_1)=1$. Either has depth~$2$.
\item \emph{The output is an input wire $x_j$.} Let $C'$ be the circuit of depth~$0$ that returns the input $x_j$.
\item \emph{Otherwise} every gate of $C_1$ has fan-in one or two and reaches the output, so the output gate has depth $\operatorname{depth}(C_1)\le\operatorname{depth}(C)$. Go to Step~2.
\end{itemize}

\emph{Step 2: layer.} Layer $C_1$ so that every gate of layer $j$ reads wires of layer $j-1$, by inserting identity relays on wires that skip layers. The result has $O((|C|+k)\operatorname{depth}(C_1))$ gates, and its output lies in layer $\operatorname{depth}(C_1)$.

\emph{Step 3: two-literal forms.} Every function $f$ of two bits $a,b$ is a disjunction of exactly two conjunctions of two literals from $\{a,\neg a,b,\neg b\}$, where a form with one term repeats it. The constants are $(a\wedge\neg a)\vee(a\wedge\neg a)$ and $(a\wedge a)\vee(\neg a\wedge\neg a)$; a literal $y$ is $(y\wedge y)\vee(y\wedge y)$; a conjunction $y\wedge y'$ is $(y\wedge y')\vee(y\wedge y')$; a disjunction $y\vee y'$ is $(y\wedge y)\vee(y'\wedge y')$; exclusive-or is $(a\wedge\neg b)\vee(\neg a\wedge b)$, and its complement is $(a\wedge b)\vee(\neg a\wedge\neg b)$. These cover all $16$ functions. A gate of fan-in one, and an identity relay, is a function that ignores one of its two inputs.

\emph{Step 4: build $C'$.} Layer $2j$ of $C'$ holds, for every wire $y$ of layer $j$ of the layered $C_1$, two wires that carry $y$ and $\neg y$; layer~$0$ holds the inputs and their complements. For a gate $f$ of layer $j$ with inputs $a,b$ in layer $j-1$, write $f=(y_1\wedge y_1')\vee(y_2\wedge y_2')$ and $\neg f=(y_3\wedge y_3')\vee(y_4\wedge y_4')$ by Step~3, with literals that are wires of layer $2j-2$ of $C'$. Then $f=\NAND(\NAND(y_1,y_1'),\NAND(y_2,y_2'))$, and likewise for $\neg f$. So each gate of layer $j$ becomes four $\NAND$ gates in layer $2j-1$ and two in layer $2j$. The output of $C'$ is the positive wire in layer $2\operatorname{depth}(C_1)\le2\operatorname{depth}(C)$. Each step takes polynomial time.
\end{proof}

For the scheme of Section~\ref{sec:lpn-x} the complements could also be computed publicly: the map $(\mathbf u,\mathbf w)\mapsto(\mathbf u,\mathbf w+\one)$ sends $\Enc(pk,\mu;z)$ to $\Enc(pk,1-\mu;z)$ (Construction~\ref{con:lpn}). Definition~\ref{def:X} does not ask for this property, so Construction~\ref{con:fhe} encrypts both bits.

\subsection{Security}\label{sec:security}

\paragraph{Setup.} Fix the chain length $L^*$ and an adversary $A$. For $b\in\{0,1\}$, the view of $A$ in each hybrid below is $(pk_0,(\widehat M,pk_0),\hat c)$, where $(pk_0,sk_0)\leftarrow\Pi.\KeyGen(1^\lambda)$, $K,K'\leftarrow\Key(1^u)$, $\hat c=((c,0),(\bar c,0))$ with $c\leftarrow\Pi.\Enc(pk_0,b;U_{\ell_{\mathrm{coin}}})$ and $\bar c\leftarrow\Pi.\Enc(pk_0,1-b;U_{\ell_{\mathrm{coin}}})$, and $\widehat M\leftarrow\iO(1^v,M)$ for a master program $M$:
\begin{itemize}[nosep]
\item in $\mathrm{real}^b$, $M=\MProg_{sk_0,K,K'}$, so $\mathrm{real}^b$ is the IND-CPA experiment with challenge bit $b$;
\item in $H^b_j$, for $0\le j\le L^*$, $M=\hMProg_{j,sk_0,K,K'}$;
\item in $\mathrm{ideal}^b$, $M=\tMProg_{K,K'}$.
\end{itemize}
The root pair is the same honest pair in every hybrid, and every reduction below samples the challenge pair $\hat c$ under that $pk_0$ itself. Every master program has $\lambda+1$ inputs and $\ell_{\mathrm{obf}}$ outputs and is padded to total size $s'$. Each step of the proof is bounded by one of the following quantities. Each except $\nu$ is the advantage of a reduction of size $|A|+\poly(\lambda)$, where the polynomial does not depend on $L^*$, and $\nu$, a statistical distance, bounds the advantage of every test (Section~\ref{sec:conventions}); the step index (at most $\lambda+1$ bits), the challenge bit and all values that do not depend on the reduction's challenge are fixed by advice (Section~\ref{sec:conventions}). Each quantity is the largest over the steps of its kind.
\begin{itemize}[nosep]
\item $\varepsilon_O$: the outer obfuscator at parameter $v$, on two master programs that compute the same function;
\item $\varepsilon_F$: the outer puncturable pseudorandom function at parameter $u$, punctured at a set of one or two levels;
\item $\varepsilon_{\mathrm{pIO}}$: the gate switch of Corollary~\ref{cor:gate};
\item $\varepsilon_{\mathrm{key}}$: distinguishing an honest public key of $\Pi$ from a trap key;
\item $\nu$: the hiding error of~\ref{X3}.
\end{itemize}
The chain for each $b$ is $\mathrm{real}^b\to H^b_0\to H^b_1\to\dots\to H^b_{L^*}\to\mathrm{ideal}^b$. Its steps are the hybrids of CLTV's Lemma~3.10 and Claim~3.10.1, with points~(e) and~(f). Lemma~\ref{lem:top} bounds the first step, Lemma~\ref{lem:chain-step} each of the next $L^*$, and Theorem~\ref{thm:security} adds them up.

\begin{lemma}[the top key switch]\label{lem:top}\leanref{lem:top}
For $b\in\{0,1\}$,
\[
\bigl|\Pr[A(\mathrm{real}^b)=1]-\Pr[A(H^b_0)=1]\bigr|\le2\varepsilon_O+2\varepsilon_F+\varepsilon_{\mathrm{key}}.
\]
\end{lemma}

\begin{proof}
The programs $\MProg_{sk_0,K,K'}$ and $\hMProg_0$ differ only at level $L^*$. There the first outputs $\piO(\Prog_{sk_{L^*-1},pk_{L^*}};\PRF(K',L^*))$ with $pk_{L^*}$ from $\KeyGen(1^\lambda;\PRF(K,L^*))$, and the second the same with $tpk_{L^*}=\tKeyGen(1^\lambda;\PRF(K,L^*))$ in place of $pk_{L^*}$. Since $L^*\ge1$, this key is not the root key. We pass through five steps.
\begin{enumerate}[nosep]
\item Puncture $K$ at $\{L^*\}$, hardwire $pk_{L^*}$, and compute the output at $L^*$ from it. No other level reads $\PRF(K,L^*)$: a level $i<L^*$ reads only $\PRF(K,i)$ and $\PRF(K,i-1)$, and the secret key $sk_{L^*}$ is used nowhere, since $L^*+1$ is not a level of the master program. The source key $sk_{L^*-1}$ is computed as before ($sk_0$ if $L^*=1$). The function does not change; cost $\varepsilon_O$.
\item Compute the hardwired $pk_{L^*}$ from a uniform tape in place of $\PRF(K,L^*)$; cost $\varepsilon_F$.
\item Replace $pk_{L^*}$ by $tpk\leftarrow\tKeyGen(1^\lambda)$. A reduction that receives the key hardwires it; it needs no secret key. Cost $\varepsilon_{\mathrm{key}}$.
\item Compute the hardwired key as $\tKeyGen(1^\lambda;\PRF(K,L^*))$; cost $\varepsilon_F$.
\item Remove the puncture. The program now computes the function of $\hMProg_0$; cost $\varepsilon_O$.\qedhere
\end{enumerate}
\end{proof}

\begin{lemma}[one step of the chain]\label{lem:chain-step}\leanref{lem:chain-step}
For $b\in\{0,1\}$ and $0\le j<L^*$,
\[
\bigl|\Pr[A(H^b_j)=1]-\Pr[A(H^b_{j+1})=1]\bigr|\le2\varepsilon_O+4\varepsilon_F+\varepsilon_{\mathrm{pIO}}+\varepsilon_{\mathrm{key}}.
\]
For $j=L^*-1$ the term $\varepsilon_{\mathrm{key}}$ can be omitted.
\end{lemma}

\begin{proof}
Let $w=L^*-j$, so that $1\le w\le L^*$; $\hMProg_j$ switches the destination key at level $w$, and $\hMProg_{j+1}$ at level $w-1$. Let $I_w=\{w-1,w\}\cap[1,L^*]$. The six steps are the hybrids $G_0,\dots,G_6$ of CLTV's Claim~3.10.1.

\emph{From $G_0$ to $G_1$.} Puncture $K$ at $I_w$ and $K'$ at $\{w\}$. Hardwire $pk_{w-1}$ if $w>1$, and the output $\Lambda^*_w$ of $\hMProg_j$ at level $w$. At level $w-1$, if $w>1$, compute $\piO(\Prog_{sk_{w-2},pk_{w-1}};\PRF(K',w-1))$ from the hardwired $pk_{w-1}$, with $sk_{w-2}$ as before ($sk_0$ if $w=2$); at level $w$, output $\Lambda^*_w$. Levels below $w-1$ read no punctured value, and levels above $w$ output trap programs, which do not read the key of the level below. The function does not change; cost $\varepsilon_O$.

\emph{From $G_1$ to $G_2$.} Replace the values of $K$ on $I_w$, jointly, and then the value $\PRF(K',w)$, by independent uniform strings, and recompute from them the pair $(pk_{w-1},sk_{w-1})$ if $w>1$, the key $tpk_w$, and the stored output $\Lambda^*_w=\piO(\Prog_{sk_{w-1},tpk_w};U_{\ell_{\mathrm{rnd}}})$. Cost $2\varepsilon_F$.

\emph{From $G_2$ to $G_3$.} Replace $\Lambda^*_w$ by $\piO(\tProg_{tpk_w};U_{\ell_{\mathrm{rnd}}})$. Here $(pk_{w-1},sk_{w-1})$ is a matched pair ($(pk_0,sk_0)$ if $w=1$), sampled independently of the other random choices, and $tpk_w$ and the inner coins are fresh. A reduction fixes the pair by advice (Corollary~\ref{cor:gate} holds for every key in the support of $\Pi.\KeyGen$), receives $(P,tP,\Lambda,tpk_w)$ as in Corollary~\ref{cor:gate} with $sk=sk_{w-1}$, puts $\Lambda$ in place of $\Lambda^*_w$, samples and punctures $K$ and $K'$ itself, and obfuscates the master program. Cost $\varepsilon_{\mathrm{pIO}}$.

\emph{From $G_3$ to $G_4$.} If $w>1$, replace the hardwired $pk_{w-1}$ by $tpk_{w-1}\leftarrow\tKeyGen(1^\lambda)$. The view no longer depends on $sk_{w-1}$: level $w$ outputs the stored trap program, level $w-1$ uses $pk_{w-1}$ only as its destination, and no other level reads it. A reduction that receives the key hardwires it. Cost $\varepsilon_{\mathrm{key}}$. If $w=1$ there is nothing to do, and the root key is not switched (point~(e)).

\emph{From $G_4$ to $G_5$.} Restore the value $\PRF(K',w)$, and then the values of $K$ on $I_w$, from which $tpk_{w-1}$ (if $w>1$) and $tpk_w$ are computed with $\tKeyGen$. The program hardwired at level $w$ is now $\piO(\tProg_{tpk_w};\PRF(K',w))$, the trap gate program. Cost $2\varepsilon_F$.

\emph{From $G_5$ to $G_6$.} Remove the punctures. If $w>1$, then at level $w-1$ the program now obfuscates the gate program with source key $sk_{w-2}$ and destination key $tpk_{w-1}=\tKeyGen(1^\lambda;\PRF(K,w-1))$, with the coins $\PRF(K',w-1)$. At level $w$ it outputs the trap program, and all other levels are unchanged (for $w=1$ this is the only change). This is the function of $\hMProg_{j+1}$; cost $\varepsilon_O$.

Adding the costs gives the bound.
\end{proof}

\begin{theorem}[security; CLTV's Lemma~3.10 with explicit bound]\label{thm:security}\leanref{thm:security}
Consider Construction~\ref{con:fhe} with a chain length $1\le L^*\le2^\lambda$, and let $\Pi$ have the syntax of Definition~\ref{def:X} and satisfy~\ref{X2} and~\ref{X3} at chain length $L^*$.
\begin{enumerate}[label=(\roman*)]
\item For every adversary $A$,
\begin{equation}\label{eq:sec}
\begin{split}
&\bigl|\Pr[A(pk,evk,\Enc(pk,0))=1]-\Pr[A(pk,evk,\Enc(pk,1))=1]\bigr|\\
&\qquad\le2(L^*+1)\bigl(2\varepsilon_O+4\varepsilon_F+\varepsilon_{\mathrm{pIO}}+\varepsilon_{\mathrm{key}}\bigr)+2\varepsilon_O+2\varepsilon_{\mathrm{key}}+2\nu,
\end{split}
\end{equation}
with $\varepsilon_{\mathrm{pIO}}\le2^{2\ellct}\nu+(4\cdot2^{2\ellct}+2)\,\varepsilon_{\mathrm{step}}$.
\item If the obfuscator and the pseudorandom functions are sub-exponentially secure, as hypotheses~\ref{M-i} and~\ref{M-ii} of Theorem~\ref{thm:M} ask, then with the parameters of Section~\ref{sec:params} the left side of~\eqref{eq:sec} is at most $30\cdot2^{-\lambda}+4L^*2^{2\ellct}\nu+6\varepsilon_B+2\nu$ for all large $\lambda$, where $\varepsilon_B$ is a negligible function determined by $A$ (Section~\ref{sec:params}). This is negligible, so the scheme is IND-CPA secure.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Fix $b$. By Lemma~\ref{lem:top}, by $L^*$ applications of Lemma~\ref{lem:chain-step}, and by one obfuscation step from $H^b_{L^*}$ to $\mathrm{ideal}^b$ (the two programs compute the same function), the chain for $b$ costs at most
\[
(2\varepsilon_O+2\varepsilon_F+\varepsilon_{\mathrm{key}})+L^*(2\varepsilon_O+4\varepsilon_F+\varepsilon_{\mathrm{pIO}}+\varepsilon_{\mathrm{key}})+\varepsilon_O\le(L^*+1)(2\varepsilon_O+4\varepsilon_F+\varepsilon_{\mathrm{pIO}}+\varepsilon_{\mathrm{key}})+\varepsilon_O.
\]
It remains to compare $\mathrm{ideal}^0$ and $\mathrm{ideal}^1$. They differ only in the challenge pair, which consists of encryptions of $b$ and of $1-b$ under $pk_0$ with independent coins. The program $\tMProg_{K,K'}$ does not depend on $sk_0$, so a test that receives $pk_0$ and the pair generates the rest of the view itself. By Lemma~\ref{lem:X-cpa-pair}, the two views differ by at most $2\varepsilon_{\mathrm{key}}+2\nu$. Adding the two chains and this step gives~\eqref{eq:sec}.

Each sum over the steps of one kind is at most the number of those steps times the advantage of a single reduction family that, at each $\lambda$, uses a step of that kind with the largest advantage, its index fixed by advice; this is how each $\varepsilon$ is defined. The bound on $\varepsilon_{\mathrm{pIO}}$ is Corollary~\ref{cor:gate}, whose adversary is the reduction of the step $G_2\to G_3$.

Part~(ii) is proved at the end of Section~\ref{sec:params}.
\end{proof}

\subsection{Parameters}\label{sec:params}

All parameters are polynomials in $\lambda$, fixed by the construction before any adversary is chosen, in the order below, so that none depends on a later one. Let $c_O>0$ be the constant of Definition~\ref{def:iO} for the obfuscator. Definition~\ref{def:pprf} gives each pseudorandom function a constant that may depend on its input and output lengths. We write $c_{\mathrm{in}}$ and $c_{\mathrm{out}}$ for the constants of the inner and the outer one, and use each only after its lengths are fixed. Each function's input length is its own parameter ($u_{\mathrm{in}}$ or $u$), and the inner function's output length depends only on $\ell_{\mathrm{coin}}$ (below), so $c_{\mathrm{in}}$ is fixed first.
\begin{itemize}
\item $s$: the total size of the padded gate programs of Construction~\ref{con:prog}. It is at least $3\ellct+\ell_{\mathrm{coin}}$ plus the number of gates of $\Prog_{sk,pk}$ and of $\tProg_{pk}$, and it is polynomial because keys have polynomial length.
\item $u_{\mathrm{in}}$ and $v_{\mathrm{in}}$: each at least $\max\{\lambda,2\ellct,(2\ellct+2\lambda+3)^{1/\min\{c_O,c_{\mathrm{in}}\}}\}$. Moreover $v_{\mathrm{in}}$ is at least the total size of $E^{(P,K_{\mathrm{in}})}$ and of every circuit in the proof of Lemma~\ref{lem:Q}; all of these have $2\ellct$ inputs, $\ellct$ outputs and a number of gates polynomial in $s$ and $u_{\mathrm{in}}$.
\item $\ell_{\mathrm{obf}}$: a polynomial bound on the length of the encoding of $\iO(1^{v_{\mathrm{in}}},E)$ for a circuit $E$ of total size $v_{\mathrm{in}}$ with $2\ellct$ inputs and $\ellct$ outputs, which exists because $\iO$ takes polynomial time. Then $\ell_{\mathrm{rnd}}$ is the length of the coins of $\piO$. These fix the output length $o$ of the outer pseudorandom function (below), and with it its constant $c_{\mathrm{out}}$.
\item $u$: at least $\max\{\lambda+1,(2\lambda)^{1/\min\{c_O,c_{\mathrm{out}}\}}\}$.
\item $s'$: a bound on the total size of every master program: $\MProg$, $\tMProg$, $\hMProg_j$ for $0\le j\le L^*$, and the programs with punctured keys and hardwired values in the proofs of Lemmas~\ref{lem:top} and~\ref{lem:chain-step}. Each has $\lambda+1$ inputs and $\ell_{\mathrm{obf}}$ outputs, so $s'$ is at least $\lambda+1+\ell_{\mathrm{obf}}$ plus their numbers of gates. It is polynomial and the same for every $L^*\le2^\lambda$, since $L^*$ enters only as a hardwired number of $\lambda+1$ bits.
\item $v$: at least $\max\{s',\lambda,(2\lambda)^{1/\min\{c_O,c_{\mathrm{out}}\}}\}$.
\end{itemize}
Definition~\ref{def:pprf} is applied at parameter $u$ with input length $u$ and an output length $o(u)$, where $o$ is a nondecreasing polynomial with $o(\lambda)\ge\max\{\ell_{\mathrm{tape}}(\lambda),\ell_{\mathrm{rnd}}(\lambda)\}$; since $u\ge\lambda$, the output has at least $\max\{\ell_{\mathrm{tape}},\ell_{\mathrm{rnd}}\}$ bits. In the same way it is applied at $u_{\mathrm{in}}$ with input length $u_{\mathrm{in}}\ge2\ellct$ and output length at least $\ell_{\mathrm{coin}}$. Inputs are extended by zeros and outputs cut to the length needed. Both keep the guarantees of Definition~\ref{def:pprf}, since distinct inputs stay distinct and a test of the shorter outputs is a test of the full ones.

With these choices, for all large $\lambda$ and against reductions of size $|A|+\poly(\lambda)$: $\varepsilon_{\mathrm{step}}\le2^{-(2\ellct+2\lambda+3)}$, so that $(4\cdot2^{2\ellct}+2)\varepsilon_{\mathrm{step}}\le2^{-2\lambda}$; the outer and inner pseudorandom functions have gap at most $2^{-2\lambda}$ on any polynomial number of fixed inputs; and $\varepsilon_O,\varepsilon_F\le2^{-2\lambda}$. CLTV choose the inner security parameter $(\lambda\log^2\lambda)^{1/\epsilon}$, for the constant $\epsilon$ of their sub-exponential security~\cite[\S2.6]{CLTV15}; any choice with these bounds works. These are the only places where sub-exponential security is used.

\paragraph{What bounds each term.}
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Term & Coefficient in~\eqref{eq:sec} & Bounded by & Bound \\
\midrule
$\varepsilon_O$ & $4L^*+6$ & $\iO$ at $v$ & $2^{-2\lambda}$\\
$\varepsilon_F$ & $8L^*+8$ & $\PRF$ at $u$ & $2^{-2\lambda}$\\
$\varepsilon_{\mathrm{pIO}}$ & $2L^*+2$ & $\iO$ at $v_{\mathrm{in}}$, $\PRF$ at $u_{\mathrm{in}}$, and~\ref{X3} & $2^{2\ellct}\nu+2^{-2\lambda}$\\
$\varepsilon_{\mathrm{key}}$ & $2L^*+4$ & \ref{X2} & $\varepsilon_B/L^*$\\
$\nu$ & $2$ & \ref{X3} & $\nu$\\
\bottomrule
\end{tabular}
\end{center}
Here $B$ is the key-switch reduction family, a polynomial-size family determined by $A$: at each $\lambda$ it is the one with the largest advantage among the key reductions inside the chains and the two adversaries of Lemma~\ref{lem:X-cpa-pair}. $\varepsilon_B$ is the negligible function that~\ref{X2}, at chain length $L^*$, gives for $B$.

\begin{proof}[Proof of Theorem~\ref{thm:security}(ii)]
By the table, for all large $\lambda$ the right side of~\eqref{eq:sec} is at most
\[
2(L^*+1)\cdot7\cdot2^{-2\lambda}+2(L^*+1)2^{2\ellct}\nu+2(L^*+1)\frac{\varepsilon_B}{L^*}+2\cdot2^{-2\lambda}+2\frac{\varepsilon_B}{L^*}+2\nu
\le30\cdot2^{-\lambda}+4L^*2^{2\ellct}\nu+6\varepsilon_B+2\nu,
\]
since $1\le L^*\le2^\lambda$ gives $2(L^*+1)\le4L^*\le4\cdot2^{\lambda}$ and $(L^*+1)/L^*\le2$. The first term is negligible. The second is negligible by~\ref{X3} at chain length $L^*$, and the third by~\ref{X2}. The last is negligible because $2\nu\le2\nu\,2^{2\ellct}L^*$.
\end{proof}

\paragraph{The choice of $L$.} In Theorem~\ref{thm:M}, $L^*=L$ is the chain length of $\Pi$. The construction computes it, so it must be computable in polynomial time. It must be super-polynomial, so that for every family of circuits of polynomial size the dual-rail forms have depth at most $L(\lambda)$ for all large $\lambda$. It is at most $2^\lambda$ by Definition~\ref{def:X}. The two conditions of the accounting that involve $L$, that $L\varepsilon_{\mathrm{key}}$ and $L2^{2\ellct}\nu$ be negligible, are exactly~\ref{X2} and~\ref{X3}. The other terms with a factor $L$ are covered by the sub-exponential security of the obfuscator and of the pseudorandom function. Only $\varepsilon_{\mathrm{key}}$ rests on the computational assumption behind $\Pi$, and this is where the rate of Section~\ref{sec:lpn-x} enters.

\subsection{Proof of Theorem~\ref{thm:M}}\label{sec:proof-M}

\begin{proof}[Proof of Theorem~\ref{thm:M}]
Take Construction~\ref{con:fhe} with chain length $L^*=L$, which $\KeyGen$ and $\Eval$ compute in polynomial time. The scheme is public-key, its algorithms take polynomial time, and it is compact, with evaluated ciphertexts of $\ellct+\lceil\log(L+1)\rceil$ bits (Section~\ref{sec:construction}). For correctness, let $\{C_\lambda\}$ be a family of circuits of polynomial size. If $C_\lambda$ has no inputs, Lemma~\ref{lem:correct}(ii) gives error at most $\eta$. Otherwise Lemma~\ref{lem:dual-rail} gives a dual-rail form of depth at most $\max\{2\operatorname{depth}(C_\lambda),2\}\le\max\{2|C_\lambda|,2\}$, which is at most $L(\lambda)$ for all large $\lambda$ because $L$ is super-polynomial. Lemma~\ref{lem:correct}(ii) bounds the error in this case, and the bounds in both cases are negligible. For security, $\Pi$ satisfies~\ref{X2} and~\ref{X3} at chain length $L$, and Theorem~\ref{thm:security}(ii) shows that every adversary has negligible advantage. The proof uses only~\ref{M-i}--\ref{M-iii}, and no circular-security assumption.
\end{proof}

\section{FHE from two LPN assumptions}\label{sec:main}

This section proves Theorem~\ref{thm:A} and Corollary~\ref{rem:levelled}. Theorem~\ref{thm:M} gives FHE from three ingredients: an obfuscator, a puncturable pseudorandom function and a trapdoor bit encryption. Section~\ref{sec:lpn-x} built the encryption from Assumption~\ref{ass:rate}, which is item~\ref{A-ii} of Theorem~\ref{thm:A}, and \Hyp{hyp:O1} gives the obfuscator from Assumption~\ref{ass:inv}, which is item~\ref{A-i}. In Section~\ref{sec:prf-lpn} we build the pseudorandom function from Assumption~\ref{ass:inv} alone. Section~\ref{sec:proof-A} proves Theorem~\ref{thm:A} and ends with remarks on the scheme and its sizes. Section~\ref{sec:levelled} then proves Corollary~\ref{rem:levelled}, and Section~\ref{sec:why-T1} explains why item~\ref{A-ii} asks for a computable rate.

\subsection{A puncturable pseudorandom function from LPN}\label{sec:prf-lpn}

We build the puncturable pseudorandom function in the classical way: a pseudorandom generator, stretched to double length, in the tree of Goldreich, Goldwasser and Micali~\cite{GGM86}. The generator maps $(\mathbf{A},\mathbf{s})$ and some coins to an LPN sample $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$. Two points need care, because the noise $\mathbf{e}$ must be drawn from fair coins.
\begin{itemize}
\item A fixed number of fair coins gives only probabilities whose denominators are powers of two, while Assumption~\ref{ass:inv} is stated at the rate $n^{-\delta}$. Lemma~\ref{lem:more-noise} and Corollary~\ref{cor:dyadic} move the assumption to a nearby rate $2^{-k}$.
\item Drawing each noise bit from its own $k$ coins uses more coins than the sample adds, so the map would not stretch. Lemma~\ref{lem:sampler} instead draws the gaps between the ones of $\mathbf{e}$.
\end{itemize}
Lemma~\ref{lem:lpn-prg} then gives a generator with stretch about $n$, Lemma~\ref{lem:stretch} and Corollary~\ref{cor:prg} extend it to double length, and Lemma~\ref{lem:prf-from-prg}, with the punctured-tree lemma (Lemma~\ref{lem:trees}), turns it into the pseudorandom function of Lemma~\ref{lem:ggm}.

\paragraph{More noise.} Raising the noise rate keeps LPN hard: add independent noise to the challenge, and fix the added noise. We use this to move Assumption~\ref{ass:inv} to a dyadic rate. Let $c_B\ge1$ be such that our circuits can negate a wire with $c_B$ gates.

\begin{lemma}[more noise]\label{lem:more-noise}\leanref{lem:more-noise}
Let $0<p\le p'<1/2$. Let $D$ be a circuit of size at most $t$ that distinguishes $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ from $(\mathbf{A},\mathbf{u})$ with advantage $\varepsilon$, where $\mathbf{A}\in\F^{m\times n}$, $\mathbf{s}\in\F^n$ and $\mathbf{u}\in\F^m$ are uniform, $\mathbf{e}\leftarrow\Ber_{p'}^m$, and all are independent. Then a circuit $D'$ of size at most $t+c_Bm$ does the same with $\mathbf{e}\leftarrow\Ber_p^m$, with advantage at least $\varepsilon$.
\end{lemma}

In the notation of Definition~\ref{def:lpn}: for rates $0<p\le p'<1/2$, $\LPNt{p}{m}{t+c_Bm}{\varepsilon}$ implies $\LPNt{p'}{m}{t}{\varepsilon}$.

\begin{proof}
Put $\tilde p=(p'-p)/(1-2p)$, so that $0\le\tilde p<1/2$. If $\mathbf{e}\leftarrow\Ber_p^m$ and $\mathbf{z}\leftarrow\Ber_{\tilde p}^m$ are independent, then $\mathbf{e}+\mathbf{z}$ is distributed as $\Ber_{p'}^m$, because each coordinate is $1$ with probability $p(1-\tilde p)+\tilde p(1-p)=p+\tilde p(1-2p)=p'$. For a fixed $\mathbf{z}\in\F^m$ put
\[
 \Delta(\mathbf{z})=\Pr[D(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e}+\mathbf{z})=1]-\Pr[D(\mathbf{A},\mathbf{u})=1],\qquad\mathbf{e}\leftarrow\Ber_p^m.
\]
Since $\mathbf{u}+\mathbf{z}$ is uniform, $\Pr[D(\mathbf{A},\mathbf{u}+\mathbf{z})=1]=\Pr[D(\mathbf{A},\mathbf{u})=1]$. So the average of $\Delta(\mathbf{z})$ over $\mathbf{z}\leftarrow\Ber_{\tilde p}^m$ is the difference of the acceptance probabilities of $D$ at rate $p'$, whose absolute value is $\varepsilon$. Hence some fixed $\mathbf{z}^*$ has $|\Delta(\mathbf{z}^*)|\ge\varepsilon$. Let $D'(\mathbf{A},\mathbf{y})=D(\mathbf{A},\mathbf{y}+\mathbf{z}^*)$. Adding the fixed vector $\mathbf{z}^*$ negates at most $m$ wires, which takes at most $c_Bm$ gates. At rate $p$, the advantage of $D'$ is
\[
 \bigl|\Pr[D(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e}+\mathbf{z}^*)=1]-\Pr[D(\mathbf{A},\mathbf{u}+\mathbf{z}^*)=1]\bigr|=|\Delta(\mathbf{z}^*)|\ge\varepsilon.
\]
The rate $\tilde p$ need not be rational: it enters only the average, and $D'$ contains only $\mathbf{z}^*$.
\end{proof}

\paragraph{A dyadic rate.} Let $\delta\in(0,1/2)$ and $c\in(0,1)$ be the constants of Assumption~\ref{ass:inv}, and put $T=2^{n^c}$, so that the assumption is $\LPNt{n^{-\delta}}{T}{T}{1/T}$. Fix a rational $\delta'$ with $0<\delta'\le\delta$, and for $n\ge1$ put
\[
 k=k_n=\lfloor\delta'\log n\rfloor .
\]
Since $\delta'$ is rational, $k_n$ is computed exactly from $n$ in time polynomial in $\log n$. Since $\delta'\log n-1<k_n\le\delta'\log n$,
\begin{equation}\label{eq:dyadic}
 n^{-\delta}\le n^{-\delta'}\le2^{-k_n}<2n^{-\delta'}.
\end{equation}

The generator uses Assumption~\ref{ass:inv} in the following form.

\begin{corollary}[hardness at a dyadic rate]\label{cor:dyadic}\leanref{cor:dyadic}
Under Assumption~\ref{ass:inv}, the following holds for all large $n$. Let $t$ and $m$ satisfy $t+c_Bm\le T$. Then every circuit of size at most $t$ distinguishes $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ from $(\mathbf{A},\mathbf{u})$, with $\mathbf{A}\in\F^{m\times n}$ and $\mathbf{e}\leftarrow\Ber_{2^{-k_n}}^m$, with advantage at most $1/T=2^{-n^c}$.
\end{corollary}

\begin{proof}
Let $n$ be so large that Assumption~\ref{ass:inv} holds at $n$ and $k_n\ge2$. Then $n^{-\delta}\le2^{-k_n}\le1/4$ by~\eqref{eq:dyadic}. Lemma~\ref{lem:more-noise}, with $p=n^{-\delta}$ and $p'=2^{-k_n}$, turns a circuit of size at most $t$ into one of size at most $t+c_Bm\le T$ that has at least the same advantage at rate $n^{-\delta}$. It reads $m\le T$ samples, and reading $T$ samples while ignoring all but $m$ of them adds no gates. So Assumption~\ref{ass:inv} bounds its advantage by $1/T$.
\end{proof}

\paragraph{Noise from fair coins.} In the rest of this subsection, $m=4n$, $k=k_n$ and $p=2^{-k}$. Since $k_n$ is nondecreasing, there is a least $n_0$ with $k_{n_0}\ge2$. For $n\ge n_0$ put
\[
 \theta=2^{k-2},\qquad w=\lceil2mp\rceil=\lceil8n/2^k\rceil .
\]
Then $\theta\ge1$ and $1\le w\le2n$. By~\eqref{eq:dyadic}, $n^{\delta'}/2<2^k\le n^{\delta'}$, so $n^{\delta'}/8<\theta\le n^{\delta'}/4$; and $mp=4n/2^k\ge4n^{1-\delta'}\ge4\sqrt n$, because $\delta'<1/2$.

A vector $\mathbf{e}\leftarrow\Ber_p^m$ has $mp$ ones on average. The sampler below allows $w$ ones, about twice that number, and draws the gap before each one from $\theta$ coins. In all it uses $w\theta\le2n+2^{k-2}$ coins, against the $3n$ bits by which $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ is longer than $(\mathbf{A},\mathbf{s})$. In a sequence of independent trials that each succeed with probability $p$, the number of failures before the first success is at least $j$ with probability $(1-p)^j$. The sampler draws this number by comparing a uniform number on a grid of step $2^{-\theta}$ with the powers of $1-p$.

\emph{The gap sampler.} For an integer $\omega$ with $0\le\omega<2^\theta$, let
\[
 \gamma(\omega)=\max\bigl\{j\in\{0,1,\dots,m\}:\ \omega\,2^{-\theta}<(1-p)^j\bigr\}.
\]
The set contains $j=0$. The test $\omega\,2^{-\theta}<(1-p)^j$ is the integer comparison $\omega\,2^{kj}<2^\theta(2^k-1)^j$, between numbers of $O(km+\theta)$ bits, so $\gamma$ is computed exactly in time polynomial in $n$. For $\omega=(\omega_1,\dots,\omega_w)\in\F^{w\theta}$, with each $\omega_i$ read as a $\theta$-bit integer, let $P_0=0$ and $P_i=P_{i-1}+\gamma(\omega_i)+1$ for $1\le i\le w$. Number the coordinates of $\F^m$ from $1$ to $m$, and let $\mathsf{Samp}(\omega)\in\F^m$ have a one exactly at the positions $P_i$ that are at most $m$. So $\gamma(\omega_1)=0$ puts a one at coordinate~$1$, as a success at the first trial does. $\mathsf{Samp}$ is computed in time polynomial in $n$.

\begin{lemma}[noise from fair coins]\label{lem:sampler}\leanref{lem:sampler}
For large $n$, with $\omega$ uniform on $\F^{w\theta}$,
\[
 \SD\bigl(\mathsf{Samp}(\omega),\Ber_p^m\bigr)\le wm\,2^{-\theta}+\exp\bigl(-(2\ln2-1)mp\bigr)\le2^{-n^{\delta'}/16}+2^{-\sqrt n}.
\]
\end{lemma}

\begin{proof}
\emph{One gap, exactly.} Let $U$ be uniform on the interval $(0,1)$ and put $\Gamma(U)=\max\{j\in\{0,\dots,m\}:U<(1-p)^j\}$. For $j\le m$ we have $\Pr[\Gamma(U)\ge j]=\Pr[U<(1-p)^j]=(1-p)^j$. So $\Gamma(U)$ has the law of the number of failures before the first success in independent trials of success probability $p$, capped at $m$.

\emph{One gap, on the grid.} Couple $\omega=\lfloor2^\theta U\rfloor$, which is uniform on $\{0,\dots,2^\theta-1\}$. Since $\omega\,2^{-\theta}\le U$, every $j$ with $U<(1-p)^j$ also has $\omega\,2^{-\theta}<(1-p)^j$, so $\gamma(\omega)\ge\Gamma(U)$. They differ only if $\omega\,2^{-\theta}<(1-p)^j\le U$ for some $1\le j\le m$. Then $(1-p)^j$ lies in the cell $[\omega\,2^{-\theta},(\omega+1)2^{-\theta})$ that contains $U$. A fixed point lies in exactly one cell, and the cell of $U$ is uniform among the $2^\theta$ cells, so this has probability at most $2^{-\theta}$ for each $j$. By the union bound, $\Pr[\gamma(\omega)\ne\Gamma(U)]\le m\,2^{-\theta}$.

\emph{The $w$ gaps.} Let $\mathsf{Samp}^*(U_1,\dots,U_w)$ be computed as $\mathsf{Samp}$, with $\Gamma(U_i)$ in place of $\gamma(\omega_i)$, for independent $U_i$. Coupling each $\omega_i$ with $U_i$ as above gives $\SD(\mathsf{Samp}(\omega),\mathsf{Samp}^*(U))\le wm\,2^{-\theta}$.

\emph{Truncation.} Take an infinite sequence of independent trials that succeed with probability $p$, and let $G_i$ be the number of failures between the $(i-1)$-st and the $i$-th success. The $G_i$ are independent, each $\Gamma(U_i)$ has the law of $\min\{m,G_i\}$, and the indicator vector of the successes among the first $m$ trials is distributed as $\Ber_p^m$. So $\mathsf{Samp}^*(U)$ is distributed as the vector built from the gaps $\min\{m,G_1\},\dots,\min\{m,G_w\}$. This vector equals the indicator vector unless the first $m$ trials have at least $w+1$ successes. Indeed, capping a gap at $m$ moves only a one that lies beyond $m$ already, together with all later ones; and if there are at most $w$ successes among the first $m$ trials, the first $w$ gaps place all of them. So $\SD(\mathsf{Samp}^*(U),\Ber_p^m)\le\Pr[W\ge w+1]$, where $W$ is binomial with $m$ trials and success probability $p$. Since $w\ge2mp$, Markov's inequality applied to $2^W$ gives
\[
 \Pr[W\ge w+1]\le\Pr[W>2mp]\le\frac{\mathbb{E}[2^W]}{2^{2mp}}=\frac{(1+p)^m}{2^{2mp}}\le\frac{e^{mp}}{2^{2mp}}=\exp\bigl(-(2\ln2-1)mp\bigr).
\]

\emph{The numbers.} Since $w\le2n$, $m=4n$ and $\theta>n^{\delta'}/8$, we have $wm\,2^{-\theta}\le8n^2\,2^{-n^{\delta'}/8}\le2^{-n^{\delta'}/16}$ for large $n$. Since $mp\ge4\sqrt n$ and $4(2\ln2-1)>1.5>\ln2$, the second term is at most $2^{-\sqrt n}$.
\end{proof}

\paragraph{The generator.} For $n\ge n_0$ define
\[
 f_n(\mathbf{A},\mathbf{s},\omega)=\bigl(\mathbf{A},\ \mathbf{A}\mathbf{s}+\mathsf{Samp}(\omega)\bigr),\qquad(\mathbf{A},\mathbf{s},\omega)\in\F^{m\times n}\times\F^n\times\F^{w\theta}.
\]
Its input length is $\ell_g(n)=4n^2+n+w\theta$ and its output length is $4n^2+4n$. Since $w\theta\le(8n/2^k+1)2^{k-2}=2n+2^{k-2}$ and $2^{k-2}\le n/4$, its stretch $r(n)=3n-w\theta$ is at least $3n/4$. The map $f_n$ is computed by a uniform algorithm in time polynomial in $n$. The next lemma says that it is a generator. Assumption~\ref{ass:inv} enters the pseudorandom function only through this lemma.

\begin{lemma}[a generator from LPN]\label{lem:lpn-prg}\leanref{lem:lpn-prg}
Put $c_1=\min\{c,\delta'/2\}$. Under Assumption~\ref{ass:inv}, for all large $n$, every circuit of size at most $2^{n^c}/2$ distinguishes $f_n(U_{\ell_g(n)})$ from $U_{\ell_g(n)+r(n)}$ with advantage at most
\[
 2^{-n^c}+2^{-n^{\delta'}/16}+2^{-\sqrt n}\le3\cdot2^{-n^{c_1}}.
\]
\end{lemma}

\begin{proof}
With a uniform input, $f_n$ outputs $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathsf{Samp}(\omega))$ with $\mathbf{A}$, $\mathbf{s}$ and $\omega$ uniform and independent. By data processing and Lemma~\ref{lem:sampler}, this is within statistical distance $2^{-n^{\delta'}/16}+2^{-\sqrt n}$ of $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ with $\mathbf{e}\leftarrow\Ber_p^m$. Distinguishing the latter from $(\mathbf{A},\mathbf{u})$ is LPN at rate $2^{-k_n}$ with $m=4n$ samples. For large $n$, $2^{n^c}/2+4c_Bn\le2^{n^c}$, so Corollary~\ref{cor:dyadic} bounds the advantage of a circuit of size $2^{n^c}/2$ there by $2^{-n^c}$. Finally, $(\mathbf{A},\mathbf{u})$ is uniform on $\F^{4n^2+4n}$. Each of the three terms is at most $2^{-n^{c_1}}$ for large $n$, since $n^{\delta'}/16\ge n^{\delta'/2}$ for large $n$ and $\sqrt n\ge n^{\delta'/2}$.
\end{proof}

\paragraph{Stretch.} A generator with stretch $r$ is iterated in the standard way~\cite{Gol01} to reach any polynomial stretch. We use the notion of Definition~\ref{def:prg} for maps $f\colon\F^\ell\to\F^{\ell+r}$ with any stretch $r\ge1$: $f$ is \emph{$(t,\varepsilon)$-secure} if every circuit of size at most $t$ distinguishes $f(U_\ell)$ from $U_{\ell+r}$ with advantage at most $\varepsilon$.

\begin{lemma}[stretch extension]\label{lem:stretch}\leanref{lem:stretch}
Let $f\colon\F^\ell\to\F^{\ell+r}$, with $r\ge1$, have a circuit of size $s_f$ and be $(t,\varepsilon)$-secure. For $J\ge1$ and $x\in\F^\ell$, let $x_0=x$, and for $j=1,\dots,J$ write $f(x_{j-1})=(y_j,x_j)$ with $y_j\in\F^r$ and $x_j\in\F^\ell$. If $t\ge Js_f$, then $f^{(J)}(x)=(y_1,\dots,y_J,x_J)\in\F^{\ell+Jr}$ is $(t-Js_f,J\varepsilon)$-secure, and so is every prefix of its output.
\end{lemma}

\begin{proof}
For $0\le i\le J$, let $H_i$ be the output of the following experiment: draw $u_1,\dots,u_i\in\F^r$ and $x_i\in\F^\ell$ uniformly and independently, compute $(y_j,x_j)=f(x_{j-1})$ for $j=i+1,\dots,J$, and output $(u_1,\dots,u_i,y_{i+1},\dots,y_J,x_J)$. Then $H_0=f^{(J)}(U_\ell)$, and $H_J$ is uniform.

We claim that a circuit $D$ of size at most $t-Js_f$ distinguishes $H_i$ from $H_{i+1}$ with advantage at most $\varepsilon$. The two experiments differ only in whether $(y_{i+1},x_{i+1})$ is $f(x_i)$ with $x_i$ uniform, or uniform. Given $z\in\F^{\ell+r}$, a reduction sets $(y_{i+1},x_{i+1})=z$, computes the remaining $J-i-1$ steps and applies $D$. The strings $u_1,\dots,u_i$ are independent of $z$, so we fix them by advice to values that maximize the advantage (Section~\ref{sec:conventions}). The reduction has size at most $|D|+Js_f\le t$, so the claim follows from the security of $f$.

Summing over $i$ bounds the advantage against $f^{(J)}$ by $J\varepsilon$. A prefix is a projection, which adds no gates, so the same bound holds for it.
\end{proof}

\emph{The length-doubling generator.} For $n\ge n_0$, let $J_n=\lceil\ell_g(n)/r(n)\rceil$, and let $g_n$ be the first $2\ell_g(n)$ bits of $f_n^{(J_n)}$. For $n<n_0$, put $\ell_g(n)=n$ and $g_n(x)=(x,x)$; no statement below concerns these $n$. Then $g_n\colon\F^{\ell_g(n)}\to\F^{2\ell_g(n)}$ for every $n$, and $g_n$ is computed by a uniform algorithm in time polynomial in $n$. For $n\ge n_0$ we have $\ell_g(n)\le4n^2+4n$ and $r(n)\ge3n/4$, so $J_n\le9n$ for large $n$. The tree below needs this generator to be sub-exponentially secure in its seed length.

\begin{corollary}[a length-doubling generator]\label{cor:prg}\leanref{cor:prg}
Put $c_g=c_1/3$. Under Assumption~\ref{ass:inv}, for all large $n$, $g_n$ is $(2^{\ell_g(n)^{c_g}},2^{-\ell_g(n)^{c_g}})$-secure.
\end{corollary}

\begin{proof}
Let $s_f$ be the size of a circuit for $f_n$, a polynomial in $n$. For large $n$, Lemma~\ref{lem:lpn-prg} says that $f_n$ is $(2^{n^c}/2,\,3\cdot2^{-n^{c_1}})$-secure, and $2^{n^c}/2>9ns_f$ since $s_f$ is polynomial in $n$. So Lemma~\ref{lem:stretch}, with $J_n\le9n$, says that $g_n$ is $(2^{n^c}/2-9ns_f,\,27n\cdot2^{-n^{c_1}})$-secure. For large $n$ we also have $\ell_g(n)\le5n^2$, so
\[
 \ell_g(n)^{c_g}\le5\,n^{2c_1/3}\le n^{c_1}-\log(27n)\le n^c-2 .
\]
The middle inequality gives $27n\cdot2^{-n^{c_1}}\le2^{-\ell_g(n)^{c_g}}$. The last gives $2^{\ell_g(n)^{c_g}}\le2^{n^c}/4$, and $9ns_f\le2^{n^c}/4$ for large $n$, so $2^{\ell_g(n)^{c_g}}\le2^{n^c}/2-9ns_f$.
\end{proof}

\paragraph{The puncturable pseudorandom function.} Let $g=(g_0,g_1)\colon\F^\ell\to\F^{2\ell}$, and fix input and output lengths $a$ and $o$. The \emph{GGM triple} built from $g$~\cite{GGM86}, punctured as in~\cite{BW13,BGI14,KPTZ13}, is Construction~\ref{con:ggm} with seeds of length $\ell$ (in place of $u$), $\ell_{\mathrm{in}}=a$ and $\ell_{\mathrm{out}}=o$; so $b\ge0$ is least with $2^b\ell\ge o$.
This is the tree of Lemma~\ref{lem:trees}. The proof of Theorem~\ref{thm:security} punctures one key at two points at once, which is why Definition~\ref{def:pprf} asks for punctured keys at up to two points. The next lemma gives that definition from a generator with sub-exponential security on a family of seed lengths.

\begin{lemma}[GGM from a generator]\label{lem:prf-from-prg}\leanref{lem:prf-from-prg}
Let $\ell_g\colon\N\to\N$ be computable in time polynomial in $n$, with $\ell_g(1)=1$ and $\ell_g(n)\ge n$ for every $n$. For $u\ge1$ put $n(u)=\max\{n:\ell_g(n)\le u\}$, and suppose that $\ell_g(n(u))\ge u/2$ for all large $u$. Let $g_n\colon\F^{\ell_g(n)}\to\F^{2\ell_g(n)}$ be computed by a uniform algorithm in time polynomial in $n$, and suppose that there is $c_g>0$ such that, for all large $n$, $g_n$ is $(2^{\ell_g(n)^{c_g}},2^{-\ell_g(n)^{c_g}})$-secure. At parameter $u$, take the GGM triple built from $g_{n(u)}$, so that $\Key(1^u)$ outputs a uniform key of $\ell_g(n(u))$ bits. Then, for all polynomial input and output lengths $a(u)$ and $o(u)$, this triple is a sub-exponentially secure puncturable pseudorandom function (Definition~\ref{def:pprf}), with constant $c=c_g/2$.
\end{lemma}

\begin{proof}
\emph{Efficiency.} The algorithms receive $1^u$ (Section~\ref{sec:conventions}). Since $\ell_g(n)\ge n$, we have $n(u)\le u$, so they find $n(u)$ by computing $\ell_g(n)$ for $n=1,\dots,u$, and then $a(u)$, $o(u)$ and $b$. A value or a punctured key takes at most $2a+2^b$ evaluations of $g_{n(u)}$, where $2^b\le2o+1$. So $\Key$, $\Puncture$ and $\PRF$ take time polynomial in $u$.

\emph{The generator at parameter $u$.} We have $n(u)\ge N$ whenever $u\ge\ell_g(N)$, so $n(u)$ is large when $u$ is. Hence, for large $u$, $g_{n(u)}$ is $(2^{\ell_g(n(u))^{c_g}},2^{-\ell_g(n(u))^{c_g}})$-secure. Since $\ell_g(n(u))\ge u/2$, it is then $(t_u,\varepsilon_u)$-secure, where
\[
 t_u=2^{(u/2)^{c_g}},\qquad\varepsilon_u=2^{-(u/2)^{c_g}}.
\]

\emph{The losses.} Let $s_g$ be the size of a circuit for $g_{n(u)}$. By Lemma~\ref{lem:trees}, for the class of all circuits:
\begin{itemize}
\item for a set $S$ with $1\le|S|\le2$, a circuit of size at most $t_u-(2a+2^{b+1})s_g$ distinguishes $(K_S,(\PRF(K,x))_{x\in S})$ from $(K_S,U)$, with $U$ uniform and independent of $K$, with advantage at most $(4a+2^{b+1})\varepsilon_u$;
\item for $q$ distinct fixed inputs $x_1,\dots,x_q$, a circuit of size at most $t_u-q(a+2^b)s_g$ distinguishes $(\PRF(K,x_j))_{j\le q}$ from $U$ with advantage at most $q(a+2^b)\varepsilon_u$.
\end{itemize}
Fix an adversary, and a polynomial that bounds $q$. Its size, $a$, $2^b$, $q$ and $s_g$ are all bounded by polynomials in $u$. So for large $u$ the adversary meets the size conditions, and its advantage is at most $\poly(u)\cdot2^{-(u/2)^{c_g}}\le2^{-u^{c_g/2}}$, because $(u/2)^{c_g}-u^{c_g/2}$ grows faster than $\log u$. This holds for every $S$ and every list, with a threshold that depends only on the adversary and the polynomial bound on $q$, as Definition~\ref{def:pprf} asks. An empty list has nothing to distinguish.
\end{proof}

With the generators of Corollary~\ref{cor:prg}, this gives the pseudorandom function that Theorem~\ref{thm:M} needs.

\begin{lemma}[a puncturable pseudorandom function from LPN]\label{lem:ggm}\leanref{lem:ggm}
Under Assumption~\ref{ass:inv}, for all polynomial input and output lengths there is a sub-exponentially secure puncturable pseudorandom function (Definition~\ref{def:pprf}).
\end{lemma}

\begin{proof}
Take $\ell_g$ and $g_n$ as above. By Corollary~\ref{cor:prg}, for all large $n$, $g_n$ is $(2^{\ell_g(n)^{c_g}},2^{-\ell_g(n)^{c_g}})$-secure with $c_g=c_1/3$. It remains to show that $\ell_g$ meets the conditions of Lemma~\ref{lem:prf-from-prg}.
\begin{itemize}
\item $\ell_g$ is computable in time polynomial in $n$, and $\ell_g(n)\ge n$ for every $n$. Since $k_1=0$, we have $n_0\ge2$, so $\ell_g(1)=1$.
\item For $n\ge n_0$, $4n^2\le\ell_g(n)\le4n^2+4n$, so $\ell_g(n+1)\le2\ell_g(n)$ for large $n$. By the choice of $n(u)$, $\ell_g(n(u)+1)>u$, and $n(u)$ is large when $u$ is. So for large $u$, $\ell_g(n(u))\ge\ell_g(n(u)+1)/2>u/2$.
\end{itemize}
Lemma~\ref{lem:prf-from-prg} now gives the pseudorandom function, with constant $c=c_1/6$.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:A}}{Theorem 1.1}}\label{sec:proof-A}

Assumption~\ref{ass:inv} and \Hyp{hyp:O1} give two of the three ingredients of Theorem~\ref{thm:M}. We state this as a lemma, because the proof of Corollary~\ref{rem:levelled} (Section~\ref{sec:levelled}) uses it too. The only step that is not already a lemma is to show that Assumption~\ref{ass:inv} gives the premise of \Hyp{hyp:O1}, in the sense the note gives to ``sub-exponentially hard''.

\begin{lemma}[obfuscator and pseudorandom function from LPN]\label{lem:ingredients-i}\leanref{lem:ingredients-i}
Under Assumption~\ref{ass:inv} and \Hyp{hyp:O1}, there is an obfuscator that is sub-exponentially secure with correctness over the coins (Definition~\ref{def:iO}), and, for all polynomial input and output lengths, a sub-exponentially secure puncturable pseudorandom function (Definition~\ref{def:pprf}).
\end{lemma}

\begin{proof}
\emph{The obfuscator.} Let $\delta\in(0,1/2)$ and $c\in(0,1)$ be the constants of Assumption~\ref{ass:inv}, and let $C$ be the constant that \Hyp{hyp:O1} gives for this $\delta$. The premise of \Hyp{hyp:O1} is that LPN with $n^C$ samples is sub-exponentially hard at rate $n^{-\delta}$ (the note writes $D$ for the dimension $n$). As quoted in \Hyp{hyp:O1}, this means that there is $\epsilon>0$ such that, for all large $n$, circuits of size $2^{n^\epsilon}$ distinguish the samples from uniform strings with advantage at most $2^{-n^\epsilon}$. We show this with $\epsilon=c/2$.
\begin{itemize}
\item The note's samples are the rows of $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ with $\mathbf{A}\in\F^{n^C\times n}$ and $\mathbf{e}\leftarrow\Ber_{n^{-\delta}}^{n^C}$, with the wires in another order, and its uniform strings are $(\mathbf{A},\mathbf{u})$. Reordering wires adds no gates.
\item The note counts gates of fan-in two. Each such gate is a circuit of some constant size $c_0$ over our basis, so a circuit of size $2^{n^{c/2}}$ in the note's sense has size at most $c_0\,2^{n^{c/2}}$ in ours. If it has coins, its advantage is at most that of its best fixing of them.
\item For large $n$, both $n^C$ and $c_0\,2^{n^{c/2}}$ are at most $T=2^{n^c}$. A circuit that reads $n^C$ samples is a circuit of the same size that reads $T$ samples and ignores the others. So Assumption~\ref{ass:inv} bounds its advantage by $2^{-n^c}\le2^{-n^{c/2}}$.
\end{itemize}
So \Hyp{hyp:O1} gives the polynomial-time obfuscator of conclusion~(d), as quoted there, and Lemma~\ref{lem:padding} turns it into an obfuscator that is sub-exponentially secure with correctness over the coins (Definition~\ref{def:iO}), with $c=1$. The note's adversaries are circuits, so this holds against non-uniform adversaries, as Definition~\ref{def:iO} asks.

\emph{The pseudorandom function.} Lemma~\ref{lem:ggm}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Items~\ref{A-i} and~\ref{A-ii} of Theorem~\ref{thm:A} are Assumptions~\ref{ass:inv} and~\ref{ass:rate}. We apply Theorem~\ref{thm:M}.
\begin{itemize}
\item Hypotheses~\ref{M-i} and~\ref{M-ii}, an obfuscator and a puncturable pseudorandom function, hold by Lemma~\ref{lem:ingredients-i}.
\item For hypothesis~\ref{M-iii}, we may take $\rho(n)\le\lfloor\log n\rfloor$, as in~\eqref{eq:rho-cap}. By Theorem~\ref{thm:lpn-x} (with $\kappa=1$, that is, at the rate $p_n$), Construction~\ref{con:lpn} at dimension $n=\max\{\lambda,2^{13}\}$ is a trapdoor bit encryption as in Definition~\ref{def:X}, with ciphertext length $\ellct=2n$ and chain length $L=\lambda^{\lfloor\rho(\lambda)/2\rfloor}$.
\end{itemize}
So Theorem~\ref{thm:M} gives FHE as in Definition~\ref{def:fhe}. The scheme is Construction~\ref{con:fhe} with this encryption and chain length, every obfuscation made by the obfuscator of Lemma~\ref{lem:ingredients-i}, and the pseudorandom functions of Lemma~\ref{lem:ggm}.

It remains to bound the evaluated ciphertexts. Each is a pair $(c,i)$ of a ciphertext $c$ of Construction~\ref{con:lpn} and a level $i\le L$. The ciphertext $c$ has $2n$ bits, that is, $2\lambda$ bits for $\lambda\ge2^{13}$. By~\eqref{eq:rho-cap}, $\lfloor\rho(\lambda)/2\rfloor\le(\log\lambda)/2$, so $L\le2^{(\log\lambda)^2/2}$. The scheme computes $L$, so in a ciphertext it writes each level in binary with $\lfloor\log L\rfloor+1\le(\log\lambda)^2/2+1$ bits. (As an input of a master program a level is written in $\lambda+1$ bits, and as an input of a pseudorandom function it is extended by zeros to the input length $u$; Section~\ref{sec:construction}.) So the level tag has $O((\log\lambda)^2)$ bits. A fresh ciphertext consists of two such pairs at level~$0$, which encrypt the bit and its complement; compactness concerns evaluated ciphertexts only.
\end{proof}

The proof uses Assumption~\ref{ass:rate} only for hypothesis~\ref{M-iii}, the trapdoor encryption, and Assumption~\ref{ass:inv} only for hypotheses~\ref{M-i} and~\ref{M-ii}, the obfuscator and the pseudorandom functions. The proof uses standard facts, including Hoeffding's inequality and the simulation of machines by circuits, and assumes \Hyp{hyp:O1} and the statements of~\cite{Note18} listed in Section~\ref{sec:obf}. Section~\ref{sec:which} specifies how the proof of Theorem~\ref{thm:M} follows CLTV's hybrid arguments.

\begin{remark}[sizes]\label{rem:galactic}\leanref{rem:galactic}
Every algorithm of the scheme of Theorem~\ref{thm:A} takes polynomial time, but the polynomials are galactic.
\begin{itemize}
\item \emph{Keys of the trapdoor encryption.} At dimension $n$ and rate $p_n$, a public key $(\mathbf{A},\mathbf{B})$ of Construction~\ref{con:lpn} has $2nm$ bits, where its number of columns is $m=\lfloor n/(32\lceil\log n\rceil)\rfloor\cdot2^{1024\lceil\log n\rceil}$. Since $n^{1024}\le2^{1024\lceil\log n\rceil}<(2n)^{1024}$, this is $\Theta(n^{1026}/\log n)$ bits. At $n=\lambda$, public keys have $\Theta(\lambda^{1026}/\log\lambda)$ bits, against ciphertexts of $2\lambda$ bits.
\item \emph{The obfuscator.} The note gives, for the obfuscator of its Theorem~1.1, running times of degree above $2^{2^{2^{42000}}}$~\cite[Section~6]{Note22}, and every obfuscation in the scheme is made by that obfuscator, through Lemma~\ref{lem:padding}.
\end{itemize}
So Theorem~\ref{thm:A} is a statement of existence: under its assumptions, FHE exists. It says nothing about concrete efficiency.
\end{remark}

\subsection{Levelled FHE without a computable rate}\label{sec:levelled}

This subsection proves Corollary~\ref{rem:levelled}. If key generation receives a depth bound $L$, the construction behind Theorem~\ref{thm:A} needs a chain of only about $2L$ levels. The factor $L$ in~\eqref{eq:ov-need} is then polynomial, a negligible key gap suffices, and polynomial hardness at noise $O((\log n)^2/n)$ (Assumption~\ref{ass:log2}) takes the place of assumption~\ref{A-ii}. The levelled form of the obfuscation approach is due to CLTV~\cite[Proposition~3.2]{CLTV15}. We use it with our trapdoor encryption, and with the master program of their full scheme~\cite[\S3.4.1]{CLTV15} in place of one obfuscated program per level, so that the length of the evaluation key does not depend on $L$. As Theorem~\ref{thm:M} does for Theorem~\ref{thm:A}, we first prove the result from an obfuscator and a puncturable pseudorandom function (Proposition~\ref{prop:levelled}). Corollary~\ref{rem:levelled} is its corollary.

\begin{definition}[Levelled FHE]\label{def:levelled}\leanref{def:levelled}
A \emph{levelled FHE scheme} has the algorithms of Definition~\ref{def:fhe}, except that key generation $\KeyGen(1^\lambda,1^L)$ also receives a depth bound $L\ge0$ in unary. For a function $L(\lambda)$, the keys are $(pk,evk,sk)\leftarrow\KeyGen(1^\lambda,1^{L(\lambda)})$. The scheme has the following properties.
\begin{itemize}
\item \emph{Correctness.} For every polynomially bounded $L(\lambda)$, every family $\{C_\lambda\}$ of circuits as in Definition~\ref{def:fhe}, of polynomial size and of depth at most $L(\lambda)$ in the basis of that definition, and all inputs, decryption after evaluation is correct except with negligible probability.
\item \emph{Compactness.} One polynomial in $\lambda$, independent of $L$, bounds the length of every evaluated ciphertext, for every $L$ and every circuit.
\item \emph{Efficiency.} For one polynomial $q$, $\KeyGen$, $\Enc$ and $\Dec$ take time $q(\lambda,L)$, and $\Eval$, on a circuit $C$ with $k$ inputs, takes time $q(\lambda,L,k+|C|)$.
\item \emph{Security.} For every polynomially bounded $L(\lambda)$, the scheme is IND-CPA secure.
\item Its proof of security uses no circular-security assumption.
\end{itemize}
\end{definition}

Correctness is asked only for families of polynomial size; as the introduction says, this is narrower than a levelled scheme for every circuit of depth at most $L$.

\begin{proposition}[Levelled FHE from an obfuscator]\label{prop:levelled}\leanref{prop:levelled}
Assume an obfuscator that is sub-exponentially secure with correctness over the coins (Definition~\ref{def:iO}), a sub-exponentially secure puncturable pseudorandom function (Definition~\ref{def:pprf}), and Assumption~\ref{ass:log2}. Then there is a levelled FHE scheme with the following further properties.
\begin{itemize}
\item The public and secret keys, fresh ciphertexts, and the algorithms $\Enc$ and $\Dec$ do not depend on $L$, and $\Enc$ and $\Dec$ take time polynomial in $\lambda$.
\item The evaluation key holds the chain length $L^*=\min\{\max\{2L,2\},2^\lambda\}$ in binary, and its length does not depend on $L$.
\item $\KeyGen$ takes time $\poly(\lambda)+O(L)$, and $\Eval$, on a circuit $C$ with $k$ inputs, takes time $\poly(\lambda,k+|C|)$.
\item Evaluated ciphertexts have $O(\lambda)$ bits.
\end{itemize}
\end{proposition}

The proof rests on two facts. First, the results of Section~\ref{sec:thmM} hold at any chain length. Lemma~\ref{lem:correct} and Theorem~\ref{thm:security} are stated for a chain length $L^*$ with $1\le L^*\le2^\lambda$ that $\KeyGen$, $\Eval$ and the master program know, and for a $\Pi$ that satisfies~\ref{X1}, and~\ref{X2} and~\ref{X3} at chain length $L^*$; Theorem~\ref{thm:M} is the case $L^*=L(\lambda)$. In Theorem~\ref{thm:M}, the chain length is super-polynomial only so that every family of polynomial size has depth below it. Here the depth bound plays that part. Second, at a polynomially bounded chain length, \ref{X2} asks only for a negligible key gap, which Assumption~\ref{ass:log2} gives (Lemma~\ref{lem:lev-x}).

For a circuit $D$ that reads $m$ samples of dimension $n$, we write $\Adv_D(n,m,p)$ for its advantage against LPN at noise rate $p$, as in Definition~\ref{def:lpn}. For an integer $\kappa\ge1$, let $p_{n,\kappa}=\kappa\lceil\log n\rceil^2/2^{\lceil\log n\rceil}$ be the noise rate of Construction~\ref{con:lpn} with constant $\kappa$, so that $p_{n,1}=p_n$, and let $n_\kappa$ be the threshold on the dimension in that construction.

\begin{lemma}[The trapdoor encryption at a polynomial chain length]\label{lem:lev-x}\leanref{lem:lev-x}
Under Assumption~\ref{ass:log2}, there is an integer $\kappa\ge1$ with the following property. Let $\Pi$ be Construction~\ref{con:lpn} with constant $\kappa$ at dimension $n=\max\{\lambda,n_\kappa\}$, so that $\ellct=2n$. Then $\eta\le\exp(-\sqrt n/2)$, $\nu\le2^{-14n}$, and the key gap of every adversary is negligible. So for every polynomially bounded $L^*=L^*(\lambda)$ with $1\le L^*\le2^\lambda$, $\Pi$ satisfies~\ref{X1}, and~\ref{X2} and~\ref{X3} at chain length $L^*$.
\end{lemma}

\begin{proof}
Let $p^\circ$ be the rate of Assumption~\ref{ass:log2}, so that $p^\circ(n)\le C(\log n)^2/n$ for a constant $C$ and all large $n$.

\emph{The constant.} Since $2^{\lceil\log n\rceil}<2n$ and $\lceil\log n\rceil\ge\log n$, we have $p_{n,1}\ge(\log n)^2/(2n)$. So $\kappa=\max\{1,\lceil 2C\rceil\}$ gives $p^\circ(n)\le p_{n,\kappa}$ for all large $n$. (This threshold is unrelated to $n_\kappa$, and we use it only for large $n$.)

\emph{Correctness and hiding.} Lemmas~\ref{lem:lpn-correct} and~\ref{lem:lpn-hide} give $\eta\le\exp(-\sqrt n/2)$ and $\nu\le2^{-14n}$.

\emph{The key gap.} By Lemma~\ref{lem:lpn-key}, for every adversary $\mathcal A$ against keys there is an adversary $B$ of size $|\mathcal A|+\poly(n)$ that reads $m$ samples, where $m$ is the number of columns of a key, such that the key gap of $\mathcal A$ is at most $n\cdot\Adv_B(n,m,p_{n,\kappa})$. We show that $\Adv_B(n,m,p_{n,\kappa})$ is negligible.
\begin{itemize}
\item \emph{The mask.} For large $n$ we have $p^\circ\le p_{n,\kappa}<1/2$, so $\theta=(p_{n,\kappa}-p^\circ)/(1-2p^\circ)$ lies in $[0,1/2)$. If $\mathbf{e}\leftarrow\Ber_{p^\circ}^m$ and $\mathbf{f}\leftarrow\Ber_\theta^m$ are independent, then $\mathbf{e}+\mathbf{f}$ has independent entries, each equal to $1$ with probability $p^\circ(1-\theta)+(1-p^\circ)\theta=p_{n,\kappa}$. And $\mathbf{u}+\mathbf{f}$ is uniform for every fixed $\mathbf{f}$.
\item \emph{Fixing the mask.} For $\mathbf{f}\in\F^m$ let $B_{\mathbf{f}}(\mathbf{A},\mathbf{y})=B(\mathbf{A},\mathbf{y}+\mathbf{f})$. By the previous item, $\Pr[B(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e}')=1]-\Pr[B(\mathbf{A},\mathbf{u})=1]$, with $\mathbf{e}'\leftarrow\Ber_{p_{n,\kappa}}^m$, is the average over $\mathbf{f}\leftarrow\Ber_\theta^m$ of the same difference for $B_{\mathbf{f}}$ at rate $p^\circ$. Taking absolute values, $\Adv_B(n,m,p_{n,\kappa})$ is at most the largest of the $\Adv_{B_{\mathbf{f}}}(n,m,p^\circ)$. Let $B_*$ use at each $n$ a maximizing mask, hardwired as advice; it has size at most $|B|+c_Bm$ (Lemma~\ref{lem:more-noise}). (A reduction could not sample $\mathbf{f}$ itself, since $p^\circ$ need not be computable.)
\item \emph{The sample count.} For fixed $\kappa$, $m$ is at most a polynomial $m'(n)$ (Construction~\ref{con:lpn}). Given $m'$ samples, $B_*$ reads the first $m$ and ignores the rest.
\end{itemize}
Assumption~\ref{ass:log2}, with $m'$ samples and size $|B|+c_Bm$, makes the advantage of $B_*$ at rate $p^\circ$ negligible. So $\Adv_B(n,m,p_{n,\kappa})$ is negligible, and so is the key gap, since $n=\lambda$ for large $\lambda$.

\emph{At chain length $L^*$.} Condition~\ref{X1} holds since $\eta$ is negligible. For~\ref{X2}, put $\varepsilon_{\mathcal A}=L^*\cdot(\text{key gap of }\mathcal A)$. It is negligible, since $L^*$ is polynomially bounded, and the key gap is $\varepsilon_{\mathcal A}/L^*$. For~\ref{X3}, $\nu\cdot2^{2\ellct}L^*\le2^{-14n}\cdot2^{4n}L^*=2^{-10n}L^*$, which is negligible.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:levelled}]
The given obfuscator and pseudorandom function meet hypotheses~\ref{M-i} and~\ref{M-ii} of Theorem~\ref{thm:M} (the function by the convention after Definition~\ref{def:pprf}), which Lemma~\ref{lem:correct} and Theorem~\ref{thm:security} use. Let $\kappa$, $n=\max\{\lambda,n_\kappa\}$ and $\Pi$ be as in Lemma~\ref{lem:lev-x}.

\emph{The scheme.} $\KeyGen(1^\lambda,1^L)$ computes $L^*=\min\{\max\{2L,2\},2^\lambda\}$, with a counter that stops at $2^\lambda$. It then generates keys as in Construction~\ref{con:fhe} at chain length $L^*$, with $\Pi$ and the given obfuscator and pseudorandom function, and the master program hardwires $L^*$. It outputs $pk=pk_0$, $sk=(sk_0,K)$ and $evk=(\MEvk,pk_0,L^*)$, with $L^*$ written in $\lambda+1$ bits and $\MEvk$ padded to a length that depends only on $\lambda$. (The obfuscator takes polynomial time, so its outputs at parameter $v$ have length at most a polynomial in $v$.) In ciphertexts a level is written as a tag of $\lambda+1$ bits, in place of the $\lceil\log(L^*+1)\rceil$ bits of Section~\ref{sec:construction}, which suffices since $L^*\le2^\lambda$; so the formats of fresh and evaluated ciphertexts do not depend on $L$. $\Enc$ receives $1^\lambda$ (Section~\ref{sec:conventions}), so it writes tags of this length. The three algorithms are those of Construction~\ref{con:fhe} with the tag length above. Only $\Eval$ reads the chain length from $evk$. In particular, on a circuit $C$ of depth $\delta$ with $k\ge1$ inputs, $\Eval$ converts $C$ to its dual-rail form $C'$ of depth at most $\max\{2\delta,2\}$ (Lemma~\ref{lem:dual-rail}), and it outputs $(0^{\ellct},0)$, as in Construction~\ref{con:fhe}, if the depth of $C'$ exceeds $L^*$. For every $\lambda\ge1$ we have $2\le L^*\le2^\lambda$.

\emph{Correctness.} Let $L(\lambda)$ be polynomially bounded, and let $\{C_\lambda\}$ have polynomial size and depth $\delta\le L(\lambda)$. For large $\lambda$ we have $2L(\lambda)\le2^\lambda$, so $C'$ has depth at most $\max\{2\delta,2\}\le\max\{2L,2\}=L^*$. If $C'$ has depth at least $1$, Lemma~\ref{lem:correct} at chain length $L^*$, which applies by Lemma~\ref{lem:lev-x}, bounds the decryption error by a quantity that is negligible for families of polynomial size. At converted depth~$0$ ($C'$ of depth $0$), and for circuits with no inputs, the output is a fresh encryption under $pk_0$, decrypted with $sk_0$, and the error is at most $\eta$.

\emph{Security.} By Lemma~\ref{lem:lev-x}, $\Pi$ satisfies~\ref{X2} and~\ref{X3} at chain length $L^*$, and $1\le L^*\le2^\lambda$. So Theorem~\ref{thm:security} at chain length $L^*$ gives IND-CPA security for every polynomially bounded $L$. Two points let it apply as stated. The parameters of Section~\ref{sec:params} depend only on $\lambda$ and $\ellct$, since level indices and $L^*$ take $\lambda+1$ bits, and one size bound on the master programs serves every $L^*\le2^\lambda$. And the part $(pk_0,L^*)$ of $evk$ adds nothing to the view: $L^*$ depends only on $\lambda$ and $L$, so each reduction of the proof takes it as advice, and $pk_0$ is the public key, which each reduction of the proof already holds.

\emph{Compactness and the keys.} An evaluated ciphertext is a pair $(c,i)$ with $|c|=\ellct=2n$ and $i\le L^*\le2^\lambda$, or $(0^{\ellct},0)$. So it has exactly $2n+\lambda+1$ bits, which is $3\lambda+1$ for large $\lambda$, whatever $L$ is. The keys $pk$ and $sk$ and fresh ciphertexts, which are two encryptions under $pk_0$, have distributions that do not depend on $L$. $\Enc$ does not use $L^*$, and $\Dec$ regenerates the key of the level written in the ciphertext. The evaluation key has length $|\MEvk|+|pk_0|+\lambda+1$, which depends only on $\lambda$.

\emph{Time.} $\KeyGen$ takes time $\poly(\lambda)+O(L)$, the $O(L)$ to read $1^L$. $\Enc$ and $\Dec$ take time $\poly(\lambda)$. $\Eval$, on a circuit $C$ with $k$ inputs, takes time $\poly(\lambda,k+|C|)$. For $k=0$ it computes $C()$ and encrypts once. Otherwise it reads the $k$ input pairs, converts $C$ in time polynomial in $|C|+k$ to a circuit $C'$ with $O((|C|+k)\operatorname{depth}(C)+1)$ gates (Lemma~\ref{lem:dual-rail}), compares the depth of $C'$ with $L^*$, and evaluates $\MEvk$ once per layer and a circuit of $\ell_{\mathrm{obf}}$ bits once per gate of $C'$.

\emph{No circular assumption.} As in Construction~\ref{con:fhe}, the program of level $i$ holds $sk_{i-1}$ and encrypts under $pk_i$, and the proof uses only the obfuscator, the pseudorandom function and the properties of $\Pi$ above.
\end{proof}

In Theorem~\ref{thm:A}, assumption~\ref{A-ii} is used to make a chain length that is computable and super-polynomial while the key gap stays below a negligible function divided by it (Theorem~\ref{thm:lpn-x}). Here the chain length is polynomially bounded and given to key generation, so~\ref{X2} follows from a negligible key gap.

\begin{proof}[Proof of Corollary~\ref{rem:levelled}]
As the remark does, assume item~\ref{A-i} of Theorem~\ref{thm:A}, which is Assumption~\ref{ass:inv}, \Hyp{hyp:O1}, and Assumption~\ref{ass:log2}. By Lemma~\ref{lem:ingredients-i}, the first two give an obfuscator that is sub-exponentially secure with correctness over the coins (Definition~\ref{def:iO}) and a sub-exponentially secure puncturable pseudorandom function (Definition~\ref{def:pprf}). Proposition~\ref{prop:levelled} then gives a scheme with the properties that the corollary lists. It is the construction behind Theorem~\ref{thm:A}, with the chain length set from $L$ and written in the evaluation key, with level tags of $\lambda+1$ bits, and with the constant $\kappa$ of $\Pi$ chosen from the rate of Assumption~\ref{ass:log2} (Theorem~\ref{thm:A} uses $\kappa=1$). As in Theorem~\ref{thm:A}, Assumption~\ref{ass:inv} serves only the obfuscator and the pseudorandom function, and the trapdoor encryption uses only polynomial hardness at the lower noise rate.
\end{proof}

\subsection{Why a computable rate}\label{sec:why-T1}

Assumption~\ref{A-ii} enters the proof of Theorem~\ref{thm:A} at one place. In the bound~\eqref{eq:sec}, every term multiplied by the chain length $L$ is accounted for by the obfuscator, the pseudorandom functions or the statistical hiding error, except the key gap of $\Pi$. For our $\Pi$, the key gap is at most $n$ times an LPN advantage at rate $p_n$ (Lemma~\ref{lem:lpn-key}). The construction fixes $L$ before any adversary is chosen, so $L$ must be computable, and $L$ must exceed every polynomial. This subsection asks what that requires of LPN at rate $p_n$.
\begin{itemize}
\item Polynomial hardness alone gives one unbounded function $g$ such that every adversary has advantage at most $n^{-g(n)}$ for all large $n$ (Lemma~\ref{lem:R}). Remark~\ref{rem:rate-adds} says what assumption~\ref{A-ii} adds to Assumption~\ref{ass:log2}.
\item For general ensembles, polynomial indistinguishability gives no such $g$ that is computable (Remark~\ref{rem:no-computable-rate}).
\item Conversely, our $\Pi$ meets Definition~\ref{def:X} for some computable super-polynomial $L$ exactly when LPN at rate $p_n$ has a computable rate at the one sample count that $\Pi$ uses (Proposition~\ref{prop:converse}). That rate need not be nondecreasing (Remark~\ref{rem:nondecreasing}).
\end{itemize}

\paragraph{Setup.} In this subsection the size of a circuit is its number of gates, over a fixed finite basis, so a circuit may ignore some of its inputs at no cost. In particular, a circuit that reads $m$ samples can read $m'\ge m$ samples and ignore the extra ones, with the same size and advantage. We use the notation $\Adv_D(n,m,p)$ of Section~\ref{sec:levelled}. For a function $\varepsilon(n)$, the statement that every adversary $B$ has $\Adv_B(n,m(n),p(n))\le\varepsilon(n)$ for all large $n$ is equivalent to $\LPNt{p}{m}{S}{\varepsilon}$ for every polynomial $S$. (For one direction, apply the first statement to the family of the best circuits of size at most $S(n)$.) LPN is \emph{polynomially hard} at a rate $p$ if, for all polynomials $m$ and $S$, $\LPNt{p}{m}{S}{\varepsilon}$ holds for some negligible $\varepsilon$; equivalently, every adversary has negligible advantage with any polynomial number of samples. Assumption~\ref{ass:log2} asserts this at some rate of order $(\log n)^2/n$, which we call $p^\circ$, as in Section~\ref{sec:levelled}.

\paragraph{Polynomial hardness gives a rate.} Lemma~\ref{lem:R} is the analogue, for the LPN advantage, of Bellare's theorem on negligible functions~\cite[Theorem~3.2]{Bel02}. As in his proof for one-way functions~\cite[Theorem~4.2]{Bel02}, we take the best circuit of each size.

\begin{lemma}[Polynomial hardness gives a rate]\label{lem:R}\leanref{lem:R}
Let LPN be polynomially hard at a rate $p=p(n)$. Then there is a nondecreasing unbounded function $g\colon\N\to\N$, with $g(0)=g(1)=0$ and $g(n)\le\log n$ for $n\ge1$, such that for every $n\ge2$ with $p(n)\in[0,1]$, every circuit $D$ of size at most $n^{g(n)}$ that reads $m\le n^{g(n)}$ samples has $\Adv_D(n,m,p(n))\le n^{-g(n)}$. In particular, for every polynomial $m$ and every adversary $B$, $\Adv_B(n,m(n),p(n))\le n^{-g(n)}$ for all large $n$.
\end{lemma}

\begin{proof}
\emph{The best advantage at each level.} For integers $c\ge1$ and $n\ge2$ with $p(n)\in[0,1]$, let $\varepsilon_c(n)$ be the largest $\Adv_D(n,n^c,p(n))$ over circuits $D$ of size at most $n^c$ that read $n^c$ samples. There are finitely many such circuits, so the maximum exists. Since a circuit may ignore samples, $\varepsilon_c(n)$ is also the largest advantage of a circuit of size at most $n^c$ that reads any $m\le n^c$ samples.

\emph{Each level is negligible.} Fix $c$. Polynomial hardness with $m=S=n^c$ gives a negligible $\varepsilon$ with $\varepsilon_c(n)\le\varepsilon(n)$ for all large $n$. (Here we use that adversaries are non-uniform: the bound covers every circuit of size at most $n^c$, and the circuits that attain $\varepsilon_c(n)$ need not form a uniform family.) Since $p(n)\in(0,1/2)$ for all large $n$, there is a least $N_c\ge2$ such that $\varepsilon_c(n)\le n^{-c}$ at every $n\ge N_c$ at which $\varepsilon_c(n)$ is defined.

\emph{The function $g$.} For $n\ge2$ put
\[
 g(n)=\max\bigl(\{0\}\cup\{c\in\N:\ 1\le c\le\log n\text{ and }N_c\le n\}\bigr),
\]
and $g(0)=g(1)=0$. As $n$ grows, the set can only grow, so $g$ is nondecreasing. It is unbounded, since $g(n)\ge c$ for every $n\ge\max\{N_c,2^c\}$. If $g(n)=c\ge1$, then $n\ge N_c$, so $\varepsilon_c(n)\le n^{-c}$, which is the claim. If $g(n)=0$, the claim says that a circuit of size at most $1$ has advantage at most $1$. (The cap $c\le\log n$ keeps the set finite without using any property of LPN: for two identical distributions, $N_c=2$ for every $c$. It also matches the cap~\eqref{eq:rho-cap} on $\rho$.)

\emph{The last sentence.} Let $|B_n|\le n^c$ and $m(n)\le n^c$ for all $n\ge n_B$. For $n\ge\max\{n_B,N_c,2^c\}$ with $p(n)\in[0,1]$, which covers all large $n$, we have $g(n)\ge c$, so $B_n$ is a circuit of size at most $n^{g(n)}$ that reads at most $n^{g(n)}$ samples.
\end{proof}

\begin{remark}[What the computable rate adds]\label{rem:rate-adds}\leanref{rem:rate-adds}
Applied at the rate $p^\circ$ of Assumption~\ref{ass:log2}, Lemma~\ref{lem:R} already gives one function $g$, nondecreasing and unbounded, that serves every adversary. Assumption~\ref{A-ii} adds two things.
\begin{enumerate}[label=(\alph*)]
\item \emph{Hardness at the specified rate $p_n$} of~\eqref{eq:rate}. The rate $p_n$ is $O((\log n)^2/n)$, but Assumption~\ref{ass:log2} asserts hardness only at its own rate $p^\circ$ of that order, which need not lie below $p_n$. Adding noise passes hardness to every higher rate, for instance to $p_{n,\kappa}$ for a fixed integer $\kappa$ (the proof of Lemma~\ref{lem:lev-x}). It gives hardness at $p_n$ itself only if $p^\circ\le p_n$ for all large $n$. In the other direction, assumption~\ref{A-ii} implies Assumption~\ref{ass:log2}, at the rate $p_n$.
\item \emph{One such function that is computable} in time polynomial in $n$.
\end{enumerate}
The order of the quantifiers matters in~(b). The weaker statement ``for each adversary, some computable rate'' does not, as a statement about functions, give one computable rate for all adversaries. List the functions computable in time polynomial in $n$ that tend to infinity as $r_1,r_2,\dots$, and suppose that the best advantage at size $n^c$ were $\varepsilon_c(n)=\max_{i\le c}n^{-\lfloor r_i(n)/2\rfloor}$. Each size $n^c$ has the computable rate $\min_{i\le c}\lfloor r_i/2\rfloor$. But no single computable function tending to infinity bounds the advantage at every size: it is some $r_j$, and $\varepsilon_j(n)>n^{-r_j(n)}$ once $r_j(n)\ge1$.
\end{remark}

\begin{remark}[Polynomial indistinguishability gives no computable rate]\label{rem:no-computable-rate}\leanref{rem:no-computable-rate}
Call $r\colon\N\to\N$ a \emph{computable rate} for a pair of ensembles if $r$ is computable in time polynomial in $n$, $r(n)\to\infty$, and every adversary distinguishes the pair at index $n$ with advantage at most $n^{-r(n)}$ for all large $n$. There is a pair of ensembles that is polynomially indistinguishable but has no computable rate. The remark concerns arguments that use only polynomial indistinguishability. It does not say that LPN has no computable rate.
\end{remark}

For a single function $r$ with $r(n)\to\infty$, computable or not, the negligible function $n^{-r(n)/2}$ already exceeds $n^{-r(n)}$ once $r(n)\ge1$. The point of the remark is that one pair defeats every computable $r$ at once.

\begin{proof}
\emph{The candidates.} The functions computable in time polynomial in $n$ that tend to infinity are countably many. List them as $r_1,r_2,\dots$; the list need not be computable.

\emph{A slowly growing function.} Choose $T_1<T_2<\cdots$ such that $r_1,\dots,r_j$ are all at least $j$ at every $n\ge T_j$. Put $H(n)=j$ for $T_j\le n<T_{j+1}$, and $H(n)=0$ for $n<T_1$. Then $H(n)\to\infty$. For each $i$ and every $n\ge T_i$ we have $H(n)\le r_i(n)$: such an $n$ lies in some $[T_j,T_{j+1})$ with $j\ge i$, so $r_i(n)\ge j=H(n)$.

\emph{The pair.} Let $\varepsilon(n)=n^{-H(n)/2}$, which is negligible since $H(n)\to\infty$. At index $n$, the first ensemble is a uniform bit, and the second is a bit equal to $1$ with probability $(1+\varepsilon(n))/2$. Every circuit has advantage at most their statistical distance, $\varepsilon(n)/2$, so the pair is polynomially indistinguishable.

\emph{No computable rate.} The circuit that outputs the bit has advantage $\varepsilon(n)/2$. For each $i$ and all large $n$ we have $H(n)\le r_i(n)$ and $r_i(n)\ge2$, so $\varepsilon(n)/2\ge n^{-r_i(n)/2}/2>n^{-r_i(n)}$. So no $r_i$ is a computable rate for the pair.
\end{proof}

\paragraph{The converse.} Theorem~\ref{thm:M} needs $\Pi$ to meet Definition~\ref{def:X} for a chain length $L$ that is computable in time polynomial in $\lambda$, super-polynomial and at most $2^\lambda$. Let $\Pi$ be Construction~\ref{con:lpn} with $\kappa=1$, so at rate $p_n$, and at the dimension $n$ of Theorem~\ref{thm:lpn-x}, which equals $\lambda$ for all large $\lambda$. Let $m=m(n)$ be the number of columns of its keys, which is at most a fixed polynomial in $n$.
\begin{itemize}
\item Condition~\ref{X1} does not involve $L$.
\item Condition~\ref{X3} holds for every $L\le2^\lambda$: by Lemma~\ref{lem:lpn-hide}, $\nu\cdot2^{2\ellct}L\le2^{-14n}\cdot2^{4n}\cdot2^{n}=2^{-9n}$ for large $\lambda$. (Theorem~\ref{thm:lpn-x} states this only for its own $L$.)
\end{itemize}
So $\Pi$ meets Definition~\ref{def:X} for such an $L$ exactly when it meets~\ref{X2}: $L$ times the key gap is negligible for every adversary. The key gap involves one sample count, $m$. We compare two conditions on a class $\mathcal{M}$ of sample counts, which is either the class of all polynomials or the single count $m$.
\begin{itemize}
\item[\textup{(CL$_{\mathcal M}$)}] \emph{A computable chain length.} There is $L\colon\N\to\N$, computable in time polynomial in $n$, super-polynomial and with $L(n)\le2^n$, such that for every $m'\in\mathcal M$ and every adversary $B$, $L(n)\cdot n\cdot\Adv_B(n,m'(n),p_n)$ is negligible.
\item[\textup{(CR$_{\mathcal M}$)}] \emph{A computable rate.} There is $\rho\colon\N\to\N$, computable in time polynomial in $n$, with $\rho(n)\to\infty$, such that for every $m'\in\mathcal M$ and every adversary $B$, $\Adv_B(n,m'(n),p_n)\le n^{-\rho(n)}$ for all large $n$.
\end{itemize}
With $\mathcal M$ the class of all polynomials, assumption~\ref{A-ii} is \textup{(CR$_{\mathcal M}$)} with $\rho$ also nondecreasing; for a nondecreasing function, ``unbounded'' and ``tends to infinity'' mean the same. We write \textup{(CL$_m$)} and \textup{(CR$_m$)} for the single count $m$.

\begin{lemma}[A computable chain length is a computable rate]\label{lem:chain-rate}\leanref{lem:chain-rate}
For either class $\mathcal M$, \textup{(CL$_{\mathcal M}$)} holds if and only if \textup{(CR$_{\mathcal M}$)} holds.
\end{lemma}

\begin{proof}
In both directions, the function we build depends only on the given one, so it serves every sample count in $\mathcal M$.

\emph{\textup{(CR$_{\mathcal M}$)} gives \textup{(CL$_{\mathcal M}$)}.} This is the choice of Theorem~\ref{thm:lpn-x}, without using that $\rho$ is nondecreasing. Put $\rho'(n)=\min\{\rho(n),\lfloor\log n\rfloor\}$ for $n\ge1$, and $\rho'(0)=0$. Then $\rho'$ is computable in time polynomial in $n$, and $\rho'(n)\to\infty$. Put $L(n)=n^{\lfloor\rho'(n)/2\rfloor}$ (with $0^0=1$, so $L(0)=1$), computed by repeated multiplication of numbers of at most $(\log n)^2/2+1$ bits.
\begin{itemize}
\item $L(n)\le2^{(\log n)^2/2}\le2^n$, since $(\log n)^2\le2n$ for every $n\ge1$. (The largest value of $(\log x)^2/x$ for $x\ge1$ is $4/(e\ln2)^2<1.13$.)
\item For each positive integer $c$, eventually $\rho'(n)\ge2c$, so $\lfloor\rho'(n)/2\rfloor\ge c$ and $L(n)\ge n^c$. Thus $L$ is super-polynomial.
\item For every $m'\in\mathcal M$, every adversary $B$ and all large $n$, $L(n)\cdot n\cdot\Adv_B(n,m'(n),p_n)\le n^{\rho'(n)/2}\cdot n\cdot n^{-\rho(n)}\le n^{1-\rho'(n)/2}$, since $\rho\ge\rho'$. This is negligible.
\end{itemize}

\emph{\textup{(CL$_{\mathcal M}$)} gives \textup{(CR$_{\mathcal M}$)}.} For $n\ge2$ let $\rho(n)$ be the largest $c\in\N$ with $n^c\le L(n)$, or $0$ if $L(n)<1$, and put $\rho(0)=\rho(1)=0$.
\begin{itemize}
\item $\rho$ is computable in time polynomial in $n$: $L(n)$ has at most $n+1$ bits and $\rho(n)\le n/\log n$, so it suffices to compare $L(n)$ with $n^0,n^1,\dots$ in turn.
\item For each $c$, $L(n)\ge n^c$ for large $n$, so $\rho(n)\ge c$. Hence $\rho(n)\to\infty$.
\item Fix $m'\in\mathcal M$ and an adversary $B$. Since $L(n)\cdot n\cdot\Adv_B(n,m'(n),p_n)$ is negligible, it is at most $1$ for large $n$, where also $L(n)\ge1$. Then $\Adv_B(n,m'(n),p_n)\le1/(n\,L(n))\le n^{-1-\rho(n)}\le n^{-\rho(n)}$, since $L(n)\ge n^{\rho(n)}$.\qedhere
\end{itemize}
\end{proof}

\begin{proposition}[The converse]\label{prop:converse}\leanref{prop:converse}
Let $\Pi$ and $m$ be as above.
\begin{enumerate}[label=(\roman*)]
\item $\Pi$ meets~\ref{X2} for some chain length $L$ that is computable in time polynomial in $\lambda$, super-polynomial and at most $2^\lambda$, if and only if \textup{(CL$_m$)} holds.
\item $\Pi$ meets Definition~\ref{def:X} for some such $L$ if and only if \textup{(CR$_m$)} holds: there is one $\rho$, computable in time polynomial in $n$ with $\rho(n)\to\infty$, such that every adversary that reads $m$ samples has advantage at most $n^{-\rho(n)}$ at rate $p_n$, for all large $n$.
\end{enumerate}
In particular, $\Pi$ meets Definition~\ref{def:X} for some such $L$ if \textup{(CR$_{\mathcal M}$)} holds for the class of all polynomials, as assumption~\ref{A-ii} asserts.
\end{proposition}

\begin{proof}
Item~(ii) follows from item~(i), from Lemma~\ref{lem:chain-rate} with $\mathcal M=\{m\}$, and from the two observations before \textup{(CL$_{\mathcal M}$)}. We prove~(i). Write a key as $(\mathbf{A},\mathbf{B})$, as in Construction~\ref{con:lpn}. Since $n=\lambda$ for large $\lambda$, we read functions of $\lambda$ as functions of $n$.

\emph{\textup{(CL$_m$)} gives~\ref{X2}.} Take $\max\{1,L\}$ as the chain length, with $L$ the function of \textup{(CL$_m$)}; it equals $L$ for large $n$. By Lemma~\ref{lem:lpn-key}, every adversary $\mathcal A$ against keys gives an adversary $D$ of size $|\mathcal A|+\poly(n)$ that reads $m$ samples, such that the key gap of $\mathcal A$ is at most $n\cdot\Adv_D(n,m,p_n)$. So $L$ times the key gap of $\mathcal A$ is at most $L(n)\cdot n\cdot\Adv_D(n,m,p_n)$, which is negligible.

\emph{\ref{X2} gives \textup{(CL$_m$)}.} Let $D$ be an adversary that reads $m$ samples, and let $\mathcal A_D(\mathbf{A},\mathbf{B})=D(\mathbf{A}^\top,\mathbf{b}_1)$, where $\mathbf{b}_1^\top$ is the first row of $\mathbf{B}$.
\begin{itemize}
\item Under an honest key, $\mathbf{A}$ is uniform and $\mathbf{b}_1^\top=\mathbf{s}_1^\top\mathbf{A}+\mathbf{e}_1^\top$. Here $\mathbf{s}_1^\top$ and $\mathbf{e}_1^\top$, the first rows of $\mathbf{S}$ and $\mathbf{E}$, are independent of $\mathbf{A}$ and of each other, $\mathbf{s}_1$ is uniform, and $\mathbf{e}_1$ has independent $\Ber_{p_n}$ entries. So $\mathcal A_D$ gives $D$ the LPN instance $(\mathbf{A}^\top,\mathbf{A}^\top\mathbf{s}_1+\mathbf{e}_1)$ with $m$ samples.
\item Under a trap key, $\mathbf{b}_1$ is uniform and independent of $\mathbf{A}$.
\end{itemize}
So the key gap of $\mathcal A_D$ equals $\Adv_D(n,m,p_n)$, and $\mathcal A_D$ has size $|D|$. If~\ref{X2} holds with $L$, then $L(n)\cdot\Adv_D(n,m,p_n)$ is negligible for every such $D$. Put $L'(0)=1$ and $L'(n)=\max\{1,\lfloor L(n)/n\rfloor\}$ for $n\ge1$. It is computable in time polynomial in $n$, super-polynomial and at most $2^n$. Once $L(n)\ge n$, which holds for large $n$, we have $L'(n)\cdot n\le L(n)$, so $L'(n)\cdot n\cdot\Adv_D(n,m,p_n)$ is negligible. So \textup{(CL$_m$)} holds with $L'$.
\end{proof}

Stating \textup{(CL$_m$)} with the LPN advantage rather than the key gap loses only a factor $n$ in the chain length. What separates \textup{(CR$_m$)} from assumption~\ref{A-ii} is the sample count, since the approach uses only $m$, and the monotonicity of $\rho$, which the next remark discusses.

\begin{remark}[The nondecreasing form]\label{rem:nondecreasing}\leanref{rem:nondecreasing}
Assumption~\ref{A-ii} asks that $\rho$ be nondecreasing, and the proof of Theorem~\ref{thm:A} does not use this. It uses $\rho$ only through three properties: computability in time polynomial in $n$, the cap~\eqref{eq:rho-cap}, and $\rho(n)\to\infty$, which Theorem~\ref{thm:lpn-x} uses to make $L$ super-polynomial and $L$ times the key gap negligible. The normalization~\eqref{eq:rho-cap}, which replaces $\rho$ by $\min\{\rho,\lfloor\log n\rfloor\}$, keeps the first and the third property. So the proof of Theorem~\ref{thm:A} goes through under \textup{(CR$_{\mathcal M}$)} for all polynomial sample counts, and even under \textup{(CR$_m$)} alone, since Theorem~\ref{thm:lpn-x} uses assumption~\ref{A-ii} only through Lemma~\ref{lem:lpn-key}, at $m$ samples. By Proposition~\ref{prop:converse}, \textup{(CR$_m$)} is exactly what this approach needs.

In the other direction, \textup{(CL$_m$)} does not give the nondecreasing form by an argument that uses only the bound. A computable function that tends to infinity need not lie above any computable, nondecreasing, unbounded function, even for large $n$; we prove this below. This says nothing about LPN itself, which may well have a nondecreasing rate.
\end{remark}

\begin{proof}[Proof of the last claim]
Enumerate binary machine descriptions by length and then lexicographically, treating invalid descriptions as machines that never halt. The first $n$ descriptions have $O(\log(n+1))$ bits each, and a universal simulator runs each for $n$ steps in time polynomial in $n$. Say that machine $e$ halts at time $t$ if, started on the empty tape, it halts after exactly $t$ steps.

\emph{The function.} Let $r(n)$ be the least $e<n$ such that machine $e$ halts at time $n$, and $r(n)=n$ if there is none. It is computable in time polynomial in $n$, by simulating machines $0,\dots,n-1$ for $n$ steps each. And $r(n)\to\infty$, since each machine halts at one time at most.

\emph{No nondecreasing function below it.} Suppose that $\rho$ is computable, nondecreasing and unbounded, with $\rho(n)\le r(n)$ for every $n\ge N_0$. Given $c$, let $n_c$ be the least $n\ge\max\{N_0,c+1\}$ with $\rho(n)\ge c+1$; it is computable from $c$, given the constant $N_0$. If a machine $e\le c$ halts at a time $t\ge\max\{N_0,c+1\}$, then $r(t)\le e\le c$, so $\rho(t)\le c$, so $t<n_c$ because $\rho$ is nondecreasing. So a machine $e\le c$ halts if and only if it halts within $\max\{N_0,c+1,n_c\}$ steps, and the halting problem would be decidable.

\emph{The link to the rate.} Let $r'(n)=\min\{r(n),\lfloor\log n\rfloor\}$ for $n\ge1$ and $r'(0)=0$, and take the pair of ensembles of the proof of Remark~\ref{rem:no-computable-rate} with $\varepsilon(n)=\min\{1,2n^{-r'(n)}\}$, so that the best advantage at index $n$ is $n^{-r'(n)}$ for all large $n$. This pair meets the analogue of \textup{(CL$_m$)} with $L(n)=n^{\lfloor r'(n)/2\rfloor}$, as in the proof of Lemma~\ref{lem:chain-rate}. Any $\rho$ with $n^{-r'(n)}\le n^{-\rho(n)}$ for all large $n$ has $\rho\le r'\le r$ for large $n$, so none is computable, nondecreasing and unbounded.
\end{proof}

\providecommand{\Obf}{\mathcal{O}}
\providecommand{\MGen}{\mathsf{MGen}}
\providecommand{\tMGen}{\mathsf{tMGen}}
\providecommand{\Ap}{\mathsf{Ap}}
\providecommand{\RKey}{\mathsf{RKey}}
\providecommand{\RStr}{\mathsf{RStr}}
\providecommand{\mk}{\mathit{mk}}
\providecommand{\Smp}{\mathsf{Smp}}
\providecommand{\tSmp}{\mathsf{tSmp}}

\section{Hidden lossy maps}\label{sec:fam-primitive}

Part~II keeps the common shape of Section~\ref{sec:ov-shape}: one obfuscated program over super-polynomially many levels, keys derived from pseudorandom functions of the level, and a hybrid argument from the top level down. What changes is what the gate program outputs. It encrypts nothing. A payload of level $i$ is a label together with a bit masked by a pseudorandom function of $i$ and the label, and the labels are computed by \emph{hidden lossy maps}, the primitive of this section. The hybrid needs four things from these maps (Section~\ref{sec:ov-II}): honest keys whose predicate accepts few labels, trap keys whose maps are injective, a small gap between the two kinds of key, and a short pseudorandom root for level~$0$.

Section~\ref{sec:fam-hlm} defines hidden lossy maps. Section~\ref{sec:fam-hlm-regimes} gives the two regimes of errors that the compiler accepts: a fine one, with hiding error $2^{-3e}$ for a scheme with $2^e-1$ levels, and a coarse one, with an inverse-polynomial hiding error against tests of super-polynomial size. Section~\ref{sec:fam-hlm-src} says where the maps come from. Theorem~\ref{thm:I} turns a hidden lossy map, a generator with exponential security (Definition~\ref{def:prgplus}) and an obfuscator with exponential security (Definition~\ref{def:iOplus}) into FHE, under a condition on the running time of the obfuscator, and it uses no LPN. Theorems~\ref{thm:F1} and~\ref{thm:F2} build the generator and, with the obfuscator, the map from each form of Table~\ref{tab:forms}.

\subsection{The definition}\label{sec:fam-hlm}

A hidden lossy map has two key generators. An honest key comes with a secret predicate that accepts at most $2^r$ labels, on every random tape. Except with small probability, a trap key gives distinct labels to all its inputs that receive a label. Tests that see only the key tell the two kinds apart with small advantage. Labels are computed on inputs of $K+1$ bits, of which exactly half are \emph{ordinary}; the others are \emph{blank} and have no label. The primitive also contains a short pseudorandom string, the \emph{root}, which the scheme uses for its fresh ciphertexts.

\paragraph{Two kinds of bounds on tests.} Tests are classical circuits (Section~\ref{sec:prf}), and the size of a test is its number of gates. A test may use advice, which costs no gates, and random bits, which do not help it (Section~\ref{sec:conventions}). Let $R_0$ and $R_1$ be random strings that depend on $\lambda$, and let $\gamma(\lambda)\ge0$.
\begin{itemize}
\item \emph{Every polynomial-size test distinguishes $R_0$ from $R_1$ with advantage at most $\gamma$} if for every polynomial $t$ there is a threshold $\lambda_t$ such that, for all $\lambda\ge\lambda_t$, every test of size at most $t(\lambda)$ has advantage at most $\gamma(\lambda)$. Equivalently, every adversary (Section~\ref{sec:conventions}) has advantage at most $\gamma(\lambda)$ for all large $\lambda$. Indeed, an adversary has size at most some polynomial $t$. Conversely, if the bound failed for some $t$ at infinitely many $\lambda$, the circuits that violate it there, together with a circuit with no gates at the other $\lambda$, would form an adversary that violates it.
\item For a function $Y(\lambda)$, \emph{every test of size at most $2^Y$ distinguishes $R_0$ from $R_1$ with advantage at most $\gamma$} if there is one threshold $\lambda_0$ such that, for all $\lambda\ge\lambda_0$, every test of size at most $2^{Y(\lambda)}$ has advantage at most $\gamma(\lambda)$.
\end{itemize}

\begin{definition}[Hidden lossy map]\label{def:hlm}\leanref{def:hlm}
Let $K,\ell,r,\ell_0,m_0$ be positive integer functions of $\lambda$, at most polynomial in $\lambda$ and computable in time polynomial in $\lambda$, with $r\le K/16$. A \emph{hidden lossy map} $\Pi$ consists of five uniform probabilistic polynomial-time algorithms.
\begin{itemize}
\item $\MGen(1^\lambda)$ outputs a \emph{map key} $\mk$, which we call \emph{honest}, and a \emph{predicate} $V$, a circuit on $\ell$ bits.
\item $\tMGen(1^\lambda)$ outputs a \emph{trap} map key $\mk$.
\item $\Ap(\mk,x)$ is deterministic. On $x\in\{0,1\}^{K+1}$ it outputs either $\bot$ (\emph{blank}) or a \emph{label} in $\{0,1\}^\ell$.
\item $\RKey(1^\lambda)$ outputs a public \emph{root key} $\mathbf{A}$. $\RStr(\mathbf{A},\omega)$ is deterministic and maps $\omega\in\{0,1\}^{m_0}$ to a \emph{root string} in $\{0,1\}^{\ell_0-1}$.
\end{itemize}
A map key $\mk$ is \emph{well formed} if exactly $2^K$ inputs $x$ have $\Ap(\mk,x)\ne\bot$. These are its \emph{ordinary} inputs. Let $\zeta,\eta,\eta_H,\delta_0$ be functions of $\lambda$. Let $\mathcal T$ be either the class of polynomial-size tests or, for a function $Y(\lambda)$, the class of tests of size at most $2^Y$. Then $\Pi$ has \emph{errors $(\zeta,\eta,\eta_H,\delta_0)$ with hiding against $\mathcal T$} if the following hold. The numerical conditions hold for all large $\lambda$, and the comparisons of tests are meant in the sense of the two kinds of bounds above.
\begin{enumerate}[label=(H\arabic*)]
\item\label{H1} \emph{Lossiness on every tape.} For every sequence of coins of $\MGen$, the predicate accepts at most $2^r$ strings: $|\{y\in\{0,1\}^\ell:V(y)=1\}|\le2^r$.
\item\label{H2} \emph{Form.} A key from $\MGen(1^\lambda)$ is not well formed with probability at most $\zeta$. A key from $\tMGen(1^\lambda)$ is not well formed, or is well formed with $\Ap(\mk,\cdot)$ not injective on its ordinary inputs, with probability at most $\zeta$.
\item\label{H3} \emph{Acceptance on average.} Draw $(\mk,V)\leftarrow\MGen(1^\lambda)$ and, if $\mk$ is well formed, a uniform ordinary input $x$ of $\mk$. The probability that $\mk$ is well formed and $V(\Ap(\mk,x))=0$ is at most $\eta$.
\item\label{H4} \emph{Hiding.} Every test in $\mathcal T$ distinguishes $\mk$ from $\MGen(1^\lambda)$, with $V$ discarded, from $\mk$ from $\tMGen(1^\lambda)$ with advantage at most $\eta_H$. The test receives the key alone.
\item\label{H5} \emph{Short root.} $\ell_0\le r$ and $2^{m_0-\ell_0+1}\le\delta_0$. Moreover, for $\mathbf{A}\leftarrow\RKey(1^\lambda)$, every polynomial-size test distinguishes $(\mathbf{A},\RStr(\mathbf{A},\U_{m_0}))$ from $(\mathbf{A},\U_{\ell_0-1})$ with advantage at most $\delta_0$, where the uniform strings are independent of $\mathbf{A}$. This comparison is against polynomial-size tests also when $\mathcal T$ is a class of tests of size at most $2^Y$.
\end{enumerate}
\end{definition}

\paragraph{What the conditions say.} Condition~\ref{H1} bounds the set of labels that the predicate accepts, on every tape. It does not bound the image of $\Ap(\mk,\cdot)$: an honest map may have many more than $2^r$ labels, provided that the predicate accepts at most $2^r$ of them and~\ref{H3} holds. Condition~\ref{H3} asks that the accepted labels carry almost all the mass. By~\ref{H2} and~\ref{H3}, the probability that the honest key is well formed and that the label of a uniform ordinary input is accepted is
\[
 1-\Pr[\mk\text{ not well formed}]-\Pr[\mk\text{ well formed and }V(\Ap(\mk,x))=0]\ \ge\ 1-\zeta-\eta .
\]
Condition~\ref{H2} allows a small probability of malformed keys, and~\ref{H3} counts only the rejections on well-formed keys, since~\ref{H2} already counts the malformed ones. In~\ref{H4} the test receives the key alone: no predicate, no coins of $\MGen$ or $\tMGen$, and no preimage. In~\ref{H5}, the bound $2^{m_0-\ell_0+1}\le\delta_0$ says that for every root key $\mathbf{A}$ the image of $\RStr(\mathbf{A},\cdot)$, which has at most $2^{m_0}$ elements, contains a uniform string of $\ell_0-1$ bits with probability at most $\delta_0$.

Here is what each condition does in the proof of Theorem~\ref{thm:I}. Roughly, an input of the gate program of level $i$ is \emph{valid} if the predicates of level $i-1$ accept its labels; Construction~\ref{con:fam-fhe} gives the exact test.
\begin{itemize}
\item \ref{H1} makes the maps lossy where the proof needs it. The proof fixes the tape of level $i-1$, and on that tape its predicates accept few labels. So the valid inputs of level $i$ form a small set that does not depend on the maps of level $i$ (Lemma~\ref{lem:fam-valid}).
\item \ref{H2} and~\ref{H3} give correctness. The gate program looks for an ordinary input among a few trials, and the predicate of the next level must accept the label found (Lemma~\ref{lem:fam-correct}). \ref{H2} also gives the injectivity of the trap keys that the proof uses (Lemma~\ref{lem:fam-M}).
\item \ref{H4} is used where the proof switches the keys of one level between the two generators (Lemma~\ref{lem:fam-expand}).
\item \ref{H5} gives level~$0$. Encryption puts a root string where a label would be, and the proof replaces it by a uniform string (Lemma~\ref{lem:fam-root}). The bound $\ell_0\le r$ keeps the valid inputs of level~$1$, which the format of the root determines, as few as at the other levels (Lemma~\ref{lem:fam-valid}).
\end{itemize}

The threshold $\lambda_t$ in a bound for polynomial-size tests depends on $t$, and in~\ref{H5} it must. If one threshold served all polynomials, \ref{H5} could hold only with $\delta_0\ge1/2$ for all large $\lambda$. Indeed, at each $\lambda$ some circuit accepts exactly the pairs $(\mathbf{A},z)$ with $z$ in the image of $\RStr(\mathbf{A},\cdot)$. It accepts $(\mathbf{A},\RStr(\mathbf{A},\U_{m_0}))$ always and $(\mathbf{A},\U_{\ell_0-1})$ with probability at most $\delta_0$, and some polynomial bounds its size at that $\lambda$.

A hidden lossy map resembles a family of lossy trapdoor functions~\cite{PW08}: honest keys are lossy and trap keys are injective. The roles are reversed, since the scheme uses the lossy keys and only the proof uses the injective ones. It differs in three further ways. It has no inversion trapdoor. Its lossiness is certified by the secret predicate, which accepts few labels, and not by a small image. And its hiding is stated for the key alone, which in our instances is an obfuscated circuit (Remark~\ref{rem:hlm-instance}).

\subsection{The fine and coarse regimes}\label{sec:fam-hlm-regimes}

Theorem~\ref{thm:I} accepts a hidden lossy map in either of two regimes, which are two settings of the errors. In the fine regime the scheme has one map per level and $2^e-1$ levels, and the hiding error is small enough to be added up over all the levels.

\begin{definition}[Fine regime]\label{def:hlm-fine}\leanref{def:hlm-fine}
Let $e(\lambda)$ be a positive integer function, computable in time polynomial in $\lambda$, with $e/\log\lambda\to\infty$ and $e\le K/4$. Then $\Pi$ is \emph{$e$-hidden} if it has errors $(\zeta,\eta,\eta_H,\delta_0)$ with hiding against polynomial-size tests, where $\zeta\le2^{-3e}$ and $\eta_H\le2^{-3e}$ for all large $\lambda$, and $\eta$ and $\delta_0$ are negligible.
\end{definition}

The length $e$ is the \emph{index length} of the scheme of Theorem~\ref{thm:I}(a), which has $2^e-1$ levels. Since $e/\log\lambda\to\infty$, this number exceeds every polynomial in $\lambda$ for large $\lambda$, so key generation needs no bound on the depth. The hiding error stays negligible after multiplication by the number of levels: $(2^e-1)2^{-3e}<2^{-2e}$. The proof of Theorem~\ref{thm:I} uses $e\le K/4$ and $r\le K/16$ to bound the probability of a collision of labels, added up over the levels.

In the coarse regime one key hides only up to an inverse-polynomial error, but against tests of super-polynomial size. Theorem~\ref{thm:I}(b) then uses many maps per level (Section~\ref{sec:fam-thm-i-coarse}).

\begin{definition}[Coarse regime]\label{def:hlm-coarse}\leanref{def:hlm-coarse}
Let $h=\lceil\log(\lambda+2)\rceil$, and let $Y(\lambda)$ be nondecreasing and computable in time polynomial in $\lambda$, with $Y/h\to\infty$. Then $\Pi$ is \emph{$Y$-weakly hidden} if $\ell\le K+3$, $K\ge h$, and $\Pi$ has errors $(\zeta,\eta,\eta_H,\delta_0)$ with hiding against tests of size at most $2^Y$, where $\zeta\le2^{-Y}$, $\eta\le2^{1-h}$ and $\eta_H\le2^{-3h}$ for all large $\lambda$, and $\delta_0$ is negligible.
\end{definition}

The cap $2^Y$ applies to~\ref{H4} alone. In both regimes the comparison in~\ref{H5} is against polynomial-size tests. The cap bounds the size of a test, and nothing needs to compute $2^Y$.

\begin{remark}[One primitive, two regimes]\label{rem:one-p}\leanref{rem:one-p}
Definitions~\ref{def:hlm-fine} and~\ref{def:hlm-coarse} are two settings of the errors of one primitive, with the same algorithms and the same conditions~\ref{H1}--\ref{H5}. Their main difference is in~\ref{H4}. The fine regime asks for hiding error $2^{-3e}$ against polynomial-size tests, which is negligible since $e/\log\lambda\to\infty$. The coarse regime asks only for $2^{-3h}$, which lies between $1/(8(\lambda+2)^3)$ and $1/(\lambda+2)^3$, but against tests of size $2^Y$. Since $Y/h\to\infty$, this size exceeds every polynomial in $\lambda$ for large $\lambda$. Neither requirement implies the other by making the tests smaller or the allowed error larger. We claim no separation between the two regimes.

Theorem~\ref{thm:I} uses the two regimes differently. In the fine regime the scheme has one map per level, and the hiding error, added up over the $2^e-1$ levels, is below $2^{-2e}$. In the coarse regime the index length is $e=hq$ for a function $q\to\infty$ (Lemma~\ref{lem:fam-q}). The hiding error $2^{-3h}$ of one map, added up over $2^{hq}-1$ levels, is at least $1/2$ once $q\ge3$. So Theorem~\ref{thm:I}(b) uses $k=64q$ maps per level, and it never compares the law of $k$ honest keys with the law of $k$ trap keys. Lemma~\ref{lem:fam-expand} writes the law of the tuple of honest keys as a sum of signed products, using the trap law plus the honest-minus-trap law in each coordinate. It applies this expansion to the difference of the two tests. The products with many trap factors are bounded by Lemma~\ref{lem:fam-M}. The products with more than $k/2$ difference factors are bounded by Lemma~\ref{lem:fam-S}, which applies~\ref{H4} to tests of size up to $2^Y$. In particular, Theorem~\ref{thm:F2} needs no amplification from the coarse to the fine regime.
\end{remark}

\subsection{Where the maps come from}\label{sec:fam-hlm-src}

The three remarks of this subsection describe how Part~II obtains hidden lossy maps, and each says where its claims are proved.

\begin{remark}[Where LPN enters]\label{rem:where-lpn}\leanref{rem:where-lpn}
Theorem~\ref{thm:I} uses $\Pi$ only through its five algorithms and conditions~\ref{H1}--\ref{H5}, and it uses no LPN distribution. Theorems~\ref{thm:F1} and~\ref{thm:F2} obtain the generator and the map from a form $X$ of Table~\ref{tab:forms}. They use $X$ in three ways.
\begin{enumerate}[label=(\roman*)]
\item $X$ gives the generator of Definition~\ref{def:prgplus} (Lemmas~\ref{lem:f1-prg} and~\ref{lem:f2-prg}), which builds the punctured trees of Construction~\ref{con:fam-fhe} (Lemma~\ref{lem:trees}).
\item $X$ gives the root and~\ref{H5} (Lemmas~\ref{lem:f1-root} and~\ref{lem:f2-root}). The root key is a uniform $8n_X\times n_X$ matrix $\mathbf{A}$ over $\F$, and $\RStr(\mathbf{A},\omega)$ consists of the $8n_X$ noisy parities $\mathbf{A}\mathbf{s}+\mathbf{e}$, with the secret $\mathbf{s}$ and the noise $\mathbf{e}$ computed from the tape $\omega$ of $5n_X$ bits. So $\ell_0=8n_X+1$ and $m_0=5n_X$. Here $n_X$ is the LPN dimension $n$ of the construction, except in the form of row~4, which uses a separate dimension $n_R$. The comparison of~\ref{H5} keeps the matrix $\mathbf{A}$ public.
\item Together with an obfuscator, $X$ gives the hiding~\ref{H4}. The map keys are obfuscated circuits, and honest and trap circuits differ in how many ordinary inputs share each label. Appendix~\ref{app:hlm} changes these multiplicities step by step (Lemma~\ref{lem:hlm-box} and its instances). Its decision steps compare LPN samples with uniform strings (Lemma~\ref{lem:hlm-unsorted}, and Lemma~\ref{lem:hlm-2e-unsorted} for the form of row~7); the other steps use the obfuscator, keyed permutations, whose generator also comes from $X$ (Lemma~\ref{lem:hlm-doubling}), and statistical estimates. For the forms at noise rate $n^{-\delta}$, Theorems~\ref{thm:F1} and~\ref{thm:F2} use the comparison for the map key alone. For the two constant-noise forms it is proved in the host form of Remark~\ref{rem:hlm-relative}, and the key alone is a special case.
\end{enumerate}
The obfuscator is a separate hypothesis of Theorems~\ref{thm:F1} and~\ref{thm:F2}: an obfuscator as in Definition~\ref{def:iOplus} with $c_O=1$, with the time bound and the encoding of keys that their constructions fix. Section~\ref{sec:fam-corollary} obtains it from the same form $X$ through \Hyp{hyp:O1} or \Hyp{hyp:O2}, under the conventions of Remark~\ref{rem:iOplus-sources}.

The root is part of the primitive, and is not taken from the generator, because it must be short. The root string has $\ell_0-1<r$ bits, and it must be pseudorandom against every polynomial-size test, with a negligible error. A generator of Definition~\ref{def:prgplus} with seeds of length $u$ is guaranteed error $2^{-u^{c_G}}$ against tests of size at most $2^{u^{c_G}}$. This guarantee covers tests of size $\lambda^a$ only when $u^{c_G}\ge a\log\lambda$. It covers every polynomial with a negligible error only when $u^{c_G}/\log\lambda\to\infty$. Nothing relates such a seed length to $r$. So Definition~\ref{def:hlm} asks for the root separately, and each form gives it at the dimension $n_X$, with $\ell_0=8n_X+1\le r$.
\end{remark}

\begin{remark}[The maps of Sections~\ref{sec:fam-f1} and~\ref{sec:fam-f2}]\label{rem:hlm-instance}\leanref{rem:hlm-instance}
Our hidden lossy maps, Constructions~\ref{con:f1-map} and~\ref{con:f2-map}, all have one shape. Fix an obfuscator $\Obf$ as in Definition~\ref{def:iOplus} with $c_O=1$, and the padding $v$ of the construction.
\begin{itemize}
\item $\MGen$ draws a uniform tape and computes two clear circuits from it: the \emph{honest map} $P$ on $K+1$ bits, which outputs a flag and a label of $\ell$ bits, and its predicate $V$ on $\ell$ bits. It outputs $V$ and, as map key, a fixed-length encoding of $\Obf(1^v,\widehat P)$, with fresh coins for the obfuscator. Here $\widehat P$ is the \emph{typed padding} of $P$: with $w=\lfloor v/3\rfloor$, it has exactly $w$ inputs, $w$ outputs and $v-2w$ gates, so its total size is $v$, and it computes $P$ on its first $K+1$ inputs and outputs $0$ on its extra outputs. It is defined for every circuit of total size at most $w$.
\item $\tMGen$ does the same with the \emph{trap map}, whose ordinary inputs all have distinct labels, and outputs the key alone.
\item $\Ap(\mk,x)$ runs the obfuscated circuit on $x$, completed with zeros to $w$ bits, and reads a flag and a label from its first $\ell+1$ outputs. It returns $\bot$ if the flag is $0$, and the label otherwise.
\item $\RKey$ and $\RStr$ are the root of Remark~\ref{rem:where-lpn}(ii).
\end{itemize}
On every tape, each clear map has exactly $2^K$ ordinary inputs, and the trap map is injective on them. On every tape, the predicate accepts at most $2^r$ labels, and the ordinary inputs whose labels it accepts are all but a fraction at most $2^{-e}$ of them, or $2^{-h}$ in the form of row~4. So~\ref{H1} holds, since $V$ is the clear predicate. Since $\widehat P$ has total size $v$, the correctness of $\Obf$ over its coins (Definition~\ref{def:iOplus}) and these counts give~\ref{H2} with $\zeta=2^{-v}$, and~\ref{H3} with $\eta=2^{-e}+2^{-v}$, or $2^{-h}+2^{-v}$ in the form of row~4. The lengths are $K+1$ for the input, $\ell=K+3$ for the label, $r=K/16$, $\ell_0=8n_X+1$ and $m_0=5n_X$. The forms of rows~1, 2, 3, 6 and~7 give $e$-hidden maps, with hiding error $2^{-3e}$ against polynomial-size tests. The form of row~4 gives a $Y_\star$-weakly hidden map, with hiding error $2^{-3h}$ against tests of size at most $2^{Y_\star}$ (Propositions~\ref{prop:f1-h14} and~\ref{prop:f2-h14}, Theorems~\ref{thm:F1} and~\ref{thm:F2}, and for row~4 Lemma~\ref{lem:hlm-2a}). The two variants of row~5 imply the form of row~2 at its third schedule (Lemmas~\ref{lem:f2-gp} and~\ref{lem:f2-ctp}), and they use its map. For the two constant-noise forms, rows~3 and~7, the comparison is proved for an obfuscated host (Remark~\ref{rem:hlm-relative}), and the key is the case of the host that makes one call (Lemmas~\ref{lem:f1-host} and~\ref{lem:f2-host}).
\end{remark}

\begin{remark}[The host form of hiding]\label{rem:hlm-relative}\leanref{rem:hlm-relative}
At constant noise the comparison of Appendix~\ref{app:hlm} is proved in a stronger form, which Remark~\ref{rem:I-host} uses. We state it here. Suppose that the map keys are obfuscations, at a padding $v$, of the typed paddings of clear circuits, as in Remark~\ref{rem:hlm-instance}, and let $w=\lfloor v/3\rfloor$. A clear sampler $\Smp$ draws a uniform tape and outputs an honest map $P$ and its predicate $V$; a clear sampler $\tSmp$ draws a uniform tape and outputs a trap map $P$. Each such $P$ has $K+1$ inputs and $\ell+1$ outputs, a flag and a label. Let $C$ bound the total sizes of the clear maps of both kinds and of every intermediate circuit that the proof of hiding puts in place of the map.

A \emph{host} $\mathcal C[\cdot]$ is a circuit, possibly with many outputs, some of whose gates are calls to a map. We write $\mathcal C[P]$ for the circuit obtained by inserting a copy of $P$ at each call. The host is \emph{admissible at $(v,C)$} if the following hold.
\begin{enumerate}[label=(\alph*)]
\item It is deterministic, and it uses the map only by forward evaluations of one map. All calls go to the same map, and the argument of a later call may be computed from earlier answers.
\item Its other gates, its hardwired values, and any side data given to the test are chosen independently of the sampler's tape. In particular the host receives no predicate, tape or description of the map, and no other data that depend on the tape.
\item Inserting at every call any circuit of total size at most $C$, with $K+1$ inputs and $\ell+1$ outputs, gives a circuit of total size at most $w$, so that it has a typed padding at $v$.
\end{enumerate}
The \emph{host form} of~\ref{H4} at padding $v$, with error $\eta_H$, asks the following. For every polynomial $t$ there is $\lambda_t$ such that, for all $\lambda\ge\lambda_t$, every host admissible at $(v,C)$, all side data $z$ chosen independently of the tape, and every test of size at most $t(\lambda)$, the test distinguishes $(z,\Obf(1^v,\widehat{\mathcal C[P]}))$ for $P$ from $\Smp$ from the same pair for $P$ from $\tSmp$ with advantage at most $\eta_H$. Each of the two experiments draws a fresh uniform tape for its sampler and fresh coins for the obfuscator, and it encodes the obfuscation as for the map keys. For random hosts and side data that are independent of the tape, the same bound follows by averaging.

The host form contains~\ref{H4} for the key alone when $C\le w$. The \emph{trivial host} $\mathcal C_0$ makes one call on its own inputs and outputs the answer. It has no other gate and no side data, so (a) and (b) hold. The circuit $\mathcal C_0[P]$ is $P$ itself, so (c) holds when $C\le w$, and its typed padding is $\widehat P$. The two laws of the host form at $\mathcal C_0$ are then exactly the two laws of the map key in~\ref{H4}. (This step uses that $\mathcal C_0[P]$ and $P$ are the same circuit. It does not use the security of the obfuscator, which would be needed if they only computed the same function.) Lemmas~\ref{lem:f1-host} and~\ref{lem:f2-host} use this.

Appendix~\ref{app:hlm} proves the host form for the two constant-noise forms, rows~3 and~7 of Table~\ref{tab:forms}, at the padding $v$ of their constructions (Lemmas~\ref{lem:hlm-1c} and~\ref{lem:hlm-2e}). The form of row~3 uses it only through the trivial host, to obtain~\ref{H4} for its key (Lemma~\ref{lem:f1-host}). The form of row~7 also uses it for a whole gate program (Lemma~\ref{lem:f2-hostform}). Remark~\ref{rem:I-host} keeps the clear map inside the gate program of Construction~\ref{con:fam-fhe}, with the outer padding $v_{\rm out}=v$, and gives the obfuscator the typed padding of the gate program at $v$, encoded as the map keys are. In its proof, the map of the changed level is drawn with a fresh tape only after the tree block that would generate this tape has been replaced by uniform bits, so the rest of the gate is independent of the tape, as (b) asks. The proof of Remark~\ref{rem:I-host} shows that the gate programs of its proof are admissible at this padding (Lemma~\ref{lem:fam-host-size} and Remark~\ref{rem:fam-host-security}(iii)), given $v\ge V_H$, which Lemma~\ref{lem:f2-hostI}(4) checks for row~7. We assume the host form at no other padding and for no wider class of hosts.

In this form no obfuscator is inserted inside the gate program. The clear maps of Construction~\ref{con:f2-map} call no obfuscator, so no obfuscator runs inside an obfuscated program, in the scheme or in the proof. (Conditions~\ref{H1}--\ref{H5} say nothing about how a map is implemented, and this statement concerns these clear maps.) This matters at constant noise, where the obfuscator of \Hyp{hyp:O2} takes quasi-polynomial time. With the time bound of Remark~\ref{rem:iOplus-sources} and the sizes of Construction~\ref{con:f2-map}, condition~(T) of the default form of Theorem~\ref{thm:I}, which runs the obfuscated map inside the obfuscated gate, holds for the power variant of row~7 exactly when $\alpha>B_O^2/(B_O^2+1)$. The host form covers the whole range $B_O/(B_O+1)<\alpha<1$ of Table~\ref{tab:forms} (Remark~\ref{rem:f2-time}).
\end{remark}

\providecommand{\Root}{\mathsf{Root}}
\providecommand{\Gate}{\mathsf{Gate}}
\providecommand{\Smp}{\mathsf{Smp}}
\providecommand{\tSmp}{\mathsf{tSmp}}
\providecommand{\elab}{\ell_{\mathrm{lab}}}
\providecommand{\epsout}{\varepsilon_{\mathrm{out}}}
\providecommand{\zetaout}{\zeta_{\mathrm{out}}}
\providecommand{\etacol}{\eta_{\mathrm{col}}}
\providecommand{\etaH}{\eta_H}
\providecommand{\Ser}{\mathsf{Ser}}

\section{The compiler}\label{sec:fam-thm-i}

This section proves Theorem~\ref{thm:I}: an obfuscator with exponential security, a generator with exponential security and a hidden lossy map give fully homomorphic encryption. The scheme keeps the common shape of Section~\ref{sec:ov-shape}. Its evaluation key is one obfuscated gate program, which takes a level number as input, and the keys of each level are values of pseudorandom functions at the level. Four things differ from Part~I.
\begin{itemize}
\item The gate program encrypts nothing. A payload of level $i\ge1$ is a label $y$ with a masked bit $\tau=\mu\oplus B(i,y)$, where $B$ is a function of Construction~\ref{con:ggm} whose key is in the gate program and in the secret key.
\item The labels of level $i$ are computed by hidden lossy maps. The gate program generates their keys inside, at every evaluation, with coins taken from a pseudorandom value $J(i)$.
\item Encryption uses a second, public, obfuscated program, the root program. It puts a pseudorandom root string, given by~\ref{H5}, where a label would be.
\item $\Eval$ first layers the circuit with projection gates, so that every gate of level $i$ reads two payloads of level $i-1$.
\end{itemize}
Section~\ref{sec:fam-thm-i-statement} states the theorem, and Section~\ref{sec:fam-thm-i-con} gives the construction. Section~\ref{sec:fam-thm-i-size} bounds the sizes of all the programs that the scheme and its proof obfuscate, and the lengths and running times of the scheme. Section~\ref{sec:fam-thm-i-maps} proves two lemmas on the maps of one level, and Section~\ref{sec:fam-thm-i-correct} proves correctness. Section~\ref{sec:fam-thm-i-host} states and proves a variant in which the gate program evaluates clear maps. Security is proved in Section~\ref{sec:fam-security}, and Section~\ref{sec:fam-thm-i-coarse} treats the coarse regime.

\subsection{The theorem}\label{sec:fam-thm-i-statement}

We write $h=\lceil\log(\lambda+2)\rceil$, as everywhere in the paper. Theorem~\ref{thm:I} counts the size of the algorithms of the map $\Pi$, and its condition on the obfuscator's running time involves this size.

\paragraph{The circuits of the map.} For each $\lambda$ fix circuits that compute $\MGen(1^\lambda)$, $\tMGen(1^\lambda)$ and $\RKey(1^\lambda)$, with their coins as inputs, and $\Ap$ and $\RStr$ at $\lambda$. We ask that they be constructed from $1^\lambda$ in time polynomial in $\lambda$. The circuit for $\MGen$ outputs the predicate $V$ in a fixed format: a list of $t_V$ gates, each given by the indices of its two operand wires and a four-bit truth table, followed by the index of the output wire. The wires are the $\ell$ inputs, the two constants and the gates, so an index has $d_V=\lceil\log(\ell+t_V+2)\rceil$ bits, and $t_V$ depends on $\lambda$ alone. Let $S_*$ be the largest of the total sizes of these five circuits and of $K,\ell,r,\ell_0,m_0$. Since total size counts inputs and outputs (Section~\ref{sec:conventions}), $S_*$ also bounds the lengths of the coins, the map keys, the predicates and the root key. Let $S_\Pi\ge S_*$ be a bound computable in time polynomial in $\lambda$, and put
\[
 \Sigma=h+e+k+S_\Pi ,
\]
where $e$ is the index length and $k$ the number of maps per level, as in the theorem.

\begin{theorem}[The compiler]\label{thm:I}\leanref{thm:I}
Assume the following.
\begin{enumerate}[label=(\roman*)]
\item\label{I-i} An obfuscator $\Obf$ with exponential security, with constant $c_O$ and time bound $T_O$ (Definition~\ref{def:iOplus}).
\item\label{I-ii} A generator $G$ with exponential security, with constant $c_G$ (Definition~\ref{def:prgplus}).
\item\label{I-iii} A hidden lossy map $\Pi$ (Definition~\ref{def:hlm}) that is either
 \begin{enumerate}[label=(\alph*)]
 \item\label{I-a} $e$-hidden (Definition~\ref{def:hlm-fine}), and then we put $k=1$; or
 \item\label{I-b} $Y$-weakly hidden (Definition~\ref{def:hlm-coarse}), and then we put $k=64q$ and $e=hq$ for a function $q$ as in Lemma~\ref{lem:fam-q}.
 \end{enumerate}
\end{enumerate}
There is a constant $C_I$, which depends only on $c_O$, $c_G$ and $G$, such that the following holds. If there is a constant $a$ with
\[
 T_O(\Sigma^{C_I})\le\lambda^a\qquad\text{for all large }\lambda,\tag{T}
\]
then Construction~\ref{con:fam-fhe}, with the padding $v_{\rm out}=V$ of~\eqref{eq:fam-pad}, is a fully homomorphic encryption scheme (Definition~\ref{def:fhe}), and its proof of security uses no circular-security assumption. All its ciphertexts have $e+\ell_p$ bits, with $\ell_p$ as in~\eqref{eq:fam-params}. The same holds, whether or not (T) holds, for every padding $v_{\rm out}$ that is computable in time polynomial in $\lambda$ and satisfies $(\mathrm{V1}^*)$, (V2) and $T_O(v_{\rm out})\le\lambda^{O(1)}$.
\end{theorem}

The constant is $C_I=9a_Gp$, with $a_G$ and $p$ as in~\eqref{eq:fam-pad}. The theorem uses $\Pi$ only through its five algorithms and conditions~\ref{H1}--\ref{H5}, and it does not mention LPN (Remark~\ref{rem:where-lpn}). Condition (V2) follows from $(\mathrm{V1}^*)$ (Lemma~\ref{lem:fam-params}); we keep it in the statement because the proof uses it in this form.

\begin{remark}[Condition (T)]\label{rem:T-cond}\leanref{rem:T-cond}
Condition (T) asks that the obfuscator run in polynomial time on programs of total size $\Sigma^{C_I}$. It depends on the bound $S_\Pi$, not only on $\Pi$.
\begin{itemize}
\item If $T_O$ is bounded by a polynomial, (T) holds whenever $S_\Pi$ is bounded by a polynomial in $\lambda$. The choice $S_\Pi=S_*$ is always possible: the five circuits are constructed in time polynomial in $\lambda$, so $S_*$ is at most polynomial in $\lambda$, and it is computed by constructing them.
\item A larger bound can break (T). For instance $S_\Pi=S_*+2^\lambda$ is computable in time polynomial in $\lambda$, in binary, but then $\Sigma\ge2^\lambda$, and (T) fails for every $T_O$ with $T_O(w)\ge w$.
\item Let $Q(w)=2^{B_O\lceil\log(w+2)\rceil^{B_O}}$ for a fixed integer $B_O\ge2$, the form of the time bound of the obfuscator of \Hyp{hyp:O2} (Remark~\ref{rem:iOplus-sources}). For $T_O=Q$, (T) holds if and only if $(\log\Sigma)^{B_O}=O(h)$. Indeed $\Sigma\ge4$, so $C_I\log\Sigma\le\lceil\log(\Sigma^{C_I}+2)\rceil\le C_I\log\Sigma+2$, and $\log Q(\Sigma^{C_I})$ is within constant factors of $(\log\Sigma)^{B_O}$. For every $T_O\le Q$ the same criterion is sufficient.
\end{itemize}
The proof of Theorem~\ref{thm:B} shows that (T), or the premise of the host form (Remark~\ref{rem:I-host}), holds at the parameters of each form of Table~\ref{tab:forms} (Section~\ref{sec:fam-corollary}).
\end{remark}

\subsection{The construction}\label{sec:fam-thm-i-con}

\paragraph{Conventions.} Circuits, their size and their total size are as in Section~\ref{sec:conventions}. Data fixed in a program, such as keys, punctured keys, parameters and the hardwired values of the proof, are read from the constant wires and cost no gates. Strings are concatenated, and integers are written in binary with the most significant bit first. A level is an $e$-bit string read as an integer in $\{0,\dots,L\}$, and a word $w\in\{0,1\}^c$ is read as the integer $\mathrm{int}(w)\in\{0,\dots,2^c-1\}$. Every program that the scheme or its proof obfuscates is padded with gates that no output reads, to total size exactly $v_{\rm out}$. A gate program, and every program that the proof derives from it, has $e+c$ inputs and $\ell_p$ outputs; a root program, and every program derived from it, has $m_0+1$ inputs and $\ell_p$ outputs. In particular the root program with $F_0$ punctured at one address, which the proof compares with $\Root$ (Definition~\ref{def:fam-programs}), reads the same $m_0+1$ input bits and writes the same $\ell_p$ output bits as $\Root$. So any two programs of the same kind have the same total size and the same numbers of inputs and outputs, as the security clause of Definition~\ref{def:iOplus} asks.

\paragraph{Parameters.} Let $K,\ell,r,\ell_0,m_0$ be the lengths of $\Pi$, and $C_{\rm in}$ the number of coins of $\MGen(1^\lambda)$. With $k$ and $e$ as in Theorem~\ref{thm:I}, put
\begin{equation}\label{eq:fam-params}
\begin{aligned}
 L&=2^e-1,\qquad \elab=\max(k\ell,\ell_0-1),\qquad \ell_p=\elab+1,\qquad c=4+2\ell_p,\qquad U_c=2^c,\\
 s&=8K,\qquad d_H=s(K+1)(c+1),\qquad b_{\rm acc}=k+kr+\ell\lfloor k/32\rfloor,\qquad A_c=2^{2b_{\rm acc}+6},\\
 W&=k(C_{\rm in}+d_H)+e+c+\elab+h .
\end{aligned}
\end{equation}
The scheme has $L$ levels. A payload has $\ell_p$ bits, a label $\elab$ bits, and a word, the input of the gate program at a level, has $c$ bits: a truth table and two payloads. At each level the gate program makes $s$ trials per map, and $d_H$ is the length of the matrix that turns a word into trials. A level has at most $A_c$ valid words (Lemma~\ref{lem:fam-valid}). The number $W$ bounds every address length and every value length of the trees below.

\paragraph{Padding.} Let $a_G=\lceil4/c_G\rceil$ and $b_O=\lceil4/c_O\rceil$. Fix an integer $g\ge2$ such that, for every $u\ge2$, the generator on $u$ bits is computed by a circuit with at most $u^g$ gates; it exists because $G$ runs in polynomial time. Put
\begin{equation}\label{eq:fam-pad}
 u=W^{a_G},\qquad M=\max\{u,S_*\},\qquad p=\max\{g+12,b_O\},\qquad V=M^p,\qquad C_I=9a_Gp .
\end{equation}
The trees below use seeds of $u$ bits. The padding $v_{\rm out}$ is an integer, computable in time polynomial in $\lambda$, with
\begin{itemize}
\item[$(\mathrm{V1}^*)$] $v_{\rm out}\ge V$;
\item[(V2)] $v_{\rm out}^{c_O}\ge W^4$.
\end{itemize}
By default $v_{\rm out}=V$, the least integer that meets both conditions (Lemma~\ref{lem:fam-params}). We write $\epsout=2^{1-v_{\rm out}^{c_O}}$ and $\zetaout=2^{-v_{\rm out}}$ for the security and correctness errors of the obfuscator at $v_{\rm out}$, and $\xi=2^{-u^{c_G}}$ for the error of the generator at seed length $u$.

\paragraph{Trees.} Four keys $\kappa_J,\kappa_0,\kappa_B,\kappa_F\in\{0,1\}^u$ define, by Construction~\ref{con:ggm} with the generator $G$ at seed length $u$, the functions
\begin{gather*}
 J:\{0,1\}^e\to\{0,1\}^{k(C_{\rm in}+d_H)},\qquad
 F_0:\{0,1\}^{\ell_0-1}\to\{0,1\},\\
 B:\{0,1\}^{e+\elab}\to\{0,1\},\qquad
 F:\{0,1\}^{e+c}\to\{0,1\}.
\end{gather*}
Their values have at most $W\le u$ bits, so each value is a prefix of one seed. A key punctured at one address is the punctured key of Construction~\ref{con:ggm} at the set that contains this address alone. A program evaluates it by the rule of that construction off the address, which gives the exact value (Lemma~\ref{lem:trees}(a)), and outputs $0$ at the address.

\paragraph{The maps of a level.} For a level $1\le i\le L$, split $J(i)$ into $k$ blocks $(\varrho_{ij},H_{ij})$, $1\le j\le k$, where $\varrho_{ij}\in\{0,1\}^{C_{\rm in}}$ and $H_{ij}$, of $d_H$ bits, is read row by row as an $s(K+1)\times(c+1)$ matrix over $\F$. Let $(\mk_{ij},V_{ij})=\MGen(1^\lambda;\varrho_{ij})$. For a word $w$, the \emph{trials} $x_{ij1}(w),\dots,x_{ijs}(w)$ are the consecutive blocks of $K+1$ bits of the vector $H_{ij}(1,w)^\top\in\F^{s(K+1)}$, where $(1,w)$ is the column vector with first entry $1$ followed by the bits of $w$. Let $y_{ij}(w)=\Ap(\mk_{ij},x_{ijt}(w))$ for the least $t$ with $\Ap(\mk_{ij},x_{ijt}(w))\ne\bot$, and $y_{ij}(w)=0^\ell$ if there is no such $t$; we call the latter case \emph{exhaustion}. The \emph{label} of $w$ at level $i$ is
\[
 y_i(w)=\bigl(y_{i1}(w),\dots,y_{ik}(w),0^{\elab-k\ell}\bigr)\in\{0,1\}^{\elab}.
\]

\paragraph{Layering.} Let $C$ be a circuit over the fixed basis with one output. $\Eval$ deletes every gate from which the output cannot be reached, and writes each remaining gate as a truth table $\theta\in\{0,1\}^4$, listing its values at $00,01,10,11$, on an ordered pair of wires; a gate with one input reads it twice. Inputs and constants get level $0$, and each gate gets one plus the larger level of its two operands. For each operand of level $a$ of a gate of level $b>a+1$, $\Eval$ inserts a chain of $b-a-1$ projection gates, of table $0011$ and with both operands equal to the previous wire of the chain. Afterwards every gate of level $i\ge1$ reads two wires of level $i-1$, the circuit computes the same function, and the level $j_*$ of the output is unchanged. If $g_0$ gates remain after deletion, then $j_*\le g_0$, and the layered circuit has $g_*\le g_0+2g_0j_*\le3g_0^2$ gates.

\begin{construction}[The scheme]\label{con:fam-fhe}\leanref{con:fam-fhe}
A ciphertext is a pair $(i,p)$ of a level $i\in\{0,1\}^e$ and a payload $p\in\{0,1\}^{\ell_p}$.
\begin{itemize}
\item \emph{The root program} $\Root[\mathbf A,\kappa_0]$, on $(\omega,\mu)\in\{0,1\}^{m_0}\times\{0,1\}$: let $z=\RStr(\mathbf A,\omega)$, and return $(z,\ \mu\oplus F_0(z),\ 0^{\ell_p-\ell_0})$.
\item \emph{The gate program} $\Gate[\kappa_J,\kappa_0,\kappa_B,\kappa_F]$, on $(i,w)$ with $w=(\theta,p_1,p_2)\in\{0,1\}^4\times\{0,1\}^{\ell_p}\times\{0,1\}^{\ell_p}$. If $i=0$, return $0^{\ell_p}$. Otherwise, for each operand $p\in\{p_1,p_2\}$ define whether it is \emph{valid} and its \emph{readout}:
 \begin{itemize}
 \item if $i=1$: parse $p=(z,\tau,z')$ with lengths $\ell_0-1$, $1$, $\ell_p-\ell_0$. It is valid if $z'=0^{\ell_p-\ell_0}$, and its readout is $\tau\oplus F_0(z)$;
 \item if $i\ge2$: parse $p=(y_1,\dots,y_k,z',\tau)$ with lengths $\ell,\dots,\ell$, $\elab-k\ell$, $1$, and compute $V_{i-1,1},\dots,V_{i-1,k}$ from $J(i-1)$ as above. It is valid if $z'=0^{\elab-k\ell}$ and $V_{i-1,j}(y_j)=0$ for at most $\lfloor k/32\rfloor$ indices $j$, and its readout is $\tau\oplus B(i-1,(y_1,\dots,y_k,z'))$.
 \end{itemize}
 The word $w$ is valid if both operands are valid, and then $\beta_i(w)$ is $\theta$ applied to the two readouts. Return
 \begin{equation}\label{eq:fam-gate}
 \begin{cases}
 \bigl(y_i(w),\ \beta_i(w)\oplus B(i,y_i(w))\bigr) & \text{if $w$ is valid},\\
 \bigl(y_i(w),\ F(i,w)\bigr) & \text{if $w$ is not valid}.
 \end{cases}
 \end{equation}
\item $\KeyGen(1^\lambda)$: compute the parameters and $v_{\rm out}$. Draw $\mathbf A\leftarrow\RKey(1^\lambda)$ and four uniform seeds $\kappa_J$, $\kappa_0$, $\kappa_B$, $\kappa_F$ of $u$ bits, all independent. Let
 \[
 \Omega_0\leftarrow\Obf\bigl(1^{v_{\rm out}},\Root[\mathbf A,\kappa_0]\bigr),\qquad \Omega\leftarrow\Obf\bigl(1^{v_{\rm out}},\Gate[\kappa_J,\kappa_0,\kappa_B,\kappa_F]\bigr),
 \]
 with independent coins and both programs padded as above. Let $n_A=|\mathbf A|$, $n_0=|\Omega_0|$ and $n_1=|\Omega|$. Encode an integer $n\ge0$ as $1^{b(n)}0\,\mathrm{bin}(n)$, where $b(n)=\max(1,\lceil\log(n+1)\rceil)$ and $\mathrm{bin}(n)$ is the binary form of $n$ with $b(n)$ bits. The \emph{record} $P$ is the concatenation of the encodings of the fifteen numbers
 \[
 (\lambda,h,e,k,K,r,\ell,\ell_0,m_0,\ell_p,u,v_{\rm out},n_A,n_0,n_1).
 \]
 Output $pk=P\Vert\mathbf A\Vert\Omega_0$, $evk=pk\Vert\Omega$ and $sk=P\Vert\kappa_0\Vert\kappa_B$.
\item $\Enc(pk,\mu)$: read $P$, draw a uniform $\omega\in\{0,1\}^{m_0}$, and output $(0^e,\Omega_0(\omega,\mu))$.
\item $\Eval(evk,C,c_1,\dots,c_n)$: read $P$, and replace every $c_j$ that does not have $e+\ell_p$ bits by $0^{e+\ell_p}$. Layer $C$. If $j_*>L$, output $0^{e+\ell_p}$. Otherwise give each input wire its ciphertext, and each constant wire with value $b$ a fresh ciphertext $\Enc(pk,b)$, where $pk$ is the prefix of $evk$. For $i=1,\dots,j_*$ in turn, give each gate of level $i$, with table $\theta$ and operands that carry the payloads $p_1$ and $p_2$, the ciphertext $(i,\Omega(i,\theta,p_1,p_2))$. Output the ciphertext of the output wire.
\item $\Dec(sk,(i,p))$: read $P$; if $(i,p)$ does not have $e+\ell_p$ bits, output $0$. If $i=0$, parse $p=(z,\tau,z')$ as in the gate program, and output $\tau\oplus F_0(z)$ if $z'=0^{\ell_p-\ell_0}$, and $0$ otherwise. If $i\ge1$, parse $p=(y,\tau)$ with lengths $\elab$ and $1$, and output $\tau\oplus B(i,y)$.
\end{itemize}
\end{construction}

We call~\eqref{eq:fam-gate} the \emph{regular rule} at level $i$, and the rule that returns $(y_i(w),F(i,w))$ for every $w$, with no validity test, the \emph{dummy rule}. The gate program computes the label $y_i(w)$ at every level $i\ge1$ and every word $w$, valid or not. The value of $B$ at level $i$ is used for the outputs of level $i$ and for the readouts at level $i+1$ only, and $F$ has a separate address for every pair $(i,w)$. Nothing in $pk$ or $evk$ depends on the circuits to be evaluated.

\paragraph{The clock and the padding.} The time bound of the obfuscator is at least linear: for all large $v$,
\[
 T_O(v)\ge v-1\ge\lfloor v/4\rfloor .
\]
Indeed, a circuit with one input, no gates and $v-1$ outputs, each read from a constant wire, has total size $v$, and there are $2^{v-1}$ such circuits with different functions. For large $v$, each of them has an obfuscation that computes it on every input, by the correctness clause of Definition~\ref{def:iOplus}. These obfuscations are strings of one length, at most $T_O(v)$, since the circuits have the same numbers of inputs and outputs, and circuits with different functions need different strings. So $2^{v-1}\le2^{T_O(v)}$. In particular every padding $v_{\rm out}$ with $T_O(v_{\rm out})\le\lambda^{O(1)}$ is at most polynomial in $\lambda$, even if it is computed in binary.

\subsection{Sizes, keys and running times}\label{sec:fam-thm-i-size}

The security proof obfuscates, besides $\Root$ and $\Gate$, the programs of Definition~\ref{def:fam-programs}, and compares each with another one at the same padding. Lemma~\ref{lem:fam-size} shows that one bound $V$ covers all of them, so that every comparison uses Definition~\ref{def:iOplus} at the single parameter $v_{\rm out}$. Lemma~\ref{lem:fam-params} collects the arithmetic of the parameters, and Lemma~\ref{lem:fam-format} the lengths and running times of the scheme.

\begin{lemma}[The parameters]\label{lem:fam-params}\leanref{lem:fam-params}
Let $\sigma=h+e+k+S_*$. Then $W\le\sigma^9$, $M\le\sigma^{9a_G}$ and $V\le\Sigma^{C_I}$. Moreover $u^{c_G}\ge W^4$, $V^{c_O}\ge W^4$, $u\ge W\ge144$ and $M\ge2^{20}$. Every address length and every value length of the four trees is at most $W$, and $k\le W/144$.
\end{lemma}

\begin{proof}
We have $\sigma\ge4$, since each of its four terms is at least $1$, and $k$, $\ell$, $K$, $e$, $h$, $\ell_0$ and $C_{\rm in}$ are at most $\sigma$; the last because the coins are inputs of the circuit for $\MGen$. So $\elab\le\sigma^2$, $c+1=7+2\elab\le4\sigma^2$, $s=8K\le8\sigma$ and $K+1\le2\sigma$, which give $d_H\le64\sigma^4$. Then
\[
 W\le\sigma(\sigma+64\sigma^4)+\sigma+4\sigma^2+\sigma^2+\sigma\le72\sigma^5\le\sigma^9 .
\]
So $u=W^{a_G}\le\sigma^{9a_G}$, and also $S_*\le\sigma\le\sigma^{9a_G}$, so $M\le\sigma^{9a_G}$ and $V=M^p\le\sigma^{9a_Gp}=\sigma^{C_I}\le\Sigma^{C_I}$, since $S_*\le S_\Pi$.

For the lower bounds: $K\ge1$ and $\elab\ge\ell\ge1$ give $s\ge8$, $K+1\ge2$ and $c+1\ge9$, so $d_H\ge144$ and $W\ge kd_H\ge144k$. Since $c_G\le1$ we have $a_G\ge4$, so $u=W^{a_G}\ge W^4\ge W$ and $M\ge u\ge144^4\ge2^{20}$. Next, $u^{c_G}=W^{a_Gc_G}\ge W^4$ since $a_Gc_G\ge4$, and $V^{c_O}\ge M^{b_Oc_O}\ge M^4\ge u^4\ge W^4$ since $b_Oc_O\ge4$. So $(\mathrm{V1}^*)$ implies (V2). Finally, the address lengths $e$, $\ell_0-1$, $e+\elab$ and $e+c$ and the value length $k(C_{\rm in}+d_H)$ are at most $W$ by its definition.
\end{proof}

\begin{lemma}[Sizes]\label{lem:fam-size}\leanref{lem:fam-size}
Consider the programs $\Root$ and $\Gate$ of Construction~\ref{con:fam-fhe}, and the programs obtained from them by any of the following changes:
\begin{itemize}
\item a level cutoff, an $e$-bit integer above which the dummy rule is used;
\item $J$ punctured at one level $i$, with $k$ hardwired map keys and matrices used at level $i$;
\item a word cutoff at level $i$, a $(c+1)$-bit integer below which the dummy rule is used;
\item $B$ and $F$ punctured at one address each, with one hardwired output at one input;
\item $F_0$ punctured at one address;
\item omitted keys.
\end{itemize}
Each of them has total size at most $V$ before padding, and is written from its data in time polynomial in $\lambda$. This holds in particular for every program of Definition~\ref{def:fam-programs}.
\end{lemma}

\begin{proof}
We count a gate program with all these changes at once, and the root program. Use the basis of all functions of at most two bits for the count, then translate to the fixed basis at a cost of at most $c_\oplus\le12$ gates per gate (Section~\ref{sec:fam-grouping}). The given circuits for $G$ and the map algorithms can be used in this count, since every gate of the fixed basis is among these functions. Write $N=M^{g+2}$. Hardwired data cost no gates. By Lemma~\ref{lem:fam-params}, $W\le u\le M$, $k\le M/144$ and $s\le8M$. The gate program has $e+c+\ell_p\le W$ inputs and outputs in total because $h\ge1$. The root program has $m_0+1+\ell_p\le S_*+1+W\le2M$, since $m_0\le S_*$ by definition and $M\ge W^4\ge W+1$.

\emph{Trees.} One step along a path applies $G$ to a seed of $u$ bits and keeps one half, with at most $u^g+3u\le2u^g$ gates. So a value of a full key at an address of length $l\le W$ costs at most $2lu^g\le2N$. A key punctured at one address $x_*$ is evaluated at $x$ as follows. For each $j\le l$, test whether $x$ first differs from $x_*$ at position $j$ (at most $2l$ gates, as $x_*$ is fixed), compute the value from the stored seed of $x_{*1}\cdots x_{*,j-1}(1-x_{*j})$ along $x_{j+1}\cdots x_l$ (at most $2lu^g$ gates), and mask it with the test. The output is the OR of the masked values (at most $2lu$ gates). At $x=x_*$ every test fails and the output is $0$. In all this costs at most $6l^2u^g\le6N$. A gate program uses at most eight tree values ($J$ at $i$ and $i-1$, $F_0$ and $B$ for the two operands, $B$ for the output, $F$), and a root program one. So trees cost at most $48N$.

\emph{Maps.} The circuit for $\MGen$ runs $2k$ times (at levels $i$ and $i-1$), that for $\Ap$ $ks$ times, and that for $\RStr$ at most once: at most $(2k+ks+1)S_*\le M^3$ gates.

\emph{Predicates.} A predicate has $t_V\le S_*\le M$ gates and at most $3M$ wires, with indices of $d_V\le M$ bits. Fetching a wire by its index compares the index with every wire number and takes the OR of the matching wire, with at most $3M(2d_V+2)\le8M^2$ gates. A gate needs two fetches and a choice by its table (at most $9$ gates), so one evaluation, with the fetch of the output wire, costs at most $18M^3$, and the $2k$ evaluations (the operands' $k$ labels each) at most $M^4\le N$.

\emph{Trials and control.} Each entry of $H_{ij}$ needs at most one AND and one XOR in the product, so the $k$ products cost at most $2kd_H\le2W$ gates. In each trial we update the bit recording whether an ordinary input has been found and mask in the label if this is the first one. These operations cost at most three gates for the flag and two per label bit, at most $3s(\ell+2)$ gates for each $j$. The products and selection together cost at most $M^3$. The remaining tests, cutoffs and choices use equality tests, comparison with a fixed integer, subtraction of one, and selection between two words, on at most $2M$ bits each. Equality and subtraction of one cost at most two gates per bit, comparison at most one as in Lemma~\ref{lem:grouping}, and selection three, including each of the three selections for the truth table. Choosing between computed and hardwired keys and matrices costs at most $3k(S_*+d_H)\le M^2$. Counting the rejected coordinates for both operands takes at most $4k^2+2k\le M^2$ gates, using two gates per bit of a $k$-bit counter and comparing each count to $\lfloor k/32\rfloor+1$. The other operations use fewer than $128$ steps of at most $64M$ gates each, so the remaining steps cost at most $2^{14}M^2$.

With the inputs and outputs, the sum for either program is at most $2M+48N+2M^3+N+2^{14}M^2\le2^6N$, since $g\ge2$ and $M\ge2^{20}$. After translation the total size is at most $12\cdot2^6N\le M^{g+12}\le V$. The loops that write these circuits range over gates, wires and stored data and have lengths polynomial in $M$, so the programs are written in time polynomial in $\lambda$.
\end{proof}

The next lemma gives the lengths and running times. The algorithms read the padding $v_{\rm out}$ from the key record and give $1^{v_{\rm out}}$ to the evaluator of Definition~\ref{def:iOplus}.

\begin{lemma}[Keys, lengths and running times]\label{lem:fam-format}\leanref{lem:fam-format}
Let $v_{\rm out}\ge V$ be computable in time polynomial in $\lambda$, with $T_O(v_{\rm out})\le\lambda^{O(1)}$. Then, for all large $\lambda$:
\begin{enumerate}[label=(\alph*)]
\item $v_{\rm out}$ and every number in the record $P$ are at most polynomial in $\lambda$;
\item $|pk|=B_P+n_A+n_0$, $|evk|=|pk|+n_1$ and $|sk|=B_P+2u$, where $B_P=\sum_n(2b(n)+1)$ over the fifteen numbers of $P$;
\item $\KeyGen$, $\Enc$ and $\Dec$ run in time polynomial in $\lambda$, and $\Eval$ in time polynomial in $\lambda$ and the numbers of inputs and gates of $C$;
\item every output of $\Enc$ and $\Eval$ has exactly $e+\ell_p$ bits.
\end{enumerate}
Under (T), the default $v_{\rm out}=V$ satisfies the hypothesis.
\end{lemma}

\begin{proof}
(a) By the clock paragraph after Construction~\ref{con:fam-fhe}, $v_{\rm out}\le T_O(v_{\rm out})+1\le\lambda^{O(1)}$. Every number of $P$ other than $\lambda$, $v_{\rm out}$, $n_0$ and $n_1$ is at most $V\le v_{\rm out}$ (Lemma~\ref{lem:fam-params}, and $n_A\le S_*$); $\lambda$ has $b(\lambda)\le h$ bits; and $n_0,n_1\le T_O(v_{\rm out})$.

(b) This is the form of the keys. Each encoding in $P$ starts with $1^{b(n)}0$, which gives its length, so $P$ is read from left to right with no other information. $\Enc$ finds in it $m_0$, $e$, $\ell_p$, $n_A$ and $n_0$; $\Eval$ finds $e$ and $\ell_p$, hence $c=4+2\ell_p$, and $n_A$, $n_0$, $n_1$; $\Dec$ finds $e$, $\ell_0$, $\ell_p$ and the seed length $u$, hence the address lengths of $F_0$ and $B$.

(c) $\KeyGen$ computes the parameters in time polynomial in $\lambda$; $S_*$ is computed by constructing the five circuits. It writes $\Root$ and $\Gate$ in polynomial time (Lemma~\ref{lem:fam-size}), pads them to $v_{\rm out}$, obfuscates them in time at most $T_O(v_{\rm out})$, and writes $P$. $\Enc$ evaluates $\Omega_0$ once, in time at most $T_O(v_{\rm out})$. $\Dec$ evaluates one tree value, with at most $W$ applications of $G$. $\Eval$ checks the length of each input ciphertext, one for each input of $C$, and layers $C$ in time polynomial in its numbers of inputs and gates, with at most $3g_0^2$ gates; it compares $j_*$ with $L$ by comparing integers of at most $\max(e,\lceil\log(g_0+1)\rceil)$ bits; and it evaluates $\Omega$ once per gate, and $\Omega_0$ once per constant wire, each in time at most $T_O(v_{\rm out})$.

(d) $\Enc$ outputs $0^e$ and $\ell_p$ output bits of $\Omega_0$. $\Eval$ outputs $0^{e+\ell_p}$, an input ciphertext of $e+\ell_p$ bits, a fresh ciphertext or a pair $(i,\Omega(i,w))$, and $\Omega$ has $\ell_p$ outputs.

Under (T), $T_O(V)\le T_O(\Sigma^{C_I})\le\lambda^{O(1)}$, since $V\le\Sigma^{C_I}$ (Lemma~\ref{lem:fam-params}) and $T_O$ is nondecreasing. And $V$ is computed in time polynomial in $\lambda$, since $M\le\max\{W^{a_G},S_*\}$ is polynomial in $\lambda$.
\end{proof}

\begin{remark}[On the construction]\label{rem:I-changes}\leanref{rem:I-changes}
We note some features of the construction and the role of each parameter.
\begin{itemize}
\item One padding bound $V$ covers the two programs of the scheme and every program of the proof, so every comparison of the proof uses Definition~\ref{def:iOplus} at the same parameter $v_{\rm out}$, with programs of equal total size and equal numbers of inputs and outputs.
\item Both kinds of key carry the record $P$, so every algorithm reads its lengths from its key.
\item The gate program runs $\MGen$ with all its coins, taken from $J(i)$. When the map key is itself an obfuscated circuit, as in Constructions~\ref{con:f1-map} and~\ref{con:f2-map}, these coins include the obfuscator's coins, so the gate program runs the obfuscator in the clear, inside the obfuscated gate. Condition (T) accounts for this through $S_*\le S_\Pi$. Remark~\ref{rem:I-host} gives a variant that evaluates clear maps instead.
\item Malformed honest keys and rejected labels enter only through~\ref{H2} and~\ref{H3}, in Lemma~\ref{lem:fam-correct}. Malformed or non-injective trap keys enter through~\ref{H2}, in Lemma~\ref{lem:fam-M}. The proof of security uses the dummy rule above the level that it changes, and the dummy rule uses no predicate.
\item The root string comes from~\ref{H5}. The term $2^{m_0-\ell_0+1}$ of~\ref{H5} bounds the probability that a uniform string of $\ell_0-1$ bits lies in the image of $\RStr(\mathbf A,\cdot)$, which has at most $2^{m_0}$ elements (Lemma~\ref{lem:fam-root}).
\item A payload has $\ell_p=1+\max(k\ell,\ell_0-1)$ bits, enough for the label of a level $i\ge1$ and for a root string. On exhaustion of the trials of the map $j$ at $w$, the coordinate $y_{ij}(w)$ of the label is $0^\ell$.
\end{itemize}
\end{remark}

\subsection{The maps at one level}\label{sec:fam-thm-i-maps}

The next two lemmas concern the maps of one level. Lemma~\ref{lem:fam-trials} says that the trials behave like independent uniform inputs, so that maps with injective keys give distinct labels to the words of a fixed small set. Lemma~\ref{lem:fam-valid} says that the valid words of a level form a small set, which is fixed before the matrices of that level. The proof of security uses them together (Lemma~\ref{lem:fam-M}), and the proof of correctness uses Lemma~\ref{lem:fam-trials}(b).

\begin{lemma}[Trials and collisions]\label{lem:fam-trials}\leanref{lem:fam-trials}
Fix a level $i$, keys $\mk_{i1},\dots,\mk_{ik}$ and a set $\mathcal W\subseteq\{0,1\}^c$, and let the matrices $H_{i1},\dots,H_{ik}$ be uniform, independent of each other and of these data. Define the trials and the labels from these keys and matrices as in Section~\ref{sec:fam-thm-i-con}.
\begin{enumerate}[label=(\alph*)]
\item For each $j$ and $w$, the trials $x_{ij1}(w),\dots,x_{ijs}(w)$ are independent and uniform. For $w\ne w'$, the lists of trials at $(j,w)$ and at $(j,w')$ are independent, and the pairs of lists for different $j$ are independent.
\item If $\mk_{ij}$ is well formed, exhaustion at $w$ has probability $2^{-s}$, and, conditioned on no exhaustion, the selected trial is uniform on the ordinary inputs of $\mk_{ij}$.
\item If $\mk_{ij}$ is well formed and $\Ap(\mk_{ij},\cdot)$ is injective on its ordinary inputs, then $\Pr[y_{ij}(w)=y_{ij}(w')]\le2^{-K}+2^{1-s}$ for all $w\ne w'$.
\item If the hypothesis of~(c) holds for at least $\lceil k/2\rceil$ indices $j$, and $|\mathcal W|\le A_c$, then $w\mapsto y_i(w)$ is injective on $\mathcal W$ except with probability at most
\[
 \etacol=\binom{A_c}{2}\bigl(2^{-K}+2^{1-s}\bigr)^{\lceil k/2\rceil}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The rows of $H_{ij}$ are independent and uniform in $\F^{c+1}$. For $w\ne w'$ the vectors $(1,w)$ and $(1,w')$ are nonzero and linearly independent, so the inner products of a uniform row with them are independent uniform bits. Hence $H_{ij}(1,w)^\top$ and $H_{ij}(1,w')^\top$ are independent and uniform, and so are the lists of trials, which are their blocks. Different $j$ use independent matrices.

(b) A well-formed key has exactly $2^K$ ordinary inputs among the $2^{K+1}$, so each trial is ordinary with probability $1/2$, independently, and all $s$ trials are blank with probability $2^{-s}$. Conditioned on the event that the first ordinary trial is the $t$-th, this trial is uniform on the ordinary inputs, for each $t$. So it is uniform conditioned on no exhaustion.

(c) Equal labels need exhaustion at $w$ or at $w'$, which has probability at most $2^{1-s}$ by~(b), or two selected ordinary inputs with the same label. By injectivity the two inputs are then equal. By~(a) and~(b) they are independent and uniform on $2^K$ points, so they are equal with probability $2^{-K}$.

(d) For fixed $w\ne w'$ in $\mathcal W$, equal labels need $y_{ij}(w)=y_{ij}(w')$ for every $j$, in particular for $\lceil k/2\rceil$ indices that satisfy the hypothesis of~(c). These events are independent by~(a), so the probability is at most $(2^{-K}+2^{1-s})^{\lceil k/2\rceil}$. A union bound over the at most $\binom{A_c}{2}$ pairs finishes the proof.
\end{proof}

\begin{lemma}[Valid words]\label{lem:fam-valid}\leanref{lem:fam-valid}
Let $\lambda$ be such that~\ref{H1} holds and $\ell_0\le r$; by Definition~\ref{def:hlm} this is true for all large $\lambda$. For $1\le i\le L$, let $\mathcal W_i\subseteq\{0,1\}^c$ be the set of valid words of level $i$ in the gate program.
\begin{enumerate}[label=(\alph*)]
\item $|\mathcal W_i|\le A_c$.
\item $\mathcal W_1$ is determined by the lengths alone (the root format), and for $i\ge2$, $\mathcal W_i$ is a function of $J(i-1)$.
\end{enumerate}
The same holds for every program of Definition~\ref{def:fam-programs} at a level where it uses the regular rule on some words, with $J(i-1)$ computed from its key, and for the clear maps of Remark~\ref{rem:I-host}.
\end{lemma}

So if the block $J(i)$ is replaced by data drawn independently of $J(i-1)$, as in the proof of security, then the matrices of level $i$ are independent of $\mathcal W_i$. The lemma does not say that $J(i-1)$ and $J(i)$ are independent in the real scheme, and the proof does not use it.

\begin{proof}
At $i=1$ an operand is valid if its last $\ell_p-\ell_0$ bits are zero, so there are $2^{\ell_0}$ valid operands. At $i\ge2$, fix $J(i-1)$; the predicates $V_{i-1,j}$ are then fixed, since $\MGen$ is run on fixed coins. A valid operand $(y_1,\dots,y_k,z',\tau)$ has $z'=0$, and some set $R$ of at most $\lfloor k/32\rfloor$ indices contains every $j$ with $V_{i-1,j}(y_j)=0$. There are at most $2^k$ choices of $R$. Given $R$, each $y_j$ with $j\in R$ has at most $2^\ell$ choices, and each $y_j$ with $j\notin R$ is accepted by $V_{i-1,j}$, so it has at most $2^r$ choices by~\ref{H1}, which holds for every sequence of coins. With two choices of $\tau$, there are at most $2\cdot2^k2^{\ell\lfloor k/32\rfloor}2^{kr}=2^{1+b_{\rm acc}}$ valid operands. This also bounds the count $2^{\ell_0}$ at level $1$, since $\ell_0\le r\le b_{\rm acc}$. A valid word is a table, one of $16$, and two valid operands, so $|\mathcal W_i|\le16\cdot(2^{1+b_{\rm acc}})^2=A_c$. The tests read only the root format and $J(i-1)$, which proves~(b). The same count applies to the programs of Definition~\ref{def:fam-programs} and to clear predicates that satisfy~\ref{H1}.
\end{proof}

\subsection{Correctness}\label{sec:fam-thm-i-correct}

Correctness follows the computation level by level. A gate can fail only if too many of its maps fail at once, where a map fails if its key is malformed, its trials are exhausted, or the predicate of its level rejects the label it gives.

\begin{lemma}[Correctness]\label{lem:fam-correct}\leanref{lem:fam-correct}
Let $(C_\lambda)$ be a family of circuits of polynomial size with polynomially many inputs, and fix inputs for each $\lambda$. Let $j_*$ be the level of the output and $g_*$ the number of gates after layering. Put
\[
 \pi=\zeta+2^{-s}+\eta,\qquad \eta_{\rm lab}=2^k\pi^{\lfloor k/32\rfloor+1}.
\]
Then, for all large $\lambda$, the decryption of the evaluated ciphertext is wrong with probability at most
\[
 \one_{j_*>L}+2\zetaout+j_*e\xi+g_*\eta_{\rm lab}.
\]
\end{lemma}

\begin{proof}
If $j_*>L$ the bound is at least $1$, so let $j_*\le L$. The programs have total size $v_{\rm out}$, so by Definition~\ref{def:iOplus}, for large $\lambda$, $\Omega_0$ and $\Omega$ compute $\Root$ and $\Gate$ on every input except with probability $2\zetaout$. On that event the evaluation gives the same result as the clear computation, which calls $\Root$ and $\Gate$ instead. We bound the probability that the clear computation decrypts wrongly.

\emph{The tree $J$.} The clear computation uses $\kappa_J$ only through the values $J(1),\dots,J(j_*)$ at distinct addresses, since $\Eval$ calls the gate program at levels $1$ to $j_*$ only, and decryption does not use $J$. Fix $\mathbf A$, $\kappa_0$, $\kappa_B$, $\kappa_F$ and the coins of encryption as advice (Section~\ref{sec:conventions}). The test that receives the $j_*$ values, runs the clear computation and checks the decrypted bit has size polynomial in $\lambda$, and so at most $2^{u^{c_G}}-j_*(e+1)u^g$ for large $\lambda$, since $u^{c_G}\ge W^4\ge h^4$. By Lemma~\ref{lem:trees}(b), with $j_*$ points, input length $e$ and value length at most $u$, replacing the values by independent uniform strings changes the probability of a wrong bit by at most $j_*e\xi$. If $j_*=0$ there is nothing to replace.

\emph{Failures.} Now the blocks $(\varrho_{ij},H_{ij})$ of the levels $i\le j_*$ are independent and uniform. Fix a gate of level $i$ and condition on its word $w$, which is determined by the levels below $i$ and is independent of the blocks of level $i$. Call the coordinate $j$ \emph{failed} if $\mk_{ij}$ is not well formed, or the trials at $w$ are exhausted, or $V_{ij}$ rejects $y_{ij}(w)$. By~\ref{H2} the first event has probability at most $\zeta$, and the second, on a well-formed key, at most $2^{-s}$ by Lemma~\ref{lem:fam-trials}(b). For a tape $\varrho_{ij}$ giving a well-formed key, conditional on no exhaustion the selected trial is uniform on the ordinary inputs. For each such tape, the probability of no exhaustion and rejection is at most the rejection probability on uniform ordinary inputs. Averaging over the honest tape, with zero contribution from malformed keys, bounds the probability of well-formedness, no exhaustion and rejection by $\eta$ by~\ref{H3}. So the coordinates fail independently given $w$, each with probability at most $\pi$. The gate \emph{fails} if more than $\lfloor k/32\rfloor$ coordinates fail. A union over the at most $2^k$ sets of $\lfloor k/32\rfloor+1$ coordinates bounds this by $\eta_{\rm lab}$ for every $w$. A union over the gates bounds the probability that some gate fails by $g_*\eta_{\rm lab}$.

\emph{No failure.} If no gate fails, then by induction on the level every wire of level $i$ carries a payload that is valid at level $i+1$ and whose readout is the bit of that wire. At level $0$ this holds by the form of the root program. At a gate of level $i\ge1$ the word is valid, so its output bit $\beta_i(w)$ is the table applied to the right bits. At most $\lfloor k/32\rfloor$ predicates of level $i$ reject the label $y_i(w)$, so the payload is valid at level $i+1$, where the same coins of level $i$ give the same predicates. The mask $B(i,y_i(w))$ cancels in the readout at level $i+1$ and in $\Dec$. So the decryption is correct.
\end{proof}

In case~\ref{I-a}, $k=1$ and $\eta_{\rm lab}=2\pi=2(\zeta+2^{-8K}+\eta)$, which is negligible since $\zeta\le2^{-3e}$, $K\ge4e$ and $\eta$ is negligible (Definition~\ref{def:hlm-fine}). In case~\ref{I-b}, $\zeta\le2^{-Y}$, $\eta\le2^{1-h}$ and $K\ge h$ give $\pi\le2^{2-h}$ for large $\lambda$, and $\lfloor k/32\rfloor+1=2q+1$, so $\eta_{\rm lab}\le2^{64q}2^{(2-h)2q}\le2^{-hq}=2^{-e}$ once $h\ge68$. In both cases $\zetaout\le2^{-W^4}$ by (V2), $\xi\le2^{-W^4}$, and $W\ge h$, while $j_*$, $g_*$ and $e$ are polynomial in $\lambda$. Moreover $e/\log\lambda\to\infty$ (by Definition~\ref{def:hlm-fine} in case~\ref{I-a}, and since $q\to\infty$ in case~\ref{I-b}), so $L=2^e-1$ exceeds $j_*$ for large $\lambda$. So the bound of Lemma~\ref{lem:fam-correct} is negligible, and the scheme is correct.

\subsection{The host form}\label{sec:fam-thm-i-host}

In the default form, the gate program runs $\MGen$ inside, and for our maps this runs the obfuscator inside the obfuscated gate (Remark~\ref{rem:I-changes}). For an obfuscator that takes quasi-polynomial time this may break condition (T). The host form avoids it. When the map keys are obfuscations of clear circuits (Remark~\ref{rem:hlm-instance}), the gate program can evaluate the clear circuits directly, and hiding is then needed in the host form of Remark~\ref{rem:hlm-relative}, for the gate programs of the proof as hosts.

\begin{remark}[The host form of Theorem~\ref{thm:I}]\label{rem:I-host}\leanref{rem:I-host}
\emph{Premises.} Assume~\ref{I-i} and~\ref{I-ii} of Theorem~\ref{thm:I}, and the following, with $k=1$ and an index length $e$ as in Definition~\ref{def:hlm-fine}.
\begin{itemize}
\item Lengths $K,\ell,r,\ell_0,m_0$ as in Definition~\ref{def:hlm}, root algorithms $\RKey$ and $\RStr$, and clear samplers $\Smp$ and $\tSmp$ as in Remark~\ref{rem:hlm-relative}: $\Smp$ outputs a clear map $P$, with $K+1$ inputs and $\ell+1$ outputs (a flag and a label), and a predicate $V$; $\tSmp$ outputs a clear map $P$. We write $\Ap(P,x)$ for the label of $P$ at $x$ if the flag is $1$, and $\bot$ otherwise.
\item \ref{H1}--\ref{H3} and~\ref{H5} hold for these objects, with $\zeta\le2^{-3e}$ and $\eta$ and $\delta_0$ negligible.
\item \ref{H4} holds in the host form at $(v,C)$, with error $\etaH\le2^{-3e}$ (Remark~\ref{rem:hlm-relative}).
\end{itemize}
\emph{Parameters.} In~\eqref{eq:fam-params}, $k=1$ and $C_{\rm in}$ is the number of coins of $\Smp$. The circuits of the map are now circuits for $\Smp$, $\tSmp$ and $\RKey$, with coins as inputs, and for $\RStr$; the circuit for $\Smp$ outputs $P$ and $V$ as gate lists in the fixed format of Section~\ref{sec:fam-thm-i-statement}. Let $S_\Pi$ be a bound, computable in time polynomial in $\lambda$, on their total sizes and on $K,\ell,r,\ell_0,m_0$, and let $g_H(u)$ be the number of gates of a fixed circuit for $G$ on $u$ bits, constructed in time polynomial in $u$. Put
\[
 X=2^{16}+W+u+g_H(u)+S_\Pi+C,\qquad V_H=X^{12}.
\]
Assume that $v$ is computable in time polynomial in $\lambda$, and that for all large $\lambda$
\[
 v\ge V_H,\qquad v^{c_O}\ge W^4,\qquad T_O(v)\le\lambda^{O(1)}.
\]
Assume also that the encoding of obfuscations at $v$ that Remark~\ref{rem:hlm-relative} uses for the map keys has length polynomial in $\lambda$, and that an obfuscation at $v$ is encoded, and an encoded obfuscation is run on an input, in time polynomial in $\lambda$. (For the map of Section~\ref{sec:fam-f2} in form~(e), the encoding is $\Ser_{Q(v)}$ of Construction~\ref{con:f2-map}: it has $Q(v)$ bits, it is written and run in time polynomial in $Q(v)$ by the executable format and the fourfold reserve of Construction~\ref{con:f1-map}, and $Q(v)\le\lambda$ by Lemma~\ref{lem:f2-hostI}(4).)
\emph{The scheme.} Construction~\ref{con:fam-fhe} with $v_{\rm out}=v$ and one change: at level $i$ the gate program computes $(P_i,V_i)=\Smp(1^\lambda;\varrho_i)$ from $J(i)$ and evaluates $P_i$ in the clear at the $s$ trials; it computes the predicate of level $i-1$ in the same way. Use the following fallback if preparation of the clear samplers declares failure or if $v<V_H$. Both checks take polynomial time. In row~7 the preparation flag is defined below in Construction~\ref{con:f2-map}. On this branch $\KeyGen$ instead writes $0$ for $v$ in the record and outputs empty $\mathbf A$, $\Omega_0$ and $\Omega$ and zero seeds; a ciphertext is $(0^e,(\mu,0^{\ell_p-1}))$, $\Eval$ computes $C$ in the clear on the first payload bits, and $\Dec$ outputs the first payload bit.

\emph{Layout of the outer programs.} Let $w=\lfloor v/3\rfloor$; in this subsection $w$ denotes this number, not a word. In this scheme and in its proof, every outer program, that is, the root program, the gate program, and every program of Definition~\ref{def:fam-programs} built from them, is given to the obfuscator $\Obf$ of~\ref{I-i}, the obfuscator of the host form of~\ref{H4}, as its typed padding at $v$ (Remark~\ref{rem:hlm-instance}): a circuit with exactly $w$ inputs, $w$ outputs and $v-2w$ gates that computes the program on its first inputs and outputs $0$ on its extra outputs. The obfuscation is encoded as the map keys are, and $n_0$ and $n_1$ in the record are the length of this encoding. This layout replaces the padding of the Conventions of Section~\ref{sec:fam-thm-i-con}, which the default form keeps. $\Enc$ and $\Eval$ run $\Omega_0$ and $\Omega$ as $\Ap$ runs a map key: they complete the input, of $m_0+1$ or $e+c$ bits, with zeros to $w$ bits, and read the first $\ell_p$ outputs. For $\Ser_{Q(v)}$, they give $1^v$ from the padding in the record to the evaluator. Two programs of the same kind that compute the same function have typed paddings that compute the same function, and every typed padding at $v$ has total size $v$, $w$ inputs and $w$ outputs. So every comparison of the security proof still compares two programs of equal total size with equal numbers of inputs and outputs, as Definition~\ref{def:iOplus} asks.

\emph{Sizes.} The gate and root programs of this scheme, the programs of Definition~\ref{def:fam-programs} built from them, and these programs with a clear circuit of total size at most $C$ inserted at the trials of one level, all have total size at most $w$ when $v\ge V_H$, so each has a typed padding at $v$ (Lemma~\ref{lem:fam-host-size}).

\emph{Assertion.} This scheme is a fully homomorphic encryption scheme (Definition~\ref{def:fhe}), with ciphertexts of $e+\ell_p$ bits, and its proof of security uses no circular-security assumption.
\end{remark}

The obfuscator then runs only on the two outer programs, in the scheme and in the proof, when the clear maps call none, as in Construction~\ref{con:f2-map}. The premise $v\ge V_H$ replaces the default padding of Theorem~\ref{thm:I}; the host form of~\ref{H4} is assumed at this $v$ only.

\begin{lemma}[Sizes in the host form]\label{lem:fam-host-size}\leanref{lem:fam-host-size}
In the setting of Remark~\ref{rem:I-host}, the gate program and the root program, every program of Definition~\ref{def:fam-programs} built from them, and every such program with the key of one level $i$ replaced by a clear circuit of total size at most $C$, with $K+1$ inputs and $\ell+1$ outputs, inserted at each of the $s$ trials of level $i$, have total size at most $2^{20}X^4$ before padding. If $v\ge V_H$, this is at most $w=\lfloor v/3\rfloor$. Each is written from its data, and its typed padding at $v$ from it, in time polynomial in $\lambda$.
\end{lemma}

\begin{proof}
We count as in Lemma~\ref{lem:fam-size}, using all functions of at most two bits before translating to the fixed basis. By definition $X$ is at least $W$, $u$, $g_H(u)$, $S_\Pi$ and $C$. One step along a tree path costs at most $g_H(u)+3u\le4X$ gates, so a punctured value at an address of length at most $W$ costs at most $W(2W+4XW+2u)\le8X^3$, and eight values at most $2^6X^3$. The circuit for $\Smp$ runs twice (levels $i$ and $i-1$), at most $2X$ gates. The clear map $P_i$ and the predicate $V_{i-1}$ are gate lists of at most $S_\Pi\le X$ bits, with at most $3X$ wires. As in Lemma~\ref{lem:fam-size}, each wire fetch takes at most $8X^2$ gates. With at most $X$ gates and $X$ outputs in a list, its evaluation costs at most $X(16X^2+9)+8X^3\le25X^3$ gates. The program evaluates $P_i$ at $s=8K\le8X$ trials and $V_{i-1}$ on two labels, at most $(8X+2)25X^3\le2^8X^4$ gates. An inserted circuit at the $s$ trials adds at most $sC\le8X^2$. The products and the first ordinary trial cost at most $2d_H+3s(\ell+2)\le2^5X^2$, and the remaining steps at most $2^{14}X^2$, as before. Translating the gates by a factor of at most $12$ and adding at most $3X$ inputs and outputs gives total size at most $2^{20}X^4$. Since $X\ge2^{16}$, we have $3\cdot2^{20}X^4+3\le X^{12}=V_H$, so $v\ge V_H$ gives $2^{20}X^4\le(v-3)/3\le\lfloor v/3\rfloor=w$. The programs are written by loops of length polynomial in $X$, and a typed padding by a loop over its $v$ positions, with $v$ polynomial in $\lambda$.
\end{proof}

\begin{proof}[Proof of the assertion of Remark~\ref{rem:I-host}]
On the fallback branch the scheme runs in polynomial time and its ciphertexts have $e+\ell_p$ bits. The branch occurs only at finitely many $\lambda$: the host premises give $v\ge V_H$ eventually, and the verification following Construction~\ref{con:f2-map} below gives eventual success of preparation in row~7 from the parameter and layout estimates alone. Correctness and security concern only large $\lambda$, so we use the ordinary branch for those proofs.

\emph{Syntax, lengths and running times.} Lemma~\ref{lem:fam-format} and its proof apply with $v$ in place of $v_{\rm out}$, $X$ in place of $V$, and Lemma~\ref{lem:fam-host-size} in place of Lemma~\ref{lem:fam-size}: $v\le T_O(v)+1$ by the clock paragraph after Construction~\ref{con:fam-fhe}, so $v$ is polynomial in $\lambda$, and the algorithms read the same record. By the premise on the encoding, the encoded obfuscations have length polynomial in $\lambda$, so $n_0$ and $n_1$ are polynomial in $\lambda$, and $\KeyGen$ encodes $\Omega_0$ and $\Omega$, and $\Enc$ and $\Eval$ run them, in time polynomial in $\lambda$. $\Enc$ and $\Eval$ still output $e+\ell_p$ bits, since they read the first $\ell_p$ outputs.

\emph{Correctness.} Lemma~\ref{lem:fam-correct} and its proof apply at $k=1$, with the clear map $P_i$ in place of the key $\mk_i$: the proof uses~\ref{H2} and~\ref{H3} only for the objects that the gate program evaluates, here the clear maps and predicates, and Lemma~\ref{lem:fam-trials}(b) for the trials. Its first step is unchanged: on zero-completed inputs, the first $\ell_p$ outputs of a typed padding are the outputs of the program. The resulting bound is negligible by the estimates for case~\ref{I-a} after that lemma.

\emph{Security.} The proof of security of Theorem~\ref{thm:I} in case~\ref{I-a} applies with the changes of Remark~\ref{rem:fam-host-security}. Every program that it obfuscates is given as its typed padding at $v$, in the layout above, so each comparison that uses the security clause of Definition~\ref{def:iOplus} is between two programs with $w$ inputs and $w$ outputs that compute the same function. Lemma~\ref{lem:fam-host-size} gives the sizes that it uses: every such program has total size at most $w$, so its typed padding exists; and the gate programs with a clear circuit of total size at most $C$ inserted at the trials of level $i$ have total size at most $w$, which is condition~(c) of admissibility at $(v,C)$ (Remark~\ref{rem:hlm-relative}). So the obfuscations in the views are those of which the host form of~\ref{H4} speaks. Lemma~\ref{lem:fam-valid} holds for the clear predicates by~\ref{H1}. The proof assumes no security of a key encrypted under itself or under a chain of keys.
\end{proof}

\providecommand{\epsout}{\varepsilon_{\mathrm{out}}}
\providecommand{\zetaout}{\zeta_{\mathrm{out}}}
\providecommand{\etacol}{\eta_{\mathrm{col}}}
\providecommand{\etaH}{\eta_H}
\providecommand{\elab}{\ell_{\mathrm{lab}}}

\subsection{Security}\label{sec:fam-security}

This subsection proves that the scheme of Construction~\ref{con:fam-fhe} is IND-CPA secure. The proof is a hybrid argument over the levels, from level~$L$ down to level~$0$, in the four steps of Section~\ref{sec:ov-II}. It has the shape of CLTV's proof~\cite{CLTV15}, and it changes the output of an obfuscated program at one input by the puncturing technique of Sahai and Waters~\cite{SW14}. After the setup, Definition~\ref{def:fam-programs} lists the programs that the hybrids obfuscate, and Lemma~\ref{lem:fam-budget} bounds the size of every reduction once. Lemma~\ref{lem:fam-step} turns one level into a comparison of two tests on the $k$ map keys of that level. Lemma~\ref{lem:fam-M} bounds this comparison when at least half of the keys are trap keys, by moving a cutoff through the words of the gate program (Lemma~\ref{lem:fam-move} is one move). Lemma~\ref{lem:fam-expand} returns to honest keys, and Lemma~\ref{lem:fam-root} removes the plaintext at level~$0$. The proof of Theorem~\ref{thm:I} at the end of the subsection adds up the losses.

\paragraph{Setup.} We use the notation of Section~\ref{sec:fam-thm-i-con}. So $L=2^e-1$ is the number of levels, a payload has $\ell_p=\elab+1$ bits, a word $w=(\theta,p_1,p_2)$ of the gate program has $c=4+2\ell_p$ bits, and $U_c=2^c$. The trees $J$, $F_0$, $B$ and $F$ have address lengths $e$, $\ell_0-1$, $e+\elab$ and $e+c$, all at most $W$, and values of at most $W\le u$ bits (Lemma~\ref{lem:fam-params}). The padding $v_{\rm out}$ is the default $V$, or any padding allowed by the last assertion of Theorem~\ref{thm:I}. In both cases we use three facts.
\begin{itemize}
\item[(P1)] $v_{\rm out}\ge V$, and every program of Definition~\ref{def:fam-programs} below has total size at most $V$ (Lemma~\ref{lem:fam-size}).
\item[(P2)] $v_{\rm out}^{c_O}\ge W^4$, by (V2), and $u^{c_G}\ge W^4$ (Lemma~\ref{lem:fam-params}).
\item[(P3)] $T_O(v_{\rm out})\le\lambda^{O(1)}$, and so $v_{\rm out}\le\lambda^{O(1)}$ (Lemma~\ref{lem:fam-format}(a)). At the default $v_{\rm out}=V$, the first bound follows from (T) (Lemma~\ref{lem:fam-format}).
\end{itemize}
In particular $V$, $u$, $W$ and $S_*$, which are at most $V$, are bounded by a polynomial in $\lambda$.

Recall that $\epsout=2^{1-v_{\rm out}^{c_O}}$ and $\zetaout=2^{-v_{\rm out}}$ are the security and correctness errors of the obfuscator at padding $v_{\rm out}$ (Definition~\ref{def:iOplus}), and $\xi=2^{-u^{c_G}}$ is the error of the generator at seed length $u$ (Definition~\ref{def:prgplus}). By (P2) and $c_O\le1$, each of them is at most $2^{1-W^4}$.

\emph{Obfuscation.} By the conventions of Section~\ref{sec:fam-thm-i-con}, every program is given to the obfuscator padded with unused gates to total size exactly $v_{\rm out}$; a gate program, and every program derived from it, has $e+c$ inputs and $\ell_p$ outputs; and a root program, and every program derived from it, has $m_0+1$ inputs and $\ell_p$ outputs. So two programs of the same kind that compute the same function form a pair to which the security clause of Definition~\ref{def:iOplus} applies. We use that clause with auxiliary data: if the two programs and some data are drawn independently of the obfuscator's coins, a test that also reads the data has advantage at most $\epsout$, by fixing the data as advice (Section~\ref{sec:conventions}). The obfuscator writes its outputs at padding $v_{\rm out}$, for given numbers of inputs and outputs, as strings of one length (Definition~\ref{def:iOplus}). So the record $P$ of Construction~\ref{con:fam-fhe} depends only on the parameters and on $\mathbf A$, in the same way in all the views below.

\emph{Trees.} As in Section~\ref{sec:fam-thm-i-con}, a tree punctured at an address is the punctured key of Construction~\ref{con:ggm} at the set that contains this address alone; a program evaluates it exactly off the address (Lemma~\ref{lem:trees}(a)), and outputs $0$ at the address. We use Lemma~\ref{lem:trees}(c) at one point, for classical circuits: since the generator is $(2^{u^{c_G}},\xi)$-secure at seed length $u$ for large $u$, and the leaf values have at most $u$ bits, the value at an address of length $l$ is pseudorandom given the punctured key, with loss at most $2l\xi$ against tests of size at most $2^{u^{c_G}}-(l+1)s_g$.

\emph{Laws on keys.} Let $\mathcal H$ be the law of the map key $\mk$ output by $\MGen(1^\lambda)$, with the predicate discarded, and let $\mathcal T$ be the law of the key output by $\tMGen(1^\lambda)$. Keys are strings of one fixed width, so these are laws on a finite set. The \emph{acceptance function} of a randomized test $P$ on $d$ keys is $P(x_1,\dots,x_d)=\Pr[P\text{ accepts }(x_1,\dots,x_d)]$, over the coins of $P$. For laws $\mathcal Q_1,\dots,\mathcal Q_d$ on keys, $(\mathcal Q_1\otimes\cdots\otimes\mathcal Q_d)P$ is the expectation of $P(X_1,\dots,X_d)$ for independent $X_j\sim\mathcal Q_j$. For the signed measure $\Delta=\mathcal H-\mathcal T$ put
\[
 \Delta^{\otimes d}P=\sum_{x_1,\dots,x_d}P(x_1,\dots,x_d)\prod_{j=1}^d\bigl(\mathcal H(x_j)-\mathcal T(x_j)\bigr),
\]
and define products that mix $\Delta$ with laws in the same way. Expanding the product writes $\Delta^{\otimes d}P$ as a sum, with signs, of the $2^d$ terms $(\mathcal Q_1\otimes\cdots\otimes\mathcal Q_d)P$ with every $\mathcal Q_j\in\{\mathcal H,\mathcal T\}$. Since $\Delta$ has total mass $0$ and absolute mass at most $2$, for $d\ge1$ we have $\Delta^{\otimes d}P=0$ when $P$ is constant, and $|\Delta^{\otimes d}P|\le2^d\max|P|$ for every $P$.

\emph{Quantifiers.} Fix a polynomial bound $p_T$ on the size of the test $T$, which reads a view $(pk,evk,\mathrm{ct})$. Below, ``for all large $\lambda$'' means for all $\lambda$ above a threshold that may depend on $p_T$ and on the fixed algorithms and parameters of Theorem~\ref{thm:I}, but not on the test $T$ within the bound, on the plaintext bit $\mu$, or on the indices, cutoffs, words, labels and other data that the statement quantifies over.

\paragraph{The programs.} At a level $t$ with $1\le t\le L$, the \emph{regular rule} is the rule~\eqref{eq:fam-gate} of the gate program: it outputs $(y_t(w),\beta_t(w)\oplus B(t,y_t(w)))$ on a valid word $w$ and $(y_t(w),F(t,w))$ on an invalid one. The \emph{dummy rule} outputs $(y_t(w),F(t,w))$ on every word, with no validity test. The dummy rule uses no predicate and no readout.

\begin{definition}[The programs of the security proof]\label{def:fam-programs}
Every gate program below takes an input $(t,w)\in\{0,1\}^e\times\{0,1\}^c$, outputs $0^{\ell_p}$ at $t=0$, and uses one of the two rules at each level $t\ge1$. Unless we say otherwise, it computes the labels $y_t(w)$ from $J(t)$, the validity tests from the root format or from $J(t-1)$, and the readouts from $F_0$ or from $B(t-1,\cdot)$, all as in Construction~\ref{con:fam-fhe}.
\begin{enumerate}[label=(\arabic*)]
\item $\mathsf R$ is the root program $\mathsf{Root}[\mathbf A,\kappa_0]$, and $\mathsf G[L]$ is the gate program $\mathsf{Gate}[\kappa_J,\kappa_0,\kappa_B,\kappa_F]$ of Construction~\ref{con:fam-fhe}, which uses the regular rule at every level.
\item For $0\le j<L$, the program $\mathsf G[j]$ stores $j$ in $e$ bits. It uses the regular rule at the levels $t\le j$ and the dummy rule at the levels $t>j$. It stores $\kappa_J$, $\kappa_B$ and $\kappa_F$, and also $\kappa_0$ if $j\ge1$. So $\mathsf G[0]$ contains neither $\mathbf A$ nor $\kappa_0$.
\item Let $1\le i\le L$, let $\mk_1,\dots,\mk_k$ be map keys, and let $H_1,\dots,H_k$ be binary $s(K+1)\times(c+1)$ matrices. The programs $\mathsf E[i,\mathrm{reg}]$ and $\mathsf E[i,\mathrm{dum}]$ store $i$, the key $\kappa_J$ punctured at $i$, the keys $\mk_j$, the matrices $H_j$, and $\kappa_B$ and $\kappa_F$. At level $i$ they compute the labels $y_i(w)$ with $\mk_j$ and $H_j$ in place of the keys and matrices that $J(i)$ gives; they store no predicate of level $i$. They use the regular rule at the levels $t<i$ and the dummy rule at the levels $t>i$. At level $i$, $\mathsf E[i,\mathrm{reg}]$ uses the regular rule and $\mathsf E[i,\mathrm{dum}]$ the dummy rule. $\mathsf E[i,\mathrm{reg}]$ stores $\kappa_0$, and $\mathsf E[i,\mathrm{dum}]$ stores $\kappa_0$ if $i\ge2$.
\item Let $i$, the keys $\mk_j$ and the matrices $H_j$ be as in~(3), and let $0\le a\le U_c$. The program $\mathsf C[i,a]$ stores $a$ in $c+1$ bits and the data of $\mathsf E[i,\mathrm{reg}]$. It computes as $\mathsf E[i,\mathrm{reg}]$, except that at level $i$ it uses the dummy rule on the words $w$ with $\mathrm{int}(w)<a$. Here $\mathrm{int}(w)\in\{0,\dots,U_c-1\}$ is the integer whose binary representation is $w$.
\item Let $\mathsf C[i,a]$ be as in~(4) with $a<U_c$, let $w_*$ be the word with $\mathrm{int}(w_*)=a$, let $y_*\in\{0,1\}^{\elab}$, and let $\tau$ be a bit. The program $\mathsf P[i,w_*,y_*,\tau]$ stores the data of $\mathsf C[i,a]$, except that it stores $\kappa_B$ punctured at $(i,y_*)$ and $\kappa_F$ punctured at $(i,w_*)$ in place of $\kappa_B$ and $\kappa_F$. On the input $(i,w_*)$ it outputs $(y_*,\tau)$. On every other input it computes as $\mathsf C[i,a]$, with the two punctured trees.
\item For $z_*\in\{0,1\}^{\ell_0-1}$, the program $\mathsf R[z_*]$ stores $\mathbf A$ and $\kappa_0$ punctured at $z_*$, and computes as $\mathsf R$ with this tree.
\end{enumerate}
\end{definition}

Each program is written from its stored data by a fixed procedure, with the same layout whenever a template is used twice. By (P1) it fits the padding $v_{\rm out}$.

\paragraph{Hybrids.} Let $\mathbf A$ be a root key, $\Omega_0$ a string, $\mathrm{ct}$ a ciphertext and $X$ a gate program. Then $\mathrm{View}(\mathbf A,\Omega_0,\mathrm{ct};X)$ is the triple $(pk,evk,\mathrm{ct})$, where $pk=P\Vert\mathbf A\Vert\Omega_0$ and $evk=pk\Vert\Omega$ for $\Omega\leftarrow\Obf(1^{v_{\rm out}},X)$ with fresh coins. For $0\le j\le L$ and a bit $\mu$, let $\mathcal V_j(\mu)$ be the law of $\mathrm{View}(\mathbf A,\Omega_0,\mathrm{ct};\mathsf G[j])$, where $\mathbf A\leftarrow\RKey(1^\lambda)$ and $\kappa_J,\kappa_0,\kappa_B,\kappa_F$ are drawn as in $\KeyGen$, $\Omega_0\leftarrow\Obf(1^{v_{\rm out}},\mathsf R)$, and $\mathrm{ct}=(0^e,\Omega_0(\omega,\mu))$ for a uniform $\omega\in\{0,1\}^{m_0}$, which is $\Enc(pk,\mu)$. So $\mathcal V_L(\mu)$ is the view of the real experiment. Write $p_j(\mu)=\Pr[T(\mathcal V_j(\mu))=1]$.

Every reduction below builds a view of this kind and runs $T$ on it. The next lemma bounds the size of all of them at once.

\begin{lemma}[Sizes of the reductions]\label{lem:fam-budget}\leanref{lem:fam-budget}
There is a polynomial $p_*$, depending only on $p_T$ and on the fixed algorithms and parameters, with the following property. Consider one of the finitely many randomized procedures, each fixed up to its data, that the proofs of Lemmas~\ref{lem:fam-step} to~\ref{lem:fam-root} below use. Such a procedure receives as input, or has fixed, data of the following kinds: seeds of $u$ bits, trees punctured at one address, tapes of $\MGen$, map keys, matrices, a root key, a root string, a ciphertext, an index, a cutoff, a word, a label, a bit, and at most two obfuscated programs. Suppose it builds at most two programs of Definition~\ref{def:fam-programs} from such data and obfuscates them at padding $v_{\rm out}$; draws further data with $\RKey$, $\MGen$, $\tMGen$, the generator and uniform coins; forms a view $\mathrm{View}(\mathbf A,\Omega_0,\mathrm{ct};X)$; and runs $T$ on it. Then, for all large $\lambda$, the procedure is computed by a circuit of size at most $p_*(\lambda)$, counting its advice and its random input bits, and $p_*(\lambda)\le2^{W^4-1}$. Consequently such a circuit is a test of the size allowed in the security clause of Definition~\ref{def:iOplus} at padding $v_{\rm out}$, in Lemma~\ref{lem:trees}(c) at one point of address length at most $W$, and, as a polynomial-size test, in~\ref{H4} for the fine regime and in~\ref{H5}.
\end{lemma}

\begin{proof}
By (P3) all the data have length polynomial in $\lambda$: a tree punctured at one address of length at most $W$ has at most $W+Wu$ bits, a tape or a key at most $S_*$ bits, a matrix $d_H\le W$ bits, the record polynomially many, and an obfuscated program at most $T_O(v_{\rm out})$ bits. The procedure runs in time polynomial in $\lambda$. Indeed, it makes at most $k\le W$ calls to $\MGen$ and $\tMGen$ in all, uses at most $k$ matrices, and makes a fixed number of other draws and tree evaluations; a program of Definition~\ref{def:fam-programs} is written from its data in time polynomial in $\lambda$ (Lemma~\ref{lem:fam-size}); the obfuscator runs in time $T_O(v_{\rm out})$, and an obfuscated program is evaluated in time $T_O(v_{\rm out})$ (Definition~\ref{def:iOplus}); $\RKey$, $\RStr$, $\MGen$, $\tMGen$ and the generator run in polynomial time; and $T$ has size at most $p_T(\lambda)$. A procedure that runs in time $\nu$ on inputs of length at most $\nu$ is computed by a circuit of size polynomial in $\nu$, with its random bits as inputs. The proofs below use finitely many such procedures, each fixed up to its data, so one polynomial $p_*$ bounds them all. Since $W\ge h\ge\log(\lambda+2)$, we have $2^{W^4-1}\ge p_*(\lambda)$ for all large $\lambda$.

For the consequences: Definition~\ref{def:iOplus} allows tests of size $2^{v_{\rm out}^{c_O}}\ge2^{W^4}$, by (P2). Lemma~\ref{lem:trees}(c) at one point of address length $l\le W$ allows tests of size $2^{u^{c_G}}-(l+1)s_g\ge2^{W^4}-(W+1)s_g$, by (P2), and this is at least $2^{W^4-1}$ for large $\lambda$, because $s_g$ is polynomial in $u$, hence in $\lambda$. The last claim holds because $p_*$ is a fixed polynomial.
\end{proof}

\begin{lemma}[One level]\label{lem:fam-step}\leanref{lem:fam-step}
Let $1\le i\le L$. For $\star\in\{\mathrm{reg},\mathrm{dum}\}$, let $P_\star$ be the following randomized test on $k$ keys $\mk_1,\dots,\mk_k$. It draws $\mathbf A\leftarrow\RKey(1^\lambda)$, seeds $\kappa_J,\kappa_0,\kappa_B,\kappa_F$, uniform matrices $H_1,\dots,H_k$, $\Omega_0\leftarrow\Obf(1^{v_{\rm out}},\mathsf R)$ and a uniform $\omega\in\{0,1\}^{m_0}$. It builds $\mathsf E[i,\star]$ from $\kappa_J$ punctured at $i$, the given keys, the matrices $H_j$ and the seeds, and it outputs $T(\mathrm{View}(\mathbf A,\Omega_0,(0^e,\Omega_0(\omega,\mu));\mathsf E[i,\star]))$. Then for all large $\lambda$,
\[
 \bigl|p_i(\mu)-p_{i-1}(\mu)\bigr|\le2\epsout+4e\xi+\bigl|\mathcal H^{\otimes k}(P_{\rm reg}-P_{\rm dum})\bigr| .
\]
The tests $P_{\rm reg}$ and $P_{\rm dum}$ receive the keys alone, and they are procedures of the kind of Lemma~\ref{lem:fam-budget}.
\end{lemma}

\begin{proof}
We show that $|p_i(\mu)-\mathcal H^{\otimes k}P_{\rm reg}|\le\epsout+2e\xi$ and $|p_{i-1}(\mu)-\mathcal H^{\otimes k}P_{\rm dum}|\le\epsout+2e\xi$. The lemma follows by the triangle inequality. We give the first comparison; the second is the same, with $\mathsf G[i-1]$ and $\mathsf E[i,\mathrm{dum}]$.

\emph{Equal functions.} In $\mathcal V_i(\mu)$, let $\mk_j$ be the keys and $H_j$ the matrices that $J(i)$ gives, so that $(\mk_j,V_j)=\MGen(1^\lambda;\varrho_{ij})$, and replace $\mathsf G[i]$ by $\mathsf E[i,\mathrm{reg}]$ built from $\kappa_J$ punctured at $i$, these keys and these matrices. We claim that the two programs compute the same function. At $t=0$ both output $0^{\ell_p}$. At a level $t\ge1$ other than $i$ and $i+1$, both use the same rule, and they use $J$ only at $t$ and $t-1$, where the punctured key gives the exact values. At level $i$ both use the regular rule. Their labels agree on every word, valid or not, also when the trials are exhausted, because the stored keys and matrices are those of $J(i)$. Their validity tests and readouts use the root format and $F_0$ if $i=1$, and $J(i-1)$ and $B(i-1,\cdot)$ if $i\ge2$, which both programs have. At level $i+1$, if $i<L$, both use the dummy rule, which needs no predicate of level $i$. This proves the claim. The other data of the view ($\mathbf A$, $\kappa_0$, $\Omega_0$, $\omega$) and both programs are drawn independently of the coins of the gate obfuscation, and the test that puts the gate obfuscation into the view is of the kind of Lemma~\ref{lem:fam-budget}. So the change costs at most $\epsout$.

\emph{Fresh keys.} After this change the view depends on $\kappa_J$ only through the punctured key $\kappa_J\{i\}$ and the value $J(i)$; the secret key is not part of the view. Consider the procedure that receives a pair $(\kappa',Z)$, splits $Z$ into $k$ tapes $\varrho_j$ and $k$ matrices $H_j$, computes $\mk_j$ by running $\MGen(1^\lambda;\varrho_j)$ and discarding the predicate, and builds the view as above from $\kappa'$, the keys $\mk_j$ and the matrices $H_j$. It is of the kind of Lemma~\ref{lem:fam-budget}. On $(\kappa_J\{i\},J(i))$ it produces the view after the change. On $(\kappa_J\{i\},\U)$, with $\U$ uniform and independent of $\kappa_J$, the keys are independent with law $\mathcal H$, the matrices are uniform, and both are independent of $\kappa_J\{i\}$; so its acceptance probability is $\mathcal H^{\otimes k}P_{\rm reg}$. By Lemma~\ref{lem:trees}(c) at one point of length $e$, the two cases differ by at most $2e\xi$.

Nothing in this proof conditions on the keys. In particular keys that are not well formed in the sense of~\ref{H2} stay in both experiments.
\end{proof}

Lemma~\ref{lem:fam-M} below compares $P_{\rm reg}$ and $P_{\rm dum}$ when at least half of the keys are trap keys. It moves a cutoff through all $U_c$ words at level $i$, and Lemma~\ref{lem:fam-move} is one move. The move needs the labels of level $i$ to be distinct on the valid words, and we state it for fixed data with this property. Fix $1\le i\le L$, a root key $\mathbf A$, a string $\Omega_0$, a ciphertext $\mathrm{ct}$, a seed $\kappa_0$, a key $\kappa_J$ punctured at $i$, keys $\mk_1,\dots,\mk_k$ and matrices $H_1,\dots,H_k$. These data determine the labels $y_i(w)$ at level $i$ (from $\mk_j$ and $H_j$), and the set $\mathcal W_i$ of valid words at level $i$ (from the root format if $i=1$, and from $J(i-1)$, which the punctured key gives, if $i\ge2$). For a gate program $X$ built from these data and from $\kappa_B$ and $\kappa_F$, let
\[
 p(X)=\Pr\bigl[T(\mathrm{View}(\mathbf A,\Omega_0,\mathrm{ct};X))=1\bigr],
\]
over uniform $\kappa_B$ and $\kappa_F$ and the coins of the obfuscator.

\begin{lemma}[One move of the cutoff]\label{lem:fam-move}\leanref{lem:fam-move}
Suppose that $w\mapsto y_i(w)$ is injective on $\mathcal W_i$. Then for all large $\lambda$ and every $0\le a<U_c$,
\[
 \bigl|p(\mathsf C[i,a])-p(\mathsf C[i,a+1])\bigr|\le2\epsout+2(e+\elab)\xi+2(e+c)\xi .
\]
\end{lemma}

\begin{proof}
Let $w_*$ be the word with $\mathrm{int}(w_*)=a$. The two programs differ only at the input $(i,w_*)$, where $\mathsf C[i,a]$ uses the regular rule and $\mathsf C[i,a+1]$ the dummy rule. In each comparison below, the compared programs are drawn independently of the coins of the gate obfuscation, and the tests are of the kind of Lemma~\ref{lem:fam-budget}.

If $w_*\notin\mathcal W_i$, both rules output $(y_i(w_*),F(i,w_*))$ at $(i,w_*)$. So the programs compute the same function, and the difference is at most $\epsout$.

Let now $w_*\in\mathcal W_i$, and put $y_*=y_i(w_*)$, $\tau_{\rm old}=\beta_i(w_*)\oplus B(i,y_*)$ and $\tau_{\rm new}=F(i,w_*)$. So $\mathsf C[i,a]$ outputs $(y_*,\tau_{\rm old})$ at $(i,w_*)$, and $\mathsf C[i,a+1]$ outputs $(y_*,\tau_{\rm new})$.

\emph{Equal functions.} We claim that $\mathsf C[i,a]$ and $\mathsf P[i,w_*,y_*,\tau_{\rm old}]$ compute the same function, and so do $\mathsf C[i,a+1]$ and $\mathsf P[i,w_*,y_*,\tau_{\rm new}]$. At $(i,w_*)$ this holds by the choice of the bits. Off $(i,w_*)$ the programs $\mathsf C[i,a]$ and $\mathsf C[i,a+1]$ agree, so it suffices that $\mathsf C[i,a]$ needs neither $B(i,y_*)$ nor $F(i,w_*)$ at any other input $(t,w)$. It needs $F$ only at $(t,w)\ne(i,w_*)$. It needs $B(t,y)$ at level $t$ for the output on a valid word under the regular rule, with $y=y_t(w)$, and at level $t+1$ for readouts. At level $i$, a valid word $w\ne w_*$ has $y_i(w)\ne y_*$ by injectivity, and an invalid word, or a word under the dummy rule, uses $F$. At a level $t\ne i$ the outputs use $B(t,\cdot)$, and the readouts use $B(t-1,\cdot)$, which is $B(i,\cdot)$ only at level $i+1$, where the dummy rule makes no readout. This proves the claim. The two changes cost at most $\epsout$ each.

\emph{The old bit.} In $\mathsf P[i,w_*,y_*,\tau_{\rm old}]$ the view depends on $\kappa_B$ only through $\kappa_B$ punctured at $(i,y_*)$ and the bit $B(i,y_*)$. Indeed, $\beta_i(w_*)$ applies the table of $w_*$ to the readouts of its two operands, which use $F_0$ and $\kappa_0$ if $i=1$, and $B(i-1,\cdot)$, given by the punctured key, if $i\ge2$. The address $(i,y_*)$ is fixed by the data, independently of $\kappa_B$. A procedure that receives the punctured key and a bit $Z$, computes $\beta_i(w_*)$, punctures a fresh $\kappa_F$ at $(i,w_*)$ and builds the view with $\tau=\beta_i(w_*)\oplus Z$ is of the kind of Lemma~\ref{lem:fam-budget}. By Lemma~\ref{lem:trees}(c) at one point of length $e+\elab$, replacing $B(i,y_*)$ by a uniform bit costs at most $2(e+\elab)\xi$. Then $\tau$ is uniform and independent of both punctured keys and of the data.

\emph{The new bit.} In $\mathsf P[i,w_*,y_*,\tau_{\rm new}]$ the view depends on $\kappa_F$ only through $\kappa_F$ punctured at $(i,w_*)$ and the bit $F(i,w_*)=\tau_{\rm new}$. In the same way, replacing this bit by a uniform bit costs at most $2(e+c)\xi$.

Both sides are now $\mathsf P[i,w_*,y_*,\tau]$ with independent punctured keys of uniform $\kappa_B$ and $\kappa_F$ and an independent uniform bit $\tau$, so they have the same law. Adding the four costs gives the bound.
\end{proof}

\begin{lemma}[Products with many trap keys]\label{lem:fam-M}\leanref{lem:fam-M}
Let $1\le i\le L$, and let $\mathcal Q=\mathcal Q_1\otimes\cdots\otimes\mathcal Q_k$ with every $\mathcal Q_j\in\{\mathcal H,\mathcal T\}$ and at least $\lceil k/2\rceil$ factors equal to $\mathcal T$. Then for all large $\lambda$, with the tests of Lemma~\ref{lem:fam-step},
\[
 \bigl|\mathcal Q(P_{\rm reg}-P_{\rm dum})\bigr|\le\Lambda_M=k\zeta+\etacol+2\epsout+U_c\bigl(2\epsout+2(e+\elab)\xi+2(e+c)\xi\bigr).
\]
\end{lemma}

\begin{proof}
Draw the keys from $\mathcal Q$. The tests $P_{\rm reg}$ and $P_{\rm dum}$ draw $\mathbf A$, $\kappa_0$, $\kappa_J$, the matrices, $\Omega_0$ and $\omega$ with the same law, so we may draw these data once for both. Then $\mathcal Q(P_{\rm reg}-P_{\rm dum})$ is the expectation over the keys and these data of $p(\mathsf E[i,\mathrm{reg}])-p(\mathsf E[i,\mathrm{dum}])$, in the notation of Lemma~\ref{lem:fam-move}, with $\mathrm{ct}=(0^e,\Omega_0(\omega,\mu))$ and $\kappa_J$ punctured at $i$.

\emph{The bad event.} Let $\mathsf{Bad}$ be the event that some key drawn from $\mathcal T$ is not well formed or not injective on its ordinary inputs, or that $w\mapsto y_i(w)$ is not injective on $\mathcal W_i$. By~\ref{H2}, the first part has probability at most $k\zeta$. By Lemma~\ref{lem:fam-valid}, $\mathcal W_i$ has at most $A_c$ elements and is determined by the root format or by $J(i-1)$, so by data independent of the matrices. The matrices are uniform and independent of the keys and of $\kappa_J$. Outside the first part, the at least $\lceil k/2\rceil$ trap keys are well formed and injective on their ordinary inputs. So by Lemma~\ref{lem:fam-trials}(d), given the keys and $\mathcal W_i$, the second part has probability at most $\etacol$. The difference of the two acceptance probabilities lies in $[-1,1]$, so $\mathsf{Bad}$ contributes at most $k\zeta+\etacol$ to the expectation. The event does not involve $\kappa_B$, $\kappa_F$ or the coins of the gate obfuscation, so these stay uniform given the data.

\emph{Outside $\mathsf{Bad}$.} Fix data outside $\mathsf{Bad}$. The program $\mathsf C[i,0]$ uses the regular rule on every word at level $i$, so it computes the same function as $\mathsf E[i,\mathrm{reg}]$. The program $\mathsf C[i,U_c]$ uses the dummy rule on every word at level $i$, so it computes the same function as $\mathsf E[i,\mathrm{dum}]$; at $i=1$ the seed $\kappa_0$ that $\mathsf C[1,U_c]$ stores is not used. These two changes cost at most $\epsout$ each, by Definition~\ref{def:iOplus} and Lemma~\ref{lem:fam-budget}. The $U_c$ moves from $\mathsf C[i,0]$ to $\mathsf C[i,U_c]$ cost at most $U_c\bigl(2\epsout+2(e+\elab)\xi+2(e+c)\xi\bigr)$, by Lemma~\ref{lem:fam-move}. These bounds hold for every such fixing, with one threshold, so they hold for the expectation outside $\mathsf{Bad}$. Adding the contribution of $\mathsf{Bad}$ gives $\Lambda_M$.
\end{proof}

\begin{lemma}[Back to honest keys]\label{lem:fam-expand}\leanref{lem:fam-expand}
Let $1\le i\le L$. For $1\le d\le k$, let $\gamma_d$ be the largest value of $|\Delta^{\otimes d}P'|$ over the tests $P'$ on $d$ keys obtained from $P_{\rm reg}$ or $P_{\rm dum}$ by fixing $k-d$ of the key arguments to arbitrary keys, the $d$ free arguments keeping their order. Then for all large $\lambda$,
\[
 \bigl|\mathcal H^{\otimes k}(P_{\rm reg}-P_{\rm dum})\bigr|\le3^k\Lambda_M+2\sum_{k/2<d\le k}\binom kd\gamma_d .
\]
Moreover, for all large $\lambda$: in case~(a) of Theorem~\ref{thm:I}, where $k=1$, $\gamma_1\le\etaH\le2^{-3e}$; in case~(b), $\gamma_d\le2^{-(3h-2)d}$ for every $1\le d\le k$ (Lemma~\ref{lem:fam-S}).
\end{lemma}

\begin{proof}
Since $\mathcal H=\mathcal T+\Delta$, multilinearity gives
\[
 \mathcal H^{\otimes k}=\sum_{S\subseteq[k]}\ \bigotimes_{j=1}^k\mathcal R_j^S,\qquad
 \mathcal R_j^S=\Delta\ (j\in S),\quad \mathcal R_j^S=\mathcal T\ (j\notin S).
\]
We apply each term to $P_{\rm reg}-P_{\rm dum}$ and write $d=|S|$.

Let $d\le k/2$. Expanding each factor $\Delta=\mathcal H-\mathcal T$ writes the term as a sum, with signs, of $2^d$ products of laws, each with at least $k-d\ge\lceil k/2\rceil$ factors $\mathcal T$. By Lemma~\ref{lem:fam-M} each contributes at most $\Lambda_M$. Summing over all such $S$ gives at most $\Lambda_M\sum_{d\le k/2}\binom kd2^d\le3^k\Lambda_M$.

Let $d>k/2$. The term is the expectation, over independent keys $x$ from $\mathcal T$ in the positions outside $S$, of $\Delta^{\otimes d}P_{\rm reg}(\cdot,x)-\Delta^{\otimes d}P_{\rm dum}(\cdot,x)$, where the free positions are those of $S$. Each of the two terms is at most $\gamma_d$ in absolute value, so the term is at most $2\gamma_d$. Summing over $S$ gives the second part of the bound.

For the bounds on $\gamma_d$, a test $P'$ is $P_{\rm reg}$ or $P_{\rm dum}$ with at most $k$ keys fixed, so it is a procedure of the kind of Lemma~\ref{lem:fam-budget}, of size at most $p_*(\lambda)$. In case~(a), $k=1$, no argument is fixed, and $P'$ receives the key alone. By~\ref{H4} in the fine regime (Definition~\ref{def:hlm-fine}), for the polynomial $p_*$, we get $|\Delta P'|\le\etaH\le2^{-3e}$ for all large $\lambda$. In case~(b), Lemma~\ref{lem:fam-S} with the polynomial $p_*$ gives $|\Delta^{\otimes d}P'|\le2^{-(3h-2)d}$.
\end{proof}

\begin{lemma}[The root]\label{lem:fam-root}\leanref{lem:fam-root}
For all large $\lambda$,
\[
 \bigl|p_0(0)-p_0(1)\bigr|\le2\bigl(\zetaout+\delta_0+2^{m_0-\ell_0+1}+\epsout+2(\ell_0-1)\xi\bigr).
\]
\end{lemma}

\begin{proof}
Fix a bit $\mu$. We change $\mathcal V_0(\mu)$ in four steps into a law that does not depend on $\mu$, at a total cost of $\zetaout+\delta_0+2^{m_0-\ell_0+1}+\epsout+2(\ell_0-1)\xi$. Adding the costs for $\mu=0$ and $\mu=1$ gives the lemma. Recall that $\mathsf G[0]$ contains neither $\mathbf A$ nor $\kappa_0$.

\emph{The challenge.} Replace $\mathrm{ct}=(0^e,\Omega_0(\omega,\mu))$ by $(0^e,\mathsf R(\omega,\mu))=(0^e,z,\mu\oplus F_0(z),0^{\ell_p-\ell_0})$ with $z=\RStr(\mathbf A,\omega)$, and keep $\Omega_0$ in $pk$ and $evk$. The two views differ only if $\Omega_0$ errs on some input, which for fixed $\mathbf A$ and $\kappa_0$ has probability at most $\zetaout$ by the correctness clause of Definition~\ref{def:iOplus}.

\emph{The root string.} Replace $z$ by a uniform $z\in\{0,1\}^{\ell_0-1}$, independent of $\mathbf A$ and of everything else. The view is now computed from $(\mathbf A,z)$ and independent data by a procedure of the kind of Lemma~\ref{lem:fam-budget}, which draws the seeds, builds $\mathsf R$ and $\mathsf G[0]$, obfuscates them, and forms the challenge from $z$; it needs no preimage of $z$. By~\ref{H5} for the polynomial $p_*$, this costs at most $\delta_0$.

\emph{The punctured root.} Replace $\mathsf R$ by $\mathsf R[z]$ in $\Omega_0$, the same string in $pk$ and in $evk$, and keep the bit $\mu\oplus F_0(z)$ computed with the full tree. Fix $\mathbf A$ and $z$. If $z$ is not of the form $\RStr(\mathbf A,\omega)$, then $\mathsf R$ evaluates $F_0$ only at addresses other than $z$, where the punctured key is exact; so $\mathsf R$ and $\mathsf R[z]$ compute the same function. Both have $m_0+1$ inputs and $\ell_p$ outputs and are padded to total size exactly $v_{\rm out}$ (Section~\ref{sec:fam-thm-i-con}), so the security clause of Definition~\ref{def:iOplus} applies to them, and the change costs at most $\epsout$. Here the auxiliary data ($\kappa_0$, the gate obfuscation, $\mathbf A$, $z$ and the challenge bit) are drawn independently of the coins of the root obfuscation. For each $\mathbf A$ at most $2^{m_0}$ strings have the form $\RStr(\mathbf A,\omega)$, so the uniform $z$ is one of them with probability at most $2^{m_0-\ell_0+1}$; there we bound the difference by $1$. The replacement is made for every $z$.

\emph{The missing bit.} The view now depends on $\kappa_0$ only through $\kappa_0$ punctured at $z$ and the bit $F_0(z)$. For each fixed $z$, which is independent of $\kappa_0$, a procedure that receives the punctured key and a bit $Z$ and builds the view with challenge bit $\mu\oplus Z$ is of the kind of Lemma~\ref{lem:fam-budget}. By Lemma~\ref{lem:trees}(c) at one point of length $\ell_0-1$, replacing $F_0(z)$ by a uniform bit costs at most $2(\ell_0-1)\xi$, also after averaging over $z$.

The challenge bit is now uniform and independent of the rest of the view, so the law of the view does not depend on $\mu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:I}]
The syntax, the lengths, the running times and compactness follow from Construction~\ref{con:fam-fhe}, Lemma~\ref{lem:fam-size} and the paragraphs after the construction. Correctness is Lemma~\ref{lem:fam-correct} with the estimates that follow it. It remains to prove security. Let $T$ be an adversary, with size at most $p_T(\lambda)$.

Put
\begin{equation}\label{eq:fam-Gamma}
 \Gamma=2\epsout+4e\xi+3^k\Lambda_M+2\sum_{k/2<d\le k}\binom kd\bar\gamma_d,
\end{equation}
with $\bar\gamma_1=2^{-3e}$ in case~(a) and $\bar\gamma_d=2^{-(3h-2)d}$ in case~(b). By Lemmas~\ref{lem:fam-step} and~\ref{lem:fam-expand}, for all large $\lambda$, $|p_i(\mu)-p_{i-1}(\mu)|\le\Gamma$ for every $1\le i\le L$ and both bits. We add these bounds over the $L$ levels for each bit, and use Lemma~\ref{lem:fam-root} between the two views at level $0$:
\begin{equation}\label{eq:fam-total}
 \bigl|p_L(0)-p_L(1)\bigr|\le2L\Gamma+2\bigl(\zetaout+\delta_0+2^{m_0-\ell_0+1}+\epsout+2(\ell_0-1)\xi\bigr).
\end{equation}
The second term is negligible: by~\ref{H5}, $\delta_0$ is negligible and at least $2^{m_0-\ell_0+1}$, and $\zetaout,\epsout,\xi\le2^{1-W^4}$ with $\ell_0\le W$ and $W\ge h$. In case~(b), $2L\Gamma$ is negligible by Lemma~\ref{lem:fam-q}(d) in Section~\ref{sec:fam-thm-i-coarse}. In case~(a), $k=1$, and we bound the terms of $2L\Gamma$ with $L<2^e$.
\begin{itemize}
\item The terms with $\epsout$ or $\xi$ add up to at most $2^{e+c+7+\log W-W^4}$, since $\epsout\le2^{1-W^4}$, $\xi\le2^{-W^4}$ and $e,\ell_p,c\le W$. This is at most $2^{-h^3}$ for large $\lambda$, because $e+c\le W$ and $W\ge h$.
\item $2L\cdot3k\zeta\le6\cdot2^{-2e}$ and $2L\cdot2\bar\gamma_1\le4\cdot2^{-2e}$, since $\zeta\le2^{-3e}$ (Definition~\ref{def:hlm-fine}).
\item With $k=1$ we have $b_{\rm acc}=1+r$, $A_c=2^{2r+8}$ and $\lceil k/2\rceil=1$, and $2^{-K}+2^{1-s}\le2^{1-K}$. With $r\le K/16$ this gives $\etacol\le2^{4r+16-K}\le2^{16-3K/4}$, so $2L\cdot3\etacol\le6\cdot2^{16-K/2}$, since $e\le K/4$.
\end{itemize}
Each of these is negligible, since $e/\log\lambda\to\infty$ and $K\ge4e$. So in both cases the advantage of $T$ is negligible. Since $p_T$ was an arbitrary polynomial, the scheme is IND-CPA secure against non-uniform polynomial-size adversaries. The proof uses only Definitions~\ref{def:iOplus} and~\ref{def:prgplus} and properties~\ref{H1} to~\ref{H5}; it assumes no security of a key encrypted under itself or under a chain of keys.
\end{proof}

\begin{remark}[The security proof for the host form]\label{rem:fam-host-security}\leanref{rem:fam-host-security}
The scheme of Remark~\ref{rem:I-host} is in case~(a), with $k=1$, padding $v\ge V_H$, and a gate that evaluates the clear circuit $P_t$ of each level, sampled by $\mathsf{Smp}$ from a tape in $J(t)$, at the $s$ trial inputs. Its security follows from the proof above with three changes.
\begin{enumerate}[label=(\roman*)]
\item The programs of Definition~\ref{def:fam-programs} are built from the gate of Remark~\ref{rem:I-host}. In $\mathsf E[i,\star]$, $\mathsf C[i,a]$ and $\mathsf P[i,w_*,y_*,\tau]$, a stored clear circuit takes the place of the stored key at level $i$, and is used only by forward evaluation at the $s$ trial inputs. As in Remark~\ref{rem:I-host}, every program that the scheme or the proof obfuscates is given to the obfuscator as its typed padding at $v$, with $w=\lfloor v/3\rfloor$ inputs, $w$ outputs and $v-2w$ gates, and the obfuscation is encoded as the map keys are. This needs total size at most $w$, which Lemma~\ref{lem:fam-host-size} gives and which takes the place of (P1); (P2) and (P3) follow from the premises of Remark~\ref{rem:I-host} and Lemma~\ref{lem:fam-params}.
\item $\mathcal H$ and $\mathcal T$ are the laws of the clear circuits from $\mathsf{Smp}$, with the predicate discarded, and from $\mathsf{tSmp}$. Lemmas~\ref{lem:fam-budget}, \ref{lem:fam-step}, \ref{lem:fam-move}, \ref{lem:fam-M} and~\ref{lem:fam-root}, and the expansion in Lemma~\ref{lem:fam-expand}, hold with the same proofs, with~\ref{H2} for the clear circuits. Each comparison in them that uses Definition~\ref{def:iOplus} (the equal-function changes in Lemmas~\ref{lem:fam-step}, \ref{lem:fam-move} and~\ref{lem:fam-M}, and the punctured root in Lemma~\ref{lem:fam-root}) now compares the typed paddings of two programs of the same kind that compute the same function. A typed padding computes the program on its first inputs and outputs $0$ on its extra outputs, so the two typed paddings again compute the same function, and both have $w$ inputs, $w$ outputs and total size $v$. So the security clause applies to each such pair, as in the default form.
\item The bound $\gamma_1\le\etaH$ in Lemma~\ref{lem:fam-expand} comes from the host form of~\ref{H4} (Remark~\ref{rem:hlm-relative}) instead of~\ref{H4}. For $\star\in\{\mathrm{reg},\mathrm{dum}\}$, the test $P_\star$ draws all its data independently of its input circuit, obfuscates the typed padding at $v$ of $\mathsf E[i,\star]$ with that circuit inserted, encodes the result as the map keys are, and applies a fixed procedure of polynomial size to it and to the data. Fix the data. Then $\mathsf E[i,\star]$, as a function of the inserted circuit, is a host admissible at $(v,C)$: it is deterministic; it uses the circuit only by forward evaluations at the trial inputs of level $i$, and no predicate of level $i$, since level $i+1$ uses the dummy rule or does not exist; its other data are fixed independently of the sampler's tape; and every substitution of a clear circuit of total size at most $C$, with $K+1$ inputs and $\ell+1$ outputs, gives a program of total size at most $w$ (Lemma~\ref{lem:fam-host-size}). So, for the circuit drawn from $\mathsf{Smp}$ and from $\mathsf{tSmp}$, the fixed procedure receives exactly the two laws that the host form compares, with the fixed data as side data independent of the tape. The host form gives $|\Delta P_\star|\le\etaH$ for each fixing, hence after averaging, and $\gamma_1\le\etaH\le2^{-3e}$.
\end{enumerate}
\end{remark}

\subsection{The coarse regime}\label{sec:fam-thm-i-coarse}

In the coarse regime (Definition~\ref{def:hlm-coarse}) a single key hides only up to the inverse-polynomial gap $2^{-3h}$, but against tests of size $2^Y$, which exceeds every polynomial. Case~(b) of Theorem~\ref{thm:I} therefore uses $k=64q$ maps per level. Lemma~\ref{lem:fam-expand} reduces the gap at one level to the products $\Delta^{\otimes d}$ with $d>k/2$, and Lemma~\ref{lem:fam-S} below bounds each of them by $2^{-(3h-2)d}$. Since $d>k/2=32q$ and $e=hq$, the sum of these bounds with the binomial coefficients is much smaller than $2^{-e}$. The proof never compares the law of $k$ honest keys with the law of $k$ trap keys. Lemma~\ref{lem:fam-q} fixes $q$ and gives the numerical estimates that the proof of Theorem~\ref{thm:I} uses.

Throughout this subsection $\Pi$ is $Y$-weakly hidden (Definition~\ref{def:hlm-coarse}). So $Y$ is nondecreasing and computable in polynomial time with $Y/h\to\infty$, $K\ge h$, $\ell\le K+3$ and $r\le K/16$, and $\Pi$ has errors with $\zeta\le2^{-Y}$, $\eta\le2^{1-h}$ and $\etaH\le2^{-3h}$, the last against tests of size at most $2^Y$. We write $b=\lceil\log(h+2)\rceil$.

\begin{lemma}[The number of maps]\label{lem:fam-q}\leanref{lem:fam-q}
Let $q$ be a positive integer function of $\lambda$, computable in time polynomial in $\lambda$, with $q\to\infty$, $q\le b$, and
\begin{equation}\label{eq:fam-Q}
 2^{17}q^2h\le Y\qquad\text{for all large }\lambda. \tag{Q}
\end{equation}
For example, for a positive integer $Y$ take $q=\max\{1,\min(b,\lfloor(Y/(2^{17}h))^{1/2}\rfloor)\}$, which is computed by comparing $2^{17}hj^2$ with $Y$ for the integers $1\le j\le b$. Put $k=64q$ and $e=hq$. Then for all large $\lambda$:
\begin{enumerate}[label=(\alph*)]
\item $e/\log\lambda\to\infty$, $k\to\infty$, and $18k^2h\le Y$;
\item $\eta_{\rm lab}\le2^{-e}$ in Lemma~\ref{lem:fam-correct};
\item $\etacol\le2^{-kK/16}$ in Lemma~\ref{lem:fam-trials};
\item the quantity $2L\Gamma$ of~\eqref{eq:fam-Gamma} is negligible when $\bar\gamma_d=2^{-(3h-2)d}$, $\epsout\le2^{1-W^4}$ and $\xi\le2^{-W^4}$.
\end{enumerate}
\end{lemma}

In the example, both $b$ and $\lfloor(Y/(2^{17}h))^{1/2}\rfloor$ tend to infinity, so $q\to\infty$, and the clip at $1$ is not used for large $\lambda$; then $q^2\le Y/(2^{17}h)$, which is~\eqref{eq:fam-Q}. In general the compiler takes $q$ as given.

\begin{proof}
(a) We have $e/h=q\to\infty$ and $h/\log\lambda\to1$, and $k=64q\to\infty$. Also $18k^2h\le32k^2h=2^{17}q^2h\le Y$ by~\eqref{eq:fam-Q}.

(b) Recall $\pi=\zeta+2^{-s}+\eta$ and $\eta_{\rm lab}=2^k\pi^{\lfloor k/32\rfloor+1}$ from Lemma~\ref{lem:fam-correct}. Since $s=8K\ge h$ and $Y\ge h$ for large $\lambda$, $\pi\le2^{-Y}+2^{-8K}+2^{1-h}\le2^{2-h}$. With $\lfloor k/32\rfloor=2q$ and $h\ge68$,
\[
 \eta_{\rm lab}\le2^{64q}\pi^{2q+1}\le2^{64q}\bigl(2^{2-h}\bigr)^{2q}=2^{-q(2h-68)}\le2^{-hq}=2^{-e}.
\]

(c) Since $\ell\le K+3$ and $r\le K/16$, we have $b_{\rm acc}=k+kr+\ell\lfloor k/32\rfloor\le k+kK/16+(K+3)k/32$. Also $\lceil k/2\rceil=k/2$, $\binom{A_c}2\le A_c^2/2=2^{4b_{\rm acc}+11}$, and $2^{-K}+2^{1-8K}\le2^{1-K}$. So
\[
 \log\etacol\le4b_{\rm acc}+11+\tfrac k2(1-K)\le11+\tfrac{39}8k-\tfrac18kK\le-\tfrac1{16}kK
\]
as soon as $K\ge96$, since $k\ge64$ gives $11/k+39/8<6$. This holds for large $\lambda$, because $K\ge h$.

(d) We have $L<2^{hq}$, $3^k\le2^{2k}$, $k\le W$ and $e+c\le W$. We bound the four groups of terms of $2L\Gamma$.
\begin{itemize}
\item The terms with $\epsout$ or $\xi$ add up to at most $2^{hq+2k+c+7+\log W-W^4}\le2^{3W+7+\log W-W^4}$, which is at most $2^{-h^3}$ for large $\lambda$.
\item $2L\cdot3^kk\zeta\le2^{1+hq+2k+\log k-Y}$. Since $Y\ge32k^2h$ by~\eqref{eq:fam-Q} and $hq=kh/64$, the exponent is at most $-k^2h$ for large $\lambda$.
\item By~(c), $2L\cdot3^k\etacol\le2^{1+hq+2k-kK/16}=2^{1+hq+128q-4qK}\le2^{1-hq}$, where the last step uses $4K\ge2h+128$, which holds when $K\ge h\ge64$.
\item Since $2^{-(3h-2)}<1$, the sum over $d>k/2$ is at most $2^k\cdot2^{-(3h-2)k/2}$, so $2L\cdot2\sum_{d>k/2}\binom kd\bar\gamma_d\le2^{2+hq+k-(3h-2)k/2}=2^{2+128q-95hq}$.
\end{itemize}
Each bound tends to $0$ faster than every inverse polynomial, since $hq=e$, $e/\log\lambda\to\infty$ and $W\ge h$.
\end{proof}

The form of Definition~\ref{def:fam2}(a) (row~4 of Table~\ref{tab:forms}) is the one form that uses case~(b) of Theorem~\ref{thm:I}. The next remark checks that the number of maps chosen for it satisfies Lemma~\ref{lem:fam-q}.

\begin{remark}[The number of maps for row~4]\label{rem:q-run}\leanref{rem:q-run}
For the form of Definition~\ref{def:fam2}(a), with its rational $\delta=r_0/s_0$ in lowest terms and its nondecreasing unbounded function $\rho\ge1$, Theorem~\ref{thm:F2}(a) uses $j_0=\min\{j\ge64:2^{(s_0-r_0)j}\ge h\}$, $n=2^{2s_0j_0}$, $H(n)=2^{72}n^{(1-\delta)/2}$, and gives a $Y_\star$-weakly hidden map with $Y_\star=H(n)\min(h,\lfloor\sqrt{\rho(n)}\rfloor)$. It uses $k=64q_\parallel$ maps per level, where
\[
 q_\parallel=\max\{1,\min(b,\lfloor\rho(n)^{1/8}\rfloor)\}.
\]
It satisfies the hypotheses of Lemma~\ref{lem:fam-q} at $Y=Y_\star$, with~\eqref{eq:fam-Q} for every $\lambda$.
\end{remark}

\begin{proof}
Here $n^{(1-\delta)/2}=2^{(s_0-r_0)j_0}\ge h$. By the minimality of $j_0$, $2^{(s_0-r_0)j_0}\le\max(2^{64(s_0-r_0)},2^{s_0-r_0}h)$, so $n=(2^{(s_0-r_0)j_0})^{2s_0/(s_0-r_0)}$ is polynomial in $h$. So $\rho(n)$ is computed in time polynomial in $h$, and integer roots by bisection give $q_\parallel$ and $Y_\star$ in time polynomial in $\lambda$. By its definition, $1\le q_\parallel\le b$. As $\lambda$ grows, $b\to\infty$ and $n\to\infty$, so $\rho(n)\to\infty$ and $q_\parallel\to\infty$.

For~\eqref{eq:fam-Q}, we first show $b^2\le8h$. Since $h\ge2$, $b\ge2$ and $h\ge2^{b-1}-1\ge2^{b-2}$. Also $b^2\le2^{b+1}$, which holds at $b=2,3$ and passes from $b$ to $b+1$ for $b\ge3$ since $(b+1)^2/b^2\le16/9<2$. So $b^2\le8h$, and $q_\parallel^2\le8h$. Next, $q_\parallel^8\le\rho(n)$, also when $q_\parallel=1$, because $\rho(n)\ge1$; so $q_\parallel^2\le q_\parallel^4\le\lfloor\sqrt{\rho(n)}\rfloor$. Hence $q_\parallel^2\le8\min(h,\lfloor\sqrt{\rho(n)}\rfloor)$, and
\[
 Y_\star\ge2^{72}h\min(h,\lfloor\sqrt{\rho(n)}\rfloor)\ge2^{69}q_\parallel^2h\ge2^{17}q_\parallel^2h .\qedhere
\]
\end{proof}

The last lemma of this subsection bounds the products $\Delta^{\otimes d}$ for tests of polynomial size, which is what Lemma~\ref{lem:fam-expand} needs. Its proof turns a test on $d$ keys into a test on $d-1$ keys that estimates the gap on the first key by sampling, at a cost of about $2^{-3h}$ per step; the tests grow to size about $2^{16k^2h}$, which the cap $2^Y$ allows by Lemma~\ref{lem:fam-q}(a).

\begin{lemma}[Signed products]\label{lem:fam-S}\leanref{lem:fam-S}
Let $q$ be as in Lemma~\ref{lem:fam-q}, and $k=64q$. For every polynomial $p$, for all large $\lambda$, for every $1\le d\le k$ and every randomized test of size at most $p(\lambda)$, with acceptance function $P$ on $d$ keys,
\[
 \bigl|\Delta^{\otimes d}P\bigr|\le2^{-(3h-2)d}.
\]
Here the size of a randomized test counts its gates, its advice bits and its random input bits.
\end{lemma}

\begin{proof}
Put $\gamma=2^{2-3h}$, $m=16kh$ and $N=2^m$. Starting from $P_d=P$, we define tests $P_{d-1},\dots,P_1$, where $P_l$ acts on $l$ keys and has size $S_l$, and we put $B_l=|\Delta^{\otimes l}P_l|$.

\emph{One step.} Let $2\le l\le d$. On a list $x$ of $l-1$ keys, $P_{l-1}$ draws $N$ independent pairs $(X_t,X'_t)$ with $X_t\sim\mathcal H$ and $X'_t\sim\mathcal T$, by running $\MGen$ (discarding the predicate) and $\tMGen$ with fresh coins. It runs $P_l$ on $(X_t,x)$ and on $(X'_t,x)$ with fresh coins, with output bits $o_t$ and $o'_t$, and puts $Z=\sum_t(o_t-o'_t)$. It clips $2^{m-1}+2^{3h-2}Z$ to the interval $[0,N]$, draws a uniform $m$-bit integer, and accepts if that integer is below the clipped value. So, given $Z$, it accepts with probability $\min\{1,\max\{0,\frac12+Z/(\gamma N)\}\}$.

Let $g(x)=\mathcal H[P_l(\cdot,x)]-\mathcal T[P_l(\cdot,x)]$, where the first argument is integrated. With $x$ fixed, $P_l(\cdot,x)$ is a test on one key; we show below that its size is at most $2^Y$. Then $|g(x)|\le\etaH\le\gamma/4$ by~\ref{H4}. The quantity $Z/N$ is the mean of $N$ independent variables in $[-1,1]$ with mean $g(x)$, so $\mathbb E|Z/N-g(x)|\le N^{-1/2}=2^{-8kh}$. The point $\frac12+g(x)/\gamma$ lies in $[\frac14,\frac34]$, and clipping to $[0,1]$ does not increase the distance to it. Hence, for every $x$, since $3h-2\le2kh$,
\[
 \Bigl|P_{l-1}(x)-\tfrac12-\frac{g(x)}{\gamma}\Bigr|\le\frac{2^{-8kh}}{\gamma}\le2^{-6kh}.
\]
Now $\Delta^{\otimes l}P_l=\Delta^{\otimes(l-1)}g$, and $g=\gamma\bigl(P_{l-1}-\frac12-\epsilon\bigr)$ with $|\epsilon|\le2^{-6kh}$. Since $l-1\ge1$, $\Delta^{\otimes(l-1)}$ vanishes on constants and $|\Delta^{\otimes(l-1)}\epsilon|\le2^{l-1}2^{-6kh}$. So
\[
 B_l\le\gamma B_{l-1}+\gamma2^{l-1}2^{-6kh}.
\]
Also $B_1\le\etaH\le\gamma/4$ by~\ref{H4}, applied to $P_1$.

\emph{Sizes.} Each pair costs two copies of $P_l$, one run each of $\MGen$ and $\tMGen$, and one addition to a counter of $m+3h+5$ bits. With the final clipping and comparison, $S_{l-1}\le C\,2^m(S_l+p_1(\lambda))$ for a constant $C\ge1$ and a polynomial $p_1$ that depend only on the fixed algorithms. Choose a constant $c_0$ with $2^{c_0h}\ge p(\lambda),p_1(\lambda),kS_*$ for all large $\lambda$; here $S_*$, which bounds the width of a key, is polynomial. With $\sigma_l=\max\{S_l,2^{c_0h}\}$ we get $\sigma_{l-1}\le2C\,2^{16kh}\sigma_l$, and after at most $k$ steps from $\sigma_d\le2^{c_0h}$,
\[
 \log\sigma_l\le c_0h+16k^2h+k\log(2C)\le17k^2h
\]
for large $\lambda$, since $k\to\infty$. Fixing a list $x$ of at most $k$ keys as advice adds at most $kS_*\le\sigma_l$ bits. So every test $P_l(\cdot,x)$ has size at most $2\sigma_l\le2^{18k^2h}\le2^Y$, by Lemma~\ref{lem:fam-q}(a), for all $d$ and $l$ at once. These large tests are used only in~\ref{H4}.

\emph{Unrolling.} Since $\gamma<1$,
\[
 B_d\le\gamma^{d-1}B_1+\sum_{l=2}^d\gamma^{d-l+1}2^{l-1}2^{-6kh}\le\tfrac14\gamma^d+k2^k2^{-6kh}.
\]
For $d\le k$ we have $k2^k2^{-6kh}\le k2^k2^{-6kh}\gamma^{d-k}=\gamma^d\cdot k2^{-k(3h+1)}$, and $k2^{-k(3h+1)}\le\frac34$ for large $\lambda$. So $B_d\le\gamma^d=2^{-(3h-2)d}$. The thresholds depend only on $p$ and on the fixed algorithms, not on $d$ or on the test.
\end{proof}

\providecommand{\Ser}{\mathsf{Ser}}
\providecommand{\Gen}{\mathsf{G}}
\providecommand{\ellst}{\ell_{\mathrm{st}}}
\providecommand{\Ccl}{C_{\mathrm{cl}}}
\providecommand{\uP}{u_{\mathrm{P}}}
\providecommand{\bmap}{b_{\mathrm{map}}}
\providecommand{\Nx}{\mathcal{N}_X}

\section{The forms of rows 1 to 3: the generator, the root and a fine map}\label{sec:fam-f1}

This section proves Theorem~\ref{thm:F1}. Each form of Definition~\ref{def:fam1}, that is, each of rows~1 to~3 of Table~\ref{tab:forms}, gives the three inputs of Theorem~\ref{thm:I}: a generator with exponential security (Definition~\ref{def:prgplus}), the short root of~\ref{H5}, and, together with an obfuscator as in Definition~\ref{def:iOplus}, a fine hidden lossy map (Definition~\ref{def:hlm-fine}). One step needs a long argument: the hiding condition~\ref{H4}, which compares the obfuscations of two clear maps. Appendix~\ref{app:hlm} proves it (Lemmas~\ref{lem:hlm-1a}, \ref{lem:hlm-1b} and~\ref{lem:hlm-1c}). The clear maps also use three objects that Appendix~\ref{app:hlm} defines, the seeded permutations, the mask widths and the base counts, with the properties listed in Section~\ref{sec:f1-map}. We prove everything else here.

Section~\ref{sec:f1-params} fixes the parameters and states the theorem. Section~\ref{sec:f1-prg} builds a stretch from LPN samples and iterates it into the generator. Section~\ref{sec:f1-root} collects the properties of the parameters and shows that the stretch at the main dimension gives the root. Section~\ref{sec:f1-map} defines the map and proves~\ref{H1}--\ref{H4}, and Section~\ref{sec:f1-proof} completes the proof.

\subsection{The forms, the parameters and the theorem}\label{sec:f1-params}

\paragraph{Setup.} Throughout this section $X$ is one of the forms (a), (b), (c) of Definition~\ref{def:fam1}, in one of the variants it allows, with all its constants fixed before $\lambda$. These are rows~1, 2 and~3 of Table~\ref{tab:forms}. Each is a statement $\LPNt{p}{M_X}{2^{H_X}}{2^{-H_X}}$ of Definition~\ref{def:lpn} about the dimension $n$. With $x=\lceil\log n\rceil$:
\begin{itemize}
\item[(a)] $p=n^{-\delta}$ for a rational $\delta=r_0/s_0\in(0,1)$ in lowest terms; $M_X(n)=n^d$ for each fixed integer $d\ge1$; and $H_X(n)=\lfloor\kappa n^{1-\delta}/x\rfloor$ for a rational $\kappa\in(0,1/1024]$. We use $d=2$ for the generator, and also $d=B_*+2$ in Appendix~\ref{app:hlm}, with $B_*$ as in the schedule below.
\item[(b)] $p=n^{-\delta}$ as in (a); $M_X(n)=2^{g(n)}$; and $H_X(n)=\lfloor2^{64}n^{1-\delta}/g(n)\rfloor$, where $g$ is one of the schedules (i) $\lceil n^\tau\rceil$ with a rational $0<\tau<(1-\delta)/2$, (ii) $\lceil x^d\rceil$ with a rational $d>1$, (iii) $\lceil n^{(1-\delta)/2}/f\rceil$ with $f=\max\{1,\lceil\log x\rceil\}$.
\item[(c)] $p=2^{-16}$; $M_X(n)=2^{G(n)}$; and $H_X(n)=\lfloor2^{64}n/G(n)\rfloor$, where $G(n)=x^{\max(2,\lceil\log x\rceil)}$ or $G(n)=x^d$ for a fixed integer $d\ge2$, with the further condition on $d$ in Definition~\ref{def:fam1}(c).
\end{itemize}
Let $\nu_X$ be $(1-\delta)/2$ in (a), $(1-\delta)/4$ in (b) and $1/2$ in (c). The stretch of Section~\ref{sec:f1-prg} is used at the dimensions in the set $\Nx$, equal to $\{2^{s_0j}:j\ge64\}$ in (a) and (b) and to the set of integers $u\ge2$ in (c). At $u=2^{s_0j}\in\Nx$ the rate $u^{-\delta}=2^{-r_0j}$ is a power of two with exponent $r_0j\ge64$. In (c) the rate is $2^{-16}$. For $u\in\Nx$ put
\[
 \beta_X(u)=2^{-2u}+2^{-8u}\ \text{in (a) and (b)},\qquad \beta_X(u)=2^{-2u}+2^{-u}\ \text{in (c)}.
\]

\paragraph{The schedule.} Let $h=\lceil\log(\lambda+2)\rceil$ and $b=\lceil\log(h+2)\rceil$. The main dimension $n$, the index length $e$ and a length $b_0$ are the following.
\begin{itemize}
\item[(a)] $n=2^{s_0j_0}$, where $j_0$ is the least integer $j\ge64$ with $2^{(s_0-r_0)j}\ge hb^5$ and $\kappa2^{(s_0-r_0)j}\ge2^{20}s_0j$; $e=hb$; and $b_0=B_*\log n$ with $B_*=2^{54+\lceil\log(1/\kappa)\rceil}$.
\item[(b)] $n=2^{s_0j_0}$, where $j_0$ is the least integer $j\ge64$ with $g(2^{s_0j})\ge\max(4,h)$ and $H_X(2^{s_0j})\ge2^{20}$; $e=hb$ in schedules (i) and (ii), and $e=hf(n)$ in schedule (iii); and $b_0=\lfloor g(n)/2\rfloor$.
\item[(c)] $n=2^{\lceil\log(h^4)\rceil}$; $e=hb$; and $b_0=\lfloor G(n)/2\rfloor$.
\end{itemize}
In all three cases put
\begin{equation}\label{eq:f1-params}
 K=2^{14}(n+1)\lceil\log(n+1)\rceil,\quad r=\frac K{16},\quad a=\Bigl\lfloor\frac{H_X(n)}{1024}\Bigr\rfloor,\quad J=\Bigl\lceil\frac{4K}a\Bigr\rceil,\quad t=\Bigl\lceil\frac{100(n+1)}{b_0}\Bigr\rceil,
\end{equation}
and $\delta_0=2^{-100a}+\beta_X(n)$. (The algorithms divide by $a$ and $b_0$ only after the checks of Construction~\ref{con:f1-map}.) All these numbers are computed from $h$ by integer arithmetic, in time polynomial in $\lambda$; in (b) the rational powers in $g$ are compared with integers after clearing denominators. Table~\ref{tab:f1-params} collects the quantities that the theorem names.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
 & (a), row 1 & (b), row 2 & (c), row 3\\
\midrule
rate at dimension $u$ & $u^{-\delta}$ & $u^{-\delta}$ & $2^{-16}$\\
dimensions $\Nx$ of the stretch & $\{2^{s_0j}:j\ge64\}$ & $\{2^{s_0j}:j\ge64\}$ & $\{u:u\ge2\}$\\
$\nu_X$ & $(1-\delta)/2$ & $(1-\delta)/4$ & $1/2$\\
main dimension $n$ & $2^{s_0j_0}$ & $2^{s_0j_0}$ & $2^{\lceil\log(h^4)\rceil}$\\
index length $e$ & $hb$ & $hb$ in (i), (ii); $hf(n)$ in (iii) & $hb$\\
root error $\delta_0$ & $2^{-100a}+2^{-2n}+2^{-8n}$ & $2^{-100a}+2^{-2n}+2^{-8n}$ & $2^{-100a}+2^{-2n}+2^{-n}$\\
time bound $Q(v)$ & $(v+2)^{B_O}$ & $(v+2)^{B_O}$ & $2^{B_O\lceil\log(v+2)\rceil^{B_O}}$\\
\bottomrule
\end{tabular}
\caption{The parameters of the forms of rows~1 to~3. The other parameters are in~\eqref{eq:f1-params}, \eqref{eq:f1-tape} and~\eqref{eq:f1-v}.}\label{tab:f1-params}
\end{table}

\begin{theorem}[The forms of rows 1 to 3]\label{thm:F1}\leanref{thm:F1}
Let $X$ be a form of Definition~\ref{def:fam1}, as in the Setup, and let $\nu_X,n,K,r,a,e,\delta_0$ be as above.
\begin{enumerate}[label=(\roman*)]
\item $X$ implies a generator with exponential security (Definition~\ref{def:prgplus}) with $c_G=\nu_X/5$.
\item Let $\RKey(1^\lambda)$ output a uniform $\mathbf A\in\F^{8n\times n}$, and let $\RStr(\mathbf A,\omega)$, for $\omega\in\{0,1\}^{5n}$, be the $8n$ labels of the stretch of Section~\ref{sec:f1-prg} at dimension $n$ with matrix $\mathbf A$ and the rest of its seed equal to $\omega$. Then $X$ implies~\ref{H5} with $\ell_0=8n+1$, $m_0=5n$ and $\delta_0$. More precisely, $\ell_0\le r$; for all large $\lambda$, every test of size at most $2^{100a}$ distinguishes $(\mathbf A,\RStr(\mathbf A,\U_{5n}))$ from $(\mathbf A,\U_{8n})$ with advantage at most $\delta_0$; for each polynomial $t$, $t(\lambda)\le2^{100a}$ for all large $\lambda$; and $\delta_0$ is negligible.
\item Assume in addition an obfuscator $\Obf$ as in Definition~\ref{def:iOplus} with $c_O=1$, and an integer $B_O\ge2$ such that $\Obf$ has the executable format and the fourfold reserve of Construction~\ref{con:f1-map} for $Q(v)=(v+2)^{B_O}$ in (a) and (b) and $Q(v)=2^{B_O\lceil\log(v+2)\rceil^{B_O}}$ in (c). Then the map $\Pi_X$ of Construction~\ref{con:f1-map}, with its typed padding, is an $e$-hidden lossy map (Definition~\ref{def:hlm-fine}) with input length $K+1$, label length $\ell=K+3$, $r=K/16$, $\ell_0=8n+1$ and $m_0=5n$. Its errors are $\zeta=2^{-v}$, $\eta=2^{-e}+2^{-v}$, hiding error $\eta_H=2^{-3e}$ against polynomial-size tests, and $\delta_0$ as in (ii), where $v$ is the padding~\eqref{eq:f1-v}. Its five algorithms are computed at $1^\lambda$ by circuits of size at most $S_\Pi=O(Q(v)^2)$, counted as in Theorem~\ref{thm:I}. The bound $S_\Pi$ is polynomial in $h$ in (a), polynomial in $\lambda$ in (b), and $2^{O(b_0^{B_O})}=\lambda^{o(1)}$ in (c). The circuits and $S_\Pi$ are constructed in time polynomial in $\lambda$, and in (a) and (c) they depend on $\lambda$ only through $h$.
\end{enumerate}
\end{theorem}

Parts (i) and (ii) use $X$ alone, and part (iii) also assumes the obfuscator. Section~\ref{sec:fam-corollary} obtains such an obfuscator from $X$ and \Hyp{hyp:O1} or~\ref{hyp:O2}, under the conventions of Remark~\ref{rem:iOplus-sources}, and applies Theorem~\ref{thm:I} with the sizes of part (iii). Remark~\ref{rem:f1-nesting} checks condition~(T) of Theorem~\ref{thm:I} for these sizes. Theorem~\ref{thm:F2} also uses part (b) at schedule (iii), for the two variants of row~5 (Lemmas~\ref{lem:f2-gp} and~\ref{lem:f2-ctp}). In part (iii), the hiding condition~\ref{H4} is the one that Appendix~\ref{app:hlm} proves; Proposition~\ref{prop:f1-h14} shows how it applies to the keys of Construction~\ref{con:f1-map}.

\subsection{The generator}\label{sec:f1-prg}

The generator iterates a \emph{stretch}: a map that turns a seed into LPN samples at a dimension $u$, matrix included, and so writes $3u$ more bits than it reads. Lemma~\ref{lem:f1-prefix} says what $X$ gives about $8u$ samples. Lemma~\ref{lem:f1-noise} computes the noise of the samples from uniform bits, with an explicit error. Lemma~\ref{lem:f1-stretch} combines the two, and Lemma~\ref{lem:f1-prg} iterates the stretch.

\begin{lemma}[$8n$ samples]\label{lem:f1-prefix}\leanref{lem:f1-prefix}
For all large $n$ the following holds at dimension $n$. Let $\mathbf A\in\F^{8n\times n}$ and $\mathbf s\in\F^n$ be uniform, let $\mathbf e\leftarrow\Ber_p^{8n}$ with $p$ the rate of $X$, and let $\mathbf u\in\F^{8n}$ be uniform, all independent. Every circuit of size at most $2^{H_X(n)}$ distinguishes $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ from $(\mathbf A,\mathbf u)$ with advantage at most $2^{-H_X(n)}$. Moreover $H_X(n)/n^{\nu_X}\to\infty$ as $n\to\infty$.
\end{lemma}

\begin{proof}
We first check that $8n\le M_X(n)$ for large $n$. In (a), with $d=2$, this holds for $n\ge8$. In (b), $\log(8n)\le x+3$, and each schedule grows faster than $x$: $n^\tau$ and $n^{(1-\delta)/2}/f$ grow like powers of $n$, and $x^d$ has $d>1$. In (c), $G(n)\ge x^2\ge x+3$ once $x\ge3$.

Now let $D$ be a circuit of size at most $2^{H_X(n)}$ on $8n$ samples. Let $D'$ be the same circuit read as a circuit on $M_X(n)$ samples that ignores all but the first $8n$ of them. Inputs are wires and not gates (Section~\ref{sec:conventions}), so $D'$ has the size of $D$. The first $8n$ samples of the first law in $X$ have exactly the law of $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$, since the rows of the matrix and the noise bits are independent and all rows use one secret. The first $8n$ samples of the second law are uniform with their matrix. So $D$ and $D'$ have the same advantage, and $X$ bounds it by $2^{-H_X(n)}$ for large $n$. (In (a) the threshold is that of $X$ at $d=2$.)

For the growth of $H_X$: in (a), $H_X(n)\ge\kappa n^{1-\delta}/(\log n+1)-1$, and $n^{(1-\delta)/2}\log n=o(n^{1-\delta})$. In (b), each schedule has $g(n)\le2n^{(1-\delta)/2}$ for large $n$ (in (i) because $\tau<(1-\delta)/2$, and in (ii) because $x^d=n^{o(1)}$). So $H_X(n)\ge2^{63}n^{(1-\delta)/2}-1$, which grows faster than $n^{(1-\delta)/4}$. In (c), $\log G(n)$ is at most $(\log x+2)\log x$ or $d\log x$, which is $o(\log n)$. So $G(n)=n^{o(1)}$, and $H_X(n)\ge2^{64}n/G(n)-1$ grows faster than $\sqrt n$.
\end{proof}

The stretch needs Bernoulli noise computed from uniform bits. We cut $[0,1)$ into consecutive intervals, one for each noise string, each as long as the probability of its string, and pick the string whose interval contains a uniform fraction. When the rate is a power of two, all endpoints are dyadic, so the computation is exact. Formally, let $u,d\ge1$ be integers and $p=2^{-d}$. For $\phi\in[0,1)$ define $\mathbf e_u(\phi)\in\F^{8u}$ by \emph{interval splitting}: start with the interval $[\alpha,\alpha')=[0,1)$; for $i=1,\dots,8u$, let $\gamma=\alpha'-p(\alpha'-\alpha)$; if $\phi<\gamma$, set the $i$-th bit to $0$ and replace the interval by $[\alpha,\gamma)$; otherwise set it to $1$ and replace the interval by $[\gamma,\alpha')$.

\begin{lemma}[Noise from a uniform fraction]\label{lem:f1-noise}\leanref{lem:f1-noise}
Let $u,d\ge1$ be integers and $p=2^{-d}$, and let $\mathbf e\leftarrow\Ber_p^{8u}$.
\begin{enumerate}[label=(\alph*)]
\item For each $\mathbf y\in\F^{8u}$, the set of $\phi$ with $\mathbf e_u(\phi)=\mathbf y$ is a half-open interval of length $\Pr[\mathbf e=\mathbf y]$. When $\phi$ has at most $4u$ binary digits, a circuit of $O(u^2d)$ gates computes $\mathbf e_u(\phi)$ from these digits, and it is constructed in time polynomial in $ud$.
\item If $\phi$ is uniform on $\{k2^{-4u}:0\le k<2^{4u}\}$, then $\SD(\mathbf e_u(\phi),\mathbf e)\le2^{-2u}+\Pr[\wt(\mathbf e)>u/4]$.
\item $\Pr[\wt(\mathbf e)>u/4]$ is at most $2^{-8u}$ if $d\ge64$, and at most $2^{-u}$ if $d=16$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We claim that after $i$ steps the intervals of the $2^i$ possible prefixes are consecutive, in lexicographic order, cover $[0,1)$, and that the interval of a prefix $y_1\cdots y_i$ has length $\prod_{k\le i}p^{y_k}(1-p)^{1-y_k}$. This holds for $i=0$. A step splits each interval into a left part, of length $1-p$ times its length, for the bit $0$, and a right part, of length $p$ times its length, for the bit $1$; this gives the claim for $i+1$. At $i=8u$ the length is $\Pr[\mathbf e=\mathbf y]$. The endpoints after $i$ steps are multiples of $2^{-id}$: if $\alpha,\alpha'$ are multiples of $2^{-id}$, then $p(\alpha'-\alpha)$ is a multiple of $2^{-(i+1)d}$. So the computation uses integers of at most $8ud+1$ bits (the endpoints times $2^{8ud}$), and $\phi$ times $2^{8ud}$ is such an integer since $4u\le8ud$. Each step is a shift, a subtraction, a comparison and a selection, which take $O(ud)$ gates.

(b) Call $\mathbf y$ \emph{light} if $\wt(\mathbf y)\le u/4$. A half-open interval of length $l$ contains at least $l2^{4u}-1$ points of the grid, so $\Pr[\mathbf e_u(\phi)=\mathbf y]\ge\Pr[\mathbf e=\mathbf y]-2^{-4u}$ by (a). Hence
\[
 \SD(\mathbf e_u(\phi),\mathbf e)=\sum_{\mathbf y}\max\{0,\Pr[\mathbf e=\mathbf y]-\Pr[\mathbf e_u(\phi)=\mathbf y]\}
 \le N_{\rm light}2^{-4u}+\Pr[\wt(\mathbf e)>u/4],
\]
where $N_{\rm light}$ is the number of light strings. We claim $N_{\rm light}\le2^{2u}$. Let $q=1/32$, so light means weight at most $8uq$. Since $q\le1-q$, every light string has probability at least $q^{8uq}(1-q)^{8u(1-q)}=2^{-8uH_2(q)}$ under $\Ber_q^{8u}$, where $H_2$ is the binary entropy, and these probabilities add up to at most $1$. Using $\ln(1+1/31)\le1/31$ and $\ln2>2/3$,
\[
 H_2(q)=\tfrac5{32}+\tfrac{31}{32}\log\tfrac{32}{31}\le\tfrac5{32}+\tfrac1{32\ln2}<\tfrac5{32}+\tfrac3{64}=\tfrac{13}{64}<\tfrac14 .
\]
So $N_{\rm light}\le2^{2u}$, and the first term is at most $2^{-2u}$.

(c) If $d\ge64$, each string of weight more than $u/4$ has probability at most $p^{u/4}\le2^{-16u}$, and there are at most $2^{8u}$ strings, so the probability is at most $2^{-8u}$. If $d=16$, let $Z=\wt(\mathbf e)$. Then
\[
 \mathbb E\,2^{8Z}=(1+255p)^{8u}\le\exp(255\cdot8u/2^{16})\le\exp(u/32)\le2^{u/16},
\]
and by Markov's inequality $\Pr[Z>u/4]\le\Pr[2^{8Z}\ge2^{2u}]\le2^{u/16-2u}\le2^{-u}$.
\end{proof}

\paragraph{The stretch.} For $u\in\Nx$ let $\ellst(u)=8u^2+5u$, and let $p_u=2^{-d_u}$ be the rate of $X$ at dimension $u$: $d_u=r_0j$ at $u=2^{s_0j}$ in (a) and (b), and $d_u=16$ in (c). The stretch $S_u$ reads a seed of $\ellst(u)$ bits as a matrix $\mathbf A\in\F^{8u\times u}$, a secret $\mathbf s\in\F^u$ and the $4u$ binary digits of a fraction $\phi\in[0,1)$. It outputs $(\mathbf A,\mathbf A\mathbf s+\mathbf e_u(\phi))$, with $\mathbf e_u$ at rate $p_u$, a string of $8u^2+8u=\ellst(u)+3u$ bits. For a fixed matrix we write $S_{\mathbf A}(\omega)=\mathbf A\mathbf s+\mathbf e_u(\phi)$ for the labels alone, where $\omega=(\mathbf s,\phi)\in\{0,1\}^{5u}$.

\begin{lemma}[The stretch]\label{lem:f1-stretch}\leanref{lem:f1-stretch}
For $u\in\Nx$, a circuit of $O(u^3)$ gates computes $S_u$, and it is constructed in time polynomial in $u$. For all large $u\in\Nx$, every circuit of size at most $2^{H_X(u)}$ distinguishes $S_u(\U_{\ellst(u)})$ from $\U_{\ellst(u)+3u}$ with advantage at most $2^{-H_X(u)}+\beta_X(u)$. In particular, every circuit of size at most $2^{u^{\nu_X}}$ has advantage at most
\[
 \epsilon_X(u)=2^{-u^{\nu_X}}+\beta_X(u).
\]
\end{lemma}

\begin{proof}
The product $\mathbf A\mathbf s$ takes $O(u^2)$ gates. The noise takes $O(u^2d_u)$ gates by Lemma~\ref{lem:f1-noise}(a), and $d_u=\delta\log u$ in (a) and (b), $d_u=16$ in (c).

For the advantage, note that a uniform seed gives independent uniform $\mathbf A$, $\mathbf s$ and $\phi$, with $\phi$ uniform on the grid of Lemma~\ref{lem:f1-noise}(b). Let $\mathbf e\leftarrow\Ber_{p_u}^{8u}$ be independent of them. In (a) and (b), $d_u\ge64$ since $u=2^{s_0j}$ with $j\ge64$; in (c), $d_u=16$. So Lemma~\ref{lem:f1-noise}(b) and~(c) give $\SD(\mathbf e_u(\phi),\mathbf e)\le\beta_X(u)$. The map $(\mathbf A,\mathbf s,\mathbf y)\mapsto(\mathbf A,\mathbf A\mathbf s+\mathbf y)$, applied with $(\mathbf A,\mathbf s)$ independent of the noise, does not increase statistical distance (Section~\ref{sec:conventions}). So no circuit distinguishes $S_u(\U_{\ellst(u)})$ from $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ with advantage more than $\beta_X(u)$. Lemma~\ref{lem:f1-prefix} at dimension $u$ bounds the advantage between $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ and $(\mathbf A,\mathbf u)$, which is uniform on $\ellst(u)+3u$ bits, by $2^{-H_X(u)}$. The triangle inequality gives the bound. For the last claim, $H_X(u)\ge u^{\nu_X}$ for large $u$ by Lemma~\ref{lem:f1-prefix}, so a circuit of size at most $2^{u^{\nu_X}}$ is covered and $2^{-H_X(u)}\le2^{-u^{\nu_X}}$.
\end{proof}

The generator keeps part of each stretch output as its next state and emits one bit; the usual hybrid argument then bounds its advantage by that of the stretch.

\begin{lemma}[The generator]\label{lem:f1-prg}\leanref{lem:f1-prg}
For $l\ge1$ let $u_l$ be the largest $u\in\Nx$ with $\ellst(u)\le l$, defined when $l\ge l_X$, the value of $\ellst$ at the least element of $\Nx$. Define $\Gen:\{0,1\}^l\to\{0,1\}^{2l}$ as follows. If $l<l_X$, output the seed twice. Otherwise let $u=u_l$, let $\sigma_0$ be the first $\ellst(u)$ bits of the seed, and for $i=1,\dots,2l$ let $(\sigma_i,y_i)$ be the first $\ellst(u)+1$ bits of $S_u(\sigma_{i-1})$, with $|\sigma_i|=\ellst(u)$; output $y_1\cdots y_{2l}$. Then $\Gen$ is deterministic polynomial-time, and under $X$, for all large $l$, every circuit of size at most $2^{l^{c_G}}$ with $c_G=\nu_X/5$ distinguishes $\Gen(\U_l)$ from $\U_{2l}$ with advantage at most $2^{-l^{c_G}}$. So $\Gen$ is a generator with exponential security (Definition~\ref{def:prgplus}).
\end{lemma}

\begin{proof}
Write $u=u_l$ and $\nu=\nu_X$. Since $8u^2\le\ellst(u)\le l$, we have $u\le\sqrt l$. The algorithm finds $u_l$ by going through $\Nx$ in increasing order, and it computes $2l$ stretches of $O(u^3)$ gates each (Lemma~\ref{lem:f1-stretch}), so it runs in time polynomial in $l$.

\emph{Hybrids.} For $0\le k\le2l$ let $\mathcal G_k$ be the law of the output when $y_1,\dots,y_k$ and $\sigma_k$ are independent and uniform and $y_{k+1},\dots,y_{2l}$ are computed from $\sigma_k$ as in $\Gen$. Then $\mathcal G_0=\Gen(\U_l)$, since $\sigma_0$ is uniform and the other seed bits are not used, and $\mathcal G_{2l}=\U_{2l}$. Fix $k\ge1$ and a circuit $D$ of size $t$. The randomized circuit $D_k$ gets a string $c$ of $\ellst(u)+3u$ bits. It draws $k-1$ uniform bits $z$, takes $(\sigma_k,y_k)$ to be the first $\ellst(u)+1$ bits of $c$, computes $y_{k+1},\dots,y_{2l}$ from $\sigma_k$, and outputs $D(z,y_k,\dots,y_{2l})$. If $c=S_u(\sigma_{k-1})$ for a uniform $\sigma_{k-1}$, the input of $D$ has law $\mathcal G_{k-1}$. If $c$ is uniform, it has law $\mathcal G_k$. So the gap of $D$ between $\mathcal G_{k-1}$ and $\mathcal G_k$ is the advantage of $D_k$ on $S_u(\U_{\ellst(u)})$ against $\U_{\ellst(u)+3u}$. Fixing $z$ to a value with the largest absolute difference gives a deterministic circuit of at least this advantage (Section~\ref{sec:conventions}). It has size at most $t+c_1lu^3$, for a constant $c_1$, since it computes at most $2l$ stretches. By Lemma~\ref{lem:f1-stretch}, if $u$ is large and $t+c_1lu^3\le2^{u^\nu}$, each of the $2l$ steps costs at most $\epsilon_X(u)\le3\cdot2^{-u^\nu}$ (as $u^\nu\le u$). The total advantage is at most $6l\,2^{-u^\nu}$.

\emph{The size of $u$.} The element of $\Nx$ after $u$ is $2^{s_0}u$ in (a) and (b), and $u+1$ in (c). By the choice of $u$, $l<\ellst$ of that element. Since $\ellst(y)\le13y^2$ for $y\ge1$, this gives $u>2^{-s_0-2}\sqrt l$ in (a) and (b), and $u>\sqrt l/8$ in (c). So $u^\nu\ge c_2l^{\nu/2}$ for a constant $c_2>0$, and $u\to\infty$ with $l$.

\emph{The exponent.} With $c_G=\nu/5$ we have $l^{c_G}=o(l^{\nu/2})$, while $\log(c_1lu^3)\le\log(c_1l^{5/2})=O(\log l)$. So for all large $l$, $2^{l^{c_G}}+c_1lu^3\le2^{u^\nu}$ and $6l\,2^{-u^\nu}\le2^{-l^{c_G}}$. Every circuit of size at most $2^{l^{c_G}}$ therefore has advantage at most $2^{-l^{c_G}}$.
\end{proof}

At a length $l=\ellst(u)$ with $u\in\Nx$ we have $u_l=u$, and the proof gives advantage at most $2l\,\epsilon_X(u)$ against every circuit $D$ with $|D|+c_1lu^3\le2^{u^{\nu_X}}$, for $u$ large.

\subsection{The schedule and the root}\label{sec:f1-root}

The root is the stretch at the main dimension $n$. Its comparison must hold against every polynomial-size test with a negligible error, so we first collect the properties of the schedule that this section uses.

\begin{lemma}[The schedule]\label{lem:f1-sched}\leanref{lem:f1-sched}
As $\lambda\to\infty$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item $n\in\Nx$ and $n\to\infty$. Moreover $n$ is polynomial in $h$ in (a), $n=\lambda^{o(1)}$ in (b), and $h^4\le n<2h^4$ in (c).
\item $h=o(e)$ and $\log n=o(e)$, and $e\le n\lceil\log(n+1)\rceil\le K/2^{14}$.
\item $a/h\to\infty$, and for all large $\lambda$: $1\le a\le n$, $1\le b_0\le n+1$ and $2\le J\le n$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (a) and (b), $n\in\Nx$ since $j_0\ge64$; in (c), $n\ge16$. In all cases $n\lceil\log(n+1)\rceil\le K/2^{14}$, $J\ge2$ once $1\le a\le n$, and $J\le4K/a+1$. So for $J\le n$ it suffices that $K/a=o(n)$.

\emph{Case (a).} The second condition on $j$ holds for all $j$ beyond a constant $j_1$. For large $\lambda$, $hb^5>2^{(s_0-r_0)\max(64,j_1)}$, so $j_0-1\ge\max(64,j_1)$ and the first condition fails at $j_0-1$. Since $n^{1-\delta}=2^{(s_0-r_0)j_0}$, this gives $hb^5\le n^{1-\delta}<2^{s_0-r_0}hb^5$. So $n$ is polynomial in $h$ and tends to infinity, and $\log n=\Theta(b)$. Hence $h=o(hb)$, $\log n=o(e)$, and $e\le n^{1-\delta}\le n$. As $x=\log n=\Theta(b)$, $H_X(n)=\Theta(hb^5/b)$, so $a=\Theta(hb^4)$ and $a/h\to\infty$. The second condition gives $H_X(n)\ge2^{20}$, so $a\ge1$; and $a\le\kappa n^{1-\delta}\le n$. Also $b_0=B_*\log n\le n+1$ eventually, and $K/a=O(n\log n/(hb^4))=o(n)$.

\emph{Case (b).} Since $g(n)\ge h$, $n\to\infty$. We claim $g(n)\le C_gh$ for a constant $C_g$. The ratio of $g$ at consecutive candidates is bounded: $g(2^{s_0}m)\le2^{s_0\tau}g(m)+1$ in (i); $g(2^{s_0}m)\le2^dg(m)+1$ in (ii), since $\log(2^{s_0}m)\le2\log m$ for $m\ge2^{s_0}$; and $g(2^{s_0}m)\le2^{(s_0-r_0)/2}g(m)+1$ in (iii), since $f$ is nondecreasing. For large $\lambda$, $j_0-1$ exceeds the constant beyond which $H_X(2^{s_0j})\ge2^{20}$, so by minimality $g(2^{s_0(j_0-1)})<h$, which proves the claim. In each schedule $\log m=o(g(m))$, so $\log n=o(h)$ and $n=\lambda^{o(1)}$. So $\log n=o(e)$, and $h=o(e)$ because $b\to\infty$ in (i), (ii) and $f(n)\to\infty$ in (iii). From $H_X(n)\ge2^{20}$ we get $g(n)\le2^{44}n^{1-\delta}$, and $n^\delta=2^{r_0j_0}\ge2^{64}$, so $h\le g(n)\le2^{-20}n$. Then $b\le\lceil\log(n+1)\rceil$ and $f(n)\le\lceil\log(n+1)\rceil$, so $e\le n\lceil\log(n+1)\rceil$. In each schedule $H_X(m)/g(m)\to\infty$, so $a/h\ge a/g(n)\to\infty$, while $1\le a\le H_X(n)\le2^{64}n^{1-\delta}\le n$. Also $2\le b_0\le n$, and $K/a=O(n\log n/a)=o(n)$ because $\log n=o(h)$.

\emph{Case (c).} Here $h^4\le n<2h^4$, so $\log n=\Theta(\log h)=o(e)$, $h=o(hb)$, and $e=hb\le h^2\le n$. With $x=\log n$, $G(n)\ge x^2$ and $\log G(n)=O((\log x)^2)$, so $G(n)\to\infty$ and $G(n)=h^{o(1)}$. Hence $H_X(n)\ge2^{64}n/G(n)-1=h^{4-o(1)}$, so $a/h\to\infty$, and $a\le2^{54}n/G(n)\le n$ eventually. Also $1\le b_0\le G(n)\le n$, and $K/a=O(G(n)\log n)=o(n)$.
\end{proof}

\begin{lemma}[The root]\label{lem:f1-root}\leanref{lem:f1-root}
Let $\RKey,\RStr$ be as in Theorem~\ref{thm:F1}(ii), so that $\RStr(\mathbf A,\omega)=S_{\mathbf A}(\omega)$ at $u=n$, with $\omega=(\mathbf s,\phi)$ an $n$-bit secret followed by the $4n$ digits of a fraction. Let $\ell_0=8n+1$ and $m_0=5n$. Then $\ell_0\le r$ and $2^{m_0-\ell_0+1}=2^{-3n}\le\delta_0$. For all large $\lambda$, every circuit of size at most $2^{100a}$ distinguishes $(\mathbf A,\RStr(\mathbf A,\U_{5n}))$ from $(\mathbf A,\U_{8n})$ with advantage at most $\delta_0$, where $\mathbf A\leftarrow\RKey(1^\lambda)$. For each polynomial $t$, $t(\lambda)\le2^{100a}$ for all large $\lambda$, and $\delta_0$ is negligible.
\end{lemma}

\begin{proof}
\emph{Lengths.} $r=K/16=2^{10}(n+1)\lceil\log(n+1)\rceil\ge8n+1$. $\RStr$ maps $5n$ bits to $8n=\ell_0-1$ bits, and $2^{5n-8n}=2^{-3n}\le2^{-2n}\le\beta_X(n)\le\delta_0$.

\emph{Advantage.} The string $(\mathbf A,\RStr(\mathbf A,\U_{5n}))$ has the law of $S_n(\U_{\ellst(n)})$, and $(\mathbf A,\U_{8n})$ is $\U_{\ellst(n)+3n}$. By Lemma~\ref{lem:f1-sched}(a), $n\in\Nx$ and $n\to\infty$. So Lemma~\ref{lem:f1-stretch} at $u=n$ applies for large $\lambda$: every circuit of size at most $2^{H_X(n)}$ has advantage at most $2^{-H_X(n)}+\beta_X(n)$. Since $1024a\le H_X(n)$, this covers size $2^{100a}$, and $2^{-H_X(n)}\le2^{-100a}$. The bound is $\delta_0$.

\emph{Polynomial tests and negligibility.} Since $h\ge\log\lambda$ and $a/h\to\infty$ (Lemma~\ref{lem:f1-sched}(c)), $100a\ge c\log\lambda$ for every fixed $c$ and all large $\lambda$. So every polynomial is eventually below $2^{100a}$, and $2^{-100a}$ is negligible. Since $a\le n$, also $n/h\to\infty$, and $\beta_X(n)\le2^{1-n}$ is negligible.
\end{proof}

\subsection{The map}\label{sec:f1-map}

A map key is an obfuscated clear map. A clear map is a circuit on $K+1$ bits whose output is a flag and a label of $K+3$ bits. Exactly $2^K$ inputs, the ordinary ones, have flag~$1$. In the honest map the ordinary inputs fall into \emph{classes}, the sets of inputs with a common label, and the predicate accepts the labels of the large \emph{active} classes. In the trap map all labels differ. A random permutation of the inputs and one of the labels hide where the classes lie. The proof of hiding in Appendix~\ref{app:hlm} moves from the honest map to the trap map step by step, and it fixes how the honest map chooses its classes. This happens in stages. A stage merges most of the active classes into classes of two or more, keeps a fixed number of the pairs as the active classes of the next stage, and freezes all other classes. We first fix the parameters and the clear maps and prove what holds on every tape (Lemmas~\ref{lem:f1-count}, \ref{lem:f1-clear} and~\ref{lem:f1-size}). Then we give the construction (Construction~\ref{con:f1-map}) and prove~\ref{H1}--\ref{H4} (Proposition~\ref{prop:f1-h14} and Lemma~\ref{lem:f1-host}).

\paragraph{What we use from Appendix~\ref{app:hlm}.} The clear maps use three objects defined in Appendix~\ref{app:hlm}, through the following properties. The parameters $B_0$, $\uP$, $N_s$ and $R$ are defined below.
\begin{itemize}
\item \emph{Seeded permutations.} For $d\le10K$ and a seed $\sigma$ of $\ellst(\uP)$ bits, a bijection $\pi_{d,\sigma}$ of $\{0,1\}^d$. Deterministic algorithms compute $\pi_{d,\sigma}(y)$ and $\pi_{d,\sigma}^{-1}(y)$ from $(\sigma,y)$, each in at most $(B_0+\uP+2)^{41}$ steps for all large $\lambda$.
\item \emph{Mask widths.} For each stage $0\le s<K-r$, integers $W_j(N_s)$ for $2\le j\le J$, computed from the parameters. For all large $\lambda$ they are powers of two with $1\le W_j(N_s)\le N_s$.
\item \emph{Base counts.} For each stage $s$, nonnegative integers $c_j(s)$ for $2\le j\le J$, computed from the parameters. For all large $\lambda$ and every $s$, the integers $z_j(s)=c_j(s)+\mu_j$ satisfy $\sum_{j=2}^Jjz_j(s)\le N_s$ and $z_2(s)\ge N_{s+1}$ for all integers $0\le\mu_j<W_j(N_s)$.
\end{itemize}
All the widths and base counts together are computed in at most $R^{41}$ steps for all large $\lambda$. (The counts $z_j(s)$ are those of the terminal sampler of Appendix~\ref{app:hlm} at stage $s$.)

\paragraph{Map parameters.} Let $B_0=2^{20}(K+1)^2$, and let $\uP$ be the least element of $\Nx$ with $\uP^{\nu_X}\ge B_0^4$. That is, $\uP=2^{s_0j'}$ for the least $j'\ge64$ with $2^{(s_0-r_0)j'}\ge B_0^8$ in (a) and $2^{(s_0-r_0)j'}\ge B_0^{16}$ in (b), and $\uP=B_0^8$ in (c). Let $N_0=2^K$ and $N_{s+1}=\lfloor(1-2^{2-10e})N_s/2\rfloor$ for $0\le s<K-r$. The \emph{tape length} is
\begin{equation}\label{eq:f1-tape}
 \bmap=2\ellst(\uP)+\sum_{s=0}^{K-r-1}\sum_{j=2}^J\log W_j(N_s),
\end{equation}
with $\bmap=0$ where a check of Construction~\ref{con:f1-map} fails. Let $R=2^{16}+h+K+B_0+\uP+t2^{b_0}$ in (a) and (c), and the same with $\lambda$ in place of $h$ in (b). The \emph{clear bound} is $\Ccl=R^{1024}$, and the \emph{padding} is
\begin{equation}\label{eq:f1-v}
 v=(\Ccl+2)^4\ \text{in (a) and (b)},\qquad v=(\bar W+\bar W^8+\Ccl)^{40}\ \text{in (c)},
\end{equation}
where $\bar W=\bigl(2^{16}+h+B_0+\uP+n+K+e+(2K+12)+8K(K+1)(2K+13)+\bmap\bigr)^8$. (The terms $2K+12$ and $8K(K+1)(2K+13)$ are the lengths $c$ and $d_H$ of~\eqref{eq:fam-params} at $k=1$.) Finally $w=\lfloor v/3\rfloor$, $Q=Q(v)$ and $d_Q=\lceil\log(Q+1)\rceil$.

\paragraph{The clear maps.} A tape $\tau\in\{0,1\}^{\bmap}$ consists of two seeds $\sigma_{\rm in},\sigma_{\rm out}$ of $\ellst(\uP)$ bits each, followed, for $s=0,\dots,K-r-1$ and $j=2,\dots,J$, by the \emph{mask} $\mu_j(s)$, an integer in $[0,W_j(N_s))$ written with $\log W_j(N_s)$ bits. Put $z_j(s)=c_j(s)+\mu_j(s)$. Write $\pi_{\rm in}=\pi_{K+1,\sigma_{\rm in}}$ and $\pi_{\rm out}=\pi_{K+3,\sigma_{\rm out}}$, and $[q]_K$ for the $K$-bit binary form of an integer $q$. Stage $s$ is \emph{feasible} if $\sum_jjz_j(s)\le N_s$ and $z_2(s)\ge N_{s+1}$ for every mask. Since $z_j(s)$ grows with $\mu_j(s)$ and no other count depends on $\mu_j(s)$, the stage is feasible as soon as the first inequality holds at the largest masks and the second at the smallest. We define the clear maps when every stage is feasible.

The \emph{classes} are sets of positions $0,1,\dots,2^K-1$. Stage $s$ creates \emph{frozen} classes: $N_s-\sum_jjz_j(s)$ classes of $2^s$ positions, $z_2(s)-N_{s+1}$ classes of $2^{s+1}$ positions, and, for $3\le j\le J$, $z_j(s)$ classes of $j2^s$ positions. In addition there are $N_{K-r}$ \emph{active} classes of $2^{K-r}$ positions. List the classes in this order: the active classes, then the frozen classes stage by stage, within a stage by increasing size. Number the active classes $0,1,\dots,N_{K-r}-1$, and the frozen classes $0,1,\dots$ in the order of the list. Lay the classes on the positions as consecutive intervals in the order of the list. The label of position $i$ is $f_\tau(i)=000\Vert[q]_K$ if $i$ lies in the active class number $q$, and $f_\tau(i)=001\Vert[q]_K$ if it lies in the frozen class number $q$. (Lemma~\ref{lem:f1-count} shows that the classes fill the $2^K$ positions exactly and that $q<2^K$.)
\begin{itemize}
\item The \emph{honest clear map} $P_\tau$ has $K+1$ inputs and $K+4$ outputs. On input $x$ it computes $\pi_{\rm in}(x)=(\beta,y)$ with a bit $\beta$, and reads $y\in\{0,1\}^K$ as a position $i$. If $\beta=1$ it outputs $(0,0^{K+3})$, and if $\beta=0$ it outputs $(1,\pi_{\rm out}(f_\tau(i)))$.
\item The \emph{predicate} $V_\tau$ accepts $y\in\{0,1\}^{K+3}$ if and only if $\pi_{\rm out}^{-1}(y)=000\Vert[q]_K$ for some $q<N_{K-r}$.
\item The \emph{trap clear map} $P^\circ_\tau$ is $P_\tau$ with $f^\circ(i)=010\Vert[i]_K$ in place of $f_\tau(i)$. It has $2^K$ classes of one position each, and it does not use the masks.
\end{itemize}
An input $x$ is \emph{ordinary} for a clear map if the first output bit is $1$.

We now show that the stages turn $2^K$ positions into $N_{K-r}\approx2^r$ active classes. The first part is about the numbers $N_s$ alone.

\begin{lemma}[The classes]\label{lem:f1-count}\leanref{lem:f1-count}
\begin{enumerate}[label=(\alph*)]
\item For $0\le s\le K-r$, $1-s(2^{2-10e}+2^{-r})\le N_s/2^{K-s}\le1$.
\item For all large $\lambda$, $N_{K-r}\le2^r$ and $N_{K-r}/2^r\ge1-2^{-e}$.
\item If every stage is feasible, then for every tape the classes fill exactly the positions $0,\dots,2^K-1$, the active classes fill the first $N_{K-r}2^{K-r}$ of them, and every class number is below $2^K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The upper bound holds at $s=0$, and $N_{s+1}\le N_s/2$. For the lower bound let $y_s=N_s/2^{K-s}$. For $s<K-r$, dropping the floor costs at most $1$, so
\[
 y_{s+1}\ge\frac{(1-2^{2-10e})N_s/2-1}{2^{K-s-1}}=(1-2^{2-10e})y_s-2^{-(K-s-1)}\ge y_s-2^{2-10e}-2^{-r},
\]
using $y_s\le1$ and $K-s-1\ge r$. Induction on $s$ gives the claim.

(b) The first bound is (a) at $s=K-r$. For the second, (a) gives $N_{K-r}/2^r\ge1-K2^{2-10e}-K2^{-r}$. By Lemma~\ref{lem:f1-sched}(b), $\log K=O(\log n)=o(e)$ and $e\le K/2^{14}$. So $K2^{2-10e}\le2^{-e-1}$ and $K2^{-K/16}\le2^{-e-1}$ for large $\lambda$.

(c) All the counts of stage $s$ are nonnegative by feasibility. Stage $s$ creates classes with
\[
 \Bigl(N_s-\sum_jjz_j(s)\Bigr)2^s+\bigl(z_2(s)-N_{s+1}\bigr)2^{s+1}+\sum_{j\ge3}jz_j(s)2^s=N_s2^s-N_{s+1}2^{s+1}
\]
positions in all. Summing over $s<K-r$ and adding the $N_{K-r}2^{K-r}$ positions of the active classes gives $N_02^0=2^K$. The active classes come first in the list. Every class has at least one position, so there are at most $2^K$ classes, and the numbers are below $2^K$.
\end{proof}

The next lemma gives the properties of the clear maps that the scheme needs, on every tape. They match Remark~\ref{rem:hlm-instance}.

\begin{lemma}[The clear maps on every tape]\label{lem:f1-clear}\leanref{lem:f1-clear}
Suppose every stage is feasible and $\lambda$ is large enough for Lemma~\ref{lem:f1-count}(b). Then for every tape $\tau$:
\begin{enumerate}[label=(\alph*)]
\item $P_\tau$ and $P^\circ_\tau$ each have exactly $2^K$ ordinary inputs, the inputs $x$ for which $\pi_{\rm in}(x)$ starts with $0$;
\item $P^\circ_\tau$ gives distinct labels to its ordinary inputs;
\item $V_\tau$ accepts exactly $N_{K-r}\le2^r$ strings;
\item for a uniform ordinary input $x$ of $P_\tau$, the label of $x$ is accepted by $V_\tau$ with probability $N_{K-r}/2^r\ge1-2^{-e}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds because $\pi_{\rm in}$ is a bijection of $\{0,1\}^{K+1}$. (b) The labels are $\pi_{\rm out}(010\Vert[i]_K)$, and $\pi_{\rm out}$ is a bijection. (c) $V_\tau$ accepts $\pi_{\rm out}(000\Vert[q]_K)$ for $q<N_{K-r}$, which are $N_{K-r}$ distinct strings, and no other string. By Lemma~\ref{lem:f1-count}(b), $N_{K-r}\le2^r$. (d) As $x$ is uniform among the inputs with $\pi_{\rm in}(x)=(0,y)$, the position $i$ read from $y$ is uniform among $0,\dots,2^K-1$. The label $\pi_{\rm out}(f_\tau(i))$ is accepted if and only if $f_\tau(i)$ starts with $000$, that is, if $i$ lies in an active class. By Lemma~\ref{lem:f1-count}(c) this has probability $N_{K-r}2^{K-r}/2^K=N_{K-r}/2^r$, and Lemma~\ref{lem:f1-count}(b) bounds it.
\end{proof}

The padding of the construction must leave room for every clear map. The next lemma bounds their sizes by $\Ccl$. We use the standard simulation of machines by circuits: a deterministic multitape machine that runs in at most $T$ steps on inputs of a fixed length is computed by a circuit of $O(T^2)$ gates, which a deterministic algorithm writes in $O(T^6)$ steps.

\begin{lemma}[Sizes of the clear maps]\label{lem:f1-size}\leanref{lem:f1-size}
For all large $\lambda$ and every tape $\tau$, a deterministic algorithm given $h$, the binary value of $\lambda$ where the parameters use it, and the tape $\tau$, writes the circuits $P_\tau$, $V_\tau$ and $P^\circ_\tau$ in at most $\Ccl$ steps, and each has total size at most $\Ccl$. Moreover $\bmap\le\Ccl$ and $3\Ccl\le v$.
\end{lemma}

\begin{proof}
We bound the number $T$ of steps of the indexed multitape machine that computes $P_\tau(x)$ with the parameters prepared. The uniform algorithms read $1^\lambda$ in their preparation, in time polynomial in $\lambda$. The numbers $N_s$ take $O(K^2)$ steps. The widths and base counts take at most $R^{41}$ steps, and each of the two permutation calls at most $(B_0+\uP+2)^{41}\le R^{41}$ steps, for large $\lambda$. To find the class of a position, the machine goes through the at most $1+(K-r)J$ runs of equal classes and keeps running sums of positions and class numbers, which have at most $K+1$ bits; then it divides by a class size. This takes $O(K^2J)$ steps, and $J\le n\le K\le R$ by Lemma~\ref{lem:f1-sched}(c). So $T\le4R^{41}$ for large $\lambda$. With the parameters and $\tau$ fixed as constants, the simulation gives a circuit for $P_\tau$ with $K+1$ inputs, $K+4$ outputs and $O(R^{82})$ gates, written in $O(R^{246})$ steps. Both are at most $\Ccl=R^{1024}$ for large $\lambda$. The same holds for $V_\tau$, which makes one inverse permutation call and two comparisons, and for $P^\circ_\tau$.

For the tape, $\bmap\le2\cdot13\uP^2+(K-r)JK\le R^3$, since each $W_j(N_s)\le N_s\le2^K$. Finally $v\ge\Ccl^4$ in (a) and (b) and $v\ge\Ccl^{40}$ in (c), so $3\Ccl\le v$.
\end{proof}

The construction fixes how the obfuscator is called and how its output is stored. The obfuscator of Definition~\ref{def:iOplus} takes circuits of total size at most $v$, so we pad every clear map to one shape of total size exactly $v$.

\begin{construction}[The map $\Pi_X$]\label{con:f1-map}\leanref{con:f1-map}
Let $X$ be a form as in the Setup, $\Obf$ an obfuscator as in Definition~\ref{def:iOplus} with $c_O=1$, and $B_O\ge2$ an integer.

\emph{Typed padding.} Let $C$ be a circuit with at most $w$ inputs, at most $w$ outputs and at most $w$ gates. Its \emph{padded form} $\widehat C$ has exactly $w$ inputs, $w$ outputs and $v-2w$ gates. It computes $C$ on its first inputs and ignores the others, gives $0$ on its extra outputs (read from the constant wire), and fills up its gates with gates whose values are not used. Its total size is $v$. Two circuits with the same numbers of inputs and outputs that compute the same function have padded forms with the same numbers of inputs, outputs and gates that compute the same function.

\emph{Executable format.} The output $\Obf(1^v,\widehat C)$ is written as a string $E$ in a fixed encoding of circuits, with the input and output arities of $\widehat C$. We evaluate it by the fixed deterministic evaluator of Definition~\ref{def:iOplus}, with input $1^v$, $E$ and the circuit input. We say that $E$ \emph{computes} $\widehat C$ if this evaluation agrees with $\widehat C$ on every input. A deterministic algorithm decides, for every string $s$, whether $s$ encodes a circuit, and if it does reads its numbers of inputs and outputs, in a number of steps at most a constant times $|s|+1$.

\emph{Fourfold reserve.} For every $v\ge1$, $Q(v)/4$ bounds the running time of $\Obf(1^v,\cdot)$ on circuits of total size at most $v$, the length of $E$ and the running time of the evaluator on $(1^v,E,x)$ for a circuit input $x$. For all large $v$, $Q(v)/4$ also bounds the time to write $\widehat C$ from a circuit $C$ as above.

\emph{Serialization.} For $Q\ge16$ and a string $E$ of at most $Q/4$ bits, $\Ser_Q(E)=[|E|]_{d_Q}\Vert E\Vert0^{Q-d_Q-|E|}$, where $[|E|]_{d_Q}$ is the $d_Q$-bit binary form of $|E|$. It has exactly $Q$ bits, since $d_Q\le Q/2$ for $Q\ge16$. By the fourfold reserve, at every $v$ the obfuscator reads at most $Q/4$ coins and its output $E$ has at most $Q/4$ bits, so the algorithms below are defined at every $\lambda$.

\emph{Checks.} The algorithms compute the parameters and check that $1\le a\le n$, $1\le b_0\le n+1$, $2\le J\le n$; that at every stage the widths are powers of two with $1\le W_j(N_s)\le N_s$ and the stage is feasible (tested at the largest and the smallest masks); and that $Q\ge16$. If a check fails, $\MGen$ and $\tMGen$ output the one-bit key $0$, and $\MGen$ outputs a predicate that rejects every string. The same happens if writing a clear map or its predicate takes more than $\Ccl$ steps or gives a circuit of total size more than $\Ccl$. Otherwise the algorithms are the following.
\begin{itemize}
\item $\MGen(1^\lambda)$ draws a tape $\tau\leftarrow\U_{\bmap}$ and coins $\rho\leftarrow\U_Q$. It computes $E=\Obf(1^v,\widehat{P_\tau};\rho)$, with the unused coins ignored, and outputs the map key $\mk=\Ser_Q(E)$ and the predicate $V=V_\tau$.
\item $\tMGen(1^\lambda)$ does the same with $P^\circ_\tau$ and outputs $\mk$.
\item $\Ap(\mk,x)$, for $x\in\{0,1\}^{K+1}$, computes $v$ and $Q=Q(v)$ from $1^\lambda$. It returns $\bot$ if $Q<16$ or $|\mk|\ne Q$. It reads the first $d_Q$ bits as a length $l$ and returns $\bot$ if $l>Q/4$ or the bits after the first $d_Q+l$ are not all $0$. It checks that the $l$ bits after the length field encode a circuit $E$ with equal numbers $w'$ of inputs and outputs and $K+4\le w'\le Q$. If the check passes, it calls the evaluator on $(1^v,E,x\Vert0^{w'-K-1})$ with a limit of $Q$ steps. If the evaluator returns $w'$ bits within that limit and the first bit is $1$, $\Ap$ returns the next $K+3$ bits. In all other cases it returns $\bot$.
\item $\RKey$ and $\RStr$ are those of Theorem~\ref{thm:F1}(ii).
\end{itemize}
\end{construction}

For a generated key the padded arity $w'$ is $w$. By Lemmas~\ref{lem:f1-sched}, \ref{lem:f1-size} and the properties taken from Appendix~\ref{app:hlm}, the checks fail at only finitely many $\lambda$, and for all large $\lambda$ no clear map exceeds $\Ccl$. Every circuit given to $\Obf$ has total size $v$. We pad every circuit that Appendix~\ref{app:hlm} compares in the same way, so all of them have the same numbers of inputs, outputs and gates; in particular, any two of them that compute the same function form a pair as in the security clause of Definition~\ref{def:iOplus}.

Conditions~\ref{H1}--\ref{H3} follow from Lemma~\ref{lem:f1-clear} and the correctness of $\Obf$ over its coins. Condition~\ref{H4} is the comparison of Appendix~\ref{app:hlm}.

\begin{proposition}[Conditions (H1) to (H4)]\label{prop:f1-h14}\leanref{prop:f1-h14}
Under the hypotheses of Theorem~\ref{thm:F1}(iii), the following hold for all large $\lambda$; in~(4), for each polynomial $t$, for all $\lambda\ge\lambda_t$.
\begin{enumerate}[label=(\arabic*)]
\item For every sequence of coins of $\MGen$, $|\{y:V(y)=1\}|\le2^r$.
\item A key from $\MGen$ is not well formed, and a key from $\tMGen$ is not well formed or not injective on its ordinary inputs, each with probability at most $2^{-v}$.
\item For $(\mk,V)\leftarrow\MGen(1^\lambda)$ and, on a well-formed key, a uniform ordinary input $x$ of $\mk$, the probability that $\mk$ is well formed and $V(\Ap(\mk,x))=0$ is at most $2^{-e}+2^{-v}$.
\item Every test of size at most $t(\lambda)$ distinguishes $\mk$ from $\MGen(1^\lambda)$, with $V$ discarded, from $\mk$ from $\tMGen(1^\lambda)$ with advantage at most $2^{-3e}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $\lambda$ large enough that the checks pass, no clear map exceeds $\Ccl$, and Lemma~\ref{lem:f1-count}(b) holds. Fix a tape $\tau$, and let $\mathcal E_\tau$ be the event, over the coins $\rho$, that $E=\Obf(1^v,\widehat{P_\tau};\rho)$ computes $\widehat{P_\tau}$. The circuit $\widehat{P_\tau}$ has total size $v$, so correctness over the coins (Definition~\ref{def:iOplus}) gives $\Pr[\neg\mathcal E_\tau]\le2^{-v}$. Define $\mathcal E^\circ_\tau$ in the same way for $P^\circ_\tau$.

We claim that on $\mathcal E_\tau$, $\Ap(\mk,x)$ is $\bot$ when $P_\tau(x)$ has flag $0$ and is the label of $P_\tau(x)$ otherwise. Indeed, by the fourfold reserve, $|E|\le Q/4$, and $\mk=\Ser_Q(E)$ passes the tests on the length field and the zero suffix. By the executable format, $E$ has $w$ inputs and $w$ outputs, and $K+4\le\Ccl\le w\le v\le Q$. Its evaluation takes at most $Q/4$ steps, and on $x\Vert0^{w-K-1}$ it returns $\widehat{P_\tau}(x\Vert0^{w-K-1})=P_\tau(x)\Vert0^{w-K-4}$. So the answer is $P_\tau(x)$, which proves the claim. The same holds on $\mathcal E^\circ_\tau$ for $P^\circ_\tau$.

(1) $V=V_\tau$ depends only on $\tau$, and it accepts at most $2^r$ strings by Lemma~\ref{lem:f1-clear}(c).

(2) On $\mathcal E_\tau$, the ordinary inputs of $\mk$ are those of $P_\tau$, so $\mk$ is well formed by Lemma~\ref{lem:f1-clear}(a). On $\mathcal E^\circ_\tau$ the trap key is well formed and injective on its ordinary inputs by Lemma~\ref{lem:f1-clear}(a) and~(b). Each event fails with probability at most $2^{-v}$, for every $\tau$.

(3) On $\mathcal E_\tau$, a uniform ordinary input of $\mk$ is a uniform ordinary input of $P_\tau$, and its label is rejected with probability at most $2^{-e}$ by Lemma~\ref{lem:f1-clear}(d). The event that $\mk$ is well formed and the label is rejected lies in the union of $\neg\mathcal E_\tau$ and this rejection. So its probability is at most $2^{-v}+2^{-e}$ for every $\tau$, and hence on average over $\tau$.

(4) In (a) this is Lemma~\ref{lem:hlm-1a}, and in (b) it is Lemma~\ref{lem:hlm-1b}, at the schedule of $X$; both are stated for the keys of Construction~\ref{con:f1-map} at the padding $v$. In (c) it is Lemma~\ref{lem:f1-host} below. In each case the test receives the key alone.
\end{proof}

In case (c), Appendix~\ref{app:hlm} proves the comparison in the host form of Remark~\ref{rem:hlm-relative}: for a whole circuit that calls the clear map, obfuscated at the padding $v$ (Lemma~\ref{lem:hlm-1c}). The map key is the case of the host that makes one call.

\begin{lemma}[One key at constant noise]\label{lem:f1-host}\leanref{lem:f1-host}
Let $X$ be the form (c). Let $\mathcal C_0[\cdot]$ be the host with $K+1$ inputs and $K+4$ outputs that makes one call to its map on its inputs and outputs the answer, with no other gates and no side data. Then $\mathcal C_0$ is admissible at $(v,\Ccl)$ in the sense of Remark~\ref{rem:hlm-relative}, and for every tape $\tau$ the circuits $\mathcal C_0[P_\tau]$ and $\mathcal C_0[P^\circ_\tau]$ are $P_\tau$ and $P^\circ_\tau$. Consequently, for each polynomial $t$ and all large $\lambda$, every test of size at most $t(\lambda)$ distinguishes the key of $\MGen(1^\lambda)$ from the key of $\tMGen(1^\lambda)$ with advantage at most $2^{-3e}$.
\end{lemma}

\begin{proof}
We check the three conditions of Remark~\ref{rem:hlm-relative}, with $C=\Ccl$; by Lemma~\ref{lem:f1-size}, $\Ccl$ bounds the total sizes of the clear maps for large $\lambda$, and Appendix~\ref{app:hlm} bounds the circuits of its proof in the same way. (a) $\mathcal C_0$ is deterministic and makes a single forward call to one map. (b) It has no gates besides the call, no hardwired values and no side data, so nothing in it depends on the tape, and it receives no predicate, tape or description of the map. (c) Inserting a circuit $P$ with $K+1$ inputs, $K+4$ outputs and at most $\Ccl$ gates (in particular, one of total size at most $\Ccl$), and wiring the ports of the call to the inputs and outputs of $\mathcal C_0$, gives the circuit $P$ itself. Its total size is at most $\Ccl+2K+5\le\Ccl^2\le w\le v$, since $v\ge\Ccl^4$ by~\eqref{eq:f1-v}. So it has at most $w$ inputs, outputs and gates, and its padded form is defined.

For the same reason $\mathcal C_0[P_\tau]=P_\tau$ and $\mathcal C_0[P^\circ_\tau]=P^\circ_\tau$ as circuits, so their padded forms are $\widehat{P_\tau}$ and $\widehat{P^\circ_\tau}$. With the same coins, the obfuscations and their serializations are therefore the same strings. So the two laws of the host form at $\mathcal C_0$, with empty side data, are the laws of the keys of $\MGen$ and $\tMGen$, and Lemma~\ref{lem:hlm-1c} bounds the advantage by $2^{-3e}$. (This uses that the circuits are equal, not only that they compute the same function.)
\end{proof}

\subsection{Proof of Theorem~\ref{thm:F1}}\label{sec:f1-proof}

It remains to bound the sizes of the five algorithms, as Theorem~\ref{thm:I} counts them, and to check the fine regime.

\begin{lemma}[Sizes of the algorithms]\label{lem:f1-index}\leanref{lem:f1-index}
Under the hypotheses of Theorem~\ref{thm:F1}(iii), there is a fixed integer $c_\Pi$ such that the following holds with $S_\Pi=c_\Pi Q(v)^2$, for all large $\lambda$. Circuits computing $\MGen$, $\tMGen$ and $\RKey$ at $1^\lambda$, with their coins as inputs, and $\Ap$ and $\RStr$ at $\lambda$, have size at most $S_\Pi$ counted as in Theorem~\ref{thm:I}: gates, input and output bits, hardwired bits, and the predicate written as data. Also $S_\Pi\ge Q(v)$ bounds the lengths of keys, tapes and predicates. These circuits and $S_\Pi$ are constructed in time polynomial in $\lambda$, and in (a) and (c) they depend on $\lambda$ only through $h$. Moreover $v$ and $Q(v)$ are polynomial in $h$ in (a) and polynomial in $\lambda$ in (b). In (c), $\log v=O(b_0)$, $\log S_\Pi=O(b_0^{B_O})$, and $b_0^c=h^{o(1)}$ for every fixed $c>0$, so $S_\Pi=\lambda^{o(1)}$.
\end{lemma}

\begin{proof}
\emph{Circuits.} At a fixed $\lambda$ the parameters are constants of the circuits. $\MGen$ writes $P_\tau$ and $V_\tau$ in at most $\Ccl\le v$ steps (Lemma~\ref{lem:f1-size}), writes $\widehat{P_\tau}$, runs $\Obf$ and serializes. By the fourfold reserve this takes $O(Q)$ steps, so the simulation of machines by circuits gives $O(Q^2)$ gates. Its inputs are the $\bmap+Q\le2Q$ coin bits. Its outputs are the $Q$ key bits and $V_\tau$, a circuit of at most $\Ccl$ gates whose description as data has $O(\Ccl\log\Ccl)\le Q$ bits. $\tMGen$ is the same without the predicate. On $Q+K+1$ input bits, $\Ap$ parses $\mk$ in $O(Q)$ steps by the executable format. The evaluator reads three strings totaling $v+|E|+w'\le v+Q/4+Q$ bits, and an extra tape with $Q$ marks stops it after $Q$ steps. Preparing the tapes and running the evaluator take $O(Q)$ steps since $v\le Q$. Thus $\Ap$ takes $O(Q^2)$ gates. $\RKey$ outputs its $8n^2$ coins, and $\RStr$ is the stretch at dimension $n$, of $O(n^3)$ gates by Lemma~\ref{lem:f1-stretch}, and $n^3\le Q^2$. So a fixed $c_\Pi$ works. The key alone has $Q$ bits, so $S_\Pi\ge Q$ is needed and holds.

\emph{Construction.} Preparation reads $1^\lambda$ to obtain $h$, and in (b) also the binary value of $\lambda$, in time polynomial in $\lambda$. After preparation the indexed circuits are written in time polynomial in $Q$, which is polynomial in $\lambda$ by the bounds below.

\emph{Sizes.} In (a), $n$ is polynomial in $h$ (Lemma~\ref{lem:f1-sched}), hence so are $K$, $B_0$, $\uP$ (by the minimality of $j'$, $\uP\le\max(2^{64s_0},(2^{s_0-r_0}B_0^8)^{1/(1-\delta)})$) and $t2^{b_0}=tn^{B_*}$. So $R$, $v$ and $Q(v)$ are polynomial in $h$. In (b), $n=\lambda^{o(1)}$, $\uP$ is polynomial in $B_0$ as in (a), and $t2^{b_0}\le100(n+1)2^{g(n)/2}$ with $g(n)\le C_gh$ (proof of Lemma~\ref{lem:f1-sched}), so $R$, $v$ and $Q(v)$ are polynomial in $\lambda$. In (c), $\bar W$ is polynomial in $h$, as $\uP=B_0^8$ and $\bmap\le26\uP^2+K^2J$. With $x=\log n$ we have $b_0\ge\lfloor x^2/2\rfloor$ and $x\ge4\log h$, so $\log h=o(b_0)$, and $\log R=O(b_0+\log h)=O(b_0)$. So $\log v=O(\log\bar W+\log\Ccl)=O(b_0)$, and $\log Q(v)=B_O\lceil\log(v+2)\rceil^{B_O}=O(b_0^{B_O})$, which gives $\log S_\Pi=O(b_0^{B_O})$. Finally $b_0\le G(n)$ and $\log G(n)=O((\log x)^2)=O((\log\log h)^2)$, so $b_0^c=h^{o(1)}$ for each fixed $c$, and $S_\Pi=2^{h^{o(1)}}=\lambda^{o(1)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F1}]
Part (i) is Lemma~\ref{lem:f1-prg}, and part (ii) is Lemma~\ref{lem:f1-root}.

For part (iii), the lengths $K+1$, $\ell=K+3$, $r=K/16$, $\ell_0=8n+1$ and $m_0=5n$ are positive integers, computed in time polynomial in $\lambda$ and at most polynomial in $\lambda$, since $n$ is (Lemma~\ref{lem:f1-sched}(a)); $r$ is an integer as $2^{14}$ divides $K$. The algorithms of Construction~\ref{con:f1-map} are uniform and probabilistic. They run in time polynomial in $\lambda$ by Lemma~\ref{lem:f1-index}, and $\Ap$ and $\RStr$ are deterministic. Proposition~\ref{prop:f1-h14} gives~\ref{H1}--\ref{H4} with $\zeta=2^{-v}$, $\eta=2^{-e}+2^{-v}$ and $\eta_H=2^{-3e}$ against polynomial-size tests. Lemma~\ref{lem:f1-root} gives~\ref{H5} with $\ell_0\le r$ and $\delta_0$.

It remains to check Definition~\ref{def:hlm-fine}. The index length $e$ is a positive integer computed in time polynomial in $\lambda$. Since $h\ge\log\lambda$ and $h=o(e)$ (Lemma~\ref{lem:f1-sched}(b)), $e/\log\lambda\to\infty$, and $e\le K/2^{14}\le K/4$. Since $v\ge\Ccl\ge K\ge3e$, $\zeta=2^{-v}\le2^{-3e}$. Since $e/\log\lambda\to\infty$, $2^{-e}$ is negligible, and so is $\eta\le2^{1-e}$. The hiding error is $2^{-3e}$, and $\delta_0$ is negligible by Lemma~\ref{lem:f1-root}. The statements on $S_\Pi$ are Lemma~\ref{lem:f1-index}.
\end{proof}

\subsection{Remarks}\label{sec:f1-remarks}

\begin{remark}[Condition (T) at constant noise]\label{rem:f1-nesting}\leanref{rem:f1-nesting}
Theorem~\ref{thm:I} asks for condition~(T), $T_O(\Sigma^{C_I})\le\lambda^{O(1)}$ with $\Sigma=h+e+k+S_\Pi$, here with $k=1$. We take the running-time bound $T_O=Q$ in Definition~\ref{def:iOplus}, which the obfuscator of Lemma~\ref{lem:fam-obf} meets; for a general obfuscator the fourfold reserve gives it for the running time and the output length, and for the evaluation of outputs on typed paddings. In (a) and (b), $Q$ is a polynomial and $S_\Pi$ is polynomial in $\lambda$ (Lemma~\ref{lem:f1-index}), so $\Sigma$ and $Q(\Sigma^{C_I})$ are polynomial in $\lambda$ for every fixed $C_I$, and (T) holds. In (c) the clock enters at two levels: the programs of the outer obfuscation contain the circuit that runs the map key, whose size already involves $Q(v)$. Still, $\log\Sigma=O(b_0^{B_O})$ by Lemma~\ref{lem:f1-index}, so for every fixed integer $C_I\ge1$,
\[
 \log Q(\Sigma^{C_I})=B_O\bigl\lceil\log(\Sigma^{C_I}+2)\bigr\rceil^{B_O}=O\bigl(b_0^{B_O^2}\bigr)=h^{o(1)},
\]
and $Q(\Sigma^{C_I})=2^{o(h)}=\lambda^{o(1)}$. So (T) holds in (c) as well. This uses that $S_\Pi$ bounds the circuits at the index $\lambda$, while reading the unary input $1^\lambda$ is part of their construction. If $S_\Pi$ had to be at least $\lambda$, then for $\lambda\ge2$, $\log\Sigma\ge\log\lambda>h-2$, so $\log Q(\Sigma^{C_I})\ge B_O(h-2)^{B_O}$, which is not $O(h)$ since $B_O\ge2$, and (T) would fail for $T_O=Q$.
\end{remark}

\begin{remark}[The padding of the host form]\label{rem:f1-relative}\leanref{rem:f1-relative}
Lemma~\ref{lem:hlm-1c} is a statement at the padding $v$ of~\eqref{eq:f1-v}, and we use it only there and only for the host $\mathcal C_0$ of Lemma~\ref{lem:f1-host}. We claim no extension of it to another padding. A use of the host form for another host, such as the clear gate of Remark~\ref{rem:I-host}, needs that host to be admissible at $(v,\Ccl)$, including room for every circuit that the proof of Lemma~\ref{lem:hlm-1c} inserts, and the clock at that padding. At the padding $v$ of (c), $K^2+h=o(v)$ and $\log Q(v)=O(b_0^{B_O})=o(h)$ (Lemma~\ref{lem:f1-index}).
\end{remark}

\begin{remark}[Other obfuscation exponents]\label{rem:f1-cO}\leanref{rem:f1-cO}
Theorem~\ref{thm:F1}(iii) assumes $c_O=1$. For $0<c_O<1$, an obfuscator called at the parameter $w'=\lceil v^{1/c_O}\rceil$ has correctness error $2^{-w'}\le2^{-v}$ and security $2^{1-w'^{c_O}}\le2^{1-v}$ against tests of size $2^v$. We draw no conclusion from this, since Appendix~\ref{app:hlm} states its comparisons at the padding $v$ with the obfuscator called at $v$.
\end{remark}

\providecommand{\Ser}{\mathsf{Ser}}
\providecommand{\Smp}{\mathsf{Smp}}
\providecommand{\tSmp}{\mathsf{tSmp}}

\section{Family 2 gives the generator, the root and a hidden lossy map}\label{sec:fam-f2}

This section proves Theorem~\ref{thm:F2}, the counterpart of Theorem~\ref{thm:F1} for the five forms of Definition~\ref{def:fam2}, rows~4 to~7 of Table~\ref{tab:forms}. In these forms a test may have advantage close to~$1$, but the number of samples and the size bound are exponential in a power of the dimension. Grouping the samples into independent blocks turns this into the small advantages that the generator, the root and the map need. We treat three forms directly. Definition~\ref{def:fam2}(a) gives only a coarse map (Definition~\ref{def:hlm-coarse}), and its root uses a larger dimension than its map. Definition~\ref{def:fam2}(c) and~(e) give fine maps, and at the constant noise of~(e) the hiding comparison holds for an obfuscated circuit that calls the map. The other two forms reach Theorem~\ref{thm:F1} through implications between forms.

Section~\ref{sec:f2-params} fixes the parameters, and Section~\ref{sec:f2-thm} states the theorem. Sections~\ref{sec:f2-group} and~\ref{sec:f2-prg} give the generator and the root. Section~\ref{sec:f2-map} builds the map and proves~\ref{H1}--\ref{H4}. Section~\ref{sec:f2-ch} treats the host form at constant noise, Section~\ref{sec:f2-impl} proves the implications, and Section~\ref{sec:f2-proof} proves the theorem.

\subsection{Parameters}\label{sec:f2-params}

Throughout this section, (a)--(e) are the items of Definition~\ref{def:fam2}: (a) is the form of row~4 of Table~\ref{tab:forms}, (b) and~(d) are the two variants of row~5, (c) is the form of row~6, and~(e) is the form of row~7. At an inverse-polynomial noise rate we write $\delta=r_0/s_0$ in lowest terms, with positive integers $r_0<s_0$. For $N\ge2$ we write
\[
 \alpha_0=\frac{1-\delta}2,\qquad x=\lceil\log N\rceil,\qquad f=\max\{1,\lceil\log x\rceil\}.
\]
In~(c) the form has an integer function $F$, and we put $\varphi(N)=\lfloor\sqrt{F(N)}\rfloor$ and $\psi(N)=\lceil N^{\alpha_0}/\varphi(N)\rceil$. In~(e) the form has a count function $H$, the concrete one or a power $\lceil N^\alpha\rceil$, and an integer $B_O\ge2$, which is the exponent of the time bound in Construction~\ref{con:f2-map}.

Table~\ref{tab:f2-params} lists the main parameters of the three forms that we treat directly. The displays after it define them.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
 & (a), row 4 & (c), row 6 & (e), row 7\\
\midrule
noise rate at dimension $N$ & $N^{-\delta}$ & $N^{-\delta}$ & $2^{-16}$\\
stretch dimensions $\mathcal N_X$ & $\{2^{s_0j}:j\ge64\}$ & $\{2^{s_0j}:j\ge64\}$ & $\{u:u\ge2\}$\\
exponent $\nu_X$ & $(1-\delta)/4$ & $(1-\delta)/4$ & $1/2$\\
main dimension $n$ & $2^{2s_0j_0}$ & $2^{2s_0j_0}$ & $2^{x_n}$\\
root dimension $n_X$ & $n_R$ & $n$ & $n$\\
hiding parameter & $Y_\star$ & $e=h\lfloor\sqrt{\varphi(n)}\rfloor$ & $e=hb$\\
internal error $\eta_{\rm int}$ & $2^{-10h}$ & $2^{-10e}$ & $2^{-10e}$\\
padding $v$ & $(C_{\rm in}+2)^4$ & $(C_{\rm in}+2)^4$ & $(W_e+u'+C_{\rm in})^{40}$\\
time bound $Q(v)$ & $(v+2)^{B_O}$ & $(v+2)^{B_O}$ & $2^{B_O\lceil\log(v+2)\rceil^{B_O}}$\\
root error $\delta_0$ & $2^{-H_R/16}+2^{-2n_R}+2^{-8n_R}$ & $2^{-100a}+2^{-2n}+2^{-8n}$ & $2^{-100a}+2^{-2n}+2^{-n}$\\
root test size $S_0$ & $2^{H_R/16}$ & $2^{100a}$ & $2^{120a}$\\
\bottomrule
\end{tabular}
\caption{The parameters of the three forms of Definition~\ref{def:fam2} treated directly. The symbols are defined in Section~\ref{sec:f2-params}.}\label{tab:f2-params}
\end{table}

\paragraph{Common parameters.} Put $h=\lceil\log(\lambda+2)\rceil$ and $b=\lceil\log(h+2)\rceil$. Once the main dimension $n$ is fixed, put $x_n=\log n$ (each $n$ below is a power of two) and
\[
 K=2^{14}(n+1)\lceil\log(n+1)\rceil,\qquad r=K/16,\qquad \ell=K+3,\qquad B_0=2^{20}(K+1)^2 .
\]

\paragraph{Forms (a) and (c).} Put $j_0=\min\{j\ge64:2^{(s_0-r_0)j}\ge h\}$ and $n=2^{2s_0j_0}$. Then $n^{\alpha_0}=2^{(s_0-r_0)j_0}$ and $n^{-\delta}=2^{-2r_0j_0}$ are powers of two. In~(a), with $H(N)=\lceil2^{72}N^{\alpha_0}\rceil$ as in the form and $\rho$ its witness function, put
\[
\begin{aligned}
 a&=2^{60}n^{\alpha_0},\qquad q_\parallel=\max\{1,\min(b,\lfloor\rho(n)^{1/8}\rfloor)\},\qquad k=64q_\parallel,\qquad e=hq_\parallel,\\
 Y_\star&=H(n)\min(h,\lfloor\sqrt{\rho(n)}\rfloor),\qquad \eta_{\rm int}=2^{-10h},\\
 j_R&=2j_0+\lfloor(\log x_n)/s_0\rfloor,\qquad n_R=2^{s_0j_R},\qquad H_R=H(n_R),\\
 b_0&=\lfloor n^{\alpha_0}/2\rfloor,\qquad t=\lceil100(n+1)/b_0\rceil,\qquad m_{\rm sel}=t2^{b_0}.
\end{aligned}
\]
In~(c) put
\[
\begin{aligned}
 a&=\lfloor2^{54}n^{1-\delta}/\psi(n)\rfloor,\qquad e=h\lfloor\sqrt{\varphi(n)}\rfloor,\qquad \eta_{\rm int}=2^{-10e},\\
 b_0&=\max\{1,\lfloor\psi(n)/2\rfloor\},\qquad t=\lceil100(n+1)/b_0\rceil,\qquad m_{\rm sel}=t2^{b_0}.
\end{aligned}
\]

\paragraph{Form (e).} Put $a=hb^4$, $x_n=\min\{j\ge2:H(2^j)\ge512a\}$ and $n=2^{x_n}$, and
\[
 e=hb,\qquad \eta_{\rm int}=2^{-10e},\qquad t=\lceil100K/b_0\rceil,\qquad m_{\rm sel}=t2^{b_0},
\]
where $b_0=2^{4\lceil\sqrt{x_n}\rceil}$ for the concrete count and $b_0=2^{\lceil(1-\alpha)x_n\rceil}(x_n+2)^8$ for the power count.

\paragraph{The padding.} In~(a) and~(c) let $u_{\rm aux}$ be the least $2^{s_0j}$ with $j\ge64$ and $2^{(s_0-r_0)j}\ge B_0^{16}$. In~(e) let $u_{\rm aux}=B_0^8$. Put
\[
 R_{\rm in}=2^{16}+h+K+B_0+u_{\rm aux}+m_{\rm sel},\qquad C_{\rm in}=R_{\rm in}^{1024}
\]
in~(c) and~(e), and the same with $\lambda$ in place of $h$ in~(a). In~(a) and~(c) put $v=(C_{\rm in}+2)^4$. In~(e) put
\[
\begin{aligned}
 c_H&=2K+12,\qquad d_H=8K(K+1)(c_H+1),\qquad u'=W_e^8,\\
 W_e&=(2^{16}+h+B_0+u_{\rm aux}+n+K+e+c_H+d_H+b_{\rm map})^8,
\end{aligned}
\]
and $v=(W_e+u'+C_{\rm in})^{40}$. In all three forms put $w=\lfloor v/3\rfloor$, the number of inputs and of outputs of a typed padding at~$v$ (Construction~\ref{con:f2-map}). Here $b_{\rm map}$ is the length of the tape of the clear maps, with the convention for a failed layout in Construction~\ref{con:f2-map}, and $c_H$ and $d_H$ are the values of $c$ and $d_H$ in~\eqref{eq:fam-params} at $k=1$ and $\ell=K+3$. Put $J=\lceil4K/a\rceil$. The quantities $\eta_{\rm int}$, $a$, $J$, $b_0$, $t$, $m_{\rm sel}$, $B_0$ and $u_{\rm aux}$ enter the clear maps and the hiding comparisons of Appendix~\ref{app:hlm}. In~(a) the index length $e=hq_\parallel$ and the number $k$ of maps per level are those of Theorem~\ref{thm:I}(b) (Lemma~\ref{lem:f2-q}). In~(c) and~(e), $C_{\rm in}$ is the bound on clear circuits of Appendix~\ref{app:hlm}; in~(e) it is the bound $C_{\rm in}$ of Definition~\ref{def:hlm-2e-params}. In~(a), $C_{\rm in}$ is at least the bound with $h$ in place of $\lambda$, which Appendix~\ref{app:hlm} uses.

The next two lemmas collect the facts about these parameters that the proofs use. The tape length $b_{\rm map}$ is bounded by a polynomial in~$h$: in~(a) and~(c) by Lemma~\ref{lem:f2-size} below, and in~(e) by Lemma~\ref{lem:hlm-2e-maps}(d), which gives $b_{\rm map}\le2G(u_{\rm aux})+K^2J$.

\begin{lemma}[the dimensions]\label{lem:f2-sched}\leanref{lem:f2-sched}
The following hold for all large $\lambda$.
\begin{enumerate}[label=(\arabic*)]
\item In~(a) and~(c), $h\le n^{\alpha_0}<2^{s_0-r_0}h$ and $b_0/x_n\to\infty$. In all three forms, $h=o(n)$, $n$ is bounded by a polynomial in $h$, $\log K=O(\log h)$, $K\ge n$ and $8n+1\le K/16$.
\item In~(a), $nx_n2^{-s_0}<n_R\le nx_n$, $n_R\in\mathcal N_X$, $8n_R+1\le K/16$ and $H_R/h\to\infty$. Moreover $Y_\star$ is nondecreasing in $\lambda$ and computable in time polynomial in $\lambda$, $Y_\star/h\to\infty$ and $Y_\star=O(h^2)$.
\item In~(c), $\varphi(n)\to\infty$, $\psi(n)=o(h)$, $e/h\to\infty$, $e=o(a)$ and $a=o(n)$.
\item In~(e), $512a\le H(n)\le1024a$, $a/h\to\infty$, $a=o(n)$, $x_n=\Theta(\log h)$, $b_0/\log h\to\infty$ and $b_0^{B_O}=o(h)$.
\item In~(c) and~(e), $e/\log\lambda\to\infty$ and $e\le K/4$. In all three forms, $K(4\eta_{\rm int}+2^{-r})$ is at most $2^{-h}$ in~(a) and at most $2^{-e}$ in~(c) and~(e).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $h\to\infty$, eventually $j_0>64$, and by the minimality of $j_0$, $2^{(s_0-r_0)(j_0-1)}<h\le2^{(s_0-r_0)j_0}$. As $\alpha_0<1/2$, this gives $h^2\le n<(2^{s_0-r_0}h)^{1/\alpha_0}$, so $x_n=O(\log h)$. In~(a), $b_0\ge h/2-1$. In~(c), $\varphi(n)\le\sqrt{F(n)}\le\sqrt{x_n}$, so $b_0\ge\psi(n)/2-1\ge n^{\alpha_0}/(2\varphi(n))-1\ge h/(2\sqrt{x_n})-1$. In both, $b_0/x_n\to\infty$. In~(e), $n\ge H(n)\ge512a=512hb^4$, since both count functions satisfy $H(N)\le N$, and $n=2^{x_n}$ is polynomial in $h$ by~(4). The rest follows from $K\ge n$ and $K/16=2^{10}(n+1)\lceil\log(n+1)\rceil\ge8n+1$.

(2) Write $2^{s_0\lfloor y/s_0\rfloor}\in(2^{y-s_0},2^y]$ with $y=\log x_n$; this gives the bounds on $n_R$, and $8nx_n+1\le K/16$. Also $j_R\ge2j_0\ge128$. Next, $H_R\ge2^{72}(nx_n2^{-s_0})^{\alpha_0}\ge2^{72-s_0}hx_n^{\alpha_0}$. The index $j_0$ is nondecreasing in $h$, and $H$ and $\rho$ are nondecreasing, so $Y_\star$ is nondecreasing; it is computed from $n$ by integer roots, and $n$ is polynomial in $h$. Since $H(n)\ge2^{72}h$, $Y_\star/h\ge2^{72}\min(h,\lfloor\sqrt{\rho(n)}\rfloor)\to\infty$, and $Y_\star\le H(n)h=O(h^2)$.

(3) $F(n)\to\infty$ and $F(n)\le x_n$, so $\varphi(n)\to\infty$ and $\varphi(n)\le\sqrt{x_n}$. Then $\psi(n)\le n^{\alpha_0}/\varphi(n)+1<2^{s_0-r_0}h/\varphi(n)+1=o(h)$, and $\psi(n)\le2n^{\alpha_0}/\varphi(n)$. Hence $a\ge2^{53}n^{\alpha_0}\varphi(n)-1\ge2^{52}h\varphi(n)$, while $e\le h\sqrt{\varphi(n)}$ and $e/h=\lfloor\sqrt{\varphi(n)}\rfloor\to\infty$. Finally $a\le2^{54}n^{\alpha_0}\varphi(n)\le2^{54}n^{\alpha_0}\sqrt{x_n}=o(n)$.

(4) Both count functions satisfy $H(2^{j+1})\le2H(2^j)$. By the minimality of $x_n$, eventually $H(n)\le2H(n/2)<1024a$. Also $a/h=b^4\to\infty$, and $a\le H(n)/512=o(n)$ since $H(N)=o(N)$. From $512a\le H(2^{x_n})\le1024a$ we get $x_n-\lceil\sqrt{x_n}\rceil=\log a+O(1)$ for the concrete count and $\alpha x_n=\log a+O(1)$ for the power count, so $x_n=\Theta(\log h)$. For the concrete count $\log b_0=\Theta(\sqrt{\log h})$, so $b_0/\log h\to\infty$ and $b_0^{B_O}=2^{O(\sqrt{\log h})}=o(h)$. For the power count $b_0\ge x_n^8$, so $b_0/\log h\to\infty$. Put $\kappa=(1-\alpha)/\alpha$; then $2^{(1-\alpha)x_n}=\Theta(a^\kappa)$, so $b_0^{B_O}=\Theta(a^{\kappa B_O}x_n^{8B_O})$. Since $\alpha>B_O/(B_O+1)$, $\kappa B_O<1$, and as $a=hb^4$ this is $o(h)$.

(5) In~(c), $e\le h\sqrt{x_n}\le n^{\alpha_0}x_n\le K/4$; in~(e), $e\le a\le n\le K/4$. In both, $e/h\to\infty$ and $h\ge\log\lambda$. Since $\log K=O(\log h)$, eventually $4K\eta_{\rm int}\le2^{-h-1}$ in~(a) and $\le2^{-e-1}$ in~(c), (e). Since $h$ and $e$ are $o(n)$ and $K/16\ge2^{10}n$, also $K2^{-K/16}\le2^{-h-1}$ and $\le2^{-e-1}$.
\end{proof}

\begin{lemma}[the padding]\label{lem:f2-pad}\leanref{lem:f2-pad}
For all large $\lambda$, $v\ge48C_{\rm in}$, $C_{\rm in}\ge K+4$ and $Q(v)\ge v\ge16$. In~(a), $v\ge\lambda$ and $Q(v)$ is bounded by a polynomial in $\lambda$. In~(c), $\log Q(v)=o(h)$. In~(e), $W_e$ and $u'$ are bounded by polynomials in $h$, $C_{\rm in}$ exceeds every fixed power of $h$, $\log v=\Theta(b_0)$ and $\log Q(v)=O(b_0^{B_O})=o(h)$.
\end{lemma}

\begin{proof}
In all forms $B_0$ is polynomial in $K$, and so is $u_{\rm aux}$: in~(a) and~(c) the minimal $j$ gives $u_{\rm aux}<\max\{2^{64s_0},2^{s_0}B_0^{16s_0/(s_0-r_0)}\}$. So all the summands of $R_{\rm in}$ other than $m_{\rm sel}$, and $\lambda$ in~(a), are polynomial in $h$ by Lemma~\ref{lem:f2-sched}(1). By the definitions in Table~\ref{tab:f2-params}, $C_{\rm in}\ge R_{\rm in}^2\ge K+4$ and $Q(v)\ge v\ge16$. In~(a) and~(c), $v=(C_{\rm in}+2)^4\ge48C_{\rm in}$; in~(e), $v\ge C_{\rm in}^{40}$ (see below).

In~(a), $R_{\rm in}\ge\lambda$. Also $b_0\le n^{\alpha_0}/2<2^{s_0-r_0-1}h$, and $2^h\le2\lambda+4$, so $m_{\rm sel}\le100(n+1)2^{b_0}$ is polynomial in $\lambda$. Hence $R_{\rm in}$, $v$ and $Q(v)=(v+2)^{B_O}$ are polynomial in $\lambda$.

In~(c), $\log m_{\rm sel}\le\psi(n)+\log(101(n+1))=o(h)$ by Lemma~\ref{lem:f2-sched}(3), so $\log R_{\rm in}=o(h)$. Then $\log v\le4096\log R_{\rm in}+4=o(h)$, and $\log Q(v)=B_O\log(v+2)=o(h)$.

In~(e), $2^{b_0}\le m_{\rm sel}\le R_{\rm in}$ and $\log R_{\rm in}\le b_0+O(\log h)$. Since $b_0/\log h\to\infty$, $\log C_{\rm in}=1024\log R_{\rm in}=\Theta(b_0)$, and $C_{\rm in}$ exceeds every fixed power of $h$. Every summand in $W_e$ is polynomial in $h$; for $b_{\rm map}$ this is Lemma~\ref{lem:hlm-2e-maps}(d). So $W_e$ and $u'=W_e^8$ are polynomial in $h$, and eventually $W_e+u'\le C_{\rm in}$. Then $C_{\rm in}^{40}\le v\le(2C_{\rm in})^{40}$, so $\log v=\Theta(b_0)$, and $\log Q(v)=B_O\lceil\log(v+2)\rceil^{B_O}=O(b_0^{B_O})$, which is $o(h)$ by Lemma~\ref{lem:f2-sched}(4).
\end{proof}

\subsection{The theorem}\label{sec:f2-thm}

\begin{theorem}[family 2 gives the generator, the root and a hidden lossy map]\label{thm:F2}\leanref{thm:F2}
Let $X$ be one of the five forms of Definition~\ref{def:fam2}, with $\delta=r_0/s_0$ in lowest terms in~(a)--(d), and with all its constants and functions fixed before $\lambda$. In~(e) the integer $B_O\ge2$ of the form is the exponent of the obfuscator in~(iii), fixed before the power $\alpha$. Let $\nu_X$, $n$, $n_X$, $K$, $r$, $Y_\star$, $e$, $v$, $Q$, $\delta_0$ and $S_0$ be as in Table~\ref{tab:f2-params}. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item In~(a), (c) and~(e), $X$ implies a generator with exponential security (Definition~\ref{def:prgplus}) with $c_G=\nu_X/5$.
\item In~(a), (c) and~(e), let $\RKey(1^\lambda)$ output a uniform matrix $\mathbf{A}\in\F^{8n_X\times n_X}$. For $\omega=(\mathbf{s},\vartheta)$ with $\mathbf{s}\in\F^{n_X}$ and $\vartheta\in\{0,1\}^{4n_X}$, let $\RStr(\mathbf{A},\omega)=\mathbf{A}\mathbf{s}+\mathbf{e}'(\vartheta)$, where $\mathbf{e}'(\vartheta)$ is the error string of the stretch of Section~\ref{sec:f2-prg} at dimension $n_X$. Then $X$ implies~\ref{H5} with $\ell_0=8n_X+1\le K/16$, $m_0=5n_X$ and the root error $\delta_0$, even against every test of size at most $S_0$; and $\delta_0$ is negligible.
\item Assume also an obfuscator $\Obf$ as in Definition~\ref{def:iOplus} with $c_O=1$, and an integer $B_O\ge2$ such that $\Obf$ has the executable format and the fourfold reserve of Construction~\ref{con:f1-map} for the time bound $Q$ of Table~\ref{tab:f2-params}. Then the map $\Pi_X$ of Construction~\ref{con:f2-map}, with its typed padding at~$v$, has input length $K+1$, label length $\ell=K+3$, $r=K/16$, the root of~(ii), errors $\zeta=2^{-v}$ in~\ref{H2} and the following $\eta$ in~\ref{H3} and hiding error $\eta_H$ in~\ref{H4}. Its five algorithms have indexed circuit bound $S_\Pi=O(Q(v)^2)$, which includes hardwired fields, tapes, keys and descriptions of predicates.
 \begin{enumerate}[label=(\alph*)]
 \item[(a)] $\eta=2^{-h}+2^{-v}$, and $\eta_H=2^{-3h}$ against every test of size at most $2^{Y_\star}$. So $\Pi_X$ is $Y_\star$-weakly hidden (Definition~\ref{def:hlm-coarse}).
 \item[(c)] $\eta=2^{-e}+2^{-v}$, and $\eta_H=2^{-3e}$ against every polynomial-size test. So $\Pi_X$ is $e$-hidden (Definition~\ref{def:hlm-fine}).
 \item[(e)] The same as in~(c), with $e=hb$. Moreover, the host form of~\ref{H4} (Remark~\ref{rem:hlm-relative}) holds at the padding $v$ with error $2^{-3e}$ for every host admissible at $(v,C_{\rm in})$ (Lemma~\ref{lem:f2-hostform}). With the clear samplers of Construction~\ref{con:f2-map}, the hypotheses of Remark~\ref{rem:I-host} hold for both count functions, with $\zeta=0$ and $\eta=2^{-e}$ for the clear maps, and the analogue of~(T) holds for the clear indexed sizes (Lemma~\ref{lem:f2-hostI}).
 \end{enumerate}
 The circuits and the bound $S_\Pi$ are constructed in time polynomial in $\lambda$; in~(c) and~(e) they depend on $\lambda$ only through $h$. In every assertion about polynomial-size tests, the polynomial is fixed before the threshold on $\lambda$.
\item If $X$ is~(b), then $X$ implies the form of Definition~\ref{def:fam1}(b) at its third schedule, so (i)--(iii) hold as in Theorem~\ref{thm:F1} for that form, with $e=hf(n)$. If $X$ is~(d), then $X$ implies~(b) at the same $\delta$, so the same holds.
\end{enumerate}
\end{theorem}

Parts~(i) and~(ii) use $X$ alone. Part~(iii) takes the obfuscator as a separate hypothesis; Section~\ref{sec:fam-corollary} obtains it through \Hyp{hyp:O1} or \Hyp{hyp:O2}, under the conventions of Remark~\ref{rem:iOplus-sources}. In~(a), Theorem~\ref{thm:I} applies in its case~(b), with the number of maps of Lemma~\ref{lem:f2-q}. In~(b), (c) and~(d) it applies in case~(a), with a time bound polynomial in $v$ and an indexed size polynomial in $\lambda$. In~(e), the default form of Theorem~\ref{thm:I}, with $T_O=Q$ and the indexed size of~(iii), meets~(T) for the concrete count, and for the power count exactly when $\alpha>B_O^2/(B_O^2+1)$. The host form of Remark~\ref{rem:I-host} needs no such condition and covers the whole range $B_O/(B_O+1)<\alpha<1$ (Remark~\ref{rem:f2-time}).

\subsection{Grouping samples}\label{sec:f2-group}

The forms of Definition~\ref{def:fam2} allow a test advantage close to~$1$ on very many samples. Lemma~\ref{lem:grouping} runs a test with a small advantage on independent groups of samples and compares the fraction of acceptances with the midpoint of its two acceptance probabilities. This gives a test with advantage close to~$1$ on many samples. Lemma~\ref{lem:f2-group} restates the bound in the notation of this section, Lemma~\ref{lem:f2-prefix} applies it to short prefixes, and the root (Lemma~\ref{lem:f2-root}) applies it at the root dimension. The implications of Section~\ref{sec:f2-impl} use Lemma~\ref{lem:hlm-gp-group}, the same statement for forms with $M$ samples, size $M^3$ and gap $1-1/M$.

For a noise rate $p$, a dimension $N$ and a number $m'$ of samples, write $L^{\rm n}_{m'}$ for the law of $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ and $L^{\rm u}_{m'}$ for the law of $(\mathbf{A},\mathbf{u})$, as in Definition~\ref{def:lpn}, with $\mathbf{A}\in\F^{m'\times N}$.

\begin{lemma}[grouping samples]\label{lem:f2-group}\leanref{lem:f2-group}
Let $p\in[0,1]$ and let $N$ and $m$ be positive integers. Suppose that every test of size at most $S$ has advantage at most $\varepsilon<1$ between $L^{\rm n}_m$ and $L^{\rm u}_m$. Let $1\le m'\le m$, $R=\lfloor m/m'\rfloor$, $\varepsilon'\in(0,1]$ and $S'\ge1$ satisfy
\[
 2\exp(-R\varepsilon'^2/2)\le1-\varepsilon\qquad\text{and}\qquad RS'+48m(N+\log m+1)\le S .
\]
Then every test of size at most $S'$ has advantage at most $\varepsilon'$ between $L^{\rm n}_{m'}$ and $L^{\rm u}_{m'}$.
\end{lemma}

\begin{proof}
This is Lemma~\ref{lem:grouping} at dimension $N$ with $M=m$ samples, $m'$ in place of its $m$, $t=S'$, $\beta=\varepsilon'$ and $\gamma=1-\varepsilon\in(0,1]$. Its first condition is our first condition. By the estimate that follows it, its size condition holds when $S\ge RS'+48m(N+\log m+1)$, which is our second condition.
\end{proof}

\begin{lemma}[short prefixes]\label{lem:f2-prefix}\leanref{lem:f2-prefix}
Let $X$ be~(a), (c) or~(e), and let $d\ge1$ be an integer. Under $X$, for all sufficiently large $N$, depending on $d$, every test of size at most $2^{N^{\nu_X}}$ has advantage at most $2^{-N^{\nu_X}}$ between $L^{\rm n}_{m'}$ and $L^{\rm u}_{m'}$ at dimension $N$ and the noise rate of $X$, for every $m'\le N^d$.
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:f2-group} with the samples, size and gap of $X$, and with $S'=2^T$ and $\varepsilon'=2^{-T}$, where $T=N^{\nu_X}$. Let $m$ be the number of samples of $X$; in each case $m\ge2N^d$ eventually, so $R=\lfloor m/m'\rfloor\ge m/(2N^d)$. Since $e^{-y}\le2^{-y}$ for $y\ge0$, the first condition holds once $R\varepsilon'^2/2\ge1+\log(1/(1-\varepsilon))$.

In~(a), $m=2^H$ with $H=\lceil2^{72}N^{\alpha_0}\rceil\ge2^{72}T^2$, $1-\varepsilon=2^{-H}$ and $S=2^{\rho(N)H}$. Then $\log(R\varepsilon'^2/2)\ge H-d\log N-2-2T\ge\log(H+1)$ eventually. For the second condition, $RS'+48m(N+\log m+1)\le2^{H+T}+48\cdot2^H(N+H+1)\le2^{2H}\le2^{\rho(N)H}$ once $\rho(N)\ge2$, which holds eventually since $\rho$ is nondecreasing and unbounded.

In~(c), write $A$ and $B$ for the numbers $H$ and $H'$ of Definition~\ref{def:fam2}\ref{fam2-nl} at dimension $N$. Then $m=2^A$, $S=2^{A+B}$ and $1-\varepsilon=2^{-J_0}$ with $J_0=2^{A-B}$, since $A>B$ eventually. The first condition holds once $A-d\log N-2-2T\ge A-B+1$, that is, $B\ge2T+d\log N+3$, which holds eventually since $B\ge2^{69}T^2$. For the second, $2^{A+T}+48\cdot2^A(N+A+1)\le2^{A+B}$ eventually.

In~(e), $m=2^H$, $S=2^{3H}$ and $1-\varepsilon=2^{-H}$, with $T=\sqrt N$. Both count functions satisfy $\sqrt N=o(H)$: the concrete one is at least $N2^{-\sqrt{\log N+1}-1}$, and the power has $\alpha>B_O/(B_O+1)\ge2/3$. The first condition follows as in~(a). For the second, $2^{H+T}+48\cdot2^H(N+H+1)\le2^{3H}$ eventually.
\end{proof}

\subsection{The generator and the root}\label{sec:f2-prg}

The generator and the root both come from one stretch: from a short seed it computes a public matrix and noisy parities, with the noise drawn from a uniform fraction by splitting intervals. Lemma~\ref{lem:f2-sampler} bounds the statistical distance of this noise from independent noise, and Lemma~\ref{lem:f2-stretch} combines it with Lemma~\ref{lem:f2-prefix}. Lemma~\ref{lem:f2-prg} iterates the stretch to double the length, and Lemma~\ref{lem:f2-root} uses it once at the root dimension, with a stronger comparison from Lemma~\ref{lem:f2-group}.

\paragraph{The stretch.} For $u\ge2$ let $p_u$ be the noise rate of $X$ at dimension $u$: $p_u=u^{-\delta}$ in~(a) and~(c), which equals $2^{-r_0j}$ for $u=2^{s_0j}\in\mathcal N_X$, and $p_u=2^{-16}$ in~(e). For $u\in\mathcal N_X$, $p_u$ is a power of two. Let $G(u)=8u^2+5u$. The stretch $S_u$ reads a string of $G(u)$ bits as a matrix $\mathbf{A}\in\F^{8u\times u}$, a secret $\mathbf{s}\in\F^u$ and a fraction $\vartheta\in[0,1)$ written with $4u$ binary digits. It computes an error string $\mathbf{e}'(\vartheta)\in\F^{8u}$ by splitting intervals: start with $[0,1)$; at step $i=1,\dots,8u$ split the current interval $[\beta_-,\beta_+)$ at $\beta_-+(1-p_u)(\beta_+-\beta_-)$, set the $i$-th bit to $0$ if $\vartheta$ lies in the left part and to~$1$ otherwise, and keep that part. It outputs
\[
 S_u(\mathbf{A},\mathbf{s},\vartheta)=(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e}'(\vartheta)),
\]
a string of $G(u)+3u$ bits. Since $p_u$ is a power of two, all endpoints are dyadic with $O(u\log u)$ bits, and $S_u$ is computed exactly with $O(u^3)$ gates. The interval kept for a string $\mathbf{y}\in\F^{8u}$ has length $P(\mathbf{y})=p_u^{\wt(\mathbf{y})}(1-p_u)^{8u-\wt(\mathbf{y})}$, its probability under $\Ber_{p_u}^{8u}$, and these intervals partition $[0,1)$.

\begin{lemma}[the sampled noise]\label{lem:f2-sampler}\leanref{lem:f2-sampler}
Let $u\in\mathcal N_X$ and let $\vartheta$ be uniform on the multiples of $2^{-4u}$ in $[0,1)$. Then $\SD(\mathbf{e}'(\vartheta),\Ber_{p_u}^{8u})$ is at most $2^{-2u}+2^{-8u}$ in~(a) and~(c), and at most $2^{-2u}+2^{-u}$ in~(e).
\end{lemma}

\begin{proof}
A half-open interval of length $P$ contains at least $P2^{4u}-1$ multiples of $2^{-4u}$. So $\Pr[\mathbf{e}'(\vartheta)=\mathbf{y}]\ge P(\mathbf{y})-2^{-4u}$ for every $\mathbf{y}$. The statistical distance is the sum over $\mathbf{y}$ of the deficits $\max\{0,P(\mathbf{y})-\Pr[\mathbf{e}'(\vartheta)=\mathbf{y}]\}$. We split the strings by weight.

\emph{Light strings}, of weight at most $u/4=8u/32$. For $\beta\le1/2$ and $M\ge1$, the strings of length $M$ and weight at most $\beta M$ number at most $2^{MH_2(\beta)}$, where $H_2$ is the binary entropy: summing $\beta^k(1-\beta)^{M-k}\ge2^{-MH_2(\beta)}$ over these strings gives at most~$1$. Here $H_2(1/32)=5/32+(31/32)\log(32/31)<5/32+3/64<1/4$, using $\ln(32/31)\le1/31$ and $\ln2>2/3$. So there are at most $2^{2u}$ light strings, and their deficits sum to at most $2^{2u}2^{-4u}=2^{-2u}$.

\emph{Heavy strings}, of weight greater than $u/4$. Their deficits sum to at most $\Pr[\wt(\mathbf{e})>u/4]$ for $\mathbf{e}\leftarrow\Ber_{p_u}^{8u}$. In~(a) and~(c), $p_u=2^{-r_0j}$ with $j\ge64$, so each heavy string has $P(\mathbf{y})\le2^{-r_0ju/4}\le2^{-16u}$, and there are at most $2^{8u}$ of them; the sum is at most $2^{-8u}$. In~(e), $\mathbb E\,2^{8\wt(\mathbf{e})}=(1+255p_u)^{8u}\le\exp(8u/256)\le2^{u}$, so by Markov's inequality $\Pr[\wt(\mathbf{e})>u/4]\le2^u2^{-2u}=2^{-u}$.
\end{proof}

\begin{lemma}[the stretch]\label{lem:f2-stretch}\leanref{lem:f2-stretch}
Let $X$ be~(a), (c) or~(e). Under $X$, for all large $u\in\mathcal N_X$, every test of size at most $2^{u^{\nu_X}}$ has advantage at most
\[
 e_0(u)=2^{-u^{\nu_X}}+2^{-2u}+2^{-8u}\ \text{in (a), (c)},\qquad e_0(u)=2^{-\sqrt u}+2^{-2u}+2^{-u}\ \text{in (e)},
\]
between $S_u(\U_{G(u)})$ and $\U_{G(u)+3u}$.
\end{lemma}

\begin{proof}
On a uniform input, $\mathbf{A}$, $\mathbf{s}$ and $\vartheta$ are independent and uniform, so $\mathbf{e}'(\vartheta)$ is independent of $(\mathbf{A},\mathbf{s})$. Replacing it by $\mathbf{e}\leftarrow\Ber_{p_u}^{8u}$, independent of $(\mathbf{A},\mathbf{s})$, changes the law of $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e}')$ by at most $\SD(\mathbf{e}',\mathbf{e})$ in statistical distance, which bounds the change of every acceptance probability (Section~\ref{sec:conventions}). Lemma~\ref{lem:f2-sampler} bounds it. The pair $(\mathbf{A},\mathbf{A}\mathbf{s}+\mathbf{e})$ has the law $L^{\rm n}_{8u}$ at dimension $u$ and rate $p_u$, and $8u\le u^2$. Lemma~\ref{lem:f2-prefix} with $d=2$ bounds the advantage of the test itself between it and $L^{\rm u}_{8u}$, the uniform string, by $2^{-u^{\nu_X}}$.
\end{proof}

\begin{lemma}[$X$ gives the generator]\label{lem:f2-prg}\leanref{lem:f2-prg}
For a seed length $l$ at least $l_X$, the value of $G$ at the least element of $\mathcal N_X$, let $u_l$ be the largest $u\in\mathcal N_X$ with $G(u)\le l$. Define $\mathsf G:\{0,1\}^l\to\{0,1\}^{2l}$ as follows. For $l<l_X$, output the seed twice. Otherwise let $\sigma_0$ be the first $G(u_l)$ bits of the seed; for $i=1,\dots,2l$ let $(\sigma_i,\beta_i)$ be the first $G(u_l)+1$ bits of $S_{u_l}(\sigma_{i-1})$; and output $\beta_1\cdots\beta_{2l}$. In~(a), (c) and~(e), $\mathsf G$ is deterministic polynomial-time, and under $X$, for all large $l$, every test of size at most $2^{l^{c_G}}$ with $c_G=\nu_X/5$ has advantage at most $2^{-l^{c_G}}$ between $\mathsf G(\U_l)$ and $\U_{2l}$.
\end{lemma}

\begin{proof}
Write $u=u_l$ and $g=G(u)$. Finding $u$ takes $O(\log l)$ comparisons, and $\mathsf G$ uses $2l$ stretches of $O(u^3)$ gates each, so it is deterministic polynomial-time and has at most $c_1lu^3$ gates for a constant $c_1$.

For $0\le k\le2l$ let $\mathcal G_k$ be the output law when $\beta_1,\dots,\beta_k$ and $\sigma_k$ are independent and uniform and steps $k+1,\dots,2l$ are computed honestly. Then $\mathcal G_0=\mathsf G(\U_l)$, since $\sigma_0$ is uniform, and $\mathcal G_{2l}=\U_{2l}$. Let $D$ be a test of size $S_D$. For $1\le k\le2l$ consider the following test of a string $y$ of $g+3u$ bits. Draw $k-1$ independent uniform bits as $\beta_1,\dots,\beta_{k-1}$, take the first $g+1$ bits of $y$ as $(\sigma_k,\beta_k)$, compute steps $k+1,\dots,2l$ honestly, and apply $D$ to the $2l$ emitted bits. If $y=S_u(\U_g)$, the input to $D$ has law $\mathcal G_{k-1}$, since in $\mathcal G_{k-1}$ the state $\sigma_{k-1}$ is uniform and independent of $\beta_1,\dots,\beta_{k-1}$. If $y$ is uniform, the input to $D$ has law $\mathcal G_k$. Fixing the $k-1$ random bits to their best value gives a test of size at most $S_D+c_1lu^3$ whose advantage is at least that of $D$ between $\mathcal G_{k-1}$ and $\mathcal G_k$. If $S_D+c_1lu^3\le2^{u^{\nu_X}}$, Lemma~\ref{lem:f2-stretch} bounds each step by $e_0(u)\le3\cdot2^{-u^{\nu_X}}$, since $\nu_X\le1/2$. Summing over $k$, the advantage of $D$ is at most $6l2^{-u^{\nu_X}}$.

The next element of $\mathcal N_X$ after $u$ is at most $2^{s_X}u$, with $s_X=s_0$ in~(a) and~(c) and $s_X=1$ in~(e). Its value of $G$ exceeds $l$, and $G(2^{s_X}u)\le4^{s_X}G(u)\le13\cdot4^{s_X}u^2$, so $u^{\nu_X}\ge c_2l^{\nu_X/2}$ for a constant $c_2>0$. So for all large $l$, $u^{\nu_X}$ exceeds $l^{\nu_X/5}+\log(6l)$ and $1+\max\{l^{\nu_X/5},\log(c_1lu^3)\}$. Then every test of size $S_D\le2^{l^{\nu_X/5}}$ satisfies $S_D+c_1lu^3\le2^{u^{\nu_X}}$, and its advantage is at most $6l2^{-u^{\nu_X}}\le2^{-l^{\nu_X/5}}$.
\end{proof}

\begin{lemma}[the root]\label{lem:f2-root}\leanref{lem:f2-root}
Let $X$ be~(a), (c) or~(e), and let $\RKey$ and $\RStr$ be as in Theorem~\ref{thm:F2}(ii). Under $X$, for all large $\lambda$: $\ell_0=8n_X+1\le K/16$; $2^{m_0-\ell_0+1}=2^{-3n_X}\le\delta_0$; every test of size at most $S_0$ has advantage at most $\delta_0$ between $(\mathbf{A},\RStr(\mathbf{A},\U_{5n_X}))$ and $(\mathbf{A},\U_{8n_X})$; for every $c$, eventually $\lambda^c\le S_0$; and $\delta_0$ is negligible.
\end{lemma}

\begin{proof}
\emph{Lengths.} Lemma~\ref{lem:f2-sched}(1) and~(2) give $8n_X+1\le K/16$, and $2^{-3n_X}\le2^{-2n_X}\le\delta_0$.

\emph{The comparison.} Write $u=n_X$; then $u\in\mathcal N_X$, by Lemma~\ref{lem:f2-sched}(2) in~(a) and since $n=2^{s_0\cdot2j_0}$ in~(c). With $\mathbf{A}$ uniform, $(\mathbf{A},\RStr(\mathbf{A},\U_{5u}))=S_u(\U_{G(u)})$. As in the proof of Lemma~\ref{lem:f2-stretch}, replacing the sampled noise costs at most $2^{-2u}+2^{-8u}$, respectively $2^{-2u}+2^{-u}$ (Lemma~\ref{lem:f2-sampler}). Let $\tau_0$ be the first term of $\delta_0$. It remains to bound by $\tau_0$ the advantage of tests of size at most $S_0$ between $L^{\rm n}_{8u}$ and $L^{\rm u}_{8u}$ at dimension $u$. We apply Lemma~\ref{lem:f2-group} with the samples, size and gap of $X$ at $N=u$, with $m'=8u$, $S'=S_0$ and $\varepsilon'=\tau_0$. In each case $R\ge m/(16u)$, and the first condition holds once $\log(R\tau_0^2/2)\ge\log(1+\log(1/(1-\varepsilon)))$.

In~(a), $N=n_R$, $m=2^{H_R}$, $\tau_0=S_0^{-1}=2^{-H_R/16}$ and $S=2^{\rho(n_R)H_R}$. Then $\log(R\tau_0^2/2)\ge(7/8)H_R-\log(32n_R)\ge\log(H_R+1)$, and $RS'+48m(N+\log m+1)\le2^{17H_R/16}+48\cdot2^{H_R}(n_R+H_R+1)\le2^{2H_R}\le S$ eventually.

In~(c), $N=n$, with $A$ and $B$ as in the proof of Lemma~\ref{lem:f2-prefix}, $m=2^A$, $S=2^{A+B}$, $\tau_0=2^{-100a}$, $S_0=2^{100a}$ and $1-\varepsilon=2^{-J_0}$ with $J_0=2^{A-B}$. Since $\psi(n)\ge n^{\alpha_0}/\varphi(n)$, we have $a\le2^{54}n^{\alpha_0}\varphi(n)$, while $B\ge2^{69}n^{\alpha_0}\sqrt{F(n)}\ge2^{69}n^{\alpha_0}\varphi(n)$. So $B\ge200a+\log(32n)+2$, and the first condition holds as in Lemma~\ref{lem:f2-prefix}. Also $2^{A+100a}+48\cdot2^A(n+A+1)\le2^{A+B}$.

In~(e), $N=n$, $m=2^{H(n)}$, $S=2^{3H(n)}$, $\tau_0=2^{-100a}$ and $S_0=2^{120a}$. By Lemma~\ref{lem:f2-sched}(4), $512a\le H(n)\le1024a$, so $\log(R\tau_0^2/2)\ge312a-\log(32n)\ge\log(H(n)+1)$, and $2^{H(n)+120a}+48\cdot2^{H(n)}(n+H(n)+1)\le2^{3H(n)}$.

\emph{Polynomial tests and negligibility.} A test of size $\lambda^c$ has $\log$-size at most $ch$. The exponents $H_R/16$, $100a$ and $120a$ divide by $h$ to a quantity that tends to infinity, by Lemma~\ref{lem:f2-sched}(2)--(4), and so do $n_R\ge n$ and $n$, by Lemma~\ref{lem:f2-sched}(1). Hence $S_0\ge\lambda^c$ eventually, and every term of $\delta_0$ is at most $2^{-\omega(h)}$, which is negligible.
\end{proof}

\subsection{The map}\label{sec:f2-map}

The map key is an obfuscated clear circuit, as in Remark~\ref{rem:hlm-instance}. Construction~\ref{con:f2-map} pads, obfuscates and encodes circuits as Construction~\ref{con:f1-map} does, and fixes what the clear maps compute. Lemma~\ref{lem:f2-clear} gives the counts of the clear maps on every tape. Lemma~\ref{lem:f2-host} shows that the key is the obfuscation of the host that makes one call, and Proposition~\ref{prop:f2-h14} derives~\ref{H1}--\ref{H4}.

\begin{construction}[the map $\Pi_X$]\label{con:f2-map}\leanref{con:f2-map}
Let $X$ be~(a), (c) or~(e), with the parameters of Section~\ref{sec:f2-params}, and let $\Obf$ be an obfuscator as in Definition~\ref{def:iOplus} with $c_O=1$.

\emph{Padding and encoding.} We use the typed padding, the executable format, the fourfold reserve and the serialization $\Ser_Q$ of Construction~\ref{con:f1-map}, with the padding $v$, $w=\lfloor v/3\rfloor$ and $Q=Q(v)$ of this section, and $B_O\ge2$ as in Theorem~\ref{thm:F2}(iii); in~(e), $B_O$ is fixed before the power $\alpha$. So a circuit $C$ with at most $w$ inputs, outputs and gates, in particular every circuit of total size at most $w$, has a typed padding $\widehat C$ with exactly $w$ inputs, $w$ outputs and $v-2w$ gates, of total size~$v$. We write
\[
 \Obf_v(C)=\Ser_Q\bigl(\Obf(1^v,\widehat C;\varrho)\bigr)
\]
for fresh coins $\varrho\leftarrow\U_Q$, of which the unused ones are ignored. This is a string of exactly $Q$ bits.

\emph{The clear maps.} A tape $\tau=(\tau_{\rm in},\tau_{\rm out},\tau_{\rm mask})$ has $b_{\rm map}$ bits, where $\tau_{\rm in}$ and $\tau_{\rm out}$ have $G(u_{\rm aux})$ bits each and $\tau_{\rm mask}$ holds the masks of Appendix~\ref{app:hlm}. Let $\pi_{\rm in}$ and $\pi_{\rm out}$ be the seeded permutations of Appendix~\ref{app:hlm} of $\{0,1\}^{K+1}$ and $\{0,1\}^{K+3}$, with seeds $\tau_{\rm in}$ and $\tau_{\rm out}$; both directions are computed exactly for every seed. Put $U_0=2^K$ and $U_{s+1}=\lfloor(1-4\eta_{\rm int})U_s/2\rfloor$. At each stage $s<K-r$, the stage sampler of Appendix~\ref{app:hlm} for $X$ reads the masks of stage $s$ and returns integers $z_{s,j}\ge0$ for $2\le j\le J$. At the start of stage $s$ there are $U_s$ \emph{current} classes of $2^s$ positions each. The stage freezes $U_s-\sum_jjz_{s,j}$ classes of $2^s$ positions, $z_{s,2}-U_{s+1}$ classes of $2^{s+1}$ positions, and $z_{s,j}$ classes of $j2^s$ positions for each $j\ge3$; the other $U_{s+1}$ classes of $2^{s+1}$ positions are current at stage $s+1$. After stage $K-r-1$, the $U_{K-r}$ current classes are \emph{active}. The honest map places the classes on the positions $0,\dots,2^K-1$ as consecutive intervals of their sizes: first the active classes, then the frozen ones in order of stage and, within a stage, of increasing size. The $i$-th active class gets the label $000\Vert[i]_K$, and the $i$-th frozen class gets $001\Vert[i]_K$, where $[i]_K$ is $i$ in $K$ bits. The trap map has $2^K$ classes of one position each, and position $i$ gets the label $010\Vert[i]_K$.

On $x\in\{0,1\}^{K+1}$ the honest map $P_\tau$ computes $\pi_{\rm in}(x)=(\beta,i)$ with $\beta\in\{0,1\}$ and $i\in\{0,1\}^K$ read as an integer. If $\beta=1$, then $x$ is \emph{blank} and $P_\tau(x)=(0,0^{K+3})$. Otherwise $P_\tau(x)=(1,\pi_{\rm out}(y))$, where $y$ is the label of the class that contains position $i$. The trap map $P^{\rm trap}_\tau$ is the same with the trap labels. The predicate $V_\tau$ accepts $y'\in\{0,1\}^{K+3}$ if and only if $\pi_{\rm out}^{-1}(y')=000\Vert[i]_K$ with $i<U_{K-r}$. The clear samplers are $\Smp(\tau)=(P_\tau,V_\tau)$ and $\tSmp(\tau)=P^{\rm trap}_\tau$.

\emph{Guards.} Preparation reads $1^\lambda$ once and gives the indexed writers $h$, and also the binary value of $\lambda$ in~(a). Compute the stage data before laying out the tape. Require $J\ge2$ and $U_s\ge1$ at each stage that uses masks. Check that every width exponent $\log W_j(U_s)$ is a nonnegative integer. In~(e) also check that every $d^\star_l$ is positive before computing $\widehat x_{jl}$ and that $\widehat w_*>0$ before using it as a denominator (Definition~\ref{def:hlm-2e-corners}). In~(a) and~(c) check $\mathcal M>0$ before computing the base counts in~\eqref{eq:hlm-terminal}. If these checks fail, use $b_{\rm map}=0$ and mark preparation as failed. Otherwise use the displayed tape layout to compute $b_{\rm map}$. Compute $v$ using this length. In~(e) test $\log Q(v)\le h$ by computing the integer exponent before forming $Q(v)$. Also require $Q(v)\ge16$ and $3C_{\rm in}\le v$. If these checks and the layout checks pass, for each stage test $z_{s,j}\ge0$ and $z_{s,2}\ge U_{s+1}$ at the minimum masks and $\sum_j jz_{s,j}\le U_s$ at the maximum masks. Failure of any of these tests marks preparation as failed.

On failed preparation each clear sampler ignores its tape and returns the constant blank map $(0,0^\ell)$ on $K+1$ inputs, with the constant rejecting predicate on $\ell$ bits for $\Smp$. Both map key generators use the one-bit key $0$, $\MGen$ gives the rejecting predicate, and $\Ap$ returns $\bot$. After successful preparation, if a clear writer exceeds $C_{\rm in}$ steps or its circuit exceeds total size $C_{\rm in}$, the call uses the same default clear circuits, or the same default key and predicate for a map key generator. The one-bit key is rejected by the executable format. The root algorithms are as in part~(ii) of Theorem~\ref{thm:F2}. In row~7 the host compiler uses its fallback of Remark~\ref{rem:I-host} whenever preparation fails, before it calls either clear sampler. On successful preparation and within the writing bounds the algorithms are the following.
\begin{itemize}
\item $\MGen(1^\lambda)$ draws a uniform tape $\tau$ of $b_{\rm map}$ bits and outputs $\mk=\Obf_v(P_\tau)$ and $V=V_\tau$.
\item $\tMGen(1^\lambda)$ draws a uniform tape $\tau$ and outputs $\mk=\Obf_v(P^{\rm trap}_\tau)$.
\item $\Ap(\mk,x)$, for $x\in\{0,1\}^{K+1}$, is the algorithm $\Ap$ of Construction~\ref{con:f1-map} with the parameters of this section.
\item $\RKey$ and $\RStr$ are as in Theorem~\ref{thm:F2}(ii).
\end{itemize}
\end{construction}

We use three facts. The calculations cited from Appendix~\ref{app:hlm} are proved there from the schedule and clear circuit descriptions, independently of this construction's guards and Theorem~\ref{thm:F2}. First, all preparation guards pass for large $\lambda$. The widths are powers of two of size at least $U_s^{0.99}$, by~\eqref{eq:hlm-wbounds} with Lemma~\ref{lem:hlm-terminal}(i) in~(a) and~(c), and by Lemma~\ref{lem:hlm-2e-corners}(a),(d) in~(e). Here $a=o(n)$ in all three forms, by the definition of $a$ in~(a) and Lemma~\ref{lem:f2-sched}(3),(4) in~(c) and~(e). Since $K\ge n$, eventually $J\ge2$. The denominator in~(a) and~(c) satisfies $\mathcal M\ge\theta^2\gamma/2$ by Lemma~\ref{lem:hlm-nominal}. In~(e) the proof of Lemma~\ref{lem:hlm-2e-rates} gives $d^\star_l2^{-(n+1)}\ge\gamma/(2J)$, and the proof of Lemma~\ref{lem:hlm-2e-corners}(b) gives $\widehat w_*\ge2^{-2a-1}$. The clock and padding tests follow from Lemma~\ref{lem:f2-pad}. In~(a) and~(c) the test is that of Lemma~\ref{lem:hlm-terminal}(iii), as the paragraph after Construction~\ref{con:hlm-maps} says, and its conditions~\ref{hlm-B2}--\ref{hlm-B6} hold for all large $\lambda$ by Lemma~\ref{lem:hlm-sched}(a) at the schedule of Lemma~\ref{lem:hlm-2c-sched}, and by part~(d) at that of Lemma~\ref{lem:hlm-2a-sched}; in~(e) it passes by Lemma~\ref{lem:hlm-2e-corners}(c),~(d). Second, for all large $\lambda$ and every tape, the indexed writer writes each of $P_\tau$, $P^{\rm trap}_\tau$ and $V_\tau$ in at most $C_{\rm in}$ steps, and each circuit has total size at most $C_{\rm in}$. In~(a) and~(c) this is Lemma~\ref{lem:f2-size} below. In~(e), Lemma~\ref{lem:hlm-2e-sizes} and its proof give total size at most $C_{\rm in}$ and time at most $R_{\rm in}^{41}$ for one evaluation, so the simulation of machines by circuits stated before Lemma~\ref{lem:f1-size} writes the circuits in $O(R_{\rm in}^{246})\le C_{\rm in}$ steps. Third, every circuit that the proof of hiding puts in place of the map has total size at most $C_{\rm in}$. In~(a) and~(c) these are the clear maps of Construction~\ref{con:hlm-maps} and the other maps named in Lemma~\ref{lem:hlm-sizes}, of total size at most $R^{40}$ there, and $R^{40}$ is at most $C_{\rm in}$ by Lemma~\ref{lem:hlm-sched}(c) at the schedules of Lemmas~\ref{lem:hlm-2a-sched} and~\ref{lem:hlm-2c-sched}, through part~(d) at the first. In~(e) they are bounded by Lemma~\ref{lem:hlm-2e-sizes}. By the guard $3C_{\rm in}\le v$, all these circuits have total size at most $w$, so they have typed paddings at~$v$. In~(a) and~(c), Lemmas~\ref{lem:hlm-2a} and~\ref{lem:hlm-2c} compare the two laws of $\mk$ directly. In~(e), Lemma~\ref{lem:hlm-2e} compares obfuscations of a whole host with the clear map inserted, and the key is the case of the host that makes one call (Lemma~\ref{lem:f2-host}).

\begin{lemma}[the clear maps]\label{lem:f2-clear}\leanref{lem:f2-clear}
Let $X$ be~(a), (c) or~(e), and suppose the preparation checks at $\lambda$ and the circuit-writing checks on tape $\tau$ of Construction~\ref{con:f2-map} pass.
\begin{enumerate}[label=(\arabic*)]
\item The classes of the honest map partition the $2^K$ positions, and their serial numbers fit in $K$ bits.
\item $P_\tau$ and $P^{\rm trap}_\tau$ return $(0,0^{K+3})$ on exactly $2^K$ inputs, and a flag $1$ with a label on the other $2^K$ inputs. On the latter, $P^{\rm trap}_\tau$ is injective.
\item $V_\tau$ accepts exactly $U_{K-r}$ strings, and $U_{K-r}\le2^r$.
\item For $x$ uniform among the inputs with flag $1$, $V_\tau$ accepts the label of $P_\tau(x)$ with probability $U_{K-r}/2^r\ge1-K(4\eta_{\rm int}+2^{-r})$. For all large $\lambda$ this is at least $1-2^{-h}$ in~(a) and at least $1-2^{-e}$ in~(c) and~(e).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We claim that at the start of each stage $s$ the current and the frozen classes together have exactly $2^K$ positions. This holds at $s=0$. At stage $s$ the guards give $\sum_jjz_{s,j}\le U_s$ and $z_{s,2}\ge U_{s+1}$, so all the counts of the stage are nonnegative. The stage groups the $U_s$ current classes into $U_s-\sum_jjz_{s,j}$ single ones and $z_{s,j}$ groups of $j$, for $j\ge2$, so it uses exactly $U_s2^s$ positions, and it carries $U_{s+1}$ of the pairs. This proves the claim, and at the end the active and frozen classes partition the $2^K$ positions. Every class has at least one position, so there are at most $2^K$ classes of each kind.

(2) Since $\pi_{\rm in}$ is a permutation, exactly half of the inputs have $\beta=1$, and each position $i$ is reached by exactly one input with $\beta=0$. In the trap map distinct positions have distinct labels, and $\pi_{\rm out}$ is injective.

(3) Since $\pi_{\rm out}$ is a permutation, $V_\tau$ accepts exactly the $U_{K-r}$ strings $\pi_{\rm out}(000\Vert[i]_K)$ with $i<U_{K-r}$. We claim that $1-s(4\eta_{\rm int}+2^{-r})\le U_s/2^{K-s}\le1$ for $0\le s\le K-r$. Both hold at $s=0$. The upper bound passes to $s+1$ since $U_{s+1}\le U_s/2$. For the lower bound, $U_{s+1}\ge(1-4\eta_{\rm int})U_s/2-1$, so
\[
 \frac{U_{s+1}}{2^{K-s-1}}\ \ge\ (1-4\eta_{\rm int})\frac{U_s}{2^{K-s}}-2^{-(K-s-1)}\ \ge\ \frac{U_s}{2^{K-s}}-4\eta_{\rm int}-2^{-r},
\]
using $U_s\le2^{K-s}$ and $K-s-1\ge r$. At $s=K-r$ the upper bound gives $U_{K-r}\le2^r$.

(4) For such $x$, the position $i$ is uniform on $\{0,\dots,2^K-1\}$ by~(2). The label is accepted if and only if $i$ lies in an active class: frozen labels have prefix $001$, and every active class has a serial number below $U_{K-r}$. The active classes cover $U_{K-r}2^{K-r}$ positions, which gives the probability $U_{K-r}/2^r$. The lower bound is the claim in~(3) at $s=K-r$, and Lemma~\ref{lem:f2-sched}(5) gives the last sentence.
\end{proof}

In~(a) and~(c) the next lemma bounds the written clear maps, as Lemma~\ref{lem:f1-size} does for the forms of Definition~\ref{def:fam1}. By the paragraph after Construction~\ref{con:hlm-maps}, in these forms the seeded permutations of Construction~\ref{con:f2-map} are the keyed permutations of Construction~\ref{con:hlm-perm} for the generator $g_{u_{\rm aux}}$ of Lemma~\ref{lem:hlm-doubling}, with keys of $G(u_{\rm aux})$ bits, and $z_{s,j}=c_j(s)+\mu_j(s)$, with the base counts $c_j(s)$ of~\eqref{eq:hlm-terminal} for $\varpi=\eta_{\rm int}$ and the masks $\mu_j(s)$ of the tape.

\begin{lemma}[the sizes of the clear maps]\label{lem:f2-size}\leanref{lem:f2-size}
Let $X$ be~(a) or~(c), and let $C_{\rm in}$ be as in Section~\ref{sec:f2-params}, with $\lambda$ in place of $h$ in~(a). For all large $\lambda$ and every tape $\tau$, a deterministic algorithm given $h$, the binary value of $\lambda$ in~(a), and the tape $\tau$, writes the circuits $P_\tau$, $P^{\rm trap}_\tau$ and $V_\tau$ in at most $C_{\rm in}$ steps, and each has total size at most $C_{\rm in}$. Moreover $b_{\rm map}\le26u_{\rm aux}^2+K^2J$, which is bounded by a polynomial in~$h$.
\end{lemma}

\begin{proof}
The proof uses the paragraph on stage counts in Section~\ref{app:hlm-maps} and Lemmas~\ref{lem:hlm-perm-inverse} and~\ref{lem:hlm-doubling}, from Appendix~\ref{app:hlm}. Their proofs do not use the present lemma.
Write $R=R_{\rm in}$. We use the simulation of machines by circuits stated before Lemma~\ref{lem:f1-size}: a deterministic multitape machine that runs in at most $T$ steps on inputs of a fixed length is computed by a circuit of $O(T^2)$ gates, which a deterministic algorithm writes in $O(T^6)$ steps.

\emph{Data.} The writer starts with $h$ and, in~(a), the binary value of $\lambda$. Computing the parameters of Section~\ref{sec:f2-params} and $U_0,\dots,U_{K-r}$ takes time polynomial in $n$, since $\log\lambda\le h\le n$; in~(c) this includes $F(n)$. The scan of the unary input belongs to the scheme's preparation time. By Lemma~\ref{lem:f2-sched}(1), $b_0/x_n\to\infty$, and $2^{b_0}\le m_{\rm sel}\le R$, so $R$ exceeds every fixed power of $n$, and this takes at most $R$ steps for large $\lambda$. The rate $p=2^{-2r_0j_0}$ is a power of two. So by the paragraph on stage counts in Section~\ref{app:hlm-maps}, the base counts of all stages, with their widths, take at most $K(K+I+t\log(1/p))^8$ steps. Here $J\le K$ as $a\ge4$, so $I=(J+2)^6\le K^7$, and $t\log(1/p)\le101(n+1)x_n\le K$. So this is at most $K^{58}\le R^{58}$. With the masks of $\tau$ (for large $\lambda$ the stage counts pass the guards, by the first fact after Construction~\ref{con:f2-map}) the algorithm forms the run list of the honest row map: at most $1+(K-r)J$ runs, each given by $O(K)$ bits, in $O(K^2J)\le R^3$ steps.

\emph{Evaluation.} With the run list and the two keys as data, a machine computes $P_\tau(x)$ by one forward call of $\pi_{\rm in}$, then finds the class of the position by going through the runs with running sums of positions and serial numbers of at most $K+1$ bits and dividing by a class size, in $O(K^2J)$ steps, and makes one forward call of $\pi_{\rm out}$. By Lemmas~\ref{lem:hlm-perm-inverse} and~\ref{lem:hlm-doubling}, for large $\lambda$ each call, forward or inverse, takes at most $(B_0+u_{\rm aux}+2)^{40}\le R^{40}$ steps. So the machine runs in at most $3R^{40}$ steps, and the simulation, with the data fixed as constants, gives a circuit with $K+1$ inputs, $K+4$ outputs and $O(R^{80})$ gates, written in $O(R^{240})$ steps. The circuit $P^{\rm trap}_\tau$ is the same with the label $010\Vert[i]_K$ and no run list. $V_\tau$ makes one inverse call of $\pi_{\rm out}$, compares the prefix with $000$ and the serial number with $U_{K-r}$. So each circuit is written in at most $R+R^{58}+R^3+O(R^{240})\le C_{\rm in}$ steps and has total size $O(R^{80})+2K+5\le C_{\rm in}$, for large $\lambda$.

\emph{Tape.} The tape has two keys of $G(u_{\rm aux})\le13u_{\rm aux}^2$ bits and, for each of the $K-r$ stages and each $j\le J$, a mask of $\log W_j(U_s)\le\log U_s\le K$ bits. So $b_{\rm map}\le26u_{\rm aux}^2+K^2J$. By the proof of Lemma~\ref{lem:f2-pad} and Lemma~\ref{lem:f2-sched}(1), $u_{\rm aux}$ and $K$ are bounded by polynomials in $h$, and $J\le K$.
\end{proof}

\begin{lemma}[the key is the host that makes one call]\label{lem:f2-host}\leanref{lem:f2-host}
Let $X$ be~(a), (c) or~(e), and let $\lambda$ be large enough for the guards of Construction~\ref{con:f2-map} to pass. Let $\mathcal C_0[\cdot]$ be the trivial host, which makes one call on its own inputs and outputs the answer. Then $\mathcal C_0$ is admissible at $(v,C_{\rm in})$ in the sense of Remark~\ref{rem:hlm-relative}. For every tape $\tau$, $\mathcal C_0[P_\tau]$ is the circuit $P_\tau$, its typed padding is $\widehat{P_\tau}$, and $\Obf_v(\mathcal C_0[P_\tau])=\Obf_v(P_\tau)$; likewise in trap mode. Hence the two laws of the host form of~\ref{H4} at $\mathcal C_0$, with no side data, are the law of $\mk$ from $\MGen(1^\lambda)$, with $V$ discarded, and the law of $\mk$ from $\tMGen(1^\lambda)$.
\end{lemma}

\begin{proof}
The host $\mathcal C_0$ is deterministic and makes one forward call to one map. It has no other gate, no hardwired value and no side data, so nothing in it depends on the tape, and it receives nothing of the map but the answer. Inserting a circuit with $K+1$ inputs and $K+4$ outputs gives that circuit itself. If its total size is at most $C_{\rm in}$, it is at most $w=\lfloor v/3\rfloor$ by the guard $3C_{\rm in}\le v$, so it has a typed padding at~$v$. So conditions~(a)--(c) of Remark~\ref{rem:hlm-relative} hold. The circuit $\mathcal C_0[P_\tau]$ is $P_\tau$, with the same gates, so its typed padding is $\widehat{P_\tau}$, and its encoded obfuscation with fresh coins is $\Obf_v(P_\tau)$, the key of $\MGen$ on the tape $\tau$. The same holds for $P^{\rm trap}_\tau$ and $\tMGen$. Both experiments of the host form draw a fresh uniform tape and fresh coins, as $\MGen$ and $\tMGen$ do.
\end{proof}

\begin{proposition}[(H1)--(H4) for the map]\label{prop:f2-h14}\leanref{prop:f2-h14}
Let $X$ be~(a), (c) or~(e), and assume the obfuscator of Theorem~\ref{thm:F2}(iii). For all large $\lambda$ the following hold, and in~(4) the polynomial is fixed first in~(c) and~(e).
\begin{enumerate}[label=(\arabic*)]
\item For every sequence of coins of $\MGen$, $|\{y:V(y)=1\}|\le2^r$ \ (\ref{H1}).
\item A key from $\MGen$ is not well formed, and a key from $\tMGen$ is not well formed or not injective on its ordinary inputs, each with probability at most $\zeta=2^{-v}$ \ (\ref{H2}).
\item Draw $(\mk,V)\leftarrow\MGen(1^\lambda)$; if $\mk$ is not well formed count a failure, and otherwise draw a uniform ordinary input $x$ and count a failure if $V(\Ap(\mk,x))=0$. The probability of failure is at most $2^{-h}+2^{-v}$ in~(a) and at most $2^{-e}+2^{-v}$ in~(c) and~(e). This implies~\ref{H3} with these values of $\eta$.
\item Every test of size at most $2^{Y_\star}$ in~(a), and every polynomial-size test in~(c) and~(e), has advantage at most $2^{-3h}$ in~(a) and $2^{-3e}$ in~(c) and~(e) between $\mk$ from $\MGen$ and $\mk$ from $\tMGen$; the test receives the key alone \ (\ref{H4}).
\end{enumerate}
\end{proposition}

\begin{proof}
Take $\lambda$ large enough for the guards to pass. Fix a tape $\tau$ and let $\mathcal E_\tau$ be the event, over the coins of $\Obf$, that $\Obf(1^v,\widehat{P_\tau})$ computes $\widehat{P_\tau}$ on every input. The circuit $\widehat{P_\tau}$ has total size $v$, so $\Pr[\neg\mathcal E_\tau]\le2^{-v}$ by the correctness of Definition~\ref{def:iOplus} with $c_O=1$. On $\mathcal E_\tau$, the executable $E$ has length at most $Q/4$, $w$ inputs and $w$ outputs, and its evaluation takes at most $Q/4$ steps, by the fourfold reserve; also $K+4\le C_{\rm in}\le w\le v\le Q$ by Lemma~\ref{lem:f2-pad}. So $\Ap(\mk,x)$ evaluates $E$ on $x\Vert0^{w-K-1}$ to the end, and its first $K+4$ output bits are $P_\tau(x)$. Hence, on $\mathcal E_\tau$, $\Ap(\mk,\cdot)$ is $\bot$ exactly on the inputs where $P_\tau$ has flag $0$ and returns the label of $P_\tau$ elsewhere. The same holds in trap mode. The counts of the clear maps used below are those of Lemma~\ref{lem:f2-clear}; in~(e), Lemma~\ref{lem:hlm-2e-maps}(a)--(c) states them as well.

(1) $V=V_\tau$ depends only on $\tau$, and Lemma~\ref{lem:f2-clear}(3) bounds the number of accepted strings for every $\tau$.

(2) On $\mathcal E_\tau$, the ordinary inputs of $\mk$ are the $2^K$ inputs with flag $1$, by Lemma~\ref{lem:f2-clear}(2), so $\mk$ is well formed; in trap mode $\Ap(\mk,\cdot)$ is moreover injective on them. So each failure has probability at most $\Pr[\neg\mathcal E_\tau]\le2^{-v}$ for every $\tau$.

(3) On $\mathcal E_\tau$, the ordinary inputs of $\mk$ are those of $P_\tau$, and a uniform one has its label rejected with probability at most $2^{-h}$ in~(a) and $2^{-e}$ in~(c) and~(e), by Lemma~\ref{lem:f2-clear}(4). Adding $\Pr[\neg\mathcal E_\tau]$ and averaging over $\tau$ gives the bound. The event of~\ref{H3} is contained in the failure event, since~\ref{H3} counts no failure on a malformed key.

(4) In~(a) this is Lemma~\ref{lem:hlm-2a}, and in~(c) it is Lemma~\ref{lem:hlm-2c}: for the map of Construction~\ref{con:f2-map} at the parameters of the form and the padding $v$ of Lemma~\ref{lem:f2-host}, these lemmas bound the advantage between the two laws of $\mk$ by $2^{-3h}$ against tests of size at most $2^{Y_\star}$, respectively by $2^{-3e}$ against every polynomial-size test. In~(e), Lemma~\ref{lem:hlm-2e} gives the host form of~\ref{H4} at $(v,C_{\rm in})$ with error $2^{-3e}$ against every polynomial-size test, and the trivial host $\mathcal C_0$ is admissible. By Lemma~\ref{lem:f2-host} its two laws at $\mathcal C_0$ are the two laws of $\mk$.
\end{proof}

\begin{remark}[the obfuscations of this section]\label{rem:f2-obf}\leanref{rem:f2-obf}
Every circuit that this section gives to $\Obf$ is the typed padding at $v$ of a circuit of total size at most $w$: a clear map, of total size at most $C_{\rm in}\le w$, or a host admissible at $(v,C_{\rm in})$ with such a circuit inserted, by condition~(c) of Remark~\ref{rem:hlm-relative}. So it has $w$ inputs, $w$ outputs and total size $v$, and Definition~\ref{def:iOplus} applies to it. The correctness used in Proposition~\ref{prop:f2-h14} is that of one typed padding. The comparisons of Appendix~\ref{app:hlm} change only the clear circuit put in place of the map. If two such circuits compute the same function, so do the two circuits obtained from them, and their typed paddings have the same $w$ inputs and $w$ outputs. So the security clause of Definition~\ref{def:iOplus} applies, with gap $2^{1-v}$ against tests of size at most $2^v$.
\end{remark}

\subsection{Constant noise: the host form and the clock}\label{sec:f2-ch}

At the constant noise of~(e) the obfuscator of \Hyp{hyp:O2} takes quasi-polynomial time, and the default form of Theorem~\ref{thm:I}, which runs the obfuscated map inside the obfuscated gate program, meets condition~(T) only for part of the range of~$\alpha$. Remark~\ref{rem:I-host} keeps the clear map inside the gate program instead, and needs the host form of~\ref{H4}. Lemma~\ref{lem:f2-hostform} gives the host form, Lemma~\ref{lem:f2-hostI} checks the other hypotheses of Remark~\ref{rem:I-host}, and Remark~\ref{rem:f2-time} treats condition~(T) for the default form.

\begin{lemma}[the host form at constant noise]\label{lem:f2-hostform}\leanref{lem:f2-hostform}
Let $X$ be~(e). For every polynomial $t$ there is $\lambda_t$ such that, for all $\lambda\ge\lambda_t$, every host $\mathcal C$ admissible at $(v,C_{\rm in})$ and all side data $z$ chosen independently of the tape, every test of size at most $t(\lambda)$ has advantage at most $2^{-3e}$ between $(z,\Obf_v(\mathcal C[P_\tau]))$ and $(z,\Obf_v(\mathcal C[P^{\rm trap}_\tau]))$, each with a fresh uniform tape $\tau$ and fresh coins. The same holds for random hosts and side data that are independent of the tapes and coins. This is the host form of~\ref{H4} at the padding $v$ (Remark~\ref{rem:hlm-relative}).
\end{lemma}

\begin{proof}
For fixed $\mathcal C$ and $z$ the bound is Lemma~\ref{lem:hlm-2e}, which proves the host form of~\ref{H4} for the map of Construction~\ref{con:f2-map}, at the parameters of~(e), at the padding $v$ of Lemma~\ref{lem:f2-host}, for the hosts admissible at $(v,C_{\rm in})$ with the bound $C_{\rm in}$ of Definition~\ref{def:hlm-2e-params}, which is ours, and with one threshold $\lambda_t$ for all of them. By condition~(c) of Remark~\ref{rem:hlm-relative}, each circuit $\mathcal C[P]$ compared has a typed padding at~$v$. The two circuits compared there are well defined for every map, also for adaptive calls: if two maps agree on every input, then by induction on the calls in the order of the wires all their answers agree, and so do the outputs of the host. For random $(\mathcal C,z)$ independent of the tapes and coins, the difference of the acceptance probabilities is the average over $(\mathcal C,z)$ of the differences at fixed $(\mathcal C,z)$. A test that receives $z$ and has the description of $\mathcal C$ as advice has the same size, so each of these differences is at most $2^{-3e}$ in absolute value, and so is their average.
\end{proof}

The next lemma checks the hypotheses of Remark~\ref{rem:I-host} in~(e). Its quantities $W$, $g_H$ and $V_H$ are those of that remark and of~\eqref{eq:fam-params} at $k=1$; there the tape length is $b_{\rm map}$, and we write $X_H$ for the quantity that Remark~\ref{rem:I-host} calls $X$. We take $C_H=16C_{\rm in}$ as the bound on inserted clear circuits. (It allows for the charges of Theorem~\ref{thm:I}, which count every input and output bit and every hardwired bit: a circuit of total size at most $C_{\rm in}$ with $K+1$ inputs and $K+4$ outputs has at most $2C_{\rm in}+K+4$ wire references and $4C_{\rm in}$ bits of gate tables.)

\begin{lemma}[the host theorem applies at constant noise]\label{lem:f2-hostI}\leanref{lem:f2-hostI}
Let $X$ be~(e), with either count function. Take the clear samplers $\Smp$ and $\tSmp$ of Construction~\ref{con:f2-map} on uniform tapes of $b_{\rm map}$ bits, the root of Theorem~\ref{thm:F2}(ii), the padding $v$, $C_H=16C_{\rm in}$ and the indexed bound $S^{\rm cl}_\Pi=C_{\rm in}^3$. Then for all large $\lambda$:
\begin{enumerate}[label=(\arabic*)]
\item \ref{H1}--\ref{H3} hold for the clear objects with $\zeta=0$ and $\eta=2^{-e}$, and~\ref{H5} holds with the root error $\delta_0$;
\item the host form of~\ref{H4} holds at $(v,C_H)$ with error $2^{-3e}$;
\item $S^{\rm cl}_\Pi$ bounds the indexed clear samplers, the root circuits, the lengths, the root key, the clear tapes and the slots for the descriptions of clear maps and predicates;
\item $v\ge V_H$, $v\ge W^4$, $C_H\le w$ and $Q(v)\le\lambda$, so the encoding $\Ser_{Q(v)}$, which has $Q(v)$ bits and is written and run in time polynomial in $Q(v)$ by the executable format and the fourfold reserve of Construction~\ref{con:f1-map}, meets the premise on the encoding of Remark~\ref{rem:I-host};
\item with $\Sigma=h+e+1+S^{\rm cl}_\Pi$ and any fixed integer $c\ge1$, $Q(\Sigma^c)\le\lambda$, where the threshold on $\lambda$ depends on $c$, so the analogue of~(T) holds for these sizes;
\item $v$, $C_H$ and $S^{\rm cl}_\Pi$ are computed in time polynomial in $\lambda$, from $h$ and fixed data.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Lemma~\ref{lem:f2-clear} gives, for every tape, exactly $2^K$ inputs with flag $1$, injectivity of the trap map on them, at most $2^r$ accepted strings, and rejection probability at most $2^{-e}$ for a uniform such input. No obfuscation is involved, so $\zeta=0$. Lemma~\ref{lem:f2-root} gives~\ref{H5}.

(2) A host admissible at $(v,C_H)$ is admissible at $(v,C_{\rm in})$, since $C_{\rm in}\le C_H$: condition~(c) of Remark~\ref{rem:hlm-relative} then asks less, and~(a) and~(b) do not involve the bound. Lemma~\ref{lem:f2-hostform} applies.

(3) By Lemma~\ref{lem:hlm-2e-sizes} and its proof, the clear maps and the predicate are written from the tape in at most $C_{\rm in}$ steps (the second fact after Construction~\ref{con:f2-map}; $R_{\rm in}^{41}$ bounds one evaluation) and have total size at most $C_{\rm in}$. A computation of time $T$ on a multitape machine has a circuit of $O(T^2)$ gates, which stores $O(T)$ cells of each tape and updates all of them at each step. So the clear samplers have circuits of $O(C_{\rm in}^2)$ gates. The tapes, descriptions and slots have $O(C_{\rm in})$ bits, the root circuits have $O(n^3)$ gates, and the lengths are polynomial in $h$. All this is at most $C_{\rm in}^3$ eventually.

(4) The quantity $W$ of~\eqref{eq:fam-params} at $k=1$ is $b_{\rm map}+d_H+e+c_H+K+3+h$, which is polynomial in $h$, since $b_{\rm map}\le2G(u_{\rm aux})+K^2J$ by Lemma~\ref{lem:hlm-2e-maps}(d). So the quantity $u_H=W^{a_G}$, which Remark~\ref{rem:I-host} calls $u$, and $g_H(u_H)$ are polynomial in $h$. By Lemma~\ref{lem:f2-pad}, $C_{\rm in}$ exceeds every fixed power of $h$, so eventually $X_H=2^{16}+W+u_H+g_H(u_H)+S^{\rm cl}_\Pi+C_H\le2C_{\rm in}^3$. Then $V_H=X_H^{12}\le2^{12}C_{\rm in}^{36}\le C_{\rm in}^{40}\le v$, and $W^4\le C_{\rm in}\le v$. Also $3C_H=48C_{\rm in}\le v$ by Lemma~\ref{lem:f2-pad}, so $C_H\le w$. Finally $\log Q(v)=o(h)$ by Lemma~\ref{lem:f2-pad}, so $Q(v)\le\lambda$ eventually.

(5) Eventually $\Sigma\le2C_{\rm in}^3$, so $\log\Sigma^c=O(\log C_{\rm in})=O(b_0)$ by the proof of Lemma~\ref{lem:f2-pad}. Hence $\log Q(\Sigma^c)=O(b_0^{B_O})=o(h)$ by Lemma~\ref{lem:f2-sched}(4).

(6) All these quantities are integer expressions in $h$, $n$, $K$, $b_0$, $t$ and $b_{\rm map}$, which are computed from $h$ in time polynomial in $h$; writing $C_{\rm in}$ and $v$ in binary takes $O(b_0)=o(h)$ bits.
\end{proof}

\begin{remark}[the clock at constant noise]\label{rem:f2-time}\leanref{rem:f2-time}
Take~(e) with $T_O=Q$ (Remark~\ref{rem:iOplus-sources}) and $B_O$ fixed before $\alpha$. By Remark~\ref{rem:T-cond}, condition~(T) of Theorem~\ref{thm:I} for this clock is equivalent to $(\log\Sigma)^{B_O}=O(h)$, with $\Sigma=h+e+k+S_\Pi$.

\emph{Default form.} Here the gate program runs the obfuscated map, and $S_\Pi$ is the indexed bound of Theorem~\ref{thm:F2}(iii). The key slot gives $S_\Pi\ge Q(v)$, and $S_\Pi=O(Q(v)^2)$. By Lemma~\ref{lem:f2-pad}, $\log v=\Theta(b_0)$, so $\log\Sigma=\Theta(\log Q(v))=\Theta(b_0^{B_O})$, and~(T) holds exactly when $b_0^{B_O^2}=O(h)$. For the concrete count, $\log b_0=\Theta(\sqrt{\log h})$, so $b_0^{B_O^2}=h^{o(1)}$ and~(T) holds. For the power count, the proof of Lemma~\ref{lem:f2-sched}(4) gives $b_0^{B_O^2}=\Theta((hb^4)^{\kappa B_O^2}x_n^{8B_O^2})$ with $\kappa=(1-\alpha)/\alpha$. If $\kappa B_O^2<1$, that is, $\alpha>B_O^2/(B_O^2+1)$, this is $o(h)$ and~(T) holds. If $\alpha\le B_O^2/(B_O^2+1)$, it is at least of order $hb^4x_n^{8B_O^2}$, which is not $O(h)$, and~(T) fails for this clock. This concerns the declared clock $Q$; it says nothing about the actual running time of an obfuscator, and a faster clock may meet~(T) elsewhere.

\emph{Host form.} Remark~\ref{rem:I-host} gives the obfuscator, at $v_{\rm out}=v$, the typed padding of each outer program, with the clear map inside the gate program, and encodes the obfuscation as the map keys are encoded. Since the clear maps call no obfuscator, no obfuscator runs inside an obfuscated program. These are the circuits $\widehat{\mathcal C[P]}$ that the host form of Remark~\ref{rem:hlm-relative} compares. Lemma~\ref{lem:f2-hostI} checks its hypotheses for both count functions, in the whole range $B_O/(B_O+1)<\alpha<1$. The hosts to which that remark applies the host form are the gate programs of the comparison in Lemma~\ref{lem:fam-expand}: they call one map, $s=8K$ times, by forward evaluation, the predicate of the changed level is absent, and the rest of the program is fixed independently of the tape of the inserted map, since that tape is drawn after the tree block that would generate it is replaced by uniform bits. So conditions~(a) and~(b) of Remark~\ref{rem:hlm-relative} hold. Lemma~\ref{lem:fam-host-size} bounds the total size of such a program, with any circuit of total size at most $C_H$, $K+1$ inputs and $K+4$ outputs inserted, by $2^{20}X_H^4$. Since $X_H\ge2^{16}$, we have $3\cdot2^{20}X_H^4+3\le X_H^{12}=V_H\le v$ by Lemma~\ref{lem:f2-hostI}(4). So the program has total size at most $w=\lfloor v/3\rfloor$, its typed padding at $v$ is defined, and condition~(c) holds at $(v,C_H)$.
\end{remark}

\subsection{The two forms reached by implication}\label{sec:f2-impl}

The variants~(b) and~(d) of row~5 are not treated directly. Lemma~\ref{lem:f2-ctp} shows that~(b) implies the form of Definition~\ref{def:fam1}(b) at its third schedule, and Lemma~\ref{lem:f2-gp} shows that~(d) implies~(b). Both forms give $M=2^H$ samples, size $M^3$ and gap $1-1/M$ for a count $H$, which is the hypothesis of Lemma~\ref{lem:hlm-gp-group}, and both proofs apply that lemma.

\begin{lemma}[row 5, first variant, implies row 2]\label{lem:f2-ctp}\leanref{lem:f2-ctp}
For each rational $\delta\in(0,1)$, the form of Definition~\ref{def:fam2}(b) implies the form of Definition~\ref{def:fam1}(b) at the same $\delta$ and its third schedule $g=\lceil N^{\alpha_0}/f\rceil$.
\end{lemma}

\begin{proof}
At a large dimension $N$, the rate $p=N^{-\delta}$ lies in $(0,1/2)$, and the form~(b) is the hypothesis of Lemma~\ref{lem:hlm-gp-group} with $H_+=\lceil2^{70}N^{\alpha_0}f\rceil$ in place of its $H$ and $M=2^{H_+}$. The form of Definition~\ref{def:fam1}(b) at its third schedule asks that tests of size at most $2^H$ have advantage at most $2^{-H}$ on $m'=2^g$ samples, where $H=\lfloor2^{64}N^{1-\delta}/g\rfloor$. We apply the lemma with $S=2^H$ and $\tau=2^{-H}$. Since $N^{1-\delta}=N^{2\alpha_0}$ and $g\ge N^{\alpha_0}/f$, we have $H\le2^{64}N^{\alpha_0}f\le H_+/64$, and $g\le N^{\alpha_0}/f+1=o(H_+)$. So $m'\le M$ eventually, and $R=\lfloor M/m'\rfloor\ge2^{H_+-g-1}$. Then $\log(R\tau^2/2)\ge H_+-g-2-2H\ge(1-2^{-5})H_+-g-2>\log((H_++1)\ln2)$ eventually. Also $\mathcal B(N,S)\le2^{12}M^2(N+1)^22^{2H+2}\le M^3$ once $2H+14+2\log(N+1)\le H_+$, which holds eventually. So the lemma gives that form at~$N$.
\end{proof}

\begin{lemma}[row 5, second variant, implies the first]\label{lem:f2-gp}\leanref{lem:f2-gp}
For each rational $\delta\in(0,1)$ and rational $\alpha\in(\alpha_0,1-\delta)$, the form of Definition~\ref{def:fam2}(d) implies the form of Definition~\ref{def:fam2}(b) at the same $\delta$.
\end{lemma}

\begin{proof}
At a large dimension $N$, the rate $p=N^{-\delta}$ lies in $(0,1/2)$, and the form~(d) is the hypothesis of Lemma~\ref{lem:hlm-gp-group} with $H=\lceil N^\alpha\rceil$ and $M=2^H$. The form~(b) asks that tests of size at most $2^{3H_+}$ have advantage at most $1-2^{-H_+}$ on $m'=2^{H_+}$ samples. We apply the lemma with $S=2^{3H_+}$ and $\tau=1-2^{-H_+}\ge1/2$. Since $\alpha>\alpha_0$ and $f=O(\log\log N)$, $H_+=o(H)$, so $m'\le M$ eventually, and $R=\lfloor M/m'\rfloor\ge2^{H-H_+-1}$. Then $R\tau^2/2\ge R/8\ge2^{H-H_+-4}>(H+1)\ln2$ eventually. Also $\mathcal B(N,S)\le2^{12}M^2(N+1)^22^{6H_++2}\le M^3$ once $6H_++14+2\log(N+1)\le H$, which holds eventually. So the lemma gives~(b) at~$N$.
\end{proof}

\begin{remark}[premises covered by implication]\label{rem:f2-implied}
The chain
\[
 \text{Definition~\ref{def:fam2}(d)}\ \Longrightarrow\ \text{Definition~\ref{def:fam2}(b)}\ \Longrightarrow\ \text{Definition~\ref{def:fam1}(b) at its third schedule}
\]
is Lemmas~\ref{lem:f2-gp} and~\ref{lem:f2-ctp}, at one rate $\delta$. Theorem~\ref{thm:F2}(iv) uses only this chain. Both variants of row~5 use the map of the form of row~2 at its third schedule (Theorem~\ref{thm:F1}).
\end{remark}

\subsection{Proof of Theorem~\ref{thm:F2}}\label{sec:f2-proof}

In~(a), Theorem~\ref{thm:I}(b) needs a number $q$ of maps as in Lemma~\ref{lem:fam-q}, with $Y=Y_\star$. The next lemma shows that $q_\parallel$ of Section~\ref{sec:f2-params}, computed from the same witness $\rho$ as $Y_\star$, is such a number.

\begin{lemma}[The parameter $q$ in (a)]\label{lem:f2-q}\leanref{lem:f2-q}
In~(a), $q=q_\parallel$ is a positive integer computable in time polynomial in $\lambda$, $1\le q\le b$, $q\to\infty$, and $2^{17}q^2h\le Y_\star$ for all large $\lambda$. So $q$ satisfies the hypotheses of Lemma~\ref{lem:fam-q} with $Y=Y_\star$, $k=64q$ and $e=hq$, and $2^{17}q^2h=32k^2h$.
\end{lemma}

\begin{proof}
The integer part of $\rho(n)^{1/8}$ is found by bisection, and $\rho(n)$ is computed in time polynomial in $n$, which is polynomial in $h$. By definition $1\le q\le b$. Since $\rho$ is unbounded and nondecreasing, $n\to\infty$ and $b\to\infty$, also $q\to\infty$. For the inequality, first let $q=1$. Then $Y_\star\ge H(n)\ge2^{72}h\ge2^{17}h$, since $\min(h,\lfloor\sqrt{\rho(n)}\rfloor)\ge1$ and $n^{\alpha_0}\ge h$. Otherwise $q\le\rho(n)^{1/8}$, so the integer $q^4$ is at most $\rho(n)^{1/2}$ and hence at most $\lfloor\sqrt{\rho(n)}\rfloor$; also $q^2\le b^2\le h$ eventually. So $q^2\le q^4$ gives $q^2\le\min(h,\lfloor\sqrt{\rho(n)}\rfloor)$, and $Y_\star\ge2^{72}h\cdot q^2\ge2^{17}q^2h$. Finally $32k^2h=32\cdot2^{12}q^2h=2^{17}q^2h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F2}]
Parts~(i) and~(ii) are Lemmas~\ref{lem:f2-prg} and~\ref{lem:f2-root}.

\emph{Part (iii).} Construction~\ref{con:f2-map} gives the five algorithms and the lengths; $K$, $\ell$, $r$, $\ell_0$ and $m_0$ are computable in time polynomial in $\lambda$ and at most polynomial in $\lambda$ by Lemma~\ref{lem:f2-sched}(1). Proposition~\ref{prop:f2-h14} gives~\ref{H1}--\ref{H4} with the stated $\zeta$, $\eta$ and $\eta_H$, and Lemma~\ref{lem:f2-root} gives~\ref{H5}. In~(a), Lemma~\ref{lem:f2-sched}(2) gives the conditions of Definition~\ref{def:hlm-coarse} on $Y_\star$; also $\ell=K+3$ and $K\ge h$. By Lemma~\ref{lem:f2-pad}, $v\ge\lambda\ge Y_\star$ eventually, so $\zeta\le2^{-Y_\star}$, and $\eta\le2^{1-h}$. So $\Pi_X$ is $Y_\star$-weakly hidden. In~(c) and~(e), $e$ is computable in time polynomial in $\lambda$, and Lemma~\ref{lem:f2-sched}(5) gives $e/\log\lambda\to\infty$ and $e\le K/4$. By Lemma~\ref{lem:f2-pad}, $v\ge K\ge4e$, so $\zeta\le2^{-3e}$; $\eta$ and $\delta_0$ are negligible. So $\Pi_X$ is $e$-hidden. In~(e), Lemmas~\ref{lem:f2-hostform} and~\ref{lem:f2-hostI} give the rest.

\emph{Indexed sizes.} At a fixed index, with prepared parameters, each of the five algorithms runs in time $O(Q(v))$ for large $\lambda$. The uniform algorithms also scan $1^\lambda$ and prepare the parameters, in time polynomial in $\lambda$. Indeed, $\MGen$ and $\tMGen$ draw $b_{\rm map}\le C_{\rm in}\le v$ tape bits, compute the clear map in time at most $C_{\rm in}$, pad and obfuscate it in time at most $Q(v)/2$ by the fourfold reserve, and write $Q(v)$ bits. As in Lemma~\ref{lem:f1-index}, $\Ap$ parses the key, writes the evaluator input including $1^v$ and runs the evaluator with a limit of $Q(v)$ steps, all in $O(Q(v))$ steps. The algorithms $\RKey$ and $\RStr$ take $O(n_X^3)\le O(Q(v))$ steps. A computation of time $T$ has a circuit of $O(T^2)$ gates, with fixed slots for the keys, tapes and descriptions of predicates. So $S_\Pi=O(Q(v)^2)$. By Lemma~\ref{lem:f2-pad}, $Q(v)$ is polynomial in $\lambda$ in~(a) and $2^{o(h)}=\lambda^{o(1)}$ in~(c) and~(e). So the circuits are constructed in time polynomial in $\lambda$, and in~(c) and~(e) they use $\lambda$ only through $h$. Failed preparation and the default outputs take polynomial time as well: the field and clock tests use binary integers, and the map writers stop at $C_{\rm in}$.

\emph{Part (iv).} If $X$ is~(b), Lemma~\ref{lem:f2-ctp} gives the form of Definition~\ref{def:fam1}(b) at its third schedule, and Theorem~\ref{thm:F1} applies to it, with index length $e=hf(n)$. If $X$ is~(d), Lemma~\ref{lem:f2-gp} gives~(b) at the same $\delta$.
\end{proof}

\section{FHE from one LPN statement}\label{sec:fam-corollary}

Theorem~\ref{thm:B} follows from Theorem~\ref{thm:I}. That theorem builds FHE from an obfuscator, a generator and a hidden lossy map, and Theorems~\ref{thm:F1} and~\ref{thm:F2} build the generator and the map from a form of Table~\ref{tab:forms} and an obfuscator. Two things remain to be shown for each row. First, the form implies the premise of the hypothesis named in its row, \Hyp{hyp:O1} or~\ref{hyp:O2}, so that the hypothesis gives the obfuscator. In rows~1 to~3 the form contains this premise once we drop samples. In rows~4 to~7 a test may have advantage close to~$1$, and we first amplify the gap by grouping samples (Lemma~\ref{lem:grouping}). Second, the parameters of the row meet the time condition~(T) of Theorem~\ref{thm:I}, or, in row~7, the premise of its host form (Remark~\ref{rem:I-host}).

Section~\ref{sec:fam-premise} derives the premise of each hypothesis and the obfuscator, Section~\ref{sec:fam-rows} checks the parameters row by row, and Section~\ref{sec:fam-proof-B} puts the pieces together.

\subsection{The premise of the obfuscation hypotheses}\label{sec:fam-premise}

We now show that each form implies the premise of the hypothesis named in its row. Lemma~\ref{lem:fam-premise-proj} treats rows~1 to~3 by dropping samples, Lemma~\ref{lem:fam-premise-group} treats rows~4 to~7 with Lemma~\ref{lem:grouping}, and Lemma~\ref{lem:fam-obf} turns the premise into the obfuscator that Theorems~\ref{thm:F1}, \ref{thm:F2} and~\ref{thm:I} use.

As Section~\ref{sec:obf} reads it, the premise of \Hyp{hyp:O1} for a given $\delta\in(0,1)$ is the statement $\LPNt{n^{-\delta}}{n^C}{2^{n^\varepsilon}}{2^{-n^\varepsilon}}$ for some $\varepsilon>0$, where $C$ is the constant that the hypothesis gives for this $\delta$. The premise of \Hyp{hyp:O2}, at the noise rate $2^{-16}$, follows from the statement $P_*$ of Section~\ref{sec:prelim-plus}: for some $\varepsilon>0$, $\LPNt{2^{-16}}{\lceil2^{(\log n)^{A_*}}\rceil}{2^{n^\varepsilon}}{2^{-n^\varepsilon}}$, where $A_*$ is the sample exponent of \Hyp{hyp:O2}. Throughout, $\alpha_0=(1-\delta)/2$, and $x=\lceil\log n\rceil$, $f$ and $F$ are as in Table~\ref{tab:forms}. We use Remark~\ref{rem:projection}: fewer samples, smaller tests and larger gaps give weaker statements.

\begin{lemma}[The premise in rows 1 to 3]\label{lem:fam-premise-proj}\leanref{lem:fam-premise-proj}
Let $X$ be a form in row~1, 2 or~3 of Table~\ref{tab:forms}, in one of its variants, with its constants fixed.
\begin{enumerate}[label=(\alph*)]
\item In rows~1 and~2, $X$ implies $\LPNt{n^{-\delta}}{n^C}{2^{n^{\alpha_0}}}{2^{-n^{\alpha_0}}}$ for every constant $C>0$.
\item In row~3, $X$ implies $\LPNt{2^{-16}}{\lceil2^{(\log n)^{A_*}}\rceil}{2^{\sqrt n}}{2^{-\sqrt n}}$, and hence $P_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Remark~\ref{rem:projection} it suffices to compare parameters for large $n$. In each of the three rows the form has $S=1/\varepsilon$, so we compare the number of samples and the size.

\emph{Row~1.} The form holds for each fixed integer $d\ge1$. We take $d=\max(1,\lceil C\rceil)$, so that $n^C\le n^d$. Since $1-\delta=2\alpha_0$ and $n^{\alpha_0}/x\to\infty$, we have $\lfloor\kappa n^{2\alpha_0}/x\rfloor\ge\kappa n^{2\alpha_0}/x-1\ge n^{\alpha_0}$ for large $n$.

\emph{Row~2.} In each of the three schedules $g/\log n\to\infty$, so $2^g\ge n^C$ for large $n$. Also $g\le n^{\alpha_0}+1\le2n^{\alpha_0}$ for large $n$: in the first schedule $\tau<\alpha_0$, the second is polylogarithmic in $n$, and the third is at most $n^{\alpha_0}+1$. Hence $\lfloor2^{64}n^{2\alpha_0}/g\rfloor\ge2^{63}n^{\alpha_0}-1\ge n^{\alpha_0}$.

\emph{Row~3.} In both variants $G$ is an integer, and $G\ge x^{A_*}\ge(\log n)^{A_*}$ for large $n$, since the exponent of $x$ in $G$ is either $d>A_*$ or $\max(2,\lceil\log x\rceil)$, which tends to infinity. So $2^G$ is an integer at least $2^{(\log n)^{A_*}}$, hence at least $\lceil2^{(\log n)^{A_*}}\rceil$. Moreover $\log G=O((\log x)^2)=o(\log n)$, so $G\le n^{1/4}$ and $\lfloor2^{64}n/G\rfloor\ge n^{3/4}\ge\sqrt n$ for large $n$.
\end{proof}

\begin{lemma}[The premise in rows 4 to 7]\label{lem:fam-premise-group}\leanref{lem:fam-premise-group}
Let $X$ be a form in row~4, 5, 6 or~7 of Table~\ref{tab:forms}, in one of its variants, with its constants fixed.
\begin{enumerate}[label=(\alph*)]
\item In rows~4, 5 and~6, $X$ implies $\LPNt{n^{-\delta}}{n^C}{2^{n^{\alpha_0/2}}}{2^{-n^{\alpha_0/2}}}$ for every constant $C>0$.
\item In row~7, $X$ implies $\LPNt{2^{-16}}{\lceil2^{(\log n)^{A_*}}\rceil}{2^{\sqrt n}}{2^{-\sqrt n}}$, and hence $P_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write the form as $\LPNt{p}{2^H}{2^{H+\Delta}}{1-2^{-J}}$, and let $m$ and $\varepsilon$ be the number of samples and the exponent in the claim: $m=\lfloor n^C\rfloor$ and $\varepsilon=\alpha_0/2$ in~(a), and $m=\lceil2^{(\log n)^{A_*}}\rceil$ and $\varepsilon=1/2$ in~(b). At each large $n$ we apply Lemma~\ref{lem:grouping}, with its constant $c_\oplus$, and with $M=2^H$, $S=2^{H+\Delta}$, $t=2^{n^\varepsilon}$, $\beta=2^{-n^\varepsilon}$ and $\gamma=2^{-J}$. Then $w=H+1$ and $R\le M$, and $R\ge M/(2m)$ if $2m\le M$. The condition $2\exp(-R\beta^2/2)\le\gamma$ says $R\beta^2\ge2(J+1)\ln2$, and $2(J+1)\ln2\le2^{1+\log(J+1)}$. So the lemma applies, and gives the claim at $n$, if
\[
 \text{(G1)}\ \ 2m\le2^H,\qquad
 \text{(G2)}\ \ 2^{n^\varepsilon}+c_\oplus(n+4H+4)\le2^\Delta,\qquad
 \text{(G3)}\ \ H-\log m-2n^\varepsilon-2\ge\log(J+1).
\]
We check these for large $n$, row by row. The thresholds depend only on the constants of $X$, on $C$ and on $c_\oplus$.

\emph{Rows~4 and~5.} Here $J=H$. In row~4, $\Delta=(\rho(n)-1)H\ge H$ once $\rho(n)\ge2$, which holds for large $n$ since $\rho$ is nondecreasing and unbounded; in row~5, $\Delta=2H$. In row~4 and in both variants of row~5 we have $n^{\alpha_0}\le H\le n$ for large $n$; in the second variant of row~5 this uses $\alpha_0<\alpha<1-\delta$. Since $\log m\le C\log n$ and $n^\varepsilon=n^{\alpha_0/2}=o(H)$, (G1) holds, and the left side of~(G3) is $H(1-o(1))$, while $\log(H+1)=O(\log n)$. For~(G2), $2^{n^\varepsilon}+c_\oplus(5n+4)\le2^H$ for large $n$.

\emph{Row~6.} Here $\Delta=H'$ and $J=2^{\max(0,H-H')}$. Since $F\ge1$ we have $2^{72}F\ge2^{69}\sqrt F$, so $H\ge H'$ and $\log(J+1)\le H-H'+1$. Thus~(G3) holds once $H'\ge\log m+2n^\varepsilon+3$, which is true for large $n$ because $H'\ge2^{69}n^{\alpha_0}$ and $n^\varepsilon=n^{\alpha_0/2}$. Since $F\le x$, we have $H\le2^{73}n^{\alpha_0}x\le n$ for large $n$, so (G2) holds as in rows~4 and~5, now because $n^\varepsilon=o(H')$. (G1) holds since $H\ge n^{\alpha_0}$.

\emph{Row~7.} Here $J=H$ and $\Delta=2H$. We claim that $H/\sqrt n\to\infty$ in both variants. In the first, $x\le\log n+1$ gives $H\ge n2^{-\lceil\sqrt x\rceil}\ge n2^{-\sqrt{\log n+1}-1}$, so $\log(H/\sqrt n)\ge\frac12\log n-\sqrt{\log n+1}-1\to\infty$. In the second, $H\ge n^\alpha$ with $\alpha>B_O/(B_O+1)\ge2/3$, as $B_O\ge2$. Moreover $H\le n$, and $\log m\le(\log n)^{A_*}+1=o(\sqrt n)$. So (G1) to~(G3) hold for large $n$ as in rows~4 and~5, with $\sqrt n$ in place of $n^{\alpha_0/2}$.
\end{proof}

\begin{lemma}[The obfuscator]\label{lem:fam-obf}\leanref{lem:fam-obf}
Let $X$ be a form of Table~\ref{tab:forms}, in one of its variants, with its constants fixed, and assume the hypothesis named in its row, under the conventions of Remark~\ref{rem:iOplus-sources}. Then $X$ implies an obfuscator as in Definition~\ref{def:iOplus} with $c_O=1$ and time bound $T_O=Q/4$, hence also $T_O=Q$, with the format and the fourfold reserve that Theorems~\ref{thm:F1}(iii) and~\ref{thm:F2}(iii) assume. Here $Q(v)=(v+2)^{B_O}$ in the five rows at noise rate $n^{-\delta}$ and $Q(v)=2^{B_O\lceil\log(v+2)\rceil^{B_O}}$ in rows~3 and~7, where $B_O$ is the constant of Remark~\ref{rem:iOplus-sources} in each case. At constant noise this $B_O$ is fixed before any form, and it is the constant in row~7.
\end{lemma}

\begin{proof}
In rows~1, 2, 4, 5 and~6, let $C$ be the constant that \Hyp{hyp:O1} gives for the exponent $\delta$ of $X$. By Lemma~\ref{lem:fam-premise-proj}(a) or Lemma~\ref{lem:fam-premise-group}(a), $X$ implies $\LPNt{n^{-\delta}}{n^C}{2^{n^\varepsilon}}{2^{-n^\varepsilon}}$ with $\varepsilon=\alpha_0$ or $\varepsilon=\alpha_0/2$, which is the premise of \Hyp{hyp:O1}. In rows~3 and~7, Lemma~\ref{lem:fam-premise-proj}(b) or Lemma~\ref{lem:fam-premise-group}(b) shows that $X$ implies $P_*$, with $\varepsilon=1/2$. Thus Remark~\ref{rem:iOplus-sources} gives the wrapper of Lemma~\ref{lem:padding-plus} with $c_O=1$ and $T_O=Q/4$ at the stated $B_O$.

The written output is the circuit list of Lemma~\ref{lem:padding-plus}, which gives the required format check. For evaluation, fix the deterministic algorithm given by the time and format clause of Definition~\ref{def:iOplus} at $T_O=Q/4$. It takes $1^v$, the circuit list and the input. This clause bounds the wrapper's time, the length of the list and the time of this evaluator by $Q(v)/4$ at every $v\ge1$, including at the least exponent in rows~3 and~7. Writing $\widehat C$ copies the gates of $C$ with shifted wire indices and adds at most $v$ gates and output wires, with indices of $O(\log v)$ bits. This takes $O(v\log v)$ steps, at most $Q(v)/4$ for large $v$, since $Q(v)\ge(v+2)^2$ in both forms. In the second form this follows from $B_O\lceil\log(v+2)\rceil^{B_O}\ge2\log(v+2)$.

It remains to see that the order of the constants at constant noise causes no circularity, since the second variant of row~7 involves $B_O$. Remark~\ref{rem:iOplus-sources} defines $B_O$ from \Hyp{hyp:O2} and from whether $P_*$ holds, before any form, and row~7 is read with this $B_O$. If $P_*$ holds, the obfuscator above has the time bound $Q/4$ with this $B_O$. If $P_*$ fails, then no variant of rows~3 and~7 holds, since each implies $P_*$ by Lemmas~\ref{lem:fam-premise-proj}(b) and~\ref{lem:fam-premise-group}(b) (for row~7 the proof uses only $\alpha>2/3$); then there is nothing to prove.
\end{proof}

\subsection{The parameter check of each row}\label{sec:fam-rows}

\paragraph{Setup.} Fix a form with its constants, the obfuscator of Lemma~\ref{lem:fam-obf}, and the generator and map that Theorem~\ref{thm:F1} or~\ref{thm:F2} gives for the form with this obfuscator. We take $T_O=Q$. Write $h=\lceil\log(\lambda+2)\rceil$ and $b=\lceil\log(h+2)\rceil$, and let $n$ be the main dimension at which that theorem builds the map at security parameter~$\lambda$. Beyond its three ingredients, Theorem~\ref{thm:I} asks for the following.
\begin{itemize}
\item The map is $e$-hidden (the fine case, with $k=1$), or it is $Y$-weakly hidden and comes with a function $q$ that meets the conditions of Theorem~\ref{thm:I} (the coarse case, with $k=64q$ and $e=hq$).
\item A bound $S_\Pi\ge S_*$ on the sizes of the circuits of the map, computable in time polynomial in $\lambda$. We take the bound that Theorem~\ref{thm:F1}(iii) or~\ref{thm:F2}(iii) states.
\item The time condition~(T): $T_O(\Sigma^{C_I})\le\lambda^{O(1)}$, where $\Sigma=h+e+k+S_\Pi$.
\end{itemize}
Theorem~\ref{thm:I} then uses its default padding $V$. It satisfies $V\le\Sigma^{C_I}$, and every program of the scheme and of its proof of security has size at most $V$. So under~(T) all these programs fit under the padding, and each obfuscation takes time at most $T_O(V)\le\lambda^{O(1)}$. In row~7 we use instead the host form of Theorem~\ref{thm:I} (Remark~\ref{rem:I-host}) at the padding $v$ of the map; its premise asks for $v\ge V_H$, $v^{c_O}\ge W^4$ and $T_O(v)\le\lambda^{O(1)}$. Table~\ref{tab:fam-points} lists the inputs and the case of Theorem~\ref{thm:I} for each row. Lemma~\ref{lem:fam-poly} checks the five rows with a polynomial time bound, and Lemma~\ref{lem:fam-row3} the fine map of row~3, whose time bound is quasi-polynomial. In row~4 the number of maps is that of Lemma~\ref{lem:f2-q}, and in row~7 Lemma~\ref{lem:f2-hostI} gives the premise of the host form.

\begin{table}[tbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l P{1.9cm} P{3.0cm} P{2.6cm} P{2.1cm} P{2.4cm} P{1.9cm}@{}}
\toprule
 & form & hypothesis; premise & generator and map & case of Thm.~\ref{thm:I} & $e$ & conditions\\
\midrule
1 & Def.~\ref{def:fam1}\ref{fam1-pg} & Hyp.~\ref{hyp:O1}; Lemma~\ref{lem:fam-premise-proj} & Thm.~\ref{thm:F1} & fine, $k=1$ & $hb$ & Lemma~\ref{lem:fam-poly}\\
2 & Def.~\ref{def:fam1}\ref{fam1-ct} & Hyp.~\ref{hyp:O1}; Lemma~\ref{lem:fam-premise-proj} & Thm.~\ref{thm:F1} & fine, $k=1$ & $hb$; $hf(n)$ at the third schedule & Lemma~\ref{lem:fam-poly}\\
3 & Def.~\ref{def:fam1}\ref{fam1-csc} & Hyp.~\ref{hyp:O2}; Lemma~\ref{lem:fam-premise-proj} & Thm.~\ref{thm:F1} & fine, $k=1$ & $hb$ & Lemma~\ref{lem:fam-row3}\\
4 & Def.~\ref{def:fam2}\ref{fam2-pm} & Hyp.~\ref{hyp:O1}; Lemma~\ref{lem:fam-premise-group} & Thm.~\ref{thm:F2} & coarse, $k=64q_\parallel$ & $hq_\parallel$ & Lemmas~\ref{lem:f2-q}, \ref{lem:fam-poly}\\
5 & Def.~\ref{def:fam2}\ref{fam2-ctp}, \ref{fam2-gp} & Hyp.~\ref{hyp:O1}; Lemma~\ref{lem:fam-premise-group} & Thm.~\ref{thm:F2}(iv), then Thm.~\ref{thm:F1} for row~2 & fine, $k=1$ & $hf(n)$ & Lemma~\ref{lem:fam-poly}\\
6 & Def.~\ref{def:fam2}\ref{fam2-nl} & Hyp.~\ref{hyp:O1}; Lemma~\ref{lem:fam-premise-group} & Thm.~\ref{thm:F2} & fine, $k=1$ & $h\lfloor F(n)^{1/4}\rfloor$ & Lemma~\ref{lem:fam-poly}\\
7 & Def.~\ref{def:fam2}\ref{fam2-ch} & Hyp.~\ref{hyp:O2}; Lemma~\ref{lem:fam-premise-group} & Thm.~\ref{thm:F2} & host form (Rem.~\ref{rem:I-host}), $k=1$ & $hb$ & Lemma~\ref{lem:f2-hostI}\\
\bottomrule
\end{tabular}
\caption{How each row of Table~\ref{tab:forms} gives FHE: the hypothesis and the lemma that gives its premise, the theorem that gives the generator and the map, the case of Theorem~\ref{thm:I}, the parameter $e$, and the lemma that checks the conditions of Theorem~\ref{thm:I}. The time bound of the obfuscator is $Q(v)=(v+2)^{B_O}$ under \Hyp{hyp:O1} and $Q(v)=2^{B_O\lceil\log(v+2)\rceil^{B_O}}$ under \Hyp{hyp:O2}, with the constant $B_O$ of Remark~\ref{rem:iOplus-sources} in each case (Lemma~\ref{lem:fam-obf}). Here $h=\lceil\log(\lambda+2)\rceil$, $b=\lceil\log(h+2)\rceil$, $n$ is the main dimension of the map, $f$ and $F$ are as in Table~\ref{tab:forms}, and $64q_\parallel$ is the number of maps per level (Lemma~\ref{lem:f2-q}).}\label{tab:fam-points}
\end{table}

\begin{lemma}[Rows 1, 2, 4, 5 and 6]\label{lem:fam-poly}\leanref{lem:fam-poly}
In rows~1, 2, 5 and~6 the map is $e$-hidden, with $e$ as in Table~\ref{tab:fam-points}, and~(T) holds with $k=1$. In row~4 the map is $Y_\star$-weakly hidden, the number $q_\parallel$ of Lemma~\ref{lem:f2-q} meets the conditions of the coarse case of Theorem~\ref{thm:I} with $Y=Y_\star$, and~(T) holds with $k=64q_\parallel$ and $e=hq_\parallel$.
\end{lemma}

\begin{proof}
Theorem~\ref{thm:F1}(iii) gives an $e$-hidden map in rows~1 and~2, and Theorem~\ref{thm:F2}(iii) does so in row~6. In row~5, Theorem~\ref{thm:F2}(iv) shows that the form implies the form of row~2 at its third schedule, and we use the map of Theorem~\ref{thm:F1} for that form, with $e=hf(n)$. In row~4, Theorem~\ref{thm:F2}(iii) gives a $Y_\star$-weakly hidden map, and Lemma~\ref{lem:f2-q} states that $q_\parallel$ is a positive integer computable in time polynomial in $\lambda$, with $1\le q_\parallel\le b$, $q_\parallel\to\infty$ and $2^{17}q_\parallel^2h\le Y_\star$ for all large $\lambda$; these are the conditions of the coarse case.

It remains to show~(T). In these rows $Q(v)=(v+2)^{B_O}$. Theorem~\ref{thm:F1}(iii) states that $S_\Pi$ is polynomial in $h$ in row~1 and polynomial in $\lambda$ in row~2, which also serves row~5. In rows~4 and~6, Theorem~\ref{thm:F2}(iii) gives $S_\Pi=O(Q(v)^2)$, and $Q(v)$ is bounded by a polynomial in $\lambda$ by Lemma~\ref{lem:f2-pad}. In the fine case, $e\le K/4$ as Definition~\ref{def:hlm-fine} requires, and the input length $K+1$ of the map is at most $S_*\le S_\Pi$, since Theorem~\ref{thm:I} counts the lengths of the map in $S_*$. In row~4, $e\le hb$ and $k\le64b$. So $\Sigma=h+e+k+S_\Pi\le\lambda^{O(1)}$ in all five rows. Since $C_I$ and $B_O$ are constants, $T_O(\Sigma^{C_I})=(\Sigma^{C_I}+2)^{B_O}\le\lambda^{O(1)}$.
\end{proof}

\begin{lemma}[Row 3]\label{lem:fam-row3}\leanref{lem:fam-row3}
In row~3, in either variant, the map of Theorem~\ref{thm:F1} is $hb$-hidden, and~(T) holds with $k=1$.
\end{lemma}

\begin{proof}
Here $Q(v)=2^{B_O\lceil\log(v+2)\rceil^{B_O}}$. Theorem~\ref{thm:F1} builds the map at the main dimension $n=2^{\lceil\log h^4\rceil}$, so that $h^4\le n<2h^4$ and $x=\lceil\log n\rceil=\Theta(\log h)$. It states that the map is $e$-hidden with $e=hb$, and that $S_\Pi\le2^{O(b_0^{B_O})}$, where $b_0=\lfloor G(n)/2\rfloor$. In both variants $\log G(n)=O((\log x)^2)=O((\log\log h)^2)$, so $b_0\le G(n)=h^{o(1)}$. Hence
\[
 \log\Sigma=\log(h+hb+1+S_\Pi)=O(\log h+b_0^{B_O})=h^{o(1)} .
\]
Since $C_I$ and $B_O$ are constants, $\log T_O(\Sigma^{C_I})=B_O\lceil\log(\Sigma^{C_I}+2)\rceil^{B_O}=O((\log\Sigma)^{B_O})=h^{o(1)}$. So $T_O(\Sigma^{C_I})\le2^h\le2\lambda+4$ for large $\lambda$, which is~(T).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}\label{sec:fam-proof-B}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $X$ be a form of Table~\ref{tab:forms}, in one of the variants that its row lists, with its constants fixed, and assume the hypothesis named in its row, under the conventions of Remark~\ref{rem:iOplus-sources}. All constants are fixed before $\lambda$, in this order: $A_*$ and the constant $B_O$ at constant noise, which Remark~\ref{rem:iOplus-sources} fixes before any form; the constants of $X$; the constant $C$ of \Hyp{hyp:O1} for the exponent $\delta$ of $X$; the obfuscator, and the constant $B_O$ at noise rate $n^{-\delta}$; the constants of Theorems~\ref{thm:F1} and~\ref{thm:F2}; and the constant $C_I$ of Theorem~\ref{thm:I}. Every statement above about large $\lambda$ holds after these choices.

\emph{The ingredients.} By Lemma~\ref{lem:fam-obf}, $X$ implies an obfuscator as in Definition~\ref{def:iOplus} with $c_O=1$ and $T_O=Q$, with the format and reserve that Theorems~\ref{thm:F1}(iii) and~\ref{thm:F2}(iii) assume. In rows~1 to~3, Theorem~\ref{thm:F1} gives from $X$ a generator with exponential security and the root of the map, and, with this obfuscator, the map itself. In rows~4, 6 and~7, Theorem~\ref{thm:F2} gives the same. Definition~\ref{def:fam2}\ref{fam2-pm} takes the function $\rho$ of row~4 with positive integer values; if $\rho$ is real-valued, Remark~\ref{rem:projection} gives the form with such a function, and we use that form. In row~5, Theorem~\ref{thm:F2}(iv) shows that $X$ implies the form of row~2 at its third schedule, and Theorem~\ref{thm:F1} applies to that form.

\emph{The compiler.} In rows~1, 2, 5 and~6 the map is $e$-hidden and~(T) holds, by Lemma~\ref{lem:fam-poly}; in row~3 the same holds by Lemma~\ref{lem:fam-row3}. So Theorem~\ref{thm:I} in its fine case gives FHE. In row~4 the map is $Y_\star$-weakly hidden, and Lemma~\ref{lem:fam-poly} gives the parameter $q_\parallel$, so $k=64q_\parallel$ maps per level, and~(T), so Theorem~\ref{thm:I} in its coarse case gives FHE. In row~7, Theorem~\ref{thm:F2}(iii) states that the hypotheses of Remark~\ref{rem:I-host} hold, by Lemma~\ref{lem:f2-hostI}. Parts~(1) to~(3) and~(6) of that lemma give the clear maps, the host form of the hiding at $(v,C_H)$ and the size bounds, and part~(4) gives $v\ge V_H$, $v\ge W^4$ and $T_O(v)\le Q(v)\le\lambda$, which with $c_O=1$ is the rest of the premise; with $Q(v)\le\lambda$ it also gives the premise on the encoding of obfuscations, which is $\Ser_{Q(v)}$ (Construction~\ref{con:f2-map}). So the host form of Theorem~\ref{thm:I} gives FHE. In each case the scheme is as in Definition~\ref{def:fhe}.
\end{proof}

\begin{remark}[What Theorem~\ref{thm:B} does not say]\label{rem:fam-cor-not}
Theorem~\ref{thm:B} treats each form of Table~\ref{tab:forms} on its own, with its constants fixed before~$\lambda$. The scheme, its parameters and the constants of the proof depend on the form, on its variant and on the obfuscator. Remark~\ref{rem:fam-outside} says which other LPN statements the theorem covers.
\end{remark}

\providecommand{\tcfObf}{\mathcal{O}^{\star}}
\providecommand{\tcfGen}{\mathsf{Gen}}
\providecommand{\tcfInv}{\mathsf{Inv}}
\providecommand{\tcfSame}{\mathsf{Same}}
\providecommand{\tcfDisj}{\mathsf{Disj}}
\providecommand{\tcfP}{\mathcal{P}}
\providecommand{\tcfE}{\mathbb{E}}
\providecommand{\tcfMem}{\mathsf{Mem}}
\providecommand{\tcfErr}{\mathsf{Err}}
\providecommand{\tcfchk}{\mathsf{chk}}
\providecommand{\tcfpad}{\mathsf{pad}}

\section{Dual-mode trapdoor claw-free functions}\label{sec:tcf}

This section proves Theorem~\ref{thm:Q-tcf}. It does not have the shape of Section~\ref{sec:ov-shape}: there are no levels and no hybrid over levels. A public key is one obfuscated program, and the one computational property to prove is mode hiding, that public keys of the two modes are indistinguishable. Claw-freeness follows from it, because a claw can be checked and keys of the disjoint mode have none. Mode hiding cannot come from the obfuscator alone, since the programs of the two modes compute different functions. Its proof and the primitives it uses are separate from those of Section~\ref{sec:q-modes}.

Section~\ref{sec:tcf-construction} gives the construction, its exact properties on every key, and the step from mode hiding to claw-freeness (Proposition~\ref{prop:tcf-claws}). Section~\ref{sec:tcf-primitives} builds the primitives from Assumption~\ref{ass:q-lpn} and the hypotheses of Section~\ref{sec:prelim}, among them a perfectly correct obfuscator (Lemma~\ref{lem:tcf-perfect}), and relates the parameters to $\lambda$. Section~\ref{sec:tcf-tests} turns a test that tells the modes apart into a statistic on samplers with four properties (Proposition~\ref{prop:tcf-test}). The next two parts of the section show that these properties force the gap of the test below $2^{-n^{\Omega(1)}}$: first by a sequential argument (Proposition~\ref{prop:tcf-route}), then at the one sample exponent of Assumption~\ref{ass:q-lpn} (Theorem~\ref{thm:tcf-modes}). Section~\ref{sec:tcf-proof} puts the pieces together. The proofs use no assumption about statistical zero knowledge.

\subsection{The construction}\label{sec:tcf-construction}

\paragraph{Classes of tests.} Throughout this section $\mathcal{T}$ is either the class of classical circuits or the class of quantum tests with classical advice (Section~\ref{sec:q-model}). Both are closed under putting a classical circuit in front, with a constant $c_{\mathcal T}$ (Section~\ref{sec:prf}). An \emph{adversary that outputs a string} is, in the first case, a circuit with several output bits, and in the second case a quantum adversary with classical output (Definition~\ref{def:q-test}), which measures several output qubits in the computational basis; its size is defined as for tests. Claw finders (Definition~\ref{def:tcf}) are adversaries of this kind. As in Section~\ref{sec:q-imports}, a primitive has \emph{level $L$} against $\mathcal T$ if every test in $\mathcal T$ of size at most $2^L$ has advantage at most $2^{-L}$ in the comparison that defines its security.

\paragraph{Parameters.} The construction is built at an LPN dimension $n=2^{2z}$ that depends on $\lambda$ (Lemma~\ref{lem:tcf-params}). Section~\ref{sec:tcf-primitives} fixes the constants $B$, $c=1/(4B)$ and $C$. The branch input length is $\ell_x=n^C$ and the output length is $\ell_y=6\ell_x$. The permutations and the obfuscator use a parameter $k$, a polynomial in $n$, and circuits given to the obfuscator are padded to a total size $v(k)$, another polynomial; Section~\ref{sec:tcf-tests} fixes both. For $\lambda\ge\lambda_0$ (Lemma~\ref{lem:tcf-params}(a)), a key $K$ of the permutations of Section~\ref{sec:tcf-primitives} at parameter $k$, a string of length polynomial in $k$, defines a permutation $\Pi_K$ of $\{0,1\}^m$ for each $m\le k$, and $\Pi_K$ and $\Pi_K^{-1}$ are computed from $K$ in time polynomial in $k$; and the obfuscator $\tcfObf$ of Lemma~\ref{lem:tcf-perfect} maps $1^k$ and a circuit of total size at most $v(k)$ to a circuit that computes the same function, on every random tape.

\begin{construction}[Dual-mode trapdoor claw-free family]\label{con:tcf}\leanref{con:tcf}
Let $\lambda$ be the security parameter, with $n,\ell_x,\ell_y,k,v$ as above, and let $j\in\{0,1\}$ be the mode. Let $\lambda_0$ be the constant of Lemma~\ref{lem:tcf-params}. For $\lambda\ge\lambda_0$ the algorithms are as follows.
\begin{itemize}
\item \emph{Key generation} $\tcfGen(1^\lambda,j)$. Draw independent uniform keys $K_0,K_1,K_{\mathrm{out}}$ of the permutations at parameter $k$. Put $\pi_\beta=\Pi_{K_\beta}$ on $\{0,1\}^{\ell_x}$ for $\beta\in\{0,1\}$, and $\sigma=\Pi_{K_{\mathrm{out}}}^{-1}$ on $\{0,1\}^{\ell_y}$. Let $F_j\colon\{0,1\}\times\{0,1\}^{\ell_x}\to\{0,1\}^{\ell_y}$ be
\[
 F_0(\beta,x)=\sigma\bigl(\pi_\beta(x)\Vert0^{\ell_y-\ell_x}\bigr),\qquad
 F_1(\beta,x)=\sigma\bigl(\pi_\beta(x)\Vert\beta\Vert0^{\ell_y-\ell_x-1}\bigr),
\]
written as a circuit that evaluates the permutations from the hardwired keys, and padded to total size $v(k)$. Output the public key $pk=\tcfObf(1^k,F_j)$ and the trapdoor $td=(j,K_0,K_1,K_{\mathrm{out}})$.
\item \emph{Evaluation.} $\Eval(pk,\beta,x)$ evaluates the circuit $pk$ at $(\beta,x)$. We write $f_{pk,\beta}=\Eval(pk,\beta,\cdot)$ for branch $\beta$.
\item \emph{Inversion.} $\tcfInv(td,\beta,y)$, for $y\in\{0,1\}^{\ell_y}$, computes $\sigma^{-1}(y)=\Pi_{K_{\mathrm{out}}}(y)$ and writes it as $(u,t)$ with $|u|=\ell_x$. If $t=0^{\ell_y-\ell_x}$ in mode~$0$, or $t=\beta\Vert0^{\ell_y-\ell_x-1}$ in mode~$1$, it outputs $\pi_\beta^{-1}(u)$. Otherwise it rejects.
\end{itemize}
For $\lambda<\lambda_0$ the algorithms are the same, except that $\pi_0$, $\pi_1$ and $\sigma$ are the identity permutations, the public key is the circuit $F_j$ itself and the trapdoor is $j$.
\end{construction}

The program is joint: one obfuscated circuit evaluates both branches, and the branch bit $\beta$ is part of its input. In mode~$0$ the partner of an input $x$ under branch $\beta$ is $x'=\pi_{1-\beta}^{-1}(\pi_\beta(x))$, and in mode~$1$ the bit after $\pi_\beta(x)$ is a tag that names the branch. The next lemma records the exact properties. Each holds on every random tape, because the obfuscator is correct on every tape.

\begin{lemma}[Every key]\label{lem:tcf-every-key}\leanref{lem:tcf-every-key}
For every $\lambda$, every mode $j$ and every random tape of $\tcfGen(1^\lambda,j)$, its output $(pk,td)$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\Eval(pk,\beta,x)=F_j(\beta,x)$ for all $\beta$ and $x$.
\item Each branch $f_{pk,\beta}$ is injective on $\{0,1\}^{\ell_x}$. On input $(\beta,y)$, $\tcfInv(td,\beta,y)$ outputs the preimage of $y$ under $f_{pk,\beta}$ if $y$ is in the image of that branch, and rejects otherwise.
\item In mode~$0$ the two branches have the same image, and for all $\beta$ and $x$ the unique $x'$ with $f_{pk,1-\beta}(x')=f_{pk,\beta}(x)$ is $x'=\pi_{1-\beta}^{-1}(\pi_\beta(x))$.
\item In mode~$1$ the images of the two branches are disjoint.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\lambda\ge\lambda_0$, part~(a) is the correctness of $\tcfObf$ on every random tape (Lemma~\ref{lem:tcf-perfect}(a)). For $\lambda<\lambda_0$ the public key is $F_j$ itself. So parts (b) to (d) are statements about $F_j$.

The maps $\sigma$ and $\pi_\beta$ are permutations (for $\lambda\ge\lambda_0$ by clause~(P)(i) of Hypothesis~\ref{hyp:N128}, since $k$ is above its threshold by Lemma~\ref{lem:tcf-params}(a), proved below), and appending a fixed tail is injective, so each branch is injective. A string $y$ is in the image of branch $\beta$ exactly when $\sigma^{-1}(y)=(u,t)$ with $t$ the tail that $F_j$ appends on branch $\beta$, and then its preimage is $\pi_\beta^{-1}(u)$. This is what $\tcfInv$ computes, which proves~(b).

In mode~$0$ both images equal $\sigma(\{0,1\}^{\ell_x}\Vert0^{\ell_y-\ell_x})$, since $\pi_0$ and $\pi_1$ are onto. Moreover $F_0(1-\beta,x')=F_0(\beta,x)$ holds exactly when $\pi_{1-\beta}(x')=\pi_\beta(x)$, since $\sigma$ is injective. This proves~(c). In mode~$1$ the bit in position $\ell_x+1$ of $\sigma^{-1}(y)$ is $\beta$ for every $y$ in the image of branch $\beta$, so the two images are disjoint.
\end{proof}

\begin{remark}[Input length]\label{rem:tcf-input-length}\leanref{rem:tcf-input-length}
Part~(a) of Lemma~\ref{lem:tcf-params}, proved below, gives $\ell_x\le\lambda$ for $\lambda\ge\lambda_0$. To get exactly $\lambda$ input bits in this range, let branch $\beta$ map $(x,t)$, with $|t|=\lambda-\ell_x$, to $f_{pk,\beta}(x)\Vert t$. The new branch is injective and its image is the product of the original image with $\{0,1\}^{\lambda-\ell_x}$, so equality and disjointness of the images are preserved. Inversion rejects if inversion of the first $\ell_y$ bits rejects, and otherwise returns the original preimage with $t$ appended. The public keys have the same distributions as before, so the mode gap is the same. Equality of the two new outputs requires equal tails and a claw $(x_0,x_1)$ for the original branches. A finder for the new claws therefore gives a finder of the same size for the original claws by dropping the tail wires from its output list. For a quantum finder this takes the marginal on the remaining output bits.

For $\lambda<\lambda_0$, use the mode $j$ as both the public key and the trapdoor. Branch $\beta$ maps $x\in\{0,1\}^\lambda$ to $x\Vert0$ in mode~$0$ and to $x\Vert\beta$ in mode~$1$. Inversion checks the last bit and returns $x$ if it matches the tag of the branch, and rejects otherwise. The branches are injective and have the stated images in each mode. Security is asymptotic in $\lambda$.
\end{remark}

\paragraph{Claws.} A \emph{claw} for a public key $pk$ is a pair $(x_0,x_1)$ with $f_{pk,0}(x_0)=f_{pk,1}(x_1)$. By Lemma~\ref{lem:tcf-every-key}, in mode~$0$ every output in the common image has exactly one preimage under each branch, so the claws are the pairs $(x,\pi_1^{-1}(\pi_0(x)))$; in mode~$1$ there is no claw. A claw can be checked with the public key alone, by two evaluations and a comparison. A finder that succeeds often on keys of mode~$0$ therefore gives a test that accepts keys of mode~$0$ more often than keys of mode~$1$, on which it never accepts. The next proposition states this with the size of the test. For quantum adversaries the comparison is applied to the measured output of the finder, and we write the circuit out to show that the composition is a quantum test of the stated size.

\begin{proposition}[Claws from mode hiding]\label{prop:tcf-claws}\leanref{prop:tcf-claws}
There is a constant $c_1\ge1$, depending only on the gate sets, with the following property. Let $s_{\mathrm{chk}}(\lambda)$ be the number of gates of a classical circuit that computes the bit $\tcfchk(pk,x_0,x_1)=[\Eval(pk,0,x_0)=\Eval(pk,1,x_1)]$ for public keys $pk$ of $\tcfGen(1^\lambda,\cdot)$ and $x_0,x_1\in\{0,1\}^{\ell_x}$. Let $\mathcal{A}$ be an adversary in $\mathcal T$ of size $s$ that outputs a string, and let $\varepsilon$ be the probability that $\mathcal{A}(pk)$ is a claw for $pk$, where $pk$ is drawn by $\tcfGen(1^\lambda,0)$. Then some test $D\in\mathcal{T}$ of size at most $s+c_1(|pk|+s_{\mathrm{chk}})$ satisfies
\[
 \Pr[D(pk_0)=1]-\Pr[D(pk_1)=1]=\varepsilon,
\]
where $pk_j$ is drawn by $\tcfGen(1^\lambda,j)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:tcf-every-key}(a), $\tcfchk(pk,x_0,x_1)=1$ exactly when $(x_0,x_1)$ is a claw for $pk$. The test $D$ applies $\mathcal A$ to its input $pk$ and outputs $\tcfchk(pk,\mathcal{A}(pk))$. We show that $D$ is in $\mathcal T$, with the stated size, and that $\Pr[D(pk)=1]$ is the probability that $\mathcal{A}(pk)$ is a claw for $pk$, for every fixed $pk$.

For classical circuits, $D$ is the composition of $\mathcal{A}$ and the circuit for $\tcfchk$. A wire may be read several times, so the input $pk$ is available to both parts, and $D$ has $s+s_{\mathrm{chk}}$ gates.

For quantum tests, $D$ works in four steps. (1)~Copy each input qubit into a fresh qubit with a CNOT gate. The input is a computational basis state, so this gives two copies of $pk$. (2)~Apply $\mathcal{A}$ to the first copy, with its own ancillary qubits in their initial state. (3)~Simulate the circuit for $\tcfchk$ on the second copy of $pk$ and the output register of $\mathcal{A}$: for each gate, compute its value into a fresh qubit with a constant number of NOT, CNOT and Toffoli gates, which the gate set contains. (4)~Measure the qubit that holds the output of $\tcfchk$. The gates and ancillary qubits number at most $s+c_1(|pk|+s_{\mathrm{chk}})$ for a constant $c_1$.

After step~(2) write the state as $\sum_o\qket{o}\otimes\qket{pk}\otimes\qket{\varphi_o}$. Here $o$ ranges over the computational basis states of the output register of $\mathcal{A}$, the middle factor is the second copy of $pk$, and $\qket{\varphi_o}$ is an unnormalized state of the other qubits, including the fresh ones of step~(3), which are still~$0$. The probability that $\mathcal{A}$ outputs $o$ is $\|\varphi_o\|^2$. Step~(3) maps each computational basis state of the output register, the copy and the fresh qubits to another one. It leaves $o$ and $pk$ unchanged and sets the qubit measured in step~(4) to $\tcfchk(pk,o)$, and it acts on no other qubit. The terms with different $o$ remain orthogonal. So the measurement gives $1$ with probability $\sum_{o:\,\tcfchk(pk,o)=1}\|\varphi_o\|^2$, the probability that $\mathcal{A}$ outputs a claw.

For $pk_0$ this probability, averaged over the key, is $\varepsilon$. For $pk_1$ it is $0$, since keys of mode~$1$ have no claw on any random tape (Lemma~\ref{lem:tcf-every-key}(d)). The difference is $\varepsilon$.
\end{proof}

With mode hiding (Theorem~\ref{thm:tcf-modes}), this difference, and so $\varepsilon$, is negligible for adversaries of polynomial size; Section~\ref{sec:tcf-proof} draws this conclusion.

\subsection{Primitives}\label{sec:tcf-primitives}

The construction needs an obfuscator, a generator, pseudorandom functions and permutations, all secure against the class $\mathcal T$. The obfuscator comes from Assumption~\ref{ass:q-lpn} and \Hyp{hyp:OQ}, through Lemma~\ref{lem:q-OQ-premise}, with a small probability of error over its coins (Lemma~\ref{lem:tcf-obf}). The generator comes directly from the assumption (Lemmas~\ref{lem:tcf-noise} and~\ref{lem:tcf-prg}). It gives the pseudorandom functions by Lemma~\ref{lem:trees} (Lemma~\ref{lem:tcf-prf}) and, through clause~(P) of Hypothesis~\ref{hyp:N128}, the permutations. Lemma~\ref{lem:tcf-perfect} then removes the error of the obfuscator with the lemma of~\cite{Note132} that Hypothesis~\ref{hyp:N132} states; Lemma~\ref{lem:tcf-member} proves the premise of that lemma. Lemma~\ref{lem:tcf-params} relates the internal parameters to $\lambda$. In Lemmas~\ref{lem:tcf-obf} to~\ref{lem:tcf-perfect} we assume Assumption~\ref{ass:q-lpn} against $\mathcal T$; Lemmas~\ref{lem:tcf-obf} and~\ref{lem:tcf-perfect} also assume the part of \Hyp{hyp:OQ} for $\mathcal T$, and Lemma~\ref{lem:tcf-perfect} assumes Hypothesis~\ref{hyp:N132}.

\paragraph{Obfuscation.} By Lemma~\ref{lem:q-OQ-premise}, Assumption~\ref{ass:q-lpn} against $\mathcal T$ gives the premise of the rate theorem~\cite[Theorem~7.3(b)]{Note22} at $q=2$, with $\zeta=z$, so that the dimension is $n$, with the rate $\mu_z=2^{-z}=n^{-1/2}$, with $r=2$ and with the constant $C_*$. So conclusion~(d) of~\cite[Definition~7.1]{Note22} holds against $\mathcal T$; for quantum tests this rests on~\cite[Theorem~7.6]{Note22}, which \Hyp{hyp:OQ} also quotes. We use the conclusion through Lemma~\ref{lem:padding}, with a parameter $v$ that bounds the total size of the circuits to be obfuscated.

\begin{lemma}[Obfuscation with an error over the coins]\label{lem:tcf-obf}\leanref{lem:tcf-obf}
There are a polynomial $\ell_{\mathrm{coin}}$ and a uniform algorithm $\Obf$, which takes time polynomial in $v$ and maps $1^v$, a circuit $f$ of total size at most $v$ and coins $\rho\in\{0,1\}^{\ell_{\mathrm{coin}}(v)}$ to a circuit $\Obf(1^v,f;\rho)$ with as many inputs and outputs as $f$, such that for all large $v$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item For every circuit $f$ of total size at most $v$, $\Pr_\rho[\exists x:\ \Obf(1^v,f;\rho)(x)\ne f(x)]\le2^{-v}$.
\item Let $f_0,f_1$ be circuits of total size at most $v$ with the same numbers of inputs and of outputs and with $f_0(x)=f_1(x)$ for every $x$. Then every test in $\mathcal{T}$ of size at most $2^{v/2}$ distinguishes $\Obf(1^v,f_0)$ from $\Obf(1^v,f_1)$ with advantage at most $2^{-v}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:q-OQ-premise}, conclusion~(d) holds against $\mathcal{T}$. It gives a pair $(\mathrm{Obf},\mathrm{Eval})$ as read in Section~\ref{sec:obf}, which for all large $\lambda$ is $2^\lambda$-secure against $\mathcal T$ and correct on all but a fraction $2^{-\lambda}$ of its coins.

Let $\Obf(1^v,f;\rho)$ be the circuit that Lemma~\ref{lem:padding} builds from this pair, with $\rho$ the coins of $\mathrm{Obf}$ at $\lambda=v$. The proof of that lemma gives~(a). For~(b), as in that proof, the two obfuscations are $\Theta_{v,l,m}(\mathrm{Obf}(g_{f_0};\rho))$ and $\Theta_{v,l,m}(\mathrm{Obf}(g_{f_1};\rho))$, where $g_{f_0}$ and $g_{f_1}$ describe the same map and one deterministic map $\Theta_{v,l,m}$ is computed by a classical circuit of size polynomial in $v$. Putting that circuit in front of a test $D\in\mathcal T$ of size at most $2^{v/2}$ gives a test in $\mathcal T$ of size at most $2^{v/2}+c_{\mathcal T}\poly(v)$, with the same advantage as $D$. This size is at most $2^v$ for large $v$; by Lemma~\ref{lem:q-OQ-premise} the obfuscator is secure against tests in $\mathcal T$ of this size, counted in $\mathcal T$, so the advantage is at most $2^{-v}$.
\end{proof}

\paragraph{A generator from the assumption.} The generator maps a matrix, a secret and coins to an LPN sample. The noise must be drawn from few fair coins, so that the map stretches. At the rate $n^{-1/2}=2^{-z}$ a noise vector of $4n$ entries has low weight, and inverse sampling on a grid of $2^{2n}$ points draws it from $2n$ coins.

\begin{lemma}[Noise from few coins]\label{lem:tcf-noise}\leanref{lem:tcf-noise}
Let $n=2^{2z}$ with $z\ge20$, and $p=n^{-1/2}$. There is a map $E_n\colon\{0,1\}^{2n}\to\F^{4n}$, computed in time polynomial in $n$, such that $\SD(E_n(U_{2n}),\Ber_p^{4n})\le2^{-n}+2^{-0.64n}$.
\end{lemma}

\begin{proof}
Put $W=\lfloor n/4\rfloor$, and let $Q_n$ be the law of $\mathbf e\leftarrow\Ber_p^{4n}$ with $\mathbf e$ replaced by $0^{4n}$ when its weight exceeds $W$. Then $\SD(Q_n,\Ber_p^{4n})$ is at most the probability of weight greater than $W$, which is at most $\binom{4n}{W+1}p^{W+1}\le2^{4n}2^{-zn/4}\le2^{-n}$ for $z\ge20$.

The support of $Q_n$ is the set of strings of weight at most $W\le4n/16$, which has at most $2^{4nH_2(1/16)}<2^{1.36n}$ elements, where $H_2$ is the binary entropy function. List it as $y_1,y_2,\dots$ in order of weight, and lexicographically within a weight. Let $q_i$ be the mass of $y_i$ under $Q_n$, and $\bar q_i=q_1+\dots+q_i$, with $\bar q_0=0$. Read the coins as an integer $R\in[0,2^{2n})$, and let $E_n$ output $y_i$ for the $i$ with $\bar q_{i-1}\le R2^{-2n}<\bar q_i$. Under uniform coins, $y_i$ then has probability within $2^{-2n}$ of $q_i$. So $\SD(E_n(U_{2n}),Q_n)\le\frac12\,2^{1.36n}2^{-2n}<2^{-0.64n}$.

For a weight $1\le w\le W$, each string of weight $w$ has mass $m_w=(2^z-1)^{4n-w}2^{-4nz}$ under $Q_n$, and $0^{4n}$ has the remaining mass. So every $\bar q_i$ is an integer multiple of $2^{-4nz}$, with numerator of $O(nz)$ bits. To compute $E_n$, find the weight $w$ of the output by comparing the integer $R2^{4nz-2n}$ with the cumulative numerators of the weight classes, which use the binomial coefficients $\binom{4n}{w'}$ for $w'<w$. The rank of the output within its class is then the quotient of $R2^{4nz-2n}$, minus the cumulative numerator below the class, by $m_w2^{4nz}$. The string of weight $w$ with this lexicographic rank is computed from binomial coefficients, which Pascal's triangle gives. Since $z=O(\log n)$, all this takes time polynomial in $n$.
\end{proof}

\begin{lemma}[A length-doubling generator]\label{lem:tcf-prg}\leanref{lem:tcf-prg}
There is a uniform algorithm that, for each $k\ge1$, computes a map $G_k\colon\{0,1\}^k\to\{0,1\}^{2k}$ in time polynomial in $k$, such that for all large $k$ the generator $G_k$ has level $k^{1/5}$ against $\mathcal T$.
\end{lemma}

\begin{proof}
For $n=2^{2z}$ with $z\ge20$, let $g_n$ map $(\mathbf A,\mathbf s,\varrho)\in\F^{4n\times n}\times\F^n\times\{0,1\}^{2n}$ to $(\mathbf A,\mathbf A\mathbf s+E_n(\varrho))$, from $4n^2+3n$ bits to $4n^2+4n$ bits. Let $D\in\mathcal T$ be a test of size at most $2^{\alpha H}/2$. Replacing $E_n(\varrho)$ by $\mathbf e\leftarrow\Ber_p^{4n}$ changes the advantage of $D$ by at most $2^{-n}+2^{-0.64n}$ (Lemma~\ref{lem:tcf-noise}). Since $b\ge2$, we have $4n\le n^b$, and putting in front of $D$ the circuit that keeps the first $4n$ rows of an instance with $n^b$ rows gives a test of size at most $2^{\alpha H}$ for large $z$. So Assumption~\ref{ass:q-lpn} bounds the advantage of $D$ between $g_n(U)$ and $U_{4n^2+4n}$ by $\varepsilon_n=2^{-\alpha H}+2^{-n}+2^{-0.64n}$.

For a seed length $k<4^{41}+3\cdot4^{20}$ let $G_k(x)=x\Vert x$. For larger $k$, let $n$ be the largest power of four with $4n^2+3n\le k$, so that $n\ge4^{20}$ and $k<4(4n)^2+12n\le76n^2$. Let $g'_k$ map $x\in\{0,1\}^k$ to the first $k+1$ bits of $g_n(x_1\cdots x_{4n^2+3n})\Vert x_{4n^2+3n+1}\cdots x_k$. A test of size $s$ on $g'_k$ gives a test of size at most $s+c_{\mathcal T}(k+1)$ on $g_n$, with at least the same advantage: it fixes the passed-through bits to their best value and truncates.

Let $G_k(x)$ put $x_0=x$, let $(\beta_i,x_i)=g'_k(x_{i-1})$ for $i=1,\dots,k$, with $\beta_i$ a bit, and output $(\beta_1,\dots,\beta_k,x_k)$. For $0\le i\le k$, let $H_i$ be $G_k$ with $(\beta_1,\dots,\beta_i,x_i)$ uniform; then $H_0=G_k(U_k)$ and $H_k=U_{2k}$. The hybrids $H_{i-1}$ and $H_i$ are the images of $g'_k(U_k)$ and $U_{k+1}$ under one classical circuit with at most $k$ copies of $g'_k$, after fixing the other uniform bits. So a test of size at most $2^{k^{1/5}}$ tells them apart with advantage at most $\varepsilon_n$, provided $2^{k^{1/5}}+c_{\mathcal T}\poly(k)\le2^{\alpha H}/2$. This holds for large $k$, since $n>\sqrt{k/76}$ and so $\alpha H=\alpha\sqrt n/\log n$ is at least a constant times $k^{1/4}/\log k$. The total advantage is at most $k\varepsilon_n\le2^{-k^{1/5}}$ for large $k$. All maps are computed in time polynomial in $k$.
\end{proof}

\paragraph{Pseudorandom functions.} We use Construction~\ref{con:ggm} with the generator $G_k$ on seeds of length $k$. Every puncture below is at a non-empty set of inputs, as Lemma~\ref{lem:trees} requires.

\begin{lemma}[Pseudorandom functions]\label{lem:tcf-prf}\leanref{lem:tcf-prf}
Let $\ell_{\mathrm{in}}(k)$ and $\ell_{\mathrm{out}}(k)$ be polynomials, and use Construction~\ref{con:ggm} with $G_k$ and these lengths. For all large $k$, every $s$ with $1\le s\le\min(2^{\ell_{\mathrm{in}}},2^{k^{1/6}})$ and every test in $\mathcal T$ of size at most $2^{k^{1/6}}$, the advantages in parts~(b) and~(c) of Lemma~\ref{lem:trees} are at most $s\cdot2^{-2k^{1/6}}$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:trees} with $t=2^{k^{1/5}}$ and $\varepsilon=2^{-k^{1/5}}$ (Lemma~\ref{lem:tcf-prg}). Since $2^b\le2\ell_{\mathrm{out}}/k+1$ there, $\sigma=s(\ell_{\mathrm{in}}+2^b)(s_g+k+1)\le s\poly(k)\le2^{k^{1/6}}\poly(k)$. So $t-c_{\mathcal T}\sigma\ge2^{k^{1/6}}$ for large $k$, and the losses are at most $s\poly(k)2^{-k^{1/5}}\le s\cdot2^{-2k^{1/6}}$ for large $k$.
\end{proof}

\paragraph{Permutations.} Clause~(P) of Hypothesis~\ref{hyp:N128} applies to the generator $G_k$ of Lemma~\ref{lem:tcf-prg}, with $a=1/5$ there. With the length-tripling generator that clause~(P) builds from $G_k$, the pseudorandom function of Construction~\ref{con:ggm} that clause~(P) builds from $G_k$, merge precision $\kappa=3k$ and the sampler of Lemma~\ref{lem:hypergeom}, it gives the permutations of Shmueli and Zhandry~\cite[Construction~48 and Theorem~49]{SZ25}, built on their merge~\cite[Construction~45 and Theorem~46]{SZ25}, as~\cite[Section~6]{Note128} uses them. For all large $k$ and each $m\le k$, a uniform key $K$, of length polynomial in $k$, defines a permutation $\Pi_K$ of $\{0,1\}^m$, and $\Pi_K$ and $\Pi_K^{-1}$ are computed from $K$ in time polynomial in $k$. A \emph{neighbor swap} $\tau$ exchanges two strings of $\{0,1\}^m$ that are consecutive as integers. From $K$ and $\tau$ one computes two keys $K^{\tau,0}$ and $K^{\tau,1}$, and a single evaluation algorithm computes $\Pi_K$ and its inverse from $K^{\tau,0}$, and $\tau\circ\Pi_K$ and its inverse from $K^{\tau,1}$. By clause~(P)(ii), for uniform $K$ the keys $K^{\tau,0}$ and $K^{\tau,1}$ are indistinguishable at level $k^{\epsilon_\Pi}$ against $\mathcal T$ for all large $k$, where $\epsilon_\Pi>0$ is the constant $a'$ of that clause.

\paragraph{Constants.} Fix an integer $B\ge6$ with $1/B\le\epsilon_\Pi$. Then for all large $k$ the generator $G_k$ (level $k^{1/5}$), the pseudorandom functions of Lemma~\ref{lem:tcf-prf} at $s=1$ (level at least $k^{1/6}$) and the permutations have level at least $k^{1/B}$ against $\mathcal T$. Put
\[
 c=\frac1{4B},\qquad \delta(t)=2^{-t^c},
\]
and fix an integer $C>2/c$. Since $c<1/B$, a primitive of level $k^{1/B}$ has advantage at most $\delta(k)$ against tests of size at most $2^{k^c}$.

\paragraph{Perfect correctness on every tape.} The obfuscator of Lemma~\ref{lem:tcf-obf} errs on a fraction $2^{-v}$ of its coins. A public key must evaluate correctly for every random tape of key generation, since inversion and the claw argument use the images exactly. We follow~\cite{Note132}: obfuscate the circuit with many coin strings and take the majority, where the coin strings are pseudorandom values masked by the rows of a table that fools every small circuit. The table comes from a function without small circuits, by the lemma that Hypothesis~\ref{hyp:N132} states (\cite[Lemma~8.4]{Note132}, with the seed-extending generators of~\cite[Definition~8.2]{Note132}). That lemma is about classical circuits. The next lemma proves its premise from the generator, which is secure against $\mathcal T$: a classical circuit for membership in the generator's image, simulated reversibly as in the closure property, would be a test in $\mathcal T$ that breaks the generator.

\begin{lemma}[Membership in the image has no small circuit]\label{lem:tcf-member}\leanref{lem:tcf-member}
Let $a_\star$ be the integer of~\cite[Lemma~8.4]{Note132} (Hypothesis~\ref{hyp:N132}), and let $b_\star\ge1$ be an integer. For a parameter $k$ put $\ell_G=\lceil\log k\rceil^{2B}$ and $t_\star=k^{b_\star}$, and let $\tcfMem_k\colon\{0,1\}^{2\ell_G}\to\{0,1\}$ be $1$ on the image of $G_{\ell_G}$ and $0$ elsewhere. Then for all large $k$ every circuit with gates of fan-in at most two that computes $\tcfMem_k$ has more than $t_\star^{a_\star}$ gates.
\end{lemma}

\begin{proof}
Suppose that a circuit with $s$ gates of fan-in at most two computes $\tcfMem_k$. Rewriting each gate in our basis gives a circuit with at most $c_bs$ gates, for a constant $c_b$. Let $D_1\in\mathcal T$ be the test that outputs its one input bit; it has a constant size $c_0$. Putting the circuit for $\tcfMem_k$ in front of $D_1$ gives a test $D\in\mathcal T$ of size at most $c_0+c_{\mathcal T}(c_bs+1)$ with $\Pr[D(y)=1]=\tcfMem_k(y)$ for every $y$.

On outputs of $G_{\ell_G}$, $D$ accepts with probability $1$. The image of $G_{\ell_G}$ has at most $2^{\ell_G}$ elements, so a uniform $y\in\{0,1\}^{2\ell_G}$ lies in it with probability at most $2^{-\ell_G}$. So $D$ tells $G_{\ell_G}(U_{\ell_G})$ from $U_{2\ell_G}$ with advantage at least $1-2^{-\ell_G}$, which is more than $2^{-\ell_G^{1/5}}$. By Lemma~\ref{lem:tcf-prg}, for large $k$ this is possible only if $D$ has size greater than $2^{\ell_G^{1/5}}$, and $\ell_G^{1/5}\ge(\log k)^{2B/5}\ge(\log k)^2$ since $B\ge6$. Hence $c_0+c_{\mathcal T}(c_bs+1)>2^{(\log k)^2}$, and $s>2^{(\log k)^2}/(2c_{\mathcal T}c_b)$ for large $k$. This exceeds $t_\star^{a_\star}=2^{a_\star b_\star\log k}$ for large $k$.
\end{proof}

\paragraph{Setup for the obfuscator.} Let $v(k)\ge k$ be bounded by a polynomial in $k$ and computable in time polynomial in $k$ (Section~\ref{sec:tcf-tests} fixes the one used in Construction~\ref{con:tcf}, a polynomial), let $\Obf$ be the algorithm of Lemma~\ref{lem:tcf-obf} at parameter $v=v(k)$, and $\ell_{\mathrm{coin}}=\ell_{\mathrm{coin}}(v(k))$. For a circuit $f$ of total size at most $v(k)$, an input $x$ and $\rho\in\{0,1\}^{\ell_{\mathrm{coin}}}$, let $\tcfErr_{f,x}(\rho)=1$ if $\Obf(1^{v(k)},f;\rho)(x)\ne f(x)$, and $0$ otherwise. Let $\PRF$ be the function of Lemma~\ref{lem:tcf-prf} with seed length $k$, input length $k$ and output length $\ell_{\mathrm{coin}}$. For $d\le k$ and $i\in\{0,1\}^d$ put $\tcfpad(i)=i\Vert0^{k-d}$. Fix an integer $b_\star$ such that, for all large $k$, $t_\star=k^{b_\star}\ge\ell_{\mathrm{coin}}$, and for every $d\le k$ and every $f$, $x$ and key $K$, the map
\[
 (i,\rho')\longmapsto\tcfErr_{f,x}\bigl(\PRF(K,\tcfpad(i))\oplus\rho'_{[\ell_{\mathrm{coin}}]}\bigr),\qquad i\in\{0,1\}^d,\ \rho'\in\{0,1\}^{t_\star},
\]
is computed by a circuit with at most $t_\star$ gates, where $\rho'_{[\ell_{\mathrm{coin}}]}$ is the first $\ell_{\mathrm{coin}}$ bits of $\rho'$. Such a $b_\star$ exists because the map computes the obfuscator, the evaluation and the pseudorandom function once each, with $f$, $x$ and $K$ hardwired. It has nothing to do with the sample exponent $b$. Let $\ell_G$ and $\tcfMem_k$ be as in Lemma~\ref{lem:tcf-member}. Construction~\ref{con:tcf-perfect} and Lemma~\ref{lem:tcf-perfect} below apply to every such $v$, for instance $\max\{k,\varphi(k)\}$ for a polynomial $\varphi$, with $b_\star$, $d_\star$ and $k_0$ depending on $v$.

\begin{construction}[The obfuscator $\tcfObf$]\label{con:tcf-perfect}\leanref{con:tcf-perfect}
On $1^k$ and a circuit $f$ of total size at most $v(k)$:
\begin{enumerate}
\item Compute the truth table of $\tcfMem_k$, by evaluating $G_{\ell_G}$ on all seeds.
\item Apply the algorithm of~\cite[Lemma~8.4]{Note132} with $t=t_\star$ and $h=\tcfMem_k$, a function of $2\ell_G$ bits. It gives the truth table of a map $T_\star\colon\{0,1\}^{d_\star}\to\{0,1\}^{t_\star}$.
\item Draw a uniform key $K\in\{0,1\}^k$. For each $i\in\{0,1\}^{d_\star}$ put $\rho_i=\PRF(K,\tcfpad(i))\oplus T_\star(i)_{[\ell_{\mathrm{coin}}]}$ and $C_i=\Obf(1^{v(k)},f;\rho_i)$.
\item Output the circuit that, on input $x$, computes $C_i(x)$ for every $i$ and outputs their bitwise majority.
\end{enumerate}
\end{construction}

The only coins of $\tcfObf$ are the key $K$, so its key generation is uniform; we write $\tcfObf(1^k,f;K)$ for its output. Only the circuit $f$ is given to $\Obf$; the table and the majority are outside the obfuscated circuits.

\begin{lemma}[Perfectly correct obfuscation with uniform key generation]\label{lem:tcf-perfect}\leanref{lem:tcf-perfect}
There is $k_0$ such that the following hold for $k\ge k_0$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Every tape.} For every circuit $f$ of total size at most $v(k)$, every key $K$ and every input $x$, $\tcfObf(1^k,f;K)(x)=f(x)$.
\item \emph{Cost.} The seed length is $d_\star=O((\log k)^{4B-1})$, and $\tcfObf$ is a uniform algorithm that takes time $2^{O((\log k)^{4B-1})}$.
\item \emph{Security.} For all large $k$ the following holds. Let $f_0,f_1$ be circuits of total size at most $v(k)$ with the same numbers of inputs and of outputs and with $f_0(x)=f_1(x)$ for every $x$. Then every test in $\mathcal T$ of size at most $2^{k^c}$ distinguishes $\tcfObf(1^k,f_0)$ from $\tcfObf(1^k,f_1)$ with advantage at most $\delta(k)$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of (a) and (b)]
Let $k$ be large. By Lemma~\ref{lem:tcf-member}, every circuit for $\tcfMem_k$ has more than $t_\star^{a_\star}$ gates, and $t_\star\ge2\ell_G\ge2$. So~\cite[Lemma~8.4]{Note132} applies, and $T_\star$ is a seed-extending generator for circuits of size $t_\star$: no circuit with at most $t_\star$ gates distinguishes $(I,T_\star(I))$ from $(I,U_{t_\star})$, for uniform $I\in\{0,1\}^{d_\star}$, with advantage more than $1/8$. Its seed length is $d_\star=O(\ell_G^2/\log t_\star)=O((\log k)^{4B}/(b_\star\log k))=O((\log k)^{4B-1})$, which is at most $k$ for large $k$.

Fix $f$, $x$ and $K$, and let $\Delta$ be the map of the setup with $d=d_\star$. For every $i$ and uniform $\rho'$, the string $\PRF(K,\tcfpad(i))\oplus\rho'_{[\ell_{\mathrm{coin}}]}$ is uniform, so $\Pr_{I,\rho'}[\Delta(I,\rho')=1]=\Pr_\rho[\tcfErr_{f,x}(\rho)=1]\le2^{-v(k)}$ by Lemma~\ref{lem:tcf-obf}(a). Since $\Delta$ has at most $t_\star$ gates,
\[
 \Pr_I\bigl[\Delta(I,T_\star(I))=1\bigr]\le2^{-v(k)}+\tfrac18<\tfrac12 .
\]
But $\Delta(i,T_\star(i))=1$ exactly when $C_i(x)\ne f(x)$. So more than half of the circuits $C_i$ output $f(x)$, and their bitwise majority is $f(x)$. This proves~(a), for every $K$.

For~(b), the truth table of $\tcfMem_k$ takes time $2^{O(\ell_G)}=2^{O((\log k)^{2B})}$, the algorithm of~\cite[Lemma~8.4]{Note132} takes time $2^{O(\ell_G^2/\log t_\star)}=2^{O((\log k)^{4B-1})}$, and steps 3 and 4 take time $2^{d_\star}\poly(k)$. Since $2B\le4B-1$, the total is $2^{O((\log k)^{4B-1})}$. Let $k_0$ be such that all the statements above that hold for large $k$ hold for $k\ge k_0$.
\end{proof}

\begin{proof}[Proof of (c)]
Let $A\in\mathcal T$ have size at most $2^{k^c}$. We pass from $\tcfObf(1^k,f_0)$ to $\tcfObf(1^k,f_1)$ in three stages.
\begin{enumerate}
\item Replace the values $\PRF(K,\tcfpad(i))$, for all $i\in\{0,1\}^{d_\star}$, by independent uniform strings. This is part~(b) of Lemma~\ref{lem:trees} on the list of all $s=2^{d_\star}$ padded indices, a non-empty set. The reduction computes the circuits $C_i$ from the list, with the table $T_\star$ as constants, assembles the output and applies $A$. It puts in front of $A$ a classical circuit with $2^{d_\star}\poly(k)$ gates, and $2^{k^c}+c_{\mathcal T}2^{d_\star}\poly(k)\le2^{k^{1/6}}$ for large $k$. By Lemma~\ref{lem:tcf-prf} the change is at most $2^{d_\star}2^{-2k^{1/6}}$. Now the coins $\rho_i$ are independent and uniform.
\item Replace $\Obf(1^{v(k)},f_0;\rho_i)$ by $\Obf(1^{v(k)},f_1;\rho_i)$, one index $i$ at a time. A reduction receives the one obfuscation that changes and generates the others itself. Its size is at most $2^{k^c}+c_{\mathcal T}2^{d_\star}\poly(k)\le2^{v(k)/2}$, so each change costs at most $2^{-v(k)}$ by Lemma~\ref{lem:tcf-obf}(b).
\item Restore the pseudorandom values, as in stage~1.
\end{enumerate}
The total advantage is at most $2^{d_\star}(2\cdot2^{-2k^{1/6}}+2^{-v(k)})$. Since $d_\star=O((\log k)^{4B-1})$, $v(k)\ge k$ and $c<1/6$, this is at most $2^{-k^c}=\delta(k)$ for large $k$.
\end{proof}

\paragraph{The external parameter.} The construction takes $\lambda$ and builds everything at a dimension $n$ that grows like $2^{(\log\lambda)^{1/(4B)}}$, so that the quasi-polynomial cost of $\tcfObf$ in $n$ is polynomial in $\lambda$, while every polynomial in $\lambda$ is quasi-polynomial in $n$.

\begin{lemma}[The external parameter]\label{lem:tcf-params}\leanref{lem:tcf-params}
Put $z=\bigl\lfloor\lfloor\log\lambda\rfloor^{1/(4B)}\bigr\rfloor$ and $n=2^{2z}$, and let $\ell_x$, $\ell_y$, $k$ and $v(k)$ be the polynomials in $n$ of Sections~\ref{sec:tcf-construction} and~\ref{sec:tcf-tests}.
\begin{enumerate}[label=(\alph*)]
\item There is a constant $\lambda_0$ such that, for $\lambda\ge\lambda_0$, $k\ge k_0$ (Lemma~\ref{lem:tcf-perfect}), $k$ is above the threshold of clause~(P)(i) of Hypothesis~\ref{hyp:N128}, so that the keys at parameter $k$ define permutations computed as there, and $\ell_x\le\lambda$. The algorithms of Construction~\ref{con:tcf} are uniform and take time polynomial in $\lambda$; in particular $|pk|$ and $s_{\mathrm{chk}}(\lambda)$ are polynomial in $\lambda$.
\item For every polynomial $p$, $p(\lambda)\le2^{(\log n)^{4B+1}}$ for all large $\lambda$.
\item For every constant $\xi>0$, $2^{-n^\xi}$ is a negligible function of $\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
From the definition, $z\le(\log\lambda)^{1/(4B)}$ and $(z+1)^{4B}>\lfloor\log\lambda\rfloor\ge\log\lambda-1$; also $\log n=2z$, and $z$ tends to infinity with $\lambda$.

(a) The parameter $k$ grows with $n$, which gives $\lambda_0$ such that, for $\lambda\ge\lambda_0$, $k\ge k_0$ and $k$ is above the threshold of clause~(P)(i). Moreover $\ell_x=2^{2Cz}\le2^{2C(\log\lambda)^{1/(4B)}}\le\lambda$ for large $\lambda$. Computing $z$ and $n$ is easy. Drawing the keys, writing $F_j$ and inverting take time polynomial in $k$, hence in $n$. By Lemma~\ref{lem:tcf-perfect}(b), and since $k$ is polynomial in $n$, $\tcfObf$ takes time $2^{O((\log n)^{4B-1})}=2^{O(z^{4B-1})}$. As $z^{4B-1}\le(\log\lambda)^{1-1/(4B)}$, this is $2^{o(\log\lambda)}$, which is at most $\lambda$ for large $\lambda$. Evaluation evaluates the circuit $pk$, whose size is at most the time that $\tcfObf$ takes, and $\tcfchk$ evaluates it twice. Below $\lambda_0$ there are finitely many cases.

(b) For some $d$, $p(\lambda)\le\lambda^d$ for large $\lambda$, and $d\log\lambda<d\bigl((z+1)^{4B}+1\bigr)\le(2z)^{4B+1}=(\log n)^{4B+1}$ for large $z$.

(c) Fix $d\ge1$. We have $n^\xi=2^{2\xi z}$ and $z>(\log\lambda-1)^{1/(4B)}-1$. The exponent $2\xi z$ grows faster than $\log(d\log\lambda)$, so $n^\xi\ge d\log\lambda$ and $2^{-n^\xi}\le\lambda^{-d}$ for large $\lambda$.
\end{proof}

\subsection{Permutation hybrids and the test for the two modes}\label{sec:tcf-tests}

This subsection turns a test $A$ that tells the two modes apart into a statistic $V$ on samplers, called trials, and proves the four properties that the rest of the section uses (Proposition~\ref{prop:tcf-test}). We specialize the test of~\cite[Section~9]{Note128} to our keys. First we state clauses~(R) and~(C) of Hypothesis~\ref{hyp:N128} for the wrapped programs below (Lemmas~\ref{lem:tcf-rename} and~\ref{lem:tcf-close}). They give a test $\Phi$ on circuits that reads the gap $\gamma$ of $A$ on injective circuits and nearly zero on circuits with few values (Lemma~\ref{lem:tcf-meter}). Evaluating a trial on pseudorandom coins turns $\Phi$ into the statistic $V$ (Lemmas~\ref{lem:tcf-retry} to~\ref{lem:tcf-test-ends}).

\paragraph{Setup.} Let $n$, $B$, $c$, $C$ and $\delta$ be as in Section~\ref{sec:tcf-primitives}, $\ell_x=n^C$ and $\ell_y=6\ell_x$. Put
\[
 \ell_\zeta=\lceil\ell_x^{c/2}\rceil,\qquad\ell_w=\ell_x-\ell_\zeta,\qquad k'=\ell_x^{\lceil2/c\rceil},
\]
so that $\delta(k')\le2^{-\ell_x^2}$. Write $x\in\{0,1\}^{\ell_x}$ as $(\zeta,w)$ with $\zeta\in\{0,1\}^{\ell_\zeta}$, the \emph{row}, and $w\in\{0,1\}^{\ell_w}$. For a circuit $f$ on $\{0,1\}\times\{0,1\}^{\ell_w}$ with at most $\ell_y-\ell_\zeta-1$ output bits, put $\hat f(\beta,\zeta,w)=\zeta\Vert f(\beta,w)$, as in~\cite[Section~6]{Note128}. Since $C>2/c$, $\ell_\zeta\ge n^{Cc/2}$ with $Cc/2>1$.

A \emph{trial} of size at most $s$ is a classical circuit with at most $s$ input bits, its coins, at most $s$ gates and $5\ell_x$ output bits. As in Section~\ref{sec:tcf-route}, an output with first bit $0$ is a \emph{success}, every output with first bit $1$ is a \emph{failure}, and we write $\bot$ for all failures; the \emph{law} $\mathcal L(X)$ of a trial $X$ is the distribution of its output on the successes and $\bot$. The proof of mode hiding (Proposition~\ref{prop:tcf-route} and Theorem~\ref{thm:tcf-modes}) applies the statistic $V$ only to trials of size at most
\[
 s_{\mathrm{tr}}(n)=n^{b+c_{\mathrm{tr}}},
\]
where $b$ is the sample exponent of Assumption~\ref{ass:q-lpn} and $c_{\mathrm{tr}}$ is the least integer with the following three properties; it depends only on $\alpha$, $b$, $B$ and $C$, and not on the test. (1)~$b+c_{\mathrm{tr}}\ge(e_G+3)C$, where $e_G$ is a constant such that $G_u$ (Lemma~\ref{lem:tcf-prg}) has a circuit with at most $u^{e_G}$ gates for every $u\ge2$; so $s_{\mathrm{tr}}(n)\ge\ell_x^{e_G+3}$. (2)~For all large $n$, $s_{\mathrm{tr}}(n)$ is at least the trial size $s_T(n)$ of Section~\ref{sec:tcf-route}, taken with $s_L(n)=n^2$, which depends only on $b$, $C$ and $c$. (3)~For all large $n$, $s_{\mathrm{tr}}(n)$ bounds the size of every trial built in the proof of Theorem~\ref{thm:tcf-modes}; those sizes are polynomials in $n$ fixed in that proof, which depend only on $\alpha$, $b$, $B$ and $C$. Our proofs also use trials of size at most $6s_{\mathrm{tr}}$.

Let $s_{\mathrm{mid}}(n)$ be a polynomial that bounds the size of every circuit $\Lambda$, $\hat P_\omega$ and $\hat Q_\omega$ below, including the variants with punctured keys, thresholds and hardwired values that the proofs use, for trials of size at most $6s_{\mathrm{tr}}$. Let $S=\ell_x^{e_S}$, where $e_S\ge3$ is the least integer such that, for all large $n$, $S\ge\poly(s_{\mathrm{mid}}+\ell_y)$ in the sense of Definition~\ref{def:N128-setting}(d) and $S\ge s_{\mathrm{mid}}+\ell_x+2\ell_y+1$; it exists since $s_{\mathrm{mid}}$ and $\ell_y$ are polynomials in $n$ and $\ell_x=n^C$, and $S\ge\ell_x^2+\ell_y$. The second bound makes the total size (inputs, gates and outputs) of every circuit of size at most $s_{\mathrm{mid}}$ on $\{0,1\}\times\{0,1\}^{\ell_x}$ with at most $\ell_y$ output bits, padded with zeros to $\ell_y$ output bits, at most $S$. So Lemmas~\ref{lem:tcf-rename} and~\ref{lem:tcf-close} below apply to circuits of size at most $s_{\mathrm{mid}}$. Put $k=S^{\lceil2/c\rceil}$, so that $\delta(k)\le2^{-S^2}$, and let $v(k)\ge k$ be a polynomial large enough that every circuit given to the obfuscator, in Construction~\ref{con:tcf}, in the wrapped programs below and in the proofs below, has total size at most $v(k)$, and that $v(k)$ is at least the fixed total size to which Definition~\ref{def:N128-setting}(b) pads circuits before obfuscation. The order of these choices is $s_{\mathrm{tr}}$, $s_{\mathrm{mid}}$, $S$, $k$, $v$; none of them depends on the test.

\paragraph{Wrapped programs.} For a circuit $g$ on $\{0,1\}\times\{0,1\}^{\ell_x}$ of total size at most $S$ with at most $\ell_y$ output bits, let $\tcfP(g)$ be the distribution of
\[
 \tcfObf\bigl(1^k,\ (\beta,x)\longmapsto\sigma\bigl([g(\beta,\pi_\beta(x))]_{\ell_y}\bigr)\bigr),
\]
where $\pi_\beta=\Pi_{K_\beta}$ on $\{0,1\}^{\ell_x}$ and $\sigma=\Pi_{K_{\mathrm{out}}}^{-1}$ on $\{0,1\}^{\ell_y}$ for fresh independent uniform keys $K_0,K_1,K_{\mathrm{out}}$ of the permutations at parameter $k$, and $[y]_{\ell_y}$ pads $y$ with zeros on the right to $\ell_y$ bits. This is the wrapped program of Definition~\ref{def:N128-setting}(b)~\cite[Construction~6.6]{Note128}, with $\tcfObf$ as the obfuscator and with $\ell_x$, $\ell_y$, $S$ and $k$ as above; $\ell_y=6\ell_x$ and $S=\ell_x^{e_S}$ are polynomials in $\ell_x$. With $\tcfSame(\beta,x)=x$ and $\tcfDisj(\beta,x)=x\Vert\beta$, for $\lambda\ge\lambda_0$ the public keys of Construction~\ref{con:tcf} in modes~$0$ and~$1$ are distributed as $\tcfP(\tcfSame)$ and $\tcfP(\tcfDisj)$.

\paragraph{Two statements from Hypothesis~\ref{hyp:N128}.} The first renames the values of a circuit without changing its preimage sets. The second replaces a circuit by one whose output distribution is nearly the same on each branch. They are clauses~(R) and~(C) of Hypothesis~\ref{hyp:N128}, which assume the primitives against $\mathcal T$ with a constant $c$ of Definition~\ref{def:N128-setting}(a). We take our $c=1/(4B)$; these primitives exist, as follows. The generator $G_k$, the pseudorandom function of Construction~\ref{con:ggm} built from it, punctured at one point (Lemma~\ref{lem:tcf-prf} with $s=1$, from part~(c) of Lemma~\ref{lem:trees}), and the permutations of clause~(P) have level at least $k^{1/B}$, so they are $\delta(k)$-indistinguishable as that definition requires. For each polynomial $\varphi$, $\tcfObf$ built with $v(k)=\max\{k,\varphi(k)\}$, and set to output the circuit it is given when $k<k_0$ (which affects no statement for large $k$), is an obfuscator as there: it is uniform, it is correct for every choice of its coins and it takes time $2^{O((\log k)^{4B-1})}\le2^{(\log k)^{4B}}$ (Lemma~\ref{lem:tcf-perfect}(a) and~(b)), and on circuits of total size at most $\varphi(k)$ that compute the same function it is $\delta(k)$-indistinguishable (Lemma~\ref{lem:tcf-perfect}(c)); its sizes are total sizes, as in that definition. The wrapped programs above use the one for $\varphi=v$, the polynomial of the setup: since $v(k)\ge k$, it is $\tcfObf$ built with that $v$, and $v$ covers the padding of Definition~\ref{def:N128-setting}(b). As in Definition~\ref{def:N128-setting}(d), both statements bound the advantage of tests in $\mathcal T$ of size at most $s_{\mathcal T}(\ell_x)$, for a quasi-polynomial function $s_{\mathcal T}$ fixed in advance, and their thresholds for $n$ depend on $s_{\mathcal T}$.

\begin{lemma}[Renaming values]\label{lem:tcf-rename}\leanref{lem:tcf-rename}
Let $s_{\mathcal T}$ be a quasi-polynomial function. Let $g,g'$ be circuits on $\{0,1\}\times\{0,1\}^{\ell_x}$ of size at most $s_{\mathrm{mid}}$, with at most $\ell_y-1$ output bits, that have the same preimage sets: $g(\beta,x)=g(\beta',x')$ if and only if $g'(\beta,x)=g'(\beta',x')$. Then, for all large $n$, where the threshold depends on $s_{\mathcal T}$ but not on $g$ or $g'$, every test in $\mathcal T$ of size at most $s_{\mathcal T}(\ell_x)$ distinguishes $\tcfP(g)$ from $\tcfP(g')$ with advantage at most $2^{-S}$.
\end{lemma}

\begin{proof}
The padded circuits $[g]_{\ell_y}$ and $[g']_{\ell_y}$ map $\{0,1\}\times\{0,1\}^{\ell_x}$ to $\{0,1\}^{\ell_y}$, have total size at most $s_{\mathrm{mid}}+\ell_x+2\ell_y+1\le S$, and have $\tcfP(g)$ and $\tcfP(g')$ as their wrapped programs. Their last output bit is always $0$, and they have the same preimage sets as $g$ and $g'$, since appending zeros is injective. As $S\ge\poly(s_{\mathrm{mid}}+\ell_y)$, clause~(R) of Hypothesis~\ref{hyp:N128}, with the primitives above, gives the bound. The note proves the corresponding statement, with its own primitives and an obfuscator of polynomial cost, for tests of polynomial size~\cite[Lemma~8.1, with Lemma~7.2]{Note128}. Its argument joins $g$ and $g'$ by circuits of size $\poly(S)$ in which consecutive circuits compute the same function or differ by a transposition of two outputs, or of two inputs with the same $\beta$. Each transposition is a product of neighbor swaps, and each swap is made by the two keys $K^{\tau,0}$ and $K^{\tau,1}$ of a permutation and by the obfuscator on circuits that compute the same function. In clause~(R) that obfuscator is $\tcfObf$, which is correct on every tape.
\end{proof}

\begin{lemma}[Nearly equal output distributions]\label{lem:tcf-close}\leanref{lem:tcf-close}
Let $s_{\mathcal T}$ be a quasi-polynomial function, and let $u$ be an integer function of $\ell_x$ with $\ell_\zeta\le u\le\ell_w/2$. Let $f_0,f_1$ be circuits on $\{0,1\}\times\{0,1\}^{\ell_w}$ of size at most $s_{\mathrm{mid}}$, with the same number $\ell_f\le\ell_y-\ell_\zeta-1$ of output bits. Suppose that, for uniform $w\in\{0,1\}^{\ell_w}$, the difference $|\Pr[f_0(\beta,w)=y]-\Pr[f_1(\beta,w)=y]|$ is at most $2^{-2u}$ for every pair $(\beta,y)$, and nonzero for at most $N_{\mathrm d}$ pairs. Then for all large $n$ every test in $\mathcal T$ of size at most $s_{\mathcal T}(\ell_x)$ distinguishes $\tcfP(\hat f_0)$ from $\tcfP(\hat f_1)$ with advantage $O(\delta(\ell_\zeta)+2^{\ell_\zeta}N_{\mathrm d}\,\delta(u))$. The constant in $O$ is absolute, and the threshold for $n$ depends on $s_{\mathcal T}$ and on the function $u$, but not on $f_0$ or $f_1$.
\end{lemma}

\begin{proof}
This is clause~(C) of Hypothesis~\ref{hyp:N128}, with the primitives above, $\epsilon=c/2$, rows of $\ell_z=\ell_\zeta$ bits, $a=u$ and $M=N_{\mathrm d}$. Its conditions hold for large $n$: $\ell_x^{c/2}\le\ell_\zeta<\ell_x$, $\ell_x^{c/2}\le\ell_\zeta\le u\le\ell_w/2$, $\ell_f\le\ell_y-\ell_\zeta$, and $S\ge\poly(s_{\mathrm{mid}}+\ell_y)$. The note proves the corresponding statement, with its own primitives and an obfuscator of polynomial cost, for tests of polynomial size~\cite[Theorem~8.3]{Note128}; we recall what its argument compares. It makes two rows blank with a generator at parameter $\ell_\zeta$~\cite[Lemma~7.3]{Note128}. It moves the rows of $\hat f_0$ one at a time into a blank row, sorted by a threshold. Each count that differs is corrected in the other blank row, by adding a pseudorandom number of preimages that hides the difference~\cite[Lemma~8.2]{Note128}, which uses a pseudorandom function at parameter $u$ (compare~\cite[Lemma~43]{SZ25}, which changes a function on a fixed sparse interval). Each step uses transpositions of two inputs within one branch, puncturing at one point, and the obfuscator on circuits that compute the same function (in clause~(C), $\tcfObf$); no output is renamed.
\end{proof}

\paragraph{The test on circuits.} Fix a constant $a\ge1$ and a test $A\in\mathcal T$ on public keys, of size at most $2^{(\log n)^a}$, and put
\[
 \gamma=\Pr[A(\tcfP(\tcfDisj))=1]-\Pr[A(\tcfP(\tcfSame))=1],
\]
the difference of its acceptance probabilities on public keys of modes~$1$ and~$0$. For $\omega,w\in\{0,1\}^{\ell_w}$ let $\langle\omega,w\rangle$ be their inner product modulo~$2$. For a circuit $\Lambda\colon\{0,1\}\times\{0,1\}^{\ell_w}\to\{0,1\}^{5\ell_x}$ of size at most $s_{\mathrm{mid}}$ put
\[
 \Lambda_\omega(\beta,w)=\Lambda(\beta\oplus\langle\omega,w\rangle,w),\qquad P_\omega=\Lambda_\omega,\qquad Q_\omega(\beta,w)=\Lambda_\omega(0,w),
\]
and
\[
 \Phi(\Lambda)=\tcfE_\omega\Bigl[\Pr\bigl[A(\tcfP(\hat P_\omega))=1\bigr]-\Pr\bigl[A(\tcfP(\hat Q_\omega))=1\bigr]\Bigr],
\]
for uniform $\omega$, with the two wrapped programs drawn independently. The comparison uses $\Lambda$ for which both masked circuits have at most $s_{\mathrm{mid}}$ gates for every $\omega$. This holds for all the trials below by the choice of $s_{\mathrm{mid}}$, which includes their masks. Prefixing the row uses only wires, and $\ell_\zeta+5\ell_x\le\ell_y-1$, so the hats satisfy the size and output bounds of Lemma~\ref{lem:tcf-rename}. The mask $\omega$ splits the domain of $\Lambda$ into two random halves. If $\Lambda$ is injective, $\hat P_\omega$ is injective, like $\tcfDisj$, and $\hat Q_\omega$ has the preimage sets of $\tcfSame$. If $\Lambda$ has few values, the two halves have nearly the same output distribution, by the following lemma of~\cite[Lemma~9.2]{Note128}.

\begin{lemma}[Random halves]\label{lem:tcf-mask}\leanref{lem:tcf-mask}
Let $\Lambda$ be a map on $\{0,1\}\times\{0,1\}^{\ell}$, and let $u\ge0$ be an integer. With probability at least $1-2^{1-\ell+4u}$ over a uniform $\omega\in\{0,1\}^\ell$, every $y$ satisfies
\[
 \bigl|\Pr_w[\Lambda_\omega(0,w)=y]-\Pr_w[\Lambda_\omega(1,w)=y]\bigr|\le2^{-2u},
\]
where $w\in\{0,1\}^\ell$ is uniform and $\Lambda_\omega(\beta,w)=\Lambda(\beta\oplus\langle\omega,w\rangle,w)$.
\end{lemma}

\begin{proof}
An input $(\beta,w)$ with $\Lambda(\beta,w)=y$ contributes to the first probability when $\beta=\langle\omega,w\rangle$ and to the second when $\beta\ne\langle\omega,w\rangle$. So the difference is $2^{-\ell}X_y$ with
\[
 X_y=\sum_{(\beta,w)\in\Lambda^{-1}(y)}(-1)^{\beta+\langle\omega,w\rangle}.
\]
In $\tcfE_\omega[X_y^2]$, the product of the terms of two inputs with different $w$ has expectation $0$. Two distinct inputs with the same $w$ have different $\beta$, and their product is $-1$. So $\tcfE[X_y^2]\le|\Lambda^{-1}(y)|$, and $\tcfE\sum_yX_y^2\le2^{\ell+1}$. By Markov's inequality, $\sum_yX_y^2>2^{2(\ell-2u)}$ with probability at most $2^{1-\ell+4u}$. Otherwise every $|X_y|$ is at most $2^{\ell-2u}$.
\end{proof}

\begin{lemma}[The test on circuits]\label{lem:tcf-meter}\leanref{lem:tcf-meter}
For all large $n$, the following hold for circuits $\Lambda,\Lambda'\colon\{0,1\}\times\{0,1\}^{\ell_w}\to\{0,1\}^{5\ell_x}$ of size at most $s_{\mathrm{mid}}$ whose masked circuits $P_\omega,Q_\omega$ and $P'_\omega,Q'_\omega$ also have size at most $s_{\mathrm{mid}}$ for every $\omega$.
\begin{enumerate}[label=(\alph*)]
\item If $\Lambda$ and $\Lambda'$ have the same preimage sets, then $|\Phi(\Lambda)-\Phi(\Lambda')|\le2^{1-S}$.
\item If $\Lambda$ is injective, then $|\Phi(\Lambda)-\gamma|\le2^{1-S}$.
\item If $\Lambda$ takes at most $2^{\ell_\zeta}$ values, then $|\Phi(\Lambda)|\le2^{-\ell_x^{c^2/3}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For each $\omega$, $\hat P_\omega$ and $\hat P'_\omega$ arise from $\Lambda$ and $\Lambda'$ by the same bijection $(\beta,w)\mapsto(\beta\oplus\langle\omega,w\rangle,w)$ of the inputs and the same prefixing of the row, so they have the same preimage sets. The same holds for $\hat Q_\omega$ and $\hat Q'_\omega$. Since $A$ has size at most $2^{(\log n)^a}\le s_{\mathcal T}(\ell_x)$ for $s_{\mathcal T}(\ell)=2^{(\log\ell)^a}$, Lemma~\ref{lem:tcf-rename} with this function bounds each of the two differences by $2^{-S}$. Averaging over $\omega$ gives~(a).

(b) If $\Lambda$ is injective, so are $\Lambda_\omega$ and $\hat P_\omega$, like $\tcfDisj$. The circuit $\hat Q_\omega(\beta,\zeta,w)=\zeta\Vert\Lambda_\omega(0,w)$ does not depend on $\beta$ and is injective in $(\zeta,w)$, so its preimage sets are the pairs $\{(0,x),(1,x)\}$, like those of $\tcfSame$. By Lemma~\ref{lem:tcf-rename}, with the same $s_{\mathcal T}$, $A$ tells $\tcfP(\hat P_\omega)$ from $\tcfP(\tcfDisj)$, and $\tcfP(\hat Q_\omega)$ from $\tcfP(\tcfSame)$, with advantage at most $2^{-S}$ each. So $\Phi(\Lambda)=\gamma\pm2^{1-S}$.

(c) Put $u=\lfloor\ell_w/8\rfloor$. By Lemma~\ref{lem:tcf-mask} with $\ell=\ell_w$, with probability at least $1-2^{1-\ell_w+4u}\ge1-2^{1-\ell_w/2}$ over $\omega$, every $y$ has $|\Pr_w[\Lambda_\omega(0,w)=y]-\Pr_w[\Lambda_\omega(1,w)=y]|\le2^{-2u}$. For such $\omega$ we compare $f_0=P_\omega$ and $f_1=Q_\omega$ by Lemma~\ref{lem:tcf-close}, with the same $s_{\mathcal T}$ and the function $u=\lfloor\ell_w/8\rfloor$ of $\ell_x$. On branch $0$ they are equal. On branch $1$, $f_0(1,w)=\Lambda_\omega(1,w)$ and $f_1(1,w)=\Lambda_\omega(0,w)$, so the difference of the probabilities of each $y$ is at most $2^{-2u}$, and it is nonzero only at the at most $2^{\ell_\zeta}$ values of $\Lambda$. For large $n$, $\ell_\zeta\le u\le\ell_w/2$. With $N_{\mathrm d}=2^{\ell_\zeta}$ the lemma bounds the difference for this $\omega$ by $O(\delta(\ell_\zeta)+2^{2\ell_\zeta}\delta(u))$. For the other $\omega$ the difference is at most $1$. Since $\ell_w\ge\ell_x/2$, $\ell_\zeta^c\ge\ell_x^{c^2/2}$ and $u^c\ge(\ell_x/17)^c$, which is much larger than $2\ell_\zeta\le3\ell_x^{c/2}$, the total is at most $2^{-\ell_x^{c^2/3}}$ for large $n$.
\end{proof}

\paragraph{Trials on pseudorandom coins.} The test $\Phi$ reads circuits. We apply it to a trial by evaluating the trial on pseudorandom coins, with $\ell_x^4$ attempts, so that a trial that succeeds with constant probability almost never fails. For a trial $X$ of size at most $6s_{\mathrm{tr}}$, let $X^*$ evaluate $X$ on $\ell_x^4$ independent coin strings and return the first success, or $1^{5\ell_x}$ if all fail. It reads $\ell_{\mathrm{try}}=6\ell_x^4s_{\mathrm{tr}}$ coin bits: each attempt uses a block of $6s_{\mathrm{tr}}$ bits, of which $X$ reads a prefix. The law of the output of $X^*$ depends only on $\mathcal L(X)$. Let $\PRF$ be the function of Lemma~\ref{lem:tcf-prf} with seed length $k'$, input length $k'$ and output length $\ell_{\mathrm{try}}$, and write $\PRF(K,a)$ for its value at the padded input $(a,0^{k'-\ell_w-1})$, for $a\in\{0,1\}\times\{0,1\}^{\ell_w}$. For a key $K\in\{0,1\}^{k'}$ put
\[
 \Lambda_{X,K}(a)=X^*\bigl(\PRF(K,a)\bigr),\qquad V(X)=\tcfE_K\,\Phi(\Lambda_{X,K}),
\]
with $K$ uniform. The \emph{score} of $X$ is the difference $a_1-a_2\in\{-1,0,1\}$ of the outputs of $A$ in the two experiments that define $\Phi(\Lambda_{X,K})$, for uniform $K$ and $\omega$; its expectation is $V(X)$. Both executions of $A$ see wrapped programs of small circuits; the trial enters only through $\Lambda_{X,K}$.

\begin{proposition}[The test for the two modes]\label{prop:tcf-test}\leanref{prop:tcf-test}
Let $a\ge1$ be a constant and $A\in\mathcal T$ a test of size at most $2^{(\log n)^a}$, with $\gamma$ as above. For all large $n$, where the threshold depends on $a$ and on the fixed polynomials but not on $A$ or on the trials, the statistic $V$ has the following properties.
\begin{enumerate}[label=(\roman*)]
\item \emph{Sampling.} For a trial $X$ of size at most $s_{\mathrm{tr}}$, the score of $X$ is the difference of the outputs of two executions of $A$ on two strings that a classical randomized circuit of size at most $2^{(\log n)^{4B}}$ computes from the description of $X$. The advice of $A$ does not depend on $X$.
\item \emph{Small changes of law.} Let $X,X'$ be trials of size at most $4s_{\mathrm{tr}}$, and let $\varpi$ be a permutation of the successes, computed by a circuit with at most $s_{\mathrm{tr}}$ gates and extended by $\varpi(\bot)=\bot$. If $\SD(\varpi(\mathcal L(X)),\mathcal L(X'))\le2^{-\ell_x^2}$, then $|V(X)-V(X')|\le2^{2\ell_x-\ell_x^2}$.
\item \emph{A small extra mixture.} Fix $\epsilon_u>0$, and let $u$ be an integer with $n^{\epsilon_u}\le u\le\ell_x$. Let $Y,Z$ be circuits with uniform coins and $5\ell_x$ output bits, and let $\theta\le2^{-2u}$ be a multiple of $2^{-\ell_x^2}$. Let $X$ execute $Z$ on a part of its coins of probability $1/2$ and fail on the other coins, and let $X'$ be $X$ except that it executes $Y$ on a part of probability $\theta$ of the coins on which $X$ fails. If $X$ and $X'$ have size at most $s_{\mathrm{tr}}$, then $|V(X)-V(X')|\le2^{-u^{c/2}}$. Here the threshold for $n$ depends also on $\epsilon_u$.
\item \emph{Endpoints.} For an integer $i\le5\ell_x-1$, let the trial $B_i$ succeed with probability $1/8$ and then output $0\Vert U_i\Vert0^{5\ell_x-1-i}$. For every integer $r\ge0$ with $r+1<\ell_\zeta$,
\[
 |V(B_r)|\le2^{-\ell_x^{c^2/3}},\qquad|V(B_{r+3\ell_x})-\gamma|\le2^{-\ell_x/2}.
\]
\end{enumerate}
So the circuit of~(i), followed by the two executions of $A$, is a test for trials of size $s_{\mathrm{tr}}$ in $\mathcal T$ as in Definition~\ref{def:tcf-test}, with reading $V$ and target gap $\gamma$, and hence also a test for trials of size $s$ for every polynomial $s\le s_{\mathrm{tr}}$.
\end{proposition}

\begin{proof}
For~(i), the circuit draws $K$ and $\omega$, writes the circuits $\hat P_\omega$ and $\hat Q_\omega$ for $\Lambda_{X,K}$, of size $s_{\mathrm{mid}}$, and draws two independent wrapped programs. By Lemma~\ref{lem:tcf-perfect}(b), since $k$ is polynomial in $n$, this takes $2^{O((\log n)^{4B-1})}\le2^{(\log n)^{4B}}$ gates for large $n$. The score is the difference of the outputs of $A$ on the two programs. Parts (ii), (iii) and~(iv) are Lemmas~\ref{lem:tcf-retry}, \ref{lem:tcf-mixture} and~\ref{lem:tcf-test-ends}. For Definition~\ref{def:tcf-test}, the procedure has size at most $c_{\mathcal T}2^{(\log n)^{4B}}+2\cdot2^{(\log n)^a}\le2^{(\log n)^{c_V}}$ with $c_V=\max\{4B,a\}+1$, and its advice, that of $A$, does not depend on the trial. Property~(ii) holds with $c_2=1/2$, property~(iii) with $c_3=c/2$ for every $a_3=\epsilon_u$, and property~(iv) with $c_4=Cc^2/3$, since $2^{-\ell_x/2}\le2^{-\ell_x^{c^2/3}}=2^{-n^{Cc^2/3}}$ and every $r\le2n$ satisfies $r+1<\ell_\zeta$ for large $n$, as $\ell_\zeta\ge n^{Cc/2}$ with $Cc/2>1$. A trial of size $s\le s_{\mathrm{tr}}$, and a permutation computed by a circuit of size at most $s$, are covered by~(ii) and~(iii).
\end{proof}

The proofs of the three lemmas use the following reductions. Changing a circuit inside $\Phi$ changes $\Phi$ by at most twice the advantage of a test that receives the challenge, computes the two wrapped programs and applies $A$ to one of them; with the other random choices fixed to their best values (Section~\ref{sec:conventions}), this is a classical circuit in front of $A$. Its size is at most $2^{(\log n)^a}+c_{\mathcal T}2^{(\log n)^{4B}}$, below $2^{u^{1/6}}$ for every $u\ge n^{\epsilon}$ with $\epsilon>0$ fixed and $n$ large. A change of a circuit that leaves its function unchanged costs at most $2^{1-S}$, by Lemma~\ref{lem:tcf-meter}(a).

\begin{lemma}[Small changes of law]\label{lem:tcf-retry}\leanref{lem:tcf-retry}
Property~(ii) of Proposition~\ref{prop:tcf-test} holds.
\end{lemma}

\begin{proof}
Let $X_\varpi$ be the trial that evaluates $X$ and outputs $\varpi(y)$ if $X$ outputs a success $y$, and $1^{5\ell_x}$ otherwise. It has size at most $6s_{\mathrm{tr}}$ and law $\varpi(\mathcal L(X))$. Since $\varpi$ maps successes to successes, the first success of $X_\varpi$ on given coins is $\varpi$ applied to the first success of $X$. So $\Lambda_{X_\varpi,K}=\varpi\circ\Lambda_{X,K}$, with $\varpi(1^{5\ell_x})=1^{5\ell_x}$, which has the same preimage sets as $\Lambda_{X,K}$, and $|V(X_\varpi)-V(X)|\le2^{1-S}$ by Lemma~\ref{lem:tcf-meter}(a). We may therefore replace $X$ by $X_\varpi$ and assume $\SD(\mathcal L(X),\mathcal L(X'))=\varepsilon\le2^{-\ell_x^2}$. Then $\SD(X^*,X'^*)\le\ell_x^4\varepsilon$, since the output of $X^*$ is the same function of $\ell_x^4$ independent samples of $\mathcal L(X)$.

Order the inputs $a$ of $\Lambda$ as the integers $0,\dots,2^{\ell_w+1}-1$. For independent uniform keys $K,K'$ and $0\le\vartheta\le2^{\ell_w+1}$, let $\Lambda^\vartheta$ compute $\Lambda_{X',K'}(a)$ if $a<\vartheta$ and $\Lambda_{X,K}(a)$ otherwise, and put $W(\vartheta)=\tcfE_{K,K'}\Phi(\Lambda^\vartheta)$. By Lemma~\ref{lem:tcf-meter}(a), $W(0)$ is within $2^{1-S}$ of $V(X)$, and $W(2^{\ell_w+1})$ within $2^{1-S}$ of $V(X')$. To pass from $\vartheta$ to $\vartheta+1$, let $a=\vartheta$ be the active input; each puncture below is at the one-point set $\{a\}$.
\begin{enumerate}
\item Puncture $K$ and $K'$ at $a$, and hardwire $X^*(\PRF(K,a))$ as the value at $a$. The function does not change; cost at most $2^{1-S}$.
\item Replace $\PRF(K,a)$ by a uniform string, so that the value at $a$ is a fresh sample of $X^*$. By Lemma~\ref{lem:tcf-prf}(c) with $s=1$, the cost is at most $2\cdot2^{-2k'^{1/6}}\le2\delta(k')$.
\item Replace this sample by a fresh sample of $X'^*$. Since $\Phi$ is an average of differences of probabilities, the cost is at most $2\SD(X^*,X'^*)\le2\ell_x^4\varepsilon$.
\item Replace it by $X'^*(\PRF(K',a))$, with $K'$ still punctured at $a$; cost at most $2\delta(k')$, as in step~2. This reverse comparison is the first part of restoring the key $K'$.
\item Restore both keys and drop the hardwired value. The circuit computes the function of $\Lambda^{\vartheta+1}$; cost at most $2^{1-S}$.
\end{enumerate}
So $|W(\vartheta)-W(\vartheta+1)|\le2^{2-S}+4\delta(k')+2\ell_x^4\varepsilon$. Summing over at most $2^{\ell_w+1}\le2^{\ell_x}$ steps,
\[
 |V(X)-V(X')|\le3\cdot2^{1-S}+2^{\ell_x}\bigl(2^{2-S}+4\delta(k')+2\ell_x^4\varepsilon\bigr)\le2^{2\ell_x-\ell_x^2}
\]
for large $n$, since $S\ge\ell_x^2$, $\delta(k')\le2^{-\ell_x^2}$ and $\varepsilon\le2^{-\ell_x^2}$. The tests in steps 2 and~4 have size below $2^{k'^{1/6}}$, as noted before the lemma, since $k'\ge\ell_x$.
\end{proof}

The bound of property~(ii) is useful only for exponentially small changes of law. Property~(iii) allows a change of law of size $\theta$, which can be much larger than $2^{-\ell_x}$, provided it comes from calling a second trial with small probability. We use the argument of~\cite[Lemma~9.5]{Note128}: hide $\theta$ under a much larger random probability.

\begin{lemma}[A small extra mixture]\label{lem:tcf-mixture}\leanref{lem:tcf-mixture}
Property~(iii) of Proposition~\ref{prop:tcf-test} holds.
\end{lemma}

\begin{proof}
Write $\varepsilon_2=2^{2\ell_x-\ell_x^2}$ for the bound of property~(ii). For a multiple $q\le1/2$ of $2^{-\ell_x^2}$, let $M_q$ read a number $R\in[0,1)$ with $\ell_x^2$ bits from its coins, call $Z$ if $R<1/2$, call $Y$ if $1/2\le R<1/2+q$, and fail otherwise. Since $Z$ and $Y$ are parts of $X$ and $X'$, each has at most $s_{\mathrm{tr}}$ gates and inputs, so $M_q$ has size at most $3s_{\mathrm{tr}}$. The trials $X$ and $X'$ have the laws of $M_0$ and $M_\theta$, so by property~(ii), with $\varpi$ the identity, $V(X)=V(M_0)\pm\varepsilon_2$ and $V(X')=V(M_\theta)\pm\varepsilon_2$. For real $q\in[0,1/2]$ put $f(q)=V(M_{\lfloor q\rfloor})$, where $\lfloor q\rfloor$ rounds down to a multiple of $2^{-\ell_x^2}$.

Let $\vartheta\in\{0,\theta\}$. For $\xi\in\{0,1\}^{2u}$ and a multiple $t\in[0,1)$ of $2^{-\ell_x^2}$, let $M_{\vartheta,\xi,t}$ be $M_\vartheta$ changed on the event $3/4\le R<1$. This event has probability $1/4$ of all coins, and $M_\vartheta$ fails on it since $\vartheta\le1/4$. There $M_{\vartheta,\xi,t}$ draws a uniform $\chi\in\{0,1\}^u$ and, if $G_u(\chi)=\xi$, calls $Y$ with probability $t$, using $\ell_x^2$ further coins; otherwise it fails. Its size is at most $4s_{\mathrm{tr}}$, since $s_{\mathrm{tr}}\ge\ell_x^{e_G+3}$. With $p_\xi=\Pr_\chi[G_u(\chi)=\xi]$, it calls $Z$ with probability $1/2$ and $Y$ with probability exactly $\vartheta+tp_\xi/4$.

(1) For uniform $\xi$, $p_\xi=0$ except with probability $2^{u-2u}$, and then $M_{\vartheta,\xi,t}$ has the law of $M_\vartheta$. By property~(ii), $\tcfE_{\xi,t}V(M_{\vartheta,\xi,t})=V(M_\vartheta)\pm(\varepsilon_2+2^{1-u})$.

(2) Replace $\xi$ by $G_u(\chi')$ for uniform $\chi'$. A reduction builds $M_{\vartheta,\xi,t}$ from $\xi$ and computes the score; as noted before Lemma~\ref{lem:tcf-retry}, its size is below $2^{u^{1/6}}$. Since $u\ge n^{\epsilon_u}$, Lemma~\ref{lem:tcf-prg} bounds the change by $2\cdot2^{-u^{1/5}}\le2\delta(u)$.

(3) Now $p_\xi\ge2^{-u}$. The law of $M_{\vartheta,\xi,t}$ is within $2^{-\ell_x^2}$ of that of $M_{\lfloor\vartheta+tp_\xi/4\rfloor}$, so $V(M_{\vartheta,\xi,t})=f(\vartheta+tp_\xi/4)\pm\varepsilon_2$ by property~(ii). Let $t'$ be uniform in $[0,1)$ and $t=\lfloor t'\rfloor$, which is uniform on the multiples of $2^{-\ell_x^2}$. Then $\vartheta+tp_\xi/4\le\vartheta+t'p_\xi/4<\vartheta+tp_\xi/4+2^{-\ell_x^2}$. So the two rounded values are equal or adjacent, the corresponding trials $M$ have laws within $2^{-\ell_x^2}$, and $f$ changes by at most $\varepsilon_2$.

Together, with $\xi=G_u(\chi')$,
\[
 V(M_\vartheta)=\tcfE_{\chi',t'}f(\vartheta+t'p_\xi/4)\pm(3\varepsilon_2+2^{1-u}+2\delta(u)).
\]
For fixed $\xi$, $t'p_\xi/4$ is uniform on $[0,p_\xi/4)$, and shifting it by $\theta\le2^{-2u}$ moves it by at most $4\theta/p_\xi\le4\cdot2^{-u}$ in statistical distance. Rounding cannot increase this distance, and $|f|\le1$, so the expectations for $\vartheta=0$ and $\vartheta=\theta$ differ by at most $8\cdot2^{-u}$. Hence
\[
 |V(X)-V(X')|\le2\varepsilon_2+2(3\varepsilon_2+2^{1-u}+2\delta(u))+8\cdot2^{-u}=8\varepsilon_2+12\cdot2^{-u}+4\delta(u).
\]
Since $u\le\ell_x$, $\varepsilon_2\le2^{-u}$, and for $u\ge n^{\epsilon_u}$ and large $n$ the total is at most $2^{-u^{c/2}}$.
\end{proof}

At the endpoints we need two numerical facts about the whole table of $\Lambda_{X,K}$: that it has few values, and that it is injective with high probability. The first holds for every key. For the second we replace the pseudorandom function by independent values, which is allowed because injectivity is decided from the table by a classical circuit; only this event is tested on whole tables, and the obfuscator always receives a small circuit.

\begin{lemma}[Endpoints]\label{lem:tcf-test-ends}\leanref{lem:tcf-test-ends}
Property~(iv) of Proposition~\ref{prop:tcf-test} holds.
\end{lemma}

\begin{proof}
\emph{Low endpoint.} The circuit $\Lambda_{B_r,K}$ takes only the value $1^{5\ell_x}$ and values $0\Vert y\Vert0^{5\ell_x-1-r}$ with $y\in\{0,1\}^r$, so at most $2^r+1\le2^{\ell_\zeta}$ values, since $r+1<\ell_\zeta$. By Lemma~\ref{lem:tcf-meter}(c), $|\Phi(\Lambda_{B_r,K})|\le2^{-\ell_x^{c^2/3}}$ for every $K$, and so $|V(B_r)|\le2^{-\ell_x^{c^2/3}}$.

\emph{High endpoint.} Let $i=r+3\ell_x\le5\ell_x-1$, and let $E$ be the event, over $K$, that $\Lambda_{B_i,K}$ is injective. On $E$, Lemma~\ref{lem:tcf-meter}(b) gives $|\Phi(\Lambda_{B_i,K})-\gamma|\le2^{1-S}$; off $E$ the difference is at most $2$. So $|V(B_i)-\gamma|\le2^{1-S}+2\Pr[\neg E]$.

Suppose first that the values $\PRF(K,a)$, for the $2^{\ell_w+1}$ inputs $a$, are replaced by independent uniform strings. Then the values $\Lambda(a)$ are independent samples of $B_i^*$. Each is $1^{5\ell_x}$ with probability $(7/8)^{\ell_x^4}$, and given success it is uniform on $2^i$ labels, so two given inputs share a successful value with probability at most $2^{-i}$. With $\ell_w+1\le\ell_x$, the probability of $\neg E$ is then at most
\[
 2^{\ell_x}(7/8)^{\ell_x^4}+2^{2\ell_x}2^{-i}\le2^{\ell_x}(7/8)^{\ell_x^4}+2^{-\ell_x}.
\]
The event $E$ is decided from the list of all values $\PRF(K,a)$ by a classical circuit with $2^{O(\ell_x)}$ gates, which evaluates $B_i^*$ on each value and compares all pairs. Put in front of the test that outputs its input bit, it gives a test in $\mathcal T$ of size $2^{O(\ell_x)}\le2^{k'^{1/6}}$. Lemma~\ref{lem:tcf-prf}(b), applied to the list of all $s=2^{\ell_w+1}$ padded inputs, a non-empty set with $s\le2^{\ell_x}\le2^{k'^{1/6}}$, shows that the real function changes $\Pr[\neg E]$ by at most $2^{\ell_x-2k'^{1/6}}\le2^{-\ell_x^2}$. Hence
\[
 |V(B_i)-\gamma|\le2^{1-S}+2\bigl(2^{\ell_x}(7/8)^{\ell_x^4}+2^{-\ell_x}+2^{-\ell_x^2}\bigr)\le2^{-\ell_x/2}
\]
for large $n$.
\end{proof}

\subsection{From a small parity bias to mode hiding}\label{sec:tcf-route}

Mode hiding is proved in two stages. Section~\ref{sec:tcf-tests} turns a distinguisher for the two modes into a test that reads samplers, called trials, with the properties of Definition~\ref{def:tcf-test} below. By property~(iv), the advantage of the distinguisher is close to the difference between the readings of two trials $B_{r+3\ell_x}$ and $B_r$, whose outputs differ in $3\ell_x$ uniform bits. This subsection and the next five show that changing one uniform output bit of a trial into a fixed bit changes its reading by at most $2^{-n^{\Omega(1)}}$.

The lemmas fit together as follows. One bit is changed by a sequence of fewer than $2^{8\chi}$ steps, each of which moves one unit of probability mass between two slots of equal level (Lemma~\ref{lem:tcf-path}); here $\chi=\Theta(\sqrt n/\log n)$ is fixed in~\eqref{eq:tcf-t}. Each step is one comparison of LPN samples with uniform ones (Lemma~\ref{lem:tcf-split}): the selector (Lemma~\ref{lem:tcf-selector}) turns the samples into a parity whose bias is small but bounded below, and random additions (Lemma~\ref{lem:tcf-smooth}) keep the statistical errors of the comparison below its cost. Property~(iii) of the test makes the few remaining changes of law, which are small in probability but not in statistical distance (Lemma~\ref{lem:tcf-ends}). Proposition~\ref{prop:tcf-route} puts the pieces together.

This argument uses the LPN bound at a large sample exponent, $b-1>40000/\alpha$. Theorem~\ref{thm:tcf-modes} reuses Lemma~\ref{lem:tcf-smooth} and the arguments of Lemmas~\ref{lem:tcf-selector} and~\ref{lem:tcf-split}, with many steps in one comparison, to reach the sample exponent of Assumption~\ref{ass:q-lpn}.

\paragraph{Setup.} In Sections~\ref{sec:tcf-route} to~\ref{sec:tcf-finish}, $\mathcal T$ is either the class of classical circuits or the class of quantum tests with classical advice (Section~\ref{sec:q-model}). As in Assumption~\ref{ass:q-lpn}, $n=2^{2z}$ for an integer $z$, $p=n^{-1/2}$, $H=\sqrt n/\log n$ and $m=n^b$ for a fixed integer $b\ge2$, and ``for all large $n$'' refers to such $n$. The LPN samples are pairs $(\mathbf A,\mathbf y)$ with $\mathbf A\in\F^{m\times n}$ uniform, and either $\mathbf y=\mathbf A\mathbf s+\mathbf e$ with $\mathbf s\in\F^n$ uniform and $\mathbf e\leftarrow\Ber_p^m$ (the \emph{noisy law}), or $\mathbf y\in\F^m$ uniform (the \emph{uniform law}), as in Definition~\ref{def:lpn}. We write $\ell_x=n^C$ for the branch input length, where $B\ge6$, $c=1/(4B)$ and the integer $C>2/c$ are the constants of Section~\ref{sec:tcf-primitives}; in particular $C>48$.

\paragraph{Trials.} For a polynomial $s$, a \emph{trial of size $s$} is a classical circuit with at most $s(n)$ gates and at most $s(n)$ inputs, whose inputs are uniform coins and whose output has $5\ell_x$ bits. An output with first bit $0$ is a \emph{success}. We identify all outputs with first bit $1$ with one symbol $\bot$, \emph{failure}. The \emph{law} $\mathcal L(X)$ of a trial $X$ is the distribution of its output on the set of success strings together with $\bot$. A trial \emph{executes} a circuit on a part of its coins of dyadic probability $\theta$ if it tests whether a prefix of its coins, read as an integer, lies in a fixed interval of relative length $\theta$, and if so outputs what the circuit outputs on further coins.

\begin{definition}[Tests for trials]\label{def:tcf-test}\leanref{def:tcf-test}
Let $s$ be a polynomial. A \emph{test for trials of size $s$ in $\mathcal T$} is a family $\mathcal V=(\mathcal V_n)$ of procedures of the kind that $\mathcal T$ consists of, each with two classical output bits, together with a \emph{target gap} $\gamma(n)\in[-1,1]$. On the description of a trial $X$ of size $s$, $\mathcal V_n$ outputs a \emph{score} in $\{-1,0,1\}$; the \emph{reading} $V(X)$ is its expected score. The following hold for all large $n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Sampling.} For a constant $c_V$, $\mathcal V_n$ has size at most $2^{(\log n)^{c_V}}$. Its advice is classical and does not depend on the trial.
\item \emph{Small changes in law.} For a constant $c_2>0$ the following holds. Let $X$ and $X'$ be trials of size $s$, and let $\varpi$ be a permutation of the success strings computed by a circuit of size at most $s(n)$, extended by $\varpi(\bot)=\bot$; it may depend on $X$ and $X'$. If $\SD(\varpi(\mathcal L(X)),\mathcal L(X'))\le2^{-\ell_x^2}$, then $|V(X)-V(X')|\le2^{-c_2\ell_x^2}$.
\item \emph{A small extra mixture.} For every constant $a_3>0$ there is a constant $c_3>0$ such that the following holds. Let $Y$ and $Z$ be circuits with uniform coins whose outputs are success strings or $\bot$. Let $u$ be an integer with $n^{a_3}\le u\le\ell_x$, and let $\theta$ be an integer multiple of $2^{-\ell_x^2}$ with $0\le\theta\le2^{-2u}$. Let $X$ execute $Z$ on a part of its coins of probability $1/2$ and fail on the other coins, and let $X'$ be $X$ except that it executes $Y$ on a part of probability $\theta$ of the coins on which $X$ fails. If $X$ and $X'$ are trials of size $s$, then $|V(X)-V(X')|\le2^{-u^{c_3}}$.
\item \emph{Extreme trials.} For $0\le j\le5\ell_x-1$, let $B_j$ be a fixed trial of size $O(\ell_x)$ that succeeds with probability $1/8$ and then outputs $0\Vert\mathbf w\Vert0^{5\ell_x-1-j}$ with $\mathbf w\in\{0,1\}^j$ uniform. For a constant $c_4>0$ and every integer $r$ with $0\le r\le2n$,
\[
 |V(B_r)|\le2^{-n^{c_4}},\qquad |V(B_{r+3\ell_x})-\gamma(n)|\le2^{-n^{c_4}}.
\]
\end{enumerate}
\end{definition}

The reading depends on the description of a trial, not only on its law; property~(ii) with $\varpi$ the identity says that two descriptions of the same law have readings within $2^{-c_2\ell_x^2}$. Section~\ref{sec:tcf-tests} constructs, from any distinguisher for the two modes, a test whose target gap is the advantage of the distinguisher.

\paragraph{Tests built from scores.} Our reductions apply a classical circuit, then a few copies of $\mathcal V_n$, each on its own registers and fresh coins, then a classical circuit on the scores, and output one bit. Such a procedure is a test of $\mathcal T$ whose size is at most the sum of the sizes of the copies of $\mathcal V_n$ plus a constant times the size of the classical circuits. For classical circuits this is composition; a classical test may read random bits, since fixing them to the best value gives a circuit with at least the same advantage (Section~\ref{sec:conventions}). For quantum tests, the classical steps, before and after the copies of $\mathcal V_n$, are done with NOT, CNOT and Toffoli gates on fresh qubits, as in the closure under putting a classical circuit in front (Section~\ref{sec:prf}); fair coins come from Hadamard gates on fresh qubits, and the copies of $\mathcal V_n$ use copies of its classical advice. By deferred measurement, the measurement of each copy is replaced by a CNOT from each of its output qubits onto a fresh qubit, which the later classical steps use only as a control, and only the final bit is measured. As in the proof of Proposition~\ref{prop:tcf-claws}, the terms with different scores stay orthogonal, so the final bit has the same law as in the procedure that measures each copy.

\paragraph{Size bounds.} In the mode-hiding arguments a size bound for a sampler or trial bounds its number of gates and its number of coin inputs separately. Every circuit below is built from a bounded number of the following parts: exact samplers of base laws (Section~\ref{sec:tcf-smooth}), of size at most a polynomial $s_L(n)\ge n$ (Section~\ref{sec:tcf-path} takes $s_L(n)=n^2$); bijections of labels; and parts of three further kinds. These are evaluations of the pseudorandom function of Section~\ref{sec:tcf-smooth}, with a full key or with a key punctured at one point; the selector of Lemma~\ref{lem:tcf-unrank}; and arithmetic, comparisons and tests on coins, on integers of polynomially many bits, together with constants of polynomially many bits written into the circuit (keys, instances, values of the pseudorandom function). We fix a polynomial $p_*$, depending only on $b$, $C$ and $c$, that bounds the total size of the parts of the three further kinds in any one circuit below, and put
\[
 s_B=s_L+p_*,\qquad s_T=4s_B+p_*.
\]
Base samplers and bijections will have size at most $s_B(n)$, and trials size at most $s_T(n)$; each construction says why. Section~\ref{sec:tcf-tests} chooses its trial size $s_{\mathrm{tr}}$ so that $s_T\le s_{\mathrm{tr}}$ for all large $n$. We fix a test $\mathcal V$ for trials of size $s_T$ in $\mathcal T$ with properties (i)--(iv), target gap $\gamma$ and constants $c_V$, $c_2$, $c_4$, and we write $c_3$ for the constant of~(iii) at $a_3=1/4$. Take $n$ large enough for the LPN hypothesis and for properties~(i)--(iv) of the fixed family at $a_3=1/4$. The remaining thresholds depend only on these constants, $s_L$, $\alpha$, $b$, $C$ and $c$. We write
\[
 \varepsilon_2=2^{-c_2\ell_x^2}.
\]

\subsection{The selector}\label{sec:tcf-selector}

The comparison with LPN samples needs a bit whose bias is small but bounded below, next to a uniform string. We add up a random set of $t$ of the $m$ samples. Part~I selects one sample from each block (Construction~\ref{con:lpn}, where samples are columns). Here the set is uniform among all sets of $t$ columns, so that the bias of the parity depends only on the weight of the noise. Put
\begin{equation}\label{eq:tcf-t}
 t=\left\lceil\frac{64n}{(b-1)\log n}\right\rceil,\qquad \chi=\lceil6pt\rceil+3 .
\end{equation}
(The letter $h$ is reserved for another quantity; $\chi$ is the exponent of the bias.) Since $pt$ lies between $64H/(b-1)$ and $64H/(b-1)+n^{-1/2}$,
\begin{equation}\label{eq:tcf-chi}
 \frac{384H}{b-1}+3\le\chi\le\frac{384H}{b-1}+5\qquad\text{for }n\ge36 .\qquad\leanref{eq:tcf-chi}
\end{equation}
So $n^{1/3}\le\chi\le\sqrt n$, $\lfloor\chi/4\rfloor\ge n^{1/4}$, $t\le n$ and $\log(m+1)\le\chi/2$ for all large $n$. We shall assume
\begin{equation}\label{eq:tcf-alpha}
 \alpha H\ge100\chi\qquad\text{for all large }n .
\end{equation}
By~\eqref{eq:tcf-chi}, this holds when $\alpha(b-1)>38400$, in particular when $b-1>40000/\alpha$.

For $1\le t\le m$ let $\mathbf r$ be uniform among the vectors of weight $t$ in $\F^m$, independent of the samples, and put $N_t=\binom mt$ and
\[
 (\mathbf g,\zeta)=(\mathbf A^\top\mathbf r,\ \langle\mathbf y,\mathbf r\rangle)\in\F^n\times\F .
\]
For a weight $0\le w\le m$ and any $\mathbf e\in\F^m$ of weight $w$, let $\beta_w=\mathbb E_{\mathbf r}(-1)^{\langle\mathbf e,\mathbf r\rangle}$. The bit law $\Ber_{(1-\beta)/2}$ has sign mean $\beta$.

\begin{lemma}[Selector]\label{lem:tcf-selector}\leanref{lem:tcf-selector}
Parts~(a) to~(c) hold for every integer $1\le t\le m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Under the uniform law, the law of $(\mathbf g,\zeta)$ given $(\mathbf A,\mathbf y)$ has expected statistical distance at most $\frac12\sqrt{2^{n+1}/N_t}$ from $U_{n+1}$.
\item The number $\beta_w$ depends only on $w$, and $N_t\beta_w=\sum_{j=0}^{t}(-1)^j\binom wj\binom{m-w}{t-j}$. For every $\mathbf s\in\F^n$ and $\mathbf e\in\F^m$ of weight $w$, with $\mathbf y=\mathbf A\mathbf s+\mathbf e$, the law of $(\mathbf g,\zeta+\langle\mathbf s,\mathbf g\rangle)$ given $\mathbf A$ has expected statistical distance, over $\mathbf A$, at most $\frac12\sqrt{2^{n+1}/N_t}$ from $U_n\times\Ber_{(1-\beta_w)/2}$.
\item For $\mathbf e\leftarrow\Ber_p^m$, $\mathbb E_{\mathbf e}\,\beta_{\wt(\mathbf e)}=(1-2p)^t$.
\item At the values~\eqref{eq:tcf-t}, for all large $n$, $\log N_t\ge64n$, so the bounds in~(a) and~(b) are at most $2^{-30n}$; and there is a weight $0\le w\le m$ with
\begin{equation}\label{eq:tcf-weight}
 \beta_w\ge2^{-\chi},\qquad \Pr_{\mathbf e\leftarrow\Ber_p^m}[\wt(\mathbf e)=w]\ge2^{-2\chi}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{A collision bound.} Let $a\ge1$, let $\mathcal S\subseteq\F^m$ be non-empty with $N'$ elements, let $\mathbf B\in\F^{a\times m}$ be uniform and $\mathbf r$ uniform on $\mathcal S$, and let $P_{\mathbf B}$ be the law of $\mathbf B\mathbf r$ given $\mathbf B$. For distinct $\mathbf u,\mathbf v\in\mathcal S$ the vector $\mathbf u+\mathbf v$ is non-zero, so the entries of $\mathbf B(\mathbf u+\mathbf v)$ are independent uniform bits and $\Pr[\mathbf B\mathbf u=\mathbf B\mathbf v]=2^{-a}$. With $\mathbf r'$ an independent copy of $\mathbf r$, $\mathbb E_{\mathbf B}\sum_{\mathbf c}P_{\mathbf B}(\mathbf c)^2=\Pr[\mathbf B\mathbf r=\mathbf B\mathbf r']=1/N'+(1-1/N')2^{-a}$, so $\mathbb E_{\mathbf B}\sum_{\mathbf c}(P_{\mathbf B}(\mathbf c)-2^{-a})^2=(1-2^{-a})/N'$. Cauchy--Schwarz over the $2^a$ points and Jensen's inequality give
\begin{equation}\label{eq:tcf-collision}
 \mathbb E_{\mathbf B}\SD(P_{\mathbf B},U_a)\le\tfrac12\,\mathbb E_{\mathbf B}\Bigl(2^a\sum_{\mathbf c}(P_{\mathbf B}(\mathbf c)-2^{-a})^2\Bigr)^{1/2}\le\tfrac12\sqrt{2^a/N'} .\qquad\leanref{eq:tcf-collision}
\end{equation}

\emph{(a)} Under the uniform law the matrix $[\mathbf A\,|\,\mathbf y]\in\F^{m\times(n+1)}$ is uniform and $(\mathbf g,\zeta)=[\mathbf A\,|\,\mathbf y]^\top\mathbf r$. Apply~\eqref{eq:tcf-collision} with $a=n+1$.

\emph{(b)} A permutation of the $m$ coordinates that maps $\mathbf e$ to another vector of weight $w$ permutes the vectors of weight $t$ and preserves inner products, so $\beta_w$ depends only on $w$; counting the $\mathbf r$ with $j$ ones on the support of $\mathbf e$ gives the formula. Since $\langle\mathbf A\mathbf s,\mathbf r\rangle=\langle\mathbf s,\mathbf A^\top\mathbf r\rangle$, we have $\zeta+\langle\mathbf s,\mathbf g\rangle=\langle\mathbf e,\mathbf r\rangle$. Let $\mathcal S_c$ be the set of weight-$t$ vectors $\mathbf r$ with $\langle\mathbf e,\mathbf r\rangle=c$, and $N_c=|\mathcal S_c|$. The bit $\langle\mathbf e,\mathbf r\rangle$ is independent of $\mathbf A$, equal to $1$ with probability $N_1/N_t=(1-\beta_w)/2$, and given its value $c$, $\mathbf r$ is uniform on $\mathcal S_c$. Both laws in~(b) have this bit marginal, so by the joint-distance fact (Section~\ref{sec:conventions}) and~\eqref{eq:tcf-collision} with $a=n$ and $\mathbf B=\mathbf A^\top$, the expected distance is at most
\[
 \sum_{c:\,N_c>0}\frac{N_c}{N_t}\cdot\frac12\sqrt{\frac{2^n}{N_c}}=\frac{2^{n/2}}{2N_t}\bigl(\sqrt{N_0}+\sqrt{N_1}\bigr)\le\frac12\sqrt{\frac{2^{n+1}}{N_t}} ,
\]
using $\sqrt{N_0}+\sqrt{N_1}\le\sqrt{2N_t}$.

\emph{(c)} $\mathbb E_{\mathbf e}\beta_{\wt(\mathbf e)}=\mathbb E_{\mathbf r}\prod_{k:\,r_k=1}\mathbb E(-1)^{e_k}=(1-2p)^t$.

\emph{(d)} Since $\binom mt\ge(m/t)^t$ and $t\le n$, $\log N_t\ge t(b-1)\log n\ge64n$, and then $\frac12\sqrt{2^{n+1-64n}}\le2^{-30n}$. Since $-\ln(1-v)\le v/(1-v)\le2v$ for $0\le v\le1/2$, and $4/\ln2<6$, we get $(1-2p)^t\ge e^{-4pt}\ge2^{-6pt}\ge8\cdot2^{-\chi}$. Let $\mathcal E'$ be the event $\beta_{\wt(\mathbf e)}\ge2^{-\chi}$. Since $\beta\le1$ always, (c) gives $8\cdot2^{-\chi}\le\Pr[\mathcal E']+2^{-\chi}$, so $\Pr[\mathcal E']\ge7\cdot2^{-\chi}$. The event $\mathcal E'$ is a union of at most $m+1$ events $\wt(\mathbf e)=w$, so one of them has probability at least $7\cdot2^{-\chi}/(m+1)\ge2^{-2\chi}$, as $\log(m+1)\le\chi/2$.
\end{proof}

We fix such a weight $w$ for each $n$. It enters the reductions below as advice; no reduction tests the weight of the noise, and no statement assumes LPN at a fixed weight. The reductions also need the selector, and the number $1/(x\beta_w)$ below, as circuits.

\begin{lemma}[The selector in fixed time]\label{lem:tcf-unrank}\leanref{lem:tcf-unrank}
Let $1\le t\le m$. A circuit of size polynomial in $m$ maps $\lceil\log N_t\rceil+40n$ uniform coins to a vector of weight $t$ whose law is within statistical distance $2^{-40n}$ of uniform. For $w$ with $\beta_w>0$ and an integer $x$ with $x\beta_w\ge1$, a circuit of size polynomial in $m$ and $\log x$ computes from $(w,x)$ the number $\hat\varphi_x=2^{-40n}\lfloor2^{40n}/(x\beta_w)\rfloor$, and $0\le1/(x\beta_w)-\hat\varphi_x<2^{-40n}$.
\end{lemma}

\begin{proof}
Let $k_0=\lceil\log N_t\rceil+40n$ and $2^{k_0}=a'N_t+d'$ with $0\le d'<N_t$. A uniform integer in $[0,2^{k_0})$, reduced modulo $N_t$, takes each value below $d'$ with probability $(a'+1)2^{-k_0}$ and each other value with probability $a'2^{-k_0}$. Its distance from the uniform law on $[0,N_t)$ is $d'(N_t-d')/(N_t2^{k_0})\le N_t2^{-k_0}\le2^{-40n}$. Map a rank to a vector in lexicographic order: with $v$ positions left and $j$ ones left, write $0$ if the rank is below $\binom{v-1}j$, and otherwise write $1$, subtract $\binom{v-1}j$ and decrease $j$. By Pascal's rule this is a bijection from $[0,N_t)$ onto the vectors of weight $t$, so the distance stays at most $2^{-40n}$. All binomial coefficients involved are at most $2^m$, and $|N_t\beta_w|\le N_t$. So the reduction, the unranking and the integer division $\lfloor2^{40n}N_t/(x\cdot N_t\beta_w)\rfloor$ are computed by circuits of size polynomial in $m$ and $\log x$. The last claim holds because $1/(x\beta_w)\le1$.
\end{proof}

\subsection{Random additions}\label{sec:tcf-smooth}

The comparison of Section~\ref{sec:tcf-one} produces a trial whose law is close to a target law, in expected statistical distance about $2^{-30n}$. Property~(ii) absorbs only distances of about $2^{-\ell_x^2}$. Adding to every label a small pseudorandom mass, of order $\eta/J$ below, turns a statistical distance $d$ into a change of reading of at most $4Jd/\eta$: after the additions, the masses at each label agree up to $2^{-\ell_x^2}$ except with probability about $J/\eta$ times the difference at that label.

\paragraph{Parameters.} Put
\begin{equation}\label{eq:tcf-params}
 Q=2^{2\chi},\qquad R_0=2^\chi,\qquad M=2^{4\chi},\qquad r=n+4\chi,\qquad J=2^{r+1},\qquad \eta=2^{-n}.
\end{equation}
So $R_0<Q<M=Q^2$ and $r\le2n$ for all large $n$. The definitions of this subsection and Lemmas~\ref{lem:tcf-label} and~\ref{lem:tcf-smooth} hold, with the same proofs, for every integer $r$ with $0\le r\le2n$ and every power of two $\eta$ with $2^{-n}\le\eta\le1/4$ in place of these values, with $J=2^{r+1}$; Theorem~\ref{thm:tcf-modes} uses other values.

\paragraph{Base laws.} A \emph{coarse label} is a string $a\in\{0,1\}^{r+1}$, identified with an integer in $[0,J)$ by its binary expansion. A \emph{base law} is a function $P$ from coarse labels to $[0,1]$ with $\sum_aP(a)\le1/4$; the remaining probability is failure. An \emph{exact sampler of $4P$} is a circuit with uniform coins that outputs each label $a$ with probability exactly $4P(a)$ and fails otherwise. For a permutation $\tau$ of the coarse labels, $\tau P$ is the base law $a\mapsto P(\tau^{-1}a)$.

\paragraph{The pseudorandom function.} Let $F$ be the puncturable pseudorandom function of Section~\ref{sec:tcf-primitives} at the parameter $\ell_x^{\lceil2/c\rceil}$, with input length $r+1$ and output length $\ell_x^3$. We use one property of it. For every input $a$, every test of $\mathcal T$ of size at most $2^{\ell_x^2}$ distinguishes $(K_{\{a\}},F_K(a))$ from $(K_{\{a\}},U_{\ell_x^3})$ with advantage at most $\varepsilon_F\le2^{-\ell_x^2}$, where $K_{\{a\}}$ is the key punctured at the single point $a$ (Lemma~\ref{lem:trees}(c) with $s=1$, and Section~\ref{sec:tcf-primitives}). Every puncture below is at one point, so at a non-empty set. Read $F_K(a)$ as an integer $z_K(a)\in[0,2^{\ell_x^3})$ and put $U_K(a)=z_K(a)2^{-\ell_x^3}\in[0,1)$.

\paragraph{Trials with additions.} For a base law $P$ with an exact sampler of $4P$ of size at most $s_B(n)$, a key $K$ of $F$ and $0\le i\le3\ell_x$, the trial $X_i(P,K)$ does the following.
\begin{enumerate}
\item On a part of its coins of probability $1/4$, it executes the sampler of $4P$.
\item On a disjoint part of probability $\eta$, it draws a uniform label $a$ and a uniform integer $\xi\in[0,2^{\ell_x^3})$, and outputs the label $a$ if $\xi<z_K(a)$; it fails otherwise.
\item It fails on the remaining coins.
\end{enumerate}
On a label $a$ it outputs $0\Vert a\Vert\mathbf u\Vert0^{5\ell_x-r-i-2}$ with $\mathbf u\in\{0,1\}^i$ uniform; this fits since $r+3\ell_x+2\le5\ell_x$. So, for each label $a$ and suffix $\mathbf u$,
\begin{equation}\label{eq:tcf-flood}
 \Pr\bigl[X_i(P,K)\text{ outputs }0\Vert a\Vert\mathbf u\Vert0^{5\ell_x-r-i-2}\bigr]=2^{-i}\Bigl(P(a)+\frac\eta J\,U_K(a)\Bigr).
\end{equation}
The key $K$ is a constant of the circuit, and the test sees it. The sampler of $4P$ uses at most $s_B(n)$ gates and $s_B(n)$ coins. The extra gates and coins of $X_i(P,K)$ are each bounded by $p_*(n)$, so both counts are at most $s_B(n)+p_*(n)\le s_T(n)$. Let
\[
 W_i(P)=\mathbb E_K\,V(X_i(P,K))
\]
for a uniform key $K$. This number depends on the chosen sampler of $4P$, but only up to $2^{-\Omega(\ell_x^2)}$ (the last sentence of Lemma~\ref{lem:tcf-smooth}).

\begin{lemma}[Random additions]\label{lem:tcf-smooth}\leanref{lem:tcf-smooth}
Put $c_6=\min\{c_2,1\}/2$. For all large $n$ the following holds. Let $0\le i\le3\ell_x$, let $P$ and $P'$ be base laws with exact samplers of $4P$ and $4P'$ of size at most $s_B(n)$, and let $\tau$ be a permutation of the coarse labels such that $\tau$ and $\tau^{-1}$ are computed by circuits of size at most $s_B(n)$. Let $d$ be the statistical distance of $\tau P$ and $P'$, failure included: with $\Delta_a=P(\tau^{-1}a)-P'(a)$, $d=\frac12\bigl(\sum_a|\Delta_a|+|\sum_a\Delta_a|\bigr)$. Then
\[
 |W_i(P)-W_i(P')|\le\frac{4Jd}{\eta}+2^{-c_6\ell_x^2}.
\]
The factor $4J/\eta$ does not depend on $i$. In particular, two exact samplers of $4P$ of size at most $s_B(n)$ give values of $W_i(P)$ within $2^{-c_6\ell_x^2}$.
\end{lemma}

The proof relabels the first trial by $\tau$ and then moves a threshold through the labels, changing one label at a time from the first law to the second. At each label, puncturing makes the added mass a fresh uniform number, and a shift of that number couples the two masses.

\paragraph{Threshold trials.} Fix $P$, $P'$, $\tau$ and $i$ as in Lemma~\ref{lem:tcf-smooth}. For independent keys $K,K'$ and an integer $0\le\vartheta\le J$, let $C_\vartheta=C_\vartheta(K,K')$ be the trial whose mass at label $a$, before the suffix, is
\[
 A_\vartheta(a)=\begin{cases}P'(a)+\frac\eta J\,U_{K'}(a)&a<\vartheta,\\[2pt] P(\tau^{-1}a)+\frac\eta J\,U_K(\tau^{-1}a)&a\ge\vartheta.\end{cases}
\]
It executes the sampler of $4P'$ on a quarter of its coins and keeps the label only if it is below $\vartheta$; it executes the sampler of $4P$ on a second quarter, applies $\tau$, and keeps the label only if it is at least $\vartheta$; on a part $\eta$ of the coins it draws a uniform label $a$ and keeps it with probability $U_{K'}(a)$ if $a<\vartheta$ and $U_K(\tau^{-1}a)$ otherwise; it fails on all other coins, and appends the suffix as $X_i$ does. It consists of the two samplers, $\tau$, $\tau^{-1}$ and parts of the three further kinds of Section~\ref{sec:tcf-route}, so its size is at most $4s_B(n)+p_*(n)=s_T(n)$. Let $H_\vartheta=\mathbb E_{K,K'}V(C_\vartheta)$.

\begin{lemma}[One label]\label{lem:tcf-label}\leanref{lem:tcf-label}
For all large $n$, all $P$, $P'$, $\tau$ and $i$ as in Lemma~\ref{lem:tcf-smooth}, and every label $a\in[0,J)$,
\[
 |H_a-H_{a+1}|\le3\varepsilon_2+4\varepsilon_F+\frac{2J}\eta|\Delta_a|+2^{-\ell_x^3}.
\]
\end{lemma}

\begin{proof}
Write $q=\eta/J$ and $G=2^{\ell_x^3}$. The trials $C_a$ and $C_{a+1}$ differ only at label $a$: there, $C_a$ has mass $P(\tau^{-1}a)+q\,z_K(\tau^{-1}a)/G$ and $C_{a+1}$ has mass $P'(a)+q\,z_{K'}(a)/G$. Every other label $b$ uses $K$ only at $\tau^{-1}b\ne\tau^{-1}a$ and $K'$ only at $b\ne a$.

\emph{Puncturing.} Let $C^\natural_a$ use the punctured keys $K_{\{\tau^{-1}a\}}$ and $K'_{\{a\}}$, with the integer $z_K(\tau^{-1}a)$ written into it as a constant for label $a$; define $C^\natural_{a+1}$ in the same way with the constant $z_{K'}(a)$. Evaluation off the punctured point is exact (Lemma~\ref{lem:trees}(a)), so for all keys $C^\natural_a$ has the law of $C_a$, and $C^\natural_{a+1}$ that of $C_{a+1}$. Each of $C^\natural_a$ and $C^\natural_{a+1}$ differs from $C_\vartheta$ only in parts of the three further kinds (two evaluations with punctured keys, a constant of $\ell_x^3$ bits and a comparison with $a$), so its size is at most $4s_B(n)+p_*(n)=s_T(n)$; so is the size of the trials $\widetilde C_a(\xi)$ and $\widetilde C_{a+1}(\xi)$ below. By~(ii) with the identity permutation, $|H_a-\mathbb E\,V(C^\natural_a)|\le\varepsilon_2$, and likewise at $a+1$.

\emph{Fresh numbers.} Let $\widetilde C_a(\xi)$ and $\widetilde C_{a+1}(\xi)$ be these trials with the constant replaced by an integer $\xi$, and let $\xi$ be uniform on $[0,G)$ and independent of the keys. Consider the test that receives $(K_{\{\tau^{-1}a\}},\xi^*)$, with $\xi^*$ either $z_K(\tau^{-1}a)$ or uniform, draws $K'$ and punctures it at $a$, writes the description of $\widetilde C_a(\xi^*)$, applies $\mathcal V_n$ to it, and accepts with probability $(1+\text{score})/2$. It accepts with probability $(1+\mathbb E V)/2$, and it is a test of $\mathcal T$ of size at most $2^{(\log n)^{c_V}}+\poly(n)\le2^{\ell_x^2}$. So $|\mathbb E\,V(C^\natural_a)-\mathbb E\,V(\widetilde C_a(\xi))|\le2\varepsilon_F$. The same holds at $a+1$, with the challenge for $K'$ at $a$ and $K$ drawn by the test.

\emph{Coupling.} Fix the punctured keys. If $|\Delta_a|\ge q$, the two readings differ by at most $2\le2|\Delta_a|/q$. Otherwise let $k$ be an integer nearest to $\Delta_aG/q$, so $|k|\le G$, and put $\xi'=(\xi+k)\bmod G$, again uniform. Unless $\xi+k\notin[0,G)$, an event of probability $|k|/G\le|\Delta_a|/q+1/(2G)$, the masses of $\widetilde C_a(\xi)$ and $\widetilde C_{a+1}(\xi')$ at label $a$ differ by $e_a=\Delta_a-qk/G$, with $|e_a|\le q/(2G)\le2^{-\ell_x^3}$. Each of the $2^i$ outputs with label $a$ then differs by $2^{-i}e_a$, failure by $-e_a$, and nothing else, so the statistical distance of the two laws is $|e_a|\le2^{-\ell_x^2}$, and by~(ii) the readings differ by at most $\varepsilon_2$. Averaging, $|\mathbb E\,V(\widetilde C_a(\xi))-\mathbb E\,V(\widetilde C_{a+1}(\xi))|\le\varepsilon_2+2|\Delta_a|/q+1/G$. The coupling is used only in this proof: neither the trials nor the tests compute $\Delta_a$.

Adding the five bounds proves the lemma.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:tcf-smooth}]
Let $\varpi_\tau$ apply $\tau$ to the $r+1$ label bits of a success string, fixing its other bits and $\bot$; the circuit for $\tau$ computes it. For all keys, $\varpi_\tau$ maps $\mathcal L(X_i(P,K))$ onto $\mathcal L(C_0(K,K'))$, since the addition at a label moves with its label. So $|W_i(P)-H_0|\le\varepsilon_2$ by~(ii), averaged over the keys. The trial $C_J(K,K')$ has the law of $X_i(P',K')$, so $|H_J-W_i(P')|\le\varepsilon_2$. By Lemma~\ref{lem:tcf-label} and the triangle inequality,
\[
 |W_i(P)-W_i(P')|\le2\varepsilon_2+J\bigl(3\varepsilon_2+4\varepsilon_F+2^{-\ell_x^3}\bigr)+\frac{2J}\eta\sum_a|\Delta_a| .
\]
Since $\sum_a|\Delta_a|\le2d$, the last term is at most $4Jd/\eta$. Since $J\le2^{2n+1}$, $\varepsilon_F\le2^{-\ell_x^2}$ and $\ell_x^2=n^{2C}$, the other terms are at most $2^{2n+5}\cdot2^{-\min\{c_2,1\}\ell_x^2}\le2^{-c_6\ell_x^2}$ for all large $n$. The last sentence of the lemma is the case $P=P'$, $\tau$ the identity, $d=0$. No hybrid contains a table of $J$ random values: the hybrids use punctured keys, and the coupling is part of the analysis only.
\end{proof}

\subsection{One comparison using the LPN assumption}\label{sec:tcf-one}

We now compare two base laws that differ by one unit of mass moved between two slots of equal level. View a coarse label as a pair $(j,\mathbf g)$, where $0\le j<2M$ is a \emph{slot}, written with $4\chi+1$ bits, and $\mathbf g\in\F^n$; together these are $r+1$ bits.

\paragraph{Level lists.} A \emph{level list} is a list $l=(l_j)_{0\le j<2M}$ of non-negative integers with $\sum_jl_j\le2MQ$. Its \emph{slot law} is the base law
\[
 P_l(j,\mathbf g)=\frac{l_j}{8MQ\,2^n}:
\]
slot $j$ has mass $l_j/(8MQ)$, uniform over $\mathbf g$, and the total mass is at most $1/4$. An exact sampler of $4P_l$ outputs slot $j$ with probability $l_j/(2MQ)$, together with a uniform $\mathbf g$. For distinct slots $j_-$ and $j_+$ with $l_{j_-}\ge1$, the \emph{transfer} from $j_-$ to $j_+$ gives the list $l'$ with $l'_{j_-}=l_{j_-}-1$, $l'_{j_+}=l_{j_+}+1$ and $l'_j=l_j$ otherwise; it has the same total level.

\begin{lemma}[Splitting two equal masses]\label{lem:tcf-split}\leanref{lem:tcf-split}
Assume that $\LPNt{n^{-1/2}}{n^b}{2^{\alpha H}}{2^{-\alpha H}}$ holds against $\mathcal T$ and that~\eqref{eq:tcf-alpha} holds. For all large $n$ the following holds. Let $l$ be a level list, let $j_-\ne j_+$ be slots with
\[
 l_{j_-}=l_{j_+}=x\ge R_0,
\]
and let $l'$ be given by the transfer from $j_-$ to $j_+$, so that the levels $x,x$ become $x-1,x+1$. Suppose that $4P_l$ and $4P_{l'}$ have exact samplers of size at most $s_L(n)$, and compute $W_i$ with them. Then for every $0\le i\le3\ell_x$,
\[
 |W_i(P_{l'})-W_i(P_l)|\le2^{-40\chi}.
\]
\end{lemma}

The level condition is $x\ge R_0$; the sequence of Section~\ref{sec:tcf-path} uses only levels $x>R_0$. By Lemma~\ref{lem:tcf-transfer} below, the hypothesis on $l'$ follows from the hypothesis on $l$, with $s_L$ replaced by $O(s_L+n)$. The proof has three steps. Lemma~\ref{lem:tcf-pair} builds, from one public instance, a base law that is close to $P_l$ under the uniform law and, after a relabeling that uses the secret, close to $P_{l'}$ under the noisy law at the weight $w$. Lemma~\ref{lem:tcf-smooth} turns these distances into bounds on readings. Lemma~\ref{lem:tcf-square} compares the readings by one application of the LPN assumption.

\begin{lemma}[One transfer keeps exact samplers]\label{lem:tcf-transfer}\leanref{lem:tcf-transfer}
Let $l$ be a level list whose slot law has an exact sampler $\mathcal S$ of $4P_l$ of size $\sigma$, let $j_-\ne j_+$ be slots with $l_{j_-}\ge1$, and let $l'$ be given by the transfer from $j_-$ to $j_+$. Then $4P_{l'}$ has an exact sampler of size $O(\sigma+n)$. It calls $\mathcal S$ once, with one threshold written into it, and needs no coin of non-dyadic probability.
\end{lemma}

\begin{proof}
Let $\mathcal S$ use $L_0$ coins; adding unused coins, we may assume $L_0\ge6\chi+1=\log(2MQ)$. Since $\mathcal S$ is exact, slot $j$ is output on exactly $l_j2^{L_0}/(2MQ)$ coin strings, an integer. Put $k_0=2^{L_0}/(2MQ)\ge1$. Since $l_{j_-}\ge1$, at least $k_0$ coin strings give slot $j_-$; let $\omega^*$ be the $k_0$-th of them in increasing binary order. The sampler of $4P_{l'}$ draws coins $\omega$ for $\mathcal S$ and a fresh uniform $\mathbf g'\in\F^n$. It computes $\mathcal S(\omega)$ and fails if $\mathcal S$ fails. If $\mathcal S$ outputs $(j,\mathbf g)$, it replaces $j$ by $j_+$ when $j=j_-$ and $\omega\le\omega^*$, and outputs the slot with $\mathbf g'$ in place of $\mathbf g$.

Exactly $k_0$ coin strings move from slot $j_-$ to slot $j_+$, so slot $j_-$ loses probability $k_0/2^{L_0}=1/(2MQ)$ and slot $j_+$ gains it; the other slots are unchanged. The string $\mathbf g'$ is uniform and independent of the slot. (It is redrawn because the moved coin strings need not have a uniform $\mathbf g$.) So the output law is that of $4P_{l'}$. The comparison $\omega\le\omega^*$, the test $j=j_-$ and the replacement take $O(L_0+\chi)$ gates, and the coins number $L_0+n$, so the size is $O(\sigma+n)$. The threshold $\omega^*$ is a constant of the circuit; the circuit does not count coin strings.
\end{proof}

\paragraph{The law for one instance.} Fix $l$, $j_\pm$, $x$ and $l'$ as in Lemma~\ref{lem:tcf-split}, an exact sampler $\mathcal S$ of $4P_l$ of size at most $s_L(n)$, and the weight $w$ of~\eqref{eq:tcf-weight}. Put $\varphi_x=1/(x\beta_w)$. Since $x\ge2^\chi$ and $\beta_w\ge2^{-\chi}$, $0<\varphi_x\le1$; let $\hat\varphi_x$ be its rounding from Lemma~\ref{lem:tcf-unrank}. For an instance $(\mathbf A,\mathbf y)$, the sampler $\mathcal S_{\mathbf A,\mathbf y}$ first executes $\mathcal S$. If $\mathcal S$ outputs a label $(j,\mathbf g)$ with $j\in\{j_-,j_+\}$, it discards it. Then, with probability $\hat\varphi_x$ (by comparing $40n$ fresh coins with $2^{40n}\hat\varphi_x$, so always if $\hat\varphi_x=1$), it draws $\mathbf r$ by the selector of Lemma~\ref{lem:tcf-unrank} and puts $(\mathbf g',\zeta')=(\mathbf A^\top\mathbf r,\langle\mathbf y,\mathbf r\rangle)$; otherwise it draws $(\mathbf g',\zeta')$ uniform in $\F^n\times\F$. It outputs $(j_+,\mathbf g')$ if $\zeta'=0$ and $(j_-,\mathbf g')$ if $\zeta'=1$. All other outputs of $\mathcal S$, failure included, are kept. Let $P_{\mathbf A,\mathbf y}$ be the base law such that $\mathcal S_{\mathbf A,\mathbf y}$ is an exact sampler of $4P_{\mathbf A,\mathbf y}$. For $\mathbf s\in\F^n$, let $\tau_{\mathbf s}$ exchange the labels $(j_-,\mathbf g)$ and $(j_+,\mathbf g)$ for every $\mathbf g$ with $\langle\mathbf s,\mathbf g\rangle=1$, and fix all other labels.

\begin{lemma}[The law for one instance]\label{lem:tcf-pair}\leanref{lem:tcf-pair}
In this setting the following hold for all large $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $P_{\mathbf A,\mathbf y}$ agrees with $P_l$ outside the slots $j_\pm$, and gives these two slots total mass $x/(4MQ)$, as $P_l$ and $P_{l'}$ do.
\item $\mathcal S_{\mathbf A,\mathbf y}$ has size at most $s_L(n)+p_*(n)=s_B(n)$, and its description is a fixed circuit with $(\mathbf A,\mathbf y)$ written into it. The map $\tau_{\mathbf s}$ is its own inverse and is computed by a circuit of size $O(n+\chi)\le s_B(n)$.
\item Under the uniform law, $\mathbb E\,\SD(P_{\mathbf A,\mathbf y},P_l)\le2^{-30n}+2^{-39n}$.
\item For every $\mathbf s\in\F^n$ and every $\mathbf e\in\F^m$ of weight $w$, with $\mathbf y=\mathbf A\mathbf s+\mathbf e$, $\mathbb E_{\mathbf A}\SD(\tau_{\mathbf s}P_{\mathbf A,\mathbf y},P_{l'})\le2^{-30n}+2^{-39n}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(a) and~(b) hold by construction: $\mathcal S$ outputs one of the two slots with probability $2x/(2MQ)$, and the redrawn output is again one of them. Let $\mu$ be the law of $(\mathbf g',\zeta')$ given the instance, and let $\mu^{\mathrm{sel}}$ be the law of $(\mathbf A^\top\mathbf r,\langle\mathbf y,\mathbf r\rangle)$ for $\mathbf r$ exactly uniform of weight $t$. On the two slots, $P_{\mathbf A,\mathbf y}$ is $x/(4MQ)$ times the image of $\mu$ under the bijection $(\mathbf g',c)\mapsto(j_c,\mathbf g')$, where $j_0=j_+$ and $j_1=j_-$. Under the same bijection, the two slots of $P_l$ come from $U_{n+1}$, and those of $P_{l'}$, which have masses $(x+1)/(8MQ)$ at $j_+$ and $(x-1)/(8MQ)$ at $j_-$, come from $U_n\times\Ber_{(1-1/x)/2}$.

\emph{(c)} We have $\mu=\hat\varphi_x\mu^{\mathrm{ft}}+(1-\hat\varphi_x)U_{n+1}$, where $\mu^{\mathrm{ft}}$ uses the selector in fixed time. By Lemma~\ref{lem:tcf-unrank} and data processing, $\SD(\mu^{\mathrm{ft}},\mu^{\mathrm{sel}})\le2^{-40n}$. So $\SD(P_{\mathbf A,\mathbf y},P_l)\le\SD(\mu,U_{n+1})\le2^{-40n}+\SD(\mu^{\mathrm{sel}},U_{n+1})$, and Lemma~\ref{lem:tcf-selector}(a) and~(d) bound the expectation.

\emph{(d)} The relabeling $\tau_{\mathbf s}$ acts on the two slots through the map $(\mathbf g',c)\mapsto(\mathbf g',c+\langle\mathbf s,\mathbf g'\rangle)$, which fixes $U_{n+1}$. Let $\mu'$ be the law of $(\mathbf g',\zeta'+\langle\mathbf s,\mathbf g'\rangle)$, so that $\mu'=\hat\varphi_x\mu'^{\mathrm{ft}}+(1-\hat\varphi_x)U_{n+1}$, with $\mu'^{\mathrm{ft}}$ and $\mu'^{\mathrm{sel}}$ defined as before. Then
\[
 \SD(\tau_{\mathbf s}P_{\mathbf A,\mathbf y},P_{l'})\le\SD\bigl(\mu',\,U_n\times\Ber_{(1-1/x)/2}\bigr).
\]
Sign means mix linearly and $\varphi_x\beta_w=1/x$, so
\[
 U_n\times\Ber_{(1-1/x)/2}=\varphi_x\bigl(U_n\times\Ber_{(1-\beta_w)/2}\bigr)+(1-\varphi_x)U_{n+1}.
\]
For laws $\nu_1,\nu_2$ and weights $\phi,\phi'\in[0,1]$, $\SD(\phi\nu_1+(1-\phi)U,\phi'\nu_2+(1-\phi')U)\le|\phi-\phi'|+\SD(\nu_1,\nu_2)$. Hence the distance is at most $2^{-40n}+2^{-40n}+\SD(\mu'^{\mathrm{sel}},U_n\times\Ber_{(1-\beta_w)/2})$, and Lemma~\ref{lem:tcf-selector}(b) and~(d) bound its expectation over $\mathbf A$.
\end{proof}

In the proof of Proposition~\ref{prop:tcf-route}(a), the next lemma is the only place where the LPN assumption is applied to the instance that the selector reads; the assumption enters otherwise only through the generator of Lemma~\ref{lem:tcf-prg}, which gives the pseudorandom function of the random additions (Section~\ref{sec:tcf-smooth}). The lemma is stated for any statistic $T$ of the instance; Lemma~\ref{lem:tcf-round} repeats its argument for a whole round.

\begin{lemma}[One comparison of readings]\label{lem:tcf-square}\leanref{lem:tcf-square}
Assume that $\LPNt{n^{-1/2}}{n^b}{2^{\alpha H}}{2^{-\alpha H}}$ holds against $\mathcal T$. Let $T(\mathbf A,\mathbf y)\in[-1,1]$ for every instance, let $T_0,T_1\in[-1,1]$, and let $\mathcal E$ be an event that depends only on $\mathbf e$, with $\Pr[\mathcal E]\ge\rho_{\mathcal E}>0$ for $\mathbf e\leftarrow\Ber_p^m$. Suppose the following.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Procedures of $\mathcal T$ of size at most $S_1$, with classical advice that does not depend on the instance, output on input $(\mathbf A,\mathbf y)$ a value in $\{-1,0,1\}$ with mean $T(\mathbf A,\mathbf y)$, and a value in $\{-1,0,1\}$ with mean $T_0$, respectively, with fresh coins each time.
\item $\mathbb E_{\mathrm{unif}}|T-T_0|\le\varepsilon_u$ under the uniform law.
\item $\mathbb E_{\mathrm{noisy}}\bigl[|T-T_1|\bigm|\mathcal E\bigr]\le\varepsilon_n$ under the noisy law.
\end{enumerate}
There is a constant $c_0$, depending only on the gate set $\mathcal G$, such that if $c_0(S_1+1)\le2^{\alpha H}$, then for all large $n$
\[
 |T_1-T_0|\le\varepsilon_n+\bigl(\rho_{\mathcal E}^{-1}(2\varepsilon_u+8\cdot2^{-\alpha H})\bigr)^{1/2}.
\]
\end{lemma}

\begin{proof}
On input $(\mathbf A,\mathbf y)$, let $\mathcal D$ apply each of the two procedures of~(1) twice, with independent coins, getting $\varsigma_1,\varsigma_2$ of mean $T(\mathbf A,\mathbf y)$ and $\varsigma_3,\varsigma_4$ of mean $T_0$. It puts $U=(\varsigma_1-\varsigma_3)(\varsigma_2-\varsigma_4)\in[-4,4]$, draws a uniform integer $\xi\in[0,8)$ and accepts if $\xi<U+4$. Given the instance, the four values are independent, so $\mathbb E[U\mid\mathbf A,\mathbf y]=(T(\mathbf A,\mathbf y)-T_0)^2$ and
\[
 \Pr[\mathcal D\text{ accepts}\mid\mathbf A,\mathbf y]=\frac12+\frac18\bigl(T(\mathbf A,\mathbf y)-T_0\bigr)^2 .
\]
The procedure $\mathcal D$ is a test of $\mathcal T$ (Section~\ref{sec:tcf-route}, ``Tests built from scores''), and its classical advice is that of the procedures of~(1). For classical circuits the four calls read the same input wires. In the quantum case a procedure may act on its input qubits (Definition~\ref{def:q-test}). So $\mathcal D$ first copies, with CNOT gates onto fresh qubits, the input qubits on which the second, third and fourth calls act or which they measure, once for each of these calls; the first call runs on the input itself, and each later call on its own copy. Let $a_{\mathcal G}$ be the largest number of qubits on which a gate of $\mathcal G$ acts. A procedure of size at most $S_1$ acts on at most $a_{\mathcal G}S_1$ qubits and measures two, so the copies take at most $3(a_{\mathcal G}S_1+2)$ gates and as many ancillary qubits. The input is a computational basis state, so every copy holds the same bits, and the four calls act on disjoint qubits; this is why the four values are independent given the instance. The calls use copies of the classical advice, and no copy of a quantum state is made. With a constant number of further gates and ancillary qubits for the coins of $\xi$, the deferred measurements and the final comparison, $|\mathcal D|\le(3a_{\mathcal G}+4)S_1+O(1)\le c_0(S_1+1)$ in both cases, for a constant $c_0$ that depends only on $\mathcal G$. By the assumption, for all large $n$,
\[
 \mathbb E_{\mathrm{noisy}}(T-T_0)^2\le\mathbb E_{\mathrm{unif}}(T-T_0)^2+8\cdot2^{-\alpha H}\le2\varepsilon_u+8\cdot2^{-\alpha H},
\]
using $|T-T_0|\le2$. Since $(T-T_0)^2\ge0$, $\mathbb E_{\mathrm{noisy}}[(T-T_0)^2\mid\mathcal E]\le\rho_{\mathcal E}^{-1}\mathbb E_{\mathrm{noisy}}(T-T_0)^2$. Finally, by the triangle inequality under the conditional law and the Cauchy--Schwarz inequality,
\[
 |T_1-T_0|\le\mathbb E_{\mathrm{noisy}}\bigl[|T_1-T|\bigm|\mathcal E\bigr]+\Bigl(\mathbb E_{\mathrm{noisy}}\bigl[(T-T_0)^2\bigm|\mathcal E\bigr]\Bigr)^{1/2},
\]
which gives the claim.
\end{proof}

The assumption is applied to the noisy law itself; the event $\mathcal E$ enters only afterwards, through the non-negative statistic $(T-T_0)^2$. Nor is a bound for one key of the additions inferred from a bound on the average: $T$, $T_0$ and $T_1$ below are averages over keys.

\begin{proof}[Proof of Lemma~\ref{lem:tcf-split}]
Fix $i$, let $\mathcal S$ and $\mathcal S'$ be the samplers of $4P_l$ and $4P_{l'}$, and use the instance samplers $\mathcal S_{\mathbf A,\mathbf y}$ built from $\mathcal S$. Put
\[
 T(\mathbf A,\mathbf y)=W_i(P_{\mathbf A,\mathbf y}),\qquad T_0=W_i(P_l),\qquad T_1=W_i(P_{l'}),
\]
and let $\mathcal E$ be the event $\wt(\mathbf e)=w$, so we may take $\rho_{\mathcal E}=2^{-2\chi}$ by~\eqref{eq:tcf-weight}. We show that the hypotheses of Lemma~\ref{lem:tcf-square} hold. Note that $4J/\eta=2^{2n+4\chi+3}$.

\emph{(2)} For each instance, $P_{\mathbf A,\mathbf y}$ and $P_l$ have the same total mass, so Lemma~\ref{lem:tcf-smooth} with $\tau$ the identity gives $|T-T_0|\le(4J/\eta)\SD(P_{\mathbf A,\mathbf y},P_l)+2^{-c_6\ell_x^2}$. By Lemma~\ref{lem:tcf-pair}(c), $\mathbb E_{\mathrm{unif}}|T-T_0|\le2^{2n+4\chi+3}\cdot2^{-30n+1}+2^{-c_6\ell_x^2}\le2^{-20n}$, since $\chi\le\sqrt n$.

\emph{(3)} Fix $\mathbf s$ and $\mathbf e$ of weight $w$. Lemma~\ref{lem:tcf-smooth} with $\tau=\tau_{\mathbf s}$, which is allowed by Lemma~\ref{lem:tcf-pair}(b), gives $|T-T_1|\le(4J/\eta)\SD(\tau_{\mathbf s}P_{\mathbf A,\mathbf y},P_{l'})+2^{-c_6\ell_x^2}$. By Lemma~\ref{lem:tcf-pair}(d) its expectation over $\mathbf A$ is at most $2^{-20n}$, and averaging over $(\mathbf s,\mathbf e)$ given $\mathcal E$ gives $\varepsilon_n=2^{-20n}$. The secret $\mathbf s$ enters only this estimate, not any procedure.

\emph{(1)} The first procedure writes the description of $\mathcal S_{\mathbf A,\mathbf y}$, draws a key $K$, writes the description of $X_i(P_{\mathbf A,\mathbf y},K)$ and applies $\mathcal V_n$ to it; the second does the same with $\mathcal S$ in place of $\mathcal S_{\mathbf A,\mathbf y}$. Their advice ($j_\pm$, $x$, $w$, $i$, the description of $\mathcal S$, and the advice of $\mathcal V_n$) is classical and does not depend on the instance. So $S_1\le2^{(\log n)^{c_V}}+\poly(n)$, and $c_0(S_1+1)\le2^{\alpha H}$ for all large $n$, since $(\log n)^{c_V}=o(H)$.

Lemma~\ref{lem:tcf-square} and~\eqref{eq:tcf-alpha} now give, for all large $n$,
\[
 |T_1-T_0|\le2^{-20n}+\bigl(2^{2\chi}(2\cdot2^{-20n}+8\cdot2^{-100\chi})\bigr)^{1/2}\le2^{-20n}+2^{\chi-10n+1/2}+2^{-49\chi+3/2}\le2^{-40\chi},
\]
since $\chi\to\infty$ and $\chi\le\sqrt n$.
\end{proof}

\subsection{The sequence of equal-mass comparisons}\label{sec:tcf-path}

Lemma~\ref{lem:tcf-split} moves one unit of mass between two slots of equal level. We arrange such moves so that the main slots go from all being at level $Q$ to pairs of levels $(R_0,2Q-R_0)$. Two slots of a pair are at equal level only at the start; to move a unit from a lower to a higher slot, we keep $2Q-1$ extra slots, one at each level from $1$ to $2Q-1$, and pass the unit up through them by splits at equal levels. After each pass the extra slots are back at their starting levels.

\paragraph{The lists.} The \emph{main slots} are $0,\dots,M-1$, in the $M/2$ pairs $(2\iota,2\iota+1)$, $0\le\iota<M/2$. The \emph{extra slots} are $q_j=M+j-1$ for $1\le j\le2Q-1$; they are below $2M$ since $2Q-1\le Q^2=M$. All other slots have level $0$ throughout. The list $l^{\mathrm{start}}$ has every main slot at level $Q$ and $q_j$ at level $j$. The list $l^{\mathrm{end}}$ has every main pair at levels $(R_0,2Q-R_0)$ and $q_j$ at level $j$. Both have total level
\[
 L_*=MQ+Q(2Q-1)\le2MQ ,
\]
so the main slots have mass $1/8$ and the extra slots $(2Q-1)/(8M)$.

\paragraph{Sweeps.} For a pair $\iota$ and $0\le d<Q-R_0$, the \emph{sweep} $(\iota,d)$ starts with pair $\iota$ at levels $(x_0,x_1)=(Q-d,Q+d)$. For $x=x_0,x_0+1,\dots,x_1$ in turn, it makes the transfer from $\mathrm{lo}(x)$ to $\mathrm{hi}(x)$, where
\[
 \mathrm{lo}(x)=\begin{cases}2\iota&x=x_0,\\ q_{x-1}&x>x_0,\end{cases}\qquad
 \mathrm{hi}(x)=\begin{cases}2\iota+1&x=x_1,\\ q_x&x<x_1.\end{cases}
\]
The first transfer lowers the left main slot, each later one restores the extra slot that the previous one raised, and the last one raises the right main slot. For $d=0$ the single transfer acts on the two main slots directly. The \emph{sequence} performs the sweeps in lexicographic order of $(\iota,d)$, starting from $l^{\mathrm{start}}$; let $l^0=l^{\mathrm{start}},l^1,\dots,l^N$ be its lists. For example, at $Q=4$ the sweep from $(3,5)$ to $(2,6)$ goes as follows (this $Q$ is below the values of~\eqref{eq:tcf-params}; it only shows the rule).
\begin{center}
\begin{tabular}{lrrrr}
\toprule
 & $2\iota$ & $q_3$ & $q_4$ & $2\iota+1$\\
\midrule
Start & 3&3&4&5\\
After $x=3$&2&4&4&5\\
After $x=4$&2&3&5&5\\
After $x=5$&2&3&4&6\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[The sweeps]\label{lem:tcf-sweep}\leanref{lem:tcf-sweep}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item Before the transfer at $x$ in the sweep $(\iota,d)$: pairs $\iota'<\iota$ are at $(R_0,2Q-R_0)$; pairs $\iota'>\iota$ are at $(Q,Q)$; pair $\iota$ is at $(x_0-[x>x_0],\,x_1)$; the extra slot $q_{x-1}$ is at level $x$ if $x>x_0$; and every other extra slot $q_j$ is at level $j$. In particular $\mathrm{lo}(x)$ and $\mathrm{hi}(x)$ are distinct slots, both at level $x$, and $R_0<x<2Q-R_0$.
\item $N=(M/2)(Q-R_0)^2<2^{8\chi}$, $l^N=l^{\mathrm{end}}$, and every list $l^k$ has total level $L_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} We argue by induction along the sequence. Before the first transfer of the sweep $(\iota,d)$, the claim is that pairs below $\iota$ are complete, pairs above $\iota$ are untouched, pair $\iota$ is at $(Q-d,Q+d)$, and every $q_j$ is at level $j$; this holds at $(\iota,d)=(0,0)$. Suppose the claim holds before the transfer at $x$. If $x=x_0$, then $\mathrm{lo}(x)=2\iota$ is at level $x_0$; if $x>x_0$, then $\mathrm{lo}(x)=q_{x-1}$ is at level $x$. If $x=x_1$, then $\mathrm{hi}(x)=2\iota+1$ is at level $x_1$; if $x<x_1$, then $\mathrm{hi}(x)=q_x$ is at level $x$, since the only raised extra slot is $q_{x-1}\ne q_x$. The two slots are distinct in all four cases: they are the two main slots if $x_0=x=x_1$, one main and one extra slot if exactly one of $x=x_0$, $x=x_1$ holds, and $q_{x-1}\ne q_x$ otherwise. All extra indices used lie in $[1,2Q-1]$, since $R_0+1\le x_0\le x\le x_1\le2Q-R_0-1$ follows from $d\le Q-R_0-1$. After the transfer, lowering $\mathrm{lo}(x)$ either takes pair $\iota$ to $(x_0-1,x_1)$ or returns $q_{x-1}$ to level $x-1$. Raising $\mathrm{hi}(x)$ either raises $q_x$ to $x+1$, which is the claim before the transfer at $x+1$, or, when $x=x_1$, takes pair $\iota$ to $(x_0-1,x_1+1)=(Q-(d+1),Q+(d+1))$ with every $q_j$ at level $j$. That is the claim before the sweep $(\iota,d+1)$; after the sweep $d=Q-R_0-1$ pair $\iota$ is at $(R_0,2Q-R_0)$, which is the claim before the sweep $(\iota+1,0)$.

\emph{(b)} The sweep $(\iota,d)$ has $x_1-x_0+1=2d+1$ transfers, and $\sum_{d=0}^{Q-R_0-1}(2d+1)=(Q-R_0)^2$. So $N=(M/2)(Q-R_0)^2<(M/2)Q^2=2^{8\chi-1}$. By~(a) the last list is $l^{\mathrm{end}}$, and a transfer keeps the total level.
\end{proof}

Each list of the sequence has a short description: the index $(\iota,d,x)$ of the next transfer, or a mark for $l^N$. The intermediate samplers compute the slot from a uniform rank, with no list of exponential length.

\begin{lemma}[Sampling the lists by rank]\label{lem:tcf-rank}\leanref{lem:tcf-rank}
For all large $n$ and every list $l^k$ of the sequence, $4P_{l^k}$ has an exact sampler of size at most $n^2$, computed from the description of $l^k$.
\end{lemma}

\begin{proof}
Take the list before the transfer at $x$ of the sweep $(\iota,d)$, and put $o=[x>x_0]$. By Lemma~\ref{lem:tcf-sweep}(a), the first $k'$ main pairs have total level $\Sigma_{\mathrm{main}}(k')=2Qk'-o\,[k'>\iota]$, and the first $k''$ extra slots have total level $\Sigma_{\mathrm{ex}}(k'')=k''(k''+1)/2+o\,[k''\ge x-1]$; every other main pair has sum $2Q$ and every other extra slot has its original level. Pair $\iota$ and slot $q_{x-1}$ differ from these values only when $o=1$. For $l^N$ use the same formulas with $o=0$ and $\iota=M/2$. The sampler draws a uniform integer $\nu\in[0,2MQ)$ from $6\chi+1$ coins.
\begin{enumerate}
\item If $\nu\ge L_*$, it fails.
\item If $\nu<\Sigma_{\mathrm{main}}(M/2)$, it finds by binary search the pair $k'$ with $\Sigma_{\mathrm{main}}(k')\le\nu<\Sigma_{\mathrm{main}}(k'+1)$, and outputs slot $2k'$ if $\nu-\Sigma_{\mathrm{main}}(k')$ is below the level of slot $2k'$ (namely $R_0$, $x_0-o$ or $Q$ for $k'<\iota$, $k'=\iota$ or $k'>\iota$), and slot $2k'+1$ otherwise.
\item Otherwise it puts $\nu'=\nu-\Sigma_{\mathrm{main}}(M/2)$, finds by binary search the $a\in[1,2Q-1]$ with $\Sigma_{\mathrm{ex}}(a-1)\le\nu'<\Sigma_{\mathrm{ex}}(a)$, and outputs slot $q_a$.
\end{enumerate}
It appends a fresh uniform $\mathbf g\in\F^n$. Since $\Sigma_{\mathrm{main}}(M/2)+\Sigma_{\mathrm{ex}}(2Q-1)=L_*$, each slot $j$ receives exactly $l_j$ of the $2MQ$ ranks, so the sampler is exact for $4P_{l^k}$. All the integers involved have $O(\chi)$ bits and each search takes $O(\chi)$ steps, so the sampler has $O(\chi^3)$ gates and $6\chi+1+n$ coins, which is at most $n^2$ for large $n$ since $\chi\le\sqrt n$.
\end{proof}

From now on $s_L(n)=n^2$, and $W_i(P_{l^k})$ is computed with the sampler of Lemma~\ref{lem:tcf-rank}.

\begin{lemma}[The sequence of comparisons]\label{lem:tcf-path}\leanref{lem:tcf-path}
Assume that $\LPNt{n^{-1/2}}{n^b}{2^{\alpha H}}{2^{-\alpha H}}$ holds against $\mathcal T$ and that~\eqref{eq:tcf-alpha} holds. Then for all large $n$ and every $0\le i\le3\ell_x$,
\[
 \bigl|W_i(P_{l^{\mathrm{end}}})-W_i(P_{l^{\mathrm{start}}})\bigr|\le2^{-32\chi}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:tcf-sweep}(a), each $l^{k+1}$ arises from $l^k$ by the transfer between two distinct slots at a common level $x>R_0$, and by Lemma~\ref{lem:tcf-rank} both lists have exact samplers of size at most $s_L(n)$. Lemma~\ref{lem:tcf-split} gives $|W_i(P_{l^{k+1}})-W_i(P_{l^k})|\le2^{-40\chi}$ for all $k$, with one threshold on $n$ for all lists. Each list uses the same sampler in its two comparisons, so by the triangle inequality and Lemma~\ref{lem:tcf-sweep}(b) the total is at most $N2^{-40\chi}<2^{-32\chi}$. Beyond the fixed parameters, selected weight and advice of the score procedure, a reduction needs only the comparison indices $(\iota,d,x)$ and $i$, of $O(\chi+\log n)$ bits.
\end{proof}

\subsection{Removing the extra mass, and mode hiding}\label{sec:tcf-finish}

It remains to compare the two ends of the sequence with the trials of property~(iv). At the start, the main slots alone give $B_{r+i}$ up to a fixed relabeling. At the end, if each pair were at levels $(0,2Q)$, the main slots would give $B_{r+i-1}$. The extra slots, the additions, and the residual mass $R_0$ in the lower slot of each pair are small in probability but not in statistical distance, and property~(iii) removes or adds each of them. This is done a constant number of times for each $i$, outside the long sequence.

\paragraph{Components.} For dyadic numbers $\theta_1,\dots,\theta_k$ with sum at most $1$ and circuits $\mathcal C_1,\dots,\mathcal C_k$ with uniform coins, each of which outputs a coarse label or fails, let $[\theta_1{:}\,\mathcal C_1,\dots,\theta_k{:}\,\mathcal C_k]_i$ be the trial that executes $\mathcal C_j$ on a part of its coins of probability $\theta_j$, the parts disjoint, fails on the other coins, and on a label appends a uniform suffix of $i$ bits and zero padding as $X_i$ does. We use the following components, each with a fresh uniform $\mathbf g\in\F^n$ next to the slot it outputs.
\begin{itemize}
\item $\mathcal C_{\mathrm{main}}$: a uniform slot $j\in[0,M)$.
\item $\mathcal C_{\mathrm{ex}}$: a uniform rank $\nu\in[0,2Q^2)$; it outputs the slot $q_j$ for the $j\in[1,2Q-1]$ with $j(j-1)/2\le\nu<j(j+1)/2$, and fails if $\nu\ge Q(2Q-1)$.
\item $\mathcal C_{\mathrm{hi}}$ and $\mathcal C_{\mathrm{lo}}$: a uniform pair $\iota\in[0,M/2)$, and the slot $2\iota+1$ or $2\iota$, respectively.
\item $\mathcal C_K$, for a key $K$: a uniform coarse label $a$, kept with probability $U_K(a)$ as in $X_i$ (it draws its own label, with no $\mathbf g$ added).
\end{itemize}
Put $\theta_E=2^{-2\chi-2}$, $\theta_R=2^{-\chi-4}=R_0/(16Q)$ and $\theta_H=1/8-\theta_R$.

\begin{lemma}[One small component]\label{lem:tcf-mix}\leanref{lem:tcf-mix}
For all large $n$ the following holds. Let $\theta_1,\dots,\theta_k$ be dyadic with $\theta_1+\dots+\theta_k\le1/2$, let $u$ be an integer with $n^{1/4}\le u\le\ell_x$, and let $\theta$ be an integer multiple of $2^{-\ell_x^2}$ with $0\le\theta\le2^{-2u}$. Put $Z=[2\theta_1{:}\,\mathcal C_1,\dots,2\theta_k{:}\,\mathcal C_k]_i$ and $Y=[1{:}\,\mathcal C]_i$, let the trial $X$ execute $Z$ on a part of its coins of probability $1/2$ and fail on the other coins, and let $X'$ be $X$ except that it executes $Y$ on a part of probability $\theta$ of the coins on which $X$ fails. If $X$, $X'$ and the two trials in the display have size at most $s_T(n)$, then
\[
 \bigl|V([\theta_1{:}\,\mathcal C_1,\dots,\theta_k{:}\,\mathcal C_k]_i)-V([\theta_1{:}\,\mathcal C_1,\dots,\theta_k{:}\,\mathcal C_k,\theta{:}\,\mathcal C]_i)\bigr|\le2^{-u^{c_3}}+2\varepsilon_2 .
\]
\end{lemma}

\begin{proof}
The trials $X$ and $X'$ are those of property~(iii) for $Z$, $Y$ and $\theta$. The trial $X$ has the law of the first trial in the display, and $X'$ has the law of the second. Property~(iii) with $a_3=1/4$ bounds $|V(X)-V(X')|$ by $2^{-u^{c_3}}$, and property~(ii) with the identity permutation, applied twice, accounts for the change of descriptions.
\end{proof}

\begin{lemma}[The two ends]\label{lem:tcf-ends}\leanref{lem:tcf-ends}
Let $\varepsilon_3=2^{-\lfloor\chi/4\rfloor^{c_3}}$. For all large $n$ and every $1\le i\le3\ell_x$,
\[
 |V(B_{r+i})-W_i(P_{l^{\mathrm{start}}})|\le2\varepsilon_3+6\varepsilon_2,\qquad |W_i(P_{l^{\mathrm{end}}})-V(B_{r+i-1})|\le4\varepsilon_3+10\varepsilon_2 .
\]
\end{lemma}

\begin{proof}
Fix a key $K$. Each slot $q_j$ gets probability $\theta_Ej/(2Q^2)=j/(8MQ)$ from $\theta_E{:}\,\mathcal C_{\mathrm{ex}}$; each main slot gets $1/(8M)$ from $1/8{:}\,\mathcal C_{\mathrm{main}}$; each lower slot gets $R_0/(8MQ)$ from $\theta_R{:}\,\mathcal C_{\mathrm{lo}}$, and each upper slot $(2Q-R_0)/(8MQ)$ from $\theta_H{:}\,\mathcal C_{\mathrm{hi}}$. By~\eqref{eq:tcf-flood}, $X_i(P_{l^{\mathrm{start}}},K)$ has the law of $[1/8{:}\,\mathcal C_{\mathrm{main}},\theta_E{:}\,\mathcal C_{\mathrm{ex}},\eta{:}\,\mathcal C_K]_i$, and $X_i(P_{l^{\mathrm{end}}},K)$ that of $[\theta_H{:}\,\mathcal C_{\mathrm{hi}},\theta_R{:}\,\mathcal C_{\mathrm{lo}},\theta_E{:}\,\mathcal C_{\mathrm{ex}},\eta{:}\,\mathcal C_K]_i$; by~(ii) each change of description costs $\varepsilon_2$.

\emph{The relabelings.} In $[1/8{:}\,\mathcal C_{\mathrm{main}}]_i$ the trial succeeds with probability $1/8$, and a success string is $0\Vert0\Vert\mathbf v\Vert0^{5\ell_x-r-i-2}$ with $\mathbf v$ uniform of $4\chi+n+i=r+i$ bits, the second $0$ being the top bit of the slot. Moving that bit into the padding, a fixed permutation of coordinates, gives the law of $B_{r+i}$. In $[\theta_H{:}\,\mathcal C_{\mathrm{hi}},\theta_R{:}\,\mathcal C_{\mathrm{hi}}]_i$ the trial succeeds with probability $1/8$ on a uniform odd main slot: its top bit is $0$, its lowest bit is $1$, and the other $4\chi-1$ bits are uniform. Flipping the lowest slot bit on success strings and moving both fixed bits into the padding gives the law of $B_{r+i-1}$, as $4\chi-1+n+i=r+i-1$. These maps fix $\bot$ and have circuits of size $O(1)$, so each costs $\varepsilon_2$ by~(ii).

\emph{The components.} Put $u=\lfloor\chi/4\rfloor$; then $n^{1/4}\le u\le\ell_x$ and each of $\eta=2^{-n}$, $\theta_E$ and $\theta_R$ is at most $2^{-2u}$ and an integer multiple of $2^{-\ell_x^2}$, for large $n$. At the start, Lemma~\ref{lem:tcf-mix} removes $\eta{:}\,\mathcal C_K$ and then $\theta_E{:}\,\mathcal C_{\mathrm{ex}}$, at a cost $\varepsilon_3+2\varepsilon_2$ each. At the end it removes $\eta{:}\,\mathcal C_K$, $\theta_E{:}\,\mathcal C_{\mathrm{ex}}$ and $\theta_R{:}\,\mathcal C_{\mathrm{lo}}$, and adds $\theta_R{:}\,\mathcal C_{\mathrm{hi}}$, at the same cost each. In every step the retained components have total probability at most $1/8+\theta_E\le1/2$. The trials of the display of Lemma~\ref{lem:tcf-mix} and its trials $X$ and $X'$ consist of parts of the three further kinds of Section~\ref{sec:tcf-route} only, so they have size at most $p_*(n)\le s_T(n)$.

Adding up, $|V(X_i(P_{l^{\mathrm{start}}},K))-V(B_{r+i})|\le2\varepsilon_3+6\varepsilon_2$ and $|V(X_i(P_{l^{\mathrm{end}}},K))-V(B_{r+i-1})|\le4\varepsilon_3+10\varepsilon_2$ for every key $K$. Averaging over $K$ gives the lemma. Lemma~\ref{lem:tcf-path} compares only the averages $W_i$; no bound along the sequence is claimed for a fixed key.
\end{proof}

\begin{proposition}[Mode hiding by sequential comparisons]\label{prop:tcf-route}\leanref{prop:tcf-route}
Let $\mathcal T$ be the class of classical circuits or the class of quantum tests with classical advice. Suppose that, for a constant $\alpha>0$ and an integer $b$ with $b-1>40000/\alpha$, $\LPNt{n^{-1/2}}{n^b}{2^{\alpha H}}{2^{-\alpha H}}$ holds against $\mathcal T$ for $n=2^{2z}$ as $z\to\infty$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $s_T$ be the polynomial of Section~\ref{sec:tcf-route} with $s_L(n)=n^2$; it depends only on $b$, $C$ and $c$. For every test for trials of size $s_T$ in $\mathcal T$ with properties (i)--(iv) of Definition~\ref{def:tcf-test} and target gap $\gamma$, there is a constant $\kappa>0$ such that $|\gamma(n)|\le2^{-n^\kappa}$ for all large $n$.
\item Suppose in addition that $2b\ge C_*$ for a number $C_*$ that suffices against $\mathcal T$ (Definition~\ref{def:q-Cstar}), so that, as $40000>24/\ln2$, Assumption~\ref{ass:q-lpn} holds against $\mathcal T$, and that the following hold for $\mathcal T$: \Hyp{hyp:OQ} (its classical part when $\mathcal T$ is the class of classical circuits), which gives the obfuscator through Lemma~\ref{lem:q-OQ-premise}; clauses~(P), (R) and~(C) of Hypothesis~\ref{hyp:N128}; and Hypothesis~\ref{hyp:N132}, which is classical. These are the hypotheses under which Sections~\ref{sec:tcf-primitives} and~\ref{sec:tcf-tests} build the primitives and the mode test. Then every distinguisher in $\mathcal T$ of size $2^{(\log n)^{O(1)}}$ between public keys of the two modes of Construction~\ref{con:tcf} at internal dimension $n$ has advantage at most $2^{-n^{\Omega(1)}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(a)} By~\eqref{eq:tcf-chi}, \eqref{eq:tcf-alpha} holds, and $r=n+4\chi\le2n$ for large $n$. For each $1\le i\le3\ell_x$, Lemmas~\ref{lem:tcf-ends} and~\ref{lem:tcf-path} give
\[
 |V(B_{r+i})-V(B_{r+i-1})|\le(2\varepsilon_3+6\varepsilon_2)+2^{-32\chi}+(4\varepsilon_3+10\varepsilon_2)=6\varepsilon_3+16\varepsilon_2+2^{-32\chi}.
\]
Summing over $i$ and using~(iv) at $B_r$ and $B_{r+3\ell_x}$,
\[
 |\gamma(n)|\le2\cdot2^{-n^{c_4}}+3\ell_x\bigl(6\varepsilon_3+16\varepsilon_2+2^{-32\chi}\bigr).
\]
For large $n$, $\chi\ge n^{1/3}$ and $\lfloor\chi/4\rfloor\ge n^{1/4}$, so $\varepsilon_3\le2^{-n^{c_3/4}}$, $2^{-32\chi}\le2^{-n^{1/3}}$ and $\varepsilon_2\le2^{-n}$. Since the factor $3\ell_x$ is polynomial in $n$, $|\gamma(n)|\le2^{-n^\kappa}$ for all large $n$, with $\kappa=\frac12\min\{c_4,c_3/4,1/3\}$.

\emph{(b)} Under these hypotheses, by Proposition~\ref{prop:tcf-test}, for every such distinguisher the mode test is a test for trials of size $s_{\mathrm{tr}}$ in $\mathcal T$ with properties (i)--(iv), whose target gap is the acceptance probability of the distinguisher on keys of the disjoint mode minus that on keys of the common-image mode. Since $s_T\le s_{\mathrm{tr}}$ for all large $n$ (Section~\ref{sec:tcf-tests}), it is also a test for trials of size $s_T$, and part~(a) bounds it. For tests of size at most $2^{(\log n)^a}$ with fixed $a$, Proposition~\ref{prop:tcf-test} gives validity thresholds and constants uniform over the tests. Thus the bound of part~(a) is uniform over those tests for large $n$.
\end{proof}

\subsection{Mode hiding at one sample exponent}\label{sec:tcf-fixed}

Proposition~\ref{prop:tcf-route} gives mode hiding when the sample exponent $b$ is large compared with $1/\alpha$. Its proof compares one pair of slots at a time, and each comparison uses the LPN assumption once. In this subsection one LPN instance serves many disjoint pairs at once, so the comparisons come in rounds, and there are far fewer rounds than comparisons. We also choose the weight of the selector and the weight of the noise more carefully. With these two changes the condition on $b$ becomes $b-1>24/(\alpha\ln 2)$, which is the condition of Assumption~\ref{ass:q-lpn}. The construction, its keys and the test of Section~\ref{sec:tcf-tests} stay as they are. The proof of Theorem~\ref{thm:Q-tcf} in Section~\ref{sec:tcf-proof} uses the following theorem.

\begin{theorem}[Mode hiding at one sample exponent]\label{thm:tcf-modes}\leanref{thm:tcf-modes}
Let $\mathcal T$ be the class of classical circuits or the class of quantum tests with classical advice (Section~\ref{sec:q-model}). Suppose that Assumption~\ref{ass:q-lpn} holds against $\mathcal T$, with its constant $\alpha>0$ and its integer $b$, so that
\[
 b-1>\frac{24}{\alpha\ln 2}\qquad\text{and}\qquad 2b\ge C_*,
\]
and that the statements of~\cite{Note22,Note128,Note132} hold in the forms that Sections~\ref{sec:q-imports} and~\ref{sec:tcf-primitives} use for $\mathcal T$. For $n=2^{2z}$, let $\mathit{pk}_0$ and $\mathit{pk}_1$ be public keys of Construction~\ref{con:tcf} at internal dimension $n$, with the lengths set in Section~\ref{sec:tcf-primitives} and in the setup of Section~\ref{sec:tcf-tests}, in the common-image mode and in the disjoint mode respectively. Let $\nu\ge1$ be a constant. Then there is a constant $\xi>0$ such that every family $(D_z)_z$ of tests in $\mathcal T$, where $D_z$ has size at most $2^{(\log n)^{\nu}}$, satisfies
\[
 \bigl|\Pr[D_z(\mathit{pk}_1)=1]-\Pr[D_z(\mathit{pk}_0)=1]\bigr|\le 2^{-n^{\xi}}
\]
for all sufficiently large $z$.
\end{theorem}

For example, $b-1>35/\alpha$ gives the first condition, since $\ln 2>24/35$. The second condition is used only in Section~\ref{sec:tcf-primitives}, where, through Lemma~\ref{lem:q-OQ-premise}, it lets the obfuscator of~\cite{Note22} use the samples of the assumption. The proof below uses only the first condition.

The constant $24/\ln 2=4\cdot3\cdot(2/\ln 2)$ arises as follows. A selector of weight $t$ leaves a parity bias of about $(1-2p)^t\approx2^{-(2/\ln 2)pt}$. The selector needs more than $3n$ bits of entropy (the reason is given after Lemma~\ref{lem:tcf-instance}), so $t\approx3n/((b-1)\log n)$ and the bias is about $2^{-\psi}$ with $\psi\approx(2/\ln 2)\cdot3H/(b-1)$. The schedule takes about $2^{2\psi}$ rounds, and the square root in each round halves the exponent $\alpha H$ of the assumption. So the rounds fit within the gap of the assumption when $4\psi<\alpha H$, that is, when $\alpha(b-1)>24/\ln 2$.

The proof follows that of Proposition~\ref{prop:tcf-route}, with three changes. Lemma~\ref{lem:tcf-weight} finds a noise weight that has polynomial probability and a parity bias bounded below. Lemmas~\ref{lem:tcf-match-sampler}, \ref{lem:tcf-instance} and~\ref{lem:tcf-round} compare the laws before and after a whole round with one LPN instance. Lemma~\ref{lem:tcf-schedule} gives the schedule of rounds, Lemma~\ref{lem:tcf-fixed-rank} its samplers, and Lemma~\ref{lem:tcf-fixed-ends} compares the first and last laws with the trials of property~(iv). The proof of Theorem~\ref{thm:tcf-modes} at the end of this subsection adds up the costs.

\paragraph{Setup.} Throughout this subsection $\mathcal T$, $\alpha$, $b$ and $\nu$ are as in Theorem~\ref{thm:tcf-modes}. We write $n=2^{2z}$, $p=n^{-1/2}$, $H=\sqrt n/\log n$ and $m=n^b$, and $[\,\cdot\,]$ for the indicator of a statement. Since $\alpha(b-1)>24/\ln 2=4\cdot3\cdot(2/\ln2)$, we can fix rationals $3<\tau_1<\min\{4,\alpha(b-1)\ln2/8\}$ and $2/\ln2<\tau_2<\alpha(b-1)/(4\tau_1)$. Put $\varepsilon_0=(\alpha(b-1)-4\tau_1\tau_2)/(2(b-1))$, so $\varepsilon_0>0$. Set
\begin{equation}\label{eq:tcf-one-par}
 t=\Bigl\lceil\frac{\tau_1 n}{(b-1)\log n}\Bigr\rceil,\quad
 \psi=\lceil\tau_2pt\rceil,\quad
 \omega=\lceil\sqrt{\psi}\,\rceil,\quad
 R_0=2^{\psi},\quad Q=2^{\psi+\omega},\quad M=2^{\psi+2\omega},
\end{equation}
and $\eta=2^{-\omega}$, $r=n+\log M=n+\psi+2\omega$ and $J=2^{r+1}$. These replace the parameters of the same names in the proof of Proposition~\ref{prop:tcf-route}.

Fix a family $(D_z)_z$ of tests in $\mathcal T$ of size at most $2^{(\log n)^\nu}$. Section~\ref{sec:tcf-tests} (Proposition~\ref{prop:tcf-test}) turns $D_z$ into a test for trials of size $s_{\mathrm{tr}}$ in $\mathcal T$, with reading $V$ and properties (i)--(iv) of Definition~\ref{def:tcf-test}, whose target gap is $\gamma=\Pr[D_z(\mathit{pk}_1)=1]-\Pr[D_z(\mathit{pk}_0)=1]$. Every trial below has size at most $s_{\mathrm{tr}}(n)$ for all large $z$, by the choice of $s_{\mathrm{tr}}$ in Section~\ref{sec:tcf-tests}. Trials have outputs of $5\ell_x$ bits. We write $\varepsilon_V=2^{-\Omega(\ell_x^2)}$ for the bound of property~(ii), $\varepsilon_m(u)=2^{-u^{\Omega(1)}}$ for the bound of property~(iii) at parameter $u$, and $\varepsilon_b=2^{-n^{\Omega(1)}}$ for the error of property~(iv). We use property~(iv) at the value of $r$ above, so $B_r$ and $B_{r+3\ell_x}$ are the trials of~(iv) at this $r$.

A coarse label is a pair $(j,Y)$ of a slot $0\le j<2M$ and a string $Y\in\F^n$; it has $r+1$ bits. A \emph{level list} $l=(l_j)_{0\le j<2M}$ is a list of nonnegative integers with $\sum_jl_j\le2MQ$. Its law $P_l$ gives the label $(j,Y)$ mass $l_j/(8MQ)\cdot2^{-n}$, so $P_l$ has total mass at most $1/4$, and $4P_l$ gives slot $j$ probability $l_j/(2MQ)$. An \emph{exact sampler} for $4P_l$ is a circuit that, on uniform coins, outputs each label with its probability under $4P_l$ and fails otherwise. For $0\le i\le3\ell_x$ and a law $P$ given by an exact sampler for $4P$, we write $W_i(P)$ for the quantity of Lemma~\ref{lem:tcf-smooth}: the expected reading, over the key $K$ of the additions, of the trial that outputs each coarse label $a$ with probability $P(a)+(\eta/J)U_K(a)$, followed by $i$ uniform bits, and fails otherwise. Lemma~\ref{lem:tcf-smooth} applies with the present $r$, $\eta$ and $J$, since its hypotheses $0\le r\le2n$ and $2^{-n}\le\eta\le1/4$ hold for large $z$: $r=n+\psi+2\omega\le2n$ because $\psi+\omega=o(n)$ (Lemma~\ref{lem:tcf-one-par}(b)), and $\eta=2^{-\omega}$ with $2\le\omega\le n$. The value $W_i(P)$ is defined through the sampler, but two exact samplers $\mathcal S_1$ and $\mathcal S_2$ for the same law, whose trials have size at most $s_{\mathrm{tr}}(n)$, give
\begin{equation}\label{eq:tcf-impl}
 |W_i(P;\mathcal S_1)-W_i(P;\mathcal S_2)|\le\varepsilon_V,\qquad\leanref{eq:tcf-impl}
\end{equation}
since for each key $K$ the two trials have the same law, so property~(ii) applies with the identity permutation, and we then average over $K$.

The next lemma collects the facts about the parameters that the proof uses.

\begin{lemma}[Parameters]\label{lem:tcf-one-par}\leanref{lem:tcf-one-par}
For all sufficiently large $z$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $t\le n$ and $\log\binom mt\ge\tau_1n$;
\item $\tau_1\tau_2H/(b-1)\le\psi\le\tau_1\tau_2H/(b-1)+2$; in particular $\psi+\omega=O(H)=o(n)$, and $2Q\le M$;
\item $(1-2p)^t\ge2^{1-\psi}$;
\item $2\psi+3\omega+1+\log m\le\alpha H/2-\varepsilon_0H/2$;
\item $\lfloor\omega/2\rfloor\ge n^{1/5}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $t\le\tau_1n/((b-1)\log n)+1$, we have $t\le n$ for large $z$. Then $m/t\ge n^{b-1}$, so $\log\binom mt\ge t\log(m/t)\ge t(b-1)\log n\ge\tau_1n$.

(b) Since $pn/\log n=H$, the definition of $t$ gives $\tau_1H/(b-1)\le pt<\tau_1H/(b-1)+p$. So $\tau_1\tau_2H/(b-1)\le\tau_2pt\le\psi<\tau_2pt+1\le\tau_1\tau_2H/(b-1)+\tau_2p+1$, and $\tau_2p<1$ for large $z$. The other claims follow, since $\omega\le\sqrt\psi+1$, $H=o(n)$ and $M/Q=2^\omega\ge2$.

(c) For $0\le x<1$ we have $-\ln(1-x)\le x/(1-x)$. So $-\log((1-2p)^t/2)\le1+2pt/((1-2p)\ln 2)$. As $z\to\infty$, $p\to0$ and $pt\to\infty$ by~(b). Since $\tau_2>2/\ln 2$, the right-hand side is at most $\tau_2pt\le\psi$ for large $z$.

(d) By~(b), $\alpha H/2-2\psi\ge\alpha H/2-2\tau_1\tau_2H/(b-1)-4=\varepsilon_0H-4$. The remaining terms $3\omega+5+b\log n$ are $O(\sqrt H+\log n)$, so they are at most $\varepsilon_0H/2$ for large $z$.

(e) By~(b), $\omega\ge\sqrt\psi\ge(\tau_1\tau_2H/(b-1))^{1/2}$, which is $n^{1/4}$ up to a factor $O(\sqrt{\log n})$. \qedhere
\end{proof}

\paragraph{Choosing a more frequent weight.} Proposition~\ref{prop:tcf-route} conditions on a noise weight whose probability it bounds below only by $2^{-O(H)}$. Here we need a weight of polynomial probability, at the cost of a factor two in the bias. For $\mathbf e\in\F^m$ put $\chi(\mathbf e)=\mathbb E_{\mathbf r}(-1)^{\langle\mathbf e,\mathbf r\rangle}$, where the selector $\mathbf r$ is uniform among the vectors of weight $t$ in $\F^m$. Permuting the $m$ coordinates preserves the law of $\mathbf r$, so $\chi(\mathbf e)$ depends only on $\wt(\mathbf e)$; we write $\chi_w$ for its value at weight $w$. Part~(a) of the next lemma is the estimate of Lemma~\ref{lem:tcf-selector} at weight $t$; we recall its proof because it does not depend on the weight.

\begin{lemma}[Selector and noise weight]\label{lem:tcf-weight}\leanref{lem:tcf-weight}
Let $\Lambda=\binom mt$, and let $\mathbf A\in\F^{m\times n}$ be uniform.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For uniform $\mathbf y\in\F^m$, the law of $(\mathbf A^\top\mathbf r,\langle\mathbf y,\mathbf r\rangle)$ given $(\mathbf A,\mathbf y)$ has expected statistical distance at most $\frac12\sqrt{2^{n+1}/\Lambda}$ from the uniform law on $\F^{n+1}$. For fixed $\mathbf s\in\F^n$ and $\mathbf e\in\F^m$ and $\mathbf y=\mathbf A\mathbf s+\mathbf e$, the law of $(\mathbf A^\top\mathbf r,\langle\mathbf y,\mathbf r\rangle+\langle\mathbf s,\mathbf A^\top\mathbf r\rangle)$ given $\mathbf A$ has expected distance at most $\frac12\sqrt{2^{n+1}/\Lambda}$ from the law of $(Y,Z)$, where $Y\in\F^n$ is uniform and $Z$ is an independent bit with $\Pr[Z=0]=(1+\chi_{\wt(\mathbf e)})/2$.
\item For all sufficiently large $z$ there is a weight $w$ with $\chi_w\ge2^{-\psi}$ and $\Pr[\wt(\mathbf e)=w]\ge1/(16m)$ for $\mathbf e\leftarrow\Ber_p^m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathbf B\in\F^{m\times\ell_{\mathbf B}}$ be uniform, and let $\mathbf r$ be uniform on a set of $\Lambda'$ vectors. For $\mathbf r\neq\mathbf r'$, the vectors $\mathbf B^\top\mathbf r$ and $\mathbf B^\top\mathbf r'$ are equal with probability $2^{-\ell_{\mathbf B}}$. So the law of $\mathbf B^\top\mathbf r$ given $\mathbf B$ has expected squared $\ell_2$ distance at most $1/\Lambda'$ from uniform, and expected statistical distance at most $\frac12\sqrt{2^{\ell_{\mathbf B}}/\Lambda'}$. In the uniform case take $\mathbf B=(\mathbf A\mid\mathbf y)$, $\ell_{\mathbf B}=n+1$ and $\Lambda'=\Lambda$. In the second case the pair equals $(\mathbf A^\top\mathbf r,\langle\mathbf e,\mathbf r\rangle)$. Split the selectors into the $\Lambda_0$ with $\langle\mathbf e,\mathbf r\rangle=0$ and the $\Lambda_1$ with $\langle\mathbf e,\mathbf r\rangle=1$; then $\Lambda_0/\Lambda=(1+\chi_{\wt(\mathbf e)})/2$. Applying the bound in each nonempty class with $\mathbf B=\mathbf A$ and $\ell_{\mathbf B}=n$ gives at most $\sum_c(\Lambda_c/\Lambda)\frac12\sqrt{2^n/\Lambda_c}\le\frac12\sqrt{2^{n+1}/\Lambda}$, since $\sqrt{\Lambda_0}+\sqrt{\Lambda_1}\le\sqrt{2\Lambda}$.

(b) Let $\mathbf e\leftarrow\Ber_p^m$ and $\bar\chi=(1-2p)^t$. Write $\mathbf r$, $\mathbf r'$ for the indicator vectors of independent uniform $t$-subsets $U,V$ of $[m]$. Then
\[
 \mathbb E\chi(\mathbf e)=\mathbb E_U\prod_{u\in U}\mathbb E(-1)^{e_u}=\bar\chi,\qquad
 \mathbb E\chi(\mathbf e)^2=\mathbb E_{U,V}(1-2p)^{|U\triangle V|}=\bar\chi^2\,\mathbb E_{U,V}(1-2p)^{-2|U\cap V|}.
\]
Put $c_p=(1-2p)^{-2}-1$, so $c_p\le16p$ for $p\le1/4$. For fixed $U$, expand $(1+c_p)^{|U\cap V|}=\sum_{B\subseteq U}c_p^{|B|}[B\subseteq V]$ and use $\Pr[B\subseteq V]\le(t/m)^{|B|}$. This gives
\[
 \frac{\mathbb E\chi(\mathbf e)^2}{\bar\chi^2}\le\Bigl(1+\frac{c_pt}m\Bigr)^t\le\exp\Bigl(\frac{16pt^2}m\Bigr)\le2,
\]
because $pt^2/m\le n^{3/2-b}$ by Lemma~\ref{lem:tcf-one-par}(a) and $b\ge2$. Let $\mathcal E$ be the event $\chi(\mathbf e)\ge\bar\chi/2$. Then $\mathbb E[\chi(\mathbf e)\one_{\mathcal E^c}]\le\bar\chi/2$, so $\mathbb E[\chi(\mathbf e)\one_{\mathcal E}]\ge\bar\chi/2$; this holds although $\chi$ can be negative. By Cauchy--Schwarz, $\Pr[\mathcal E]\ge\bar\chi^2/(4\,\mathbb E\chi(\mathbf e)^2)\ge1/8$. The event $\mathcal E$ is a union of events $\wt(\mathbf e)=w$ over at most $m+1$ weights, so one of them has probability at least $1/(8(m+1))\ge1/(16m)$. For this $w$, $\chi_w\ge\bar\chi/2\ge2^{-\psi}$ by Lemma~\ref{lem:tcf-one-par}(c). \qedhere
\end{proof}

A trial draws a selector by reducing a uniform integer of $\lceil\log \Lambda\rceil+40n$ bits modulo $\Lambda$ and unranking by binomial counts, as after Lemma~\ref{lem:tcf-selector}; this costs at most $2^{-40n}$ in statistical distance. The bias $\chi_w$ is a ratio of integers of polynomial bit length, $\sum_u(-1)^u\binom wu\binom{m-w}{t-u}$ over $\Lambda$, and the weight $w$ is fixed advice. Neither the LPN challenger nor any test conditions on $w$ or recognizes it.

\paragraph{A comparison for a whole round.} A \emph{matching} for a level list $l$ is a set of disjoint pairs of slots $(j^-,j^+)$ with $l_{j^-}=l_{j^+}$; this common value $x$ is the \emph{level} of the pair, and different pairs may have different levels. The matching is \emph{efficiently specified} if a circuit of size polynomial in $n$, given a slot, says whether it is matched and, if so, returns its partner, its side ($-$ or $+$) and the level of its pair. The \emph{round} for the matching replaces $l$ by the list $l'$ with $l'_{j^-}=x-1$ and $l'_{j^+}=x+1$ for every pair, and $l'_j=l_j$ for every unmatched slot. A round keeps the total level.

The comparison for a round uses, besides the LPN assumption, an exact sampler for the law after the round. Inside a pair the new law moves the member to $j^+$ with probability $(x+1)/(2x)$, which need not be a dyadic number. So a sampler that redraws the member inside the pair is not exact. The next lemma gives an exact sampler for any matching, from the sampler before the round.

\begin{lemma}[A sampler after any round]\label{lem:tcf-match-sampler}\leanref{lem:tcf-match-sampler}
Let $l$ be a level list, let $\mathcal S$ be an exact sampler for $4P_l$, and take an efficiently specified matching for $l$ whose levels are all at least $2$. Let $l'$ be the list after the round. Then there is an exact sampler $\mathcal S'$ for $4P_{l'}$ that calls $\mathcal S$ at most twice, queries the matching circuit a constant number of times, and otherwise uses $O(n)$ uniform bits and arithmetic on integers of $O(\psi+\omega)$ bits. In particular $\mathcal S'$ has size polynomial in $n$ if $\mathcal S$ has.
\end{lemma}

\begin{proof}
All laws in the proof are uniform over $Y$ given the slot, so it suffices to sample the slot and then append a uniform $Y$. Write $\zeta_j=l_j/(2MQ)$ and $\zeta'_j=l'_j/(2MQ)$ for the slot probabilities under $4P_l$ and $4P_{l'}$, and $\zeta_\bot=\zeta'_\bot$ for the common probability of failure. For each pair, at level $x$, divide with remainder:
\[
 2M(x-2)=2x\,q_-+\bar q_-,\qquad 2M(x+2)=2x\,q_++\bar q_+,\qquad 0\le\bar q_\pm<2x .
\]
Since $x\ge2$, both quotients are nonnegative. Adding the two equations gives $2x(q_-+q_+)\le4Mx$, so $q_-+q_+\le2M$. Also $2x\le2MQ$, because the pair has probability $2x/(2MQ)\le1$ under $4P_l$.

The sampler $\mathcal S'$ flips a fair coin and follows one of two branches.
\begin{itemize}
\item[] \emph{Branch 1.} Call $\mathcal S$. If it fails or returns an unmatched slot, output that result. If it returns a slot of a pair $(j^-,j^+)$, draw a uniform integer $\mathit{rk}\in[0,2M)$; output $j^-$ if $\mathit{rk}<q_-$, output $j^+$ if $q_-\le\mathit{rk}<q_-+q_+$, and redraw otherwise.
\item[] \emph{Branch 2.} Draw a uniform slot $j\in[0,2M)$. If $j$ is matched, with side $\sigma\in\{-,+\}$, draw a uniform integer $\mathit{rk}\in[0,2MQ)$; output $j$ if $\mathit{rk}<\bar q_\sigma$ and redraw otherwise. If $j$ is unmatched, redraw.
\item[] \emph{Redraw.} Call $\mathcal S$ once more and output its result; a failure here is final.
\end{itemize}
We claim that $\mathcal S'$ outputs each slot $j$ with probability $\zeta'_j$. Before a redraw, a slot $j^-$ of a pair at level $x$ is output with probability
\[
 \frac12\cdot\frac{2x}{2MQ}\cdot\frac{q_-}{2M}+\frac12\cdot\frac1{2M}\cdot\frac{\bar q_-}{2MQ}
 =\frac{2xq_-+\bar q_-}{2\cdot2M\cdot2MQ}=\frac{x-2}{2\cdot2MQ}=\zeta'_{j^-}-\frac12\zeta_{j^-},
\]
and in the same way $j^+$ with probability $(x+2)/(2\cdot2MQ)=\zeta'_{j^+}-\frac12\zeta_{j^+}$. An unmatched slot $j$, or failure, is output with probability $\frac12\zeta_j=\zeta'_j-\frac12\zeta_j$, from branch~1 only. These probabilities sum to $1-\frac12=\frac12$, so a redraw happens with probability $\frac12$, and it adds $\frac12\zeta_j$ to each outcome. So each slot has probability $\zeta'_j$ in total, and failure has probability $\zeta'_\bot$. The costs are as stated: $\mathit{rk}$ and the slot have $O(\psi+\omega)$ bits, and $Y$ has $n$ bits. \qedhere
\end{proof}

The lemma covers the empty matching, slots of level $0$ and zero remainders. It needs no spare failure probability in $\mathcal S$.

Now fix a level list $l$, an exact sampler $\mathcal S$ for $4P_l$, and an efficiently specified matching for $l$ whose levels are all greater than $R_0$, with $\mathcal S$ and the matching circuit of size at most $n^{7/4}$. Let $l'$ be the list after the round and $\mathcal S'$ the sampler of Lemma~\ref{lem:tcf-match-sampler}. It calls $\mathcal S$ at most twice and the matching circuit a bounded number of times, and adds $O(n)$ coins and arithmetic on integers of $O(\psi+\omega)$ bits, so for large $z$ it has size at most $n^2$, whatever $l$ and the matching. Fix the weight $w$ of Lemma~\ref{lem:tcf-weight}(b). For a level $x>R_0$ put $a_x=1/(x\chi_w)$; then $a_x<1$, since $x>2^\psi$ and $\chi_w\ge2^{-\psi}$. Let $\tilde a_x$ be $a_x$ rounded down to $40n$ fractional bits.

Given an LPN instance $(\mathbf A,\mathbf y)$ with $\mathbf A\in\F^{m\times n}$, let $P_{\mathbf A,\mathbf y}$ be the law such that the following sampler is an exact sampler for $4P_{\mathbf A,\mathbf y}$. Call $\mathcal S$. If it fails or returns an unmatched slot, output its result. If it returns a slot of a pair $(j^-,j^+)$ at level $x$, discard the slot and its label. With probability $\tilde a_x$ draw a selector $\mathbf r$ and put $(Y,Z)=(\mathbf A^\top\mathbf r,\langle\mathbf y,\mathbf r\rangle)$; otherwise draw $(Y,Z)$ uniformly from $\F^{n+1}$. Output $(j^+,Y)$ if $Z=0$ and $(j^-,Y)$ if $Z=1$. Each call of this sampler draws at most one selector, whatever the number of pairs. Besides one call of $\mathcal S$ and one query of the matching circuit, it consists of $O(n)$ coins and parts of the three further kinds of Section~\ref{sec:tcf-route} (the selector, the rounding $\tilde a_x$ and comparisons), so for large $z$ it has size at most $n^2+p_*(n)=s_B(n)$, with $s_B$ taken at $s_L(n)=n^2$. So $\mathcal S$, $\mathcal S'$ and this sampler have size at most $s_B(n)$, Lemma~\ref{lem:tcf-smooth} applies to them, and every trial below has size at most $s_T(n)\le s_{\mathrm{tr}}(n)$. For a suffix length $i$ put
\[
 T(\mathbf A,\mathbf y)=W_i(P_{\mathbf A,\mathbf y}),\qquad T_0=W_i(P_l),\qquad T_1=W_i(P_{l'}),
\]
computed with the sampler just described, with $\mathcal S$ and with $\mathcal S'$, respectively.

\begin{lemma}[One instance for a whole round]\label{lem:tcf-instance}\leanref{lem:tcf-instance}
Put $\varepsilon_D=2^{-(\tau_1-3)n/3}$. For all sufficiently large $z$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathbb E\,|T(\mathbf A,\mathbf y)-T_0|\le\varepsilon_D$ for uniform $\mathbf A$ and $\mathbf y$;
\item $\mathbb E_{\mathbf A}|T(\mathbf A,\mathbf A\mathbf s+\mathbf e)-T_1|\le\varepsilon_D$ for every $\mathbf s\in\F^n$ and every $\mathbf e\in\F^m$ of weight $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $d_*=\frac12\sqrt{2^{n+1}/\Lambda}+2^{1-40n}$. Drawing the selector by rank and rounding $a_x$ each cost at most $2^{-40n}$ in distance, so in both parts Lemma~\ref{lem:tcf-weight}(a) bounds the distance of the selector branch from its ideal law by $\frac12\sqrt{2^{n+1}/\Lambda}+2^{-40n}$ in expectation. A pair is drawn with probability at most $1$ in total, so the laws below differ by at most this amount summed with these weights.

(a) If $(Y,Z)$ were exactly uniform, a pair would get a uniform member and a uniform label, which is the law of $P_l$ on the pair, since both slots have level $x$. So the expected distance of $P_{\mathbf A,\mathbf y}$ from $P_l$, including failure, is at most $d_*$. Lemma~\ref{lem:tcf-smooth}, with the identity bijection, bounds $|T(\mathbf A,\mathbf y)-T_0|$ by $4J/\eta$ times this distance plus $2^{-\Omega(\ell_x^2)}$; take expectations.

(b) Let $\pi_{\mathbf s}$ be the bijection of coarse labels that exchanges $(j^-,Y)$ and $(j^+,Y)$ for every pair and every $Y$ with $\langle\mathbf s,Y\rangle=1$, and fixes all other labels. It is its own inverse and, given $\mathbf s$ and the matching circuit, has a circuit of size at most $n^{7/4}+O(n)\le s_B(n)$ for large $z$, so Lemma~\ref{lem:tcf-smooth} allows it. After $\pi_{\mathbf s}$, the selector branch outputs $j^+$ exactly when $Z+\langle\mathbf s,Y\rangle=0$, and $\pi_{\mathbf s}$ preserves the uniform branch. By Lemma~\ref{lem:tcf-weight}(a), up to the errors above, a pair at level $x$ then gets a uniform label and the member $j^+$ with probability
\[
 \tilde a_x\frac{1+\chi_w}2+\frac{1-\tilde a_x}2=\frac{1+\tilde a_x\chi_w}2,\qquad\text{while}\qquad\frac{1+a_x\chi_w}2=\frac{x+1}{2x}
\]
is the probability under $P_{l'}$. So the expected distance of $\pi_{\mathbf s}(P_{\mathbf A,\mathbf A\mathbf s+\mathbf e})$ from $P_{l'}$ is at most $d_*$, and Lemma~\ref{lem:tcf-smooth} with the bijection $\pi_{\mathbf s}$ applies as in~(a).

It remains to bound $4Jd_*/\eta+2^{-\Omega(\ell_x^2)}$. We have $4J/\eta=2^{n+\psi+3\omega+3}$ and $\log \Lambda\ge\tau_1n$ by Lemma~\ref{lem:tcf-one-par}(a), so
\[
 \frac{4Jd_*}\eta\le2^{(3-\tau_1)n/2+\psi+3\omega+3}+2^{-39n+\psi+3\omega+4}.
\]
Here $0<\tau_1-3<1$ and $\psi+\omega=o(n)$. The first term has exponent $-(\tau_1-3)n/2+o(n)$, and the second has exponent $-39n+o(n)$. Both, and the term $2^{-\Omega(\ell_x^2)}$, are at most $2^{-(\tau_1-3)n/3}/3$ for large $z$. \qedhere
\end{proof}

Only the proof of~(b) uses $\mathbf s$; the sampler of $P_{\mathbf A,\mathbf y}$ is built from $(\mathbf A,\mathbf y)$ alone. The last estimate is where the selector needs more than $3n$ bits of entropy: Lemma~\ref{lem:tcf-smooth} multiplies distances by $4J/\eta=2^{n+o(n)}$, and the selector leaves a distance of about $2^{(n-\log \Lambda)/2}$.

The next lemma is the comparison for one round. As in the proof of Lemma~\ref{lem:tcf-split}, the test squares a difference of readings, so that its expectation under noisy samples bounds the expectation conditioned on the weight $w$.

\begin{lemma}[A comparison for a whole round]\label{lem:tcf-round}\leanref{lem:tcf-round}
In the setting of Lemma~\ref{lem:tcf-instance}, for all sufficiently large $z$ (depending on $\nu$, but not on the list, the matching or the round), $|T_1-T_0|\le m\cdot2^{-\alpha H/2}$.
\end{lemma}

\begin{proof}
Consider the following test $\Delta$ of an LPN instance $(\mathbf A,\mathbf y)$. It draws two scores $u_1,u_2$, each of mean $T(\mathbf A,\mathbf y)$, and two scores $v_1,v_2$, each of mean $T_0$, all independent; each score draws a key $K$ of the additions and calls the score sampler of property~(i) on the corresponding trial. It accepts with probability $((u_1-v_1)(u_2-v_2)+4)/8$; three uniform bits suffice, since the product is an integer in $[-4,4]$. Given $(\mathbf A,\mathbf y)$, $\Delta$ accepts with probability $((T(\mathbf A,\mathbf y)-T_0)^2+4)/8$.

Writing the trial from $(\mathbf A,\mathbf y)$ takes size polynomial in $n$, and each score takes size $2^{(\log n)^{O(1)}}$ by property~(i); so $\Delta$ has size less than $2^{\alpha H}$ for large $z$. Its advice is that of the score sampler, which does not depend on the instance, together with $w$, $i$ and the descriptions of $\mathcal S$ and of the matching. Against quantum tests, $\Delta$ executes the four score samplers on disjoint registers, each with its own copy of the classical advice, and computes its answer from their four outcomes by reversible classical gates; it copies no quantum state and rewinds nothing. Against classical circuits, we fix the coins of $\Delta$ that give the largest advantage. So $\Delta$ is in $\mathcal T$, and Assumption~\ref{ass:q-lpn} gives, with $\mathbf y=\mathbf A\mathbf s+\mathbf e$ in the noisy case,
\begin{align*}
 \mathbb E_{\rm noisy}(T-T_0)^2&\le\mathbb E_{\rm unif}(T-T_0)^2+8\cdot2^{-\alpha H}\\
 &\le2\varepsilon_D+8\cdot2^{-\alpha H}&&\text{($|T-T_0|\le2$; Lemma~\ref{lem:tcf-instance}(a))}\\
 &\le9\cdot2^{-\alpha H}&&\text{($\varepsilon_D\le2^{-\alpha H-1}$ for large $z$, as $H=o(n)$).}
\end{align*}
The event $\wt(\mathbf e)=w$ has probability at least $1/(16m)$ by Lemma~\ref{lem:tcf-weight}(b), and $(T-T_0)^2\ge0$, so $\mathbb E[(T-T_0)^2\mid\wt(\mathbf e)=w]\le144m\cdot2^{-\alpha H}$. Given $\wt(\mathbf e)=w$, the secret is still uniform and $\mathbf e$ has weight $w$, so Lemma~\ref{lem:tcf-instance}(b) gives $\mathbb E[|T-T_1|\mid\wt(\mathbf e)=w]\le\varepsilon_D$. Hence
\[
 |T_1-T_0|\le\mathbb E\bigl[|T_1-T|+|T-T_0|\bigm|\wt(\mathbf e)=w\bigr]\le\varepsilon_D+12\sqrt m\,2^{-\alpha H/2}\le m\cdot2^{-\alpha H/2},
\]
by Jensen's inequality and since $m\ge169$ for large $z$. \qedhere
\end{proof}

The proof uses the assumption with Bernoulli noise only. The weight $w$ enters through a conditional expectation of a nonnegative quantity, and the proof makes no assumption about LPN with noise of a fixed weight. In the quantum case $\Delta$ calls the test $D_z$ eight times, since each score calls it twice (Section~\ref{sec:tcf-tests}).

\paragraph{Scheduling the rounds.} The main slots are $0,\dots,M-1$, paired as $(2j,2j+1)$ for $0\le j<M/2$. The extra slots are $c_i=M+i-1$ for $1\le i\le2Q-1$; they lie below $2M$ since $2Q\le M$. All other slots have level $0$. The schedule has stages $d=0,1,\dots,Q-R_0-1$. Stage $d$ moves every main pair from levels $(x_0,x_1)$ to $(x_0-1,x_1+1)$, where
\[
 x_0=Q-d,\qquad x_1=Q+d,
\]
and returns each extra slot $c_i$ to level $i$. As in the proof of Proposition~\ref{prop:tcf-route}, a pair $j$ makes the steps $x=x_0,x_0+1,\dots,x_1$. Step $x$ compares a lower slot and an upper slot, both at level $x$,
\[
 \mathrm{lo}_x(j)=\begin{cases}2j&x=x_0,\\ c_{x-1}&x>x_0,\end{cases}\qquad
 \mathrm{hi}_x(j)=\begin{cases}2j+1&x=x_1,\\ c_{x}&x<x_1,\end{cases}
\]
and lowers the first by one and raises the second by one. The first step lowers the slot $2j$, each later step restores the extra slot that the previous step raised, and the last step raises $2j+1$; for $d=0$ the single step compares $2j$ and $2j+1$. Proposition~\ref{prop:tcf-route} completes one pair before the next. Here the pairs overlap: in round $k$ of stage $d$, for $0\le k\le M+2d-2$, pair $j$ takes step $x=x_0+k-2j$ if $x_0\le x\le x_1$, and is idle otherwise. For example, at $d=1$ the first three pairs advance as follows; an entry is the level of the two slots compared.
\begin{center}
\begin{tabular}{crrrrrrr}
\toprule
&\multicolumn{7}{c}{Round $k$}\\
\cmidrule(lr){2-8}
Pair $j$ & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
0 & $x_0$ & $x_0+1$ & $x_0+2$ & & & &\\
1 & & & $x_0$ & $x_0+1$ & $x_0+2$ & &\\
2 & & & & & $x_0$ & $x_0+1$ & $x_0+2$\\
\bottomrule
\end{tabular}
\end{center}
The next lemma says that the rounds are legal and chain together.

\begin{lemma}[The schedule]\label{lem:tcf-schedule}\leanref{lem:tcf-schedule}
Fix a stage $d$ and $0\le k\le M+2d-1$. Let $l^{d,k}$ be the list with
\[
 l^{d,k}_{2j}=x_0-[k>2j],\qquad l^{d,k}_{2j+1}=x_1+[k>2j+2d],\qquad l^{d,k}_{c_i}=i+[i\in\mathcal R_{d,k}],
\]
where $\mathcal R_{d,k}=\{x_0+k-2j-1:0\le j<M/2,\ 1\le k-2j\le2d\}$, and level $0$ at all other slots. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for $k\le M+2d-2$, the steps of round $k$ use disjoint slots, both slots of each step have level $x$ in $l^{d,k}$, and $x>R_0$; so they form a matching for $l^{d,k}$, and its round turns $l^{d,k}$ into $l^{d,k+1}$;
\item $l^{d,M+2d-1}=l^{d+1,0}$ for $d<Q-R_0-1$; in $l^{0,0}$ every main slot has level $Q$, and in the last list every main pair has levels $(R_0,2Q-R_0)$; in both, $c_i$ has level $i$;
\item there are at most $2MQ=2^{2\psi+3\omega+1}$ rounds in all stages together.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let pair $j$ be active in round $k$, with step $x=x_0+k-2j$. If $x=x_0$, then $k=2j$ and $\mathrm{lo}_x(j)=2j$ has level $x_0$. If $x>x_0$, then $1\le k-2j\le2d$, so $x-1\in\mathcal R_{d,k}$ and $\mathrm{lo}_x(j)=c_{x-1}$ has level $x$. If $x=x_1$, then $k=2j+2d$ and $\mathrm{hi}_x(j)=2j+1$ has level $x_1$. If $x<x_1$, then $\mathrm{hi}_x(j)=c_x$; every element of $\mathcal R_{d,k}$ is congruent to $x_0+k-1$ modulo $2$, while $x\equiv x_0+k$, so $c_x$ has level $x$. Two active pairs $j\neq j'$ have steps that differ by $2|j-j'|\ge2$, so their extra slots $c_{x-1},c_x$ and $c_{x'-1},c_{x'}$ are distinct, and their main slots are distinct. Every step has $x\ge x_0=Q-d\ge R_0+1$.

For the update, slot $2j$ is lowered exactly in round $2j$ and slot $2j+1$ is raised exactly in round $2j+2d$, which matches $[k+1>2j]-[k>2j]$ and $[k+1>2j+2d]-[k>2j+2d]$. The extra slots lowered in round $k$ are the $c_{x-1}$ with $x>x_0$, that is, all of $\mathcal R_{d,k}$. Those raised are the $c_x$ with $x<x_1$, that is, $x_0+k-2j$ for $0\le k-2j\le2d-1$, which is the set $\mathcal R_{d,k+1}$. So the round gives $l^{d,k+1}$.

(b) At $k=M+2d-1$ every $j<M/2$ has $2j\le M-2<k-2d$, so $\mathcal R_{d,k}$ is empty, and the main pairs have levels $(x_0-1,x_1+1)$, which are the levels of stage $d+1$. Stage $0$ starts at $(Q,Q)$ with $\mathcal R_{0,0}$ empty, and stage $Q-R_0-1$ ends at $(R_0,2Q-R_0)$. The list $l^{0,0}$ has total level $MQ+Q(2Q-1)\le2MQ$, and rounds keep the total level, so every $l^{d,k}$ is a level list.

(c) Stage $d$ has $M+2d-1\le M+2Q$ rounds, and there are $Q-R_0\le Q$ stages, so there are at most $Q(M+2Q)\le2MQ$ rounds, since $2Q\le M$. \qedhere
\end{proof}

The rounds need exact samplers that a circuit of polynomial size computes from $(d,k)$, without the list of $2M$ levels. The level sums have closed forms, so a uniform rank and a binary search give them, as in the proof of Proposition~\ref{prop:tcf-route}.

\begin{lemma}[Samplers by rank]\label{lem:tcf-fixed-rank}\leanref{lem:tcf-fixed-rank}
For all large $z$ there are circuits of size at most $n^{7/4}$ that, given $d$ and $k$ as in Lemma~\ref{lem:tcf-schedule},
\begin{enumerate}[label=\textup{(\alph*)}]
\item are exact samplers for $4P_{l^{d,k}}$, and
\item for $k\le M+2d-2$, given a slot, say whether it is matched in round $k$ of stage $d$ and, if so, return its partner, its side and the level of its pair.
\end{enumerate}
\end{lemma}

The last lemma compares the first and last laws of the schedule with the trials $B_{r+i}$ and $B_{r+i-1}$ of property~(iv). It removes the additions, the extra slots and the lower slots by property~(iii), each with a reserved probability of at most $2^{-\omega}$. Write $P_{\rm start}$ for $P_{l^{0,0}}$ and $P_{\rm end}$ for the law of the last list of Lemma~\ref{lem:tcf-schedule}, both with the samplers of Lemma~\ref{lem:tcf-fixed-rank}, and put $\varepsilon_m=\varepsilon_m(\lfloor\omega/2\rfloor)$; property~(iii) applies at $u=\lfloor\omega/2\rfloor$ by Lemma~\ref{lem:tcf-one-par}(e). We prove Lemmas~\ref{lem:tcf-fixed-rank} and~\ref{lem:tcf-fixed-ends} in Appendix~\ref{app:tcf-one}.

\begin{lemma}[The first and the last law]\label{lem:tcf-fixed-ends}\leanref{lem:tcf-fixed-ends}
For $1\le i\le3\ell_x$ and all sufficiently large $z$,
\[
 |V(B_{r+i})-W_i(P_{\rm start})|\le2\varepsilon_m+3\varepsilon_V,\qquad
 |W_i(P_{\rm end})-V(B_{r+i-1})|\le4\varepsilon_m+4\varepsilon_V .
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:tcf-modes}]
Fix $\nu$, the family $(D_z)_z$, and the reading $V$ and the gap $\gamma$ of the setup. Fix $1\le i\le3\ell_x$. Lemma~\ref{lem:tcf-schedule} orders the rounds of all stages so that each starts from the list where the previous one ends, the first starts from $l^{0,0}$ and the last ends at the last list. Take one round, from $l^{d,k}$, with the sampler $\mathcal S$ and the matching circuit of Lemma~\ref{lem:tcf-fixed-rank}; for large $z$ they have size at most $n^{7/4}$, as the setting of Lemma~\ref{lem:tcf-instance} requires, so the trials built from them have size at most $s_T(n)\le s_{\mathrm{tr}}(n)$. Lemma~\ref{lem:tcf-round} bounds the change of $W_i$ by $m\cdot2^{-\alpha H/2}$, with the law after the round computed by the sampler $\mathcal S'$ of Lemma~\ref{lem:tcf-match-sampler}. The next round computes the same law with the sampler of Lemma~\ref{lem:tcf-fixed-rank}, which changes $W_i$ by at most $\varepsilon_V$, by~\eqref{eq:tcf-impl}. There are at most $2MQ$ rounds, so by Lemma~\ref{lem:tcf-one-par}(d),
\[
 |W_i(P_{\rm end})-W_i(P_{\rm start})|\le2MQ\bigl(m\cdot2^{-\alpha H/2}+\varepsilon_V\bigr)\le2^{-\varepsilon_0H/2}+2MQ\,\varepsilon_V .
\]
With Lemma~\ref{lem:tcf-fixed-ends}, this gives
\[
 |V(B_{r+i})-V(B_{r+i-1})|\le6\varepsilon_m+7\varepsilon_V+2^{-\varepsilon_0H/2}+2MQ\,\varepsilon_V .
\]
We sum over $1\le i\le3\ell_x$, and property~(iv) relates $V(B_r)$ to $0$ and $V(B_{r+3\ell_x})$ to $\gamma$, each within $\varepsilon_b$:
\[
 |\gamma|\le2\varepsilon_b+3\ell_x\bigl(6\varepsilon_m+7\varepsilon_V+2^{-\varepsilon_0H/2}+2MQ\,\varepsilon_V\bigr).
\]
Each term on the right is at most $2^{-n^{\Omega(1)}}$: $\varepsilon_m=2^{-\lfloor\omega/2\rfloor^{\Omega(1)}}$ with $\lfloor\omega/2\rfloor\ge n^{1/5}$; $2MQ\,\varepsilon_V=2^{O(H)-\Omega(\ell_x^2)}$; $2^{-\varepsilon_0H/2}\le2^{-n^{1/3}}$; and $\varepsilon_b=2^{-n^{\Omega(1)}}$. The factor $3\ell_x$ is polynomial in $n$. So $|\gamma|\le2^{-n^\xi}$ for a constant $\xi>0$ and all large $z$. The constants in these bounds depend on $\nu$ and on the construction, not on the family, so $\xi$ does not depend on the family. \qedhere
\end{proof}

\subsection{Other noise rates and a shorter argument}\label{sec:tcf-variants}

This subsection has two remarks. The first says how the proof of Theorem~\ref{thm:tcf-modes} adapts to other noise rates, each under its own hypothesis. The second shows that a stronger sample hypothesis gives the worst-case hardness premise of a shorter argument, and explains how that argument uses the sample exponent. No result of this paper depends on either remark.

\begin{remark}[Other noise rates]\label{rem:tcf-rates}\leanref{rem:tcf-rates}
Fix integers $0<a<q$ and put $\delta=a/q$, $n=2^{qz}$, $p=2^{-az}=n^{-\delta}$ and $H_\delta=np/\log n=n^{1-\delta}/\log n$. In place of Assumption~\ref{ass:q-lpn}, assume that $\LPNt{n^{-\delta}}{n^b}{2^{\alpha H_\delta}}{2^{-\alpha H_\delta}}$ holds as $z\to\infty$, against $\mathcal T$, for a constant $\alpha>0$ and an integer $b$ with $b-1>24/(\alpha\ln 2)$ and $qb\ge C_*(q)$. Here we assume Theorem~7.3(b) of~\cite{Note22} at $q$, with sample exponent $C_*(q)$ and conclusion~(d) only, in the form of its Theorem~7.6 for quantum tests with our gates and classical advice. Assume Hypotheses~\ref{hyp:N128} and~\ref{hyp:N132} as before. Then the conclusion of Theorem~\ref{thm:tcf-modes} holds at these dimensions for Construction~\ref{con:tcf} with the choices below.

\emph{Obfuscation.} In Lemma~\ref{lem:q-OQ-premise} project onto $2^{C_*(q)z}=n^{C_*(q)/q}\le n^b$ samples. The rate $2^{-az}$ is rational and at most $2^{-z}$. The ratio $\alpha H_\delta/2^{\lfloor z/2\rfloor}$ tends to infinity since $q-a\ge1$, so the level comparison holds for large $z$ even with the constant factor in the test size from changing the gate basis. Lemma~\ref{lem:tcf-obf} then gives the same bounds.

\emph{Generator.} In Lemma~\ref{lem:tcf-noise} the tail bound becomes $2^{4n}2^{-azn/4}\le2^{-n}$ for $az\ge20$. The rounding bound is unchanged and the dyadic masses have a common denominator $2^{4naz}$. For seed length $k$ in Lemma~\ref{lem:tcf-prg}, take the largest $n=2^{qz}$ with $4n^2+3n\le k$, using the same short-seed rule when no such $n$ with $az\ge20$ fits. Since $k<4(2^q n)^2+3\cdot2^q n$, the chosen $n$ is $\Theta(\sqrt k)$. Thus $\alpha H_\delta=\Theta(k^{(1-\delta)/2}/\log k)$, which exceeds $k^{(1-\delta)/3}$ by a factor tending to infinity. The polynomial-size preprocessing and the $k$ comparisons of Lemma~\ref{lem:tcf-prg} therefore give level $k^{(1-\delta)/3}$ for large $k$, with the two noise errors still at most $2^{-n}+2^{-0.64n}$ per comparison.

\emph{The remaining primitives.} Apply clause~(P) of \Hyp{hyp:N128} with exponent $(1-\delta)/3$, and let $\epsilon_\Pi$ be the resulting permutation exponent. Choose an integer
\[
 B\ge \max\{6,4/(1-\delta),1/\epsilon_\Pi\},\qquad c=1/(4B),\qquad C>2/c
\]
with $C$ an integer. In Lemma~\ref{lem:tcf-prf}, for lists and tests of size at most $2^{k^{1/B}}$, the added size is at most $2^{k^{1/B}}\poly(k)$ and the loss for a list of length $s$ is at most $s\poly(k)2^{-k^{(1-\delta)/3}}\le s2^{-2k^{1/B}}$. Here $1/B\le(1-\delta)/4<(1-\delta)/3$. In Lemma~\ref{lem:tcf-member}, $\ell_G^{(1-\delta)/3}\ge(\log k)^2$ by the choice of $B$. Lemma~\ref{lem:tcf-perfect} keeps $d_\star=O((\log k)^{4B-1})=o(k^{1/B})$. Its list of $2^{d_\star}$ inputs and its tests of size $2^{k^c}+c_{\mathcal T}2^{d_\star}\poly(k)$ fit the new bound. Its loss $2^{d_\star}(2\cdot2^{-2k^{1/B}}+2^{-v(k)})$ is at most $2^{-k^c}$ for large $k$. These primitives meet Definition~\ref{def:N128-setting}(a) with $c=1/(4B)$.

\emph{The test.} At $k'=\ell_x^{\lceil2/c\rceil}$ we have $(k')^{1/B}=\ell_x^8$. This covers both the list and the $2^{O(\ell_x)}$ test of Lemma~\ref{lem:tcf-test-ends}, with loss at most $2^{\ell_x-2\ell_x^8}\le2^{-\ell_x^2}$ for large $\ell_x$. It also covers the single-point comparisons in Lemmas~\ref{lem:tcf-retry} and~\ref{lem:tcf-label}, including tests of size $2^{\ell_x^2}$ for the random additions. In Lemma~\ref{lem:tcf-mixture}, the quasi-polynomial reduction fits below $2^{u^{1/B}}$ uniformly for $u\ge n^{\epsilon_u}$, and the generator comparison costs at most $2\cdot2^{-u^{(1-\delta)/3}}\le2\cdot2^{-u^c}$. Thus Proposition~\ref{prop:tcf-test} gives the same bounds in terms of $B,c,C$.

\emph{The rounds.} Parts~(a)--(d) of Lemma~\ref{lem:tcf-one-par} use $pn/\log n=H_\delta$, $p\to0$, and $\sqrt{H_\delta}+\log n=o(H_\delta)$. In part~(e) we have $\lfloor\omega/2\rfloor\ge n^{(1-\delta)/3}$ for large $n$ since $\omega=\Theta(\sqrt{H_\delta})$. Also $pt^2/m\le n^{2-\delta-b}\to0$, so Lemma~\ref{lem:tcf-weight}(b) applies. The rank sampler and matching circuit of Lemma~\ref{lem:tcf-fixed-rank} use at most $O(n+H_\delta^3)$ gates and inputs. For $\delta\ge5/12$ this is $o(n^{7/4})$. For $\delta<5/12$ use the bound $n^3$, since $H_\delta^3=o(n^3)$, and increase the bound $n^2$ for compositions of these samplers and matching circuits to $n^4$. A constant number of calls and arithmetic on $O(\psi+\omega)$ bits fit this allowance. Choose $s_{\mathrm{tr}}$ with the new generator's circuit bound and, when $\delta<5/12$, with $s_L(n)=n^4$.

In Lemmas~\ref{lem:tcf-instance} and~\ref{lem:tcf-round}, $H_\delta=o(n)$ keeps the statistical error $2^{-(\tau_1-3)n/3}$ below $2^{-\alpha H_\delta-1}$ for large $n$. The test of quasi-polynomial size fits below $2^{\alpha H_\delta}$. The bound for $2MQ$ rounds is therefore $2^{-\varepsilon_0H_\delta/2}+2MQ\,\varepsilon_V$, with $2MQ\le2^{O(H_\delta)}$. The first term is at most $2^{-n^{(1-\delta)/2}}$ and the second at most $2^{-n}$ for large $n$. Property~(iii) gives $\varepsilon_m\le2^{-n^{(1-\delta)c/6}}$ and property~(iv) gives $\varepsilon_b\le2^{-n^{Cc^2/3}}$. The sum in the proof of Theorem~\ref{thm:tcf-modes} gives the claimed bound with $\xi=\tfrac12\min\{(1-\delta)c/6,Cc^2/3\}$.

\emph{External parameter.} With the same formula for $z(\lambda)$ and $n=2^{qz}$, the proof of Lemma~\ref{lem:tcf-params} uses $\log n=qz$. In particular the cost is $2^{O((qz)^{4B-1})}=2^{o(\log\lambda)}$, and $2^{-n^\xi}$ is negligible in $\lambda$.
\end{remark}

\begin{remark}[A shorter argument under a stronger hypothesis]\label{rem:tcf-short}\leanref{rem:tcf-short}
Under a stronger sample hypothesis we can derive the worst-case hardness premise of Proposition~9.1 of~\cite{Note128} for polynomial-size tests.

Note~128 calls a problem \emph{hard in the worst case} if for every polynomial $f$ and all sufficiently large $u$, no circuit of size $f(u)$ solves it on all instances of size at most $u$~\cite[Definition~6.1]{Note128}. Statistical Difference is the promise problem of deciding whether the output distributions of two given circuits with the same number of output bits have statistical distance at most $1/3$ or at least $2/3$; it is complete for $\mathsf{SZK}$~\cite{SahaiVadhan03}. Proposition~9.1 of~\cite{Note128} says that if $\mathsf{SZK}$ is hard in the worst case, then its obfuscated pairs with a common image and with disjoint images are indistinguishable by tests of polynomial size, under its standing primitive assumptions. Section~12 of~\cite{Note128} extends this to quantum tests; there a quantum circuit solves an instance if it is correct with probability at least $2/3$.

Suppose that the hypothesis of Assumption~\ref{ass:q-lpn} holds with one constant $\alpha$ for every fixed sample exponent, with a threshold on $z$ that may depend on the exponent. This is stronger than Assumption~\ref{ass:q-lpn}, which fixes one exponent. Suppose also that, for a constant $a$ and infinitely many $u$, circuits of size $u^a$ decide Statistical Difference on every promised instance of size at most $u$. Choose a large constant $K$ after $a$ and $\alpha$. Put $\ell_{\rm bl}=\lceil K\log n\rceil$ and $t'=\lceil4n/\ell_{\rm bl}\rceil$, and use $t'2^{\ell_{\rm bl}}\le n^{K+1}$ samples in $t'$ blocks of $2^{\ell_{\rm bl}}$. A selector $\mathbf r$ picks one uniform sample from each block. From an instance $(\mathbf A,\mathbf y)$, form the two circuits that, for $\beta=0$ and $\beta=1$, output $\lceil2^{C_0H/K}\rceil$ independent copies of $(\mathbf A^\top\mathbf r,\langle\mathbf y,\mathbf r\rangle\oplus\beta)$, for a large absolute constant $C_0$.
\begin{itemize}
\item For uniform $\mathbf y$, the selector has $t'\ell_{\rm bl}\ge4n$ bits of entropy, so each copy is within $\frac12\cdot2^{(n+1-4n)/2}$ of uniform in expectation. Adding over copies and using Markov's inequality, the two output laws are at distance below $1/3$, except with exponentially small probability over $(\mathbf A,\mathbf y)$.
\item For noisy $\mathbf y$, every block has at most $2p\cdot2^{\ell_{\rm bl}}$ noisy samples, except with probability at most $t'\exp(-p2^{\ell_{\rm bl}}/3)$. Then each parity, after subtracting $\langle\mathbf s,\mathbf A^\top\mathbf r\rangle$, has sign bias at least $(1-4p)^{t'}\ge2^{-O(H/K)}$. A majority vote that knows $\mathbf s$ recovers $\beta$ except with probability $o(1)$, by Hoeffding's inequality, so the two output laws are at distance above $2/3$.
\end{itemize}
The two circuits are written from $(\mathbf A,\mathbf y)$ alone, with total size at most $2^{C_1H/K}$ for an absolute constant $C_1>C_0$ and large $n$. For each $u$ in the infinite set, take the largest $n=2^{2z}$ with $2^{C_1H/K}\le u$. From one such $n$ to the next, $H$ grows by the factor $2z/(z+1)<2$, so $\log u<2C_1H/K$. The decider then tells the two LPN laws apart with constant advantage and size $2^{O(aH/K)}$, which is less than $2^{\alpha H}$ once $K$ is large compared with $a/\alpha$. This contradicts the hypothesis at the sample exponent $K+1$. So Statistical Difference is hard in the worst case. The same comparison applies to quantum deciders with bounded error under the quantum form of the hypothesis.

Applying Proposition~9.1 to Construction~\ref{con:tcf} with a single obfuscation of imperfect correctness remains open here. In the notation of the note, its Section~9 uses $N\ge n^2$ and further polynomial size bounds, and its Section~6.3 assumes perfect correctness. The construction here uses $\ell_y=6\ell_x$, so that application would require a comparison in a different length regime and with a correctness error.

The proof of Theorem~\ref{thm:tcf-modes} is careful about the sample exponent for two reasons. First, the argument above uses $n^{K+1}$ samples, with $K$ growing with the exponent $a$ of the decider, so it needs the hypothesis at every sample exponent; Assumption~\ref{ass:q-lpn} gives one. Second, it rules out only deciders of size polynomial in $u$. A decider of size $2^{(\log u)^c}$ with $c>1$ would have size about $2^{(C_1H/K)^c}$, which exceeds $2^{\alpha H}$ for every fixed $K$. The keys of Theorem~\ref{thm:Q-tcf} are correct on every random tape (Lemma~\ref{lem:tcf-perfect}), and at the external parameter of Section~\ref{sec:tcf-primitives} a test of polynomial size in $\lambda$ has size quasi-polynomial in $n$. The proof of Theorem~\ref{thm:tcf-modes} covers such tests: the four scores drawn in one LPN comparison have size $2^{(\log n)^{O(1)}}$, which is below $2^{\alpha H}$, for one fixed $b$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:Q-tcf}}\label{sec:tcf-proof}

We prove both statements of the theorem at once, for a class $\mathcal T$. For the first statement $\mathcal T$ is the class of classical circuits. We use Assumption~\ref{ass:q-lpn} against classical circuits, the classical part of \Hyp{hyp:OQ} (the rate theorem of~\cite{Note22} with conclusion~(d)), and \Hyp{hyp:N132}. For the second statement $\mathcal T$ is the class of quantum tests with classical advice, and we use the assumption against such tests, both parts of \Hyp{hyp:OQ}, and \Hyp{hyp:N132}, which is classical and is used only for correctness. In both cases Theorem~\ref{thm:N128} gives the clauses of \Hyp{hyp:N128}.

\begin{proof}[Proof of Theorem~\ref{thm:Q-tcf}]
Under these hypotheses the lemmas of Section~\ref{sec:tcf-primitives} hold for $\mathcal T$, and Construction~\ref{con:tcf} is defined. We show the properties of Definition~\ref{def:tcf}.

\emph{Efficiency.} By Lemma~\ref{lem:tcf-params}(a), key generation, evaluation and inversion are uniform algorithms that take time polynomial in $\lambda$. Key generation draws uniform keys and nothing else.

\emph{Exact branches.} By Lemma~\ref{lem:tcf-every-key}, for every $\lambda$ and every random tape the two branches are injective, the trapdoor inverts each branch on its image and rejects off it, the images are equal in mode~$0$ and disjoint in mode~$1$. If exactly $\lambda$ input bits are required, use Remark~\ref{rem:tcf-input-length}.

\emph{Mode hiding.} Let $A=(A_\lambda)_\lambda$ be an adversary in $\mathcal T$ whose size is at most a polynomial $p(\lambda)$. By Lemma~\ref{lem:tcf-params}(b), $p(\lambda)\le2^{(\log n)^{4B+1}}$ for all large $\lambda$, where $n=n(\lambda)$. For $\lambda\ge\lambda_0$ the public keys of modes~$0$ and~$1$ are distributed as $\tcfP(\tcfSame)$ and $\tcfP(\tcfDisj)$ at dimension $n$, and these depend on $\lambda$ only through $n$. Theorem~\ref{thm:tcf-modes}, with $\nu=4B+1$, gives a constant $\xi>0$ such that every family $(D_z)_z$ of tests in $\mathcal T$, with $D_z$ of size at most $2^{(\log n)^{4B+1}}$ at $n=2^{2z}$, distinguishes the public keys of the two modes at dimension $n$ with advantage at most $2^{-n^\xi}$ for all large $z$. For each large $z$ only finitely many $\lambda$ satisfy $z(\lambda)=z$, and we let $D_z$ be one of the corresponding $A_\lambda$ with the largest advantage. So the advantage of $A_\lambda$ is at most $2^{-n(\lambda)^\xi}$ for all large $\lambda$, and this is negligible by Lemma~\ref{lem:tcf-params}(c).

\emph{Claws.} Let $\mathcal{A}=(\mathcal{A}_\lambda)_\lambda$ be an adversary in $\mathcal T$ that outputs a string, of size at most a polynomial $p(\lambda)$, and let $\varepsilon(\lambda)$ be the probability that it finds a claw for a key of mode~$0$. Proposition~\ref{prop:tcf-claws} gives tests $D_\lambda\in\mathcal T$ of size at most $p(\lambda)+c_1(|pk|+s_{\mathrm{chk}}(\lambda))$, which is polynomial in $\lambda$ by Lemma~\ref{lem:tcf-params}(a), with advantage exactly $\varepsilon(\lambda)$ between public keys of the two modes. By mode hiding, $\varepsilon$ is negligible.

So $(\tcfGen,\Eval,\tcfInv)$ is a dual-mode trapdoor claw-free family secure against $\mathcal T$. With $\mathcal T$ the class of classical circuits this is the first statement of Theorem~\ref{thm:Q-tcf}, and with $\mathcal T$ the class of quantum tests with classical advice it is the second. The family built for $\mathcal T=\mathcal Q$ is also secure against classical circuits: a classical circuit with $s$ gates and one output bit, put in front of the test that outputs its one input bit, is a test in $\mathcal Q$ of size at most $4(s+1)+c_0$, where $c_0$ is the size of that test, with the same acceptance probabilities (Section~\ref{sec:q-model}, with $c_{\mathcal Q}=4$), so mode hiding against $\mathcal Q$ gives mode hiding against classical circuits, and then Proposition~\ref{prop:tcf-claws}, with $\mathcal T$ the class of classical circuits, gives claw-freeness against them.
\end{proof}

\providecommand{\qbits}{\{0,1\}}
\providecommand{\qObf}{\mathcal O^\star}
\providecommand{\qQP}{\operatorname{QP}}
\providecommand{\qE}{\mathbb E}
\newcommand{\qmEv}{\mathsf{Ev}}
\newcommand{\qmGen}{\mathsf{Gen}}
\newcommand{\qmInv}{\mathsf{Inv}}
\newcommand{\qmP}{\mathcal P}
\newcommand{\qmU}{\mathcal U}
\newcommand{\Smid}{S_{\mathrm{mid}}}
\newcommand{\qmout}{\mathrm{out}}
\newcommand{\qmobf}{\mathrm{obf}}

\section{The dual-mode family and mode hiding}\label{sec:q-modes}

This section builds the dual-mode trapdoor family that the quantum FHE scheme of Section~\ref{sec:qfhe} uses, and proves that its two modes are hard to tell apart. A public key is a perfectly correct obfuscation of a program that evaluates two injective branches. The program is built from obfuscated permutations, as in the note on lossy trapdoor functions from obfuscation and worst-case hardness~\cite{Note128}, in the manner of Shmueli and Zhandry~\cite{SZ25}. In the common-image mode (mode~$0$) the two branches have the same image, and in the disjoint mode (mode~$1$) their images are disjoint.

Section~\ref{sec:qfhe} uses the family only through Definition~\ref{def:dm} and Proposition~\ref{prop:q-modes} below, and it uses the other primitives of this section only through Lemmas~\ref{lem:q-gen}, \ref{lem:q-prf} and~\ref{lem:q-perfect}. A reader who takes these statements as given can go on to Section~\ref{sec:qfhe}.

Throughout the section a \emph{test} is a member of the class $\mathcal Q$ of quantum tests with classical advice (Definition~\ref{def:q-test}): a quantum circuit on a classical input with a classical output bit, whose gates come from the fixed finite set $\mathcal G$ and whose number of gates and of ancillary qubits are at most its size. A test family has size $\qQP(n)$ if its size is at most $2^{(\log n)^{C}}$ for a constant $C$ (Section~\ref{sec:q-model}). Assumption~\ref{ass:q-lpn}, \Hyp{hyp:N128} and the other statements against a class of tests are always meant against $\mathcal Q$. A primitive is secure \emph{at level~$a$} if every test of size at most $2^a$ has advantage at most $2^{-a}$ against it (Section~\ref{sec:q-imports}).

\begin{proposition}[Mode hiding]\label{prop:q-modes}\leanref{prop:q-modes}
Assume Assumption~\ref{ass:q-lpn} against quantum tests with classical advice, and Hypotheses~\ref{hyp:OQ}, \ref{hyp:N128} and~\ref{hyp:N132}. Let $\beta\ge24$ be the integer fixed in Section~\ref{sec:q-prims}. For $n=2^{2z}$, consider the family of Construction~\ref{con:q-family} at parameter~$n$.
\begin{enumerate}[label=(\alph*)]
\item For a constant $z_0$, its restriction to the parameters $n=2^{2z}$ with $z\ge z_0$ is a dual-mode trapdoor family in the sense of Definition~\ref{def:dm}, at parameter $t=n$; part~(b) bounds its mode gap. Its branches map $\qbits^{\ell_x}$ to $\qbits^{\ell_y}$, where $\ell_x=n^\nu$ for a fixed integer $\nu$ and $\ell_y$ is a fixed polynomial in $n$. Its algorithms take time at most $2^{O((\log n)^{\beta-1})}$, and its public keys, trapdoors and tapes have at most this length.
\item For every constant $C_{\mathcal A}\ge1$ there is a constant $\varepsilon>0$ such that, for all large $z$, every quantum test with classical advice of size at most $2^{(\log n)^{C_{\mathcal A}}}$ distinguishes the public key of mode~$0$ from the public key of mode~$1$ with advantage at most $2^{-n^{\varepsilon}}$.
\end{enumerate}
In particular, the mode gap is $2^{-n^{\Omega(1)}}$ against every test family of size $\qQP(n)$.
\end{proposition}

\paragraph{How the section is organized.} Section~\ref{sec:q-prims} derives the primitives from Assumption~\ref{ass:q-lpn}, \Hyp{hyp:OQ} and \Hyp{hyp:N128}, and fixes the constants $B$, $\beta$, $c$ and $\delta$. Section~\ref{sec:q-perfect} turns the obfuscator of \Hyp{hyp:OQ}, which errs on a small fraction of its coins, into one that is correct on every tape (Lemma~\ref{lem:q-perfect}). This is where \Hyp{hyp:N132} enters, and where we prove its premise from the security of a generator against quantum tests. Section~\ref{sec:q-pair} defines the family and proves part~(a).

The rest of the section proves part~(b). Fix a test $\mathcal A$ and let $\gamma$ be its signed gap between the two modes. Section~\ref{sec:q-stat} turns $\mathcal A$ into a number $V(X)$ attached to every small sampler $X$ (Lemma~\ref{lem:q-test}). It is close to $0$ for a sampler with few outputs and close to $\gamma$ for a sampler with many outputs, and it changes little when the law of $X$ changes in two specific ways. So it suffices to go from a sampler with few outputs to one with many in steps that each change $V$ by little. Sections~\ref{sec:q-selector} to~\ref{sec:q-finish} do this, one output bit at a time. Dense LPN enters through a selector that turns noisy samples into a slightly biased bit (Lemma~\ref{lem:q-selector}), and a single comparison with LPN moves many pairs of masses at once (Lemma~\ref{lem:q-round}). There are superpolynomially many such comparisons, and the explicit gap $2^{-\alpha\sqrt n/\log n}$ of Assumption~\ref{ass:q-lpn} pays for all of them. The proof of Proposition~\ref{prop:q-modes} ends Section~\ref{sec:q-finish}. It uses no assumption about statistical zero knowledge.

\subsection{Primitives secure against quantum tests}\label{sec:q-prims}

We need four primitives that are secure against tests: an obfuscator that may err on a small fraction of its coins, a length-doubling generator, puncturable pseudorandom functions, and permutations whose keys can hide one adjacent swap. All their algorithms are classical, and in every security proof below the challenge is a classical string. A reduction computes a classical string from the challenge, possibly with fixed classical data as advice, and applies the given test to it. By Section~\ref{sec:q-model}, the class $\mathcal Q$ is closed under putting a classical circuit in front (Section~\ref{sec:prf}), with the constant $c_{\mathcal Q}=4$. So the reduction is again a test, whose size is that of the given test plus $c_{\mathcal Q}$ times the number of gates and output bits of the classical computation. We use this remark throughout without repeating it.

\begin{lemma}[Obfuscation with a small correctness error]\label{lem:q-obf}\leanref{lem:q-obf}
Assume Assumption~\ref{ass:q-lpn} and \Hyp{hyp:OQ}. There are uniform classical polynomial-time algorithms $\Obf$ and $\qmEv$, and a polynomial $m_{\Obf}$, with the following properties for all large $v$. The obfuscator takes a circuit $C$ of total size at most $v$ and coins $r\in\qbits^{m_{\Obf}(v)}$, and outputs $\Obf(1^v,C;r)$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Correctness.} For all coin strings $r$ but a fraction $2^{-v}$, $\qmEv(\Obf(1^v,C;r),x)=C(x)$ for every circuit $C$ of total size at most $v$ and every input $x$ of $C$.
\item \emph{Security.} Let $C_0$ and $C_1$ be circuits of total size at most $v$, with the same numbers of inputs and of outputs, such that $C_0(x)=C_1(x)$ for every $x$. Then every test of size at most $2^{v-1}$ distinguishes $\Obf(1^v,C_0)$ from $\Obf(1^v,C_1)$ with advantage at most $2^{-v}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:q-OQ-premise} with $\mathcal T=\mathcal Q$, conclusion~(d) of~\cite[Definition~7.1]{Note22} holds against $\mathcal Q$: there is a polynomial-time obfuscator in the plain model, for descriptions with $\lambda$ inputs, gates and outputs, that is $2^\lambda$-secure against tests and, for all but a fraction $2^{-\lambda}$ of its coins, is correct on all descriptions and inputs.

Let $\Obf$ be the obfuscator that Lemma~\ref{lem:padding} builds from it at $\lambda=v$, and let $\qmEv$ evaluate the circuit it outputs. The correctness part of that proof gives~(a): a correct coin string of the note's obfuscator is correct for every description at once. Its security part composes the test with the classical map $\Theta_{v,l,m}$, computed by $\poly(v)$ gates. A test of size $2^{v-1}$ thus becomes one of size at most $2^{v-1}+c_{\mathcal Q}\poly(v)\le2^v$, and its advantage is at most $2^{-v}$, which gives~(b).
\end{proof}

The next generator is the source of all the other primitives. It spends part of its seed on the noise of an LPN sample, so it needs a sampler for that noise from few uniform bits, close to it in statistical distance.

\begin{lemma}[A length-doubling generator]\label{lem:q-gen}\leanref{lem:q-gen}
Assume Assumption~\ref{ass:q-lpn}. There is a uniform classical polynomial-time algorithm that computes maps $G_\kappa\colon\qbits^\kappa\to\qbits^{2\kappa}$ such that, for all large $\kappa$, $G_\kappa$ is $(2^{\kappa^{1/5}},2^{-\kappa^{1/5}})$-secure against tests (Definition~\ref{def:prg}).
\end{lemma}

\begin{proof}
\emph{A stretch of $n'$ bits.} Let $n'=2^{2z'}$ with $z'\ge20$, and $p'=2^{-z'}$. Let $\mathbf e'\in\F^{4n'}$ have independent entries, each $1$ with probability $p'$, and let $\mathbf e''$ be $\mathbf e'$ if its weight is at most $n'/4$, and $0$ otherwise. Then $\SD(\mathbf e',\mathbf e'')\le\Pr[\wt(\mathbf e')\ge n'/4]\le2^{4n'}p'^{\,n'/4}\le2^{-n'}$. List the strings of weight at most $n'/4$ by weight, and within one weight in lexicographic order. There are at most $2^{4n'H_2(1/16)}<2^{1.36n'}$ of them, where $H_2$ is the binary entropy function. A string of weight $j$ has probability $(2^{z'}-1)^{4n'-j}2^{-4z'n'}$ under $\mathbf e'$, and the zero string also gets the moved mass. Let $E\colon\qbits^{2n'}\to\F^{4n'}$ map an integer $q<2^{2n'}$ to the string whose interval of cumulative probability contains $q2^{-2n'}$. Each interval contains its length times $2^{2n'}$ grid points, up to one, so $\SD(E(U_{2n'}),\mathbf e'')\le2^{1.36n'-2n'}$. The probabilities are rationals of $O(z'n')$ bits, and the cumulative probability of a string is a sum over the smaller weights plus its rank within its weight times one probability. A binary search over the weights and an unranking by binomial coefficients compute $E$ in time polynomial in $n'$.

Let $g_{n'}(\mathbf A,\mathbf s,q)=(\mathbf A,\mathbf A\mathbf s+E(q))$, for $\mathbf A\in\F^{4n'\times n'}$, $\mathbf s\in\F^{n'}$ and $q\in\qbits^{2n'}$. It maps $4n'^2+3n'$ bits to $4n'^2+4n'$ bits. Since $4n'\le n'^b$, Assumption~\ref{ass:q-lpn} at dimension $n'$ (reading the first $4n'$ samples) and the two distances above show that tests of size $2^{\alpha H'}-\poly(n')$, where $H'=\sqrt{n'}/\log n'$, distinguish $g_{n'}(U)$ from uniform with advantage at most $\varepsilon_{n'}=2^{-\alpha H'}+2^{-n'}+2^{-0.64n'}$, for large $n'$.

\emph{From $\kappa$ bits to $2\kappa$ bits.} For $\kappa<4^{41}+3\cdot4^{20}$ let $G_\kappa(x)=x\Vert x$; the lemma claims nothing at these $\kappa$. For larger $\kappa$, let $n'$ be the largest power of four with $4n'^2+3n'\le\kappa$; then $n'\ge4^{20}$, so $z'\ge20$. Then $64n'^2+12n'>\kappa$, so $n'\ge\sqrt\kappa/9$. Let $g'_\kappa\colon\qbits^\kappa\to\qbits^{\kappa+1}$ apply $g_{n'}$ to the first $4n'^2+3n'$ bits, keep the first $4n'^2+3n'+1$ bits of the result, and append the remaining input bits unchanged. Let $x_0$ be the seed, and for $1\le i\le\kappa$ write $g'_\kappa(x_{i-1})=(x_i,y_i)$ with $y_i$ a bit. Put $G_\kappa(x_0)=(x_\kappa,y_1,\dots,y_\kappa)$. In the hybrid $\mathcal H_i$, the first $i$ applications of $g'_\kappa$ return fresh uniform strings. Consecutive hybrids differ in one application of $g'_\kappa$ to a uniform input, followed by a classical computation of $\poly(\kappa)$ gates, with the earlier fresh bits fixed as advice. So $G_\kappa$ is $(2^{\alpha H'}-\poly(\kappa),\kappa\varepsilon_{n'})$-secure. Since $H'\ge\kappa^{1/4}/(3\log\kappa)$, this gives the lemma for large $\kappa$.
\end{proof}

\begin{lemma}[Puncturable pseudorandom functions]\label{lem:q-prf}\leanref{lem:q-prf}
Assume Assumption~\ref{ass:q-lpn}. Let $\ell_{\mathrm{in}}(\kappa)$, $\ell_{\mathrm{out}}(\kappa)$ and $s(\kappa)\ge1$ be polynomials, and let $\PRF$ be Construction~\ref{con:ggm} with the generator $G_\kappa$ of Lemma~\ref{lem:q-gen} and seed length $\kappa$. Let $B_1>5$ be a constant. For all large $\kappa$, every test of size at most $2^{\kappa^{1/B_1}}$ has advantage at most $2^{-\kappa^{1/B_1}}$ in distinguishing the values of $\PRF(K,\cdot)$ at $s(\kappa)$ distinct fixed inputs from uniform, and in distinguishing $(K_S,(\PRF(K,x))_{x\in S})$ from $(K_S,\U)$ for a set $S$ of $s(\kappa)$ inputs.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:trees}, parts~(b) and~(c), to the class of tests, with $t=2^{\kappa^{1/5}}$ and $\varepsilon=2^{-\kappa^{1/5}}$ from Lemma~\ref{lem:q-gen}. Since $G_\kappa$ has a circuit of $\poly(\kappa)$ gates and $2^b\le2\ell_{\mathrm{out}}/\kappa+1$, the quantity $\sigma$ of that lemma is polynomial in $\kappa$. So $t-c_{\mathcal Q}\sigma\ge2^{\kappa^{1/B_1}}$ and the losses $(2s\ell_{\mathrm{in}}+s(2^b-1))\varepsilon$ are at most $2^{-\kappa^{1/B_1}}$ for large $\kappa$.
\end{proof}

Every set at which this section punctures a key is non-empty: it is a single point, in Lemmas~\ref{lem:q-perfect} and~\ref{lem:q-test} and in Section~\ref{sec:q-add}.

\begin{lemma}[Permutations with a hidden adjacent swap]\label{lem:q-perm}\leanref{lem:q-perm}
Assume Assumption~\ref{ass:q-lpn} and \Hyp{hyp:N128}. Use the permutations of clause~(P) of \Hyp{hyp:N128} with the generator $G_\kappa$ of Lemma~\ref{lem:q-gen}. There is a constant $a_P>0$ such that the following hold for all large $\kappa$, every $\ell_\Pi\le\kappa$ and every adjacent transposition $\tau=(y\ \,y{+}1)$ of $\qbits^{\ell_\Pi}$, with strings read as integers. A uniform key $K$, of length polynomial in $\kappa$, defines a permutation $\Pi_K$ of $\qbits^{\ell_\Pi}$. An algorithm computes from $K$ and $\tau$ two keys $K^{\tau,0}$ and $K^{\tau,1}$. One deterministic evaluation algorithm computes $\Pi_K$ and its inverse from $K^{\tau,0}$, and $\tau\circ\Pi_K$ and its inverse from $K^{\tau,1}$, on every input and for every key. These algorithms are classical and run in time polynomial in $\kappa$. For uniform $K$, every test of size at most $2^{\kappa^{a_P}}$ distinguishes $K^{\tau,0}$ from $K^{\tau,1}$ with advantage at most $2^{-\kappa^{a_P}}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:q-gen}, $G_\kappa$ is computed by one algorithm in time polynomial in $\kappa$ and is $(2^{\kappa^{1/5}},2^{-\kappa^{1/5}})$-secure against $\mathcal Q$ for all large $\kappa$. So clause~(P) applies with $a=1/5$: to the construction of Shmueli and Zhandry~\cite[Construction~48, with the merge of Construction~45]{SZ25} at parameter $\kappa$, with the length-tripling generator that the clause builds from $G_\kappa$, the pseudorandom function of Construction~\ref{con:ggm} that the clause builds from $G_\kappa$, merge precision $3\kappa$, and the sampler of Lemma~\ref{lem:hypergeom} for the splits. Its parts~(i) and~(ii) are the lemma, with $a_P$ the constant $a'$ of the clause.
\end{proof}

\paragraph{Constants.} Fix an integer $B>5$ with $B\ge1/a_P$. By Lemmas~\ref{lem:q-gen} and~\ref{lem:q-prf} with $B_1=B$, and by Lemma~\ref{lem:q-perm}, the generator, the pseudorandom functions (for any fixed polynomial lengths and numbers of points) and the permutations are secure at level $\kappa^{1/B}$ for all large $\kappa$. Put
\[
 \beta=4B,\qquad c=\frac1{4B},\qquad\delta(\kappa)=2^{-\kappa^c}.
\]
So $\beta\ge24$ is an integer. Security at level $\kappa^{1/B}=\kappa^{4c}$ implies that tests of size $1/\delta(\kappa)$ have advantage at most $\delta(\kappa)$, which is $\delta(\kappa)$-indistinguishability in the sense of Definition~\ref{def:N128-setting}; the room between the two exponents absorbs the quasi-polynomial cost of our reductions. The constant $B$ must exceed five because the generator is secure at level $\kappa^{1/5}$ and the other losses are polynomial in $\kappa$ times its gap, and it must be at least $1/a_P$ because of the permutations.

\subsection{Perfect correctness on every tape}\label{sec:q-perfect}

The quantum FHE scheme evaluates obfuscated programs whose own key generation tapes are computed from addresses (Section~\ref{sec:q-program}), and it needs exact evaluation for every choice of those tapes; a union bound over the addresses is not available. We therefore turn the obfuscator of Lemma~\ref{lem:q-obf}, which errs on a fraction $2^{-v}$ of its coins, into one that is correct on every tape. Following~\cite{Note132}, we publish many obfuscations of the same circuit, with coins $F_K(i)\oplus T(i)$ for a pseudorandom function $F_K$ and a fixed table $T$, and evaluate by majority. The table is a seed-extending generator, which~\cite[Lemma~8.4]{Note132} computes from the truth table of any function without small classical circuits (\Hyp{hyp:N132}). Our function is membership in the image of the generator $G$. The next lemma shows that it has no small classical circuit, using the security of $G$ against quantum tests; this proves the premise of \Hyp{hyp:N132}.

\begin{lemma}[Membership in the image of the generator]\label{lem:q-member}\leanref{lem:q-member}
Assume Assumption~\ref{ass:q-lpn}. For $u\ge1$ let $\mathrm{mem}_u\colon\qbits^{2u}\to\qbits$ be the indicator function of the image of $G_u$ (Lemma~\ref{lem:q-gen}). For all large $u$, every classical circuit of gates of fan-in at most two that computes $\mathrm{mem}_u$ has more than $2^{u^{1/B}}$ gates.
\end{lemma}

\begin{proof}
Suppose that a classical circuit $C$ with $\sigma\le2^{u^{1/B}}$ gates computes $\mathrm{mem}_u$. Put $C$ in front of the test of size one that outputs its input bit. By the reversible simulation of Section~\ref{sec:q-model}, which writes the value of each gate of $C$ into a fresh qubit with NOT, CNOT and Toffoli gates, this gives a test in $\mathcal Q$, with no advice, of size at most $1+c_{\mathcal Q}(\sigma+1)$, which accepts $y$ with probability $\mathrm{mem}_u(y)$. It accepts every output of $G_u$, and it accepts a uniform string of $2u$ bits with probability $|\mathrm{im}\,G_u|\,2^{-2u}\le2^{-u}$. So its advantage is at least $1-2^{-u}$. Since $B>5$, its size is at most $2^{u^{1/5}}$ for large $u$, so Lemma~\ref{lem:q-gen} bounds its advantage by $2^{-u^{1/5}}<1-2^{-u}$, a contradiction.
\end{proof}

\paragraph{Setup.} Fix a polynomial $p_C(\kappa)$ that bounds the total size of the circuits to be obfuscated, and a polynomial $v(\kappa)\ge\max(\kappa,p_C(\kappa))$. Use $\Obf$ and $\qmEv$ of Lemma~\ref{lem:q-obf} at parameter $v=v(\kappa)$, and let $m_*=m_{\Obf}(v)$ be the length of their coins. For a circuit $C$ and an input $x$, let $E_{C,x}(r)=1$ if $\qmEv(\Obf(1^v,C;r),x)\ne C(x)$, and $E_{C,x}(r)=0$ otherwise. Let $F_K$ be the function of Lemma~\ref{lem:q-prf} with keys and inputs of $\kappa$ bits and outputs of $m_*$ bits. An index $i\in\qbits^{d}$ with $d\le\kappa$ is fed to it as $i0^{\kappa-d}$. The obfuscator, its evaluator and $F_K$ are uniform polynomial-time algorithms, so classical circuits for them have polynomially many gates. So there is an integer $b_*$ such that, for all large $\kappa$, $t_*=\kappa^{b_*}$ is at least $m_*$ and bounds the number of gates to compute $E_{C,x}(F_K(i0^{\kappa-d})\oplus u_{[m_*]})$ from $i$ and $u_{[m_*]}$, including the XOR gates in our basis, for all $C$, $x$, $K$ and $d\le\kappa$. Put $\kappa_0=\lceil\log\kappa\rceil^{2B}$.

Recall from \Hyp{hyp:N132} that $T\colon\qbits^{d}\to\qbits^{t}$ is a \emph{seed-extending pseudorandom generator for circuits of size $t$} if no classical circuit with at most $t$ gates distinguishes $(I,T(I))$ from $(I,U)$ with advantage more than $1/8$, for independent uniform $I\in\qbits^d$ and $U\in\qbits^t$~\cite[Definition~8.2]{Note132}; and that there is an integer $a_N$ such that, given $t\ge\ell\ge2$ and the truth table of a function from $\qbits^\ell$ to $\qbits$ whose classical circuits all have at least $t^{a_N}$ gates, one can compute in time $2^{O(\ell^2/\log t)}$ the truth table of such a generator, with seed length $d=O(\ell^2/\log t)$~\cite[Lemma~8.4]{Note132}.

\begin{lemma}[The table]\label{lem:q-table}\leanref{lem:q-table}
Assume Assumption~\ref{ass:q-lpn} and \Hyp{hyp:N132}. There are $d_*=O((\log\kappa)^{\beta-1})$ and an algorithm that computes, in time $2^{O((\log\kappa)^{\beta-1})}$, a seed-extending pseudorandom generator $T\colon\qbits^{d_*}\to\qbits^{t_*}$ for circuits of size $t_*$, for all large $\kappa$.
\end{lemma}

\begin{proof}
Compute the truth table of $\mathrm{mem}_{\kappa_0}$ on $\ell=2\kappa_0$ bits by evaluating $G_{\kappa_0}$ on all $2^{\kappa_0}$ seeds, in time $2^{O(\kappa_0)}$. By Lemma~\ref{lem:q-member}, for large $\kappa$, every classical circuit for $\mathrm{mem}_{\kappa_0}$ has more than $2^{\kappa_0^{1/B}}=2^{\lceil\log\kappa\rceil^2}$ gates. This exceeds $t_*^{a_N}=2^{a_Nb_*\log\kappa}$ for large $\kappa$, and $t_*\ge\ell\ge2$. So~\cite[Lemma~8.4]{Note132} applies with $t=t_*$ and the function $\mathrm{mem}_{\kappa_0}$, and gives $T$ with $d_*=O(\ell^2/\log t_*)$ in time $2^{O(\ell^2/\log t_*)}$. Here $\ell^2/\log t_*=4\lceil\log\kappa\rceil^{4B}/(b_*\log\kappa)=O((\log\kappa)^{\beta-1})$, and $2^{O(\kappa_0)}$ is within the same bound since $2B<\beta-1$. In particular $d_*\le\kappa$ for large $\kappa$.
\end{proof}

\paragraph{The obfuscator.} For a circuit $C$ of total size at most $p_C(\kappa)$ and a tape $K\in\qbits^\kappa$, let $\qObf(1^\kappa,C;K)$ be the list of the $2^{d_*}$ obfuscations
\[
 P_i=\Obf\bigl(1^v,C;\ F_K(i0^{\kappa-d_*})\oplus T(i)_{[m_*]}\bigr),\qquad i\in\qbits^{d_*},
\]
in increasing order of $i$, where $T(i)_{[m_*]}$ is the first $m_*$ bits of $T(i)$. Let $\qmEv^\star(P,x)$ evaluate every $P_i$ at $x$ and output the bitwise majority of the answers, with a tie giving $0$. Below a fixed threshold $\kappa_1$, chosen so that the estimates in the next proof hold for all $\kappa\ge\kappa_1$, let $\qObf$ output $C$ itself, padded to total size $v$, and let $\qmEv^\star$ evaluate it.

\begin{lemma}[Perfect correctness on every tape]\label{lem:q-perfect}\leanref{lem:q-perfect}
Assume Assumption~\ref{ass:q-lpn} against quantum tests with classical advice, \Hyp{hyp:OQ} and \Hyp{hyp:N132}. For every polynomial bound $p_C$ on total size, $(\qObf,\qmEv^\star)$ is a uniform classical obfuscator with the following properties.
\begin{enumerate}[label=(\alph*)]
\item \emph{Perfect correctness.} For every $\kappa$, every circuit $C$ of total size at most $p_C(\kappa)$, every tape $K$ and every input $x$, $\qmEv^\star(\qObf(1^\kappa,C;K),x)=C(x)$.
\item \emph{Cost.} Both algorithms take time $2^{O((\log\kappa)^{\beta-1})}$.
\item \emph{Security at level $\kappa^c$.} For all large $\kappa$, let $C_0$ and $C_1$ be circuits of total size at most $p_C(\kappa)$, with the same numbers of inputs and of outputs, such that $C_0(x)=C_1(x)$ for every $x$. Then every test of size at most $2^{\kappa^c}$ distinguishes $\qObf(1^\kappa,C_0)$ from $\qObf(1^\kappa,C_1)$, with uniform tapes, with advantage at most $\delta(\kappa)=2^{-\kappa^c}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Correctness.} Let $\kappa\ge\kappa_1$, and fix $C$, $x$ and $K$. The classical circuit $A(i,u)=E_{C,x}(F_K(i0^{\kappa-d_*})\oplus u_{[m_*]})$, on $i\in\qbits^{d_*}$ and $u\in\qbits^{t_*}$, has at most $t_*$ gates; it ignores all but the first $m_*$ bits of $u$. For each fixed $i$ the string $F_K(i0^{\kappa-d_*})\oplus U_{[m_*]}$ is uniform, so $\Pr[A(I,U)=1]\le2^{-v}$ by Lemma~\ref{lem:q-obf}(a). By Lemma~\ref{lem:q-table}, $\Pr[A(I,T(I))=1]\le2^{-v}+1/8<1/2$; this is the argument of~\cite[Lemma~8.5]{Note132}. But $\Pr[A(I,T(I))=1]$ is the fraction of indices $i$ such that $P_i$ errs at $x$. So more than half of the $P_i$ return the whole vector $C(x)$, and the bitwise majority is $C(x)$. This holds for all $K$, $C$ and $x$ at once, because $T$ does not depend on them. Below $\kappa_1$, correctness is that of the circuit itself.

\emph{Cost.} The table takes time $2^{O((\log\kappa)^{\beta-1})}$ by Lemma~\ref{lem:q-table}. There are $J=2^{d_*}$ row obfuscations, each of polynomial cost. Evaluation computes each row in polynomial time and counts the ones in each output column with a counter of $d_*+1$ bits. A counter update costs $O(d_*+1)$ gates, so counting one column costs $O(J(d_*+1))$ gates. The number of columns is polynomial in $\kappa$, and $d_*=O((\log\kappa)^{\beta-1})$, giving the stated time bound.

\emph{Security.} Fix $C_0$, $C_1$ and a test of size at most $2^{\kappa^c}$. Let $i_1<\dots<i_J$ be the row indices. For $b\in\{0,1\}$ and $0\le j\le J$, the hybrid $\mathcal H_{b,j}$ is $\qObf(1^\kappa,C_b;K)$, except that in rows $i_1,\dots,i_j$ an independent uniform string replaces $F_K(i0^{\kappa-d_*})$, still XORed with $T(i)_{[m_*]}$. We go from $\mathcal H_{0,0}$ to $\mathcal H_{1,0}$ in three kinds of steps.
\begin{enumerate}
\item From $\mathcal H_{b,j-1}$ to $\mathcal H_{b,j}$. The challenge is the key punctured at the single point $i_j0^{\kappa-d_*}$, with either the value there or a uniform string. The reduction puts the challenge string in row $i_j$, uniform strings in the earlier rows, and values computed from the punctured key in the later rows. By Lemma~\ref{lem:q-prf} with one point, the advantage is at most $2^{-\kappa^{1/B}}$.
\item In $\mathcal H_{b,J}$ the coins of all rows are independent and uniform, since XOR with a fixed string is a bijection. Change $C_0$ into $C_1$ one row at a time, with one challenge of Lemma~\ref{lem:q-obf}(b) in the current row and the other rows generated by the reduction. Each step costs at most $2^{-v}$.
\item From $\mathcal H_{1,J}$ back to $\mathcal H_{1,0}$ by steps of the first kind in reverse.
\end{enumerate}
Each reduction holds $T$ as advice and computes $J$ obfuscations, so its size is at most $2^{\kappa^c}+2^{O((\log\kappa)^{\beta-1})}\le2^{\kappa^{1/B}}\le2^{v-1}$ for large $\kappa$. Summing the $3J$ steps gives advantage at most $J(2\cdot2^{-\kappa^{1/B}}+2^{-v})\le3\cdot2^{d_*-\kappa^{1/B}}\le2^{-\kappa^c}$ for large $\kappa$, since $d_*=O((\log\kappa)^{\beta-1})$ and $\kappa^{1/B}=\kappa^{4c}$.
\end{proof}

Evaluation by $\qmEv^\star$ is a deterministic classical algorithm, so it can be carried out reversibly: compute all rows and the majority on fresh wires, add the answer into the target register, and uncompute. By Lemma~\ref{lem:q-perfect}(a) this maps $\qket{x}\qket{y}$ to $\qket{x}\qket{y\oplus C(x)}$ for every tape, so it acts correctly on superpositions too. Section~\ref{sec:qfhe} uses this.

\subsection{The two public-key distributions}\label{sec:q-pair}

We now define the family. Its parameter is the LPN dimension $n=2^{2z}$, and Section~\ref{sec:qfhe} uses it at two values of $n$. The lengths are polynomials in $n$, fixed in this order.
\begin{itemize}
\item Fix an integer $\nu>2/c=8B$. The branches have $\ell_x=n^\nu$ input bits. Section~\ref{sec:q-stat} splits an input $x$ as $x=z\Vert w$, with $\ell_z=\lceil\ell_x^{c/2}\rceil$ bits in $z$ and $\ell_w=\ell_x-\ell_z$ bits in $w$.
\item The polynomials $s_X(n)$, $s'_X(n)$ and $s_J(n)$ of Section~\ref{sec:q-stat} bound the components of the mixtures, the trials and the circuits built from them there. They depend only on the constructions of Sections~\ref{sec:q-stat} to~\ref{sec:q-finish}, not on any test.
\item The branches have $\ell_y$ output bits, where $\ell_y$ is a polynomial in $\ell_x$ with $\ell_y\ge\max(\ell_x^2,\ \ell_z+5\ell_x+1,\ \ell_x+s_J(n))$; it exists since $n\le\ell_x$. Put $s_m(n)=s_J(n)+2\ell_x+\ell_y$, a bound for the sizes of the middle circuits to which Section~\ref{sec:q-stat} applies \Hyp{hyp:N128}.
\item The size bound $\Smid$ is a polynomial in $\ell_x$ with $\Smid\ge\ell_x^2+\ell_y$, $\Smid\ge s_m(n)+1+\ell_x+\ell_y$ (so that the middle circuits compared there also have total size at most $\Smid$) and $\Smid\ge\poly(s_m(n))$ in the sense of Definition~\ref{def:N128-setting}(d). That polynomial depends only on the primitives of Lemma~\ref{lem:q-setting} below, which are fixed before $\Smid$.
\item The obfuscator and the permutations use the parameter $\kappa=\Smid^{8B}$, so that $\kappa^c=\Smid^2$ and $\delta(\kappa)=2^{-\Smid^2}$.
\end{itemize}
A \emph{middle circuit} is a circuit $\varphi$ on $\{0,1\}\times\qbits^{\ell_x}$, of size at most $\Smid$, with at most $\ell_y$ output bits. We write $[\varphi]_{\ell_y}$ for the circuit that pads its output on the right with zeros to $\ell_y$ bits; so $[[\varphi]_{\ell_y}]_{\ell_y}=[\varphi]_{\ell_y}$, and the last output bit of $[\varphi]_{\ell_y}$ is always zero if $\varphi$ has fewer than $\ell_y$ output bits. All middle circuits used below have fewer than $\ell_y$ output bits.

\begin{construction}[The dual-mode family]\label{con:q-family}\leanref{con:q-family}
Let $n=2^{2z}$, and let $\qObf$ be the obfuscator of Lemma~\ref{lem:q-perfect} at parameter $\kappa$, for a polynomial bound $p_C$ that covers the programs below and the padding in~\eqref{eq:N128-padding}. For a middle circuit $\varphi$ and keys $K_0,K_1,K_\qmout$ of the permutations of Lemma~\ref{lem:q-perm} at parameter $\kappa$, let $\pi_b=\Pi_{K_b}$ on $\qbits^{\ell_x}$ for $b\in\{0,1\}$ and $\sigma=\Pi_{K_\qmout}^{-1}$ on $\qbits^{\ell_y}$ (Lemma~\ref{lem:q-perm}), and let
\[
 E_\varphi(b,x)=\sigma\bigl([\varphi(b,\pi_b(x))]_{\ell_y}\bigr)\qquad(b\in\{0,1\},\ x\in\qbits^{\ell_x}),
\]
written as one circuit that contains the three keys and the evaluators of the permutations, padded to total size $p_C(\kappa)$. Append zero output wires to $\varphi$ before joining it to the output permutation, so $E_\varphi$ and $E_{[\varphi]_{\ell_y}}$ have the same gate list. Let $\qmP(\varphi)$ be the distribution of $\qObf(1^\kappa,E_\varphi;K_\qmobf)$ for independent uniform keys $K_0,K_1,K_\qmout$ and $K_\qmobf\in\qbits^\kappa$. The two modes use the middle circuits
\[
 \varphi_0(b,w)=w,\qquad\varphi_1(b,w)=w\Vert b\qquad(w\in\qbits^{\ell_x}).
\]
\begin{itemize}
\item \emph{Keys.} $\qmGen_n(\mu;r)$, for a mode $\mu\in\{0,1\}$ and a tape $r=(K_0,K_1,K_\qmout,K_\qmobf)$, outputs the public key $k=\qObf(1^\kappa,E_{\varphi_\mu};K_\qmobf)$ and the trapdoor $\mathit{td}=(\mu,K_0,K_1,K_\qmout)$.
\item \emph{Branches.} $f_{k,b}(x)=\qmEv^\star(k,(b,x))$ for $b\in\{0,1\}$ and $x\in\qbits^{\ell_x}$.
\item \emph{Inversion.} $\qmInv(\mathit{td},b,y)$, for $y\in\qbits^{\ell_y}$, computes $y'=\Pi_{K_\qmout}(y)$. If $\mu=0$ and $y'=w\Vert0^{\ell_y-\ell_x}$, or $\mu=1$ and $y'=w\Vert b\Vert0^{\ell_y-\ell_x-1}$, for some $w\in\qbits^{\ell_x}$, it outputs $\pi_b^{-1}(w)$. Otherwise it rejects.
\end{itemize}
\end{construction}

So the public key of mode $\mu$ has the law $\qmP(\varphi_\mu)$. In the common-image mode the partner of $(b,x)$ is $(1-b,\pi_{1-b}^{-1}(\pi_b(x)))$.

\begin{lemma}[The family]\label{lem:q-family}\leanref{lem:q-family}
Assume Assumption~\ref{ass:q-lpn} against quantum tests with classical advice, and Hypotheses~\ref{hyp:OQ}, \ref{hyp:N128} and~\ref{hyp:N132}. For all large $n=2^{2z}$, every mode $\mu$ and every tape $r$:
\begin{enumerate}[label=(\alph*)]
\item $f_{k,0}$ and $f_{k,1}$ are injective; in mode $0$ they have the same image, and in mode $1$ their images are disjoint;
\item if $y=f_{k,b}(x)$ then $\qmInv(\mathit{td},b,y)=x$, and if $y$ is not in the image of $f_{k,b}$ then $\qmInv(\mathit{td},b,y)$ rejects;
\item in mode $0$, $f_{k,1-b}(\pi_{1-b}^{-1}(\pi_b(x)))=f_{k,b}(x)$;
\item $\ell_x$ and $\ell_y$ are polynomials in $n$; $\qmGen_n$, the branches and $\qmInv$ take time $2^{O((\log n)^{\beta-1})}$; and keys, trapdoors and tapes have at most this length.
\end{enumerate}
In particular part~(a) of Proposition~\ref{prop:q-modes} holds, with $z_0$ such that (a)--(d) hold for all $z\ge z_0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:q-perfect}(a), for every tape $f_{k,b}(x)=E_{\varphi_\mu}(b,x)=\sigma([\varphi_\mu(b,\pi_b(x))]_{\ell_y})$. For large $n$, the parameter $\kappa$ is above the threshold of Lemma~\ref{lem:q-perm} (clause~(P)(i) of \Hyp{hyp:N128}), and $\ell_x,\ell_y\le\Smid\le\kappa$; so $\pi_b$ and $\sigma$ are permutations, computed with their inverses, for every key, and $\varphi_\mu(b,\cdot)$ and the padding are injective, so $f_{k,b}$ is injective. In mode $0$ both branches have the image $\sigma(\{w\Vert0^{\ell_y-\ell_x}\})$, and in mode $1$ branch $b$ has the image $\sigma(\{w\Vert b\Vert0^{\ell_y-\ell_x-1}\})$; these are disjoint for $b=0,1$. This gives~(a) and~(c). For~(b), if $y=f_{k,b}(x)$ then $\Pi_{K_\qmout}(y)=[\varphi_\mu(b,\pi_b(x))]_{\ell_y}$ has the form that $\qmInv$ looks for, with $w=\pi_b(x)$, so it outputs $x$. Conversely, if $\qmInv$ outputs $x'$, then $\Pi_{K_\qmout}(y)=[\varphi_\mu(b,\pi_b(x'))]_{\ell_y}$, so $y=f_{k,b}(x')$ lies in the image. For~(d), $\kappa=\Smid^{8B}$ is a polynomial in $n$, so Lemma~\ref{lem:q-perfect}(b) gives the time bound, and the permutations take time polynomial in $\kappa$; the tape has length polynomial in $\kappa$. The algorithms are classical and the tape has a fixed length, as Definition~\ref{def:dm} asks.
\end{proof}

The comparisons of Section~\ref{sec:q-stat} are clauses of \Hyp{hyp:N128}, which concern the setting of Definition~\ref{def:N128-setting}. The next lemma checks that our public keys belong to it.

\begin{lemma}[The setting of note~128]\label{lem:q-setting}\leanref{lem:q-setting}
Assume Assumption~\ref{ass:q-lpn}, \Hyp{hyp:OQ}, \Hyp{hyp:N128} and \Hyp{hyp:N132}. With security parameter $\kappa$ and the constant $c=1/(4B)$, the following are primitives against $\mathcal Q$ in the sense of Definition~\ref{def:N128-setting}(a): the circuit-output obfuscator $\iO$ defined below from Lemma~\ref{lem:q-perfect}, for each polynomial bound $p_C$; the generator $G_\kappa$ of Lemma~\ref{lem:q-gen}; the function $F_K$ of Lemma~\ref{lem:q-prf}, with inputs of $\kappa$ bits, punctured at one point; and the permutations of Lemma~\ref{lem:q-perm}. For every middle circuit $\varphi$, decoding the wrapped circuit of Definition~\ref{def:N128-setting}(b) gives the law $\qmP(\varphi)$, with input length $\ell_x$, output length $\ell_y$, $S=\Smid$ and $k=\kappa$.
\end{lemma}

\begin{proof}
Here $\delta(\kappa)=2^{-\kappa^c}$, and $\delta(\kappa)$-indistinguishability against $\mathcal Q$ is indistinguishability at level $\kappa^c$.
\begin{itemize}
\item \emph{Obfuscator.} Run $\qObf$ to obtain $P$ and write the gate list of the circuit for $\qmEv^\star(P,\cdot)$. In increasing row order, copy the gates of each $P_i$ with their wire indices shifted to share the input and constant wires. Then append a bitwise majority circuit, computing the counts with binary adders. Finally, for every bit of $P$ in order, append one unused gate of a fixed binary type whose first input is the constant wire named by that bit and whose second input is the $0$ wire. These last gates recover $P$ by reading their first wire indices. The number of such gates is fixed by $\kappa$ and the input and output lengths, since each row has the fixed written length of Lemma~\ref{lem:padding}. Below $\kappa_1$, use $\qObf$'s circuit output directly and decode by the identity. This defines $\iO$ and its decoder on the same tapes as $\qObf$.

The circuit computes $C$ on every tape by Lemma~\ref{lem:q-perfect}(a). With $J=2^{d_*}$ rows, the majority costs $O(J(d_*+1))$ gates per output bit. Each row has polynomial size in $\kappa$, and the gate list is written with wire indices of $O(d_*+\log\kappa)$ bits. Encoding and decoding therefore take $2^{O((\log\kappa)^{\beta-1})}$ time and have classical circuits within the same size bound by polynomial time-to-circuit simulation. In particular $\iO$ takes time at most $2^{(\log\kappa)^\beta}$ for large $\kappa$. To apply a test of size $2^{\kappa^c}$ to the encoded circuit, first encode the list in each reduction of Lemma~\ref{lem:q-perfect}(c). The resulting reductions have size $2^{\kappa^c}+2^{O((\log\kappa)^{\beta-1})}\le2^{\kappa^{1/B}}\le2^{v-1}$ for large $\kappa$. The same sum $J(2\cdot2^{-\kappa^{1/B}}+2^{-v})\le2^{-\kappa^c}$ proves security of $\iO$.
\item \emph{Generator.} Lemma~\ref{lem:q-gen} gives level $\kappa^{1/5}\ge\kappa^c$, since $c<1/5$.
\item \emph{Pseudorandom function.} Lemma~\ref{lem:q-prf} with one point and $B_1=B$ gives level $\kappa^{1/B}\ge\kappa^c$, for every polynomial output length; the punctured key is that of Construction~\ref{con:ggm}.
\item \emph{Permutations.} Lemma~\ref{lem:q-perm} gives the algorithms of clause~(P)(i) and level $\kappa^{a_P}\ge\kappa^{1/B}\ge\kappa^c$, since $B\ge1/a_P$.
\item \emph{Wrapped program.} $\Smid\ge\ell_x+\ell_y$, and $\ell_y$ and $\Smid$ are polynomials in $\ell_x$. Since $\lceil2/c\rceil=8B$, the parameter $k=\Smid^{\lceil2/c\rceil}$ of the definition is $\kappa$. A middle circuit has size at most $\Smid$ and at most $\ell_y$ output bits. The keys $K_0,K_1,K_\qmout$ are uniform keys of the permutations at parameter $\kappa$, with $\pi_b=\Pi_{K_b}$ and $\sigma=\Pi_{K_\qmout}^{-1}$. Use $E_\varphi$ as the circuit in Definition~\ref{def:N128-setting}(b), with its fixed total size $p_C(\kappa)$, which includes the three permutation evaluators and their hardwired keys. On each tape, decoding $\iO(1^\kappa,E_\varphi)$ returns $\qObf(1^\kappa,E_\varphi)$, so decoding the wrapped circuit gives $\qmP(\varphi)$.\qedhere
\end{itemize}
\end{proof}

\subsection{From a mode test to a statistic on samplers}\label{sec:q-stat}

For the rest of the section fix a constant $C_{\mathcal A}\ge1$ and a test $\mathcal A$ of size at most $2^{(\log n)^{C_{\mathcal A}}}$ that reads a public key. For a middle circuit $\varphi$ put $p(\varphi)=\Pr[\mathcal A(\qmP(\varphi))=1]$, and let
\[
 \gamma=p(\varphi_1)-p(\varphi_0)
\]
be the signed gap of $\mathcal A$ between the two modes. We specialize the test of~\cite[Section~9]{Note128} to our setting. It attaches to every small sampler $X$ a number $V(X)$, which a test of quasi-polynomial size can sample.

\paragraph{Trials.} A \emph{trial} is a classical circuit $X$ with at most $s'_X(n)$ gates and at most $s'_X(n)$ uniform coin inputs. It outputs a word of $5\ell_x$ bits, either a \emph{success} with leading bit $0$ or the fixed \emph{failure} word $\bot$ with leading bit $1$. Choose $s_X(n)$ to bound both gates and coins of the uniform trials and the trials and relabelings built in Sections~\ref{sec:q-add} to~\ref{sec:q-finish}, including both components of every mixture used there. The samplers in those constructions have the fixed budgets of Section~\ref{sec:q-add}. For Lemma~\ref{lem:q-test}(ii) the mixture and the trials built from it use one copy of each component, at most $2\ell_x^2+\ell_x$ further coins, and $O(\ell_x^2)$ further gates besides one evaluation of $G_u$ for $u\le\ell_x$. Fix an integer $d\ge3$ so that for all large $n$ the circuits for $G_u$ with $u\le\ell_x$ have at most $\ell_x^{d-1}$ gates. Then $\ell_x^d$ bounds the additional gates and coins for large $n$. Put $s'_X(n)=2s_X(n)+\ell_x^d$. The \emph{law} of a trial is the distribution of its output. For $0\le j<5\ell_x$, the \emph{uniform trial} $\qmU_j$ returns $0\Vert U_j\Vert0^{5\ell_x-1-j}$ with probability $1/8$, and $\bot$ otherwise.

\paragraph{Retries on pseudorandom coins.} For a trial $X$, let $X^*$ apply $X$ to the prefix it uses of each of $\ell_x^4$ independent blocks of $s'_X(n)$ coins, and return the first success, or $\bot$ if there is none. Let $\kappa'=\ell_x^{8B}$, so that $\delta(\kappa')=2^{-\ell_x^2}$ and $\kappa'^{1/B}=\ell_x^8$, and let $F_K$, for $K\in\qbits^{\kappa'}$, be the function of Lemma~\ref{lem:q-prf} with inputs of $\kappa'$ bits and $\ell_x^4s'_X(n)$ output bits, the same for every trial. For an address $u\in\qbits^{\ell_w+1}$ put
\[
 J_{X,K}(u)=X^*\bigl(F_K(u0^{\kappa'-\ell_w-1})\bigr).
\]
For each $K$ this is a deterministic circuit on $\ell_w+1$ input bits, which we read as $(b,w)\in\{0,1\}\times\qbits^{\ell_w}$. Let $s_J(n)$ be a polynomial that bounds the number of gates of $J_{X,K}$ for every trial $X$ and key $K$ and of the threshold and punctured variants in the proof of Lemma~\ref{lem:q-test}. Each variant has at most two copies of the retry circuit and two pseudorandom function evaluations, with a threshold comparison and selection on at most $\ell_w+2$ input bits and $5\ell_x$ output bits. Each retry uses at most $\ell_x^4(s'_X(n)+O(\ell_x))$ gates, and the ordinary and punctured evaluations are polynomial-size circuits at the fixed lengths above. The bound $s_m(n)$ allows for the masks and rows built from these circuits.

\paragraph{The split and the score.} For a circuit $J$ on $\{0,1\}\times\qbits^{\ell_w}$ with $5\ell_x$ output bits and for $\rho\in\qbits^{\ell_w}$, put
\[
 J_\rho(b,w)=J(b\oplus\langle\rho,w\rangle,w),\qquad J^0_\rho(b,w)=J_\rho(0,w).
\]
For such a circuit $f$ let $\hat f$ be the middle circuit $\hat f(b,z\Vert w)=z\Vert f(b,w)$, for $z\in\qbits^{\ell_z}$ and $w\in\qbits^{\ell_w}$; it has $\ell_z+5\ell_x<\ell_y$ output bits. With $\rho$ uniform, define
\[
 \Phi(J)=\qE_\rho\bigl[p(\hat J_\rho)-p(\hat J^0_\rho)\bigr],\qquad V(X)=\qE_K\,\Phi(J_{X,K}).
\]
The \emph{score} of a trial $X$ is sampled as follows: draw $K$ and $\rho$, draw independent public keys from $\qmP(\hat J_\rho)$ and $\qmP(\hat J^0_\rho)$ for $J=J_{X,K}$, and apply $\mathcal A$ to each. The score is the first bit minus the second. Given $K$ and $\rho$, its mean is $p(\hat J_\rho)-p(\hat J^0_\rho)$, so its mean over $K$ and $\rho$ is $V(X)$. Sampling it costs two applications of $\mathcal A$, each with its classical advice, and classical work $2^{O((\log n)^{\beta-1})}$ for the obfuscations. Here and below, a procedure that runs copies of $\mathcal A$, each on its own registers with a copy of its classical advice, with classical steps before and after them and one output bit, is a test of $\mathcal Q$. Its size is at most the sum of the sizes of the copies plus a constant times the number of gates of the classical steps and the number of measured qubits (Section~\ref{sec:tcf-route}, ``Tests built from scores''). The reason is as follows. By deferred measurement, the measurement of each copy's output qubit is replaced by a CNOT onto a fresh qubit, which the later classical steps use only as a control. The classical steps are done reversibly with NOT, CNOT and Toffoli gates on fresh qubits, as in Section~\ref{sec:q-model}. Fair coins come from Hadamard gates on fresh qubits. Only the final bit is measured. A one-bit test that forms one score in its working registers and uses it to decide whether to accept has size at most $2|\mathcal A|+2^{O((\log n)^{\beta-1})}$. Given the score, the test can accept with probability $(1+\text{score})/2$, by accepting on $1$, rejecting on $-1$ and flipping a fair coin on $0$. So, in a comparison, a gap $e$ in mean scores gives a test with advantage $e/2$; and a statistical distance $d$ between the laws of the classical data from which a score is sampled changes its mean by at most $2d$.

\paragraph{Two comparisons from \Hyp{hyp:N128}.} Clauses~(R) and~(C) of \Hyp{hyp:N128} compare the wrapped programs of different middle circuits. Clause~(R) combines Lemma~8.1 of~\cite{Note128}, a statement about circuits, with its Lemma~7.2, and clause~(C) follows its Theorem~8.3. The note proves Lemma~7.2 and Theorem~8.3 for classical tests of polynomial size and an obfuscator of polynomial cost, and in its Section~12 asserts their extension to quantum tests of polynomial size (Section~\ref{sec:q-imports}). The clauses are for quantum tests of quasi-polynomial size and an obfuscator of quasi-polynomial cost, which goes beyond what the note states (Section~\ref{sec:q-imports}). Apply the clauses with $\mathcal T=\mathcal Q$, $k=\kappa$ and $S=\Smid$ to the wrapped circuits of Lemma~\ref{lem:q-setting}. On such a circuit the test first decodes it and then runs $\mathcal A$. Since $n\le\ell_x$ and $\kappa$ is polynomial in $\ell_x$, its size is at most $2^{(\log n)^{C_{\mathcal A}}}+2^{O((\log\ell_x)^{\beta-1})}$, including the classical computation by Section~\ref{sec:q-model}. Take $s_{\mathcal T}(\ell_x)=2^{(\log\ell_x)^{\max(C_{\mathcal A},\beta)+1}}$ in Definition~\ref{def:N128-setting}(d). This bounds the composed test for all large $n$, and its signed gap on the two wrapped circuits is $p(\varphi)-p(\varphi')$. The clauses give two comparisons.
\begin{enumerate}[label=(N\arabic*)]
\item\label{it:q-N1}\leanref{it:q-N1} \emph{Equal fibres}, from clause~(R). Let $\varphi,\varphi'$ be middle circuits with fewer than $\ell_y$ output bits, such that $[\varphi]_{\ell_y}$ and $[\varphi']_{\ell_y}$ have at most $s_m(n)$ gates. If $\varphi$ and $\varphi'$ have the same fibres, that is, $\varphi(b,x)=\varphi(b',x')$ exactly when $\varphi'(b,x)=\varphi'(b',x')$, then $|p(\varphi)-p(\varphi')|\le2^{-\Smid}$.

Indeed, $[\varphi]_{\ell_y}$ and $[\varphi']_{\ell_y}$ map $\{0,1\}\times\qbits^{\ell_x}$ to $\qbits^{\ell_y}$ and have the same preimage sets, and their last output bit is always $0$, since $\varphi$ and $\varphi'$ have fewer than $\ell_y$ output bits. They have at most $s_m(n)$ gates, and $\Smid\ge\poly(s_m(n))$. So clause~(R) bounds the gap for the composed test on the wrapped circuits of $[\varphi]_{\ell_y}$ and $[\varphi']_{\ell_y}$ by $2^{-\Smid}$. Finally $\qmP([\varphi]_{\ell_y})=\qmP(\varphi)$, because $E_\varphi$ pads with $[\cdot]_{\ell_y}$ and $[[\varphi]_{\ell_y}]_{\ell_y}=[\varphi]_{\ell_y}$; likewise for $\varphi'$. (In the note, Lemma~8.1 connects two such circuits by a sequence of circuits, and Lemma~7.2 bounds the cost of the sequence.)
\item\label{it:q-N2}\leanref{it:q-N2} \emph{Nearly equal output distributions}, from clause~(C). Put $u_0=\lfloor\ell_w/8\rfloor$. Let $f_0,f_1$ be circuits on $\{0,1\}\times\qbits^{\ell_w}$ with $5\ell_x$ output bits and at most $s_m(n)$ gates. Suppose that, for uniform $w$, every difference $\Pr[f_0(b,w)=y]-\Pr[f_1(b,w)=y]$ is at most $2^{-2u_0}$ in absolute value, and at most $M$ of these differences, over the pairs $(b,y)$, are non-zero. Then $|p(\hat f_0)-p(\hat f_1)|=O(\delta(\ell_z)+2^{\ell_z}M\delta(u_0))$, with an absolute constant.

Indeed, apply clause~(C) with $\epsilon=c/2$, the functions $\ell_z=\lceil\ell_x^{c/2}\rceil$ and $a=u_0$ of $\ell_x$, $s=s_m(n)$ and $\ell_f=5\ell_x$. Its conditions hold for large $n$: $\ell_x^{c/2}\le\ell_z<\ell_x$; since $\ell_w\ge\ell_x/2$, $\ell_x^{c/2}\le u_0\le\ell_w/2$; $\ell_f\le\ell_y-\ell_z$ by the choice of $\ell_y$; and $\Smid\ge\poly(s_m(n))$. The hats $\hat f_0,\hat f_1$ are the rows of Definition~\ref{def:N128-setting}(c), with $\ell_z+5\ell_x<\ell_y$ output bits. This is the only use of~(C), with one pair of functions $\ell_z$ and $a$, so its threshold is fixed once $C_{\mathcal A}$ is.
\end{enumerate}

The next lemma derives three facts about $\Phi$ from these comparisons. The third uses a statistical fact about the split, \cite[Lemma~9.2]{Note128}, which we prove for completeness.

\begin{lemma}[Three facts about $\Phi$]\label{lem:q-phi}\leanref{lem:q-phi}
Under the assumptions of Proposition~\ref{prop:q-modes}, the following hold for all large $n$ and all circuits $J,J'$ on $\{0,1\}\times\qbits^{\ell_w}$ with $5\ell_x$ output bits and at most $s_J(n)$ gates.
\begin{enumerate}[label=(\alph*)]
\item If $J$ and $J'$ have the same fibres, then $|\Phi(J)-\Phi(J')|\le2^{1-\Smid}$.
\item If $J$ is injective, then $|\Phi(J)-\gamma|\le2^{1-\Smid}$.
\item If $J$ takes at most $2^{\ell_z}$ values, then $|\Phi(J)|\le2^{-\ell_x^{c^2/3}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every $\rho$, the mask uses at most $\ell_w+1$ XOR gates before conversion to our basis. Let $c_b$ bound the number of gates in that basis per XOR gate (Section~\ref{sec:conventions}). Prefixing the row and padding use only wires, so each padded hat has at most $s_J(n)+c_b(\ell_w+1)\le s_m(n)$ gates for large $n$, since $\ell_y\ge\ell_x^2$. The two padded mode circuits also fit this bound. Before padding, all these middle circuits have fewer than $\ell_y$ output bits.

(a) Fix $\rho$. Two inputs $(b,z\Vert w)$ and $(b',z'\Vert w')$ have the same image under $\hat J_\rho$ exactly when $z=z'$ and $J(b\oplus\langle\rho,w\rangle,w)=J(b'\oplus\langle\rho,w'\rangle,w')$. So the fibres of $\hat J_\rho$ are determined by those of $J$, and likewise for $\hat J^0_\rho$, with $\langle\rho,w\rangle$ in place of $b\oplus\langle\rho,w\rangle$. Apply~\ref{it:q-N1} to both pairs of hats and average over $\rho$.

(b) If $J$ is injective, then so is $\hat J_\rho$, since $(b,w)\mapsto(b\oplus\langle\rho,w\rangle,w)$ is a bijection; its fibres are single points, as are those of $\varphi_1$. And $\hat J^0_\rho(b,x)=\hat J^0_\rho(b',x')$ exactly when $x=x'$, which describes the fibres of $\varphi_0$. Apply~\ref{it:q-N1} twice.

(c) \emph{The split.} For a string $y$, put $X_y=\sum_{(b,w)\in J^{-1}(y)}(-1)^{b+\langle\rho,w\rangle}$. Then $\Pr_w[J_\rho(0,w)=y]-\Pr_w[J_\rho(1,w)=y]=2^{-\ell_w}X_y$. In $\qE_\rho X_y^2$, a product of two distinct terms has mean $0$ if their strings $w$ differ, and equals $-1$ if they have the same $w$. So $\qE_\rho\sum_yX_y^2\le2^{\ell_w+1}$. With $u_0=\lfloor\ell_w/8\rfloor$ as in~\ref{it:q-N2}, by Markov's inequality, except with probability $2^{1-\ell_w+4u_0}$ over $\rho$, the sum is at most $2^{2\ell_w-4u_0}$, and then $2^{-\ell_w}|X_y|\le2^{-2u_0}$ for every $y$.

For such $\rho$ compare $f_0=J_\rho$ and $f_1=J^0_\rho$. On branch $0$ they agree. On branch $1$, $f_1(1,\cdot)=J_\rho(0,\cdot)$, so the differences are $\pm2^{-\ell_w}X_y$, at most $2^{-2u_0}$ in absolute value, and non-zero only at the at most $2^{\ell_z}$ values of $J$. By~\ref{it:q-N2} with $M=2^{\ell_z}$, $|p(\hat J_\rho)-p(\hat J^0_\rho)|=O(\delta(\ell_z)+2^{2\ell_z}\delta(u_0))$. For the other $\rho$ the difference is at most $1$. Since $1-\ell_w+4u_0\le1-\ell_w/2$, $\ell_z^c\ge\ell_x^{c^2/2}$, and $u_0^c$ grows like $\ell_x^c$ while $2\ell_z=O(\ell_x^{c/2})$, the average is at most $2^{-\ell_x^{c^2/3}}$ for large $n$.
\end{proof}

The statistic $V$ has three properties, which the rest of the proof uses. Property~(i) allows small changes of law and a relabeling of the outputs; property~(ii) allows a large change of law, if it affects only a small fraction of the coins; and property~(iii) gives the two ends.

\begin{lemma}[A statistic on trials]\label{lem:q-test}\leanref{lem:q-test}
Under the assumptions of Proposition~\ref{prop:q-modes}, the score of a trial $X$ lies in $\{-1,0,1\}$ and has mean $V(X)$. Given a description of $X$, a test of size $2^{(\log n)^{O(1)}}$ applies $\mathcal A$ twice, forms the score in its working registers and outputs an acceptance bit with probability $(1+V(X))/2$ of being $1$. Moreover, the following hold for all large $n$. The thresholds depend on $C_{\mathcal A}$, on the fixed polynomials and on the constants $\varepsilon_0$ and $c_r$ below, but not on the trials.
\begin{enumerate}[label=(\roman*)]
\item \emph{Nearby laws.} Let $X$ and $X'$ be trials, and let $\psi$ be a permutation of $\qbits^{5\ell_x}$ that fixes $\bot$ and maps successes to successes, such that $\psi\circ X$ is a trial. If the laws of $\psi\circ X$ and $X'$ are at statistical distance $d$, then $|V(X)-V(X')|\le2^{2\ell_x}(d+2^{-\ell_x^2})$.
\item \emph{A small extra mixture.} Let $\varepsilon_0>0$ be a constant. Let $Y$ and $Z$ be trials with at most $s_X(n)$ gates and coins each, let $u$ be an integer with $\ell_x^{\varepsilon_0}\le u\le\ell_x$, and let $\theta\in[0,2^{-2u}]$ be a multiple of $2^{-\ell_x^2}$. Let $M_\theta$ be the trial that, according to its coins, executes $Z$ on an event of probability $1/2$, executes $Y$ on a disjoint event of probability $\theta$, and fails otherwise; $Y$ and $Z$ may fail too. Then $|V(M_\theta)-V(M_0)|\le2^{-u^c}$.
\item \emph{The ends.} Let $c_r$ be a constant. For all integers $0\le r\le c_rn$, $|V(\qmU_r)|\le2^{-\ell_x^{c^2/3}}$ and $|V(\qmU_{r+3\ell_x})-\gamma|\le2^{2-\ell_x}$.
\end{enumerate}
\end{lemma}

The score was discussed above. We prove the three properties in turn. The arguments for~(i) and~(ii) are those of~\cite[Lemmas~9.4 and~9.5]{Note128}, with explicit losses; where Lemma~9.4 of the note allows one transposition of two outputs, (i) allows any efficient permutation $\psi$, which follows from~\ref{it:q-N1}, that is, from clause~(R).

\begin{proof}[Proof of Lemma~\ref{lem:q-test}(i)]
Wire the relabeled trial to the same coin prefix as $X$. Since $\psi$ maps successes to successes and fixes $\bot$, the first success of $\psi\circ X$ in a list of blocks is the image of the first success of $X$, so $J_{\psi\circ X,K}=\psi\circ J_{X,K}$. These have the same fibres, so $|V(X)-V(\psi\circ X)|\le2^{1-\Smid}$ by Lemma~\ref{lem:q-phi}(a). So we may assume that $\psi$ is the identity and that the laws of $X$ and $X'$ are at distance $d$. Coupling each of the $\ell_x^4$ blocks optimally shows that the laws of $X^*$ and $X'^*$ on uniform coins are at distance at most $\ell_x^4d$.

Let $K$ and $K'$ be independent keys, and read the $2^{\ell_w+1}\le2^{\ell_x}$ addresses as integers. For $0\le\vartheta\le2^{\ell_w+1}$ let $C_\vartheta(u)$ be $J_{X',K'}(u)$ if $u<\vartheta$, and $J_{X,K}(u)$ otherwise. Then $C_0$ and $J_{X,K}$ compute the same function, as do $C_{2^{\ell_w+1}}$ and $J_{X',K'}$; by Lemma~\ref{lem:q-phi}(a) each of these changes costs at most $2^{1-\Smid}$. To go from $C_\vartheta$ to $C_{\vartheta+1}$, puncture $K$ and $K'$ at the single padded address $\vartheta$ and hardwire an answer $y$ there:
\begin{enumerate}
\item with $y=J_{X,K}(\vartheta)$ the function is that of $C_\vartheta$, which costs $2^{1-\Smid}$ by Lemma~\ref{lem:q-phi}(a);
\item replace the coins $F_K(\vartheta0\cdots0)$ that produce $y$ by uniform coins, which costs $2\delta(\kappa')$ by Lemma~\ref{lem:q-prf}, since the reduction has size $2^{(\log n)^{O(1)}}\le2^{\kappa'^{1/B}}$;
\item replace $y\sim X^*$ by $y\sim X'^*$ on uniform coins, which costs at most $2\ell_x^4d$;
\item restore the second representation, which includes the reverse puncture comparison: replace the uniform coins by $F_{K'}(\vartheta0\cdots0)$, at cost $2\delta(\kappa')$, and then the punctured keys by the keys themselves, which gives $C_{\vartheta+1}$ at cost $2^{1-\Smid}$.
\end{enumerate}
Summing, and using $\Smid\ge\ell_x^2$, $\delta(\kappa')=2^{-\ell_x^2}$ and $2\ell_x^4\le2^{\ell_x}$ for large $n$,
\[
 |V(X)-V(X')|\le3\cdot2^{1-\Smid}+2^{\ell_x}\bigl(2^{2-\Smid}+4\cdot2^{-\ell_x^2}+2\ell_x^4d\bigr)\le2^{2\ell_x}(d+2^{-\ell_x^2})
\]
for large $n$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:q-test}(ii)]
Write $\Delta=2^{-\ell_x^2}$ and $[t]_\Delta=\Delta\lfloor t/\Delta\rfloor$. For a multiple $\theta'$ of $\Delta$ in $[0,1/2]$, $M_{\theta'}$ is a trial that selects its cases by comparing $\ell_x^2$ coin bits with thresholds. For $\theta'\in\{0,\theta\}$, a target $\xi\in\qbits^{2u}$ and $t\in[0,1)$, let $T_{\theta',\xi,t}$ be $M_{\theta'}$ modified on an event of probability $1/4$ of all coins, disjoint from the events on which $Z$ and $Y$ are executed (possible since $1/2+\theta\le3/4$). On that event it draws a uniform seed $r_0\in\qbits^u$; if $G_u(r_0)=\xi$, it executes $Y$ with probability $[t]_\Delta$ and fails otherwise; if $G_u(r_0)\ne\xi$, it fails. Here $t$ is uniform on $[0,1)$, and a test samples $[t]_\Delta$ using $\ell_x^2$ uniform bits.

For uniform $\xi$, the probability that $\xi$ lies in the image of $G_u$ is at most $2^{-u}$. Otherwise $T_{\theta',\xi,t}$ has the law of $M_{\theta'}$, so (i) with $d=0$ gives $|V(M_{\theta'})-\qE_{\xi,t}V(T_{\theta',\xi,t})|\le2\cdot2^{-u}+2^{2\ell_x-\ell_x^2}$. Next, let $\xi=G_u(U_u)$ instead. A test that receives $\xi$, forms the trial $T_{\theta',\xi,t}$ and uses its score to output a bit as above has size $2^{(\log n)^{O(1)}}\le2^{u^{1/5}}$, so this changes the mean score by at most $2\cdot2^{-u^{1/5}}$ by Lemma~\ref{lem:q-gen}.

Now fix $\xi$ in the image of $G_u$, let $p_\xi=\Pr_{r_0}[G_u(r_0)=\xi]\ge2^{-u}$, and put $q=p_\xi/4$. The trial $T_{\theta',\xi,t}$ executes $Z$ with probability $1/2$ and $Y$ with probability $\theta'+q[t]_\Delta$, on disjoint events, using fresh coins for the chosen component. This weight and $[\theta'+qt]_\Delta$ both lie within $\Delta$ below $\theta'+qt$. Since $\theta'+qt\le1/2$, the latter weight defines a mixture. Its law differs from that of $T_{\theta',\xi,t}$ by at most $\Delta$ in statistical distance, so (i) bounds the change of $V$ by $2^{2\ell_x+1-\ell_x^2}$. Finally, for fixed $\xi$ the random variables $qt$ and $\theta+qt$ are uniform on intervals of length $q$ that overlap except on a length $\theta$, so they are at distance at most $\theta/q\le4\cdot2^{-u}$. Rounding both preserves this bound. Hence $\qE_tV(M_{[qt]_\Delta})$ and $\qE_tV(M_{[\theta+qt]_\Delta})$ differ by at most $8\cdot2^{-u}$.

The rounding comparison holds for each fixed target in the image and each $t$. Average it over $t$ and then over generator targets, and average the shifted-interval bound over the same targets. Together with the two uniform-target and generator comparisons, this gives $|V(M_\theta)-V(M_0)|\le12\cdot2^{-u}+4\cdot2^{-u^{1/5}}+2^{2\ell_x+3-\ell_x^2}$. This is at most $2^{-u^c}$ for large $n$, because $u\le\ell_x$, $u\ge\ell_x^{\varepsilon_0}$ and $c<1/5$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:q-test}(iii)]
Since $\nu c/2>1$, for large $n$ we have $r+1\le\ell_z$ and $r+3\ell_x\le5\ell_x-1$. For every $K$, the circuit $J_{\qmU_r,K}$ takes at most $2^r+1\le2^{\ell_z}$ values, counting $\bot$, so $|V(\qmU_r)|\le2^{-\ell_x^{c^2/3}}$ by Lemma~\ref{lem:q-phi}(c).

For $\qmU_{r+3\ell_x}$, first give each of the $2^{\ell_w+1}\le2^{\ell_x}$ addresses independent uniform coins in place of $F_K$. A retry then fails with probability $(7/8)^{\ell_x^4}$, and given success its value is uniform on $2^{r+3\ell_x}$ words, independently across addresses. So the table of values fails to be injective with probability at most $2^{\ell_x}(7/8)^{\ell_x^4}+\binom{2^{\ell_w+1}}{2}2^{-r-3\ell_x}\le2^{\ell_x}(7/8)^{\ell_x^4}+2^{-r-\ell_x}$. Next replace the uniform coins by the values of $F_K$, one address at a time, each time with a key punctured at that single address. A classical circuit of $2^{O(\ell_x)}$ gates computes the whole table from the punctured key, the challenge string and the coins of the other addresses, and tests injectivity. By Lemma~\ref{lem:q-prf}, since $2^{O(\ell_x)}\le2^{\kappa'^{1/B}}=2^{\ell_x^8}$, each step changes the probability of injectivity by at most $2^{-\ell_x^8}$. This is only an estimate of a probability; the trial and the programs in $V$ are unchanged. So $J_{\qmU_{r+3\ell_x},K}$ is injective except with probability $2^{\ell_x}(7/8)^{\ell_x^4}+2^{-r-\ell_x}+2^{\ell_x-\ell_x^8}$ over $K$. When it is injective, $|\Phi-\gamma|\le2^{1-\Smid}$ by Lemma~\ref{lem:q-phi}(b); otherwise $|\Phi-\gamma|\le2$. So $|V(\qmU_{r+3\ell_x})-\gamma|\le2^{1-\Smid}+2^{1-\ell_x}+2^{2+\ell_x}(7/8)^{\ell_x^4}+2^{2+\ell_x-\ell_x^8}\le2^{2-\ell_x}$ for large $n$.
\end{proof}

\subsection{The selector and the choice of a weight}\label{sec:q-selector}

The rest of the section proves part~(b) of Proposition~\ref{prop:q-modes} for the test $\mathcal A$ fixed in Section~\ref{sec:q-stat}. By Lemma~\ref{lem:q-test}(iii), it suffices to show that $V(\qmU_{r+i})$ and $V(\qmU_{r+i-1})$ are close for each $1\le i\le3\ell_x$, for one $r=O(n)$ fixed in Section~\ref{sec:q-add}. Going from $\qmU_{r+i}$ to $\qmU_{r+i-1}$ trades one uniform output bit for a fixed bit. We group the outputs into pairs of slots of equal mass, and move the mass of each pair onto one of its two slots, one unit at a time. A unit moves when a pair receives a bit slightly biased towards one of its slots, and dense LPN gives such bits through a selector (this subsection). One comparison with LPN moves one unit in many pairs at once (Section~\ref{sec:q-round}). Random additions make the statistic insensitive to the small errors of the selector (Section~\ref{sec:q-add}). A schedule orders the comparisons so that every intermediate law has a small sampler (Section~\ref{sec:q-schedule}). Finally Section~\ref{sec:q-finish} removes the auxiliary masses.

\paragraph{Parameters.} Choose rationals $3<\tau_1<\min\{4,\alpha(b-1)\ln2/8\}$ and $2/\ln2<\tau_2<\alpha(b-1)/(4\tau_1)$. This is possible because $\alpha(b-1)>24/\ln2$ by Assumption~\ref{ass:q-lpn}. Put
\[
 t_s=\Bigl\lceil\frac{\tau_1n}{(b-1)\log n}\Bigr\rceil,\qquad\omega=\lceil\tau_2pt_s\rceil,\qquad g=\lceil\sqrt\omega\,\rceil.
\]
Since $p=n^{-1/2}$, we have $\omega=(\tau_1\tau_2/(b-1)+o(1))H$ and $g=o(\omega)$. Let $m=n^b$ be the number of samples of Assumption~\ref{ass:q-lpn}.

\paragraph{The selector.} For an instance $(\mathbf A,\mathbf y)\in\F^{m\times n}\times\F^m$, let $R$ be uniform among the vectors of weight $t_s$ in $\F^m$, independent of the instance, and put
\[
 (Y,Z)=(\mathbf A^{\top}R,\ \langle\mathbf y,R\rangle)\in\F^n\times\F.
\]
This adapts the selector of Part~I (Construction~\ref{con:lpn}), which adds up the samples chosen by a sparse vector. For a fixed noise vector, averaging over the uniform selector of weight $t_s$ gives a bias for the noise parity that depends only on the weight of the noise. This parity is the corrected bit of part~(b) below. Let $L_s=\binom m{t_s}$. Since $t_s\le n$ for large $n$, $\log L_s\ge t_s\log(m/t_s)\ge t_s(b-1)\log n\ge\tau_1n$.

\begin{lemma}[The selector]\label{lem:q-selector}\leanref{lem:q-selector}
For all large $n$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item If $(\mathbf A,\mathbf y)$ is uniform, the expected statistical distance between the law of $(Y,Z)$ given $(\mathbf A,\mathbf y)$ and $U_{n+1}$ is at most $\frac12\sqrt{2^{n+1}/L_s}$.
\item Fix $\mathbf s\in\F^n$ and $\mathbf e\in\F^m$, and let $\mathbf A$ be uniform and $\mathbf y=\mathbf A\mathbf s+\mathbf e$. Then $(Y,Z+\langle\mathbf s,Y\rangle)=(\mathbf A^\top R,\langle\mathbf e,R\rangle)$. Let $\chi_w=\qE_R(-1)^{\langle\mathbf e,R\rangle}$, which depends only on the weight $w$ of $\mathbf e$, and let $B_w$ be a bit, independent of everything else, with $\qE(-1)^{B_w}=\chi_w$. The expected statistical distance between the law of $(Y,Z+\langle\mathbf s,Y\rangle)$ given $\mathbf A$ and $U_n\times B_w$ is at most $\frac12\sqrt{2^{n+1}/L_s}$.
\item Let $\mathbf e\in\F^m$ have independent entries, each $1$ with probability $p$. Some weight $w$ satisfies
\begin{equation}\label{eq:q-weight}
 \chi_w\ge2^{-\omega},\qquad\Pr[\wt(\mathbf e)=w]\ge2^{-o(\omega)}.
\end{equation}
\item The number $\chi_w$ is a rational of polynomial bit length, computable in polynomial time. A classical circuit of polynomial size maps $\lceil\log L_s\rceil+40n$ uniform bits to a vector of weight $t_s$ whose law is within $2^{-40n}$ of that of $R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathbf B=(\mathbf A\mid\mathbf y)\in\F^{m\times(n+1)}$, which is uniform, so that $(Y,Z)=\mathbf B^\top R$. For distinct vectors $R\ne R'$, $\Pr_{\mathbf B}[\mathbf B^\top R=\mathbf B^\top R']=2^{-n-1}$. So the collision probability of the law $P_{\mathbf B}$ of $\mathbf B^\top R$ given $\mathbf B$ has mean $1/L_s+(1-1/L_s)2^{-n-1}$, and $\qE_{\mathbf B}\|P_{\mathbf B}-U_{n+1}\|_2^2=(1-2^{-n-1})/L_s\le1/L_s$. By Cauchy--Schwarz, $\SD(P_{\mathbf B},U_{n+1})\le\frac12\sqrt{2^{n+1}}\,\|P_{\mathbf B}-U_{n+1}\|_2$, and Jensen's inequality gives~(a).

(b) Over $\F$, $\langle\mathbf A\mathbf s,R\rangle=\langle\mathbf s,\mathbf A^\top R\rangle$, which gives the identity. Exchanging coordinates shows that $\chi_w$ depends only on $w$. Split the vectors of weight $t_s$ into two classes, of sizes $L_0$ and $L_1$, according to the bit $\langle\mathbf e,R\rangle$. This bit has the law of $B_w$, independently of $\mathbf A$. For each $j$ with $L_j>0$, given that the bit is $j$, $R$ is uniform in class $j$, and the argument of~(a) with $n$ in place of $n+1$ bounds the expected distance of $\mathbf A^\top R$ from $U_n$ by $\frac12\sqrt{2^n/L_j}$. By the joint-distance fact of Section~\ref{sec:conventions}, the expected distance is at most $\sum_{j:L_j>0}(L_j/L_s)\frac12\sqrt{2^n/L_j}=\frac12\sqrt{2^n}(\sqrt{L_0}+\sqrt{L_1})/L_s\le\frac12\sqrt{2^{n+1}/L_s}$.

(c) Let $\bar\chi=\qE_{\mathbf e}\chi_{\wt(\mathbf e)}=\qE_R\qE_{\mathbf e}(-1)^{\langle\mathbf e,R\rangle}=(1-2p)^{t_s}$. For independent $R,R'$, viewed as subsets of $[m]$, only the symmetric difference contributes, so $\qE_{\mathbf e}\chi_{\wt(\mathbf e)}^2=\qE(1-2p)^{|R\triangle R'|}=\bar\chi^2\,\qE\,a^{|R\cap R'|}$ with $a=(1-2p)^{-2}$. Expanding $a^{|R\cap R'|}=\prod_{j\in R}(1+(a-1)\one_{\{j\in R'\}})$ and using $\Pr[S\subseteq R']\le(t_s/m)^{|S|}$ for $S\subseteq R$ gives $\qE\,a^{|R\cap R'|}\le(1+(a-1)t_s/m)^{t_s}\le\exp((a-1)t_s^2/m)=2^{o(1)}$, since $a-1=O(p)$, $t_s\le n$ and $m\ge n^2$ (the integer $b$ is at least $2$). Let $\mathcal E$ be the event $\chi_{\wt(\mathbf e)}\ge\bar\chi/2$. Then $\qE[\chi_{\wt(\mathbf e)}\one_{\mathcal E}]\ge\bar\chi/2$, so by Cauchy--Schwarz $\Pr[\mathcal E]\ge\bar\chi^2/(4\qE\chi_{\wt(\mathbf e)}^2)\ge2^{-2-o(1)}$. There are $m+1$ weights, so some $w$ with $\chi_w\ge\bar\chi/2$ has $\Pr[\wt(\mathbf e)=w]\ge2^{-2-o(1)}/(m+1)=2^{-o(\omega)}$. Finally $-\log(\bar\chi/2)=1-t_s\log(1-2p)=(2/\ln2+o(1))pt_s\le\omega$ for large $n$, since $\tau_2>2/\ln2$ and $pt_s\to\infty$.

(d) Counting the common ones of $R$ and $\mathbf e$ gives $\chi_w=L_s^{-1}\sum_j(-1)^j\binom wj\binom{m-w}{t_s-j}$. For the sampler, reduce a uniform integer of $\lceil\log L_s\rceil+40n$ bits modulo $L_s$, at distance at most $L_s2^{-\lceil\log L_s\rceil-40n}\le2^{-40n}$ from uniform, and map the residue to the vector of that rank, computed with binomial coefficients. All numbers have polynomial bit length.
\end{proof}

For each $n$ we fix a weight $w$ as in~\eqref{eq:q-weight}, and give it, with $\chi_w$, to the tests below as classical advice. The tests never need to recognize $w$ from the samples. The \emph{fixed-time selector} is the selector with $R$ drawn as in~(d).

\subsection{Adding a small random mass at each label}\label{sec:q-add}

Put
\[
 R_0=2^\omega,\qquad Q_s=2^{\omega+g},\qquad M=2^{\omega+2g},\qquad r=n+\log M,\qquad\Lambda=2^{r+1},\qquad\eta=2^{-g}.
\]
A \emph{label} is a string $a\in\qbits^{r+1}$; there are $\Lambda$ labels. A \emph{label law} is a function $P$ from the labels to $[0,1]$ of total mass at most $1/4$; the remaining probability is failure. A \emph{sampler} of $P$ is a classical circuit that maps uniform coins to a label with law $4P$, or to $\bot$ with the remaining probability. The sampler has at most $s'_P(n)$ gates and coin inputs.

In a round we start with a sampler and matching data bounded by $s_P(n)=n^2$, as in Lemma~\ref{lem:q-rank}. We use the larger bound $s'_P(n)=4s_P(n)+n^{2b+3}$ for the changed sampler, the sampler with an instance hardwired and the exchanges of labels. The first term allows two copies of the initial sampler and two calls to the matching circuit. For the additional work, the fixed-time selector can unrank by scanning $m=n^b$ positions, at each position selecting among at most $t_s+1\le n+1$ hardwired binomial coefficients of at most $m+1$ bits each. This gives $O(m^2n)$ gates. The reduction modulo $L_s$, the rounded probabilities and the remaining comparisons use arithmetic on $O(m+n)$ bits, with $O((m+n)^2)$ gates per operation by ordinary integer arithmetic. The selector's matrix product uses $O(mn)$ gates, and the additional coins, including the slot, the rank and the selector coins, number $O(m+n)$. The exact sampler and the exchanges use just a constant number of operations on $O(\omega)$-bit integers, and $O(n)$ further gates and coins for the labels and their parity. Thus the additional work fits the larger bound for all large $n$.

For $0\le i\le3\ell_x$, a label law $P$ with a sampler gives a trial with suffix length $i$: on an event of probability $1/4$ of its coins it executes the sampler, and it returns $0\Vert a\Vert U_i\Vert0^{5\ell_x-r-i-2}$ on a label $a$, and $\bot$ otherwise. So it returns the label $a$ with probability $P(a)$; we say that the trial has the label law $P$. The padding is non-empty since $r=O(n)$.

We need a continuity estimate whose loss does not grow with the number $2^i$ of suffixes. For this we add to every label a small pseudorandom mass. With a key $K$ of Lemma~\ref{lem:q-prf} at parameter $\kappa'$, read $\ell_x^3$ output bits of $F_K$ at the padded label $a$ as a fraction $U_K(a)\in[0,1)$. Let $T_i(P,K)$ be the trial with suffix length $i$ and label masses
\begin{equation}\label{eq:q-add}
 P(a)+\frac\eta\Lambda\,U_K(a),
\end{equation}
implemented as follows: on an event of probability $1/2$ of its coins it executes the sampler of $P$ and fails with probability $1/2$; on a disjoint event of probability $\eta$ it draws a uniform label $a$ and returns it with probability $U_K(a)$; and it fails otherwise. Put
\[
 W_i(P)=\qE_K\,V(T_i(P,K)).
\]
Two samplers of one label law give values of $W_i$ within $2^{2\ell_x-\ell_x^2}$, by Lemma~\ref{lem:q-test}(i) with $d=0$, and the same holds for any two implementations of one law of trials; we use this without mention.

\begin{lemma}[Random additions]\label{lem:q-smooth}\leanref{lem:q-smooth}
Let $P$ and $P'$ be label laws with samplers, and let $\psi$ be a permutation of the labels such that $\psi$ and $\psi^{-1}$ have classical circuits with at most $s'_P(n)$ gates. Let $\epsilon$ be the statistical distance between $\psi(P)$ and $P'$, counting failure as an outcome. For $0\le i\le3\ell_x$ and all large $n$,
\[
 |W_i(P)-W_i(P')|\le\frac{4\Lambda\epsilon}{\eta}+2^{-\ell_x^2/2}.
\]
\end{lemma}

\begin{proof}
For each $K$, apply $\psi$ to the label of $T_i(P,K)$, both in the sampler of $P$ and in the additions. This permutes the success words and fixes $\bot$, so it changes $V$ by at most $2^{2\ell_x-\ell_x^2}$ (Lemma~\ref{lem:q-test}(i)). The result has the base law $P_0=\psi(P)$ and the addition $U_K(\psi^{-1}(a))$ at the label $a$. Put $q=\eta/\Lambda$ and $\Delta_a=P_0(a)-P'(a)$, so that $\sum_a|\Delta_a|\le2\epsilon$.

Let $K'$ be a key independent of $K$, and read labels as integers. For $0\le\vartheta\le\Lambda$, let $T_\vartheta$ be the trial that, on an event of probability $1/4$ of its coins, executes the sampler of $P'$ and keeps its label only if $a<\vartheta$; on a disjoint event of probability $1/4$, executes the sampler of $P$, applies $\psi$, and keeps the label only if $a\ge\vartheta$; on a disjoint event of probability $\eta$, draws a uniform label $a$ and returns it with probability $U_{K'}(a)$ if $a<\vartheta$ and $U_K(\psi^{-1}(a))$ if $a\ge\vartheta$; and fails otherwise. Then $T_0$ has the law of the relabeled trial and $T_\Lambda$ that of $T_i(P',K')$.

From $T_\vartheta$ to $T_{\vartheta+1}$ the active label is $a=\vartheta$. Puncture $K$ at $\psi^{-1}(a)$ and $K'$ at $a$, single points, which does not change the law. Replace the value of $K$ at $\psi^{-1}(a)$ in $T_\vartheta$, and the value of $K'$ at $a$ in $T_{\vartheta+1}$, by independent uniform fractions $u_1$ and $u_2$ on the grid of mesh $2^{-\ell_x^3}$; by Lemma~\ref{lem:q-prf} each replacement costs $2\delta(\kappa')$. Now the two trials give $a$ the masses $P_0(a)+qu_1$ and $P'(a)+qu_2$, and agree elsewhere. Couple $u_2=u_1+\Delta'_a$ modulo $1$, where $\Delta'_a$ is a multiple of $2^{-\ell_x^3}$ nearest to $\Delta_a/q$; then $u_2$ is uniform. If $|\Delta_a|<q$, the shift wraps around with probability at most $|\Delta_a|/q+2^{-\ell_x^3}$. When the shift stays in $[0,1)$, the masses at $a$ differ by at most $q2^{-\ell_x^3}$, failure absorbs the difference, and Lemma~\ref{lem:q-test}(i) bounds the change of $V$ by $2^{2\ell_x}(2^{-\ell_x^3}+2^{-\ell_x^2})$. A wrap costs at most $2$. If $|\Delta_a|\ge q$, the bound $2|\Delta_a|/q$ below is trivial. The coupling is only for the analysis: no reduction computes $\Delta_a$. Finally restore the second representation: the value of $K'$ at $a$ replaces $u_2$, at cost $2\delta(\kappa')$, and then the punctured keys are replaced by the keys themselves, which gives $T_{\vartheta+1}$.

The reductions have size $2^{(\log n)^{O(1)}}\le2^{\kappa'^{1/B}}$. So one step costs at most $2|\Delta_a|/q+2^{2\ell_x+3-\ell_x^2}$, using $\delta(\kappa')=2^{-\ell_x^2}$. Summing over the $\Lambda\le2^{\ell_x}$ labels and adding the relabeling and the two ends gives at most $4\epsilon/q+2^{3\ell_x+4-\ell_x^2}$, which proves the lemma.
\end{proof}

\subsection{One comparison with LPN for many pairs}\label{sec:q-round}

Write a label as $(j,Y)$, with a \emph{slot} $j$, $0\le j<2M$, and $Y\in\qbits^n$. Put $M_*=2MQ_s$. Give each slot $j$ an integer \emph{level} $l_j\ge0$, with $\sum_jl_j\le M_*$, and let $P$ be the label law with $P(j,Y)=l_j/(8MQ_s2^n)$. So the sampler of $P$ returns slot $j$ with probability $l_j/M_*$, with $Y$ uniform. A \emph{matching} is a set of disjoint ordered pairs $(j_-,j_+)$ of slots with $l_{j_-}=l_{j_+}=x>R_0$, where the level $x$ may vary from pair to pair. Let $o_j=-1$ if $j=j_-$ in a pair (the slot to be lowered), $o_j=1$ if $j=j_+$ in a pair (the slot to be raised), and $o_j=0$ for unmatched slots. Let $P'$ be the label law with levels $l_j+o_j$. The \emph{matching data} map a slot to whether it is matched and, if so, to its orientation, its partner and its level. A matched level satisfies $2x\le M_*$, so all new levels lie in $[0,M_*]$.

The comparison of Lemma~\ref{lem:q-round} below needs a sampler of $P'$ as well as one of $P$. In the schedule of Section~\ref{sec:q-schedule} both laws have samplers, but in a single pair the mass that moves is a fraction $1/(2x)$ of the pair's mass, which need not be dyadic. The following lemma shows that a sampler of $P$ and the matching data always give an exact sampler of $P'$.

\begin{lemma}[An exact sampler for the changed law]\label{lem:q-exact}\leanref{lem:q-exact}
Suppose $P$ has a sampler with at most $s_P(n)$ gates and coin inputs, and a circuit of at most $s_P(n)$ gates computes the matching data. Then for all large $n$ a sampler with at most $s'_P(n)$ gates and coin inputs, using the sampler of $P$ twice, samples $4P'$ exactly.
\end{lemma}

\begin{proof}
Let $q_j=l_j/M_*$ and $q'_j=(l_j+o_j)/M_*$ be the probabilities of slot $j$ under $4P$ and $4P'$, and $q_\bot=1-\sum_jq_j$, which is unchanged. Let $F_*=16M_*^2$, a power of two. For each matched level $x$ put $d_x=\lfloor F_*/x\rfloor/F_*$ and $u_x=1-xd_x$, so $0\le u_x<x/F_*$. For a matched slot $j$ at level $x$ put
\[
 t_j=u_x\,\frac{x+o_j}{Q_s},\qquad\bar u_j=u_x,\qquad\bar d_j=\begin{cases}d_x&o_j=-1,\\0&o_j=1,\end{cases}
\]
and set all three to zero for unmatched slots and for failure. Since $R_0<x\le M_*/2$, we have $\bar u_j\le1/(16M_*)$, $t_j\le1/(16Q_s)$ and $\bar d_j\le1/3$, and all these numbers are multiples of $1/(F_*Q_s)$.

The sampler draws $I$ and $I'$ independently from the sampler of $4P$ (each a slot or failure), a uniform slot $\tilde I\in[0,2M)$, and a uniform point $v$ of the grid of mesh $1/(F_*Q_s)$ in $[0,1)$. If $v<t_{\tilde I}$ it returns $\tilde I$; else if $v<t_{\tilde I}+\bar u_I$ it returns $I'$; else if $v<t_{\tilde I}+\bar u_I+\bar d_I$ it returns the partner of $I$; otherwise it returns $I$. On a slot it appends a uniform $Y$. The bounds above make the last interval non-empty, and the third interval is empty unless $I$ is a slot to be lowered.

Let $B_*=\qE\,t_{\tilde I}=\sum_j\bar u_jq'_j$, using $t_j/(2M)=u_x(x+o_j)/M_*=\bar u_jq'_j$. Since $\bar u$ is constant on each pair and $P'$ keeps the mass of every pair, $B_*=\sum_j\bar u_jq_j=\qE\,\bar u_I$. Slot $j$ is returned by the first interval with probability $\bar u_jq'_j$, by the second with probability $B_*q_j$, and by the last with probability $q_j(1-B_*-\bar u_j-\bar d_j)$, since $\tilde I$ is independent of $I$. In addition, if $j=j_+$ in a pair at level $x$, the third interval returns it with probability $q_{j_-}d_x=xd_x/M_*$; if $j=j_-$, then $\bar d_j=d_x$ and $q_jd_x=xd_x/M_*$. So an unmatched slot is returned with probability $q_j$, and a matched slot at level $x$ with probability
\[
 q_j+\bar u_j(q'_j-q_j)+o_j\frac{xd_x}{M_*}=q_j+o_j\frac{u_x+xd_x}{M_*}=q'_j.
\]
Failure is returned with probability $B_*q_\bot+(1-B_*)q_\bot=q_\bot$. The sampler queries the matching data at $I$ and $\tilde I$. Computing $\lfloor F_*/x\rfloor$ and the other quantities uses a constant number of operations on $O(\omega)$-bit integers. The fresh slot, grid point and $Y$ use $n+O(\omega)$ bits, so the sampler fits $s'_P(n)$.
\end{proof}

Now fix $i$ and take the initial sampler and matching data within the bounds of Lemma~\ref{lem:q-exact}. Let $w$ and $\chi_w$ be as in~\eqref{eq:q-weight}. For an instance $(\mathbf A,\mathbf y)$ let $P_{\mathbf A,\mathbf y}$ be the label law of the following sampler. Draw a slot $j$ with the sampler of $4P$, or fail. If $j$ is unmatched, return $(j,Y)$ with $Y$ uniform. If $j$ lies in a pair $(j_-,j_+)$ at level $x$, draw $(Y,Z)$ by the fixed-time selector on $(\mathbf A,\mathbf y)$ with probability $\zeta_x$, and uniformly from $\F^n\times\F$ otherwise, where $\zeta_x$ is $1/(x\chi_w)$ rounded down to $40n$ fractional bits; this is at most $1$ since $x>R_0=2^\omega$ and $\chi_w\ge2^{-\omega}$. Return $(j_+,Y)$ if $Z=0$, and $(j_-,Y)$ if $Z=1$. So the pair keeps its mass $2x/M_*$, and the selector decides how the pair shares it. This sampler uses one copy of the initial sampler, one call to the matching circuit and the extra work budgeted in Section~\ref{sec:q-add}, so it fits $s'_P(n)$. Put
\[
 T(\mathbf A,\mathbf y)=W_i(P_{\mathbf A,\mathbf y}),\qquad T_0=W_i(P),\qquad T_1=W_i(P'),
\]
where $T_1$ uses the sampler of Lemma~\ref{lem:q-exact} or another sampler of $P'$ with at most $s'_P(n)$ gates and coin inputs. The next lemma shows that $T$ is close to $T_0$ for uniform instances and close to $T_1$ for noisy ones of weight $w$.

\begin{lemma}[Two views of one instance]\label{lem:q-picture}\leanref{lem:q-picture}
Under the hypotheses of Lemma~\ref{lem:q-exact}, for $0\le i\le3\ell_x$ and all large $n$,
\[
 \qE\,|T(\mathbf A,\mathbf u)-T_0|\le2^{-(\tau_1-3)n/3},\qquad\qE\bigl[\,|T(\mathbf A,\mathbf A\mathbf s+\mathbf e)-T_1|\ \bigm|\ \wt(\mathbf e)=w\bigr]\le2^{-(\tau_1-3)n/3},
\]
where $\mathbf A$, $\mathbf u$ and $\mathbf s$ are uniform and $\mathbf e$ has independent entries, each $1$ with probability $p$.
\end{lemma}

\begin{proof}
Let $\Delta_n=\frac12\sqrt{2^{n+1}/L_s}+2\cdot2^{-40n}$.

\emph{Uniform instances.} The law $4P_{\mathbf A,\mathbf u}$ differs from $4P$ only through the selector draws, and the matched pairs have total mass at most $1$. So its distance from $4P$ is at most the distance of the fixed-time selector's output from $U_{n+1}$, which by Lemma~\ref{lem:q-selector}(a) and~(d) is at most $\Delta_n$ on average over $(\mathbf A,\mathbf u)$. The unscaled laws are at most this far apart, so Lemma~\ref{lem:q-smooth} with $\psi$ the identity gives $\qE|T-T_0|\le4\Lambda\Delta_n/\eta+2^{-\ell_x^2/2}$.

\emph{Noisy instances.} Fix $\mathbf s$ and $\mathbf e$ of weight $w$, and average over $\mathbf A$. Let $\psi_{\mathbf s}$ exchange the labels $(j_-,Y)$ and $(j_+,Y)$ of every pair of the matching, at every $Y$ with $\langle\mathbf s,Y\rangle=1$. It is its own inverse. Its circuit uses the matching data once, with a parity on $n$ bits and a selection of an $O(\omega)$-bit slot, so it has at most $s'_P(n)$ gates. In $\psi_{\mathbf s}(P_{\mathbf A,\mathbf y})$, a pair at level $x$ returns $(j_+,Y)$ exactly when $Z'=Z+\langle\mathbf s,Y\rangle$ is $0$. On the uniform branch $(Y,Z')$ is uniform. On the selector branch, by Lemma~\ref{lem:q-selector}(b) and~(d), $(Y,Z')$ is within $\frac12\sqrt{2^{n+1}/L_s}+2^{-40n}$ of $U_n\times B_w$ on average over $\mathbf A$. In the ideal law $Z'=0$ with probability $\frac12+\frac12\zeta_x\chi_w$, and $\zeta_x\chi_w$ lies within $2^{-40n}$ below $1/x$. So the ideal law gives $j_+$ and $j_-$ the masses $(x\pm1)/M_*$ of $4P'$, up to an error at most $2^{-40n}$ in total over all pairs. Hence $\qE_{\mathbf A}\SD(\psi_{\mathbf s}(4P_{\mathbf A,\mathbf y}),4P')\le\Delta_n$, and Lemma~\ref{lem:q-smooth} with $\psi=\psi_{\mathbf s}$ gives the second bound. The secret is used only in this analysis.

Finally, $4\Lambda/\eta=2^{n+\omega+3g+3}=2^{n+o(n)}$ and $\Delta_n\le2^{-(\tau_1-1)n/2+1}+2^{1-40n}$, since $\log L_s\ge\tau_1n$. Since $0<\tau_1-3<1$, the two contributions after multiplying by $4\Lambda/\eta$ have exponents $-(\tau_1-3)n/2+o(n)$ and $-39n+o(n)$. Each, and the term $2^{-\ell_x^2/2}$, is at most $2^{-(\tau_1-3)n/3}/3$ for large $n$.
\end{proof}

\begin{lemma}[One comparison with LPN]\label{lem:q-round}\leanref{lem:q-round}
Under the hypotheses of Lemma~\ref{lem:q-exact}, for $0\le i\le3\ell_x$ and all large $n$,
\[
 |W_i(P')-W_i(P)|\le2^{-\alpha H/2+o(\omega)}.
\]
The term $o(\omega)$ depends only on $n$, not on $P$, on the matching or on $i$.
\end{lemma}

\begin{proof}
To use the assumption without conditioning its input, we build a test $D$ of instances $(\mathbf A,\mathbf y)$. It samples two independent scores $S_1,S_2$ of trials $T_i(P_{\mathbf A,\mathbf y},K)$, for the same instance, and two independent scores $R_1,R_2$ of trials $T_i(P,K)$, each with fresh coins and a fresh key $K$. The product $Z_*=(S_1-R_1)(S_2-R_2)$ is an integer in $[-4,4]$, and its mean given the instance is $(T(\mathbf A,\mathbf y)-T_0)^2$. The test draws a uniform integer in $\{0,\dots,7\}$ and accepts if it is less than $4+Z_*$, so it accepts with probability $\frac12+\frac18(T(\mathbf A,\mathbf y)-T_0)^2$ given the instance. It applies $\mathcal A$ eight times, each with the same classical advice, and does classical work of size $2^{O((\log n)^{\beta-1})}$, so it is a test of $\mathcal Q$ (Section~\ref{sec:q-stat}, after the definition of the score) of size $2^{(\log n)^{O(1)}}<2^{\alpha H}$ for large $n$. By Assumption~\ref{ass:q-lpn},
\[
 \qE_{\mathrm{noisy}}(T-T_0)^2\le\qE_{\mathrm{unif}}(T-T_0)^2+8\cdot2^{-\alpha H}\le2^{1-(\tau_1-3)n/3}+8\cdot2^{-\alpha H},
\]
where the second step uses $|T-T_0|\le2$ and Lemma~\ref{lem:q-picture}. Here the noise has its Bernoulli law. As the square is non-negative, conditioning on $\wt(\mathbf e)=w$ multiplies this bound by at most $1/\Pr[\wt(\mathbf e)=w]\le2^{o(\omega)}$, by~\eqref{eq:q-weight}. By Lemma~\ref{lem:q-picture} and Cauchy--Schwarz,
\[
 |T_1-T_0|\le\qE\bigl[|T-T_1|\bigm|w\bigr]+\qE\bigl[|T-T_0|\bigm|w\bigr]\le2^{-(\tau_1-3)n/3}+\sqrt{2^{o(\omega)}\bigl(2^{1-(\tau_1-3)n/3}+8\cdot2^{-\alpha H}\bigr)},
\]
which is $2^{-\alpha H/2+o(\omega)}$ since $H=o(n)$.
\end{proof}

\subsection{A schedule with succinct intermediate samplers}\label{sec:q-schedule}

We now arrange the comparisons of Lemma~\ref{lem:q-round} in rounds. Initially the first $M$ slots have level $Q_s$ and form the \emph{main pairs} $(2j,2j+1)$, $0\le j<M/2$. The \emph{extra slots} $c_y=M+y-1$, $1\le y<2Q_s$, have level $y$, and all other slots have level $0$. This fits in $2M$ slots, and the levels sum to $MQ_s+Q_s(2Q_s-1)\le M_*$; the main mass is $1/8$ and the extra mass is $(2Q_s-1)/(8M)$. The goal is to bring every main pair to levels $(R_0,2Q_s-R_0)$ and every extra slot back to its initial level. We do this in phases $d=0,1,\dots,Q_s-R_0-1$. Phase $d$ takes every main pair from $(x_-,x_+)$ to $(x_--1,x_++1)$, where
\[
 x_-=Q_s-d,\qquad x_+=Q_s+d,
\]
and restores the extra slots. A main pair cannot move directly when $d>0$, since its two slots have different levels; the extra slots carry the unit through the levels in between.

\paragraph{One pair.} In phase $d$, main pair $j$ takes the steps $x=x_-,\dots,x_+$. Step $x$ lowers the slot $j^-_x$ and raises the slot $j^+_x$, where
\[
 j^-_x=\begin{cases}2j&x=x_-,\\c_{x-1}&x>x_-,\end{cases}\qquad
 j^+_x=\begin{cases}2j+1&x=x_+,\\c_x&x<x_+.\end{cases}
\]
Taken in increasing order, both slots of step $x$ have level $x$: the first step lowers $2j$ at level $x_-$; each later step lowers the extra slot that its predecessor raised and raises the next extra slot at its initial level; and the last step raises $2j+1$ at level $x_+$. In the end $2j$ has been lowered once, $2j+1$ raised once, and each extra slot used in the sweep raised and lowered once. When $d=0$ the only step lowers $2j$ and raises $2j+1$.

\paragraph{Rounds.} In round $k\ge0$ of phase $d$, main pair $j$ takes step $x=x_-+k-2j$ if $x_-\le x\le x_+$, and is idle otherwise. Let $P_{d,k}$ be the label law before round $k$ of phase $d$, and let
\[
 C_k=\{x_-+k-2j-1:\ 0\le j<M/2,\ 1\le k-2j\le2d\}.
\]

\begin{lemma}[The schedule]\label{lem:q-schedule}\leanref{lem:q-schedule}
Fix a phase $d$ and a round $k\ge0$.
\begin{enumerate}[label=(\alph*)]
\item Before round $k$, main pair $j$ has levels $x_--\one_{\{k>2j\}}$ and $x_++\one_{\{k>2j+2d\}}$, the extra slots $c_y$ with $y\in C_k$ are one above their initial level, and all other extra slots are at their initial level.
\item The steps of round $k$ form a matching for $P_{d,k}$, at levels greater than $R_0$, and $P_{d,k+1}$ is the changed law.
\item After the rounds $k<M+2Q_s$, every main pair is at $(x_--1,x_++1)$ and every extra slot is at its initial level; this is the law $P_{d+1,0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove~(a) by induction on $k$, together with~(b). At $k=0$ no pair has moved and $C_0$ is empty. Assume~(a) before round $k$. Active pairs $j$ have steps $x=x_-+k-2j$ that differ by non-zero multiples of two, so the slots $c_{x-1},c_x$ of distinct active pairs are distinct, and the pairs of slots of the round are disjoint. Their levels are right. If $x=x_-$, then $k=2j$ and slot $2j$ is still at $x_-$. If $x>x_-$, then $1\le k-2j\le2d$, so $x-1\in C_k$ and $c_{x-1}$ is at level $x$. If $x<x_+$, then $x$ has the parity of $x_-+k$, unlike the elements of $C_k$, so $c_x$ is at its initial level $x$. If $x=x_+$, then $k-2j=2d$ and slot $2j+1$ is still at $x_+$. All these levels are at least $x_-\ge R_0+1$, which gives~(b).

After the round, slot $2j$ has been lowered if $k=2j$, and slot $2j+1$ raised if $k=2j+2d$, as~(a) asserts at $k+1$. An active pair with $x<x_+$ has raised $c_x$, and $x=x_-+(k+1)-2j-1$ with $1\le k+1-2j\le2d$; an active pair with $x>x_-$ has lowered $c_{x-1}$. So the raised extra slots are exactly those indexed by $C_{k+1}$, which completes the induction. For~(c), pair $j$ takes its last step in round $2j+2d\le M-2+2d<M+2Q_s$, so after these rounds $C_k$ is empty and every main pair has moved.
\end{proof}

\begin{lemma}[Sampling by rank]\label{lem:q-rank}\leanref{lem:q-rank}
For all large $n$, given $0\le d<Q_s-R_0$ and $0\le k\le M+2Q_s$, one circuit samples $4P_{d,k}$ exactly and another computes the matching data for a given slot. Each has at most $s_P(n)$ gates. The sampler uses at most $s_P(n)$ coin inputs. It also samples the terminal law $P_{Q_s-R_0,0}$, with main levels $(R_0,2Q_s-R_0)$ and the initial extra levels.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:q-schedule}(a), main pair $j$ has level sum $2Q_s-\one_{\{1\le k-2j\le2d\}}$, so the first $a$ main pairs have level sum $2Q_sa-\#\{0\le j<a:1\le k-2j\le2d\}$. The first $a$ extra slots have level sum $a(a+1)/2+|C_k\cap[1,a]|$. Both corrections count the integers of an interval, or of a progression of step two in an interval, and have closed forms. Draw a uniform rank $\varrho\in[0,M_*)$, a power of two. If $\varrho$ is at least the sum of all levels, fail. Otherwise find, by binary search with these prefix sums, the slot $j$ with $l_0+\dots+l_{j-1}\le\varrho<l_0+\dots+l_j$, and return $(j,Y)$ with $Y$ uniform. This samples $4P_{d,k}$ exactly.

For the matching data, slot $2j$ is lowered exactly when $k=2j$, at level $x_-$, and slot $2j+1$ is raised exactly when $k=2j+2d$, at level $x_+$. An extra slot $c_y$ with $x_-\le y<x_+$ is raised in step $x=y$ by the pair $j=(x_-+k-y)/2$, or lowered in step $x=y+1$ by the pair $j=(x_-+k-y-1)/2$, whichever of these is an integer in $[0,M/2)$; otherwise it is unmatched in round $k$. The partner and the level then follow from the definition of the steps. Use $\log Q_s$ bits for $d$ and $\log M+2$ bits for $k$, since $2Q_s\le M$. The terminal input $(Q_s-R_0,0)$ fits these widths and gives the terminal levels by the same prefix sums. Each prefix computation uses a constant number of operations on $O(\omega)$-bit integers, including a possible last slot of an incomplete main pair. Thus the search and the matching computation use $O(\omega^3+n)$ gates by ordinary integer arithmetic, and the sampler uses $n+\log M_*$ coins. Both bounds are at most $n^2$ for large $n$, since $\omega=\Theta(\sqrt n/\log n)$.
\end{proof}

In the test of Lemma~\ref{lem:q-round} for one round, the phase and the round are fixed as classical advice. The number of rounds is what the explicit gap of Assumption~\ref{ass:q-lpn} must account for. Let $\epsilon_1=(\alpha(b-1)/(2\tau_1\tau_2)-2)/3$, which is positive since $4\tau_1\tau_2<\alpha(b-1)$.

\begin{lemma}[All rounds for one suffix length]\label{lem:q-sweep}\leanref{lem:q-sweep}
Let $P_{\mathrm{start}}=P_{0,0}$ and $P_{\mathrm{end}}=P_{Q_s-R_0,0}$, the law with main pairs at $(R_0,2Q_s-R_0)$ and extra slots at their initial levels, both with the samplers of Lemma~\ref{lem:q-rank}. For $0\le i\le3\ell_x$ and all large $n$, $|W_i(P_{\mathrm{end}})-W_i(P_{\mathrm{start}})|\le2^{-\epsilon_1\omega}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:q-schedule}, the laws $P_{d,k}$ for $0\le d<Q_s-R_0$ and $0\le k\le M+2Q_s$ lead from $P_{\mathrm{start}}$ to $P_{\mathrm{end}}$, each round by a matching at levels greater than $R_0$, and Lemma~\ref{lem:q-rank} gives the required $s_P(n)$ bounds on the initial sampler and matching data in every round. Use the rank sampler for the changed law as well, which fits $s'_P(n)$. There are $(Q_s-R_0)(M+2Q_s)\le2MQ_s=2^{2\omega+3g+1}$ rounds. Each costs at most $2^{-\alpha H/2+o(\omega)}$ by Lemma~\ref{lem:q-round}, plus $2^{2\ell_x-\ell_x^2}$ for the change of sampler between phases. Since $\omega=(\tau_1\tau_2/(b-1)+o(1))H$, we have $\alpha H/2=(2+3\epsilon_1+o(1))\omega$, so the total is at most $2^{2\omega+3g+1-(2+2\epsilon_1)\omega+o(\omega)}\le2^{-\epsilon_1\omega}$ for large $n$, as $g=o(\omega)$.
\end{proof}

\subsection{Removing the additional masses}\label{sec:q-finish}

It remains to connect $\qmU_{r+i}$ with the start of the schedule, and the end of the schedule with $\qmU_{r+i-1}$. The extra slots, the random additions and the difference between the actual end $(R_0,2Q_s-R_0)$ and the ideal end $(0,2Q_s)$ all have mass at most $2^{-g}$, so Lemma~\ref{lem:q-test}(ii) adds or removes each of them. Let $u_*=\lfloor g/2\rfloor$. Since $g=\Theta(n^{1/4}/\sqrt{\log n})$, we have $\ell_x^{1/(5\nu)}\le u_*\le\ell_x$ for large $n$.

\begin{lemma}[One suffix bit]\label{lem:q-remove}\leanref{lem:q-remove}
For $1\le i\le3\ell_x$ and all large $n$, $|V(\qmU_{r+i})-V(\qmU_{r+i-1})|\le7\cdot2^{-u_*^c}+2^{-\epsilon_1\omega}$.
\end{lemma}

\begin{proof}
Whenever a component specifies a successful slot below, it appends an independent uniform $n$-bit label field. Every successful coarse label is written with the prescribed prefix, an independent uniform suffix of length $i$, and the prescribed padding. Every fraction $\theta$ below is a power of two at most $2^{-g}\le2^{-2u_*}$, with at most $g+4\le\ell_x^2$ fractional bits. So Lemma~\ref{lem:q-test}(ii), with $\varepsilon_0=1/(5\nu)$ and $u=u_*$, costs $2^{-u_*^c}$ each time we use it. Each use of Lemma~\ref{lem:q-test}(i) below has $d=0$ and costs $2^{2\ell_x-\ell_x^2}$; there are at most twelve, and together they cost less than $2^{-u_*^c}$.
\begin{enumerate}
\item \emph{The main slots.} Let $X_1$ be the trial with suffix length $i$ whose label law puts mass $1/(8M2^n)$ on each label $(j,Y)$ with $j<M$, and nothing elsewhere. Since $j<M$, the first bit of the slot is $0$. Moving this fixed bit into the padding permutes the success words, fixes $\bot$, and carries the law of $X_1$ to that of $\qmU_{r+i}$. So Lemma~\ref{lem:q-test}(i) relates $V(\qmU_{r+i})$ and $V(X_1)$.
\item \emph{The extra slots.} Let $Y_E$ draw a uniform rank in $[0,2Q_s^2)$ and return $c_y$, with a uniform $Y$, if the rank lies in $[y(y-1)/2,\ y(y+1)/2)$ for some $1\le y<2Q_s$; it fails on the remaining $Q_s$ ranks. So $Y_E$ returns $c_y$ with probability $y/(2Q_s^2)$. With $Z$ the trial $X_1$ scaled by two and $\theta=Q_s/(4M)=2^{-g-2}$, the trial $M_\theta$ gives $c_y$ the mass $y/(8MQ_s)$ of level $y$. So $M_\theta$ has the law of the trial of $P_{\mathrm{start}}$ without additions, and Lemma~\ref{lem:q-test}(ii) relates it to $M_0$, which has the law of $X_1$.
\item \emph{The additions.} For each $K$, the trial $T_i(P_{\mathrm{start}},K)$ is $M_\eta$, with $Z$ the sampler of $P_{\mathrm{start}}$ failing with probability $1/2$, and $Y$ the draw of a uniform label returned with probability $U_K(a)$. Lemma~\ref{lem:q-test}(ii) with $\theta=\eta=2^{-g}$ relates it to $M_0$, the trial of step~2. Averaging over $K$ reaches $W_i(P_{\mathrm{start}})$.
\item \emph{The rounds.} Lemma~\ref{lem:q-sweep} relates $W_i(P_{\mathrm{start}})$ and $W_i(P_{\mathrm{end}})$, at cost $2^{-\epsilon_1\omega}$.
\item \emph{Back.} Remove the additions and then the extra slots, as in steps~3 and~2. This leaves the trial $X_2$ whose label law has main pairs at $(R_0,2Q_s-R_0)$ and nothing else.
\item \emph{The residual masses.} The actual end and the ideal end, with main pairs at $(0,2Q_s)$, share the mass $(2Q_s-R_0)/(8MQ_s)$ on each higher slot $2j+1$. Let $Z$ pick a uniform main pair $j$ and return slot $2j+1$ with probability $(2Q_s-R_0)/(8Q_s)$, a dyadic number, failing otherwise. Let $Y_{\mathrm{low}}$ return a uniform lower slot $2j$, and $Y_{\mathrm{high}}$ a uniform higher slot $2j+1$, with a uniform $Y$. With $\theta=R_0/(16Q_s)=2^{-g-4}$, $M_\theta$ with $Y_{\mathrm{low}}$ has the law of $X_2$, and $M_\theta$ with $Y_{\mathrm{high}}$ has the law of the ideal end. Two uses of Lemma~\ref{lem:q-test}(ii), through $M_0$, relate them.
\item \emph{The ideal end.} Its successes are the labels $(2j+1,Y)$ with $j<M/2$, so the slot has a fixed first bit $0$ and a fixed last bit $1$. Flipping the fixed $1$ and moving both fixed bits into the padding permutes the success words, fixes $\bot$, and gives the law of $\qmU_{r+i-1}$. Lemma~\ref{lem:q-test}(i) relates the two.
\end{enumerate}
Steps~2, 3, 5 and~6 use Lemma~\ref{lem:q-test}(ii) six times, which proves the bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:q-modes}]
Part~(a) is Lemma~\ref{lem:q-family}. For part~(b), let $C_{\mathcal A}\ge1$, and let $\mathcal A$ be a test of size at most $2^{(\log n)^{C_{\mathcal A}}}$ on public keys, as in Section~\ref{sec:q-stat}. The public keys of modes $0$ and $1$ have the laws $\qmP(\varphi_0)$ and $\qmP(\varphi_1)$, so the advantage of $\mathcal A$ is $|\gamma|$. We have $r=n+\omega+2g\le2n$ for large $n$. By Lemma~\ref{lem:q-test}(iii) with $c_r=2$, and by Lemma~\ref{lem:q-remove} for each $1\le i\le3\ell_x$,
\[
 |\gamma|\le|\gamma-V(\qmU_{r+3\ell_x})|+\sum_{i=1}^{3\ell_x}|V(\qmU_{r+i})-V(\qmU_{r+i-1})|+|V(\qmU_r)|
 \le2^{2-\ell_x}+3\ell_x\bigl(7\cdot2^{-u_*^c}+2^{-\epsilon_1\omega}\bigr)+2^{-\ell_x^{c^2/3}}.
\]
Here $u_*^c=n^{c/4-o(1)}$, $\omega=\Theta(\sqrt n/\log n)$, $\ell_x=n^\nu$ and $\nu c^2/3>2c/3$. So $|\gamma|\le2^{-n^{c/5}}$ for all large $z$, and $\varepsilon=c/5$ will do. The threshold depends on $C_{\mathcal A}$ through the lemmas above.
\end{proof}

\providecommand{\qObf}{\mathcal{O}^{\star}}
\providecommand{\qQP}{\mathrm{QP}}
\providecommand{\qbra}[1]{\langle #1\rvert}
\providecommand{\qJP}{\mathsf{JP}}
\providecommand{\qKey}{\Key}
\providecommand{\qInv}{\mathsf{Inv}}
\providecommand{\qPrep}{\mathsf{Prep}}
\providecommand{\qEnc}{\mathsf{QEnc}}
\providecommand{\qDec}{\mathsf{QDec}}
\providecommand{\qCNOT}{\mathrm{CNOT}}
\providecommand{\qop}[1]{\mathsf{#1}}

\section{Quantum FHE}\label{sec:qfhe}

This section proves Theorem~\ref{thm:Q-fhe}. The scheme keeps the common shape of Section~\ref{sec:ov-shape}: keys derived from a puncturable pseudorandom function of the level, one obfuscated program that takes the level as an input, and a proof that changes the levels from the top down. Four things differ. The base encryption is the dual-mode family of Definition~\ref{def:dm}, which hides perfectly in its common-image mode; so, used in the role of Part~I's $\Pi$, it has hiding error zero, and no inner obfuscator for probabilistic programs is needed. The evaluation key is one perfectly correct obfuscation of a deterministic program with two interfaces. A $T$ gate needs a correction state, which the evaluator prepares with a key of the same family at a larger size whose mode is a hidden pad bit; the program computes the correction itself. Every gate uses one level, and the proof changes each level in four steps. Evaluation is exact, since the family has its image properties on every random tape.

In Section~\ref{sec:q-keys} we use the family as a base key and as a gadget key. Section~\ref{sec:q-program} defines the joint program and Section~\ref{sec:q-eval} the scheme and its correctness. Section~\ref{sec:q-security} bounds the advantage of an adversary by the gaps of the components (Proposition~\ref{prop:q-compiler}), Section~\ref{sec:q-sizes} chooses the sizes so that this bound is negligible, Section~\ref{sec:q-output} treats the output, compactness and the classical client, and Section~\ref{sec:q-proof} proves Theorem~\ref{thm:Q-fhe}. The family and the other primitives enter only through Definition~\ref{def:dm}, Construction~\ref{con:q-family}, Proposition~\ref{prop:q-modes} and Lemmas~\ref{lem:q-gen}, \ref{lem:q-prf} and~\ref{lem:q-perfect}, which Lemma~\ref{lem:q-ingredients} collects, so this section can be read before Section~\ref{sec:q-modes}.

\subsection{The dual-mode family at two sizes}\label{sec:q-keys}

\paragraph{Setup.} Tests and adversaries are the quantum tests of Section~\ref{sec:q-model}, with classical advice. On one qubit, $X$ and $Z$ are the Pauli gates, $H$ is the Hadamard gate, $S=\mathrm{diag}(1,\mathrm i)$ and $T=\mathrm{diag}(1,\omega)$ with $\omega=e^{\mathrm i\pi/4}$. $\qCNOT_{1\to2}$ is the controlled NOT with control qubit~$1$ and target qubit~$2$. For bits $x,z$ the operator $X^xZ^z$ is a \emph{Pauli pad}~\cite{BJ15}; on several qubits we use tensor products of pads. For operators or vectors, $A\doteq B$ means $A=\eta B$ for a complex number $\eta$ with $|\eta|=1$, that is, equality up to a global phase. For bit strings $d,u$ of equal length, $d\cdot u\in\F$ is their inner product. A register $E$ is any further quantum system, for instance a reference system held by the adversary.

\paragraph{The family.} We use the family of Definition~\ref{def:dm} at sizes $t$ that are large powers of four (Lemma~\ref{lem:q-ingredients}(a)), in the following form. A classical generator $(k,a)=\qKey_t(x;\varrho)$ takes a mode $x\in\{0,1\}$ and a tape $\varrho\in\{0,1\}^{\ell_{\mathrm{tape}}(t)}$, and outputs a public key $k$ and a trapdoor $a$. The key describes two injective \emph{branches}
\[
 f_{k,b}\colon\{0,1\}^{\ell_x(t)}\longrightarrow\{0,1\}^{\ell_y(t)},\qquad b\in\{0,1\},
\]
which a classical circuit evaluates from $k$, $b$ and the input. The trapdoor gives a deterministic inversion: $\qInv_a(b,y)$ is the preimage of $y$ under $f_{k,b}$ if $y\in\operatorname{im}f_{k,b}$, and $\bot$ otherwise. For every tape, the two images are equal in mode~$0$ (the common-image mode) and disjoint in mode~$1$ (the disjoint mode). The \emph{mode gap} of a test is its advantage in distinguishing the public key of $\qKey_t(0;U)$ from the public key of $\qKey_t(1;U)$, for a uniform tape $U$. Section~\ref{sec:q-modes} constructs the family (Construction~\ref{con:q-family}) and bounds its mode gap (Proposition~\ref{prop:q-modes}); Lemma~\ref{lem:q-ingredients} below recalls the bounds we use. Everything in this subsection holds for every tape.

\paragraph{Base key.} We use the family in two ways. As a base key, it encrypts pad bits and gate results at its level, in the role of Part~I's $\Pi$. Its decryption is defined on every string, and in the common-image mode its hiding error is zero.

\begin{lemma}[Base key]\label{lem:q-base}\leanref{lem:q-base}
Let $(k,a)=\qKey_t(x;\varrho)$ for a mode $x$ and a tape $\varrho$. For a bit $w$ and $u\in\{0,1\}^{\ell_x(t)}$ put $\Enc_k(w;u)=f_{k,w}(u)$. For $c\in\{0,1\}^{\ell_y(t)}$ let $\Dec_a(c)=1$ if $\qInv_a(1,c)\ne\bot$ and $\qInv_a(0,c)=\bot$, and $\Dec_a(c)=0$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item If $x=1$, then $\Dec_a(\Enc_k(w;u))=w$ for every bit $w$ and every $u$.
\item If $x=0$, then for uniform $U$ the strings $\Enc_k(0;U)$ and $\Enc_k(1;U)$ are both uniform on the common image of the branches; so they have the same law.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The string $c=f_{k,w}(u)$ lies in the image of branch $w$. In mode~$1$ the images are disjoint, so $c$ is not in the image of branch $1-w$. Hence $\qInv_a(w,c)\ne\bot$ and $\qInv_a(1-w,c)=\bot$, and $\Dec_a(c)=w$. (b) Each branch is injective, so $f_{k,w}(U)$ is uniform on $\operatorname{im}f_{k,w}$. In mode~$0$ this set is the same for $w=0$ and $w=1$.
\end{proof}

We write $\ellct=\ell_y(t)$ for the length of a base ciphertext.

\paragraph{Gadget key.} As a gadget key, the family is used at a larger size $t_g$. Following the dual-mode preparation idea of~\cite{GV24,BK24}, a key $h$ whose mode is a hidden bit $x$ lets anyone prepare a qubit that is an eigenstate of $X$ if $x=0$ and of $Z$ if $x=1$, and the trapdoor tells which eigenstate it is. Let $(h,\hat a)=\qKey_{t_g}(x;\varrho)$. The procedure $\qPrep(h)$ does the following.
\begin{enumerate}[label=\arabic*.]
\item Prepare $2^{-(\ell_x(t_g)+1)/2}\sum_{b,u}\qket b\qket u\qket{f_{h,b}(u)}$, where $b$ is a bit and $u\in\{0,1\}^{\ell_x(t_g)}$, by Hadamard gates and a reversible evaluation of the branches that returns its workspace to $\qket0$.
\item Measure the last register, with outcome $y$.
\item Apply Hadamard gates to the register of $u$ and measure it, with outcome $d$.
\item Output $(y,d)$ and the remaining qubit, the register of $b$.
\end{enumerate}
The next lemma gives the remaining qubit. It is the auxiliary state of the $T$ gate in Section~\ref{sec:q-eval}.

\begin{lemma}[Gadget key]\label{lem:q-gadget}\leanref{lem:q-gadget}
Let $(h,\hat a)=\qKey_{t_g}(x;\varrho)$ for a mode $x$ and a tape $\varrho$, and let $\mu_y$ be the number of pairs $(b,u)$ with $f_{h,b}(u)=y$. Then $\qPrep(h)$ outputs $(y,d)$ with probability $\mu_y2^{-(2\ell_x(t_g)+1)}$; in particular $y$ lies in the image of a branch. Given $(y,d)$, the remaining qubit is, up to a global phase,
\begin{equation}\label{eq:q-states}
 \begin{cases}
  Z^r\qket{+},\quad r=d\cdot(u_0\oplus u_1), & \text{if } x=0, \text{ where } f_{h,0}(u_0)=f_{h,1}(u_1)=y,\\
  \qket b, & \text{if } x=1, \text{ where } y\in\operatorname{im}f_{h,b}.
 \end{cases}
\end{equation}
The trapdoor recovers $r$ or $b$ from $(y,d)$: if $x=0$, then $u_0=\qInv_{\hat a}(0,y)$ and $u_1=\qInv_{\hat a}(1,y)$, and if $x=1$, then $b$ is the branch with $\qInv_{\hat a}(b,y)\ne\bot$. The procedure $\qPrep(h)$ is a quantum circuit of size polynomial in $\ell_x(t_g)+\ell_y(t_g)$ and in the size of a classical circuit that evaluates the branches from $h$.
\end{lemma}

\begin{proof}
Write $\ell=\ell_x(t_g)$. Hadamard gates on $\qket0^{\otimes(\ell+1)}$ give $2^{-(\ell+1)/2}\sum_{b,u}\qket b\qket u$. A classical circuit for $(b,u)\mapsto f_{h,b}(u)$ becomes a reversible one, with at most one Toffoli gate, two CNOT gates and one NOT gate and a fresh qubit for each gate, as in Section~\ref{sec:q-model}. We copy its output into a register of $\ell_y(t_g)$ qubits by CNOT gates and then apply the reversible circuit backwards. This returns the workspace to $\qket0$ and gives the state of step~1 exactly, with the stated size.

Measuring the last register gives $y$ with probability $\mu_y2^{-(\ell+1)}$ and leaves $\mu_y^{-1/2}\sum\qket b\qket u$, the sum over the pairs with $f_{h,b}(u)=y$. Both branches are injective, so $\mu_y\le2$. If $x=0$, the images are equal, so $\mu_y=2$ and the two pairs are $(0,u_0)$ and $(1,u_1)$. If $x=1$, the images are disjoint, so $\mu_y=1$ and the one pair is $(b,u_b)$ with $y\in\operatorname{im}f_{h,b}$.

Hadamard gates map $\qket u$ to $2^{-\ell/2}\sum_d(-1)^{d\cdot u}\qket d$. If $x=0$, the state becomes
\[
 2^{-\ell/2}\sum_d\qket d\otimes 2^{-1/2}\bigl((-1)^{d\cdot u_0}\qket0+(-1)^{d\cdot u_1}\qket1\bigr),
\]
with the registers reordered. Each $d$ has probability $2^{-\ell}$, and the remaining qubit is
\[
 (-1)^{d\cdot u_0}2^{-1/2}\bigl(\qket0+(-1)^{r}\qket1\bigr)=(-1)^{d\cdot u_0}Z^r\qket+ .
\]
If $x=1$, the state is $\qket b\otimes2^{-\ell/2}\sum_d(-1)^{d\cdot u_b}\qket d$, each $d$ has probability $2^{-\ell}$, and the remaining qubit is $\qket b$. In both cases $(y,d)$ has probability $\mu_y2^{-(\ell+1)}\cdot2^{-\ell}$. The statement on the trapdoor holds by the definition of $\qInv$.
\end{proof}

The scheme and its proof use only the image properties of the family and its mode gap. We use no adaptive hardcore-bit property.

\subsection{The joint evaluation program}\label{sec:q-program}

Each level $i$ of the scheme has a base key $k_i$ in the disjoint mode, derived from a pseudorandom function of $i$. The evaluation key is one program, obfuscated once, which serves all levels. On a level $i$ and a ciphertext $c$ of level $i-1$, its interface $\qGadget$ returns a gadget key whose mode is the plaintext of $c$. Its interface $\qStep$ returns a ciphertext of level $i$ of a bit computed from ciphertexts of level $i-1$ and, for a $T$ gate, from measurement outcomes.

\paragraph{Parameters.} Put
\[
 e_L=\lceil\log(\lambda+2)\rceil^2,\qquad L=2^{e_L}-1.
\]
A level is an integer $i$ with $0\le i\le L$, written in $e_L$ bits; level~$0$ is the all-zero string. The sizes $t$, $t_g$ (powers of four) and $Q$ are functions of $\lambda$, computable in time polynomial in $\lambda$, chosen in Section~\ref{sec:q-sizes}. We write $\ell_{\mathrm{key}}(t_g)$ for the length of a public key at size $t_g$. A \emph{query} is a string
\[
 q=(\mathrm{op},c,c',y,d,m),\qquad c,c'\in\{0,1\}^{\ellct},\ y\in\{0,1\}^{\ell_y(t_g)},\ d\in\{0,1\}^{\ell_x(t_g)},\ m\in\{0,1\},
\]
where $\mathrm{op}$ is a $3$-bit tag. So a query has
\[
 A_q=2\ellct+\ell_y(t_g)+\ell_x(t_g)+4
\]
bits. A query is \emph{valid} if its tag names one of the six operations of the table in Construction~\ref{con:q-program} and the fields that this operation does not use are zero. For each level there are at most $2+2^{\ellct}+2\cdot2^{2\ellct}+2^{2\ellct+\ell_y(t_g)+\ell_x(t_g)+1}\le2^{A_q}$ valid queries.

\begin{construction}[The joint program]\label{con:q-program}\leanref{con:q-program}
The program has the following data hardwired: a root pair $(k_0,a_0)=\qKey_t(1;\varrho_0)$, and keys $K$, $R$ and $F$ of three puncturable pseudorandom functions (Construction~\ref{con:ggm}, at seed length $Q$) with input lengths $e_L$, $e_L+\ellct$ and $e_L+A_q$ and output lengths $\ell_{\mathrm{tape}}(t)$, $\ell_{\mathrm{tape}}(t_g)$ and $\ell_x(t)$. We write $K(i)=\PRF(K,i)$, and likewise $R(i,c)$ and $F(i,q)$. For $1\le i\le L$ and $c\in\{0,1\}^{\ellct}$ put
\begin{align*}
 (k_i,a_i)&=\qKey_t(1;K(i)), & D_i(c)&=\Dec_{a_{i-1}}(c),\\
 (h_i(c),\hat a_i(c))&=\qKey_{t_g}(D_i(c);R(i,c)).
\end{align*}
At $i=1$ the trapdoor $a_0$ is the root's. For a valid query $q$ the bit $B_i(q)$ is given by the table.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Operation & Fields used after the tag & $B_i(q)$\\
\midrule
$\qop{zero}$, $\qop{one}$ & none & $0$, $1$\\
$\qop{copy}$ & $c$ & $D_i(c)$\\
$\qop{xor}$ & $c,c'$ & $D_i(c)\oplus D_i(c')$\\
$\qop{nand}$ & $c,c'$ & $1\oplus D_i(c)D_i(c')$\\
$\qop{T}$ (correction) & $c,c',y,d,m$ & $D_i(c')\oplus\Delta_i(c,y,d,m)$\\
\bottomrule
\end{tabular}
\end{center}
For the last row let $x=D_i(c)$, recompute $\hat a_i(c)$ from the same tape $R(i,c)$, and put
\begin{equation}\label{eq:q-correction}
 \Delta_i(c,y,d,m)=
 \begin{cases}
  d\cdot(u_0\oplus u_1) & \text{if } x=0 \text{ and } u_b=\qInv_{\hat a_i(c)}(b,y)\ne\bot \text{ for } b=0,1,\\
  b\oplus m & \text{if } x=1 \text{ and } \qInv_{\hat a_i(c)}(b,y)\ne\bot,\\
  0 & \text{if $y$ lies in neither image}.
 \end{cases}
\end{equation}
The two interfaces are, for $1\le i\le L$, $c\in\{0,1\}^{\ellct}$ and valid $q$,
\begin{align}
 \qGadget(i,c)&=h_i(c),\label{eq:q-gadget}\\
 \qStep(i,q)&=\Enc_{k_i}\bigl(B_i(q);F(i,q)\bigr).\label{eq:q-step}
\end{align}
The program $\qJP$ reads an interface bit, a level $i$ of $e_L$ bits and a string $p$ of $A_q$ bits. If the interface bit is $0$, $i\ne0$ and $p=c\Vert0^{A_q-\ellct}$, it returns $\qGadget(i,c)$. If the interface bit is $1$, $i\ne0$ and $p$ is a valid query, it returns $\qStep(i,p)$. On every other input it returns the all-zero string. Every response is padded with zeros to $\ell_{\mathrm{resp}}=\max(\ell_{\mathrm{key}}(t_g),\ellct)$ bits.
\end{construction}

So every valid address, that is, an interface with a level $i\ne0$ and a ciphertext or a valid query, has exactly one encoding. Three properties of the program matter below.
\begin{itemize}
\item The responses of level $i$ use at most two base keys: the trapdoor $a_{i-1}$, from $K(i-1)$ or the root, and the public key $k_i$, from $K(i)$. No algorithm generates the list of all $L$ keys.
\item The rules are total: $D_i$ and $\Delta_i$ are defined on every string, including values of $(y,d,m)$ that no measurement produces. The program releases only public gadget keys and base ciphertexts. In mode~$0$ both inversions succeed for every $y$ in the common image, and in mode~$1$ at most one does, so~\eqref{eq:q-correction} is well defined.
\item The correction is computed inside the program by ordinary decryption, $\Dec_{a_{i-1}}$ and $\qInv_{\hat a_i(c)}$. So we avoid the requirement of the generic compiler of~\cite{GV24} that decryption lie in $\mathsf{NC}^1$.
\end{itemize}
The rows $\qop{zero}$, $\qop{one}$ and $\qop{nand}$ are not needed for Clifford$+T$ circuits; they let the program also evaluate classical gates on encrypted bits.

\subsection{The scheme, evaluation and correctness}\label{sec:q-eval}

A quantum message is hidden by Pauli pads whose bits are encrypted under the base key of level~$0$~\cite{BJ15}. Each gate moves all pads to the next level by calls to $\qStep$. Clifford gates update the pad bits by linear maps (Lemma~\ref{lem:q-clifford}), and a $T$ gate uses a gadget key (Lemma~\ref{lem:q-tgate}). Lemma~\ref{lem:q-correct} combines them.

\begin{construction}[Quantum FHE]\label{con:qfhe}\leanref{con:qfhe}
Let $\qObf$ be the perfectly correct obfuscator of Lemma~\ref{lem:q-perfect} at parameter $Q$, and let $s_P$ be the polynomial given by Lemma~\ref{lem:q-params}(c), proved below.
\begin{itemize}
\item $\KeyGen(1^\lambda)$ samples $\varrho_0$ uniformly and $K,R,F$ as keys of the three functions, and forms $\qJP$ of Construction~\ref{con:q-program}, padded to total size $s_P(Q)$. It outputs $pk=k_0$, $evk=\qObf(1^Q,\qJP)$ and $sk=(a_0,K)$.
\item $\qEnc(pk,\cdot)$, on a register $M$ of $\ell_M\ge1$ qubits, chooses independent uniform bits $x_j,z_j$ for $1\le j\le\ell_M$ and applies $X^{x_j}Z^{z_j}$ to qubit $j$. It outputs the level~$0$, the padded register and, for each $j$, the pair $(\Enc_{k_0}(x_j;u_j),\Enc_{k_0}(z_j;u'_j))$ with independent uniform $u_j,u'_j$.
\item $\Eval(evk,C,\cdot)$ takes a circuit $C$ with gates $g_1,\dots,g_{|C|}$ from $\{H,S,\qCNOT,T\}$ on the wires $1,\dots,\ell_M$ of the input. Each gate has a type and at most two wire indices in fixed-width binary. The output is all $\ell_M$ wires in input order unless a mask of $\ell_M$ bits specifies which wires to retain, also in input order. If $|C|>L$, it queries $\qStep$ at level~$1$ with tag $\qop{zero}$ and all other fields zero. It returns level~$1$ in $e_L$ bits and, for each output wire, a fresh qubit in the state $\qket0$ with two copies of the first $\ellct$ bits of the reply as its pad ciphertexts. If $|C|\le L$, it applies gate $g_i$ at level $i$ for $i=1,\dots,|C|$, as described below. It discards the wires that are not output wires and outputs the level $|C|$, the output wires and their pairs of pad ciphertexts.
\item $\qDec(sk,\cdot)$, on a ciphertext of level $j$, computes $a_j$ (the root's $a_0$ if $j=0$, and $a_j$ from $\qKey_t(1;K(j))$ otherwise). For each wire with pair $(c_x,c_z)$ it computes $x=\Dec_{a_j}(c_x)$ and $z=\Dec_{a_j}(c_z)$ and applies $Z^zX^x$ to the qubit.
\end{itemize}
\emph{A gate at level $i$.} Let $(c_x,c_z)$ be the pair of a wire at level $i-1$. A $\qStep$ call takes the first $\ellct$ bits of the program response, and a $\qGadget$ call takes the first $\ell_{\mathrm{key}}(t_g)$ bits. Every pad ciphertext of level $i$ is the result of a call $\qStep(i,q)$ with the query $q$ given here. Fields not named are zero.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Gate & $X$ pad of level $i$ & $Z$ pad of level $i$\\
\midrule
wire not acted on & $(\qop{copy},c_x)$ & $(\qop{copy},c_z)$\\
$H$ & $(\qop{copy},c_z)$ & $(\qop{copy},c_x)$\\
$S$ & $(\qop{copy},c_x)$ & $(\qop{xor},c_x,c_z)$\\
$\qCNOT_{1\to2}$, wire $1$ & $(\qop{copy},c_{x,1})$ & $(\qop{xor},c_{z,1},c_{z,2})$\\
$\qCNOT_{1\to2}$, wire $2$ & $(\qop{xor},c_{x,2},c_{x,1})$ & $(\qop{copy},c_{z,2})$\\
$T$ & $(\qop{copy},c_x)$ & $(\qop{T},c_x,c_z,y,d,m)$\\
\bottomrule
\end{tabular}
\end{center}
A Clifford gate is applied to the padded qubits directly. For a $T$ gate on a wire, whose qubit we call $\mathsf D$, the evaluator applies $T$ to $\mathsf D$; computes $h=\qGadget(i,c_x)$ with $evk$ and executes $\qPrep(h)$ in fresh registers, keeping $(y,d)$ and the auxiliary qubit $\mathsf A$; applies $\qCNOT_{\mathsf D\to\mathsf A}$; and measures $\mathsf A$ in the basis $\qket{Y_m}=(\qket0+\mathrm i(-1)^m\qket1)/\sqrt2$, $m\in\{0,1\}$, with outcome $m$.
\end{construction}

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(392,54)
\put(0,37){\makebox(87,0)[r]{$X^xZ^z\qket\psi$}}
\put(0,10){\makebox(87,0)[r]{$Z^r\qket{+}$ or $\qket b$}}
\put(94,37){\line(1,0){22}}
\put(116,28){\framebox(24,18){$T$}}
\put(140,37){\line(1,0){111}}
\put(172,37){\circle*{4}}
\put(172,37){\line(0,-1){33}}
\put(94,10){\line(1,0){99}}
\put(172,10){\circle{12}}
\put(193,1){\framebox(36,18){$Y$}}
\put(229,10){\vector(1,0){22}}
\put(258,37){\makebox(134,0)[l]{$X^xZ^{z\oplus\Delta}T\qket\psi$}}
\put(258,10){\makebox(134,0)[l]{$m$ to $\qStep$}}
\end{picture}
\end{center}

The Clifford rows of the table come from the following identities.

\begin{lemma}[Pad updates]\label{lem:q-clifford}\leanref{lem:q-clifford}
For all bits $x,z,x_1,z_1,x_2,z_2$,
\begin{align*}
 H\,X^xZ^z&\doteq X^zZ^x\,H,\qquad S\,X^xZ^z\doteq X^xZ^{z\oplus x}\,S,\\
 \qCNOT_{1\to2}\,(X^{x_1}Z^{z_1}\otimes X^{x_2}Z^{z_2})&\doteq(X^{x_1}Z^{z_1\oplus z_2}\otimes X^{x_2\oplus x_1}Z^{z_2})\,\qCNOT_{1\to2}.
\end{align*}
\end{lemma}

\begin{proof}
Conjugate the Paulis. $HXH=Z$ and $HZH=X$. $SXS^\dagger=\mathrm iXZ$ and $SZS^\dagger=Z$, so $SX^xZ^zS^\dagger=(\mathrm iXZ)^xZ^z\doteq X^xZ^{x\oplus z}$. Conjugation by $\qCNOT_{1\to2}$ maps $X\otimes I$ to $X\otimes X$, $I\otimes X$ to itself, $Z\otimes I$ to itself and $I\otimes Z$ to $Z\otimes Z$. Products of Paulis agree with the stated pads up to signs from reordering.
\end{proof}

The next lemma is the $T$ gate. The pad $X^xZ^z$ turns $T$ into $S^xT$, and the gadget key of mode $x$ removes $S^x$ at the cost of a known change of the $Z$ pad. It holds with any reference register.

\begin{lemma}[The $T$ gate]\label{lem:q-tgate}\leanref{lem:q-tgate}
Let $\mathsf D$ be a qubit, $E$ a register and $\qket\psi$ a unit vector of $\mathsf DE$. Let $x,z$ be bits and let $(h,\hat a)=\qKey_{t_g}(x;\varrho)$ for a tape $\varrho$. Start from $(X^xZ^z\otimes I_E)\qket\psi$, apply $T$ to $\mathsf D$, execute $\qPrep(h)$ with outcome $(y,d)$ and auxiliary qubit $\mathsf A$, apply $\qCNOT_{\mathsf D\to\mathsf A}$ and measure $\mathsf A$ in the basis $\{\qket{Y_0},\qket{Y_1}\}$ with outcome $m$. Let $\Delta=d\cdot(u_0\oplus u_1)$ if $x=0$ and $\Delta=b\oplus m$ if $x=1$, with $u_0,u_1,b$ as in Lemma~\ref{lem:q-gadget}. Then, given $(y,d)$, each $m$ has probability $1/2$, and the state of $\mathsf DE$ after the measurement is
\[
 \doteq (X^xZ^{z\oplus\Delta}T\otimes I_E)\qket\psi.
\]
The same holds for a mixed state $\rho$ of $\mathsf DE$, with the state after the measurement $(X^xZ^{z\oplus\Delta}T\otimes I_E)\rho(X^xZ^{z\oplus\Delta}T\otimes I_E)^\dagger$.
\end{lemma}

\begin{proof}
We claim first that $TX^xZ^z=\omega^{-x}S^xX^xZ^zT$; up to a global phase, this is equivalent to~\cite[eq.~(5)]{BJ15}, which places the phase gate to the right of the pad. Indeed $T$ commutes with $Z$, and $TXT^\dagger$ and $\omega^{-1}SX$ both equal the matrix with rows $(0,\omega^{-1})$ and $(\omega,0)$.

Let $\qket{\chi}$ be the auxiliary qubit given $(y,d)$, which is in a product state with $\mathsf DE$, as in~\eqref{eq:q-states}. Since $\qCNOT_{\mathsf D\to\mathsf A}=\qket0\qbra0\otimes I+\qket1\qbra1\otimes X$, the CNOT followed by the projection of $\mathsf A$ onto $\qket{Y_m}$ acts on $\mathsf DE$ as $J_m\otimes I_E$, where
\[
 J_m=\langle Y_m\vert\chi\rangle\,\qket0\qbra0+\qbra{Y_m}X\qket\chi\,\qket1\qbra1 .
\]
We claim that $J_m=\gamma_mZ^\Delta(S^\dagger)^x$ with $|\gamma_m|^2=1/2$. If $x=0$, then $\qket\chi\doteq Z^r\qket+$ is an eigenvector of $X$ with eigenvalue $(-1)^r$, so $J_m=\langle Y_m\vert\chi\rangle Z^r$, and $|\langle Y_m\vert\chi\rangle|^2=|1\pm\mathrm i|^2/4=1/2$. If $x=1$, then $\qket\chi\doteq\qket b$. Since $\langle Y_m\vert0\rangle=2^{-1/2}$ and $\langle Y_m\vert1\rangle=-\mathrm i(-1)^m2^{-1/2}$, the ratio of the second diagonal entry of $J_m$ to the first is
\[
 \frac{\qbra{Y_m}X\qket b}{\langle Y_m\vert b\rangle}=-\mathrm i(-1)^{b\oplus m},
\]
which is the ratio for $Z^{b\oplus m}S^\dagger=\mathrm{diag}(1,-\mathrm i(-1)^{b\oplus m})$. So $J_m=\langle Y_m\vert b\rangle Z^{b\oplus m}S^\dagger$, and $|\langle Y_m\vert b\rangle|^2=1/2$.

Hence the state of $\mathsf DE$ after outcome $m$, before normalization, is
\[
 (J_mTX^xZ^z\otimes I)\qket\psi=\gamma_m\omega^{-x}(Z^\Delta(S^\dagger)^xS^xX^xZ^zT\otimes I)\qket\psi
 =\pm\gamma_m\omega^{-x}(X^xZ^{z\oplus\Delta}T\otimes I)\qket\psi,
\]
using $Z^\Delta X^x=(-1)^{\Delta x}X^xZ^\Delta$. The operator after the scalar is unitary, so this vector has squared norm $1/2$. This is the probability of $m$, and normalizing gives the claim. For a mixed state, each pure state of a decomposition gives outcome $m$ with probability $1/2$ and the stated state, so the mixture does too.
\end{proof}

\begin{lemma}[Correctness]\label{lem:q-correct}\leanref{lem:q-correct}
Let $\lambda$ be large enough that parts~(b) and~(c) of Lemma~\ref{lem:q-params} hold. Then $t$ and $t_g$ lie above the threshold of Lemma~\ref{lem:q-ingredients}(a), and $\qJP$ has total size at most $s_P(Q)$. Fix all keys, tapes and coins of $\KeyGen$. Let $C$ be a circuit as in $\Eval$ with $|C|\le L$ gates. For every state $\rho$ of the input wires and a register $E$, apply $\qEnc(pk,\cdot)$, then $\Eval(evk,C,\cdot)$, then $\qDec(sk,\cdot)$ to the input wires, leaving $E$ alone. Whatever the outcomes of the evaluator's measurements, the result is the state obtained from $\rho$ by applying $C\otimes I_E$ and discarding the wires that are not output wires.
\end{lemma}

\begin{proof}
A mixed state of the input wires and $E$ is the reduced state of a pure state on the input wires and a larger register, which we call $E$ again. So let $\qket\psi$ be a pure state of the wires and $E$. Fix the coins of $\qEnc$, including the Pauli pads and the coins of their base encryptions, in addition to the keys, tapes and coins of $\KeyGen$. Write $C_{\le i}$ for the product of the first $i$ gates.

Since $\qJP$ has total size at most $s_P(Q)$, the obfuscation $evk$ computes $\qJP$ on every input (Lemma~\ref{lem:q-perfect}). Every $k_i$ is generated in mode~$1$, so Lemma~\ref{lem:q-base}(a) gives $\Dec_{a_i}(\qStep(i,q))=B_i(q)$ for every valid query $q$, and $D_{i+1}=\Dec_{a_i}$ decrypts the ciphertexts of level $i$.

We claim that after gate $i$, on each measurement branch of positive probability for the fixed coins, the state of the wires and $E$ is
\[
 \doteq(P_i\otimes I_E)(C_{\le i}\otimes I_E)\qket\psi,
\]
where $P_i$ is the tensor product of the pads $X^{x_v}Z^{z_v}$ of the wires $v$, and $x_v,z_v$ are the decryptions under $a_i$ of the pad ciphertexts of wire $v$ at level $i$. For $i=0$ this holds by the definition of $\qEnc$ and Lemma~\ref{lem:q-base}(a) for $k_0$.

Suppose it holds after gate $i-1$. A wire that $g_i$ does not act on keeps its pads, by the $\qop{copy}$ rows. If $g_i$ is a Clifford gate, then $g_iP_{i-1}\doteq P'g_i$ by Lemma~\ref{lem:q-clifford}, and by the table the $\qStep$ queries return encryptions under $k_i$ of the pad bits of $P'$. If $g_i$ is a $T$ gate on wire $v$, let $x=D_i(c_x)$ and $z=D_i(c_z)$ be its pad bits. The key $h=\qGadget(i,c_x)=h_i(c_x)$ has mode $x$ and trapdoor $\hat a_i(c_x)$. By Lemma~\ref{lem:q-gadget}, $y$ lies in the image of a branch, so~\eqref{eq:q-correction} at $(c_x,y,d,m)$ gives exactly the bit $\Delta$ of Lemma~\ref{lem:q-tgate}. That lemma, with the other wires and $E$ as its register, shows that the state is now $\doteq(P'\otimes I_E)(C_{\le i}\otimes I_E)\qket\psi$, where $P'$ has the pad $X^xZ^{z\oplus\Delta}$ on wire $v$ and the pads of $P_{i-1}$ elsewhere; and the query $(\qop T,c_x,c_z,y,d,m)$ returns an encryption of $z\oplus\Delta$. This proves the claim.

After the last gate, $\qDec$ computes the same $a_{|C|}$ as the program, decrypts the pads of the output wires and applies $(X^xZ^z)^{-1}=Z^zX^x$ to each. The discarded wires hold padded qubits; a unitary on a discarded system does not change the reduced state of the others. So every branch gives the reduced state of $(C\otimes I_E)\qket\psi$ on the output wires and $E$. Averaging over the encryption coins gives the same state for each possible sequence of evaluator outcomes, and hence also without conditioning on those outcomes.
\end{proof}

\subsection{Security for given gaps}\label{sec:q-security}

The difficulty is that $\qGadget$ and $\qStep$ use the same coins $R(i,c)$: $\qGadget$ publishes the gadget key, and $\qStep$ needs its trapdoor to compute the correction. A reduction that receives a gadget key without its trapdoor cannot compute the correction. So at each level we first erase the messages that $\qStep$ encrypts, using a base key in the common-image mode, under which encryption hides perfectly. After that, $R(i,c)$ has a single use, at the short address $(i,c)$, and the gadget keys can be switched. We change the levels in reverse order, as in CLTV's argument~\cite[\S3]{CLTV15}.

\paragraph{Setup.} Fix $\lambda$, and with it $L$, $t$, $t_g$ and $Q$. A \emph{program} is a circuit with $1+e_L+A_q$ inputs and $\ell_{\mathrm{resp}}$ outputs, padded to total size $s_P(Q)$ (Lemma~\ref{lem:q-params}(c)); $\qJP$ and every circuit that we obfuscate below are programs, built from the root pair and the keys $K,R,F$, sampled as in $\KeyGen$. For a program $\Gamma$ and a bit $w$, the \emph{view}
\[
 V_w(\Gamma)=\bigl(k_0,\ \qObf(1^Q,\Gamma),\ \Enc_{k_0}(w;u^*)\bigr),\qquad u^*\ \text{uniform},
\]
is what an adversary sees in the bit game: $V_w(\qJP)$ is $(pk,evk)$ with an encryption of $w$.

\paragraph{Packet scores.} A \emph{packet} is a triple $(pk,evk,c)$ where $pk$ is in the support of the public key of $\qKey_t$ in either mode, $evk$ is a string and $c$ has length $\ellct$. To write a packet, precede each key string $y$ by $1^{|y|}0$ and append $c$ after the two fields. A \emph{packet score} of size at most $s$ is a function $f$ from packets to $[0,1]$ with the following property. For every fixed $pk$ there is a quantum test with classical advice of size at most $s$ whose acceptance probability on each packet with that $pk$ is $f(pk,evk,c)$. For every fixed $evk$ there is such a test on all packets with that $evk$. Each test reads the whole packet and may use a different circuit of size at most $s$ for each input length (Section~\ref{sec:q-model}). Two packet distributions are \emph{indistinguishable to packet scores} of size at most $s$ with gap $\varepsilon$ if the absolute difference between the expectations of every such score is at most $\varepsilon$.

Every comparison below is between two views that differ in one component, the \emph{challenge} of the comparison: an obfuscation, the value of a pseudorandom function at one point together with the key punctured there, a public key of the family, or one response of a program. A \emph{reduction} computes the view from the challenge with a classical circuit and then applies the test. All values that do not depend on the challenge, such as the root pair, the other keys, the coins, $w$, the level and the address, are fixed by advice at values with the largest absolute difference (Section~\ref{sec:conventions}). For a packet score, whenever the packets on both sides have the same fixed key field after this choice, use the test for that field. The key field lengths in the compiler comparisons are fixed at a given $\lambda$. The programs used to generate each kind of key have fixed arities, the number of rows of $\qObf$ depends only on its parameter, and each row has the fixed written length of Lemma~\ref{lem:padding}.

Quantum tests with classical advice are closed under putting a classical circuit in front (Section~\ref{sec:prf}, ``Tests''), with a constant $c_{\mathcal T}$. Let $s_{\mathrm{red}}(\lambda)$ be a polynomial that bounds $c_{\mathcal T}$ times the number of gates and output bits of each of these circuits, including the packet encoding. It depends only on the scheme (Lemma~\ref{lem:q-params}(c)), since each circuit computes one program, one punctured key, one key of the family, one obfuscation and one encryption. So a reduction for a test of size $s$ is a quantum test with classical advice of size at most $s+s_{\mathrm{red}}(\lambda)$. For a size bound $s$ we define four gaps, each the largest advantage of a quantum test with classical advice of size at most $s+s_{\mathrm{red}}(\lambda)$:
\begin{itemize}
\item $\varepsilon_{\mathrm O}$, in distinguishing $\qObf(1^Q,\Gamma_0)$ from $\qObf(1^Q,\Gamma_1)$, over pairs of programs that compute the same function;
\item $\varepsilon_{\mathrm{PRF}}$, in distinguishing $(J_{\{\xi\}},J(\xi))$ from $(J_{\{\xi\}},U)$, over $J\in\{K,R,F\}$ and inputs $\xi$ of $J$, where $J_{\{\xi\}}$ is the key punctured at the non-empty set $\{\xi\}$ (Construction~\ref{con:ggm});
\item $\varepsilon_{\mathrm{base}}$, the mode gap at size $t$;
\item $\varepsilon_{\mathrm{gad}}$, the mode gap at size $t_g$.
\end{itemize}
When the size bound matters we write $\varepsilon_{\mathrm O}(s)$, and so on.

\begin{proposition}[Quantum compiler]\label{prop:q-compiler}\leanref{prop:q-compiler}
Fix $\lambda$ as in Lemma~\ref{lem:q-correct} and a size bound $s$, and take the four gaps at size $s$.
\begin{enumerate}[label=(\alph*)]
\item The views $(pk,evk,\Enc_{pk}(0;U))$ and $(pk,evk,\Enc_{pk}(1;U))$ are indistinguishable to packet scores of size at most $s$ with gap
\begin{equation}\label{eq:q-cost}
\begin{aligned}
 B_{\mathrm{bit}}(s)&=2(\varepsilon_{\mathrm O}+\varepsilon_{\mathrm{base}})+2L\,B_{\mathrm{lev}},\qquad\text{where}\\
 B_{\mathrm{lev}}&=2\varepsilon_{\mathrm O}+2\varepsilon_{\mathrm{PRF}}+2\varepsilon_{\mathrm{base}}
 +2^{A_q}(2\varepsilon_{\mathrm O}+2\varepsilon_{\mathrm{PRF}})
 +2^{\ellct}(2\varepsilon_{\mathrm O}+2\varepsilon_{\mathrm{PRF}}+\varepsilon_{\mathrm{gad}}).
\end{aligned}
\end{equation}
In particular
\[
 B_{\mathrm{bit}}(s)\le6L\,\varepsilon_{\mathrm{base}}+2L\,2^{\ellct}\varepsilon_{\mathrm{gad}}+26L\,2^{A_q}\max(\varepsilon_{\mathrm O},\varepsilon_{\mathrm{PRF}}).
\]
\item There is a polynomial $s_{\mathrm{msg}}(\lambda,\ell_M)$, depending only on the scheme, with the following property. An adversary of size $s$ in the game of Definition~\ref{def:qfhe} with a message register of $\ell_M$ qubits has advantage at most $4\ell_M B_{\mathrm{bit}}(s+s_{\mathrm{msg}}(\lambda,\ell_M))$. A test of size $s$ distinguishes $(pk,evk,(\Enc_{k_0}(w_j;U_j))_{j\le\ell_M})$ from $(pk,evk,(\Enc_{k_0}(0;U_j))_{j\le\ell_M})$, for classical bits $w_j$, with advantage at most $\ell_M B_{\mathrm{bit}}(s+s_{\mathrm{msg}}(\lambda,\ell_M))$. In each experiment the tapes $U_j$ are independent uniform strings, also independent of the keys.
\end{enumerate}
\end{proposition}

The proof uses three lemmas. Lemma~\ref{lem:q-one-output} changes the responses of a program at a list of addresses, one address at a time. Lemma~\ref{lem:q-level} applies it twice to make one level independent of the trapdoor of the level below. Lemma~\ref{lem:q-messages} reduces quantum messages to single bits. In all of them a reduction invokes the adversary once. No reduction goes through the whole sequence of comparisons; the advice selects one level and one address.

\begin{lemma}[Changing one output at a time]\label{lem:q-one-output}\leanref{lem:q-one-output}
Let $J$ be one of $K,R,F$, let $\xi_1,\dots,\xi_N$ be distinct inputs of $J$, and let $\Gamma_0,\dots,\Gamma_N$ be programs. Suppose that for each $l\le N$ there are an input $\pi_l$ of the programs and two maps $\phi^0_l,\phi^1_l$, each of which sends $v$ to $\Enc_k(\beta;v)$ for a key $k$ at size $t$, or to the public key of $\qKey_{t_g}(\beta;v)$. Here $k$ and the bit $\beta$ depend only on the root pair, the keys other than $J$ and keys hardwired in the programs independently of $J$. Suppose the following hold.
\begin{enumerate}[label=(\roman*)]
\item From $J$ punctured at $\xi_l$ and fixed data independent of $J$, the reduction can construct a circuit giving the common response of $\Gamma_{l-1}$ and $\Gamma_l$ at every input other than $\pi_l$. The circuit that hardwires a response at $\pi_l$ with the padding of Construction~\ref{con:q-program} has total size at most $s_P(Q)$. The construction of this circuit, the computation of either map $\phi_l^b$ when needed, and the rest of the classical computation of the view fit the overhead $s_{\mathrm{red}}(\lambda)$.
\item At $\pi_l$, the programs $\Gamma_{l-1}$ and $\Gamma_l$ return $\phi^0_l(J(\xi_l))$ and $\phi^1_l(J(\xi_l))$, respectively, with the response padding.
\end{enumerate}
Let $g_l$ be the largest advantage of a quantum test with classical advice of size at most $s+s_{\mathrm{red}}(\lambda)$ in distinguishing $\phi^0_l(U)$ from $\phi^1_l(U)$, for uniform $U$, over all values of the data on which the maps depend. Then for each bit $w$, the views $V_w(\Gamma_0)$ and $V_w(\Gamma_N)$ are indistinguishable to packet scores of size at most $s$ with gap $\sum_{l=1}^N(2\varepsilon_{\mathrm O}+2\varepsilon_{\mathrm{PRF}}+g_l)$.
\end{lemma}

\begin{proof}
Fix $l$, $w$ and a packet score of size at most $s$. In all five comparisons we fix the root pair and the challenge-encryption tape $u^*$ on both sides. The public key field $pk=k_0$ is fixed, so each reduction uses the test for that $pk$. Let $J_l$ be the key $J$ punctured at the non-empty set $\{\xi_l\}$. For a string $v$ of at most $\ell_{\mathrm{resp}}$ bits, let $\Gamma'_l[v]$ be the circuit from~(i) with the padded response $v\Vert0^{\ell_{\mathrm{resp}}-|v|}$ at $\pi_l$ and total size $s_P(Q)$. It agrees with both programs away from $\pi_l$ and can be written using $J_l$ and the fixed data. We pass from $V_w(\Gamma_{l-1})$ to $V_w(\Gamma_l)$ through four intermediate views:
\[
 V_w(\Gamma_{l-1}),\ \ V_w(\Gamma'_l[\phi^0_l(J(\xi_l))]),\ \ V_w(\Gamma'_l[\phi^0_l(U)]),\ \ V_w(\Gamma'_l[\phi^1_l(U)]),\ \ V_w(\Gamma'_l[\phi^1_l(J(\xi_l))]),\ \ V_w(\Gamma_l).
\]
\emph{Puncture.} In the first two views the obfuscated programs compute the same function, by~(ii). So a test of size $s$ distinguishes them with advantage at most $\varepsilon_{\mathrm O}$.

\emph{Fresh coins.} The second and third views differ in the value $J(\xi_l)$, given $J_l$. The reduction receives $(J_l,v)$, with $v=J(\xi_l)$ or $v$ uniform, forms $\Gamma'_l[\phi^0_l(v)]$, obfuscates it, and adds $k_0$ and the encryption of $w$. So the advantage is at most $\varepsilon_{\mathrm{PRF}}$.

\emph{The output.} The third and fourth views differ in the hardwired response. The reduction receives the response before padding and appends the padding when it writes the program, within the overhead of~(i). So the advantage is at most $g_l$.

\emph{Restoring the second representation.} From the fourth view to the fifth, the PRF comparison in reverse costs $\varepsilon_{\mathrm{PRF}}$. The last two programs compute the same function, by~(ii), which costs $\varepsilon_{\mathrm O}$.

Summing over $l$ gives the bound. Condition~(i) gives the size bounds used in these comparisons.
\end{proof}

Level $i$ of a program built like $\qJP$ is \emph{dummy} if, for every valid query $q$ and every $c$, the program returns $\Enc_{k_i}(0;F(i,q))$ at $\qStep(i,q)$ and the public key of $\qKey_{t_g}(0;R(i,c))$ at $\qGadget(i,c)$, where $(k_i,a_i)=\qKey_t(1;K(i))$ as before, and computes these responses without $D_i$. A dummy level uses neither $a_{i-1}$ nor $a_i$. For $0\le i\le L$ let $\Gamma^{(i)}$ be the program that computes as $\qJP$ at levels $1,\dots,i$ and in which levels $i+1,\dots,L$ are dummy. So $\Gamma^{(L)}=\qJP$, and every level of $\Gamma^{(0)}$ is dummy.

\begin{lemma}[One level]\label{lem:q-level}\leanref{lem:q-level}
For $1\le i\le L$ and each bit $w$, the views $V_w(\Gamma^{(i)})$ and $V_w(\Gamma^{(i-1)})$ are indistinguishable to packet scores of size at most $s$ with gap $B_{\mathrm{lev}}$ of~\eqref{eq:q-cost}.
\end{lemma}

\begin{proof}
In $\Gamma^{(i)}$ the trapdoor $a_i$ is not used: level $i+1$ is dummy, or $i=L$. So the value $K(i)$ is used only to compute $k_i$, under which level $i$ encrypts. We change the program in four steps. The root pair and $u^*$ can be fixed on both sides of every comparison in these steps. Thus the reductions for switching and restoring the destination key use the test for $pk=k_0$, as do the reductions of Lemma~\ref{lem:q-one-output}.

\emph{1. Switch the destination key.} Puncture $K$ at the non-empty set $\{i\}$ and hardwire $k_i$; the function is unchanged, so this costs $\varepsilon_{\mathrm O}$. Replace the tape $K(i)$ by a uniform tape, at cost $\varepsilon_{\mathrm{PRF}}$. Then replace the public key of $\qKey_t(1;U)$ by that of $\qKey_t(0;U)$. The reduction receives the public key and hardwires it; it needs no trapdoor. This costs $\varepsilon_{\mathrm{base}}$.

\emph{2. Erase the step messages.} Apply Lemma~\ref{lem:q-one-output} with $J=F$, the valid queries $q$ of level $i$ in order, $\pi$ the input of $\qStep(i,q)$, $\phi^0(v)=\Enc_{k_i}(B_i(q);v)$ and $\phi^1(v)=\Enc_{k_i}(0;v)$. Use a threshold on the query order to choose which step messages of level $i$ have been set to zero. For a comparison at $(i,q)$, return the hardwired response at the selected address. At other step addresses the call to $F$ is at a distinct input, and gadget and invalid addresses need no call to $F$. Lemma~\ref{lem:trees}(a) gives the common response there using the punctured key. The key $k_i$ is now in the common-image mode, so by Lemma~\ref{lem:q-base}(b) the laws of $\phi^0(U)$ and $\phi^1(U)$ are equal for every value of $B_i(q)$, even one computed from values of $(y,d,m)$ that no evaluation produces. So $g=0$ for each of the at most $2^{A_q}$ valid queries. As the last program we take the one whose $\qStep(i,\cdot)$ returns $\Enc_{k_i}(0;F(i,q))$ without computing $D_i$, $\Delta_i$ or $\hat a_i$; it computes the same function. This step costs $2^{A_q}(2\varepsilon_{\mathrm O}+2\varepsilon_{\mathrm{PRF}})$.

\emph{3. Switch the gadget keys.} Now $R(i,c)$ is used only to compute $h_i(c)$ at $\qGadget(i,c)$: $\qStep(i,\cdot)$ no longer computes $\hat a_i(c)$, and every call to $R$ made at another level uses that level's index. Use a threshold on $c$ to choose the gadget keys of level $i$ already in mode~$0$. At a comparison address, return the hardwired response there and use the punctured key for calls at all other inputs, which gives the common response by Lemma~\ref{lem:trees}(a). Apply Lemma~\ref{lem:q-one-output} with $J=R$, all $c\in\{0,1\}^{\ellct}$ in order, $\phi^0(v)$ the public key of $\qKey_{t_g}(D_i(c);v)$ and $\phi^1(v)$ that of $\qKey_{t_g}(0;v)$. If $D_i(c)=0$, the two maps are equal and $g=0$. If $D_i(c)=1$, a test that distinguishes $\phi^0(U)$ from $\phi^1(U)$ is a test of the mode gap at size $t_g$; the reduction hardwires the key it receives, without a trapdoor. So $g\le\varepsilon_{\mathrm{gad}}$. As the last program we take the one whose $\qGadget(i,c)$ returns the key of $\qKey_{t_g}(0;R(i,c))$ without computing $D_i(c)$. Level $i$ now uses no $a_{i-1}$. Only $c$ indexes a gadget key, not $y$, $d$ or $m$, so this step costs $2^{\ellct}(2\varepsilon_{\mathrm O}+2\varepsilon_{\mathrm{PRF}}+\varepsilon_{\mathrm{gad}})$.

\emph{4. Restore the destination key.} Reverse the comparisons of step~1: replace the hardwired key in mode~$0$ by the key of $\qKey_t(1;U)$ ($\varepsilon_{\mathrm{base}}$), the uniform tape by $K(i)$ ($\varepsilon_{\mathrm{PRF}}$), and the punctured key by $K$ ($\varepsilon_{\mathrm O}$). The program now computes the function of $\Gamma^{(i-1)}$: level $i$ is dummy and the levels below are unchanged. We take $\Gamma^{(i-1)}$ itself in this last comparison.

In steps~2 and~3, the circuit for a comparison tests one address and one threshold, and any unused call to a punctured evaluator can be fed a fixed unpunctured input. It uses a constant number of the operations of the joint program and one hardwired response, with the budgets of Lemma~\ref{lem:q-params}(c) and Section~\ref{sec:q-security}. The four steps cost $B_{\mathrm{lev}}$ in total.
\end{proof}

\begin{lemma}[Quantum messages]\label{lem:q-messages}\leanref{lem:q-messages}
There is a polynomial $s_{\mathrm{msg}}(\lambda,\ell_M)$, depending only on the scheme, with the following property. Suppose that $(pk,evk,\Enc_{k_0}(0;U))$ and $(pk,evk,\Enc_{k_0}(1;U))$ are indistinguishable to packet scores of size at most $s+s_{\mathrm{msg}}(\lambda,\ell_M)$ with gap $\varepsilon_{\mathrm{bit}}$. Then an adversary of size $s$ in the game of Definition~\ref{def:qfhe}, with $\ell_M$ message qubits, has advantage at most $4\ell_M\varepsilon_{\mathrm{bit}}$, and the advantage for classical inputs in Proposition~\ref{prop:q-compiler}(b) is at most $\ell_M\varepsilon_{\mathrm{bit}}$.
\end{lemma}

\begin{proof}
Let $G_1$ be the game in which the message $M$ is encrypted, and $G_2$ the game in which $M$ is discarded and $\qket0^{\otimes\ell_M}$ is encrypted. In both, the challenger pads the $\ell_M$ qubits and sends $2\ell_M$ ciphertexts of pad bits under $k_0$. For $0\le r\le2\ell_M$, let $G_{1,r}$ be $G_1$ with the first $r$ of these ciphertexts replaced by encryptions of~$0$; the pads are unchanged.

Fix a comparison between $G_{1,r}$ and $G_{1,r+1}$. Fix all the pads and the tapes of the other ciphertexts to shared values on both sides, using Section~\ref{sec:conventions}. If the pad bit at position $r+1$ is zero, the games have the same acceptance probability for these values. Otherwise use the packet ciphertext $c^*$ at position $r+1$, encrypt zeros in the first $r$ positions and encrypt the fixed pad bits in the remaining positions, using the fixed tapes. Run the first stage on $(pk,evk)$, apply the fixed pads to $M$, and run the second stage on the padded message, its level and pad ciphertexts, and $E$. The acceptance probability defines a function of $(pk,evk,c^*)$. Set it to zero at input widths where the two stages are undefined or have combined size greater than $s$. This leaves its values on the game inputs unchanged. Its expectations for $c^*=\Enc_{k_0}(1;U)$ and $c^*=\Enc_{k_0}(0;U)$ give the two acceptance probabilities with the pads and tapes fixed. For the games starting from zero, use fresh zero qubits in place of $M$ after the first stage, leaving $E$ as it was.

To realize this function as a packet score, observe that the packet length is $2(|pk|+|evk|)+2+\ellct$. With either key fixed, this length determines both field widths. At each packet length the test uses those widths to select the first-stage circuit and wire its input fields. The second-stage ciphertext width is fixed by $\lambda$ and $\ell_M$. At widths where the score is set to zero, a test that measures a fresh zero qubit suffices. Compute the level and pad ciphertexts on fresh wires before running the first stage. The first stage then uses the input key wires, and the remaining circuit uses its $M$ and $E$ wires directly.

Choose a polynomial $p(\lambda)\ge1$ bounding the gate count of base encryption plus $\ellct+e_L$, uniformly over supported public-key widths, by Lemma~\ref{lem:q-params}(b) and~(c). The classical computation uses at most $2\ell_M$ base encryptions and writes $e_L+2\ell_M\ellct$ bits, including the copy of $c^*$. Its gate count plus output length is at most $2\ell_M p(\lambda)$. Reversible computation therefore adds at most $8\ell_M p(\lambda)$ gates and ancillary qubits by Section~\ref{sec:q-model}. The pads add at most $5\ell_M$ gates since $X$ is NOT and $Z=T^4$. The zero game also uses $\ell_M$ fresh qubits. Thus $s_{\mathrm{msg}}(\lambda,\ell_M)=2(\ell_M+1)(4p(\lambda)+16)$ suffices, including for the test that always outputs zero. The packet hypothesis bounds the difference by $\varepsilon_{\mathrm{bit}}$ for every fixed choice, so it also bounds the difference after averaging over pads and tapes.

In $G_{1,2\ell_M}$ the ciphertexts do not depend on the pads. Write $P_{x,z}$ for the product of the pads. For one qubit, $\frac14\sum_{x,z}X^xZ^z\Omega Z^zX^x=\operatorname{Tr}(\Omega)\,I/2$ for every $2\times2$ matrix $\Omega$, as one sees on the matrices $\qket a\qbra{a'}$: averaging over $z$ removes the entries with $a\ne a'$, and averaging over $x$ makes the two diagonal entries equal. Applied to each qubit of $M$, this gives
\[
 4^{-\ell_M}\sum_{x,z}(P_{x,z}\otimes I_E)\,\rho_{ME}\,(P_{x,z}\otimes I_E)^\dagger=2^{-\ell_M}I_M\otimes\operatorname{Tr}_M\rho_{ME}
\]
for every state $\rho_{ME}$. The same steps applied to $G_2$ reach the same state, since replacing $M$ by $\qket0^{\otimes\ell_M}$ does not change $\operatorname{Tr}_M\rho_{ME}$. So $G_1$ and $G_2$ differ by at most $4\ell_M\varepsilon_{\mathrm{bit}}$.

For classical inputs, replace the $\ell_M$ ciphertexts by encryptions of~$0$ one at a time. At a position with $w_j=1$, fix the other tapes, insert $c^*$ in that position and apply the vector test to the keys and the resulting ciphertexts. Its acceptance probability gives a packet score. Fixing either key determines the field widths from the packet length, so the test passes the key wires through, writes the $\ell_M$ fixed-width ciphertext fields and uses the vector test at the resulting input width. Set the score to zero where the vector test is undefined or has size greater than $s$, which leaves its values on the game inputs unchanged. The extra computation costs at most $4\ell_M p(\lambda)$ by the same bound on gates and output bits. The packet hypothesis bounds the difference by $\varepsilon_{\mathrm{bit}}$ before and after averaging over the other tapes. At a position with $w_j=0$ the distributions coincide. Summing gives $\ell_M\varepsilon_{\mathrm{bit}}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:q-compiler}]
(a) Fix $w$ and a packet score of size at most $s$. By Lemma~\ref{lem:q-level}, applied for $i=L,L-1,\dots,1$, its expected values on $V_w(\qJP)=V_w(\Gamma^{(L)})$ and $V_w(\Gamma^{(0)})$ differ by at most $LB_{\mathrm{lev}}$. Every level of $\Gamma^{(0)}$ is dummy, so no response uses $a_0$. Remove $a_0$, and every other value computed from the root pair, from the program. The function is unchanged, and after fixing the root pair and $u^*$ the reduction uses the test for the fixed $pk$, at cost $\varepsilon_{\mathrm O}$.

The program is now built from $K,R,F$ only. For the comparison that switches $k_0$ to the public key of $\qKey_t(0;U)$, fix $K,R,F$ and the obfuscation coins, so $evk$ is fixed. The reduction receives $k_0$, computes $\Enc_{k_0}(w;u^*)$ on the fixed tape $u^*$ and uses the test for that $evk$, at cost $\varepsilon_{\mathrm{base}}$. In the resulting view the program does not depend on the root, and by Lemma~\ref{lem:q-base}(b) the encryptions of~$0$ and~$1$ under $k_0$ have the same law given $k_0$. So the final views for $w=0$ and $w=1$ are equal, and the difference in expectations is at most $2(LB_{\mathrm{lev}}+\varepsilon_{\mathrm O}+\varepsilon_{\mathrm{base}})=B_{\mathrm{bit}}(s)$. For the inequality in~\eqref{eq:q-cost}, use $L\ge1$ and $1\le2^{\ellct}\le2^{A_q}$: the terms with $\varepsilon_{\mathrm{base}}$ sum to $(2+4L)\varepsilon_{\mathrm{base}}\le6L\varepsilon_{\mathrm{base}}$, and the terms with $\varepsilon_{\mathrm O}$ or $\varepsilon_{\mathrm{PRF}}$ are at most $(2+8+8+8)L2^{A_q}\max(\varepsilon_{\mathrm O},\varepsilon_{\mathrm{PRF}})$.

(b) Apply Lemma~\ref{lem:q-messages} with $\varepsilon_{\mathrm{bit}}=B_{\mathrm{bit}}(s+s_{\mathrm{msg}}(\lambda,\ell_M))$, the packet gap from part~(a) at size $s+s_{\mathrm{msg}}(\lambda,\ell_M)$.
\end{proof}

For one challenge bit, the base gap $\varepsilon_{\mathrm{base}}$ appears twice per level and once at the root, the gadget gap once per ciphertext of a level, and the gaps of the obfuscator and the functions twice each per valid query and per ciphertext of a level; $B_{\mathrm{bit}}$ doubles these counts for the two bits. Section~\ref{sec:q-sizes} chooses the sizes so that each of these terms is negligible.

\subsection{Parameters and loss accounting}\label{sec:q-sizes}

We choose three sizes: $t$ for the base keys, $t_g$ for the gadget keys, and $Q$ for the obfuscator and the pseudorandom functions. Each must make its term of~\eqref{eq:q-cost} negligible: $L\varepsilon_{\mathrm{base}}$, $L2^{\ellct}\varepsilon_{\mathrm{gad}}$ and $L2^{A_q}\max(\varepsilon_{\mathrm O},\varepsilon_{\mathrm{PRF}})$. Since $\ellct$ is a length at size $t$ and $A_q$ involves lengths at size $t_g$, the three sizes grow in this order. We first collect what Section~\ref{sec:q-modes} gives, and write $\qQP(n)=2^{(\log n)^{O(1)}}$ as in Section~\ref{sec:q-model}.

\begin{lemma}[Ingredients]\label{lem:q-ingredients}\leanref{lem:q-ingredients}
Assume Assumption~\ref{ass:q-lpn} against quantum tests with classical advice, \Hyp{hyp:OQ}, Hypothesis~\ref{hyp:N128} and Hypothesis~\ref{hyp:N132}. There is an integer $\beta\ge8$ with the following properties, where all tests are quantum tests with classical advice.
\begin{enumerate}[label=(\alph*)]
\item \emph{The family.} For every large power of four $t$, Construction~\ref{con:q-family} gives a family as in Definition~\ref{def:dm}, with its image and inversion properties on every tape. Its lengths $\ell_x(t),\ell_y(t)$ are at most polynomial in $t$, and its tape and key lengths and the costs of key generation, evaluation and inversion are at most $2^{O((\log t)^{\beta-1})}$. For every family $(\mathcal D_t)$ of tests of size $\qQP(t)$, indexed by powers of four, there is $\kappa>0$ such that the mode gap of $\mathcal D_t$ at size $t$ is at most $2^{-t^\kappa}$ for all large $t$.
\item \emph{The obfuscator.} For every polynomial $s_P$, the obfuscator $\qObf$ of Lemma~\ref{lem:q-perfect} at parameter $Q$ is perfectly correct on circuits of total size at most $s_P(Q)$, has cost $2^{O((\log Q)^{\beta-1})}$, and for all large $Q$ every test of size at most $2^{Q^{1/\beta}}$ distinguishes $\qObf(1^Q,\Gamma_0)$ from $\qObf(1^Q,\Gamma_1)$ with advantage at most $2^{-Q^{1/\beta}}$, for circuits $\Gamma_0,\Gamma_1$ of the same total size at most $s_P(Q)$ with the same input and output arities that compute the same function.
\item \emph{The functions.} For input and output lengths at most $Q$, Construction~\ref{con:ggm} with the length-doubling generator of Section~\ref{sec:q-modes} on seeds of $Q$ bits has key generation and evaluation in time polynomial in $Q$, including key generation for a singleton puncture and evaluation off that point. For all large $Q$, every test of size at most $2^{Q^{1/\beta}}$ distinguishes $(J_{\{\xi\}},J(\xi))$ from $(J_{\{\xi\}},U)$ with advantage at most $2^{-Q^{1/\beta}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $B$ be the constant of Section~\ref{sec:q-modes} and $\beta=4B$; since $B>5$, $\beta\ge8$. Part~(a) collects Construction~\ref{con:q-family}, Lemma~\ref{lem:q-perfect} and Proposition~\ref{prop:q-modes}, which is stated for quantum tests of quasi-polynomial size at the LPN dimension $n=t$ of the family. Part~(b) is Lemma~\ref{lem:q-perfect} at parameter $Q$, whose security level is $Q^{1/(4B)}=Q^{1/\beta}$. For~(c), a singleton puncture stores one input of at most $Q$ bits and at most $Q$ frontier seeds of $Q$ bits each. Construction~\ref{con:ggm} writes these seeds along a single path and evaluates off the point in time polynomial in $Q$. By Lemma~\ref{lem:q-gen}, the generator on seeds of $Q$ bits is computable in time polynomial in $Q$ and is $(2^{Q^{1/B}},2^{-Q^{1/B}})$-secure against quantum tests with classical advice for all large $Q$. Apply Lemma~\ref{lem:trees}(c) with one punctured point, seed length $u=Q$ and $\ell_{\mathrm{in}},\ell_{\mathrm{out}}\le Q$, so that $b=0$ there and the quantity $\sigma=(\ell_{\mathrm{in}}+1)(s_g+Q+1)$ of that lemma is polynomial in $Q$. Every test of size at most $2^{Q^{1/B}}-c_{\mathcal T}\sigma\ge2^{Q^{1/\beta}}$ has advantage at most $2\ell_{\mathrm{in}}2^{-Q^{1/B}}\le2^{-Q^{1/\beta}}$, for all large $Q$.
\end{proof}

\paragraph{The choice of sizes.} Let $\beta$ be as in Lemma~\ref{lem:q-ingredients}. Put
\begin{equation}\label{eq:q-params}
 \zeta=\Bigl\lfloor\lfloor\log\lambda\rfloor^{1/(2\beta^2)}\Bigr\rfloor,\qquad t=2^{2\zeta},\qquad t_g=2^{2\zeta^2},\qquad Q=2^{\zeta^{2\beta}}.
\end{equation}
These are computable in time polynomial in $\lambda$, and $t$ and $t_g$ are powers of four. The next lemma gives the sizes that the construction and the proof need.

\begin{lemma}[Sizes]\label{lem:q-params}\leanref{lem:q-params}
For all large $\lambda$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item $\zeta^{2\beta^2}\le\log\lambda<(\zeta+1)^{2\beta^2}$, so $\zeta\to\infty$, and $e_L=O(\zeta^{4\beta^2})$.
\item $t$ and $t_g$ lie above the threshold of Lemma~\ref{lem:q-ingredients}(a). $\ellct$ and $\ell_x(t)$ are $2^{O(\zeta)}$; $\ell_x(t_g)$, $\ell_y(t_g)$ and $A_q$ are $2^{O(\zeta^2)}$; the tape and key lengths and the costs of the family at sizes $t$ and $t_g$ are $2^{O(\zeta^{2(\beta-1)})}$. All input and output lengths of the three functions are at most $Q$.
\item There is a polynomial $s_P$ such that $\qJP$ and every circuit obfuscated in Section~\ref{sec:q-security} have total size at most $s_P(Q)$. The computation of $\qObf(1^Q,\Gamma)$ for such a circuit, and the evaluation of the result, take time $2^{O(\zeta^{2\beta(\beta-1)})}\le\lambda^{o(1)}$, and so do the algorithms of the family at sizes $t$ and $t_g$ and of the three functions. In particular $s_{\mathrm{red}}$ and $s_{\mathrm{msg}}$ are polynomials.
\item For every polynomial $s$, a test of size $s(\lambda)$ has size at most $2^{O((\log t)^{2\beta^2})}$, at most $2^{O((\log t_g)^{\beta^2})}$ and at most $2^{Q^{1/\beta}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\nu=\lfloor\log\lambda\rfloor$. Then $\zeta^{2\beta^2}\le\nu\le\log\lambda$, and $\nu<(\zeta+1)^{2\beta^2}$ for integers gives $\log\lambda<\nu+1\le(\zeta+1)^{2\beta^2}$. Also $e_L\le(\log\lambda+2)^2=O(\zeta^{4\beta^2})$.

(b) Since $\zeta\to\infty$, the powers of four $t$ and $t_g$ lie above the threshold of Lemma~\ref{lem:q-ingredients}(a) for large $\lambda$. Since $\log t=2\zeta$ and $\log t_g=2\zeta^2$, that lemma gives lengths $\poly(t)=2^{O(\zeta)}$ and $\poly(t_g)=2^{O(\zeta^2)}$, and costs $2^{O((2\zeta^2)^{\beta-1})}$. The bound on $A_q$ follows from its definition. The input lengths $e_L$, $e_L+\ellct$, $e_L+A_q$ and the output lengths $\ell_{\mathrm{tape}}(t)$, $\ell_{\mathrm{tape}}(t_g)$, $\ell_x(t)$ are $2^{O(\zeta^{2(\beta-1)})}$ by~(a) and the bounds above, which is at most $Q=2^{\zeta^{2\beta}}$ for large $\zeta$.

(c) A program computes a constant number of evaluations of the algorithms of the family (at most two keys, two decryptions and one encryption at size $t$, and one key and two inversions at size $t_g$), the three functions or their keys punctured at one point, and a constant number of address and threshold comparisons, input selections and hardwired values on at most $1+e_L+A_q+\ell_{\mathrm{resp}}$ bits each. In particular an address test, a threshold and a response selection take $O(1+e_L+A_q+\ell_{\mathrm{resp}})$ gates, as does directing unused punctured calls to a fixed input. By~(a), (b) and Lemma~\ref{lem:q-ingredients}(c), each part has size at most $2^{O(\zeta^{2(\beta-1)})}+\poly(Q)$, and $2^{O(\zeta^{2(\beta-1)})}\le Q=2^{\zeta^{2\beta}}$. So one polynomial $s_P$ bounds all programs; we fix it before applying Lemma~\ref{lem:q-ingredients}(b). The cost of $\qObf$ is $2^{O((\log Q)^{\beta-1})}=2^{O(\zeta^{2\beta(\beta-1)})}$, and by~(a), $\zeta^{2\beta(\beta-1)}=\zeta^{2\beta^2}/\zeta^{2\beta}=o(\log\lambda)$. The same bound covers $\poly(Q)$ and the costs in~(b).

(d) By~(a), $\log s(\lambda)=O(\log\lambda)=O(\zeta^{2\beta^2})$. This is $O((\log t)^{2\beta^2})$ and $O((\log t_g)^{\beta^2})$, and it is at most $Q^{1/\beta}=2^{\zeta^{2\beta}/\beta}$ for large $\zeta$.
\end{proof}

The table compares, for each kind of comparison, the logarithm of the number of times it occurs in~\eqref{eq:q-cost} with the security level, both up to constant factors.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Comparison & $\log$ of its multiplicity & $-\log$ of its gap\\
\midrule
Base key, size $t$ & $\log L=O(\zeta^{4\beta^2})$ & $t^{\kappa_{\mathrm{base}}}=2^{2\kappa_{\mathrm{base}}\zeta}$\\
Gadget key, size $t_g$ & $\log L+\ellct=2^{O(\zeta)}$ & $t_g^{\kappa_{\mathrm{gad}}}=2^{2\kappa_{\mathrm{gad}}\zeta^2}$\\
Obfuscator and functions, parameter $Q$ & $\log L+A_q=2^{O(\zeta^2)}$ & $Q^{1/\beta}=2^{\zeta^{2\beta}/\beta}$\\
\bottomrule
\end{tabular}
\caption{The loss accounting of Lemma~\ref{lem:q-loss}. In each row the last entry is larger than the middle one and than $c\log\lambda$, for every constant $c$ and all large $\lambda$. The gadget comparison has a base ciphertext as its address, and only the outer primitives have a whole query as their address.}\label{tab:q-loss}
\end{table}

\begin{lemma}[Negligible loss]\label{lem:q-loss}\leanref{lem:q-loss}
Assume the hypotheses of Lemma~\ref{lem:q-ingredients}, and let $s$ be a polynomial. With the four gaps taken at size $s(\lambda)$, each of $L\varepsilon_{\mathrm{base}}$, $L2^{\ellct}\varepsilon_{\mathrm{gad}}$, $L2^{A_q}\varepsilon_{\mathrm O}$ and $L2^{A_q}\varepsilon_{\mathrm{PRF}}$ is negligible. Hence $B_{\mathrm{bit}}(s(\lambda))$ is negligible.
\end{lemma}

\begin{proof}
The gaps concern tests of size at most $s'(\lambda)=s(\lambda)+s_{\mathrm{red}}(\lambda)$, a polynomial by Lemma~\ref{lem:q-params}(c). By Lemma~\ref{lem:q-params}(a), $\lambda^c\le2^{c(\zeta+1)^{2\beta^2}}$ for every constant $c$, so it suffices to bound each product by $2^{-\zeta^{2\beta^2+1}}$ for large $\lambda$.

\emph{Obfuscator and functions.} By Lemma~\ref{lem:q-params}(d) and Lemma~\ref{lem:q-ingredients}(b) and~(c), $\varepsilon_{\mathrm O},\varepsilon_{\mathrm{PRF}}\le2^{-2^{\zeta^{2\beta}/\beta}}$. By Lemma~\ref{lem:q-params}(a) and~(b), $L2^{A_q}\le2^{e_L+A_q}=2^{2^{O(\zeta^2)}}$. Since $2\beta>2$, the product is at most $2^{-2^{\zeta^{2\beta}/(2\beta)}}$ for large $\lambda$.

\emph{Base keys.} For each $\zeta\ge1$, the set $\Lambda_\zeta$ of $\lambda$ with this value of $\zeta$ is finite, by Lemma~\ref{lem:q-params}(a). For $t=4^\zeta$ let $\mathcal D_t$ be a test of size at most $\max_{\lambda\in\Lambda_\zeta}s'(\lambda)$ with the largest mode gap at size $t$ among such tests; there are finitely many, since the gate set is finite. (For other powers of four, or empty $\Lambda_\zeta$, any test will do.) Since $\log\lambda<(\zeta+1)^{2\beta^2}$ on $\Lambda_\zeta$, the family $(\mathcal D_t)$ has size $2^{O((\log t)^{2\beta^2})}$, which is $\qQP(t)$. For each $\lambda$, $\varepsilon_{\mathrm{base}}$ is at most the mode gap of $\mathcal D_{t}$ at $t=4^{\zeta}$. By Lemma~\ref{lem:q-ingredients}(a) there is $\kappa_{\mathrm{base}}>0$ with $\varepsilon_{\mathrm{base}}\le2^{-t^{\kappa_{\mathrm{base}}}}=2^{-2^{2\kappa_{\mathrm{base}}\zeta}}$ for all large $\lambda$. Since $L\le2^{O(\zeta^{4\beta^2})}$, the product $L\varepsilon_{\mathrm{base}}$ is at most $2^{-\zeta^{2\beta^2+1}}$ for large $\lambda$.

\emph{Gadget keys.} The same argument at $t_g=4^{\zeta^2}$ gives $\kappa_{\mathrm{gad}}>0$ with $\varepsilon_{\mathrm{gad}}\le2^{-2^{2\kappa_{\mathrm{gad}}\zeta^2}}$, while $L2^{\ellct}\le2^{O(\zeta^{4\beta^2})+2^{O(\zeta)}}$; so the product is at most $2^{-\zeta^{2\beta^2+1}}$ for large $\lambda$.

The last claim follows from~\eqref{eq:q-cost}.
\end{proof}

The constants $\kappa_{\mathrm{base}}$ and $\kappa_{\mathrm{gad}}$ depend on the adversary through the families $(\mathcal D_t)$. This is enough for a negligible advantage. No efficient threshold beyond which the bounds hold is claimed.

\subsection{Output, compactness and a classical client}\label{sec:q-output}

An evaluated ciphertext has the format of a fresh one: one level of $e_L$ bits, shared by all wires, and for each output wire one qubit and two base ciphertexts. The cost of decryption depends on the evaluated circuit only through the number of output wires.

\begin{lemma}[Compactness and efficiency]\label{lem:q-compact}\leanref{lem:q-compact}
With the parameters of Section~\ref{sec:q-sizes}, for all large $\lambda$:
\begin{enumerate}[label=(\alph*)]
\item $\KeyGen$ takes time $\poly(\lambda)$, and $\qEnc$ takes time $\poly(\lambda)$ per qubit. An evaluated ciphertext has $e_L$ classical bits for the level and, for each output wire, one qubit and $2\ellct$ classical bits. $\qDec$ takes time $\poly(\lambda)$ to compute the trapdoor of the level and $\poly(\lambda)$ per output wire, where the polynomials do not depend on the circuit.
\item $\Eval$ on a circuit with $|C|$ gates on $\ell_M$ wires takes time $\poly(\lambda)\cdot(|C|+1)\cdot\ell_M$.
\item $L\ge(\lambda+2)^{\log(\lambda+2)}-1$. So every family of Clifford$+T$ circuits whose number of gates is polynomial in $\lambda$ has at most $L$ gates for all large $\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the bounds of Lemma~\ref{lem:q-params}(b) and~(c). The algorithms of the family at sizes $t$ and $t_g$, evaluation of the three functions, and the construction and evaluation of the obfuscated program all take time $\poly(\lambda)$. For~(a), $\KeyGen$ draws one root pair and three function keys and obfuscates one program. Encryption uses two base encryptions per qubit. Both evaluation branches write the stated format, and $\qDec$ computes one $a_j$ and then uses two base decryptions and two Pauli gates per output wire.

For~(b), the evaluator can compare $|C|$ with $L$ by counting gates with a counter that stops at $L+1$ and has $e_L+1$ bits. When $|C|\le L$, each gate costs at most $2\ell_M$ queries $\qStep$, one query $\qGadget$, one execution of $\qPrep$, and a constant number of other quantum gates. The preparation has polynomial size by Lemma~\ref{lem:q-gadget} and the bounds on branch lengths and evaluation costs. When $|C|>L$, $1\le L$ and the query is valid. Perfect correctness of $\qObf$ and Lemma~\ref{lem:q-base}(a) give a ciphertext of zero under $k_1$, so the two copies decrypt to zero under $a_1$. This branch uses one query and time $\poly(\lambda)\cdot\ell_M$ to write the output and discard the input. Each gate names at most two wires, so reading the indices costs $O(|C|\log(\ell_M+1))$ bit operations. One scan of at most $\ell_M$ mask bits selects the output wires in order in either branch. These costs and writing the level fit within $\poly(\lambda)\cdot(|C|+1)\cdot\ell_M$.

For~(c), $e_L\ge(\log(\lambda+2))^2$, so $L\ge(\lambda+2)^{\log(\lambda+2)}-1$, which grows faster than every polynomial.
\end{proof}

A client with classical inputs and outputs measured in the computational basis needs no quantum operation. It sends encryptions of its input bits, and the evaluator prepares the qubits itself.

\begin{lemma}[Classical client]\label{lem:q-classical}\leanref{lem:q-classical}
Let $\lambda$ and $C$ be as in Lemma~\ref{lem:q-correct}. Let the input be classical bits $w_1,\dots,w_{\ell_M}$, and let the output wires be measured in the computational basis. The client sends $\Enc_{k_0}(w_j;u_j)$ for uniform $u_j$, $1\le j\le\ell_M$. The evaluator prepares input wire $j$ in $\qket0$, with the pads encrypted by $\Enc_{k_0}(w_j;u_j)$ and $\Enc_{k_0}(0;u'_j)$ at level~$0$, for its own uniform $u'_j$, and evaluates $C$. It measures each padded output wire in the computational basis and returns the outcome $o$ and the $X$ pad ciphertext $c_x$ of the wire, with the level $j'$. The client computes $a_{j'}$ and outputs $o\oplus\Dec_{a_{j'}}(c_x)$ for each output wire. Then the client's outputs have the joint law of the computational-basis measurement of the output wires of $C$ applied to $\qket{w_1\cdots w_{\ell_M}}$, and the client's work is classical.
\end{lemma}

\begin{proof}
Since $X^{w_j}Z^0\qket{w_j}=\qket0$, the evaluator holds an encryption of $\qket{w_j}$ at level~$0$ with pads $(w_j,0)$. The proof of Lemma~\ref{lem:q-correct} uses no property of the pads other than their decryptions, so after the last gate the state is $\doteq(P\otimes I)\qket\phi$, where $\qket\phi$ is the output of $C$ and $P$ is the product of the pads. For each wire, $\qbra oX^xZ^z=(-1)^{z\cdot(o\oplus x)}\qbra{o\oplus x}$, so measuring the padded wires gives outcomes $(o_v)_v$ with the probability that measuring $\qket\phi$ gives $(o_v\oplus x_v)_v$. The client computes $\Enc_{k_0}$ from $pk$, and $a_{j'}$ and $\Dec$ from $sk$, all by classical circuits.
\end{proof}

The classical-client property of Definition~\ref{def:qfhe} asks instead that the client send $\qEnc(pk,\qket w)$ itself and decrypt the measured output with a classical algorithm. The same argument gives it, with uniform pads in place of the pads $(w_j,0)$.

\begin{lemma}[Classical client of Definition~\ref{def:qfhe}]\label{lem:q-classical-enc}\leanref{lem:q-classical-enc}
Let $w\in\{0,1\}^{\ell_M}$.
\begin{enumerate}[label=(\alph*)]
\item $\qEnc(pk,\qket w)$ is diagonal in the computational basis. It is the classical string formed by the level~$0$, the string $(w_j\oplus x_j)_{j\le\ell_M}$ and the pairs $(\Enc_{k_0}(x_j;u_j),\Enc_{k_0}(z_j;u'_j))$, for independent uniform $x_j,z_j,u_j,u'_j$, and a classical polynomial-time algorithm samples it from $pk$ and $w$, with $1^\lambda$, which every algorithm receives (Section~\ref{sec:conventions}) and which fixes the length of the level field.
\item Let $\Dec_{\mathrm{cl}}(sk,\cdot)$ read a level $j$, an outcome bit $o_v$ and a pair $(c_{x,v},c_{z,v})$ for each output wire $v$, compute $a_j$ as $\qDec$ does, and output $(o_v\oplus\Dec_{a_j}(c_{x,v}))_v$. Let $\lambda$ and $C$ be as in Lemma~\ref{lem:q-correct}. If every qubit of $\Eval(evk,C,\qEnc(pk,\qket w))$ is measured in the computational basis, then $\Dec_{\mathrm{cl}}(sk,\cdot)$, applied to the outcome, has exactly the law of the outcome of measuring the output wires of $C$ applied to $\qket w$ in the computational basis.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $X^{x_j}Z^{z_j}\qket{w_j}=(-1)^{z_jw_j}\qket{w_j\oplus x_j}$, each padded qubit is a computational basis state up to a sign, which does not change the state. So $\qEnc(pk,\qket w)$ is a mixture of classical strings of the stated form. The algorithm chooses the bits $x_j,z_j$ and the coins $u_j,u'_j$, and computes the $2\ell_M$ base encryptions from $pk$, each in time $\poly(\lambda)$ (Lemma~\ref{lem:q-compact}(a)); it takes classical steps only.

(b) Fix the keys, the pads and the outcomes of the evaluator's measurements. The proof of Lemma~\ref{lem:q-correct} uses the pads only through their decryptions, so it applies here: after the last gate the reduced state of the output wires is that of $(P\otimes I)\qket\phi$, where $\qket\phi=C\qket w$ and $P$ is the product of the pads $X^{x_v}Z^{z_v}$ of the output wires at level $|C|$, with $x_v=\Dec_{a_{|C|}}(c_{x,v})$; as in that proof, the pads of the discarded wires are unitaries on discarded systems and do not change it. Since $\qbra oX^xZ^z=(-1)^{z\cdot(o\oplus x)}\qbra{o\oplus x}$, the outcomes $(o_v)_v$ have the probability that measuring $\qket\phi$ gives $(o_v\oplus x_v)_v$. The classical parts of the ciphertext are unchanged by the measurement, and $\Dec_{\mathrm{cl}}$ computes the same $a_{|C|}$ as the program. So, given the fixed values, $\Dec_{\mathrm{cl}}$ outputs a string with the law of the measurement of $\qket\phi$; averaging over the fixed values keeps this law. $\Dec_{\mathrm{cl}}$ is classical and takes time $\poly(\lambda)$ per output wire after one computation of $a_j$ (Lemma~\ref{lem:q-compact}(a)).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:Q-fhe}}\label{sec:q-proof}

\begin{proof}[Proof of Theorem~\ref{thm:Q-fhe}]
We use Construction~\ref{con:qfhe} with the sizes~\eqref{eq:q-params}, the family of Lemma~\ref{lem:q-ingredients}(a) at sizes $t$ and $t_g$, the obfuscator $\qObf$ at parameter $Q$ with the polynomial $s_P$ of Lemma~\ref{lem:q-params}(c), and the three functions of Lemma~\ref{lem:q-ingredients}(c) at seed length $Q$. Lemma~\ref{lem:q-ingredients} holds under the hypotheses of the theorem. Fix a threshold on $\zeta$ above which the components are defined and the size bounds hold. For smaller $\zeta$, $\KeyGen$ returns $pk=evk=sk=0$. The ciphertext has the same layout: level~$0$, the input qubits, and two all-zero fields of $\ellct$ bits per qubit. On classical input this ciphertext is sampled by writing the input bits and the zero fields. On this branch $\Eval$ applies $C$ to the qubits and returns the output wires with the same zero fields and level~$0$. The two decryptors return the qubits or measured bits and discard the fields. This branch has polynomial cost and the stated syntax for every such $\lambda$. We prove the items in turn.

\emph{The scheme.} $\KeyGen$, $\qEnc$, $\Eval$ and $\qDec$ are uniform algorithms. The keys $pk=k_0$, $evk=\qObf(1^Q,\qJP)$ and $sk=(a_0,K)$ are classical strings, and the scheme uses no setup other than $\KeyGen$ and no oracle; so it is a public-key scheme in the plain model with classical keys. It is non-interactive: $\Eval$ uses only $evk$ and the ciphertext. It is compact by Lemma~\ref{lem:q-compact}(a) and~(b).

\emph{Anyone can encrypt, and there is no depth bound.} $\qEnc$ uses only $pk$. $\KeyGen$ computes $L$ from $\lambda$ alone, and by Lemma~\ref{lem:q-compact}(c) every family of polynomial-size circuits has at most $L$ gates for all large $\lambda$.

\emph{Exact evaluation.} Let $(C_\lambda)$ be a family of Clifford$+T$ circuits of polynomial size. For all large $\lambda$, $|C_\lambda|\le L$, the sizes $t$ and $t_g$ lie above the threshold of Lemma~\ref{lem:q-ingredients}(a), and Lemma~\ref{lem:q-correct} applies, since $\qObf$ is perfectly correct and the family has its image and inversion properties on every tape. So decryption after evaluation gives exactly $C_\lambda$ applied to the message, also on inputs entangled with a reference system $E$.

\emph{Security.} Let $A$ be a quantum adversary with classical advice of size $s(\lambda)$, a polynomial, with $\ell_M(\lambda)$ message qubits. The register $M$ lies among the input and ancillary qubits of $A_1$, so $\ell_M\le s+|pk|+|evk|$, a polynomial in $\lambda$ by Lemma~\ref{lem:q-compact}(a). By Proposition~\ref{prop:q-compiler}(b) its advantage is at most $4\ell_MB_{\mathrm{bit}}(s+s_{\mathrm{msg}}(\lambda,\ell_M))$. The size $s+s_{\mathrm{msg}}(\lambda,\ell_M)$ is a polynomial in $\lambda$ by Lemma~\ref{lem:q-params}(c), so Lemma~\ref{lem:q-loss} shows that $B_{\mathrm{bit}}$ is negligible. Multiplying by the polynomial $4\ell_M(\lambda)$ keeps it negligible. This is quantum IND-CPA security (Definition~\ref{def:qfhe}).

\emph{Classical client.} Lemma~\ref{lem:q-classical-enc} gives the classical-client property of Definition~\ref{def:qfhe}. For every non-empty classical string $w$, $\qEnc(pk,\qket w)$ is a random classical string that a classical polynomial-time algorithm samples from $pk$ and $w$. For all large $\lambda$, where $|C_\lambda|\le L$, the classical polynomial-time algorithm $\Dec_{\mathrm{cl}}$, applied to the measured output of $\Eval(evk,C_\lambda,\qEnc(pk,\qket w))$, has exactly the law of the measurement of $C_\lambda\qket w$. Security for such a client is the case $M=\qket w$ of the security above. Lemma~\ref{lem:q-classical} gives a variant in which the client sends one base ciphertext per input bit; that message is secure by Proposition~\ref{prop:q-compiler}(b) and Lemma~\ref{lem:q-loss}.

\emph{No circular security.} The program holds the trapdoor $a_{i-1}$ of level $i-1$, through $K$ or the root, and encrypts under $k_i$; the gadget keys of level $i$ depend on plaintexts under $a_{i-1}$ and on $R$. No response encrypts a trapdoor or a key of the program. The proof of security uses only the four gaps of Section~\ref{sec:q-security}, and Lemma~\ref{lem:q-ingredients} bounds each of them from the hypotheses of the theorem. So no circular-security assumption is used.
\end{proof}

As the introduction says, we claim neither circuit privacy nor verifiability.

\begin{remark}[Quantum advice]\label{rem:q-advice}
One can ask for the form of Theorem~\ref{thm:Q-fhe} with quantum advice in both the assumption and the conclusion: Assumption~\ref{ass:q-lpn} against quantum tests whose advice is a quantum state that does not depend on the sample, and security against adversaries with such advice. We do not claim this form, and we only list what a proof of it would need.
\begin{itemize}
\item \emph{The obfuscation statements in this form.} Note~22 has them: its Theorem~7.6 states that its Theorem~7.3, and the statement on obfuscators in its Corollary~7.5(b), hold with quantum adversaries in both the assumption and the conclusions, with classical advice in both or with quantum advice in both~\cite[Theorem~7.6]{Note22}.
\item \emph{Hypothesis~\ref{hyp:N128} in a form with quantum advice.}
\item \emph{Copies of the advice.} A quantum advice state cannot be copied. So a reduction that invokes an adversary several times needs its own copy of the adversary's advice for each invocation, given to it in advance as part of its own advice. This is allowed, since the copies do not depend on the sample. Each reduction of Section~\ref{sec:q-security} invokes the adversary once, and so does a test of the mode gap obtained from it. The test in the proof of Lemma~\ref{lem:q-round} forms four scores, each from two invocations of the mode test (Lemma~\ref{lem:q-test}); so it needs eight copies of the advice of the mode test, one per invocation, each consisting of one copy of the adversary's advice.
\item \emph{The other reductions.} The other reductions of Section~\ref{sec:q-modes}, and the extension of note~128 in Hypothesis~\ref{hyp:N128}, would have to be examined for the same property.
\end{itemize}
\end{remark}

\appendix

\providecommand{\Ov}{\widehat{\Obf}}
\providecommand{\Acc}{\mathrm{Acc}}
\providecommand{\Cl}{\mathrm{Cl}}
\providecommand{\Split}{\mathsf{Split}}
\providecommand{\can}{\mathrm{can}}
\providecommand{\occ}{\mathrm{occ}}
\providecommand{\hist}{\mathrm{hist}}
\providecommand{\enc}{\mathrm{enc}}
\providecommand{\Hyg}{\mathsf{H}}
\providecommand{\Fbox}{\mathcal F_{\square}}
\providecommand{\Ser}{\mathsf{Ser}}
\providecommand{\Ccl}{C_{\mathrm{cl}}}
\providecommand{\uP}{u_{\mathrm{P}}}

\section{The hiding comparison}\label{app:hlm}

This appendix proves the hiding condition~\ref{H4} of Definition~\ref{def:hlm} for the maps of Constructions~\ref{con:f1-map} and~\ref{con:f2-map}. Both constructions obfuscate one of two clear maps on $K+1$ input bits, which Construction~\ref{con:hlm-maps} below defines. The \emph{comparison map} gives each of $2^K$ inputs its own label. The \emph{honest map} sends the same $2^K$ inputs to at most $2^r$ accepted classes of $2^{K-r}$ inputs each, and to a list of further classes. In both maps one keyed permutation hides which inputs share a label, and a second one hides the labels themselves. We show that a test that sees the obfuscated map cannot tell the two maps apart.

The proof turns the comparison map into the honest map in $K-r$ stages. Stage $s$ starts from classes of $2^s$ inputs each and pairs almost all of them. An obfuscated map reveals no more than its histogram, the number of classes of each size (Lemma~\ref{lem:hlm-sort}). The work lies in moving from one histogram to another. For this we use small circuits whose histogram depends on an LPN challenge. Such a circuit labels its inputs by sums of columns of the challenge, and the noise changes slightly how often two labels collide. The LPN statement of the form says that the two resulting laws of histograms look alike to the test (Lemma~\ref{lem:hlm-unsorted}). One such step moves the histogram in a direction that is unknown, but close to a known nominal direction. Sections~\ref{app:hlm-box-setup} to~\ref{app:hlm-rec} combine many such steps, with random noise added to the class counts, into a comparison between two prescribed laws of histograms.

The appendix is organized as follows. Section~\ref{app:hlm-setup} fixes the conventions and the parameters with explicit conditions. Sections~\ref{app:hlm-perm} to~\ref{app:hlm-lpn} give the keyed permutations, the reduction to histograms and the sampling circuits. Sections~\ref{app:hlm-box-setup} to~\ref{app:hlm-rec} give the boxes, the directions and the recursion, and Section~\ref{app:hlm-maps} defines the clear maps and proves the comparison for one parameter set (Lemma~\ref{lem:hlm-general}). Sections~\ref{app:hlm-sched} and~\ref{app:hlm-seed} state conditions on a schedule of parameters and prove the seeding step under them, and Lemma~\ref{lem:hlm-box} is the general result. Section~\ref{app:hlm-row1} shows that the form of row~1 of Table~\ref{tab:forms} meets these conditions (Lemma~\ref{lem:hlm-1a}). The later subsections of this appendix treat the other forms.

\subsection{Conventions, hosts and parameters}\label{app:hlm-setup}

\paragraph{Tests and gaps.} A \emph{test} is a circuit with one output bit, and its size is counted as in Section~\ref{sec:conventions}. For a test $T$ and a random variable $Y$ we write $\Acc_T(Y)=\Pr[T(Y)=1]$. The \emph{gap} of $T$ between $Y_0$ and $Y_1$ is $|\Acc_T(Y_0)-\Acc_T(Y_1)|$, its advantage. Data that are independent of everything a comparison changes, such as side data given to the test, can be fixed as advice (Section~\ref{sec:conventions}). So we treat tests that receive one obfuscated circuit.

\paragraph{Obfuscation at a padding.} Throughout, $\Obf$ is an obfuscator of Definition~\ref{def:iOplus} with $c_O=1$, with the typed padding, executable format and serialization of Construction~\ref{con:f1-map}, and $Q(v)$ is its time bound there; both forms of $Q$ in use satisfy $Q(v)\ge v$. At a padding $v$ put $w=\lfloor v/3\rfloor$. A circuit \emph{fits} $v$ if its total size (gates, inputs and outputs) is at most $w$; then its typed padding $\widehat C$ is defined, with exactly $w$ inputs, $w$ outputs and $v-2w$ gates. We write $\Ov_v(C)=\Ser_{Q(v)}(\Obf(1^v,\widehat C))$, with fresh coins. There is a threshold $v_O$, depending only on $\Obf$ and $Q$, such that every padding $v\ge v_O$ has the following two properties; we use only these.
\begin{itemize}
\item[(Obf-eq)] If $C_0$ and $C_1$ fit $v$, have the same numbers of inputs and of outputs, and compute the same function, then every test of size at most $2^v$ has gap at most $\varepsilon_O=2^{1-v}$ between $\Ov_v(C_0)$ and $\Ov_v(C_1)$. Indeed $\widehat C_0$ and $\widehat C_1$ have the same numbers of inputs, outputs and gates and compute the same function, so the security clause of Definition~\ref{def:iOplus} with $c_O=1$ applies once $v$ is beyond its threshold, and serialization is a fixed function.
\item[(Obf-sim)] For each fixed value of the coins, $\Ov_v(C)$ is computed from the wiring of $C$ by a circuit of size at most $Q(v)^3$. Indeed $Q(v)$ bounds four times each of the time to write $\widehat C$ and the running time of $\Obf(1^v,\cdot)$, serializing takes $O(Q(v))$ steps, and a computation of $T$ steps has circuits of $O(T^2)$ gates; as $Q(v)\ge v$, this is at most $Q(v)^3$ once $v$ is large.
\end{itemize}
Correctness of the obfuscator plays no role in this appendix, since no comparison here runs an obfuscated circuit.

\paragraph{Hosts.} The forms at constant noise need the comparison inside a larger circuit that calls the map (Remark~\ref{rem:hlm-relative}). We therefore prove every comparison for a host.

\begin{definition}[Hosts]\label{def:hlm-hosts}\leanref{def:hlm-hosts}
A \emph{host} is a deterministic circuit $\mathcal H[\cdot]$ with calls to a slot for a circuit with $K+1$ inputs and $K+4$ outputs; later calls may depend on the answers to earlier ones. For a circuit $f$ of this shape, $\mathcal H[f]$ is the circuit with a copy of $f$ wired in at every call. Its numbers of inputs and outputs do not depend on $f$. The host is \emph{admissible at $(v,C)$} if $\mathcal H[f]$ fits $v$ for every such $f$ of total size at most $C$. The \emph{identity host} makes one call on its input and returns the answer, so that $\mathcal H[f]=f$; it is admissible at $(v,C)$ whenever $C\le w$.
\end{definition}

A host is fixed before all keys, tapes and coins of the maps, and it sees the map only through its calls; side data given to the test are fixed in the same way. These are the conditions of Remark~\ref{rem:hlm-relative}; the total size at most $w$ makes the typed padding exist. The single serialized key of Construction~\ref{con:f1-map} is the case of the identity host.

\paragraph{Parameters.} The following definition collects the parameters of the argument and the conditions that the lemmas use. The letter $L$ here is local to this appendix and is not a number of levels. The parameter $e$ sets the bound $2^{-3e}$ on the gap.

\begin{definition}[Box schedule]\label{def:hlm-par}\leanref{def:hlm-par}
A \emph{box schedule} consists of integers $n\ge2^8$ and $b_0,t,a,e,I\ge1$; a rational $p\in(0,1/4]$; nodes $s_1,\dots,s_I$; a padding $v$; a test-size bound $S_T$; and a length-doubling generator $g$ on seeds of length $\ell_g$ (Definition~\ref{def:prg}), computed by a circuit of $s_g$ gates and by a deterministic algorithm in $T_g$ steps, and $(t_g,\xi)$-secure. We put
\begin{gather*}
L=n+1,\quad K=2^{14}L\lceil\log L\rceil,\quad r=K/16,\quad J=\lceil4K/a\rceil,\quad k=8K,\\
\gamma=2^{-a},\quad\varpi=2^{-10e},\quad d_0=tb_0,\quad m=t2^{b_0},\quad\theta=(1-2p)^t,\\
b_*=\lceil-\log\theta\rceil,\quad d_l=\lfloor2^{L-a}s_l\rfloor\ (1\le l\le I),\quad B_0=2^{20}(K+1)^2,\\
D_s=1024K^2,\quad R_s=64(D_s+1)^2,\quad q_s=R_s(10K+1+4D_s),\quad\varepsilon_s=2^{-1000K^2},
\end{gather*}
and, for integers $U\ge1$ and $2\le j\le J$, the \emph{widths}
\begin{equation}\label{eq:hlm-widths}
W_j(U)=2^{\lfloor\log U\rfloor-\sum_{v'=1}^j(\lceil2L/v'\rceil+100b_*)}.
\end{equation}
The schedule satisfies the following conditions.
\begin{enumerate}[label=(B\arabic*),ref=(B\arabic*)]
\item\label{hlm-B1} $2^{b_0}\ge n^{90}$, $t\le n$, $d_0\ge100L$ and $16J\theta\le1$.
\item\label{hlm-B2} $2^{11}(\log K+3)^2\le a\le L/64$ and $L\ge32J$.
\item\label{hlm-B3} $10e+\log I+4\le a$ and $2b_*+\log K+12\le a$.
\item\label{hlm-B4} $\log K+3\le9e$ and $e+\log K+1\le r$.
\item\label{hlm-B5} $1/(2I)\le s_l\le1$ for every $l$, and $s_l\ge1/2$ for some $l$.
\item\label{hlm-B6} $100\big(1+\sum_{v'=1}^J(\lceil2L/v'\rceil+100b_*)\big)\le r-1$.
\item\label{hlm-B7} $v\ge\max(B_0^4,v_O)$ and $S_T+2Q(v)^3\le2^v$.
\item\label{hlm-B8} $\ell_g\ge q_s$, $\xi\le2^{-200K^2}$ and $t_g\ge S_T+2Q(v)^3+B_0^{32}s_g$.
\end{enumerate}
\end{definition}

Here $r=K/16$ is an integer, $J\ge2$, and $aJ\ge4K$ by the choice of $J$. Condition~\ref{hlm-B2} gives $L+J+1\le K$ and $a\ge4K/J\ge L/(2J)$; condition~\ref{hlm-B3} gives $I\le2^{a-4}$. For $2^{r-1}\le U\le2^K$ the widths are powers of two, and~\ref{hlm-B6} gives
\begin{equation}\label{eq:hlm-wbounds}
U^{0.99}\le W_j(U)\le U2^{-3L},\qquad\frac{W_j(U)}{W_i(U)}\le2^{-2L(j-i)/j-100b_*(j-i)}\quad(2\le i<j\le J).
\end{equation}
Indeed $\log W_j(U)\ge\log U-(r-1)/100\ge0.99\log U$; the terms $v'=1,2$ of the sum exceed $3L$; and the ratio is a product of the factors $2^{-\lceil2L/v'\rceil-100b_*}$ for $i<v'\le j$, each at most $2^{-2L/j-100b_*}$.

The LPN statement enters through one hypothesis.

\begin{itemize}
\item[(DC)] \emph{Decision comparison at $(S_{\rm dec},\varepsilon_{\rm dec})$:} every test of size at most $S_{\rm dec}$ distinguishes $(\mathbf A,\mathbf A\mathbf s+\mathbf e)$ from $(\mathbf A,\mathbf u)$ with advantage at most $\varepsilon_{\rm dec}$, where $\mathbf A\in\F^{m\times n}$, $\mathbf s\in\F^n$ and $\mathbf u\in\F^m$ are uniform and $\mathbf e\leftarrow\Ber_p^m$, all independent, as in Definition~\ref{def:lpn} at the dimension $n$.
\end{itemize}
We shall always have $S_{\rm dec}\ge S_T+2Q(v)^3$ and $\varepsilon_{\rm dec}\le2^{-1024a}$.

\subsection{Keyed permutations}\label{app:hlm-perm}

The clear maps hide their structure behind keyed permutations. We need three properties. Each key gives a permutation with an exact inverse. In an ideal experiment the permutation is uniform, also when seen through a few of its counts. And exchanging two images of the permutation inside an obfuscated circuit changes the test's acceptance very little (Lemma~\ref{lem:hlm-perm}). The permutation fixes, for every pair of prefixes, how many inputs with the first prefix go to outputs with the second, and it draws these counts by splitting each count into four with a hypergeometric law. We give a sampler for one split with few coins (Lemmas~\ref{lem:hlm-logfact} and~\ref{lem:hlm-split}), then the permutation (Construction~\ref{con:hlm-perm}) and its properties (Lemmas~\ref{lem:hlm-perm-inverse} to~\ref{lem:hlm-perm}). Throughout this subsection $K\ge2^{20}$.

\paragraph{One split.} For integers $0\le M_1,M_2\le M_0$, the hypergeometric law $\Hyg(M_0,M_1,M_2)$ gives $\iota$ the probability $\varrho_\iota/\binom{M_0}{M_2}$, where $\varrho_\iota=\binom{M_1}{\iota}\binom{M_0-M_1}{M_2-\iota}$ and $\max(0,M_1+M_2-M_0)\le\iota\le\min(M_1,M_2)$. It is the law of $|S\cap B|$ for a uniform $M_2$-subset $S$ of an $M_0$-set and a fixed $M_1$-subset $B$; this is why the weights sum to $\binom{M_0}{M_2}$. When $M_0$ is exponential, a sampler must compute the weights through logarithms of factorials.

\begin{lemma}[Logarithms of factorials]\label{lem:hlm-logfact}\leanref{lem:hlm-logfact}
Put $J_s=8D_s$. There is an algorithm that, on an integer $0\le x\le2^{10K}$, outputs a rational $\widetilde\ell(x)$ with $|\widetilde\ell(x)-\ln(x!)|\le2^{-7D_s-3}$, in time polynomial in $K$, using integers of $O(KJ_s+J_s\log J_s)$ bits.
\end{lemma}

\begin{proof}
Put $\widetilde\ell(0)=0$. For $x\ge1$ write $\ln(x!)=\sum_{1\le y\le x}\ln y$ and group the terms in dyadic blocks $2^{g'}\le y<2^{g'+1}$, $0\le g'\le10K$, the last block cut at $x$. In block $g'$ write $\ln y=(g'+1)\ln2+\ln(1-\epsilon)$ with $\epsilon=1-y/2^{g'+1}\in(0,1/2]$. Integrating the geometric series gives $-\ln(1-\epsilon)=\sum_{i\ge1}\epsilon^i/i$, whose tail after $J_s$ terms is at most $\sum_{i>J_s}2^{-i}=2^{-J_s}$; and $\ln2=-\ln(1-1/2)$. We replace $\ln2$ by $\sum_{i\le J_s}2^{-i}/i$ and $\ln(1-\epsilon)$ by $-\sum_{i\le J_s}\epsilon^i/i$. Each term then errs by at most $(g'+2)2^{-J_s}\le(10K+2)2^{-J_s}$. There are at most $2^{10K}$ terms, so the total error is at most $(10K+2)2^{10K-J_s}\le2^{-7D_s-3}$, as $J_s=8D_s$ and $D_s\ge10K+\log(10K+2)+3$.

To sum a block, set $v'=2^{g'+1}-y$, so that $v'$ runs over an interval $[B_1,B_2]$ of integers. Put $S_i(B)=\sum_{0\le v'\le B}(v')^i$, with $S_i(-1)=0$ and $S_0(B)=B+1$ for $B\ge0$. Summing $(v'+1)^{i+1}-(v')^{i+1}$ over $0\le v'\le B$ gives $(B+1)^{i+1}=\sum_{i'\le i}\binom{i+1}{i'}S_{i'}(B)$, hence
\[
S_i(B)=\frac1{i+1}\Big((B+1)^{i+1}-\sum_{i'<i}\binom{i+1}{i'}S_{i'}(B)\Big),
\]
an exact integer division. The approximate sum for block $g'$ is
\[
(B_2-B_1+1)(g'+1)\sum_{i\le J_s}\frac{2^{-i}}{i}
-
\sum_{i\le J_s}\frac{2^{-(g'+1)i}}{i}\big(S_i(B_2)-S_i(B_1-1)\big).
\]
The power sums take $O(J_s^2)$ operations on integers of $O(KJ_s)$ bits. The block sums have the common denominator $J_s!\,2^{(10K+1)J_s}$. Over the $10K+1$ blocks the time is polynomial in $K$.
\end{proof}

\paragraph{The sampler.} We now describe $\Split(M_0,M_1,M_2;\omega)$ for $0\le M_1,M_2\le M_0\le2^{10K}$ and a tape $\omega\in\{0,1\}^{q_s}$. Write $D=D_s$ and $R=R_s$. If the support of $\Hyg(M_0,M_1,M_2)$ is one point (for instance if $M_0=0$), return it. Otherwise, on the support the ratio
\[
\frac{\varrho_{\iota+1}}{\varrho_\iota}=\frac{(M_1-\iota)(M_2-\iota)}{(\iota+1)(M_0-M_1-M_2+\iota+1)}
\]
is positive and nonincreasing, so $\Delta_\iota=\ln(\varrho_\iota/\varrho_z)$ is concave in $\iota$ for any mode $z$. Binary search finds a mode $z$: the first $\iota$ whose ratio is at most one, or the right end of the support. The value $\Delta_\iota$ is a signed sum of eight logarithms of factorials, since $M_1!$ and $(M_0-M_1)!$ cancel. Lemma~\ref{lem:hlm-logfact} gives a rational $\widetilde\Delta_\iota$ with $|\widetilde\Delta_\iota-\Delta_\iota|\le2^{-7D}$.
\begin{itemize}
\item \emph{Window.} On each side of $z$, bisection over the distance from $z$ keeps an accepted distance (one with $\widetilde\Delta\ge-D$; distance $0$ is accepted) and a rejected one (one with $\widetilde\Delta<-D$, or one step beyond the end of the support), until the two are adjacent. The window is the set of integers between the two accepted points so found; let $W$ be its size.
\item \emph{Trials.} The tape is read as $R$ trials of $10K+1+4D$ bits each. A trial reads the first $\lceil\log W\rceil$ of its first $10K+1$ bits as an integer $i'$, and fails if $i'\ge W$. Otherwise let $\iota$ be the $i'$-th point of the window. Clip $\widetilde\Delta_\iota$ to $[-D-1,0]$, call the result $y$, sum the Taylor series of $e^y$ through degree $32D$ in exact rationals, clip to $[0,1]$ and round down to a multiple of $2^{-4D}$. The trial accepts if the remaining $4D$ bits, read as a multiple of $2^{-4D}$, give a smaller number.
\end{itemize}
$\Split$ returns the point of the first accepting trial, and $z$ if no trial accepts. Its output always lies in the support.

\begin{lemma}[A sampler for one split]\label{lem:hlm-split}\leanref{lem:hlm-split}
For all integers $0\le M_1,M_2\le M_0\le2^{10K}$ and a uniform tape, the law of $\Split(M_0,M_1,M_2;\omega)$ is within statistical distance $\varepsilon_s$ of $\Hyg(M_0,M_1,M_2)$. The algorithm runs in at most $B_0^{30}$ steps and is computed by a circuit of at most $B_0^{30}$ gates, with $M_0,M_1,M_2$ given on $10K+1$ bits each.
\end{lemma}

\begin{proof}
\emph{Window.} By concavity every point between $z$ and an accepted point has $\Delta\ge-D-2^{-7D}$. A rejected point inside the support has $\Delta<-D+2^{-7D}$, and by concavity so do all points beyond it. The total weight is at least $\varrho_z$, so the weight outside the window is at most $(M_0+1)e^{-D+2^{-7D}}\le2^{10K+2-D}$ of the total.

\emph{Ideal trials.} Consider trials that accept a proposed $\iota$ with probability exactly $e^{\Delta_\iota}=\varrho_\iota/\varrho_z$. A proposal is in range with probability at least $1/2$. Let $l_*\ge(W-1)/2$ be the distance from $z$ to the farther end of the window, where $\Delta\ge-D-1$. By concavity every point on that side within distance $l_*/(D+1)$ of $z$ has $\Delta\ge-1$. These points, with $z$, number at least $W/(4(D+1))$, also when $W=1$. So the mean of $\varrho_\iota/\varrho_z$ over the window is at least $e^{-1}/(4(D+1))\ge1/(12(D+1))$, and an ideal trial succeeds with probability at least $1/(24(D+1))$. Given success, its output has the law $\Hyg(M_0,M_1,M_2)$ conditioned on the window. All $R$ ideal trials fail with probability at most $\exp(-R/(24(D+1)))\le2^{-2D}$.

\emph{Trials on the tape.} Since $\Delta_\iota\in[-D-1,0]$ on the window, $|y-\Delta_\iota|\le2^{-7D}$. On $[-D-1,0]$ the remainder of the Taylor series through degree $B=32D$ is at most $(D+1)^{B+1}/(B+1)!\le(e(D+1)/(B+1))^{B+1}\le2^{-64D}$, by $\ln(x!)\ge x\ln x-x$. As $|e^y-e^{y'}|\le|y-y'|$ for $y,y'\le0$, the acceptance probability differs from $e^{\Delta_\iota}$ by at most $2^{-7D}+2^{-64D}+2^{-4D}\le2^{-3D}$. Couple each trial on the tape with an ideal one through a common uniform real number whose first $4D$ bits are the tape bits. They disagree with probability at most $2^{-3D}$ per trial, so with probability at most $R2^{-3D}\le2^{-2D}$ in all.

\emph{Total.} The statistical distance is at most $2^{10K+2-D}+2\cdot2^{-2D}\le2^{-1000K^2}=\varepsilon_s$, since $D=1024K^2$.

\emph{Size.} The numbers $10K+2$, $D$, $J_s$ and $32D$ are at most $B_0$, and $R\le B_0^2$. Every integer computed has $O(B_0^3)$ bits; this includes the Taylor denominator $(32D)!\,(J_s!\,2^{(10K+1)J_s})^{32D}$. One value $\widetilde\Delta_\iota$ takes $O(B_0^3)$ arithmetic operations, and the Taylor sum $O(B_0)$ more. With both bisections and all trials, $O(B_0^6)$ operations suffice, each on $O(B_0^3)$-bit integers by $O(B_0^6)$ gates or steps. Comparisons and selections add less. This is at most $B_0^{30}$ gates, and at most $B_0^{30}$ steps.
\end{proof}

\begin{construction}[Keyed permutations]\label{con:hlm-perm}\leanref{con:hlm-perm}
Fix $1\le d\le10K$. A \emph{key} is $\mathsf k\in\{0,1\}^{\ell_g}$, a key of the function of Construction~\ref{con:ggm} for the generator $g$ with input length $2d$ and output length $q_s\le\ell_g$ (so its parameter $b$ is $0$). For strings $\pi_1,\pi_2$ of lengths at most $d$, the count $N_{\pi_1,\pi_2}$ will be the number of inputs with prefix $\pi_1$ whose image has prefix $\pi_2$; we write $\pi\preceq\pi'$ if $\pi$ is a prefix of $\pi'$, equality allowed. A \emph{cell} is a pair $(\pi_1,\pi_2)$ with $|\pi_1|,|\pi_2|<d$. Its address is $\enc(\pi_1)\Vert\enc(\pi_2)$, where $\enc(\pi)=\pi\Vert1\Vert0^{d-1-|\pi|}$, so distinct cells have distinct addresses of length $2d$. Its tape is $\PRF(\mathsf k,\cdot)$ at its address. Put $N_{\pi,\varnothing}=N_{\varnothing,\pi}=2^{d-|\pi|}$ for every $\pi$. At a cell, with \emph{margins} $M_0=N_{\pi_1,\pi_2}$, $M_1=N_{\pi_10,\pi_2}$ and $M_2=N_{\pi_1,\pi_20}$, and with $\iota=\Split(M_0,M_1,M_2;\text{tape})$, set
\[
\begin{pmatrix}N_{\pi_10,\pi_20}&N_{\pi_10,\pi_21}\\N_{\pi_11,\pi_20}&N_{\pi_11,\pi_21}\end{pmatrix}
=\begin{pmatrix}\iota&M_1-\iota\\M_2-\iota&M_0-M_1-M_2+\iota\end{pmatrix}.
\]
Cells are processed in increasing order of $|\pi_1|+|\pi_2|$. The permutation $\Psi_{\mathsf k}$ maps $x\in\{0,1\}^d$ to the $y$ with $N_{x,y}=1$.

More generally, call a set $\mathcal S$ of cells \emph{closed} if it contains, with each cell, the cells obtained by deleting the last bit of either prefix or of both. For a closed $\mathcal S$, a map $\Gamma$ that gives a $2\times2$ table to each cell of $\mathcal S$, and a map $\kappa$ that gives a tape to each cell outside $\mathcal S$, the permutation $\Psi[\kappa,\Gamma]$ is defined in the same way, using the table $\Gamma$ at the cells of $\mathcal S$ and $\Split$ with the tape $\kappa$ elsewhere. The table $\Gamma$ is \emph{consistent} if at each cell of $\mathcal S$ its entries are nonnegative integers and its row and column sums are the margins computed so far. With a punctured key $\mathsf k_{\mathcal S}$ at the addresses of $\mathcal S$ we take $\kappa=\PRF(\mathsf k_{\mathcal S},\cdot)$, which agrees with $\PRF(\mathsf k,\cdot)$ outside $\mathcal S$ by Lemma~\ref{lem:trees}(a).
\end{construction}

At a cell, the margin $M_0$ comes from the cell with both prefixes shortened (or is initial), $M_1$ from the cell with $\pi_2$ shortened, and $M_2$ from the cell with $\pi_1$ shortened. These cells come earlier, and they lie in $\mathcal S$ whenever the cell does and $\mathcal S$ is closed.

\begin{lemma}[Exact inversion for every key]\label{lem:hlm-perm-inverse}\leanref{lem:hlm-perm-inverse}
For every $\kappa$ and every consistent $\Gamma$, and in particular for every key, the counts are nonnegative integers with
\[
N_{\pi_1,\pi_2}=N_{\pi_10,\pi_2}+N_{\pi_11,\pi_2}=N_{\pi_1,\pi_20}+N_{\pi_1,\pi_21}
\]
whenever the strings are defined, and $\Psi[\kappa,\Gamma]$ is a permutation of $\{0,1\}^d$ whose counts are the $N_{\pi_1,\pi_2}$. There are deterministic procedures that compute $\Psi[\kappa,\Gamma](x)$, $\Psi[\kappa,\Gamma]^{-1}(y)$ and any single count, each from at most $(d+1)^2$ cells, splits or table entries. Assume~\ref{hlm-B8}. With a key, or with a punctured key at the addresses of a closed set of at most $4d^2$ cells and a consistent table on it, each procedure runs in at most $B_0^{32}T_g$ steps and is computed by a circuit of at most $B_0^{32}(s_g+\ell_g)$ gates.
\end{lemma}

\begin{proof}
\emph{Identities.} We use induction in the processing order. The initial counts satisfy the identities on the empty prefixes. At a cell, $\Split$ returns a point of the support and a consistent table has nonnegative integer entries, so the four children are nonnegative integers. The two rows of the table sum to $M_1=N_{\pi_10,\pi_2}$ and to $M_0-M_1$, which is $N_{\pi_11,\pi_2}$ by the induction hypothesis; the columns sum to $M_2$ and $M_0-M_2$ in the same way. This gives the identities for the children.

\emph{Permutation.} At full length $N_{x,\varnothing}=N_{\varnothing,y}=1$. Applying the identities repeatedly, $\sum_yN_{x,y}=N_{x,\varnothing}=1$ and $\sum_xN_{x,y}=1$. So the matrix $(N_{x,y})$ has entries in $\{0,1\}$ with one $1$ in each row and column: it is a permutation matrix. Summing it gives back every count.

\emph{Procedures.} For $\Psi(x)$ we find the output bits one at a time. Suppose an output prefix $\pi_2$ is found, together with $N_{\pi_1,\pi_2}$ for all $\pi_1\preceq x$. The count $N_{\varnothing,\pi_20}$ is initial. Going along $\pi_1\preceq x$, the cell $(\pi_1,\pi_2)$ has margins $N_{\pi_1,\pi_2}$, $N_{\pi_10,\pi_2}$ (equal to $N_{\pi_1,\pi_2}-N_{\pi_11,\pi_2}$ if the next bit of $x$ is $1$) and $N_{\pi_1,\pi_20}$, found at the previous step; its split or table gives $N_{\pi_1x',\pi_20}$, where $x'$ is the next bit of $x$. At the end $N_{x,\pi_20}\in\{0,1\}$ says whether the next output bit is $0$, and $N_{\pi_1,\pi_21}=N_{\pi_1,\pi_2}-N_{\pi_1,\pi_20}$. This takes $d$ cells per output bit. The inverse is symmetric, with the roles of the prefixes exchanged; it uses the same split, at the same address and in the same row and column order. A single count $N_{\pi_1,\pi_2}$ follows from the counts at the pairs of prefixes of $\pi_1$ and of $\pi_2$, at most $(d+1)^2$ cells. Each procedure uses the cells of the construction, so it computes the counts defined above.

\emph{Costs.} Note $(d+1)^2\le B_0$ and $2d\le20K$. A tape is a path of at most $2d$ calls of $g$ in Construction~\ref{con:ggm}; with a punctured key the path starts at a stored seed, found by comparing addresses (Lemma~\ref{lem:trees}(a)). A split takes at most $B_0^{30}$ steps or gates (Lemma~\ref{lem:hlm-split}), and the counts are integers of at most $d+1$ bits. The frontier has at most $4d^2\cdot2d=8d^3$ seeds, by the bound on $F(S)$ following Construction~\ref{con:ggm}. A scan compares at most $2d$ address bits and selects $\ell_g$ seed bits per entry. Scanning the frontier and the table of at most $4d^2$ cells costs at most $256(d+1)^3\ell_g$ steps or gates, since $\ell_g\ge q_s\ge 2d+1$. Including the lookups, one cell takes at most $20K(T_g+\ell_g)+2B_0^{30}+256(d+1)^3\ell_g$ steps, with the same bound in gates after replacing $T_g$ by $s_g$. Since $d\le10K$ and $B_0=2^{20}(K+1)^2$, we have $40K+256(d+1)^3\le B_0^2$. With $T_g\ge\ell_g$, the bound for $B_0$ cells is at most $3B_0^{31}T_g\le B_0^{32}T_g$, and the gate bound follows with $s_g+\ell_g$ in place of $T_g$.
\end{proof}

\begin{lemma}[The ideal experiment]\label{lem:hlm-perm-law}\leanref{lem:hlm-perm-law}
In the \emph{ideal experiment} every split is an independent exact draw from $\Hyg(M_0,M_1,M_2)$ given its margins. Its permutation is uniform among the permutations of $\{0,1\}^d$. Let $\mathcal S$ be closed. In the \emph{local exact experiment}, the tables at the cells of $\mathcal S$ are drawn in the processing order by independent exact draws given their margins. Their joint law is the law of the tables $(N_{\pi_1i,\pi_2j})_{i,j}$ at the cells of $\mathcal S$ of a uniform permutation.
\end{lemma}

\begin{proof}
A permutation $\psi$ fixes all its counts, and the experiment outputs $\psi$ exactly when every draw gives the children of $\psi$. Given its margins, a draw gives the children with probability
\[
\frac{M_1!\,(M_0-M_1)!\,M_2!\,(M_0-M_2)!}{M_0!\,\prod_{i,j}N_{\pi_1i,\pi_2j}!}
=\frac{N_{\pi_10,\pi_2}!\,N_{\pi_11,\pi_2}!\,N_{\pi_1,\pi_20}!\,N_{\pi_1,\pi_21}!}{N_{\pi_1,\pi_2}!\,\prod_{i,j}N_{\pi_1i,\pi_2j}!}.
\]
Multiply over all cells and count the exponent of $N_{\alpha,\beta}!$ for a pair of prefixes. It is $-1$ if $(\alpha,\beta)$ is a cell, $-1$ if $\alpha,\beta$ are both nonempty (as a child), $+1$ if $\alpha$ is nonempty and $|\beta|<d$ (as a row margin), and $+1$ if $\beta$ is nonempty and $|\alpha|<d$ (as a column margin). This sum is $0$ if $\alpha,\beta$ are nonempty and shorter than $d$, and $0$ if exactly one is empty and the other is shorter than $d$. If one of them has length $d$ the count is $0$ or $1$ and its factorial is $1$. For $\alpha=\beta=\varnothing$ the exponent is $-1$ and $N_{\varnothing,\varnothing}=2^d$. So every permutation has probability $1/(2^d)!$, and since every outcome is a permutation (Lemma~\ref{lem:hlm-perm-inverse}), the law is uniform.

For the second claim, the cells of $\mathcal S$ have their margins in $\mathcal S$ or initial. The ideal experiment may process them first, in the processing order, and the rest afterwards: the joint law of independent conditional draws is the same for every order compatible with the margins. The tables on $\mathcal S$ then have the law of the local experiment, and also the law of the counts of a uniform permutation.
\end{proof}

The next lemma is the bookkeeping behind an exchange of two images.

\begin{lemma}[Patching an exchange]\label{lem:hlm-patch}\leanref{lem:hlm-patch}
Let $x_0\ne x_1$ and $y_0\ne y_1$ be strings of length $d$. Let $\mathcal S$ be the set of cells $(\pi_1,\pi_2)$ with $\pi_1$ a proper prefix of $x_0$ or $x_1$ and $\pi_2$ a proper prefix of $y_0$ or $y_1$; it is closed and has at most $4d^2$ cells. Put
\[
\Delta(\pi_1,\pi_2)=\big(\one[\pi_1\preceq x_0]-\one[\pi_1\preceq x_1]\big)\big(\one[\pi_2\preceq y_1]-\one[\pi_2\preceq y_0]\big).
\]
\begin{enumerate}[label=(\roman*)]
\item If $\psi$ is a permutation with $\psi(x_0)=y_0$ and $\psi(x_1)=y_1$, and $\psi'=\psi\circ(x_0\,x_1)=(y_0\,y_1)\circ\psi$ is $\psi$ with these two images exchanged, then $N_{\pi_1,\pi_2}(\psi')=N_{\pi_1,\pi_2}(\psi)+\Delta(\pi_1,\pi_2)$ for all prefixes.
\item $\Delta$ vanishes at the margins and at the four children of every cell outside $\mathcal S$.
\item For every $\kappa$ and every consistent $\Gamma$ on $\mathcal S$ with $\psi=\Psi[\kappa,\Gamma]$ mapping $x_0,x_1$ to $y_0,y_1$, the table $\Gamma+\Delta$ is consistent and $\Psi[\kappa,\Gamma+\Delta]=\psi'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The exchange removes the pairs $(x_0,y_0)$, $(x_1,y_1)$ from the graph of $\psi$ and adds $(x_0,y_1)$, $(x_1,y_0)$. Adding the four indicators of these pairs at $(\pi_1,\pi_2)$, with signs, gives the product $\Delta$.

(ii) Let the cell $(\pi_1,\pi_2)$ lie outside $\mathcal S$; say $\pi_1$ is a proper prefix of neither $x_0$ nor $x_1$ (the other case is symmetric). As $|\pi_1|<d$, neither $\pi_1$ nor $\pi_10$ nor $\pi_11$ is a prefix of $x_0$ or $x_1$. So the first factor of $\Delta$ vanishes at all margins and children of the cell.

(iii) By Lemma~\ref{lem:hlm-perm-inverse}, $\Gamma$ consists of the tables of $\psi$. We show by induction in the processing order that the construction with $(\kappa,\Gamma+\Delta)$ produces the counts of $\psi'$. At a cell of $\mathcal S$ the margins are counts of $\psi'$ by induction, and the table $\Gamma+\Delta$ consists of the children of $\psi'$ by (i); it is consistent because $\psi'$ is a permutation. At a cell outside $\mathcal S$ the margins are counts of $\psi'$, which equal those of $\psi$ by (ii). The tape $\kappa$ is the same, so $\Split$ returns the same value as in the construction of $\psi$, and the children are those of $\psi$, which equal those of $\psi'$ by (ii). The counts determine the permutation, so $\Psi[\kappa,\Gamma+\Delta]=\psi'$.
\end{proof}

\begin{lemma}[Transport in the local experiment]\label{lem:hlm-local}\leanref{lem:hlm-local}
In the setting of Lemma~\ref{lem:hlm-patch}, let $\Gamma$ be drawn by the local exact experiment on $\mathcal S$. Let $E$ be the event that $\Gamma$ gives $N_{x_0,y_0}=N_{x_1,y_1}=1$, and $E'$ the event that it gives $N_{x_0,y_1}=N_{x_1,y_0}=1$. Then $\mathbb E[\phi(\Gamma)\one_{E'}(\Gamma)]=\mathbb E[\phi(\Gamma+\Delta)\one_E(\Gamma)]$ for every real function $\phi$ of tables.
\end{lemma}

\begin{proof}
The counts $N_{x_i,y_j}$ are children of the cell of $\mathcal S$ formed by the two parents, so $E$ and $E'$ are events on $\Gamma$. By Lemma~\ref{lem:hlm-perm-law}, $\Gamma$ has the law of the tables $T(\psi)$ on $\mathcal S$ of a uniform permutation $\psi$. The permutation $\psi'=\psi\circ(x_0\,x_1)$ is also uniform; $\psi$ lies in $E$ exactly when $\psi'$ lies in $E'$; and on $E$, $T(\psi')=T(\psi)+\Delta$ by Lemma~\ref{lem:hlm-patch}(i). Hence $\mathbb E[\phi(T(\psi))\one_{E'}(\psi)]=\mathbb E[\phi(T(\psi'))\one_{E'}(\psi')]=\mathbb E[\phi(T(\psi)+\Delta)\one_E(\psi)]$.
\end{proof}

We now compare a circuit that uses $\Psi_{\mathsf k}$ with the same circuit using $\Psi_{\mathsf k}$ composed with a fixed transposition. For a circuit $\mathcal C[\cdot]$ with calls to a permutation of $\{0,1\}^d$ and to its inverse, and a description of a permutation (a key, or a punctured key with a consistent table), $\mathcal C[\cdot]$ with that description means $\mathcal C$ with the procedures of Lemma~\ref{lem:hlm-perm-inverse} wired in. For a transposition $\sigma$, $\mathcal C[\Psi\circ\sigma]$ answers forward calls by $\Psi(\sigma(x))$ and inverse calls by $\sigma(\Psi^{-1}(y))$, and similarly for $\sigma\circ\Psi$.

\begin{lemma}[One transposition]\label{lem:hlm-perm}\leanref{lem:hlm-perm}
Assume~\ref{hlm-B7} and~\ref{hlm-B8}, and let $1\le d\le10K$. Let $\sigma$ be a transposition of $\{0,1\}^d$. Let $\mathcal C[\cdot]$ be a deterministic circuit with calls to a permutation of $\{0,1\}^d$ and to its inverse, such that $\mathcal C[\cdot]$ with every key, and with every punctured key at the addresses of a closed set of at most $4d^2$ cells together with a consistent table on it, fits the padding $v$, also with the permutation composed with $\sigma$ on either side. For a uniform key $\mathsf k$, every test of size at most $S_T$ has gap at most
\[
\varepsilon_{\rm perm}=2^{2d}\big[3\varepsilon_O+4(2d)(4d^2)\xi+2(4d^2)\varepsilon_s\big]\le2^{-100K^2}
\]
between $\Ov_v(\mathcal C[\Psi_{\mathsf k}])$ and $\Ov_v(\mathcal C[\Psi_{\mathsf k}\circ\sigma])$, and the same between $\Ov_v(\mathcal C[\Psi_{\mathsf k}])$ and $\Ov_v(\mathcal C[\sigma\circ\Psi_{\mathsf k}])$.
\end{lemma}

\begin{proof}
Take $\sigma=(x_0\,x_1)$ on the input side. For an ordered pair $\vec y=(y_0,y_1)$ of distinct strings let $E_{\vec y}=\{\Psi_{\mathsf k}(x_0)=y_0,\Psi_{\mathsf k}(x_1)=y_1\}$ and $E'_{\vec y}=\{\Psi_{\mathsf k}(x_0)=y_1,\Psi_{\mathsf k}(x_1)=y_0\}$. Each family partitions the key space, so
\[
\Acc_T(\Ov_v(\mathcal C[\Psi_{\mathsf k}]))=\sum_{\vec y}p_0(\vec y),\qquad \Acc_T(\Ov_v(\mathcal C[\Psi_{\mathsf k}\circ\sigma]))=\sum_{\vec y}p_1(\vec y),
\]
with $p_0(\vec y)=\mathbb E[T(\Ov_v(\mathcal C[\Psi_{\mathsf k}]))\one_{E_{\vec y}}]$ and $p_1(\vec y)=\mathbb E[T(\Ov_v(\mathcal C[\Psi_{\mathsf k}\circ\sigma]))\one_{E'_{\vec y}}]$. There are fewer than $2^{2d}$ pairs, so it suffices to show $|p_0(\vec y)-p_1(\vec y)|\le3\varepsilon_O+4s_*(2d)\xi+2s_*\varepsilon_s$ with $\mathcal S$ as in Lemma~\ref{lem:hlm-patch} and $s_*=|\mathcal S|\le4d^2$. Fix $\vec y$.

\emph{Step 1.} Let $\Gamma_{\mathsf k}$ be the tables of $\Psi_{\mathsf k}$ on $\mathcal S$ and $\kappa=\PRF(\mathsf k_{\mathcal S},\cdot)$. By Lemma~\ref{lem:hlm-perm-inverse}, $\Psi[\kappa,\Gamma_{\mathsf k}]=\Psi_{\mathsf k}$, so for each fixed key the two circuits compute the same function and (Obf-eq) applies with the indicator fixed. Replacing $\mathcal C[\Psi_{\mathsf k}]$ by $\mathcal C[\Psi[\kappa,\Gamma_{\mathsf k}]]$ in $p_0$ costs at most $\varepsilon_O$.

\emph{Step 2.} The term is now $\mathbb E[\phi(\mathsf k_{\mathcal S},\vec\omega)]$, where $\vec\omega$ lists the values $\PRF(\mathsf k,\cdot)$ at the addresses of $\mathcal S$, and $\phi(\mathsf k_{\mathcal S},\vec\omega)=\one_E(\Gamma)\,\mathbb E_{\rm coins}T(\Ov_v(\mathcal C[\Psi[\kappa,\Gamma]]))$ with $\Gamma$ obtained by running $\Split$ at the cells of $\mathcal S$ with the tapes $\vec\omega$. With the coins fixed as advice, $\phi$ is computed by a circuit of size at most $S_T+2Q(v)^3+B_0^{31}$, by (Obf-sim), Lemma~\ref{lem:hlm-split}, since there are at most $4d^2\le B_0$ splits, and at most $v^2\le Q(v)^3$ gates that write the wiring of $\mathcal C[\Psi[\kappa,\Gamma]]$ from $(\mathsf k_{\mathcal S},\Gamma)$. Lemma~\ref{lem:trees}(c), with $s_*$ points, input length $2d$ and $b=0$, and condition~\ref{hlm-B8} (note $S_T+2Q(v)^3+B_0^{31}+s_*(2d+1)s_g\le t_g$), let us replace $\vec\omega$ by independent uniform tapes at cost at most $2s_*(2d)\xi$.

\emph{Step 3.} The tables are now computed by $\Split$ from independent uniform tapes, independently of $\mathsf k_{\mathcal S}$. Coupling the draws cell by cell with exact draws (Lemma~\ref{lem:hlm-split}) changes the law of $\Gamma$ by at most $s_*\varepsilon_s$. We obtain $\mathbb E_\kappa\mathbb E_\Gamma[\one_E(\Gamma)\phi_0(\kappa,\Gamma)]$ with $\Gamma$ from the local exact experiment and $\phi_0(\kappa,\Gamma)=\mathbb E_{\rm coins}T(\Ov_v(\mathcal C[\Psi[\kappa,\Gamma]]))$.

\emph{Step 4.} Steps 1 to 3 applied to $p_1$ give $\mathbb E_\kappa\mathbb E_\Gamma[\one_{E'}(\Gamma)\phi_1(\kappa,\Gamma)]$ with $\phi_1(\kappa,\Gamma)=\mathbb E_{\rm coins}T(\Ov_v(\mathcal C[\Psi[\kappa,\Gamma]\circ\sigma]))$, at the same cost. By Lemma~\ref{lem:hlm-local} this equals $\mathbb E_\kappa\mathbb E_\Gamma[\one_E(\Gamma)\phi_1(\kappa,\Gamma+\Delta)]$. On $E$, Lemma~\ref{lem:hlm-patch}(iii) gives $\Psi[\kappa,\Gamma+\Delta]\circ\sigma=\Psi[\kappa,\Gamma]$, forward and inverse. So the two circuits compute the same function and $|\phi_1(\kappa,\Gamma+\Delta)-\phi_0(\kappa,\Gamma)|\le\varepsilon_O$.

Adding the costs gives the bound for the input side. On the output side, $\sigma=(y_0\,y_1)$; sum over ordered pairs $\vec x=(x_0,x_1)$ with the same events, and use $\Psi[\kappa,\Gamma+\Delta]=\sigma\circ\Psi[\kappa,\Gamma]$ on $E$. For the numerical bound, $d\le10K$, $\varepsilon_O\le2^{1-B_0^4}$ by~\ref{hlm-B7}, $\xi\le2^{-200K^2}$ by~\ref{hlm-B8} and $\varepsilon_s=2^{-1000K^2}$ give $\varepsilon_{\rm perm}\le2^{20K+20+3\log K-200K^2}\le2^{-100K^2}$.
\end{proof}

\subsection{Maps with a given histogram}\label{app:hlm-hist}

This subsection shows that an obfuscated clear map reveals at most its histogram. Two maps with the same class sizes are joined by a path of single exchanges, each covered by Lemma~\ref{lem:hlm-perm}. An extra row of blank inputs gives room to move the inputs of one class at a time.

\begin{definition}[Two-row maps, clear maps and histograms]\label{def:hlm-permuted}\leanref{def:hlm-permuted}
A \emph{two-row map} is a function $F\colon\{0,1\}^{K+1}\to\{0,1\}^{K+3}\cup\{\bot\}$ with exactly $2^K$ inputs not mapped to $\bot$, its \emph{nonblank} inputs. The first input bit is the \emph{row} and the other $K$ bits are a \emph{position}. For a \emph{row map} $f\colon\{0,1\}^K\to\{0,1\}^{K+3}$, the two-row map $F_f$ has $F_f(0,x)=f(x)$ and $F_f(1,x)=\bot$. Given keys $\mathsf k_{\rm in}$ and $\mathsf k_{\rm out}$ of keyed permutations $\Psi_{\rm in}$ of $\{0,1\}^{K+1}$ and $\Psi_{\rm out}$ of $\{0,1\}^{K+3}$ (Construction~\ref{con:hlm-perm} with $d=K+1$ and $d=K+3$), the \emph{clear map} of $F$ is the circuit
\[
\Cl_F(x)=\begin{cases}(0,0^{K+3})&\text{if }F(\Psi_{\rm in}(x))=\bot,\\(1,\Psi_{\rm out}(F(\Psi_{\rm in}(x))))&\text{otherwise.}\end{cases}
\]
A \emph{class} of $F$ is the set of nonblank inputs with a given value, its \emph{label}; its \emph{size} is its number of elements. The \emph{histogram} $\hist(F)$ gives, for each $j\ge1$, the number of classes of size $j$; we write $\hist(f)=\hist(F_f)$. A \emph{run list} is a sequence of runs $(\ell_i,n_i,\pi_i,o_i)$: a class size, a number of classes, a three-bit prefix and a serial offset, with $\sum_i\ell_in_i=2^K$, and with the serial ranges $[o_i,o_i+n_i)$ inside $[0,2^K)$ and disjoint for runs with the same prefix. Its row map lays out the runs in order on consecutive positions. The $k'$-th class of run $i$ is an interval of $\ell_i$ positions with the label $\pi_i\Vert(o_i+k')$, the serial written on $K$ bits. The \emph{canonical map} $\can(h)$ of a histogram $h$ is the row map of the run list with one run per class size, in increasing order of size, prefix $011$ and serials consecutive across the runs, from $0$. The prefixes $000$ and $001$ are reserved for the honest map, $010$ for the comparison map, $011$ for canonical maps, and $100$ and $101$ for the maps of Section~\ref{app:hlm-lpn}.
\end{definition}

For a transposition $\sigma$ of $\{0,1\}^{K+1}$ and a transposition $\tau$ of $\{0,1\}^{K+3}$ (acting on labels and fixing $\bot$), the clear maps satisfy
\begin{equation}\label{eq:hlm-transpose}
\Cl_{F\circ\sigma}[\Psi_{\rm in},\Psi_{\rm out}]=\Cl_F[\sigma\circ\Psi_{\rm in},\Psi_{\rm out}],\qquad
\Cl_{\tau\circ F}[\Psi_{\rm in},\Psi_{\rm out}]=\Cl_F[\Psi_{\rm in},\Psi_{\rm out}\circ\tau]
\end{equation}
as functions, where the brackets show the permutations used.

\paragraph{The transfer path.} Let $f$ be a row map and $g$ the row map of a run list, with $\hist(f)=\hist(g)$ and with no label used by both. List the labels of $f$ as $y^{(1)}<\dots<y^{(N)}$ in lexicographic order. Take the intervals of $g$ in order of position, and give $y^{(i)}$ the first interval of $g$ of the same size not given to an earlier label; call it $I^{(i)}$ and its label $z^{(i)}$. Since the histograms agree, this pairs the classes of $f$ with those of $g$. For $1\le i\le N$ and $0\le c\le|I^{(i)}|$, the two-row map $F_{i,c}$ is as follows. On row $0$ it returns $f(x)$ if $f(x)>y^{(i)}$, or if $f(x)=y^{(i)}$ and $x$ is not among the first $c$ positions with value $y^{(i)}$; otherwise $\bot$. On row $1$ it returns $z^{(i')}$ on $I^{(i')}$ for every $i'<i$, and $y^{(i)}$ on the first $c$ positions of $I^{(i)}$; otherwise $\bot$. Put $F_{N+1,0}$ for the map with row $0$ blank and $g$ on row $1$. For $0\le c\le2^K$, the map $F^{\rm sw}_c$ returns $g(x)$ at $(0,x)$ for $x<c$ and at $(1,x)$ for $x\ge c$, and $\bot$ elsewhere. Then $F_{1,0}=F_f$, $F^{\rm sw}_0=F_{N+1,0}$ and $F^{\rm sw}_{2^K}=F_g$ as functions. The description of $F_{i,c}$ consists of $f$, the run list of $g$, the label $y^{(i)}$, two cutoffs, and for each class size the number of intervals of that size already given.

\begin{lemma}[Equal histograms]\label{lem:hlm-sort}\leanref{lem:hlm-sort}
Assume~\ref{hlm-B7} and~\ref{hlm-B8}. Let $f$ and $g$ be as in the transfer path, and let $\mathcal H$ be a host such that $\mathcal H[\Cl_F]$ fits the padding $v$ whenever $F$ is one of $F_f$, $F_g$, $F_{i,c}$, $F^{\rm sw}_c$, or one of these with a permutation composed with a transposition as in~\eqref{eq:hlm-transpose}, with each permutation given by a key or by a punctured key and table as in Lemma~\ref{lem:hlm-perm}. With fresh keys and coins in each experiment, every test of size at most $S_T$ has gap at most $2^{K+3}(\varepsilon_{\rm perm}+\varepsilon_O)\le2^{-80K^2}$ between $\Ov_v(\mathcal H[\Cl_{F_f}])$ and $\Ov_v(\mathcal H[\Cl_{F_g}])$.
\end{lemma}

\begin{proof}
We walk along $F_f=F_{1,0},F_{1,1},\dots,F_{N+1,0}=F^{\rm sw}_0,\dots,F^{\rm sw}_{2^K}=F_g$, with one comparison of each of two kinds per step.

\emph{Moving one input.} Let $x$ be the $(c+1)$-th position with $f(x)=y^{(i)}$ and $x'$ the $(c+1)$-th position of $I^{(i)}$. Then $F_{i,c+1}=F_{i,c}\circ\sigma$ with $\sigma=((0,x)\;(1,x'))$, since $F_{i,c}(0,x)=y^{(i)}$ and $F_{i,c}(1,x')=\bot$. By~\eqref{eq:hlm-transpose}, $\mathcal H[\Cl_{F_{i,c}\circ\sigma}]$ computes the same function as $\mathcal H[\Cl_{F_{i,c}}]$ with $\sigma\circ\Psi_{\rm in}$ in place of $\Psi_{\rm in}$. Lemma~\ref{lem:hlm-perm}, with $\mathcal C[\cdot]=\mathcal H[\Cl_{F_{i,c}}[\cdot,\Psi_{\rm out}]]$ for each fixed $\mathsf k_{\rm out}$, bounds the gap for this change by $\varepsilon_{\rm perm}$; averaging over the independent $\mathsf k_{\rm out}$ keeps the bound. Then (Obf-eq) replaces the circuit by $\mathcal H[\Cl_{F_{i,c+1}}]$ at cost $\varepsilon_O$.

\emph{Renaming a label.} When $c=|I^{(i)}|$, the value $y^{(i)}$ occurs only on $I^{(i)}$, and $z^{(i)}$ occurs nowhere, since the labels of $g$ are not labels of $f$ and $z^{(i)}$ was given to no earlier interval. So $F_{i+1,0}=\tau\circ F_{i,c}$ with $\tau=(y^{(i)}\;z^{(i)})$. As before, Lemma~\ref{lem:hlm-perm} for $\Psi_{\rm out}\circ\tau$ and (Obf-eq) cost $\varepsilon_{\rm perm}+\varepsilon_O$.

\emph{Swapping rows.} $F^{\rm sw}_{c+1}=F^{\rm sw}_c\circ((0,c)\;(1,c))$, with the same cost.

Every position moves once, every label is renamed once, and every position is swapped once, so there are at most $3\cdot2^K$ steps. Two more uses of (Obf-eq) replace $F_{1,0}$ and $F^{\rm sw}_{2^K}$ by the circuits $\Cl_{F_f}$ and $\Cl_{F_g}$, which compute the same functions. The choices of positions, labels and cutoffs depend only on $f$ and $g$, so every circuit above is fixed before the keys. The total is at most $2^{K+2}(\varepsilon_{\rm perm}+\varepsilon_O)$, and $2^{K+3}(2^{-100K^2}+2^{1-B_0^4})\le2^{-80K^2}$.
\end{proof}

We say that the host $\mathcal H$ \emph{fits} a random row map $f$ if $\mathcal H[\Cl_{F_f}]$ fits $v$ for all values of $f$ and, for every value of $f$ whose histogram has at most $4KJ$ distinct class sizes, the size hypothesis of Lemma~\ref{lem:hlm-sort} holds for $f$ and $g=\can(\hist(f))$. Lemma~\ref{lem:hlm-sizes}, proved below using the run and block layouts, gives this for the maps it lists when $\mathcal H$ is admissible at $(v,R^{40})$. We use the lemma through mean acceptances on canonical maps. For a fixed host $\mathcal H$ and test $T$, and a histogram $h$ with $\can(h)$ in the range of the size bounds, put
\begin{equation}\label{eq:hlm-F}
\mathcal F(h)=\Acc_T\big(\Ov_v(\mathcal H[\Cl_{F_{\can(h)}}])\big),
\end{equation}
with fresh keys and coins.

\begin{corollary}[Sorting]\label{cor:hlm-canon}\leanref{cor:hlm-canon}
Under the assumptions of Lemma~\ref{lem:hlm-sort}, let $f$ be a random row map, independent of the keys and coins, and $G$ an event determined by the randomness of $f$. Suppose that on $G$ the map $f$ uses no label with prefix $011$ and its histogram has at most $4KJ$ distinct class sizes, and that $\mathcal H$ fits $f$. Then
\[
\big|\Acc_T(\Ov_v(\mathcal H[\Cl_{F_f}]))-\mathbb E[\one_G\,\mathcal F(\hist(f))]\big|\le\Pr[\neg G]+2^{-80K^2}.
\]
\end{corollary}

\begin{proof}
Condition on the randomness of $f$. On $G$, Lemma~\ref{lem:hlm-sort} bounds the difference by $2^{-80K^2}$. Off $G$, the conditional acceptance lies in $[0,1]$, so its contribution is at most $\Pr[\neg G]$.
\end{proof}

\subsection{Sampling circuits and the decision statement}\label{app:hlm-lpn}

The comparisons of histograms go through circuits that label their inputs with sums of columns of an LPN matrix. Lemma~\ref{lem:hlm-atom} describes the law of one such label given the matrix: it is nearly uniform, and under the biased law each pair of labels that differ in the last bit has its probabilities tilted by $\pm\beta$, with $\beta$ close to $\theta$. Lemma~\ref{lem:hlm-blocks} lets a short circuit draw many labels with enough independence to compute the expected class counts, and Lemma~\ref{lem:hlm-occupancy} expands these expectations. Lemma~\ref{lem:hlm-unsorted} turns the LPN statement into a comparison of obfuscated circuits.

\begin{definition}[Matrices, selectors and atoms]\label{def:hlm-atoms}\leanref{def:hlm-atoms}
A matrix of \emph{mode $1$} (biased) is $\mathbf P=\binom{\mathbf A^\top}{(\mathbf A\mathbf s+\mathbf e)^\top}\in\F^{L\times m}$, and a matrix of \emph{mode $0$} (uniform) is $\mathbf P=\binom{\mathbf A^\top}{\mathbf u^\top}$, with $\mathbf A,\mathbf s,\mathbf e,\mathbf u$ as in (DC). The $m$ columns form $t$ blocks of $2^{b_0}$ columns. A \emph{selector tape} $\varrho\in\{0,1\}^{d_0}$ names one column in each block, with $b_0$ bits per block, and $R(\varrho)\in\F^m$ is the indicator vector of the named columns. For $y=(x,y_L)\in\F^n\times\F$ let $q_y(\mathbf P)$ be the probability that $\mathbf PR(\varrho)=y$ for a uniform $\varrho$; we call the $y$ \emph{atoms}. The matrix $\mathbf P$ is \emph{good of mode $0$} if $|2^Lq_y(\mathbf P)-1|\le2^{-20L}$ for every $y$. It is \emph{good of mode $1$ with bias $\beta$} if $|\beta/\theta-1|\le n^{-30}$ and there is a function $\chi\colon\F^n\to\{\pm1\}$ with $|2^Lq_{(x,y_L)}(\mathbf P)-(1+(-1)^{y_L}\chi(x)\beta)|\le2^{-20L}$ for every atom.
\end{definition}

On a good matrix of either mode, $|\beta|\le2\theta$ and every $q_y\le(1+3\theta)2^{-L}\le2\cdot2^{-L}$, as $2^{-20L}\le\theta\le1/16$ by~\ref{hlm-B1}--\ref{hlm-B3}. Under mode $1$ the multiset of the ideal values $1\pm\beta$ has $2^n$ copies of each sign.

\begin{lemma}[The atom law]\label{lem:hlm-atom}\leanref{lem:hlm-atom}
Assume~\ref{hlm-B1}. A matrix of mode $\mu\in\{0,1\}$ is good of mode $\mu$ except with probability at most $2^{-50L}$. In mode $1$ one can take $\chi(x)=(-1)^{\langle\mathbf s,x\rangle}$ and $\beta$ the product, over the $t$ blocks, of the mean of $(-1)^{e_i}$ over the columns $i$ of the block.
\end{lemma}

\begin{proof}
Distinct selector tapes give distinct nonzero vectors $R$, and any two distinct nonzero vectors are linearly independent over $\F$. So for a uniform $\mathbf A$ the vectors $\mathbf A^\top R$ and $\mathbf A^\top R'$ are independent and uniform.

\emph{Mode $0$.} The atoms $\mathbf PR$, over the $2^{d_0}$ tapes, are pairwise independent and uniform on $\F^L$. So $q_y$ has mean $2^{-L}$ and variance at most $2^{-d_0-L}$. By Chebyshev's inequality, $|q_y-2^{-L}|>2^{-21L}$ has probability at most $2^{42L-d_0}$, and a union bound over the $2^L$ atoms gives at most $2^{43L-d_0}\le2^{-57L}$, as $d_0\ge100L$.

\emph{Mode $1$.} Fix $\mathbf s$ and $\mathbf e$. The atom $\mathbf PR$ equals $(x,y_L)$ exactly when $\mathbf A^\top R=x$ and $\langle\mathbf e,R\rangle=y_L+\langle\mathbf s,x\rangle$. The second condition depends only on $R$. Since $\langle\mathbf e,R\rangle$ is a sum of one entry of $\mathbf e$ per block, chosen independently and uniformly, the fraction of tapes with $(-1)^{\langle\mathbf e,R\rangle}=\pm1$ is $(1\pm\beta)/2$. So $q_{(x,y_L)}$ has mean $2^{-L}(1+(-1)^{y_L}\chi(x)\beta)$ and, by pairwise independence of the $\mathbf A^\top R$, variance at most $2^{-d_0-n}$. Chebyshev's inequality and the union bound again cost at most $2^{-57L}$.

\emph{The bias.} By Hoeffding's inequality~\cite{Hoe63}, the mean of $M$ independent signs deviates from its expectation by more than $\tau$ with probability at most $2\exp(-M\tau^2/2)$. Each block mean has expectation $1-2p\ge1/2$, and with $M=2^{b_0}\ge n^{90}$ and $\tau=n^{-40}$ the deviation has probability at most $2\exp(-n^{10}/2)$. Over the $t\le n$ blocks this is at most $2^{-60L}$, as $n\ge2^8$. Otherwise every block mean is within a factor $1\pm2n^{-40}$ of $1-2p$, and $\beta/\theta=\prod(\text{block mean})/(1-2p)$ lies between $(1-2n^{-40})^t\ge1-2n^{-39}$ and $(1+2n^{-40})^t\le1+4n^{-39}$. So $|\beta/\theta-1|\le n^{-30}$. The failure probabilities add up to at most $2^{-57L}+2^{-60L}\le2^{-50L}$.
\end{proof}

\begin{construction}[Sampling blocks]\label{con:hlm-blocks}\leanref{con:hlm-blocks}
Let $f_0$ be the least power of two with $f_0\ge d_0$. Build a field $\mathbb K$ with $2^{f_0}$ elements as a tower: start from $\F$; given a field $\mathbb K_i$ of degree $2^i$ over $\F$, the $\F$-linear map $x\mapsto x^2+x$ on $\mathbb K_i$ has kernel $\{0,1\}$, so its image has index $2$; let $c_i$ be the first element outside the image in a fixed order. The polynomial $X^2+X+c_i$ has no root in $\mathbb K_i$, hence is irreducible, and $\mathbb K_{i+1}=\mathbb K_i[X]/(X^2+X+c_i)$ with basis $\{1,X\}$ over $\mathbb K_i$. Elements of $\mathbb K$ are written as $f_0$-bit strings in the tower basis, and $\epsilon_i$ is the element whose string is the binary representation of $i$. A \emph{block} of $d\le2^L$ units, with \emph{coefficients} $\vec a=(a_0,\dots,a_{k-1})\in\mathbb K^k$, matrix $\mathbf P$ and \emph{name} $\nu\in\{0,1\}^{K-L}$, gives every position of unit $i$ ($0\le i<d$) the label $101\Vert\nu\Vert\mathbf PR(\varrho_i)$, where $\varrho_i$ is the first $d_0$ bits of $\sum_{\kappa'<k}a_{\kappa'}\epsilon_i^{\kappa'}$. Several blocks are either \emph{replicated}, with the same coefficients and distinct names, or \emph{pairwise independent}: the block with index $\beta'$ gets $\vec a=\mathbf M(\beta'\Vert1)$ for a uniform binary matrix $\mathbf M$ with $kf_0$ rows, $\beta'$ written in binary on a fixed number of bits.
\end{construction}

For a block with fixed matrix $\mathbf P$, write $\occ_y$ for the number of units with atom $y$, and $N_j$ for the number of atoms that occur exactly $j$ times, so that the block has $N_j$ classes of $j$ units.

\begin{lemma}[Blocks]\label{lem:hlm-blocks}\leanref{lem:hlm-blocks}\label{lem:hlm-hist}\label{lem:hlm-moments}
\begin{enumerate}[label=(\roman*)]
\item For uniform coefficients, the selector tapes $\varrho_0,\dots,\varrho_{d-1}$ of a block are uniform and $k$-wise independent.
\item For pairwise independent blocks, the coefficient vectors of two distinct blocks are independent and uniform; replicated blocks have the same tapes.
\item Addition in $\mathbb K$ is bitwise, and a multiplication takes at most $5^{\log f_0}\le f_0^3$ multiplications in $\F$ and $O(f_0^3)$ additions, with the constants $c_i$ wired in.
\end{enumerate}
For a block with uniform coefficients and fixed $\mathbf P$, and $q_y=q_y(\mathbf P)$:
\begin{enumerate}[label=(\roman*),resume]
\item $\mathbb E\binom{\occ_y}{l}=\binom dlq_y^l$ for every atom $y$ and $0\le l\le k$;
\item for $1\le j<k\le d$, $\big|\mathbb EN_j-\sum_y\binom djq_y^j(1-q_y)^{d-j}\big|\le2\binom kj\binom dk\sum_yq_y^k$;
\item for $J'<k$, some atom occurs more than $J'$ times with probability at most $\binom d{J'+1}\sum_yq_y^{J'+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $i_1,\dots,i_{k'}$ be distinct, $k'\le k$, and fix $a_{\kappa'}$ for $\kappa'\ge k'$. The map $(a_0,\dots,a_{k'-1})\mapsto(\sum_{\kappa'}a_{\kappa'}\epsilon_{i_\nu}^{\kappa'})_{\nu\le k'}$ is affine, and its linear part is invertible because a nonzero polynomial of degree below $k'$ over a field has fewer than $k'$ roots. So the $k'$ values are uniform on $\mathbb K^{k'}$, and so are their truncations to $d_0$ bits. This needs $d\le2^{f_0}$, which holds as $d\le2^L\le2^{d_0}$.
(ii) For $\beta'\ne\beta''$ the vectors $\beta'\Vert1$ and $\beta''\Vert1$ are linearly independent, so $(\mathbf M(\beta'\Vert1),\mathbf M(\beta''\Vert1))$ is uniform.
(iii) In $\mathbb K_{i+1}$, $(u_0+u_1X)(v_0+v_1X)=u_0v_0+c_iu_1v_1+(u_0v_1+u_1v_0+u_1v_1)X$, using $X^2=X+c_i$: four products and one product by $c_i$ in $\mathbb K_i$, and a few additions. Induction on $i$ gives the bound.
(iv) $\binom{\occ_y}l$ counts the sets of $l$ units with atom $y$, and each such set has probability $q_y^l$ by (i).
(v) For an integer $c\ge0$, $\one[c=j]=\sum_{l=j}^c(-1)^{l-j}\binom lj\binom cl$, by taking out $\binom cj$ and expanding $(1-1)^{c-j}$. Truncate the sum before $l=k$. The error is $0$ if $c<k$. If $c\ge k$ it is, by $\binom lj\binom cl=\binom cj\binom{c-j}{l-j}$ and the identity $\sum_{i'=0}^{r'}(-1)^{i'}\binom{N'}{i'}=(-1)^{r'}\binom{N'-1}{r'}$, equal in absolute value to $\binom cj\binom{c-j-1}{k-j-1}\le\binom cj\binom{c-j}{k-j}=\binom kj\binom ck$. Apply the truncated identity to $\occ_y$ and take expectations with (iv): $\mathbb EN_j$ equals $\sum_y\sum_{l=j}^{k-1}(-1)^{l-j}\binom lj\binom dlq_y^l$ up to $\binom kj\binom dk\sum_yq_y^k$. For $d$ fully independent samples, where (iv) also holds and $\Pr[\occ_y=j]=\binom djq_y^j(1-q_y)^{d-j}$, the same truncation gives the same sum up to the same error.
(vi) The probability is at most $\sum_y\mathbb E\binom{\occ_y}{J'+1}$, which (iv) evaluates.
\end{proof}

The expected class counts are best written relative to the uniform case. For a block of $d\ge2J$ units, $2\le i\le2J$, and a matrix $\mathbf P$, put
\begin{equation}\label{eq:hlm-occ}
\alpha_i(d)=\binom di2^{-L(i-1)},\qquad g_i(v)=v^i(1-v2^{-L})^{d-i},\qquad A_i(\mathbf P;d)=2^{-L}\sum_yg_i(2^Lq_y(\mathbf P)),
\end{equation}
and $\rho_d=d2^{-L}$. Then $\alpha_i(d)A_i(\mathbf P;d)=\sum_y\binom diq_y^i(1-q_y)^{d-i}$ is the expected number of classes of exactly $i$ units among $d$ independent samples, and $g_i(1)$ is its normalized value for exactly uniform atoms.

\begin{lemma}[Occupancy]\label{lem:hlm-occupancy}\leanref{lem:hlm-occupancy}
Assume~\ref{hlm-B1} and~\ref{hlm-B2}, and let $2^{L/3}\le d\le2^L$ with $\rho_d\le2^{-L/(2J)}$, and $2\le i\le2J$. Let $\mathbf P$ be good of mode $0$, or of mode $1$ with bias $\beta$. Then:
\begin{enumerate}[label=(\roman*)]
\item for a block with uniform coefficients, $|\mathbb E[N_i]-\alpha_i(d)A_i(\mathbf P;d)|\le2^{-100K}$;
\item in mode $0$, $|A_i(\mathbf P;d)-g_i(1)|\le3i2^{-20L}$;
\item in mode $1$, $\big|A_i(\mathbf P;d)-g_i(1)-\binom i2\beta^2\big|\le\binom i2\beta^2(16\rho_d+6J^2\theta^2)+3i2^{-20L}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:hlm-blocks}(v) with $k=8K$, $\binom ki\le2^k$, $\binom dk\le d^k$ and $q_y\le2\cdot2^{-L}$, the error is at most $2^{1+2k}d^k2^L(2\cdot2^{-L})^k\le2^{1+L+3k}\rho_d^k$. As $\rho_d^k\le2^{-4KL/J}\le2^{-128K}$ by $L\ge32J$, and $1+L+24K\le28K$, this is at most $2^{-100K}$.

For (ii) and (iii) write $w(v)=(1-v2^{-L})^{d-i}$ on $1/2\le v\le3/2$. Then $|w-1|\le2\rho_d$, $|w'|\le\rho_d$ and $|w''|\le\rho_d^2$. For $|v-1|\le3\theta$ we have $v^{i-1}\le(1+3\theta)^{2J}\le e^{6J\theta}\le2$, using $16J\theta\le1$, so $|g_i'(v)|\le2i+2\rho_d\le3i$.

(ii) Each atom has $|2^Lq_y-1|\le2^{-20L}$, so each term of $A_i$ differs from $g_i(1)$ by at most $3i2^{-20L}$.

(iii) Replacing each $2^Lq_y$ by its ideal value $1\pm\beta$ costs at most $3i2^{-20L}$ in the same way, which leaves $\frac12(g_i(1+\beta)+g_i(1-\beta))$. Write $g_i=v^i+h_i$ with $h_i(v)=v^i(w(v)-1)$. First, $\frac12((1+\beta)^i+(1-\beta)^i)-1=\sum_{l\ge1}\binom i{2l}\beta^{2l}$; its quadratic term is $\binom i2\beta^2$, and the rest is at most $\sum_{l\ge2}(i\beta)^{2l}/(2l)!\le(i\beta)^4/12\le\binom i2\beta^2\cdot i^2\beta^2/3$, as $i|\beta|\le4J\theta\le1/4$ and $i^2\le4\binom i2$; and $i^2\beta^2/3\le6J^2\theta^2$. Second, $\frac12(h_i(1+\beta)+h_i(1-\beta))-h_i(1)$ is at most $\frac12\beta^2\sup|h_i''|$ by two integrations, and $|h_i''|\le i^2\cdot2\cdot2\rho_d+2\cdot2i\rho_d+2\rho_d^2\le8i^2\rho_d$. This contributes at most $4i^2\rho_d\beta^2\le16\binom i2\rho_d\beta^2$.
\end{proof}

The last lemma of this subsection is the only place where the comparison replaces LPN samples by uniform ones, apart from the separate argument for row~7 (Lemma~\ref{lem:hlm-2e-unsorted}); the LPN statement also gives the generator of the keyed permutations (Lemma~\ref{lem:hlm-doubling}).

\begin{lemma}[The decision step]\label{lem:hlm-unsorted}\leanref{lem:hlm-unsorted}
Let $v\ge v_O$, and assume (DC) at $(S_{\rm dec},\varepsilon_{\rm dec})$ with $S_{\rm dec}\ge S_T+2Q(v)^3$. Let $\Phi$ map $I'$ matrices and an independent random string $\omega$ to a row map $f=\Phi(\mathbf P_1,\dots,\mathbf P_{I'};\omega)$, and let $\mathcal H$ be a host such that $\mathcal H[\Cl_{F_f}]$ fits $v$ for all values. Suppose that for each $i\le I'$ and each fixed value of $\omega$, of the two keys and of the matrices other than $\mathbf P_i$, the wiring of $\mathcal H[\Cl_{F_f}]$ is computed from $\mathbf P_i$ by a circuit of at most $v^2$ gates. This holds when the entries of the matrices enter the circuit of $f$ only as constants at fixed places, as in the batch maps and seeding maps below, whose circuits have their matrices wired in (see the size calculation in Lemma~\ref{lem:hlm-sizes} below). For $\mu\in\{0,1\}$ let $\mathbf P_1,\dots,\mathbf P_{I'}$ be independent matrices of mode $\mu$. Then every test of size at most $S_T$ has gap at most $I'\varepsilon_{\rm dec}$ between the laws of $\Ov_v(\mathcal H[\Cl_{F_f}])$ for $\mu=0$ and $\mu=1$, with fresh keys and coins.
\end{lemma}

\begin{proof}
For $0\le i\le I'$ let the $i$-th hybrid use mode $1$ for the first $i$ matrices and mode $0$ for the others. Hybrids $i-1$ and $i$ differ only in matrix $i$. Fix the other matrices, $\omega$, the two keys and the coins as advice, choosing values with the largest absolute difference as in Section~\ref{sec:conventions}. The reduction reads a challenge $(\mathbf A,\mathbf b)$, forms $\mathbf P_i=\binom{\mathbf A^\top}{\mathbf b^\top}$ by wiring, computes $\Ov_v(\mathcal H[\Cl_{F_f}])$ with the fixed coins, and runs the test. By (Obf-sim) its size is at most $S_T+Q(v)^3$, plus at most $v^2\le Q(v)^3$ gates that write the wiring of $\mathcal H[\Cl_{F_f}]$ from $\mathbf P_i$, by hypothesis; so it is at most $S_{\rm dec}$, and its advantage is at most $\varepsilon_{\rm dec}$. Summing over $i$ gives the bound.
\end{proof}

\subsection{Stages, boxes and nominal directions}\label{app:hlm-box-setup}

We now set up the objects of one stage. A stage keeps some classes fixed and works with $U$ distinguished classes of equal size, the \emph{units}. The state of a stage is a count vector, which says how many classes of each multiple of the unit there are. Random noise of a prescribed width is added to every coordinate; the resulting laws are the \emph{boxes}. Translating a box by much less than its width changes little (Lemma~\ref{lem:hlm-boxes}). The comparison of Section~\ref{app:hlm-rec} moves boxes along nominal directions, defined at the end of this subsection.

\begin{definition}[Stages and boxes]\label{def:hlm-stage}\leanref{def:hlm-stage}
Fix a box schedule, a host $\mathcal H$ and a test $T$ of size at most $S_T$, and let $\mathcal F$ be as in~\eqref{eq:hlm-F}. A \emph{stage} consists of an integer $0\le s<K-r$, an integer $U$ with $2^{r-1}\le U\le2^{K-s}$, and a \emph{frozen part} $\mathcal Z$: a histogram with at most $K(J+1)$ distinct class sizes and with $2^K-U2^s$ elements in all. A \emph{unit} is $2^s$ positions, and $W_j=W_j(U)$. A \emph{count vector} is $z=(z_j)_{2\le j\le2J}$ with nonnegative integer entries; it is \emph{feasible} if $\sum_jjz_j\le U$. Its histogram $\hist(z)$ consists of $\mathcal Z$, of $z_j$ classes of size $j2^s$ for each $j$, and of $U-\sum_jjz_j$ classes of size $2^s$. Put $F(z)=\mathcal F(\hist(z))$. A \emph{corner} is a vector $c=(c_j)_{2\le j\le J}$ of nonnegative reals. The \emph{box} at $c$ is the law of the count vector with $z_j=\lfloor c_j\rfloor+R_j$ for $2\le j\le J$ and $z_j=0$ for $j>J$, where the $R_j$ are independent and uniform on $\{0,\dots,W_j-1\}$, the \emph{masks}. The corner is \emph{feasible} if $\sum_jj(\lfloor c_j\rfloor+W_j-1)\le U$, and then $\Fbox(c)=\mathbb EF(z)$ over the box. For $1\le j\le J$, the \emph{partial box} $B_j$ is the law with $z_i=W_i+R_i$ for $2\le i\le j$ and $z_i=0$ otherwise; $B_1$ is the point $0$. We write $W$ for the corner $(W_2,\dots,W_J)$, so that $B_J$ is the box at $W$, and $F(B_j)=\mathbb EF(z)$ for $z\sim B_j$.
\end{definition}

The histograms of a stage have at most $K(J+1)+2J+1$ distinct class sizes, so their canonical maps have at most that many runs.

\begin{lemma}[Boxes]\label{lem:hlm-boxes}\leanref{lem:hlm-boxes}
Assume~\ref{hlm-B6}. At every stage the widths are powers of two and satisfy~\eqref{eq:hlm-wbounds}. Let $Z$ be a random integer vector indexed by $2\le j\le J$, independent of the masks, and $c$ a corner. Then $\SD(Z+R,\lfloor c\rfloor+R)\le\mathbb E\sum_j|Z_j-\lfloor c_j\rfloor|/W_j$. In particular, for feasible corners $c,c'$, $|\Fbox(c)-\Fbox(c')|\le\sum_j(|c_j-c'_j|+1)/W_j$.
\end{lemma}

\begin{proof}
The first claim was shown after Definition~\ref{def:hlm-par}, as $2^{r-1}\le U\le2^K$. For integers $a,a'$ the uniform laws on $\{a,\dots,a+W_j-1\}$ and $\{a',\dots,a'+W_j-1\}$ have statistical distance $\min(1,|a-a'|/W_j)$, by counting the common points. Changing the coordinates one at a time, the distance between two product laws is at most the sum of the coordinate distances. For random $Z$, condition on $Z$ and use the joint-distance fact of Section~\ref{sec:conventions}. The second claim follows since $|\lfloor c_j\rfloor-\lfloor c'_j\rfloor|\le|c_j-c'_j|+1$ and $F$ takes values in $[0,1]$.
\end{proof}

\paragraph{Nominal directions.} A comparison step adds blocks of samples of $d_l$ units, for one of $I$ sizes indexed by the \emph{directions} $1\le l\le I$. For $2\le j\le J$ and $1\le l\le I$ put
\begin{equation}\label{eq:hlm-XY}
\Lambda_{jl}=\alpha_j(d_l)/d_l,\qquad X_{jl}=\Lambda_{jl}(1-2^{-L})^{d_l-j},\qquad Y_{jl}(\vec{\mathbf P})=\Lambda_{jl}A_j(\mathbf P_l;d_l),
\end{equation}
for a family $\vec{\mathbf P}=(\mathbf P_l)_{l\le I}$ of matrices. An \emph{assignment} is a map $\iota\colon\{1,\dots,I\}\to\{1,\dots,I'\}$ for some $1\le I'\le I$; the family of mode $\mu$ for $\iota$ draws $I'$ independent matrices of mode $\mu$ and gives direction $l$ the matrix number $\iota(l)$. The form of row~1 uses one matrix per direction ($I'=I$); a single shared matrix ($I'=1$) is also allowed. So $X$ is the normalized expected count of classes for exactly uniform atoms, and $Y$ the same for the atom law of the given matrices. The nominal quantities are
\begin{equation}\label{eq:hlm-nominal}
D_j=\binom j2\frac{\theta^2\gamma^{j-1}}{j!},\qquad V_{jl}=s_l^{j-1},\qquad\Delta=\mathrm{diag}(D)\,V,\qquad w=\Delta\one,\qquad\mathcal M=\sum_{j=2}^Jjw_j.
\end{equation}
All entries of $\Delta$ and $w$ are positive. On vectors $\|\cdot\|_\infty$ is the largest absolute entry, and on matrices the largest absolute row sum.

\begin{lemma}[Nominal bounds]\label{lem:hlm-nominal}\leanref{lem:hlm-nominal}
Assume~\ref{hlm-B5}. Then $X_{jl}\le\Delta_{jl}/\theta^2$ for all $j,l$, and
\[
\gamma\theta^2/2\le\mathcal M\le5I\gamma\theta^2,\qquad\sum_{j=3}^Jjw_j\le8I\gamma\,\mathcal M.
\]
\end{lemma}

\begin{proof}
Since $d_l\le2^{L-a}s_l$,
\[
X_{jl}\le\Lambda_{jl}=\frac{(d_l2^{-L})^{j-1}}{j!}\prod_{i<j}\Big(1-\frac i{d_l}\Big)\le\frac{(\gamma s_l)^{j-1}}{j!}\le\frac{\Delta_{jl}}{\theta^2},
\]
using $\binom j2\ge1$. For the lower bound, $\mathcal M\ge2w_2=\theta^2\gamma\sum_ls_l\ge\theta^2\gamma/2$ by~\ref{hlm-B5}. For the upper bounds, $s_l\le1$ gives $jw_j\le IjD_j=I\theta^2\gamma^{j-1}\,j/(2(j-2)!)$. Now $\sum_{j\ge2}j/(2(j-2)!)=3e/2\le5$, and the sum over $j\ge3$ is at most $3e/2-1\le4$, with $\gamma^{j-1}\le\gamma^2$ there. So $\mathcal M\le5I\theta^2\gamma$ and $\sum_{j\ge3}jw_j\le4I\theta^2\gamma^2\le8I\gamma\mathcal M$.
\end{proof}

\paragraph{Two hypotheses.} Lemma~\ref{lem:hlm-box} takes two inputs that depend on the form. The first seeds the coordinates of a box one at a time; the second writes the unknown translations of a comparison step in terms of the nominal directions.

\begin{definition}[Seeding and representation]\label{def:hlm-hyp}\leanref{def:hlm-hyp}
Fix a box schedule and a host $\mathcal H$.
\begin{itemize}
\item[(Seed)] \emph{Seeding with error $\varepsilon_{\rm seed}$:} for every test $T$ of size at most $S_T$, every stage and every $2\le j\le J$, $|F(B_j)-F(B_{j-1})|\le\varepsilon_{\rm seed}$. For $W_j\le q<2W_j$ and $j\le i\le2j$ let $A_0=F(B_{j-1})$, and let $A_{i,q}$ be the mean of $F(z)$ for $z$ drawn from $B_{j-1}$ and then increased by $q$ in coordinate $i$. Under $B_j$ the coordinate $z_j$ is uniform on $[W_j,2W_j)$, so $F(B_j)$ is the mean of $A_{j,q}$ over these $q$, and (Seed) holds as soon as $|A_{j,q}-A_0|\le\varepsilon_{\rm seed}$ for all of them.
\item[(Rep)] \emph{Representation for the assignment $\iota$:} for every family $\vec{\mathbf P}$ for $\iota$ whose matrices are all good of mode $\mu$ (with possibly different biases), there is a real $I\times I$ matrix $H^\mu$ with
\begin{gather*}
Y(\vec{\mathbf P})-X=\Delta H^0,\ \ \|H^0\|_\infty\le2^{-10L}\ \ (\mu=0);\\
Y(\vec{\mathbf P})-X=\Delta(\mathrm{Id}+H^1),\ \ \|H^1\|_\infty\le n^{-10}\ \ (\mu=1).
\end{gather*}
\end{itemize}
\end{definition}

The representation need not be unique, and no algorithm needs to find it: it only enters inequalities. Section~\ref{app:hlm-grid} proves (Rep) for a uniform grid of nodes and every assignment, and Section~\ref{app:hlm-seed} proves (Seed) under conditions on a schedule.

\subsection{Signed representations on a grid}\label{app:hlm-grid}

This subsection proves (Rep) for the uniform grid of nodes $s_l=l/I$. A column of $Y-X$ must be written as a short signed combination of the columns of $\Delta$. By duality it suffices to bound the pairing of the column with every coefficient vector by the values of the corresponding polynomial on the grid (Lemma~\ref{lem:hlm-dual}). Two estimates for polynomials (Lemma~\ref{lem:hlm-poly}) and a few operators on polynomials (Lemma~\ref{lem:hlm-operators}) bound these pairings; the crude estimate is used only on errors that are exponentially small in $L$. For a real vector $\varphi=(\varphi_2,\dots,\varphi_J)$ put
\[
P_\varphi(z)=\sum_{j=2}^J\varphi_jz^{j-1},\qquad M_\varphi=\max_{1\le l\le I}|P_\varphi(s_l)|,\qquad\|P\|=\sup_{0\le z\le1}|P(z)|.
\]

\begin{lemma}[Dual criterion]\label{lem:hlm-dual}\leanref{lem:hlm-dual}
Let $E\in\mathbb R^{J-1}$ and $\varepsilon\ge0$ satisfy $|\langle\varphi,E\rangle|\le\varepsilon M_\varphi$ for every $\varphi$. Then $E=Vh$ for some $h\in\mathbb R^I$ with $\sum_l|h_l|\le\varepsilon$.
\end{lemma}

\begin{proof}
The set $\mathcal K=\{Vh:\sum_l|h_l|\le\varepsilon\}$ is the convex hull of the $2I$ points $\pm\varepsilon V_{\cdot l}$, a compact convex set. Suppose $E\notin\mathcal K$, let $y$ be the point of $\mathcal K$ nearest to $E$, and put $\varphi=E-y\ne0$. For $x\in\mathcal K$ and $0\le t\le1$ we have $\|E-y-t(x-y)\|_2^2\ge\|E-y\|_2^2$, and the derivative at $t=0$ gives $\langle\varphi,x-y\rangle\le0$. So $\max_{x\in\mathcal K}\langle\varphi,x\rangle\le\langle\varphi,y\rangle<\langle\varphi,y\rangle+\|\varphi\|_2^2=\langle\varphi,E\rangle$. But $\langle\varphi,V_{\cdot l}\rangle=P_\varphi(s_l)$, so the maximum over $\mathcal K$ is $\varepsilon M_\varphi$, which contradicts the hypothesis.
\end{proof}

\begin{lemma}[Two polynomial estimates]\label{lem:hlm-poly}\leanref{lem:hlm-poly}
Let $s_l=l/I$ for $1\le l\le I$, with $I\ge8J^3$.
\begin{enumerate}[label=(\roman*)]
\item $\sum_j|\varphi_j|\le J(2I)^{J-1}M_\varphi$ for every $\varphi$.
\item Every real polynomial $P$ of degree at most $J-1$ has $\|P'\|\le4J^3\|P\|$.
\item $\|P_\varphi\|\le2M_\varphi$ for every $\varphi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $l\le J$ let $\ell_l(z)=\prod_{i\le J,i\ne l}(z-s_i)/(s_l-s_i)$. The coefficients of the numerator have absolute sum at most $\prod_i(1+s_i)\le2^{J-1}$, and the denominator has absolute value $\prod_i|l-i|/I^{J-1}\ge I^{-(J-1)}$. So the coefficients of $\ell_l$ have absolute sum at most $(2I)^{J-1}$. Both $P_\varphi$ and $\sum_{l\le J}P_\varphi(s_l)\ell_l$ have degree at most $J-1$ and agree at $J$ points, so they are equal, and (i) follows.

(ii) As a function of $t\in[0,\pi]$, $P((1+\cos t)/2)$ is a polynomial of degree at most $J-1$ in $\cos t$. By $\cos a\cos b=(\cos(a+b)+\cos(a-b))/2$ it equals $\sum_{k'<J}a_{k'}\cos(k't)$. The cosines are orthogonal on $[0,\pi]$, with $\int_0^\pi\cos^2(k't)\,dt=\pi/2$ for $k'\ge1$, so $|a_{k'}|=|\frac2\pi\int_0^\pi P(\frac{1+\cos t}2)\cos(k't)\,dt|\le2\|P\|$. Differentiating, $\frac{\sin t}2P'(\frac{1+\cos t}2)=\sum_{k'}k'a_{k'}\sin(k't)$. By induction with $\sin((k'+1)t)=\sin(k't)\cos t+\cos(k't)\sin t$ we have $|\sin(k't)|\le k'|\sin t|$. So for $0<t<\pi$, $|P'(\frac{1+\cos t}2)|\le2\sum_{k'<J}(k')^2|a_{k'}|\le4J^3\|P\|$, and the endpoints follow by continuity.

(iii) Let $|P_\varphi(z_0)|=\|P_\varphi\|$ and let $s_l$ be a node with $|z_0-s_l|\le1/I$. By (ii), $\|P_\varphi\|\le M_\varphi+\|P_\varphi'\|/I\le M_\varphi+(4J^3/I)\|P_\varphi\|\le M_\varphi+\|P_\varphi\|/2$.
\end{proof}

The biased columns contain multipliers of the coefficients of $P_\varphi$ of the form $\binom{j+v'}{2q}/\binom j2$. The next lemma bounds them as operators, so that no factor exponential in $J$ appears.

\begin{lemma}[Operators on polynomials]\label{lem:hlm-operators}\leanref{lem:hlm-operators}
Let $\mathcal P$ be the space of real polynomials of degree at most $J-1$ with zero constant term. The operators $\mathcal DP(z)=zP'(z)$, $\mathcal UP(z)=\int_0^1P(tz)\,dt$ and $\mathcal VP(z)=\int_0^1P(tz)\,dt/t$ map $\mathcal P$ to itself, multiply the coefficient of $z^{j-1}$ by $j-1$, $1/j$ and $1/(j-1)$, and satisfy $\|\mathcal D\|\le4J^3$, $\|\mathcal U\|\le1$ and $\|\mathcal V\|\le4J^3$ in the norm $\|\cdot\|$. For integers $0\le v'\le J$ and $1\le q\le J$, the operator $\mathcal T_{v',q}$ that multiplies the coefficient of $z^{j-1}$ by $\binom{j+v'}{2q}/\binom j2$ has $\|\mathcal T_{v',q}\|\le\Omega^{2q+1}$, where $\Omega=8J^3$.
\end{lemma}

\begin{proof}
On $z^{j-1}$ the three operators give $(j-1)z^{j-1}$, $z^{j-1}\int_0^1t^{j-1}dt=z^{j-1}/j$ and $z^{j-1}\int_0^1t^{j-2}dt=z^{j-1}/(j-1)$, for $j\ge2$. Lemma~\ref{lem:hlm-poly}(ii) gives $\|\mathcal DP\|\le\|P'\|\le4J^3\|P\|$. Since $|P(tz)|\le\|P\|$ for $0\le t,z\le1$, $\|\mathcal U\|\le1$. Since $P(0)=0$, $|P(tz)|\le t\|P'\|$ for $0\le t,z\le1$, so $\|\mathcal VP\|\le\|P'\|\le4J^3\|P\|$.

On $z^{j-1}$, the operator $\frac2{(2q)!}\mathcal U\mathcal V\prod_{i=0}^{2q-1}(\mathcal D+(1+v'-i)\mathrm{Id})$ multiplies by $\frac2{(2q)!}\cdot\frac1{j(j-1)}\prod_{i=0}^{2q-1}(j+v'-i)$. If $j+v'\ge2q$ the product is $(2q)!\binom{j+v'}{2q}$; otherwise it contains the factor $0$ at $i=j+v'$. In both cases the multiplier is $\binom{j+v'}{2q}/\binom j2$, so this operator is $\mathcal T_{v',q}$. Here $|1+v'-i|\le2J$, so each factor has norm at most $4J^3+2J\le\Omega$, and $\|\mathcal T_{v',q}\|\le\frac2{(2q)!}\cdot4J^3\cdot\Omega^{2q}\le\Omega^{2q+1}$.
\end{proof}

For the grid, the conditions on the parameters are the following.
\begin{enumerate}[label=(G\arabic*),ref=(G\arabic*)]
\item\label{hlm-G1} $s_l=l/I$ for $1\le l\le I$, and $8J^3\le I\le n^6$.
\item\label{hlm-G2} $J\log(2I)+\log J+1\le L/6$.
\item\label{hlm-G3} $2^{30}n^{50}(\gamma+\theta)\le1$, $b_*\le L/100$, $a+\log(600J^4I)\le L/2-1$ and $2b_*+2J+1\le K$.
\end{enumerate}

\begin{lemma}[A biased column]\label{lem:hlm-bias-col}\leanref{lem:hlm-bias-col}
Assume~\ref{hlm-B1}--\ref{hlm-B3} and~\ref{hlm-G1}--\ref{hlm-G3}. Let $\mathbf P$ be good of mode $1$ with bias $\beta$, let $1\le l\le I$, and let $E_j=\Lambda_{jl}(A_j(\mathbf P;d_l)-(1-2^{-L})^{d_l-j})/D_j-V_{jl}$ for $2\le j\le J$. Then $|\langle\varphi,E\rangle|\le n^{-25}M_\varphi$ for every $\varphi$.
\end{lemma}

\begin{proof}
Write $d=d_l$, $s=s_l$ and $\bar d=2^{L-a}s$, so $\bar d-1<d\le\bar d$ and $2^{-L}=\gamma s/\bar d$. Recall $\Lambda_{jl}\le D_j/\theta^2$ (proof of Lemma~\ref{lem:hlm-nominal}) and $\theta\ge2^{-b_*}$.

\emph{Ideal densities.} As in the proof of Lemma~\ref{lem:hlm-occupancy}(iii), replacing $A_j(\mathbf P;d)$ by $\frac12(g_j(1+\beta)+g_j(1-\beta))$ moves $E_j$ by at most $\theta^{-2}\cdot3j2^{-20L}\le2^{-18L}$.

\emph{Expansion.} Put $B_{k'}(\beta)=((1+\beta)^{k'}+(1-\beta)^{k'})/2$ and $\Pi_{j,v'}=\prod_{i=1}^{j+v'-1}(d-i)/\bar d\in[0,1]$. Expanding $(1-v2^{-L})^{d-j}$ by the binomial theorem, and using $\binom dj\binom{d-j}{v'}=d(d-1)\cdots(d-j-v'+1)/(j!\,v'!)$, we get exactly
\[
\frac{\Lambda_{jl}}{D_j}\Big(\tfrac12\big(g_j(1+\beta)+g_j(1-\beta)\big)-g_j(1)\Big)=s^{j-1}\sum_{v'=0}^{d-j}\frac{(-\gamma s)^{v'}}{v'!}\cdot\frac{B_{j+v'}(\beta)-1}{\binom j2\theta^2}\cdot\Pi_{j,v'}.
\]

\emph{Truncation.} Since $|B_{k'}-1|\le2^{k'}$, the terms with $v'>J$ add up to at most $\theta^{-2}2^J\sum_{v'>J}(2\gamma)^{v'}/v'!\le2^{2b_*+2J+2-a(J+1)}\le2^{-3K}$, by $aJ\ge4K$ and~\ref{hlm-G3}. For $v'\le J$ we have $(j+v')|\beta|\le4J\theta\le1$, so $|B_{j+v'}-1|\le2\binom{j+v'}2\beta^2\le8\binom{2J}2\theta^2$, and the second factor is at most $16J^2$. Also $1-\Pi_{j,v'}\le\sum_{i<2J}(1+i)/\bar d\le4J^2I2^{a-L}$, since $s\ge1/I$. So replacing $\Pi_{j,v'}$ by $1$ for $v'\le J$ costs at most $e^\gamma\cdot16J^2\cdot4J^2I2^{a-L}\le2^{-L/2-1}$ by~\ref{hlm-G3}. The three errors so far add up to at most $2^{-L/2}$ per coordinate, so by Lemma~\ref{lem:hlm-poly}(i) and~\ref{hlm-G2} their pairing with $\varphi$ is at most $J(2I)^{J-1}2^{-L/2}M_\varphi\le2^{-L/3}M_\varphi$.

\emph{Main part.} It remains to pair $\varphi$ with
\[
s^{j-1}\sum_{v'=0}^J\frac{(-\gamma s)^{v'}}{v'!}\sum_{q=1}^J\frac{\binom{j+v'}{2q}}{\binom j2}\cdot\frac{\beta^{2q}}{\theta^2}-V_{jl}.
\]
The term $(v',q)=(0,1)$ is $V_{jl}\beta^2/\theta^2$, so with $-V_{jl}$ it contributes $(\beta^2/\theta^2-1)P_\varphi(s)$, at most $3n^{-30}M_\varphi$. For every other $(v',q)$, the pairing of $\varphi$ with $s^{j-1}\binom{j+v'}{2q}/\binom j2$ is $(\mathcal T_{v',q}P_\varphi)(s)$, at most $\Omega^{2q+1}\|P_\varphi\|\le2\Omega^{2q+1}M_\varphi$ by Lemmas~\ref{lem:hlm-operators} and~\ref{lem:hlm-poly}(iii). With $s\le1$ and $x=\Omega^2\beta^2\le4\Omega^2\theta^2\le1/2$, these terms add up to at most
\[
\frac{2\Omega M_\varphi}{\theta^2}\Big(e^\gamma\sum_{q\ge1}x^q-x\Big)=\frac{2\Omega xM_\varphi}{\theta^2}\Big(\frac{e^\gamma}{1-x}-1\Big)\le32\Omega^3(\gamma+4\Omega^2\theta^2)M_\varphi\le2^{22}n^{15}(\gamma+\theta)M_\varphi,
\]
using $\Omega\le8n^3$. By~\ref{hlm-G3} this is at most $n^{-26}M_\varphi$. In all, $|\langle\varphi,E\rangle|\le(2^{-L/3}+3n^{-30}+n^{-26})M_\varphi\le n^{-25}M_\varphi$.
\end{proof}

\begin{lemma}[Representation on a grid]\label{lem:hlm-grid-rep}\leanref{lem:hlm-grid-rep}
Assume~\ref{hlm-B1}--\ref{hlm-B3} and~\ref{hlm-G1}--\ref{hlm-G3}. Then (Rep) holds for every assignment.
\end{lemma}

\begin{proof}
Fix a family whose matrices are good of mode $\mu$. Column $l$ of $Y-X$ depends only on the matrix of direction $l$, so we treat one column at a time. Let $E^{(l)}_j=(Y_{jl}-X_{jl})/D_j$.

\emph{Mode $0$.} By Lemma~\ref{lem:hlm-occupancy}(ii) and $\Lambda_{jl}\le D_j/\theta^2$, every $|E^{(l)}_j|\le\theta^{-2}\cdot3j2^{-20L}\le2^{-18L}$. By Lemma~\ref{lem:hlm-poly}(i) and~\ref{hlm-G2}, $|\langle\varphi,E^{(l)}\rangle|\le J(2I)^{J-1}2^{-18L}M_\varphi\le2^{-16L}M_\varphi$. Lemma~\ref{lem:hlm-dual} gives $E^{(l)}=Vh^{(l)}$ with $\sum_i|h^{(l)}_i|\le2^{-16L}$. Let $H^0$ have the columns $h^{(l)}$. Then $\mathrm{diag}(D)^{-1}(Y-X)=VH^0$, that is $Y-X=\Delta H^0$, and every row sum of $|H^0|$ is at most $I2^{-16L}\le2^{-10L}$, since $I\le n^6$.

\emph{Mode $1$.} By Lemma~\ref{lem:hlm-bias-col}, $E^{(l)}-V_{\cdot l}$ satisfies the dual criterion with $\varepsilon=n^{-25}$, so $E^{(l)}-V_{\cdot l}=Vh^{(l)}$ with $\sum_i|h^{(l)}_i|\le n^{-25}$. With $H^1$ formed from these columns, $Y-X=\Delta(\mathrm{Id}+H^1)$ and $\|H^1\|_\infty\le In^{-25}\le n^{-10}$.
\end{proof}

\subsection{The batch comparison and the recursion}\label{app:hlm-rec}

A \emph{batch} adds, in every direction $l$, blocks of $d_l$ units sampled with a matrix. Under the uniform law the batch moves the box by $Y-X=\Delta H^0$, which is tiny; under the biased law it moves the box by $\Delta(\mathrm{Id}+H^1)$, which is close to the nominal $\Delta$. The decision step makes the two outcomes look alike (Lemma~\ref{lem:hlm-batch}). Lemma~\ref{lem:hlm-three} uses this twice to split the comparison of two nearby corners into three smaller comparisons, and Lemmas~\ref{lem:hlm-tree} and~\ref{lem:hlm-path} unwind the recursion along a fixed path of corners.

\paragraph{The batch map.} Fix a stage, a corner $m_0$, a vector $\tau\in\mathbb R^I$ with nonnegative entries, and an assignment $\iota$. Put $B_l=\lfloor\tau_l/d_l\rfloor$. Write $\vec{\mathbf P}=(\mathbf P_1,\dots,\mathbf P_{I'})$ for the base family for $\iota$ and $\mathbf P^{(l)}=\mathbf P_{\iota(l)}$ for the matrix in direction $l$. For this family and masks $R$, the \emph{batch map} is the row map with the following classes: the frozen part $\mathcal Z$ and, for $2\le j\le J$, $\lfloor(m_0)_j-(X\tau)_j\rfloor+R_j$ classes of $j$ units, laid out as a run list with prefix $100$; then, for each direction $l$, $B_l$ blocks of $d_l$ units with matrix $\mathbf P^{(l)}$ (Construction~\ref{con:hlm-blocks}), pairwise independent within the direction; and the remaining units as classes of one unit with prefix $100$. Use one run per size in the frozen part, in increasing order, then one run per nonzero count of classes of $j$ units, in increasing $j$. The remaining one-unit classes form one run if any remain. Number the classes outside the blocks consecutively from $0$ in namespace $100$. We use the local index $\beta'=0,\dots,B_l-1$ in $K$ bits for the coefficient draw. The name of block $\beta'$ in direction $l$ is the $K-L$ bit encoding of $\sum_{i<l}B_i+\beta'$. The batch comparisons below use $\sum_lB_l\le2^{K-L}$, as checked in Lemma~\ref{lem:hlm-batch-mean}. Draw the mask vector, the coefficient matrices for the individual directions, and the base challenge matrices independently, with independent draws within each family. Directions assigned the same base matrix use the same matrix.

\begin{lemma}[A batch at fixed matrices]\label{lem:hlm-batch-mean}\leanref{lem:hlm-batch-mean}
Assume~\ref{hlm-B1}--\ref{hlm-B8}. Let $m_0$ and $\tau$ satisfy
\begin{enumerate}[label=(\roman*)]
\item $0\le\tau_l\le2U\gamma^3$ for every $l$, and $X\tau\le m_0$ coordinatewise;
\item every mask at $m_0$ leaves at least $\sum_l\tau_l$ units, that is $U-\sum_jj(\lfloor(m_0)_j\rfloor+W_j-1)\ge\sum_l\tau_l$.
\end{enumerate}
Let $\vec{\mathbf P}$ be a family whose matrices are good of mode $\mu$, suppose the corner $c'=m_0+(Y(\vec{\mathbf P})-X)\tau$ is feasible, and suppose $\mathcal H$ fits the batch maps. Let $f$ be the batch map. Then, with the expectation over masks, coefficients, keys and coins,
\[
\big|\mathbb E\big[\Acc_T(\Ov_v(\mathcal H[\Cl_{F_f}]))\,\big|\,\vec{\mathbf P}\big]-\Fbox(c')\big|\le2^{-80K^2}+2^{1-2K}+2^{-1200a}.
\]
\end{lemma}

\begin{proof}
\emph{The map is well defined.} The base counts are nonnegative by (i), and they use no more units than the mask at $m_0$. The blocks use $\sum_lB_ld_l\le\sum_l\tau_l$ units, which are available by (ii). Since $d_l\ge2^{L-a}s_l-1\ge\gamma2^L/(4I)$ by~\ref{hlm-B5}, $\sum_lB_l\le4I\sum_l\tau_l/(\gamma2^L)\le8I^2U\gamma^22^{-L}\le2^{K-L}$, so the names fit.

\emph{Excess.} The sizes $d_l$ satisfy the hypotheses of Lemma~\ref{lem:hlm-occupancy}: $d_l\ge2^{L/3}$ by~\ref{hlm-B2},~\ref{hlm-B3}, and $\rho_{d_l}\le\gamma\le2^{-L/(2J)}$. By Lemma~\ref{lem:hlm-blocks}(vi), a block has a class of more than $J$ units with probability at most $\binom{d_l}{J+1}\sum_yq_y^{J+1}\le2^L(2\gamma)^{J+1}$. There are at most $U$ blocks, so the event $G$ that no block has such a class fails with probability at most $U2^L(2\gamma)^{J+1}\le2^{K+L+J+1-a(J+1)}\le2^{-2K}$, by $aJ\ge4K$ and $L+J+1\le K$.

\emph{Sorting.} On $G$, the histogram of $f$ is $\hist(z)$ with $z=Z+R$, where $Z_j=\lfloor(m_0)_j-(X\tau)_j\rfloor+S_j$ and $S_j$ is the number of block classes of $j$ units. It has at most $K(J+1)+J+1$ class sizes, and $f$ uses the prefixes $100$ and $101$. Corollary~\ref{cor:hlm-canon} bounds the difference between the acceptance and $\mathbb E[\one_GF(z)\,|\,\vec{\mathbf P}]$ by $2^{-2K}+2^{-80K^2}$.

\emph{Counts.} Given the matrices, the blocks are pairwise independent (Lemma~\ref{lem:hlm-blocks}(ii)), so $\mathrm{Var}(S_j)\le\sum_lB_ld_l^2\le2^L\sum_l\tau_l\le2^LU$. By Lemma~\ref{lem:hlm-occupancy}(i), each block of direction $l$ has $\mathbb EN_j$ within $2^{-100K}$ of $\alpha_j(d_l)A_j(\mathbf P_{\iota(l)};d_l)=d_lY_{jl}$. As $0\le\tau_l-B_ld_l<d_l$ and $0\le Y_{jl}\le2$, we get $|\mathbb ES_j-(Y\tau)_j|\le U2^{-100K}+2I2^L$.

\emph{Translation.} Conditionally on the blocks, on $G$, Lemma~\ref{lem:hlm-boxes} gives $|\mathbb E_RF(Z+R)-\Fbox(c')|\le\sum_j|Z_j-\lfloor c'_j\rfloor|/W_j$, and $|Z_j-\lfloor c'_j\rfloor|\le|S_j-(Y\tau)_j|+2$. Taking expectations, with $\mathbb E|S_j-(Y\tau)_j|\le\sqrt{\mathrm{Var}(S_j)}+|\mathbb ES_j-(Y\tau)_j|$,
\[
\big|\mathbb E[\one_GF(z)]-\Pr[G]\,\Fbox(c')\big|\le\frac{J\big(\sqrt{U2^L}+U2^{-100K}+2I2^L+2\big)}{W_{\min}}\le2^{-1200a},
\]
where $W_{\min}=\min_jW_j\ge U^{0.99}$ by~\eqref{eq:hlm-wbounds}. For the last step, $U\ge2^{r-1}$ and $r\ge2^{10}L$ give $\sqrt{U2^L}/U^{0.99}\le2^{L/2-0.49(r-1)}\le2^{-499L}$, the other terms are smaller, and $1200a\le19L$ by~\ref{hlm-B2}. Finally $|\Pr[G]\Fbox(c')-\Fbox(c')|\le2^{-2K}$.
\end{proof}

\begin{lemma}[The batch comparison]\label{lem:hlm-batch}\leanref{lem:hlm-batch}
Assume~\ref{hlm-B1}--\ref{hlm-B8}, (DC) at $(S_{\rm dec},\varepsilon_{\rm dec})$ with $S_{\rm dec}\ge S_T+2Q(v)^3$ and $\varepsilon_{\rm dec}\le2^{-1024a}$, and (Rep) for $\iota$. Suppose $\mathcal H$ fits the batch maps. Let $m_0$ and $\tau$ satisfy (i) and (ii) of Lemma~\ref{lem:hlm-batch-mean} and
\begin{enumerate}[label=(\roman*)]\setcounter{enumi}{2}
\item every corner $m_0+\Delta h$ with $\|h\|_\infty\le2\|\tau\|_\infty$ is feasible.
\end{enumerate}
For every family for $\iota$ whose matrices are good of mode $\mu$, fix a representation $H^\mu$ as in (Rep), and put $H^\mu=0$ on all other families. Then
\[
\big|\mathbb E\,\Fbox(m_0+\Delta H^0\tau)-\mathbb E\,\Fbox(m_0+\Delta(\mathrm{Id}+H^1)\tau)\big|\le2^{-1000a},
\]
the expectations over a family of mode $0$ and a family of mode $1$ for $\iota$.
\end{lemma}

\begin{proof}
Let $\mathrm{acc}_\mu$ be the acceptance on the obfuscated batch map with a family of mode $\mu$. The batch map is a function of the $I'$ matrices and of randomness independent of them, so Lemma~\ref{lem:hlm-unsorted} gives $|\mathrm{acc}_0-\mathrm{acc}_1|\le I'\varepsilon_{\rm dec}\le2^{-1023a}$, as $I'\le I\le2^a$.

Now fix $\mu$. On a family of good matrices, (Rep) gives $Y-X=\Delta(\mu\mathrm{Id}+H^\mu)$, with $\|(\mu\mathrm{Id}+H^\mu)\tau\|_\infty\le(1+n^{-10})\|\tau\|_\infty$; so $c'=m_0+\Delta(\mu\mathrm{Id}+H^\mu)\tau$ is feasible by (iii), and Lemma~\ref{lem:hlm-batch-mean} applies. Some matrix of the family is bad with probability at most $I'2^{-50L}$ by Lemma~\ref{lem:hlm-atom}; there $H^\mu=0$, the corner $m_0+\mu\Delta\tau$ is feasible by (iii), and both quantities lie in $[0,1]$. Hence
\[
\big|\mathrm{acc}_\mu-\mathbb E\,\Fbox(m_0+\Delta(\mu\mathrm{Id}+H^\mu)\tau)\big|\le2^{-80K^2}+2^{1-2K}+2^{-1200a}+I2^{-50L}.
\]
Adding the three bounds, the difference in the lemma is at most $2^{-1023a}+2(2^{-80K^2}+2^{1-2K}+2^{-1200a}+2^{a-50L})\le2^{-1000a}$, by $a\le L/64$ and $K\ge L$.
\end{proof}

\paragraph{The main path.} Fix a stage. The \emph{main path} is $c(\chi)=W+\chi w$ for $0\le\chi\le\chi_*=(1-2\varpi)U/\mathcal M$. For $0\le\chi<\chi_*$ put
\begin{equation}\label{eq:hlm-step}
t_*(\chi)=\min\Big\{\chi_*-\chi,\ U\gamma^3,\ \frac{\theta^2}{256}\min_j\frac{c_j(\chi)}{w_j}\Big\},
\end{equation}
so that $c(\chi+t_*)=c(\chi)+\Delta(t_*\one)$. Write $\mathcal G(m,m')=|\Fbox(m)-\Fbox(m')|$ for feasible corners. The next lemma says that every corner near the path leaves room for a batch.

\begin{lemma}[Reserve]\label{lem:hlm-reserve}\leanref{lem:hlm-reserve}
Assume~\ref{hlm-B2},~\ref{hlm-B3},~\ref{hlm-B5} and~\ref{hlm-B6}. Let $0\le\chi<\chi_*$, $c=c(\chi)$ and $t_*=t_*(\chi)$. For every $v\in\mathbb R^I$ with $\|v\|_\infty\le4t_*$, the corner $m=c+\Delta v$ satisfies:
\begin{enumerate}[label=(\roman*)]
\item $|m_j-c_j|\le c_j/64$ for every $j$;
\item $m$ is feasible, and every mask at $m$ leaves more than $2It_*$ units;
\item $X\tau\le m$ for every $\tau\in[0,2t_*]^I$.
\end{enumerate}
Also the corner $c(\chi_*)$ is feasible.
\end{lemma}

\begin{proof}
(i) $|(\Delta v)_j|\le4t_*w_j\le c_j/64$, since $t_*\le\theta^2c_j/(256w_j)$ and $\theta\le1$.

(ii) Using (i), $c_j=W_j+\chi w_j$, $\sum_{j\le J}j\le J^2$, $W_j\le U2^{-3L}$, $\chi\mathcal M\le(1-2\varpi)U$, $t_*\le U\gamma^3$ and $\mathcal M\le5I\gamma$ (Lemma~\ref{lem:hlm-nominal}),
\[
\sum_jj(\lfloor m_j\rfloor+W_j-1)\le\sum_jj(2W_j+\chi w_j+4t_*w_j)\le\big(2J^22^{-3L}+1-2\varpi+20I\gamma^4\big)U.
\]
By~\ref{hlm-B3}, $I\gamma\le\varpi/16$, so $20I\gamma^4+2I\gamma^3\le\varpi/2$; and $2J^22^{-3L}\le\varpi/2$, as $10e+2\log J+2\le3L$. So the units left number at least $(2\varpi-2J^22^{-3L}-20I\gamma^4)U>2IU\gamma^3\ge2It_*$.

(iii) By Lemma~\ref{lem:hlm-nominal}, $(X\tau)_j\le\sum_l\Delta_{jl}\tau_l/\theta^2\le2t_*w_j/\theta^2\le c_j/128\le m_j$.

For $c(\chi_*)$ the same computation with $v=0$ and $\chi=\chi_*$ gives at most $(2J^22^{-3L}+1-2\varpi)U\le U$.
\end{proof}

\begin{lemma}[Three smaller comparisons]\label{lem:hlm-three}\leanref{lem:hlm-three}
Assume the hypotheses of Lemma~\ref{lem:hlm-batch} except (i)--(iii). Let $0\le\chi<\chi_*$, $c=c(\chi)$, $t_*=t_*(\chi)$ and $0<t'\le t_*$. Call $(m_0,m_1)$ a \emph{pair at scale $t'$} if $m_i=c+\Delta v_i$ with $\|v_i\|_\infty\le4t_*-3t'$ and $m_1-m_0=\Delta v$ with $\|v\|_\infty\le t'$. For such a pair put $\tau_0=t'\one+v/2$ and $\tau_1=t'\one-v/2$, and for $i\in\{0,1\}$ let $u_i=m_i+\Delta H^0_i\tau_i$ and $b_i=m_i+\Delta(\mathrm{Id}+H^1_i)\tau_i$, where $H^\mu_i$ is the representation of Lemma~\ref{lem:hlm-batch} for a family of mode $\mu$, the four families independent. Then
\begin{equation}\label{eq:hlm-three}
\mathcal G(m_0,m_1)\le2\cdot2^{-1000a}+\mathbb E\,\mathcal G(b_0,b_1)+\mathbb E\,\mathcal G(m_0,u_0)+\mathbb E\,\mathcal G(m_1,u_1).
\end{equation}
For every value of the families, $(b_0,b_1)$ is a pair at scale $t'/4$, and $(m_0,u_0)$ and $(m_1,u_1)$ are pairs at scale $2^{-9L}t'$.
\end{lemma}

\begin{proof}
The vectors $\tau_i$ lie in $[t'/2,3t'/2]^I$, and $m_0+\Delta\tau_0=m_1+\Delta\tau_1$. We show (i)--(iii) of Lemma~\ref{lem:hlm-batch} at $(m_i,\tau_i)$. First, $\tau_{i,l}\le2t'\le2U\gamma^3$, and $X\tau_i\le m_i$ by Lemma~\ref{lem:hlm-reserve}(iii). Second, every mask at $m_i$ leaves more than $2It_*\ge\sum_l\tau_{i,l}$ units by Lemma~\ref{lem:hlm-reserve}(ii). Third, for $\|h\|_\infty\le2\|\tau_i\|_\infty\le3t'$ the corner $m_i+\Delta h=c+\Delta(v_i+h)$ has $\|v_i+h\|_\infty\le4t_*$, so it is feasible. Lemma~\ref{lem:hlm-batch} gives $|\mathbb E\Fbox(u_i)-\mathbb E\Fbox(b_i)|\le2^{-1000a}$. Then~\eqref{eq:hlm-three} follows from
\begin{align*}
\Fbox(m_0)-\Fbox(m_1)&=\sum_{i=0,1}(-1)^i\big(\Fbox(m_i)-\mathbb E\Fbox(u_i)\big)\\
&\quad+\sum_{i=0,1}(-1)^i\big(\mathbb E\Fbox(u_i)-\mathbb E\Fbox(b_i)\big)+\mathbb E\Fbox(b_0)-\mathbb E\Fbox(b_1),
\end{align*}
the triangle inequality and $|\mathbb E\xi'|\le\mathbb E|\xi'|$, with independent families in the last term.

For the children: $b_1-b_0=\Delta(H^1_1\tau_1-H^1_0\tau_0)$, with norm of the vector at most $2n^{-10}\cdot\frac32t'\le t'/4$, and $b_i=c+\Delta(v_i+(\mathrm{Id}+H^1_i)\tau_i)$ with $\|v_i+(\mathrm{Id}+H^1_i)\tau_i\|_\infty\le4t_*-3t'+\frac32(1+n^{-10})t'\le4t_*-3t'/4$. Next, $u_i-m_i=\Delta H^0_i\tau_i$ with $\|H^0_i\tau_i\|_\infty\le\frac322^{-10L}t'\le2^{-9L}t'$, and both $\|v_i\|_\infty$ and $\|v_i+H^0_i\tau_i\|_\infty$ are at most $4t_*-3t'+2^{-9L}t'\le4t_*-3\cdot2^{-9L}t'$.
\end{proof}

\begin{lemma}[One step of the path]\label{lem:hlm-tree}\leanref{lem:hlm-tree}
Under the assumptions of Lemma~\ref{lem:hlm-three}, $\mathcal G(c(\chi),c(\chi+t_*))\le2^{-990a}$.
\end{lemma}

\begin{proof}
Let $N(t')=1$ for $t'\le1$ and $N(t')=1+N(t'/4)+2N(2^{-9L}t')$ for $t'>1$. We show $\mathcal G(m_0,m_1)\le N(t')2^{2-1000a}$ for every pair at scale $t'\le t_*$, by induction on $\lceil\log_4t'\rceil$. If $t'\le1$, every coordinate of $m_1-m_0=\Delta v$ is at most $w_jt'\le1$, as $w_j\le\mathcal M\le1$; both corners are feasible by Lemma~\ref{lem:hlm-reserve}, and Lemma~\ref{lem:hlm-boxes} gives $\mathcal G\le2J/U^{0.99}\le2^{-1200a}$. If $t'>1$, Lemma~\ref{lem:hlm-three} and the induction hypothesis give $\mathcal G(m_0,m_1)\le2^{1-1000a}+(N(t'/4)+2N(2^{-9L}t'))2^{2-1000a}\le N(t')2^{2-1000a}$. The pair $(c(\chi),c(\chi+t_*))$ is a pair at scale $t_*$, with $v_0=0$ and $v_1=v=t_*\one$.

It remains to bound $N(t_*)$. It counts the words over three letters (one child of scale $t'/4$, two of scale $2^{-9L}t'$) such that every proper prefix ends at a scale above $1$. A word with $\alpha'$ letters of the first kind and $\beta'$ of the other two ends at scale $t_*4^{-\alpha'}2^{-9L\beta'}$, and $t_*\le U\le2^K$. So, after removing the last letter, $\alpha'\le K/2$ and $\beta'\le K/(9L)$. Hence
\[
N(t_*)\le(K+1)\Big(\frac K{9L}+2\Big)(2K)^{K/(9L)+1}\le(2K+4)^{4+K/(9L)}.
\]
As $K/(9L)\le2^{11}\lceil\log L\rceil$, its logarithm is at most $2^{11}(\log K+3)^2\le a$ by~\ref{hlm-B2}. So $\mathcal G\le2^{a+2-1000a}\le2^{-990a}$.
\end{proof}

\begin{lemma}[The path]\label{lem:hlm-path}\leanref{lem:hlm-path}
Under the assumptions of Lemma~\ref{lem:hlm-three}, for every stage, $|\Fbox(W)-\Fbox(c(\chi_*))|\le2^{-980a}$.
\end{lemma}

\begin{proof}
Put $\chi_0=0$ and $\chi_{i+1}=\chi_i+t_*(\chi_i)$ while $\chi_i<\chi_*$. We count the steps by the term that attains the minimum in~\eqref{eq:hlm-step}. The first term ends the path. The second adds $U\gamma^3$, so it occurs at most $\chi_*/(U\gamma^3)\le1/(\mathcal M\gamma^3)\le2\gamma^{-4}\theta^{-2}$ times, by Lemma~\ref{lem:hlm-nominal}. For the third, $c_j(\chi)/w_j=W_j/w_j+\chi\ge1+\chi$, as $w_j\le1\le W_j$; so $1+\chi_{i+1}\ge(1+\chi_i)(1+\theta^2/256)$. As $\ln(1+x)\ge x/2$ for $0\le x\le1$, it occurs at most $512\theta^{-2}\ln(1+\chi_*)$ times, and $\chi_*\le U/\mathcal M\le2^{K+1}\gamma^{-1}\theta^{-2}$. With $\theta^{-2}\le2^{2b_*}$ and $a+2b_*\le K$, there are at most
\[
1+2^{4a+2b_*+1}+2^{9+2b_*}\cdot4K\le2^{5a}
\]
steps, by~\ref{hlm-B3}. All corners $c(\chi_i)$ and $c(\chi_*)$ are feasible by Lemma~\ref{lem:hlm-reserve}. Lemma~\ref{lem:hlm-tree} and the triangle inequality give $|\Fbox(W)-\Fbox(c(\chi_*))|\le2^{5a}2^{-990a}\le2^{-980a}$.
\end{proof}

\subsection{The clear maps and the general comparison}\label{app:hlm-maps}

We now define the two clear maps and prove the comparison under the hypotheses of Section~\ref{app:hlm-box-setup}. The honest map is built in $K-r$ stages. At stage $s$ its counts are drawn from the box at the end of the main path, so that the comparison of Section~\ref{app:hlm-rec} applies to them as they are; the stage then keeps a fixed number of pairs as the units of the next stage and freezes all other classes.

\paragraph{Stage counts.} Put $U_0=2^K$ and $U_{s+1}=\lfloor(1-4\varpi)U_s/2\rfloor$. At stage $s$, with $U=U_s$, $W_j=W_j(U_s)$ and $w,\mathcal M$ as in~\eqref{eq:hlm-nominal}, the \emph{base counts} and \emph{terminal counts} are
\begin{equation}\label{eq:hlm-terminal}
c_j(s)=W_j+\Big\lfloor(1-2\varpi)U_s\frac{w_j}{\mathcal M}\Big\rfloor,\qquad z_j(s)=c_j(s)+\mu_j(s)\qquad(2\le j\le J),
\end{equation}
with \emph{masks} $0\le\mu_j(s)<W_j$. Since $W_j$ is an integer, $c_j(s)=\lfloor c_j(\chi_*)\rfloor$ for the end $c(\chi_*)$ of the main path, so uniform masks give $z(s)$ exactly the law of the box at $c(\chi_*)$. For the uniform grid $s_l=l/I$, which every schedule of Definition~\ref{def:hlm-schedule} uses, the numbers $\theta$, $\gamma$ and $s_l$ are rationals, so $w_j/\mathcal M$ is computed exactly, and with it the base counts. This takes $O(IJ)$ operations on integers of $O(K+J\log I+t\log(1/p))$ bits when $p$ is a power of two, hence at most $(K+I+t\log(1/p))^{8}$ steps per stage, and $K$ times as many for all stages.

\begin{lemma}[Terminal counts]\label{lem:hlm-terminal}\leanref{lem:hlm-terminal}
Assume~\ref{hlm-B2}--\ref{hlm-B6}. Then:
\begin{enumerate}[label=(\roman*)]
\item $1-s(4\varpi+2^{-r})\le U_s/2^{K-s}\le1$ for $0\le s\le K-r$; in particular $2^{r}\le2^{K-s-1}\le U_s$ for $s<K-r$;
\item $U_{K-r}\le2^r$ and $U_{K-r}/2^r\ge1-2^{-e}$;
\item for every $s<K-r$ and all masks, $\sum_jjz_j(s)\le U_s$ and $z_2(s)\ge U_{s+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The upper bound holds at $s=0$, and $U_{s+1}\le U_s/2$. Put $x_s=U_s/2^{K-s}$. For $s<K-r$, dropping the floor loses at most $1$, so $x_{s+1}\ge(1-4\varpi)x_s-2^{-(K-s-1)}\ge x_s-4\varpi-2^{-r}$, using $x_s\le1$. Induction gives the lower bound. By~\ref{hlm-B4}, $K(4\varpi+2^{-r})\le2^{-e}\le1/2$, which gives the second claim and, at $s=K-r$, (ii).

(iii) By Lemma~\ref{lem:hlm-reserve} the corner $c(\chi_*)$ is feasible, so $\sum_jj(c_j(s)+W_j-1)\le U_s$. By Lemma~\ref{lem:hlm-nominal} and~\ref{hlm-B3}, $2w_2/\mathcal M=1-\sum_{j\ge3}jw_j/\mathcal M\ge1-8I\gamma\ge1-\varpi/2$. As $2W_2\ge2$ makes up for the floor,
\[
2z_2(s)\ge2c_2(s)\ge(1-2\varpi)U_s\frac{2w_2}{\mathcal M}\ge(1-2\varpi)(1-\varpi/2)U_s\ge(1-4\varpi)U_s\ge2U_{s+1}.\qedhere
\]
\end{proof}

\begin{construction}[The clear maps]\label{con:hlm-maps}\leanref{con:hlm-maps}
Fix a box schedule. A \emph{tape} $\tau$ consists of two keys $\mathsf k_{\rm in},\mathsf k_{\rm out}\in\{0,1\}^{\ell_g}$ followed, for $s=0,\dots,K-r-1$ and $j=2,\dots,J$, by the mask $\mu_j(s)$ written with $\log W_j(U_s)$ bits. Its length is
\begin{equation}\label{eq:hlm-tape}
b_{\rm map}=2\ell_g+\sum_{s=0}^{K-r-1}\sum_{j=2}^J\log W_j(U_s).
\end{equation}
Stage $s$ creates \emph{frozen} classes: $U_s-\sum_jjz_j(s)$ classes of $2^s$ positions, $z_2(s)-U_{s+1}$ classes of $2^{s+1}$ positions, and $z_j(s)$ classes of $j2^s$ positions for $3\le j\le J$. In addition there are $U_{K-r}$ \emph{active} classes of $2^{K-r}$ positions. The classes are laid out on the positions $0,\dots,2^K-1$ as consecutive intervals: first the active classes, then the frozen classes stage by stage, and within a stage by increasing size. The active classes are numbered from $0$ and get the labels $000\Vert[q]_K$; the frozen classes are numbered from $0$ in the order of the list and get the labels $001\Vert[q]_K$. Here $[q]_K$ is the $K$-bit binary form of $q$. This is the \emph{honest row map} $f_\tau$, the row map of a run list with at most $1+(K-r)J$ runs. The \emph{comparison row map} is $f^\circ(x)=010\Vert[x]_K$. With $\Psi_{\rm in}=\Psi_{\mathsf k_{\rm in}}$ and $\Psi_{\rm out}=\Psi_{\mathsf k_{\rm out}}$ (Construction~\ref{con:hlm-perm} at $d=K+1$ and $d=K+3$):
\begin{itemize}
\item the \emph{honest clear map} is $\Cl^{\rm hon}_\tau=\Cl_{F_{f_\tau}}$, and its \emph{predicate} $V_\tau$ accepts $y\in\{0,1\}^{K+3}$ exactly when $\Psi_{\rm out}^{-1}(y)=000\Vert[q]_K$ for some $q<U_{K-r}$;
\item the \emph{comparison clear map} is $\Cl^{\rm cmp}_\tau=\Cl_{F_{f^\circ}}$; it does not use the masks.
\end{itemize}
\end{construction}

By Lemma~\ref{lem:hlm-terminal}(iii) all counts are nonnegative, and stage $s$ creates classes with $U_s2^s-U_{s+1}2^{s+1}$ positions in all, so the classes fill the $2^K$ positions exactly. The clear maps $P_\tau$ and $P^\circ_\tau$ of Construction~\ref{con:f1-map} compute the same functions as $\Cl^{\rm hon}_\tau$ and $\Cl^{\rm cmp}_\tau$, with $N_s=U_s$, the base counts $c_j(s)$ and the widths $W_j(U_s)$ of this subsection, and the seeded permutations $\pi_{d,\sigma}=\Psi_\sigma$ for the generator of Lemma~\ref{lem:hlm-doubling}. So do the maps $P_\tau$ and $P^{\rm trap}_\tau$ of Construction~\ref{con:f2-map} in forms~(a) and~(c) of Definition~\ref{def:fam2}: they use the prefixes $000$, $001$ and $010$ and the layout above, the stage counts $U_s$ with $\varpi=\eta_{\rm int}$, the terminal counts $z_{s,j}=z_j(s)$ read from the masks of the tape, and the keyed permutations of Construction~\ref{con:hlm-perm} with the generator $g_{u_{\rm aux}}$; their guards on the stage counts are the inequalities of Lemma~\ref{lem:hlm-terminal}(iii), which hold for all masks under~\ref{hlm-B2}--\ref{hlm-B6}. As circuits these maps differ from $\Cl^{\rm hon}_\tau$ and $\Cl^{\rm cmp}_\tau$; Remark~\ref{rem:hlm-written} compares their obfuscations when they have total size at most $C_{\rm in}$, and the proofs of Lemmas~\ref{lem:hlm-1b} and~\ref{lem:hlm-2a} compare them directly.

\begin{lemma}[Sizes]\label{lem:hlm-sizes}\leanref{lem:hlm-sizes}
Assume~\ref{hlm-B1}, \ref{hlm-B2} and~\ref{hlm-B8}, and put $R=2^{16}+K+B_0+\ell_g+s_g+m+I$. Let $f$ be the honest or the comparison row map, the row map of a run list with at most $4KJ$ runs, a batch map of Section~\ref{app:hlm-rec}, or a seeding map of Section~\ref{app:hlm-seed}. The two-row map $F_f$ for every value of $f$, and every two-row map $F$ named in Lemma~\ref{lem:hlm-sort} for $f$ and a run list $g$ with at most $4KJ$ runs, with each permutation given by a key or by a punctured key and a consistent table on at most $4d^2$ cells, has a clear map $\Cl_F$ of total size at most $R^{40}$. So a host admissible at $(v,R^{40})$ fits all these maps.
\end{lemma}

\begin{proof}
The clear map makes one forward call of each permutation, possibly composed with a transposition. By Lemma~\ref{lem:hlm-perm-inverse} a call has at most $B_0^{32}(s_g+\ell_g)\le R^{34}$ gates, and a transposition adds $O(K)$ gates. It remains to bound $F$.

The batch layout above and the seeding layout defined in Section~\ref{app:hlm-seed} below use at most $K(J+1)$ frozen runs, $J-1$ runs for the other classes before the blocks, and one run after the blocks. Their total is at most $K(J+1)+J\le4KJ$. For each nonempty run, compare the position with the two boundaries, subtract the start, divide by the class size and add the serial offset. The arithmetic is on $K+1$ bits, including boundaries equal to $2^K$. Each operation uses at most $2^{10}(K+1)^2$ gates by ripple addition and shift-and-subtract division. With the gates that select the label, this is at most $2^{13}(K+1)^2$ gates per run. The layouts for $f$ and $g$ together have at most $8KJ$ runs, so evaluating their runs costs at most $2^{16}R^4$ gates, since $J\le K$ and $K+1\le R$.

In a batch map, use the cumulative lengths of the directions to locate the direction and divide by its block size to get the local block and unit indices. Add the block-name offset for that direction. These operations cost $O(IK^2)$ gates on integers of at most $K+1$ bits. Compute $\mathbf M(\beta'\Vert1)$ for each of the $I$ fixed coefficient matrices and select the answer for the indicated direction in $O(Ikf_0(K+1))$ gates. In a seeding map, use one direction with offset zero and the common coefficient vector. In either map, Horner's rule and Lemma~\ref{lem:hlm-blocks}(iii) give the selector tape in $O(kf_0^3)$ gates. Sum the designated columns for each fixed base matrix and select the sum for the direction in $O(ILm)$ gates. The fixed boundaries, offsets and matrix assignment give the same circuit layout for all entries of the base matrices.

Here $f_0\le2d_0\le2n\log m\le2R^2$ by~\ref{hlm-B1}, $k=8K$, and $K,I,L,m\le R$. Thus the selector computation costs $O(R^7)$ gates and direction selection costs at most $O(R^5)$ gates. In addition to the run evaluation above, the maps $F_{i,c}$ and $F^{\rm sw}_c$ of the transfer path use one label, two cutoffs and at most $4KJ$ counters of $K$ bits, costing $O(K^2J+K^3J)$ gates. The tower recurrence uses at most five half-width products and a linear number of bit additions at each step, and gives a bound of $2^{10}f_0^3$ gates per product. Counting the run, direction and transfer operations above with these allowances, including the arities and transpositions, gives at most $2^{32}R^7\le R^9$ outside the two permutation calls. The total size is at most $2R^{34}+R^9\le R^{40}$.
\end{proof}

The next lemma is the hiding comparison for one box schedule, with explicit errors. Lemma~\ref{lem:hlm-box} below derives it from conditions on a schedule.

\begin{lemma}[The comparison for a box schedule]\label{lem:hlm-general}\leanref{lem:hlm-general}
Fix a box schedule with~\ref{hlm-B1}--\ref{hlm-B8}, an assignment $\iota$ for which (Rep) holds, and a host $\mathcal H$ admissible at $(v,R^{40})$, with $R$ as in Lemma~\ref{lem:hlm-sizes}. Assume (DC) at $(S_{\rm dec},\varepsilon_{\rm dec})$ with $S_{\rm dec}\ge S_T+2Q(v)^3$ and $\varepsilon_{\rm dec}\le2^{-1024a}$, and (Seed) with error $\varepsilon_{\rm seed}$. For a uniform tape and fresh coins, every test of size at most $S_T$ has gap at most
\[
\varepsilon_{\rm box}=2\cdot2^{-80K^2}+K\big(J\varepsilon_{\rm seed}+2^{-980a}\big)
\]
between $\Ov_v(\mathcal H[\Cl^{\rm hon}_\tau])$ and $\Ov_v(\mathcal H[\Cl^{\rm cmp}_\tau])$. If $\varepsilon_{\rm seed}\le2^{-30e}$, then $\varepsilon_{\rm box}\le2^{-3e}$.
\end{lemma}

\begin{proof}
\emph{Setup.} Fix a test $T$ of size at most $S_T$, and let $\mathcal F$ be as in~\eqref{eq:hlm-F}. By Lemma~\ref{lem:hlm-sizes} the host fits every map below. For $s\le K-r$ let $\mathcal Z_s$ be the frozen classes created by the stages before $s$, a function of the masks of those stages, and $h_s$ the histogram of $\mathcal Z_s$ and $U_s$ classes of $2^s$ positions. Put $\Phi_s=\mathbb E\,\mathcal F(h_s)$ over the masks. By Lemma~\ref{lem:hlm-terminal}(i), for $s<K-r$ the data $(s,U_s,\mathcal Z_s)$ form a stage of Definition~\ref{def:hlm-stage}: $\mathcal Z_s$ has $2^K-U_s2^s$ positions, and at most $J$ class sizes per earlier stage. Let $F_s$ be its function $F$; then $F_s(0)=\mathcal F(h_s)$.

\emph{The ends.} The comparison row map has the histogram $h_0$ and uses the prefix $010$; the honest row map has the histogram $h_{K-r}$ and uses $000$ and $001$; canonical maps use $011$. The keys of the tape are uniform and independent of the masks. So Lemma~\ref{lem:hlm-sort}, applied for each value of the masks, gives $|\Acc_T(\Ov_v(\mathcal H[\Cl^{\rm cmp}_\tau]))-\Phi_0|\le2^{-80K^2}$ and $|\Acc_T(\Ov_v(\mathcal H[\Cl^{\rm hon}_\tau]))-\Phi_{K-r}|\le2^{-80K^2}$.

\emph{One stage.} Fix $s<K-r$ and the masks of the earlier stages. The partial box $B_1$ is the point $0$, so (Seed) gives $|F_s(B_J)-F_s(0)|\le J\varepsilon_{\rm seed}$, and $F_s(B_J)=\Fbox(W)$. Lemma~\ref{lem:hlm-path}, whose hypotheses hold here, gives $|\Fbox(W)-\Fbox(c(\chi_*))|\le2^{-980a}$. By~\eqref{eq:hlm-terminal}, $\Fbox(c(\chi_*))$ is the mean of $F_s(z(s))$ over the masks of stage $s$. The histogram of $z(s)$ at stage $s$ consists of $\mathcal Z_s$, the classes that stage $s$ freezes, and $U_{s+1}$ classes of $2^{s+1}$ positions, which is $h_{s+1}$. Since $\mathcal F$ depends only on the histogram, $F_s(z(s))=\mathcal F(h_{s+1})$. Averaging over the masks, $|\Phi_s-\Phi_{s+1}|\le J\varepsilon_{\rm seed}+2^{-980a}$.

\emph{Total.} Summing over the $K-r$ stages and adding the two ends gives the bound. If $\varepsilon_{\rm seed}\le2^{-30e}$, then $\varepsilon_{\rm box}\le2^{2\log K+1-30e}+2\cdot2^{-80K^2}\le2^{-3e}$ by~\ref{hlm-B3} and~\ref{hlm-B4}.
\end{proof}

\subsection{Schedules}\label{app:hlm-sched}

The forms fix their parameters as functions of $\lambda$. This subsection lists the conditions on such a schedule under which Lemma~\ref{lem:hlm-general} applies for all large $\lambda$, builds the generator of the keys from a decision bound at a second dimension, and derives the conditions of Definition~\ref{def:hlm-par} and of Section~\ref{app:hlm-grid}.

\begin{definition}[Schedules]\label{def:hlm-schedule}\leanref{def:hlm-schedule}
A \emph{schedule} fixes, as functions of $\lambda$: $h=\lceil\log(\lambda+2)\rceil$; a power of two $n$; a noise rate $p\le1/4$ that is a power of two; positive integers $a$, $b_0$ and $e$; an \emph{auxiliary dimension} $u$ with a rate $p_u=2^{-d_u}$ for an integer $d_u$ with $16\le d_u\le u$, and a constant $\nu\in(0,1]$ with $u^\nu\ge B_0^4$ and $\log u=O(\log K)$; and the obfuscator, with its bound $Q$. From these we take the quantities of Definition~\ref{def:hlm-par} with $t=\lceil100L/b_0\rceil$, $I=(J+2)^6$, nodes $s_l=l/I$ and the generator $g=g_u$ of Lemma~\ref{lem:hlm-doubling}, so $\ell_g=\ell_{\rm st}(u)=8u^2+5u$, and
\begin{equation}\label{eq:hlm-vin}
R_{\rm in}=2^{16}+h+K+B_0+u+m,\qquad C_{\rm in}=R_{\rm in}^{1024},\qquad v_{\rm in}=(C_{\rm in}+2)^4.
\end{equation}
The schedule may satisfy the following conditions, each for all large $\lambda$.
\begin{enumerate}[label=(S\arabic*),ref=(S\arabic*)]
\item\label{hlm-S1} $a=o(L)$, $(\log n)^2=o(a)$, $2^{b_0}\ge n^{90}$, and $n^c\theta\to0$ for every fixed $c>0$.
\item\label{hlm-S2} $J\log K=o(L)$, $\log K=o(L/J)$, $J+2\le n$ and $I\le n^6$.
\item\label{hlm-S3} $b_*<2^{-35}a$ and $100Jb_*<K/2^{25}$.
\item\label{hlm-S4} $h\le K$, $h=o(a)$, $\log K=o(e)$, $e=o(r)$ and $64e\le a$.
\item\label{hlm-S5} $\log K+e=o(L/J)$ and $L/J=o(b_*)$.
\end{enumerate}
\begin{enumerate}[label=(D\arabic*),ref=(D\arabic*)]
\item\label{hlm-D1} At dimension $n$ and rate $p$, on every prefix of at most $\max(m,8n)$ samples, every test of size at most $2^{120a}$ has advantage at most $2^{-1024a}$.
\item\label{hlm-D2} At dimension $u$ and rate $p_u$, on every prefix of at most $u^2$ samples, every test of size at most $2^{u^\nu}$ has advantage at most $2^{-u^\nu}$.
\end{enumerate}
\end{definition}

The generator iterates the stretch of Section~\ref{sec:f1-prg} at the auxiliary dimension. The \emph{stretch} $S_u$ reads $\ell_{\rm st}(u)$ bits as $\mathbf A\in\F^{8u\times u}$, $\mathbf s\in\F^u$ and the $4u$ digits of a fraction $\phi$, and outputs $(\mathbf A,\mathbf A\mathbf s+\mathbf e_u(\phi))$, with the interval splitting $\mathbf e_u$ of Lemma~\ref{lem:f1-noise} at rate $p_u$. The generator $g_u\colon\{0,1\}^{\ell_{\rm st}(u)}\to\{0,1\}^{2\ell_{\rm st}(u)}$ sets $\sigma_0$ to its seed, lets $(\sigma_i,y_i)$ be the first $\ell_{\rm st}(u)+1$ bits of $S_u(\sigma_{i-1})$ for $1\le i\le2\ell_{\rm st}(u)$, and outputs $y_1\cdots y_{2\ell_{\rm st}(u)}$. For a form of Definition~\ref{def:fam1} and $u$ in its set of dimensions, this is the generator of Lemma~\ref{lem:f1-prg} at seed length $\ell_{\rm st}(u)$.

\begin{lemma}[The generator of the keys]\label{lem:hlm-doubling}\leanref{lem:hlm-doubling}
For all large $u$: (a) $g_u$ has a circuit of at most $u^6$ gates and runs in at most $(u+2)^8$ steps; (b) if at dimension $u$ and rate $p_u$ every test of size at most $2^Y$ distinguishes $8u$ samples from uniform with advantage at most $2^{-Y}$, where $20\log u\le Y\le u$, then $g_u$ is $(2^{Y-1},2^{-Y/2})$-secure. So a call of a permutation of Construction~\ref{con:hlm-perm} with $g=g_u$ takes at most $B_0^{32}(u+2)^8\le(B_0+u+2)^{40}$ steps (Lemma~\ref{lem:hlm-perm-inverse}).
\end{lemma}

\begin{proof}
(a) The product $\mathbf A\mathbf s$ takes $O(u^2)$ gates, and $\mathbf e_u$ takes $O(u^2d_u)\le O(u^3)$ gates by Lemma~\ref{lem:f1-noise}(a). A multitape machine forms $\mathbf A\mathbf s$ row by row in $O(u^2)$ steps and the $8u$ splits on integers of $8ud_u+1$ bits in $O(u^2d_u)$ steps. So one stretch costs $O(u^3)$ gates or steps, and the $2\ell_{\rm st}(u)\le26u^2$ stretches of $g_u$, with the copying of states, cost $O(u^5)$.

(b) Let $\mathbf e\leftarrow\Ber_{p_u}^{8u}$ and $Z$ its weight. As $p_u\le2^{-16}$, $\mathbb E\,2^{8Z}=(1+255p_u)^{8u}\le e^{u/32}\le2^{u/16}$, so $\Pr[Z>u/4]\le2^{u/16-2u}\le2^{-u}$ by Markov's inequality. With Lemma~\ref{lem:f1-noise}(b), $\SD(\mathbf e_u(\phi),\mathbf e)\le2^{1-u}$ for a uniform grid fraction $\phi$. As in the proof of Lemma~\ref{lem:f1-stretch}, every test of size at most $2^Y$ then distinguishes $S_u(\U_{\ell_{\rm st}(u)})$ from uniform with advantage at most $2^{-Y}+2^{1-u}\le3\cdot2^{-Y}$. The hybrids of the proof of Lemma~\ref{lem:f1-prg} replace the emitted bits one at a time; each step is a test on one stretch output of size at most $t'+c_1\ell_{\rm st}(u)u^3\le2^Y$ when the given test has size $t'\le2^{Y-1}$, since $Y\ge20\log u$. Over the $2\ell_{\rm st}(u)$ steps the advantage is at most $78u^2\cdot2^{-Y}\le2^{-Y/2}$. The last claim follows from (a), as $T_g\le(u+2)^8$.
\end{proof}

\begin{lemma}[A schedule gives a box schedule]\label{lem:hlm-sched}\leanref{lem:hlm-sched}
Let a schedule satisfy~\ref{hlm-S1}--\ref{hlm-S4}, \ref{hlm-D1} and~\ref{hlm-D2}, let $S_T$ be a polynomial in $\lambda$, and let $v\ge v_{\rm in}$ be a padding with $\log Q(v)=O(h)$. For all large $\lambda$:
\begin{enumerate}[label=(\alph*)]
\item with the test bound $S_T$ and the padding $v$, the schedule is a box schedule that satisfies~\ref{hlm-B1}--\ref{hlm-B8} and~\ref{hlm-G1}--\ref{hlm-G3};
\item (DC) holds at $(2^{120a},2^{-1024a})$, and $2^{120a}\ge S_T+2Q(v)^3$;
\item $R^{40}\le C_{\rm in}\le\lfloor v/3\rfloor$ for $R$ as in Lemma~\ref{lem:hlm-sizes}; so every host admissible at $(v,C_{\rm in})$ is admissible at $(v,R^{40})$, and the identity host is admissible at $(v,C_{\rm in})$;
\item let $Y$ be a function of $\lambda$ with $h=o(Y)$ and $Y\le K$, and let $S_T=2^Y$. If~\ref{hlm-D1} and the condition $h=o(a)$ of~\ref{hlm-S4} are replaced by condition~\ref{hlm-D1} with $2^{120a}$ replaced by $2^{2Y}$, then (a) and~(c) hold, (DC) holds at $(2^{2Y},2^{-1024a})$, and $2^{2Y}\ge S_T+2Q(v)^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Note $\log K\le2\log n$, and $J\le n$ by~\ref{hlm-S2}.

\ref{hlm-B1}: $2^{b_0}\ge n^{90}$ gives $b_0\ge90\log n$, so $t\le100L/b_0+1\le n$; $d_0=tb_0\ge100L$; and $16J\theta\le16n\theta\to0$.
\ref{hlm-B2}: from $(\log n)^2=o(a)$, $a=o(L)$ and $J\log K=o(L)$.
\ref{hlm-B3}: $\log I\le6\log n+6=o(a)$ and $64e\le a$; $b_*<2^{-35}a$ and $\log K=o(a)$.
\ref{hlm-B4}: from $\log K=o(e)$ and $e=o(r)$.
\ref{hlm-B5}: $s_l=l/I\in[1/I,1]$ and $s_I=1$.
\ref{hlm-B6}: as $J\le L$, $\sum_{v'\le J}\lceil2L/v'\rceil\le2L(1+\ln J)+J\le4L\lceil\log L\rceil$, and $100Jb_*<K/2^{25}$; so the left side of~\ref{hlm-B6} is at most $401L\lceil\log L\rceil+100\le r-1=2^{10}L\lceil\log L\rceil-1$.
\ref{hlm-B7}: $v\ge C_{\rm in}\ge B_0^{1024}$, $v\ge v_O$ as $v\ge C_{\rm in}\ge h$, and $\log(S_T+2Q(v)^3)=O(h)=O(K)\le v$.
\ref{hlm-B8}: By~\ref{hlm-D2}, Lemma~\ref{lem:hlm-doubling}(b) applies with $Y=u^\nu$, since $8u\le u^2$ and $Y\ge B_0^4\ge20\log u$. So $\xi=2^{-Y/2}\le2^{-200K^2}$ and $t_g=2^{Y-1}$, while $\log(S_T+2Q(v)^3+B_0^{32}s_g)=O(h+\log K)$ by Lemma~\ref{lem:hlm-doubling}(a) and $\log u=O(\log K)$. Also $\ell_g\ge8u^2\ge8B_0^8\ge q_s$, as $q_s\le2^{40}K^6$.
\ref{hlm-G1}: $8J^3\le(J+2)^6=I\le n^6$.
\ref{hlm-G2}: $J\log(2I)+\log J+1=O(J\log n)=o(L)$.
\ref{hlm-G3}: $n^{50}\theta\to0$; $n^{50}\gamma=2^{50\log n-a}\to0$; $b_*<a=o(L)$; $a+\log(600J^4I)=a+O(\log n)=o(L)$; and $2b_*+2J+1\le2a+2n+1=o(K)$.

(b) The first $m\le\max(m,8n)$ samples of~\ref{hlm-D1} are the pair of (DC). Also $\log(S_T+2Q(v)^3)=O(h)=o(a)$ by~\ref{hlm-S4}.

(c) By Lemma~\ref{lem:hlm-doubling}(a), $s_g\le u^6$; also $\ell_g\le13u^2$ and $I\le n^6\le2^{b_0}\le m$. So $R\le7R_{\rm in}^6\le R_{\rm in}^7$ and $R^{40}\le R_{\rm in}^{280}\le C_{\rm in}$. Finally $\lfloor v/3\rfloor\ge\lfloor v_{\rm in}/3\rfloor\ge C_{\rm in}$, which gives the claims on hosts.

(d) The proofs of (a) and~(c) use neither~\ref{hlm-D1} nor $h=o(a)$, and they use $S_T$ only in~\ref{hlm-B7} and~\ref{hlm-B8}. As $\log Q(v)=O(h)=o(Y)$, for large $\lambda$ we have $2Q(v)^3\le2^Y$, so $\log(S_T+2Q(v)^3)\le Y+1\le K+1\le v$, since $v\ge C_{\rm in}\ge K^{1024}$; this gives~\ref{hlm-B7}. As in~(a), $\log(B_0^{32}s_g)=O(\log K)$, so $\log(S_T+2Q(v)^3+B_0^{32}s_g)\le\max(Y,O(\log K))+2\le u^\nu-1$, since $u^\nu\ge B_0^4\ge K^8$; with $\ell_g$, $\xi$ and $t_g=2^{u^\nu-1}$ as in~(a), this gives~\ref{hlm-B8}. Finally the first $m$ samples of condition~\ref{hlm-D1} at $2^{2Y}$ are the pair of (DC) at $(2^{2Y},2^{-1024a})$, and $S_T+2Q(v)^3\le2^{Y+1}\le2^{2Y}$.
\end{proof}

\subsection{Seeding the box}\label{app:hlm-seed}

This subsection proves (Seed) with error $2^{-30e}$ under~\ref{hlm-S5}. The coordinates of a box are introduced one at a time. For coordinate $j$ we use one block of a size $d$ for which a single class of $j$ units has probability about $2^{-30b_*}$, and copy it $q$ times. Under the biased law that class is more likely by a factor about $1+\binom j2\theta^2$, and the decision step says the test cannot see this; so it cannot see the $q$ classes either (Lemma~\ref{lem:hlm-seed}). Lemmas~\ref{lem:hlm-seed-block} and~\ref{lem:hlm-seed-gap} give the estimates for one block.

\paragraph{Setup.} Throughout, a schedule satisfies~\ref{hlm-S5}, $v\ge v_{\rm in}$ is a padding with $\log Q(v)=O(h)$, and $\mathcal H$ is a host admissible at $(v,C_{\rm in})$. Either the schedule satisfies~\ref{hlm-S1}--\ref{hlm-S4}, \ref{hlm-D1} and~\ref{hlm-D2} and $S_T$ is a polynomial, or $S_T=2^Y$ and the schedule satisfies the conditions of Lemma~\ref{lem:hlm-sched}(d). So Lemma~\ref{lem:hlm-sched} applies: parts (a)--(c) in the first case, and part~(d), which gives (a), (c) and (DC) at $(2^{2Y},2^{-1024a})$ with $2^{2Y}\ge S_T+2Q(v)^3$, in the second. Fix $2\le j\le J$ and put
\[
d=\Big\lfloor\big(j!\,2^{L(j-1)-30b_*}\big)^{1/j}\Big\rfloor,\qquad\alpha_i=\alpha_i(d)\ (2\le i\le2J).
\]
For a block of $d$ units with uniform coefficients and a fixed matrix, let $Z$ be the number of atoms that occur at least $j$ times, and for $j\le i\le2j$ let $E_i$ be the event that $Z=1$ and that atom occurs exactly $i$ times. For $\mu\in\{0,1\}$ let $\phi_{i,\mu}$ be the probability of $E_i$ when the matrix is drawn in mode $\mu$, and put $\nu_i=\phi_{i,1}-\phi_{i,0}$.

\begin{lemma}[One block]\label{lem:hlm-seed-block}\leanref{lem:hlm-seed-block}
For all large $\lambda$ and every $j$: $2^{L/3}\le d\le2^L$, $\rho_d\le j2^{-L/j}\le2^{-L/(2J)}$, $2^{-31b_*}\le\alpha_j\le2^{-30b_*}$, and $\alpha_{i+1}/\alpha_i\le\rho_d$ for $j\le i<2J$. At every good matrix,
\[
\mathbb E[Z(Z-1)]\le4\alpha_j^2,\qquad\Pr[\max_y\occ_y>2j]\le2^{-L/2},\qquad0\le\mathbb E[N_i]-\Pr[E_i]\le4\alpha_j^2\quad(j\le i\le2j).
\]
\end{lemma}

\begin{proof}
Let $B=(j!\,2^{L(j-1)-30b_*})^{1/j}$. As $j!\le j^j$, $B\le j2^{L(j-1)/j}$, so $\rho_d\le B2^{-L}\le j2^{-L/j}\le J2^{-L/J}\le2^{-L/(2J)}$, since $y2^{-L/y}$ increases in $y$ and $\log J=o(L/J)$. Also $B\ge2^{L/2-15b_*}\ge2^{L/3+1}$, as $b_*=o(L)$, so $d\ge B-1\ge2^{L/3}$. Next $\binom dj\le d^j/j!\le2^{L(j-1)-30b_*}$, and $\binom dj\ge(B-j-1)^j/j!\ge\frac12B^j/j!$, as $j(j+1)\le B/2$. This gives the bounds on $\alpha_j$. Since $d\ge2^{L/3}>2J$ for large $\lambda$, each denominator in the stated range is positive and $\alpha_{i+1}/\alpha_i=(d-i)2^{-L}/(i+1)\le\rho_d$.

At a good matrix $(2^Lq_y)^{2J}\le(1+3\theta)^{2J}\le2$, so $\sum_yq_y^j\le2\cdot2^{-L(j-1)}$. For distinct atoms $y\ne y'$, the pairs of a $j$-set of units with atom $y$ and a disjoint $j$-set with atom $y'$ have probability $q_y^jq_{y'}^j$ each, by Lemma~\ref{lem:hlm-blocks}(i) with $2j\le k$. So $\mathbb E[Z(Z-1)]\le\sum_{y\ne y'}\mathbb E\binom{\occ_y}j\binom{\occ_{y'}}j\le\binom dj^2(\sum_yq_y^j)^2\le4\alpha_j^2$. By Lemma~\ref{lem:hlm-blocks}(vi), $\Pr[\max_y\occ_y>2j]\le2^L(2\rho_d)^{2j+1}$, whose logarithm is at most $L+(2j+1)(1+\log j-L/j)\le-L+O(J\log J)\le-L/2$. Finally $N_i$ equals the indicator of $E_i$ when $Z\le1$, and $N_i\le Z\le Z(Z-1)$ when $Z\ge2$, where $E_i$ fails.
\end{proof}

\begin{lemma}[The gap of one block]\label{lem:hlm-seed-gap}\leanref{lem:hlm-seed-gap}
For all large $\lambda$ and every $j$: $\nu_j\ge\frac12\alpha_j\binom j2\theta^2\ge2^{-34b_*}$ and $\sum_{i=j+1}^{2j}|\nu_i|\le2^{-31e}\nu_j$.
\end{lemma}

\begin{proof}
Let $\mathbf P$ be good of mode $1$ with bias $\beta$ and $\mathbf P'$ good of mode $0$. By Lemma~\ref{lem:hlm-seed-block}, $\Pr[E_i\,|\,\mathbf P]$ is within $4\alpha_j^2$ of $\mathbb E[N_i\,|\,\mathbf P]$, which is within $2^{-100K}$ of $\alpha_iA_i(\mathbf P;d)$ by Lemma~\ref{lem:hlm-occupancy}(i); the same holds for $\mathbf P'$. By Lemma~\ref{lem:hlm-occupancy}(ii) and~(iii), with $\beta^2=\theta^2(1\pm3n^{-30})$,
\[
\Pr[E_i\,|\,\mathbf P]-\Pr[E_i\,|\,\mathbf P']=\alpha_i\tbinom i2\theta^2(1+\epsilon_i)\pm\big(6i\alpha_i2^{-20L}+2^{1-100K}+8\alpha_j^2\big),\qquad|\epsilon_i|\le16\rho_d+6J^2\theta^2+4n^{-30}.
\]
Draw the two matrices independently; a bad one has probability at most $2^{-50L}$ (Lemma~\ref{lem:hlm-atom}), and probabilities lie in $[0,1]$, so $\nu_i$ obeys the same estimate with a further error $2^{1-50L}$. Here $|\epsilon_i|\le1/2$. At $i=j$ the main term is at least $\alpha_j\theta^2\ge2^{-33b_*}$, as $\theta\ge2^{-b_*}$, while the errors are $O(2^{-20L}+\alpha_j^2)=O(2^{-60b_*})$ since $b_*=o(L)$. So $\nu_j\ge\frac12\alpha_j\binom j2\theta^2\ge2^{-34b_*}$.

For $i>j$, $\sum_{i=j+1}^{2j}\alpha_i\le2\alpha_j\rho_d$ by Lemma~\ref{lem:hlm-seed-block}, so
\[
\sum_{i>j}|\nu_i|\le\tfrac32\tbinom{2J}2\theta^2\cdot2\alpha_j\rho_d+J\big(8\alpha_j^2+2^{3-20L}\big).
\]
Dividing by $\nu_j\ge\frac12\alpha_j\theta^2$ gives at most $12J^2\rho_d+32J\alpha_j\theta^{-2}+J2^{4-20L}\alpha_j^{-1}\theta^{-2}$. With $\rho_d\le J2^{-L/J}$, $\alpha_j\theta^{-2}\le2^{-28b_*}$ and $\alpha_j^{-1}\theta^{-2}\le2^{33b_*}$, this is at most $2^{-31e}$, since $31e+3\log J+6\le L/J$ and $31e+\log J+7\le28b_*$ for large $\lambda$ by~\ref{hlm-S5}.
\end{proof}

\paragraph{The seeding map.} Fix a stage, $j$, an integer $W_j\le q<2W_j$ and a matrix $\mathbf P$. The \emph{seeding map} has the following classes: the frozen part and, for $2\le i<j$, $W_i+R_i$ classes of $i$ units, laid out as a run list with prefix $100$; $q$ replicated blocks of $d$ units with matrix $\mathbf P$ and uniform coefficients (Construction~\ref{con:hlm-blocks}), with names $0,\dots,q-1$ in $K-L$ bits; and the remaining units as one-unit classes with prefix $100$. Use the run layout and serial numbering of the batch map in Section~\ref{app:hlm-rec} for the classes outside the blocks. The seeding map uses at most $2J^2U2^{-3L}+2W_jd\le U$ units and at most $2W_j\le2^{K-L}$ names, by~\eqref{eq:hlm-wbounds}.

\begin{lemma}[Seeding]\label{lem:hlm-seed}\leanref{lem:hlm-seed}
For all $\lambda$ beyond a threshold that depends only on the schedule, $v$ and $S_T$, and not on $\mathcal H$: for every test of size at most $S_T$, every stage, every $2\le j\le J$ and every integer $W_j\le q<2W_j$, $|A_{j,q}-A_0|\le2^{-30e}$. So (Seed) holds with $\varepsilon_{\rm seed}=2^{-30e}$.
\end{lemma}

\begin{proof}
The host enters below only through Lemmas~\ref{lem:hlm-sizes}, \ref{lem:hlm-sched}(c) and~\ref{lem:hlm-unsorted} and Corollary~\ref{cor:hlm-canon}, whose bounds hold for every host admissible at $(v,C_{\rm in})$; so the threshold does not depend on $\mathcal H$.
Let $\mathrm{acc}_\mu$ be the acceptance on the obfuscated seeding map with a matrix of mode $\mu$; the host fits it by Lemmas~\ref{lem:hlm-sizes} and~\ref{lem:hlm-sched}(c). The replicated blocks have the same atoms. So on $E_i$ they form $q$ classes of $i$ units and no other class of at least $j$ units, and on $Z=0$ none; in both cases coordinate $v<j$ grows by $qN_v$. For $j\le i\le2j$ the counts in $B_{j-1}+q\one_i$ are feasible, as $2J\cdot2W_j\le U2^{-2L}$.

\emph{Translation.} At a good matrix, $\mathbb E[N_v]\le\sum_y\mathbb E\binom{\occ_y}v\le2\alpha_v$ and $\alpha_v\le(j!)^{v/j}2^{L(1-v/j)}/v!\le j^{j-v}2^{L(1-v/j)}$. With~\eqref{eq:hlm-wbounds} and $q<2W_j$,
\[
\sum_{2\le v<j}\frac{q\,\mathbb E[N_v]}{W_v}\le4\sum_{v<j}\big(j2^{-L/j-100b_*}\big)^{j-v}\le2^{3-100b_*}\le2^{-90b_*}.
\]
Fix the matrix and the block outcome. The lower masks are independent of the block, so by Lemma~\ref{lem:hlm-boxes} removing the shifts $qN_v$ changes the masked count law by at most $\sum_{2\le v<j}qN_v/W_v$ in statistical distance. On $E_i$ the shifted law is compared with the one for $A_{i,q}$, and on $Z=0$ with the one for $A_0$. At a good matrix the expected cost over the block is at most $2^{-90b_*}$ by the displayed bound. Restricting the expectation to $Z=0$ or an event $E_i$ can only decrease it.

\emph{Two modes.} Let $G$ require a good matrix and either $Z=0$ or some $E_i$. On $G$ every class outside the frozen part has at most $2J$ units, so the histogram is that of a count vector of the stage. Including the frozen part, it has at most $K(J+1)+2J+1\le4KJ$ class sizes. The probability of the complement of $G$ is at most $2^{-50L}+4\alpha_j^2+2^{-L/2}$ (Lemmas~\ref{lem:hlm-atom} and~\ref{lem:hlm-seed-block}). Corollary~\ref{cor:hlm-canon} and the expected translation bound give
\[
\Big|\mathrm{acc}_\mu-A_0-\sum_{i=j}^{2j}\phi_{i,\mu}(A_{i,q}-A_0)\Big|\le\varepsilon':=2^{-80K^2}+2^{2-50L}+8\alpha_j^2+2^{1-L/2}+2^{-90b_*}.
\]
Lemma~\ref{lem:hlm-unsorted} with one matrix and Lemma~\ref{lem:hlm-sched}(b), or~(d) in the second case of the setup, give $|\mathrm{acc}_1-\mathrm{acc}_0|\le2^{-1024a}$. Subtracting, $|\sum_i\nu_i(A_{i,q}-A_0)|\le2^{-1024a}+2\varepsilon'$. Isolate $i=j$ and divide by $\nu_j\ge2^{-34b_*}$ (Lemma~\ref{lem:hlm-seed-gap}):
\[
|A_{j,q}-A_0|\le2^{34b_*}\big(2^{-1024a}+2\varepsilon'\big)+\sum_{i>j}\frac{|\nu_i|}{\nu_j}\le2^{34b_*}\big(2^{-1024a}+2\varepsilon'\big)+2^{-31e}.
\]
Here $\alpha_j^2\le2^{-60b_*}$, so $2^{34b_*}\varepsilon'\le2^{5-26b_*}$, and $2^{34b_*-1024a}\le2^{-1000a}$. As $e=o(b_*)$ by~\ref{hlm-S5}, the total is at most $2^{-30e}$. The last claim is the remark after (Seed) in Definition~\ref{def:hlm-hyp}.
\end{proof}

\subsection{The general lemma}\label{app:hlm-general}

We collect the previous subsections into the hiding comparison for every form whose map seeds frequencies into an integer box.

\begin{lemma}[The hiding comparison for box forms]\label{lem:hlm-box}\leanref{lem:hlm-box}
Let a schedule satisfy~\ref{hlm-S1}--\ref{hlm-S5}, \ref{hlm-D1} and~\ref{hlm-D2}. Let $v\ge v_{\rm in}$ be a padding with $\log Q(v)=O(h)$, and let $\tau$ be a uniform tape of Construction~\ref{con:hlm-maps}, with the generator $g_u$ of Lemma~\ref{lem:hlm-doubling}. For every polynomial $t$ there is $\lambda_t$, depending only on the schedule, $v$ and $t$, such that for every $\lambda\ge\lambda_t$, every host $\mathcal H$ admissible at $(v,C_{\rm in})$ and every test of size at most $t(\lambda)$, the test distinguishes $\Ov_v(\mathcal H[\Cl^{\rm hon}_\tau])$ from $\Ov_v(\mathcal H[\Cl^{\rm cmp}_\tau])$ with advantage at most
\[
K\big(J2^{-30e}+2^{-980a}+4\cdot2^{-80K^2}\big)\le2^{-3e}.
\]
In particular, if $\log Q(v_{\rm in})=O(h)$, this holds for the identity host at $v=v_{\rm in}$, that is, for the serialized obfuscations of the typed paddings of the two clear maps. Condition~\ref{hlm-S5} enters only through Lemma~\ref{lem:hlm-seed}: the conclusion also holds when~\ref{hlm-S5} is replaced by any condition under which, for every polynomial $t$, beyond a threshold that depends only on the schedule, $v$ and $t$, $|A_{j,q}-A_0|\le2^{-30e}$ for every host admissible at $(v,C_{\rm in})$, every test of size at most $t(\lambda)$, every stage, every $2\le j\le J$ and every $W_j\le q<2W_j$.
\end{lemma}

\begin{proof}
Put $S_T=t(\lambda)$, and let $\lambda_t$ be the largest of the thresholds of Lemma~\ref{lem:hlm-sched} and of Lemma~\ref{lem:hlm-seed} or the replacing condition; it depends only on the schedule, $v$ and $t$. Fix $\lambda\ge\lambda_t$ and a host $\mathcal H$ admissible at $(v,C_{\rm in})$. Lemma~\ref{lem:hlm-sched} shows that we have a box schedule with~\ref{hlm-B1}--\ref{hlm-B8} and~\ref{hlm-G1}--\ref{hlm-G3}, that (DC) holds at $(2^{120a},2^{-1024a})$ with $2^{120a}\ge S_T+2Q(v)^3$, and that $\mathcal H$ is admissible at $(v,R^{40})$. Lemma~\ref{lem:hlm-grid-rep} gives (Rep) for the assignment that gives each direction its own matrix. Lemma~\ref{lem:hlm-seed}, or the replacing condition, gives (Seed) with $\varepsilon_{\rm seed}=2^{-30e}$ by the remark in Definition~\ref{def:hlm-hyp}. Lemma~\ref{lem:hlm-general} bounds the advantage by $2\cdot2^{-80K^2}+K(J2^{-30e}+2^{-980a})$, which is at most the displayed bound, and that is at most $2^{-3e}$ by~\ref{hlm-B3} and~\ref{hlm-B4}. The identity host is admissible at $(v_{\rm in},C_{\rm in})$ by Lemma~\ref{lem:hlm-sched}(c).
\end{proof}

The same bound holds against larger tests when~\ref{hlm-D1} holds for correspondingly larger tests.

\begin{corollary}[Tests of size $2^Y$]\label{cor:hlm-box-large}\leanref{cor:hlm-box-large}
Let $Y$ be a function of $\lambda$ with $h=o(Y)$ and $Y\le K$. Let a schedule satisfy~\ref{hlm-S1}--\ref{hlm-S5} without the condition $h=o(a)$ of~\ref{hlm-S4}, condition~\ref{hlm-D2}, and condition~\ref{hlm-D1} with $2^{120a}$ replaced by $2^{2Y}$; condition~\ref{hlm-D1} itself is not assumed. Let $v\ge v_{\rm in}$ be a padding with $\log Q(v)=O(h)$, and let $\tau$ be a uniform tape of Construction~\ref{con:hlm-maps}, with the generator $g_u$ of Lemma~\ref{lem:hlm-doubling}. There is $\lambda_Y$, depending only on the schedule, $v$ and $Y$, such that for every $\lambda\ge\lambda_Y$, every host $\mathcal H$ admissible at $(v,C_{\rm in})$ and every test of size at most $2^Y$, the test distinguishes $\Ov_v(\mathcal H[\Cl^{\rm hon}_\tau])$ from $\Ov_v(\mathcal H[\Cl^{\rm cmp}_\tau])$ with advantage at most
\[
K\big(J2^{-30e}+2^{-980a}+4\cdot2^{-80K^2}\big)\le2^{-3e}.
\]
This also holds when~\ref{hlm-S5} is replaced by any condition under which, beyond a threshold that depends only on the schedule, $v$ and $Y$, $|A_{j,q}-A_0|\le2^{-30e}$ for every host admissible at $(v,C_{\rm in})$, every test of size at most $2^Y$, every stage, every $2\le j\le J$ and every $W_j\le q<2W_j$.
\end{corollary}

\begin{proof}
Put $S_T=2^Y$, and let $\lambda_Y$ be the largest of the thresholds of Lemma~\ref{lem:hlm-sched}(d) and of Lemma~\ref{lem:hlm-seed} or the replacing condition; it depends only on the schedule, $v$ and $Y$. Fix $\lambda\ge\lambda_Y$ and a host $\mathcal H$ admissible at $(v,C_{\rm in})$. Lemma~\ref{lem:hlm-sched}(d) shows that we have a box schedule with~\ref{hlm-B1}--\ref{hlm-B8} and~\ref{hlm-G1}--\ref{hlm-G3}, that (DC) holds at $(2^{2Y},2^{-1024a})$ with $2^{2Y}\ge S_T+2Q(v)^3$, and that $\mathcal H$ is admissible at $(v,R^{40})$. Lemma~\ref{lem:hlm-grid-rep} gives (Rep) for the assignment that gives each direction its own matrix. Lemma~\ref{lem:hlm-seed}, in the second case of its setup, or the replacing condition, gives (Seed) with $\varepsilon_{\rm seed}=2^{-30e}$ by the remark in Definition~\ref{def:hlm-hyp}. Lemma~\ref{lem:hlm-general} holds for every test bound $S_T$; it bounds the advantage by $2\cdot2^{-80K^2}+K(J2^{-30e}+2^{-980a})$, which is at most the displayed bound, and that is at most $2^{-3e}$ by~\ref{hlm-B3} and~\ref{hlm-B4}.
\end{proof}

\begin{remark}[Written clear maps]\label{rem:hlm-written}\leanref{rem:hlm-written}
The key generators of Constructions~\ref{con:f1-map} and~\ref{con:f2-map} obfuscate the circuits they write, not $\Cl^{\rm hon}_\tau$ and $\Cl^{\rm cmp}_\tau$. Let $P$ and $P'$ be circuits with $K+1$ inputs and $K+4$ outputs, each of total size at most $C_{\rm in}$, that compute the same functions as $\Cl^{\rm hon}_\tau$ and $\Cl^{\rm cmp}_\tau$ for the tape $\tau$; by the paragraph after Construction~\ref{con:hlm-maps}, the written maps are such circuits once their total size is at most $C_{\rm in}$. Beyond the thresholds of Lemma~\ref{lem:hlm-box} and Corollary~\ref{cor:hlm-box-large}, for every host $\mathcal H$ admissible at $(v,C_{\rm in})$, the circuits $\mathcal H[P]$ and $\mathcal H[\Cl^{\rm hon}_\tau]$ fit $v$, have the same numbers of inputs and outputs, and compute the same function. So by (Obf-eq), for each tape and hence for a uniform tape, every test of size at most $2^v$ has gap at most $2^{1-v}$ between $\Ov_v(\mathcal H[P])$ and $\Ov_v(\mathcal H[\Cl^{\rm hon}_\tau])$; the same holds for $P'$ and $\Cl^{\rm cmp}_\tau$. There, the tests of Lemma~\ref{lem:hlm-box} and Corollary~\ref{cor:hlm-box-large} have size at most $2^v$ by~\ref{hlm-B7}, their proofs give the bound $2\cdot2^{-80K^2}+K(J2^{-30e}+2^{-980a})$, and $2\cdot2^{1-v}\le2\cdot2^{-80K^2}$. Hence their displayed bounds also hold between $\Ov_v(\mathcal H[P])$ and $\Ov_v(\mathcal H[P'])$, with the same thresholds.
\end{remark}

\subsection{The form of row 1}\label{app:hlm-row1}

We now take the form of Definition~\ref{def:fam1}(a), row~1 of Table~\ref{tab:forms}, with the schedule of Section~\ref{sec:f1-params}: $n=2^{s_0j_0}$, $p=n^{-\delta}$, $e=hb$, $b_0=B_*\log n$ and $a=\lfloor H_X(n)/1024\rfloor$. The auxiliary dimension is the dimension $\uP$ of Section~\ref{sec:f1-map}, the least element of the set of dimensions $\{2^{s_0j}:j\ge64\}$ with $\uP^{\nu}\ge B_0^4$, where $\nu=(1-\delta)/2$, and $p_u=\uP^{-\delta}$. Then~\eqref{eq:hlm-vin} is the padding $v$ of~\eqref{eq:f1-v} in case (a), with $R_{\rm in}$ and $C_{\rm in}$ the numbers $R$ and $\Ccl$ there.

\begin{lemma}[The schedule of row 1]\label{lem:hlm-row1-sched}\leanref{lem:hlm-row1-sched}
This schedule satisfies~\ref{hlm-S1}--\ref{hlm-S5}, \ref{hlm-D1} and~\ref{hlm-D2}, and $\log Q(v_{\rm in})=O(h)$.
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{lem:f1-sched}(a), $hb^5\le n^{1-\delta}<2^{s_0-r_0}hb^5$, $\log n=\Theta(b)$ and $a=\Theta(hb^4)$; also $\log K=O(b)$, $K\ge n$ and $L/J=\Theta(a/\log n)=\Theta(hb^3)$.

\emph{The bias.} Let $t=\lceil100L/b_0\rceil$. For $x\le1/2$, $x\le-\ln(1-x)\le x+x^2$, so $-\ln\theta$ lies between $2pt$ and $2pt(1+2p)$. Hence $b_*=\Theta(n^{1-\delta}/\log n)=\Theta(a)$, and $n^c\theta\to0$ for each fixed $c$. More precisely $b_*\le(1+o(1))\frac{200}{\ln2}\cdot\frac{n^{1-\delta}}{B_*\log n}$ and $a\ge(1-o(1))\frac{\kappa n^{1-\delta}}{1024\log n}$, so $b_*/a\le(1+o(1))\,2^{18.2}/(\kappa B_*)\le2^{-35.5}$, as $\kappa B_*\ge2^{54}$.

\ref{hlm-S1}: $a\le\kappa n^{1-\delta}=o(L)$, $(\log n)^2=\Theta(b^2)=o(a)$, and $2^{b_0}=n^{B_*}\ge n^{90}$.
\ref{hlm-S2}: $J\le4K/a+1=O(n/(hb^3))$, so $J\log K=o(L)$; $\log K=O(b)=o(hb^3)$; $J+2\le n$ and $I\le n^6$.
\ref{hlm-S3}: $b_*<2^{-35}a$, and $100Jb_*\le100(4K/a+1)2^{-35}a<K/2^{25}$.
\ref{hlm-S4}: $h\le n\le K$; $h=o(a)$; $\log K=O(b)=o(hb)$; $e=hb\le n=o(r)$; $64hb\le a$.
\ref{hlm-S5}: $\log K+e=O(hb)=o(hb^3)$, and $L/J=\Theta(hb^3)=o(b_*)$.

\emph{Decision bounds.} Definition~\ref{def:fam1}(a) holds for each fixed integer $d$. At $d=B_*+2$ it gives, for large $n$, the bound of~\ref{hlm-D1} on $n^{B_*+2}\ge\max(m,8n)$ samples, since $m=t2^{b_0}\le n^{B_*+1}$, $2^{H_X(n)}\ge2^{120a}$ and $2^{-H_X(n)}\le2^{-1024a}$. A test on a prefix is a test on all samples that ignores the others, with the same size, as in the proof of Lemma~\ref{lem:f1-prefix}. At $d=2$ and dimension $\uP$ it gives~\ref{hlm-D2} in the same way, since $H_X(u)\ge u^\nu$ for large $u$ by Lemma~\ref{lem:f1-prefix}. The rate $p_u=2^{-r_0j}$ has $64\le r_0j\le \uP$. By minimality $\uP^\nu<2^{s_0}B_0^4$ (or $\uP=2^{64s_0}$), so $\log \uP=O(\log K)$.

\emph{The padding.} $Q(v)=(v+2)^{B_O}$ and $\log v_{\rm in}=O(\log R_{\rm in})$, with $\log m\le(B_*+1)\log n$ and $\log \uP=O(b)$. So $\log Q(v_{\rm in})=O(b)=O(h)$.
\end{proof}

\begin{lemma}[The hiding comparison for the form of row 1]\label{lem:hlm-1a}\leanref{lem:hlm-1a}
Let $X$ be the form of Definition~\ref{def:fam1}(a), with the parameters of Section~\ref{sec:f1-params}, the map $\Pi_X$ of Construction~\ref{con:f1-map}, and its padding $v$ of~\eqref{eq:f1-v}. For every polynomial $t$ and all large $\lambda$, every test of size at most $t(\lambda)$ distinguishes the key $\mk$ of $\MGen(1^\lambda)$, with $V$ discarded, from the key of $\tMGen(1^\lambda)$ with advantage at most $2^{-3e}$. The same bound holds for $\Ov_v(\mathcal H[P_\tau])$ against $\Ov_v(\mathcal H[P^\circ_\tau])$, for every host $\mathcal H$ admissible at $(v,\Ccl)$ and a uniform tape $\tau$.
\end{lemma}

\begin{proof}
For all large $\lambda$ the parameter conditions that the algorithms of Construction~\ref{con:f1-map} test hold. Then the key of $\MGen$ is $\Ser_{Q(v)}(\Obf(1^v,\widehat{P_\tau}))$ with a uniform tape and uniform coins, that is $\Ov_v(P_\tau)$, and the key of $\tMGen$ is $\Ov_v(P^\circ_\tau)$. By the paragraph after Construction~\ref{con:hlm-maps}, $P_\tau$ and $P^\circ_\tau$ compute the same functions as the clear maps of Construction~\ref{con:hlm-maps} with the generator $g_{\uP}$, the masks written with $\log W_j$ bits are uniform on $[0,W_j)$, and by Lemma~\ref{lem:f1-size} both have total size at most $\Ccl=C_{\rm in}$. The predicate does not enter. By Lemma~\ref{lem:hlm-row1-sched}, Lemma~\ref{lem:hlm-box} applies at $v=v_{\rm in}$, with the identity host for the keys and with $\mathcal H$ for the second claim, and Remark~\ref{rem:hlm-written} carries its bound to $P_\tau$ and $P^\circ_\tau$.
\end{proof}

\providecommand{\Ser}{\mathsf{Ser}}

\subsection{The other forms whose maps fill an integer box}\label{sec:hlm-b}

Lemma~\ref{lem:hlm-box} and Corollary~\ref{cor:hlm-box-large} give the hiding comparison for a schedule of Definition~\ref{def:hlm-schedule} that satisfies~\ref{hlm-S1}--\ref{hlm-S5}, \ref{hlm-D1} and~\ref{hlm-D2}, at every padding $v\ge v_{\rm in}$ with $\log Q(v)=O(h)$ and for every host admissible at $(v,C_{\rm in})$. In this subsection and the following ones we apply them to the forms of rows 2, 3, 4 and~6 of Table~\ref{tab:forms}, that is, to Definitions~\ref{def:fam1}(b), \ref{def:fam1}(c), \ref{def:fam2}(a) and~\ref{def:fam2}(c). For each form we write out the schedule of its map, show that it is a schedule in the sense of Definition~\ref{def:hlm-schedule} and that it meets each condition there, and derive~\ref{hlm-D1} and~\ref{hlm-D2} from the form's LPN statement. Three points need more than a computation with parameters.
\begin{enumerate}[label=(\alph*)]
\item \emph{Seeding.} In the forms of rows 4 and~6, and in the third schedule of row~2, the error exponent $e$ is larger than $L/J$, and~\ref{hlm-S5} fails. The seeding step of Lemma~\ref{lem:hlm-seed} uses blocks of one width, and the classes larger than the one being seeded disturb it by a fraction about $2^{-L/J}$ of the main effect. Section~\ref{sec:hlm-b-seed} proves the bound of that step under another condition, \ref{hlmb-S5p}, with $\log n+1$ integer widths and polynomial interpolation. The last sentences of Lemma~\ref{lem:hlm-box} and of Corollary~\ref{cor:hlm-box-large} then give the comparison with~\ref{hlmb-S5p} in place of~\ref{hlm-S5}.
\item \emph{Tests of size $2^{Y_\star}$.} The form of row~4 has $a=\Theta(h)$, so the condition $h=o(a)$ of~\ref{hlm-S4} fails. Its comparison holds against tests of size $2^{Y_\star}$, which exceeds every polynomial, by Corollary~\ref{cor:hlm-box-large}.
\item \emph{Decision comparisons.} Each form gives~\ref{hlm-D1} and~\ref{hlm-D2} from its own LPN statement, at rows 4 and~6 through the grouping of samples of Lemma~\ref{lem:grouping}.
\end{enumerate}
The padding of row~3, which must hold whole hosts and has a quasi-polynomial serialization, needs nothing beyond Lemma~\ref{lem:hlm-box}, which allows every padding $v\ge v_{\rm in}$ with $\log Q(v)=O(h)$ and every host admissible at $(v,C_{\rm in})$. Throughout, $L=n+1$, and $K$, $r$, $J$, $I$, $t$, $m$, $\theta$, $b_*$, $B_0$, $R_{\rm in}$, $C_{\rm in}$ and $v_{\rm in}$ are the quantities of Definitions~\ref{def:hlm-par} and~\ref{def:hlm-schedule}.

\subsection{Seeding with several integer widths}\label{sec:hlm-b-seed}

This subsection proves the bound $|A_{j,q}-A_0|\le2^{-30e}$ of Lemma~\ref{lem:hlm-seed} under the following condition, which holds where~\ref{hlm-S5} fails:
\begin{enumerate}[label=(S5$'$),ref=(S5$'$)]
\item\label{hlmb-S5p} $(\log n)^2=o(b_*)$, and $3e\le2b_*$ and $64Jb_*\le(\log n+1)L$ for all large $\lambda$.
\end{enumerate}
At one width, the effect on the test of a class of each size $i$ between $j$ and $2j$ is an unknown number $a_i$, the same at every width, while the probability of such a class is, up to small errors, an explicit polynomial in the width. Lemma~\ref{lem:hlm-int-widths} sets $\log n+1$ widths and collects the counting estimates at one width. Lemma~\ref{lem:hlm-int-moments} bounds the moments that enter, and Lemma~\ref{lem:hlm-int-one} gives the inequality that one decision step yields at one width. Lemma~\ref{lem:hlm-seed-int} combines the inequalities at all widths by interpolation, which isolates $a_j$.

\paragraph{Setup.} We work in the setup of Section~\ref{app:hlm-seed}, in either of its two cases, with~\ref{hlmb-S5p} in place of~\ref{hlm-S5}. So $v\ge v_{\rm in}$ is a padding with $\log Q(v)=O(h)$ and $\mathcal H$ is a host admissible at $(v,C_{\rm in})$; either the schedule satisfies~\ref{hlm-S1}--\ref{hlm-S4}, \ref{hlm-D1} and~\ref{hlm-D2} and $S_T$ is a polynomial, or $S_T=2^Y$ and the schedule satisfies the conditions of Lemma~\ref{lem:hlm-sched}(d). Lemma~\ref{lem:hlm-sched} does not involve~\ref{hlm-S5}, so it applies as there. For all large $\lambda$ we have a box schedule with~\ref{hlm-B1}--\ref{hlm-B8}, the host is admissible at $(v,R^{40})$, and (DC) holds at $(S_{\rm dec},2^{-1024a})$ with $S_{\rm dec}\ge S_T+2Q(v)^3$, where $S_{\rm dec}=2^{120a}$ in the first case and $S_{\rm dec}=2^{2Y}$ in the second. In both cases~\ref{hlm-S1}--\ref{hlm-S3} hold.

Fix a test $T$ of size at most $S_T$, a stage, a step $2\le j\le J$ and an integer $W_j\le q<2W_j$, and let $A_0$ and $A_{i,q}$, for $j\le i\le2j$, be as in Definition~\ref{def:hlm-hyp}. Put $a_i=A_{i,q}-A_0\in[-1,1]$. We must show $|a_j|\le2^{-30e}$. For an integer $d$ with $2^{L/3}\le d\le2^L$, the \emph{seeding map at width $d$} is the seeding map of Section~\ref{app:hlm-seed} with blocks of $d$ units in place of the width fixed there. For a block of $d$ units we use $\occ_y$, $N_i$, $Z$ and $E_i$ as in Section~\ref{app:hlm-seed}. For $\mu\in\{0,1\}$ let $\phi_{i,\mu}(d)$ be the probability of $E_i$ when the matrix is drawn in mode $\mu$, and put $\nu_i(d)=\phi_{i,1}(d)-\phi_{i,0}(d)$. Put $\rho_d=d2^{-L}$ and $\alpha_\ell(d)=\binom d\ell2^{-L(\ell-1)}$ for every $\ell\ge1$, as in~\eqref{eq:hlm-occ}. Good matrices are those of Definition~\ref{def:hlm-atoms}; on a good matrix of either mode every $q_y\le(1+3\theta)2^{-L}$.

The widths are chosen so that one class of size $j$ has probability about $2^{-30b_*}$ and the widths differ by a fixed fraction of their size. The next lemma sets them and collects the estimates at one width.

\begin{lemma}[the widths]\label{lem:hlm-int-widths}\leanref{lem:hlm-int-widths}
In the setup above, let $R_*=\log n$ and put
\[
 B^\star=\bigl(j!\,2^{L(j-1)-30b_*}\bigr)^{1/j},\qquad
 d'_l=\Bigl\lfloor B^\star\Bigl(1-\frac{l}{2J(R_*+1)}\Bigr)\Bigr\rfloor\quad(0\le l\le R_*).
\]
For all large $\lambda$, for every $j$ and $l$, the width $d=d'_l$ satisfies:
\begin{enumerate}[label=(\alph*)]
\item $2^{L/3}\le d\le B^\star\le2^L$ and $\rho_d\le j2^{-L/j}\le2^{-L/(2J)}$;
\item $2^{-31b_*}\le\alpha_j(d)\le2^{-30b_*}$;
\item $|d'_l-d'_{l'}|\ge B^\star/(4J(R_*+1))$ for $l\ne l'$;
\end{enumerate}
and at every good matrix, for a block of width $d$ with uniform coefficients:
\begin{enumerate}[label=(\alph*),resume]
\item $\mathbb E[Z(Z-1)]\le4\alpha_j(d)^2$, $\Pr[\max_y\occ_y>2j]\le2^{-L/2}$, and $0\le\mathbb E[N_i]-\Pr[E_i]\le4\alpha_j(d)^2$ for $j\le i\le2j$;
\item $\sum_{2\le v<j}q\,\mathbb E[N_v]/W_v\le2^{-90b_*}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $(j-1)/j\ge1/2$ and $j\ge2$, $B^\star\ge2^{L/2-15b_*}\ge2^{L/3+2}$ for large $\lambda$, since $b_*<a=o(L)$ by \ref{hlm-S3} and~\ref{hlm-S1}. The factor in $d'_l$ is at least $1/2$, so $d\ge B^\star/2-1\ge2^{L/3}$. As $j!\le j^j$, $B^\star\le j2^{L(j-1)/j}$, so $\rho_d\le B^\star2^{-L}\le j2^{-L/j}$. The function $y\mapsto y2^{-L/y}$ increases, so $j2^{-L/j}\le J2^{-L/J}\le2^{-L/(2J)}\le1$, the second inequality because $\log J\le\log K=o(L/J)$ by~\ref{hlm-S2}. In particular $B^\star\le2^L$.

(b) Writing $\binom dj=(d^j/j!)\prod_{v<j}(1-v/d)$ gives $\alpha_j(d)/2^{-30b_*}=(d/B^\star)^j\prod_{v<j}(1-v/d)$. Both factors are at most $1$. Since $d\ge B^\star(1-1/(2J))-1$, the first is at least $1-j/(2J)-j/B^\star\ge1/3$, and the second is at least $1-J^2/d\ge2/3$ because $J\le n$. Thus $\alpha_j(d)\ge\frac29 2^{-30b_*}\ge2^{-31b_*}$.

(c) Before the floors, consecutive values differ by $B^\star/(2J(R_*+1))\ge4$, since $J(R_*+1)\le n(\log n+1)$. Each floor moves a value by less than $1$.

(d) At a good matrix, $(2^Lq_y)^{2J+1}\le(1+3\theta)^{2J+1}\le2$ for large $\lambda$, since $n\theta\to0$ by~\ref{hlm-S1} and $J\le n$. So $\sum_yq_y^l\le2\cdot2^{-L(l-1)}$ for $l\le2J+1$. The variable $Z(Z-1)$ counts ordered pairs of distinct atoms with at least $j$ occurrences each. Choosing $j$ occurrences of each gives two disjoint sets of $j$ units, so by $2j$-wise independence (Lemma~\ref{lem:hlm-blocks}(i)) $\mathbb E[Z(Z-1)]\le\binom dj^2(\sum_yq_y^j)^2\le4\alpha_j(d)^2$. By Lemma~\ref{lem:hlm-blocks}(vi) with $J'=2j<8K$,
\[
 \Pr[\max_y\occ_y>2j]\le\binom d{2j+1}\sum_yq_y^{2j+1}\le2^L(2\rho_d)^{2j+1}\le2^{L-(2j+1)(L/j-1-\log J)}\le2^{-L/2},
\]
since $L-(2j+1)L/j\le-L$ and $3J(1+\log J)=o(L)$ by~\ref{hlm-S2}. On $\{Z\le1\}$ we have $N_i=\mathbf 1_{E_i}$, and on $\{Z\ge2\}$ the event $E_i$ fails while $0\le N_i\le Z\le Z(Z-1)$; this gives the last claim.

(e) For $v<j$, $N_v\le\sum_y\binom{\occ_y}v$, so by Lemma~\ref{lem:hlm-blocks}(iv)
\[
 \mathbb E[N_v]\le\binom dv\sum_yq_y^v\le\frac{2(B^\star)^v2^{-L(v-1)}}{v!}\le\frac{2(j!)^{v/j}}{v!}2^{L(1-v/j)}\le2j^{j-v}2^{L(1-v/j)},
\]
using $(j!)^{v/j}\le j!$ and $j!/v!\le j^{j-v}$. With $q<2W_j$ and~\eqref{eq:hlm-wbounds}, $q\,\mathbb E[N_v]/W_v\le4(j2^{-L/j}2^{-100b_*})^{j-v}$. As $j2^{-L/j}\le1/2$ by~(a), the sum over $v$ is at most $4\cdot2^{-100b_*}\le2^{-90b_*}$.
\end{proof}

The two matrices in the next lemma are compared on a common good event. Their moments do not involve the width; this is what allows the widths to be combined.

\begin{lemma}[the moments]\label{lem:hlm-int-moments}\leanref{lem:hlm-int-moments}
In the setup above, let $\mathbf P^1$ and $\mathbf P^0$ be independent matrices of modes $1$ and $0$, let $\mathcal G$ be the event that both are good, and for every integer $\ell\ge1$ put
\[
 \mu_\ell=\mathbb E\Bigl[\mathbf 1_{\mathcal G}\,2^{-L}\sum_y\bigl((2^Lq_y(\mathbf P^1))^\ell-(2^Lq_y(\mathbf P^0))^\ell\bigr)\Bigr].
\]
For all large $\lambda$, $\mu_j\ge\frac12\binom j2\theta^2$ for $2\le j\le J$, and $|\mu_{j+k'}|\le4\cdot2^{k'}$ for $k'\ge0$. Neither $\mu_\ell$ nor $a_i$ depends on the width.
\end{lemma}

\begin{proof}
Fix good values of both matrices. Replace each $2^Lq_y$ by its ideal value: $1$ for $\mathbf P^0$, and $1+\beta$ or $1-\beta$, each on $2^n$ atoms, for $\mathbf P^1$ (Definition~\ref{def:hlm-atoms}). On $[0,1+3\theta]$ the derivative of $y^j$ is at most $j(1+3\theta)^{j-1}\le2j$, so this changes the normalized difference by at most $4j2^{-20L}$. The ideal difference is
\[
 \tfrac12\bigl((1+\beta)^j+(1-\beta)^j\bigr)-1\ge\binom j2\beta^2\ge\binom j2(1-n^{-30})^2\theta^2 .
\]
Since $\theta\ge2^{-b_*}$, $b_*=o(L)$, and $\Pr[\mathcal G]\ge1-2\cdot2^{-50L}$ by Lemma~\ref{lem:hlm-atom}, the expectation is at least $\frac12\binom j2\theta^2$. For the upper bound, on $\mathcal G$ every normalized density lies in $[0,1+3\theta]$, and $(1+3\theta)^{j+k'}\le(1+3\theta)^j2^{k'}\le2\cdot2^{k'}$. So each of the two normalized sums lies in $[0,2\cdot2^{k'}]$.

The laws of the matrices and of the selector do not involve the width, so neither does $\mu_\ell$. The numbers $A_0$ and $A_{i,q}$ are defined in Definition~\ref{def:hlm-hyp} from the box law alone, without blocks, so $a_i$ does not involve the width either.
\end{proof}

At one width, one decision step bounds a signed combination of the effects $a_i$, with coefficients that are explicit in the moments $\mu_\ell$. This is the next lemma.

\begin{lemma}[one width]\label{lem:hlm-int-one}\leanref{lem:hlm-int-one}
In the setup above, for all large $\lambda$ and every width $d=d'_l$ of Lemma~\ref{lem:hlm-int-widths},
\begin{equation}\label{eq:hlm-int-ineq}
 \Bigl|\sum_{i=j}^{2j}a_i\sum_{\ell=i}^{d}(-1)^{\ell-i}\binom\ell i\alpha_\ell(d)\mu_\ell\Bigr|\le2^{-58b_*}.
\end{equation}
The proof uses Lemma~\ref{lem:hlm-unsorted} once, with one matrix, against the test $T$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:hlm-sizes} covers the seeding map at width $d$, since its proof uses only that a block has at most $2^L$ units; so the host fits it. The map uses at most $2J^2U2^{-3L}+2W_jd\le U$ units, as there. The proof of Lemma~\ref{lem:hlm-seed}, up to the inequality obtained by subtracting the two modes, uses besides~\ref{hlm-B1}--\ref{hlm-B8} and (DC) only the bounds of Lemma~\ref{lem:hlm-seed-block} on $Z$, $\max_y\occ_y$ and $N_i$ and the translation estimate. At width $d$, Lemma~\ref{lem:hlm-int-widths}(d) and~(e) give the same bounds with $\alpha_j(d)$ in place of $\alpha_j$. So that part of the proof gives, with $\mathrm{acc}_\mu$ the acceptance of $T$ on the obfuscated seeding map at width $d$ with a matrix of mode $\mu$,
\[
 \Bigl|\mathrm{acc}_\mu-A_0-\sum_{i=j}^{2j}\phi_{i,\mu}(d)a_i\Bigr|\le\varepsilon'(d):=2^{-80K^2}+2^{2-50L}+8\alpha_j(d)^2+2^{1-L/2}+2^{-90b_*},
\]
and, by Lemma~\ref{lem:hlm-unsorted} with one matrix and (DC) at $(S_{\rm dec},2^{-1024a})$, $|\mathrm{acc}_1-\mathrm{acc}_0|\le2^{-1024a}$. Hence
\begin{equation}\label{eq:hlm-int-nu}
 \Bigl|\sum_{i=j}^{2j}\nu_i(d)a_i\Bigr|\le2^{-1024a}+2\varepsilon'(d).
\end{equation}
Now take $\mathbf P^1$, $\mathbf P^0$ and $\mathcal G$ as in Lemma~\ref{lem:hlm-int-moments}, so that $\nu_i(d)=\mathbb E\bigl[\Pr[E_i\mid\mathbf P^1]-\Pr[E_i\mid\mathbf P^0]\bigr]$. On $\mathcal G$, $\Pr[E_i\mid\mathbf P^\mu]$ is within $4\alpha_j(d)^2$ of $\mathbb E[N_i\mid\mathbf P^\mu]$ by Lemma~\ref{lem:hlm-int-widths}(d), which is within $2^{-100K}$ of $\alpha_i(d)A_i(\mathbf P^\mu;d)=\sum_y\binom diq_y^i(1-q_y)^{d-i}$ by Lemma~\ref{lem:hlm-occupancy}(i). Expanding $(1-q_y)^{d-i}$ and using $\binom di\binom{d-i}{\ell-i}=\binom d\ell\binom\ell i$,
\begin{equation}\label{eq:hlm-int-expand}
 \sum_y\binom diq_y^i(1-q_y)^{d-i}=\sum_{\ell=i}^d(-1)^{\ell-i}\binom\ell i\,\alpha_\ell(d)\,2^{-L}\sum_y(2^Lq_y)^\ell .
\end{equation}
Off $\mathcal G$, of probability at most $2^{1-50L}$, the two probabilities differ by at most $1$. So $\nu_i(d)$ equals $\sum_{\ell=i}^d(-1)^{\ell-i}\binom\ell i\alpha_\ell(d)\mu_\ell$ up to $8\alpha_j(d)^2+2^{1-100K}+2^{1-50L}$. With~\eqref{eq:hlm-int-nu}, $|a_i|\le1$ and $j+1$ values of $i$, the left side of~\eqref{eq:hlm-int-ineq} is at most
\[
 2^{-1024a}+2\varepsilon'(d)+(j+1)\bigl(8\alpha_j(d)^2+2^{1-100K}+2^{1-50L}\bigr).
\]
By Lemma~\ref{lem:hlm-int-widths}(b), the terms in $\alpha_j(d)^2$ total at most $(8J+24)2^{-60b_*}\le2^{-59b_*}$, as $\log J\le\log n=o(b_*)$ by~\ref{hlmb-S5p}. The other terms total at most $2^{-80b_*}$ for large $\lambda$, because $b_*<2^{-35}a$ by~\ref{hlm-S3} and $a=o(L)$ by~\ref{hlm-S1}.
\end{proof}

We now remove the classes larger than $j$. Dividing~\eqref{eq:hlm-int-ineq} by $\alpha_j(d)$ turns its left side into a polynomial in $d$ of degree about $R_*$, up to a small tail, whose value at $d=j$ is $\mu_ja_j$. Interpolation at the $R_*+1$ widths recovers that value.

\begin{lemma}[seeding by interpolation]\label{lem:hlm-seed-int}\leanref{lem:hlm-seed-int}
In the setup above, for all $\lambda$ beyond a threshold that depends only on the schedule, $v$ and $S_T$, and not on the host: for every test of size at most $S_T$, every stage, every $2\le j\le J$ and every integer $W_j\le q<2W_j$,
\[
 |A_{j,q}-A_0|\le2^{-20b_*}\le2^{-30e}.
\]
The bound is a combination of the $\log n+1$ inequalities of Lemma~\ref{lem:hlm-int-one}, with total weight at most $2^{34b_*}$. Consequently the conclusion of Lemma~\ref{lem:hlm-box} holds for every schedule that satisfies its conditions with~\ref{hlmb-S5p} in place of~\ref{hlm-S5}, and so does the conclusion of Corollary~\ref{cor:hlm-box-large}.
\end{lemma}

\begin{proof}
Divide~\eqref{eq:hlm-int-ineq} at $d=d'_l$ by $\alpha_j(d)\ge2^{-31b_*}$; the right side becomes at most $2^{-27b_*}$. In the left side, collect the coefficient of $\mu_{j+k'}$ for $k'\ge0$. From $\binom d\ell\binom\ell j=\binom dj\binom{d-j}{\ell-j}$ we get $\alpha_{j+k'}(d)/\alpha_j(d)=2^{-Lk'}\binom{d-j}{k'}/\binom{j+k'}j$. So the coefficient is $2^{-Lk'}\binom{d-j}{k'}c'_{k'}$, where
\[
 c'_{k'}=\sum_{i=j}^{\min(2j,j+k')}(-1)^{j+k'-i}\frac{\binom{j+k'}i}{\binom{j+k'}j}a_i,\qquad |c'_{k'}|\le\sum_{i}\binom{k'}{i-j}\le2^{k'},
\]
because $\binom{j+k'}i/\binom{j+k'}j=\binom{k'}{i-j}/\binom ij$ for $i\ge j$. Define
\[
 \Phi(z)=\sum_{k'=0}^{R_*}\mu_{j+k'}\,2^{-Lk'}\binom{z-j}{k'}c'_{k'},
\]
where $\binom{z-j}{k'}$ is the polynomial $(z-j)(z-j-1)\cdots(z-j-k'+1)/k'!$. It has degree at most $R_*$, it does not depend on $d$ by Lemma~\ref{lem:hlm-int-moments}, and $\Phi(j)=\mu_jc'_0=\mu_ja_j$.

At $d=d'_l$ all terms with $k'\le R_*$ occur, as $d\ge2^{L/3}>j+R_*$. Each term with $k'>R_*$ is at most $4(4\rho_d)^{k'}$ in absolute value, by Lemma~\ref{lem:hlm-int-moments} and $2^{-Lk'}\binom{d-j}{k'}\le\rho_d^{k'}$. Since $4\rho_d\le4J2^{-L/J}\le2^{-L/(2J)}$ by Lemma~\ref{lem:hlm-int-widths}(a) and~\ref{hlm-S2}, and $(R_*+1)L/(2J)\ge32b_*$ by~\ref{hlmb-S5p},
\begin{equation}\label{eq:hlm-int-tail}
 \sum_{k'>R_*}4(4\rho_d)^{k'}\le8\cdot2^{-(R_*+1)L/(2J)}\le2^{-29b_*}.
\end{equation}
Hence $|\Phi(d'_l)|\le2^{-27b_*}+2^{-29b_*}\le2^{-26b_*}$ for every $l$.

The widths $d'_0,\dots,d'_{R_*}$ are distinct integers, so Lagrange interpolation gives
\[
 \Phi(j)=\sum_{l=0}^{R_*}\omega_l\Phi(d'_l),\qquad \omega_l=\prod_{i\ne l}\frac{j-d'_i}{d'_l-d'_i}.
\]
By Lemma~\ref{lem:hlm-int-widths}, $0<d'_i-j\le B^\star$ and $|d'_l-d'_i|\ge B^\star/(4J(R_*+1))$, so $\sum_l|\omega_l|\le(R_*+1)(4J(R_*+1))^{R_*}=2^{O((\log n)^2)}=2^{o(b_*)}$, using $J\le n$ and~\ref{hlmb-S5p}. Thus $|\mu_ja_j|\le2^{-26b_*+o(b_*)}$. As $\mu_j\ge\frac12\theta^2\ge2^{-2b_*-1}$ by Lemma~\ref{lem:hlm-int-moments},
\[
 |a_j|\le2^{-24b_*+1+o(b_*)}\le2^{-20b_*}\le2^{-30e},
\]
the last by $3e\le2b_*$. The $l$-th inequality enters with weight $|\omega_l|/(\mu_j\alpha_j(d'_l))\le2^{33b_*+1}|\omega_l|$, so the total weight is at most $2^{34b_*}$.

The threshold on $\lambda$ in these estimates depends on none of the test, the stage, $j$ and $q$, nor on the host, which enters only as in the proof of Lemma~\ref{lem:hlm-seed}, and the test enters only through Lemma~\ref{lem:hlm-int-one}, which holds for every test of size at most $S_T$. In the first case of the setup $S_T$ is any polynomial, and the bound is the replacing condition in the last sentence of Lemma~\ref{lem:hlm-box}. In the second case $S_T=2^Y$, and it is the replacing condition in the last sentence of Corollary~\ref{cor:hlm-box-large}.
\end{proof}

\subsection{The form of row 2}\label{sec:hlm-b-1b}

The form of row~2 (Definition~\ref{def:fam1}(b)) has three schedules for its sample count, and its map is that of Construction~\ref{con:f1-map} at the parameters of Section~\ref{sec:f1-params}. In the third schedule the error exponent exceeds $L/J$, so~\ref{hlm-S5} fails there; we use~\ref{hlmb-S5p}, which holds in all three.

\begin{lemma}[the schedule of row 2]\label{lem:hlm-1b-sched}\leanref{lem:hlm-1b-sched}
Fix a rational $\delta=r_0/s_0\in(0,1)$ in lowest terms and one schedule $g$ among: (i) $g(N)=\lceil N^\tau\rceil$ for a rational $0<\tau<(1-\delta)/2$; (ii) $g(N)=\lceil x(N)^d\rceil$ for a rational $d>1$; (iii) $g(N)=\lceil N^{(1-\delta)/2}/f(N)\rceil$; here $x(N)=\lceil\log N\rceil$ and $f(N)=\max\{1,\lceil\log x(N)\rceil\}$. Put $H(N)=\lfloor2^{64}N^{1-\delta}/g(N)\rfloor$, so that the form is $\LPNt{N^{-\delta}}{2^{g}}{2^{H}}{2^{-H}}$. Take the schedule of Section~\ref{sec:f1-params}: $b=\lceil\log(h+2)\rceil$; $j_0$ the least $j\ge64$ with $g(2^{s_0j})\ge\max(4,h)$ and $H(2^{s_0j})\ge2^{20}$; $n=2^{s_0j_0}$; $p=n^{-\delta}$; $e=hb$ in (i), (ii) and $e=hf(n)$ in (iii); $a=\lfloor H(n)/1024\rfloor$; $b_0=\lfloor g(n)/2\rfloor$. The auxiliary dimension is $u=\uP$ of Section~\ref{sec:f1-map}, the least $2^{s_0j'}$ with $j'\ge64$ and $u^\nu\ge B_0^4$, where $\nu=(1-\delta)/4$, with the rate $p_u=u^{-\delta}$. The padding $v$ is that of~\eqref{eq:f1-v} in case~(b), and $Q(v)=(v+2)^{B_O}$. Then for all large $\lambda$:
\begin{enumerate}[label=(\alph*)]
\item $g(n)=\Theta(h)$, $\log n=o(h)$, and $\max(m,8n)\le2^{g(n)}$;
\item this is a schedule of Definition~\ref{def:hlm-schedule}: $n$ and $p\le1/4$ are powers of two, $p_u=2^{-d_u}$ with $16\le d_u\le u$, $\nu\in(0,1]$ is a constant with $u^\nu\ge B_0^4$, and $\log u=O(\log K)$;
\item \ref{hlm-S1}--\ref{hlm-S4} and~\ref{hlmb-S5p} hold;
\item $v\ge v_{\rm in}$ and $\log Q(v)=O(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $x_n=\log n=s_0j_0$. (a) Along $N=2^{s_0j}$ each $g$ tends to infinity. The ratio of its values at consecutive $j$ tends to $2^{s_0\tau}$ in~(i), to $1$ in~(ii) and to $2^{(s_0-r_0)/2}$ in~(iii), since there $f$ grows by at most one per step. So it is at most a constant $c_g$ for large $j$, and $H(2^{s_0j})\ge2^{20}$ for all large $j$. By the minimality of $j_0$, $g(n)\ge h>g(2^{s_0(j_0-1)})\ge g(n)/c_g$. Hence $\log n=\Theta(\log h)$ in (i) and~(iii), and $\log n=\Theta(h^{1/d})$ in~(ii), so $\log n=o(h)$. Also $b_0\ge h/3$, $t\le101n$, $\log m\le b_0+\log(101n)\le g(n)$ and $8n\le2^{g(n)}$.

(b) $n=2^{s_0j_0}$, $p=2^{-r_0j_0}\le1/4$, and $p_u=2^{-d_u}$ with $d_u=r_0j'$, so $64\le d_u\le s_0j'\le u$. By the minimality of $j'$, either $j'=64$ or $u^\nu<2^{s_0\nu}B_0^4$; in both cases $\log u=O(\log K)$.

(c) In each schedule $g(n)\le2n^{(1-\delta)/2}$, so $H(n)\ge2^{62}n^{(1-\delta)/2}$, while $H(n)\le2^{64}n^{1-\delta}$. Hence $(\log n)^2=o(a)$ and $a=o(L)$. Next, $e=o(a)$. In (i) and~(ii), $e=O(g(n)\log n)$, and $H(n)/g(n)\ge2^{63}n^{1-\delta}/g(n)^2$ is at least a fixed positive power of $n$, because $2\tau<1-\delta$ in~(i). In~(iii), $H(n)/g(n)\ge2^{63}f(n)^2$ and $e\le g(n)f(n)$. So $64e\le a$ and $h=o(a)$. As $K=2^{14}L(x_n+1)$, $J\sim2^{16}L(x_n+1)/a$ and $L/J\sim a/(2^{16}(x_n+1))$. So $\log K=O(x_n)=o(L/J)$ and $J\log K=o(L)$; $J=O(n^{(1+\delta)/2}x_n)$ gives $J+2\le n$ and $I\le n^6$. Further $\log K=O(\log n)=o(h)$, so $\log K=o(e)$. Also $e=O(h\log h)$, while $r\ge n\ge h^2$ in each schedule (in~(i) as $1/\tau>2$, in~(iii) as $n^{(1-\delta)/2}\ge g(n)$), so $e=o(r)$; and $h\le K$. Since $b_0\sim g(n)/2$, $t\sim200n/g(n)$, and $2p\le-\ln(1-2p)\le2p/(1-2p)$ with $p\to0$, we get $b_*\sim(400/\ln2)\,n^{1-\delta}/g(n)$. With $a\sim2^{54}n^{1-\delta}/g(n)$, $b_*/a\to400/(2^{54}\ln2)<2^{-44}$. So $b_*<2^{-35}a$, $100Jb_*\le100(4K/a+1)2^{-44}a<K/2^{25}$, and $n^c\theta\le n^c2^{1-b_*}\to0$; and $2^{b_0}\ge n^{90}$ as $b_0\ge h/3$ and $\log n=o(h)$. This gives \ref{hlm-S1}--\ref{hlm-S4}. Since $b_*=\Theta(a)$, $(\log n)^2=o(b_*)$ and $3e\le2b_*$. Finally $(x_n+1)L/J\sim a/2^{16}\ge2^{19}b_*$, so $64Jb_*\le(\log n+1)L$.

(d) The number $R$ of~\eqref{eq:f1-v} is at least $R_{\rm in}$, since $\lambda\ge h$; so $v\ge v_{\rm in}$. All terms of $R$ are polynomial in $\lambda$ by~(a), and so are $v$ and $Q(v)$; thus $\log Q(v)=O(\log\lambda)=O(h)$.
\end{proof}

Both decision comparisons of row~2 come from its LPN statement by keeping a prefix of the samples.

\begin{lemma}[decision comparisons of row 2]\label{lem:hlm-1b-dec}\leanref{lem:hlm-1b-dec}
Under the form of row~2, for all large $\lambda$ the schedule of Lemma~\ref{lem:hlm-1b-sched} satisfies \ref{hlm-D1} and~\ref{hlm-D2}.
\end{lemma}

\begin{proof}
A test on a prefix of $m'\le M$ samples is a test on $M$ samples that ignores the others, of the same size. On a prefix, both laws are exactly the laws with $m'$ samples, since the rows and errors are independent and the secret is common. So $\LPNt{p}{M}{T}{\varepsilon}$ at a dimension gives advantage at most $\varepsilon$ against size $T$ on every prefix. At dimension $n$, every prefix in~\ref{hlm-D1} has at most $2^{g(n)}$ samples by Lemma~\ref{lem:hlm-1b-sched}(a), and the form gives advantage at most $2^{-H(n)}\le2^{-1024a}$ against size $2^{H(n)}\ge2^{120a}$. At dimension $u$, which tends to infinity with $\lambda$, at the rate $p_u=u^{-\delta}$, we have $u^2\le2^{g(u)}$ as $g(u)/\log u\to\infty$, and $H(u)\ge2^{62}u^{(1-\delta)/2}\ge u^\nu$, which gives~\ref{hlm-D2}.
\end{proof}

\begin{lemma}[hiding comparison for the form of row 2]\label{lem:hlm-1b}\leanref{lem:hlm-1b}
Assume the form of row~2 of Table~\ref{tab:forms} (Definition~\ref{def:fam1}(b)) at one of its schedules (i), (ii), (iii), and an obfuscator as in Theorem~\ref{thm:F1}(iii). Let the map be that of Construction~\ref{con:f1-map}, with the parameters of Lemma~\ref{lem:hlm-1b-sched} and its padding $v$. Then for every polynomial bound on the size of tests, for all large $\lambda$, every such test has advantage at most $2^{-3e}$ between the key $\mk$ produced by $\MGen$, with $V$ discarded, and the key produced by $\tMGen$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:hlm-1b-sched} and~\ref{lem:hlm-1b-dec}, the schedule satisfies \ref{hlm-S1}--\ref{hlm-S4}, \ref{hlmb-S5p}, \ref{hlm-D1} and~\ref{hlm-D2}, and the padding satisfies $v\ge v_{\rm in}$ and $\log Q(v)=O(h)$. By Lemma~\ref{lem:hlm-seed-int}, in the first case of its setup, Lemma~\ref{lem:hlm-box} applies with~\ref{hlmb-S5p} in place of~\ref{hlm-S5}, at the padding $v$ and with the identity host, which is admissible at $(v,C_{\rm in})$ by Lemma~\ref{lem:hlm-sched}(c). As in the proof of Lemma~\ref{lem:hlm-1a}, for all large $\lambda$ the parameter conditions that the algorithms of Construction~\ref{con:f1-map} test hold. The written maps $P_\tau$ and $P^\circ_\tau$ have total size at most $\Ccl$, and $3\Ccl\le v$ (Lemma~\ref{lem:f1-size}). The clear maps $\Cl^{\rm hon}_\tau$ and $\Cl^{\rm cmp}_\tau$ of Construction~\ref{con:hlm-maps}, with the generator $g_{\uP}$, have total size at most $R^{40}\le C_{\rm in}\le\lfloor v/3\rfloor$ (Lemmas~\ref{lem:hlm-sizes} and~\ref{lem:hlm-sched}(c)). So all four fit $v$, and all have $K+1$ inputs and $K+4$ outputs. By the paragraph after Construction~\ref{con:hlm-maps}, $P_\tau$ and $\Cl^{\rm hon}_\tau$ compute the same function, and so do $P^\circ_\tau$ and $\Cl^{\rm cmp}_\tau$. So (Obf-eq), with the identity host, for each tape and hence for a uniform tape $\tau$, replaces the keys $\Ov_v(P_\tau)$ and $\Ov_v(P^\circ_\tau)$ of $\MGen$ and $\tMGen$ by $\Ov_v(\Cl^{\rm hon}_\tau)$ and $\Ov_v(\Cl^{\rm cmp}_\tau)$, at cost $2^{1-v}$ on each side against tests of size at most $2^v$. So the advantage is at most the bound of Lemma~\ref{lem:hlm-box} plus $2^{2-v}$, which is at most $2^{-3e}$ for large $\lambda$, since $\log K=o(e)$ and $v\ge K^{1024}$.
\end{proof}

\subsection{The form of row 3}\label{sec:hlm-b-1c}

The form of row~3 (Definition~\ref{def:fam1}(c)) has constant noise and a sample count $2^{G}$, where $G$ is a power of $\log N$ or slightly larger. Its seeding step is that of Lemma~\ref{lem:hlm-seed}, since~\ref{hlm-S5} holds. Its padding must hold whole hosts, and its serialization length is quasi-polynomial; Lemma~\ref{lem:hlm-box} allows both.

\begin{lemma}[the schedule of row 3]\label{lem:hlm-1c-sched}\leanref{lem:hlm-1c-sched}
Fix $p=2^{-16}$ and one count function, either
\[
 G(N)=x(N)^{\max(2,\lceil\log x(N)\rceil)}\qquad\text{or}\qquad G(N)=x(N)^d,
\]
the latter for one integer $d\ge2$ with $d>A_*$, the sample exponent of Hypothesis~\ref{hyp:O2}; here $x(N)=\lceil\log N\rceil$. Put $H(N)=\lfloor2^{64}N/G(N)\rfloor$, so that the form is $\LPNt{2^{-16}}{2^{G}}{2^{H}}{2^{-H}}$. Take the schedule of Section~\ref{sec:f1-params}: $b=\lceil\log(h+2)\rceil$; $e=hb$; $n=2^{x}$ with $x=\lceil\log(h^4)\rceil$; $a=\lfloor H(n)/1024\rfloor$; $b_0=\lfloor G(n)/2\rfloor$. The auxiliary dimension is $u=\uP=B_0^8$, with $\nu=1/2$ and the rate $p_u=2^{-16}$. The padding $v$ is that of~\eqref{eq:f1-v} in case~(c), and $Q(v)=2^{B_O\lceil\log(v+2)\rceil^{B_O}}$. Then for all large $\lambda$:
\begin{enumerate}[label=(\alph*)]
\item $x=\Theta(\log h)$, $x^2\le G(n)=h^{o(1)}$, and $\max(m,8n)\le2^{G(n)}$;
\item this is a schedule of Definition~\ref{def:hlm-schedule}: $n$ and $p\le1/4$ are powers of two, $p_u=2^{-d_u}$ with $d_u=16\le u$, $u^\nu=B_0^4$, and $\log u=8\log B_0=O(\log K)$;
\item \ref{hlm-S1}--\ref{hlm-S5} hold;
\item $v\ge v_{\rm in}$, $\log v=O(b_0)$, and $\log Q(v)=o(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $h^4\le n<2h^4$, so $x=\Theta(\log h)$, and either choice gives $x^2\le G(n)\le2^{O((\log x)^2)}=h^{o(1)}$. Then $\log m\le b_0+\log(101n)\le G(n)$ and $8n\le2^{G(n)}$.

(b) This is immediate from the definitions, as $B_0=2^{20}(K+1)^2$.

(c) Write $g=G(n)$. Then $a\sim2^{54}n/g\ge h^{4-o(1)}$, so $(\log n)^2+e=o(a)$, $h=o(a)$, $64e\le a$, and $a=o(L)$ as $g\to\infty$. Next $K\sim2^{14}nx$, $J\sim4K/a\sim2^{-38}gx=h^{o(1)}$ and $L/J\sim2^{38}n/(gx)\ge h^{4-o(1)}$. Hence $J\log K+e=o(L/J)$, $J+2\le n$, $I\le n^6$, $\log K=O(\log h)=o(e)$, $e=o(r)$ as $r\ge n$, and $h\le K$. Since $b_0\sim g/2\ge x^2/3$, $2^{b_0}\ge n^{90}$ and $t\sim200n/g$. With $\kappa=-\log(1-2^{-15})\in(0,1)$, $b_*\sim\kappa t\sim200\kappa n/g$, so $b_*/a\to200\kappa/2^{54}<2^{-35}$. This gives $b_*<2^{-35}a$ and, as for row~2, $100Jb_*<K/2^{25}$. Further $(L/J)/b_*\sim2^{38}/(200\kappa x)\to0$, so $L/J=o(b_*)$, and $n^c\theta\to0$ as $b_*\ge h^{4-o(1)}$.

(d) In~\eqref{eq:f1-v}, $v=(\bar W+\bar W^8+\Ccl)^{40}$ with $\Ccl=C_{\rm in}$, since $R=R_{\rm in}$ in case~(c). The terms of $\bar W$ are polynomial in $h$, the tape length by $\bmap\le2\ell_{\rm st}(u)+K^2J$, so $\log(\bar W+\bar W^8)=O(\log h)=O(x)=o(b_0)$. In $R_{\rm in}$ the term $m$ has $\log m\le b_0+O(x)$ and the others are polynomial in $h$, so $\log C_{\rm in}=O(b_0)$. Hence $\log v=O(b_0)$, and $\log Q(v)=O(b_0^{B_O})=o(h)$ as $b_0\le G(n)=h^{o(1)}$. Finally $v\ge C_{\rm in}^{40}\ge(C_{\rm in}+2)^4=v_{\rm in}$.
\end{proof}

\begin{lemma}[decision comparisons of row 3]\label{lem:hlm-1c-dec}\leanref{lem:hlm-1c-dec}
Under the form of row~3, for all large $\lambda$ the schedule of Lemma~\ref{lem:hlm-1c-sched} satisfies \ref{hlm-D1} and~\ref{hlm-D2}.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:hlm-1b-dec}, the form gives advantage at most $2^{-H(N)}$ against size $2^{H(N)}$ on every prefix of at most $2^{G(N)}$ samples, for all large $N$, at the rate $2^{-16}$. At $N=n$ the prefixes of~\ref{hlm-D1} qualify by Lemma~\ref{lem:hlm-1c-sched}(a), and $2^{-H(n)}\le2^{-1024a}$, $2^{H(n)}\ge2^{120a}$. At $N=u$, which tends to infinity with $\lambda$, $u^2\le2^{G(u)}$ because $G(u)\ge x(u)^2\ge2x(u)$, and $H(u)\ge\sqrt u=u^\nu$ because $G(u)=2^{O((\log\log u)^2)}$.
\end{proof}

The comparison of row~3 is stated both for the key alone and for every admissible host at the padding of~\eqref{eq:f1-v}. No other padding is claimed.

\begin{lemma}[hiding comparison for the form of row 3]\label{lem:hlm-1c}\leanref{lem:hlm-1c}
Assume the form of row~3 of Table~\ref{tab:forms} (Definition~\ref{def:fam1}(c)) and an obfuscator as in Theorem~\ref{thm:F1}(iii), with $Q(v)=2^{B_O\lceil\log(v+2)\rceil^{B_O}}$. Let the map be that of Construction~\ref{con:f1-map}, with the parameters of Lemma~\ref{lem:hlm-1c-sched} and the padding $v$ of~\eqref{eq:f1-v}, and let $P_\tau$ and $P^\circ_\tau$ be its honest and comparison clear maps on a tape $\tau$. For every polynomial $t$ there is $\lambda_t$, depending only on $t$, the schedule and $v$, such that for all $\lambda\ge\lambda_t$:
\begin{enumerate}[label=(\alph*)]
\item every test of size at most $t(\lambda)$ has advantage at most $2^{-3e}$ between the key $\mk$ produced by $\MGen$, with $V$ discarded, and the key produced by $\tMGen$;
\item for every host $\mathcal H$ admissible at $(v,C_{\rm in})$ (Definition~\ref{def:hlm-hosts}) and side data $\sigma$ fixed independently of the tape and of the obfuscator's coins, every test of size at most $t(\lambda)$ given $(\Ov_v(\mathcal H[P]),\sigma)$ has advantage at most $2^{-3e}$ between $P=P_\tau$ and $P=P^\circ_\tau$, each on a uniform tape. The same holds for a host and side data drawn independently of the tape and of the obfuscator's coins.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:hlm-1c-sched} and~\ref{lem:hlm-1c-dec}, the schedule satisfies \ref{hlm-S1}--\ref{hlm-S5}, \ref{hlm-D1} and~\ref{hlm-D2}, and the padding satisfies $v\ge v_{\rm in}$ and $\log Q(v)=o(h)$. So Lemma~\ref{lem:hlm-box} applies at the padding $v$, with one threshold for every host admissible at $(v,C_{\rm in})$, which depends only on $t$, the schedule and $v$. As in the proof of Lemma~\ref{lem:hlm-1a}, for all large $\lambda$ the parameter conditions that the algorithms of Construction~\ref{con:f1-map} test hold. The written maps $P_\tau$ and $P^\circ_\tau$ have total size at most $\Ccl$ (Lemma~\ref{lem:f1-size}), and $\Ccl=C_{\rm in}$, since in case~(c) the quantity $R$ of Section~\ref{sec:f1-map} is $R_{\rm in}$. By the paragraph after Construction~\ref{con:hlm-maps} and Remark~\ref{rem:hlm-written}, $\mathcal H[P_\tau]$ and $\mathcal H[\Cl^{\rm hon}_\tau]$, with $\Cl^{\rm hon}_\tau$ of Construction~\ref{con:hlm-maps} and the generator $g_{\uP}$, compute the same function, have the same numbers of inputs and outputs and fit $v$, and so do $\mathcal H[P^\circ_\tau]$ and $\mathcal H[\Cl^{\rm cmp}_\tau]$. So one step of (Obf-eq) on each side, at cost $2^{1-v}$, carries Lemma~\ref{lem:hlm-box} over to $P_\tau$ and $P^\circ_\tau$. The total, the bound of Lemma~\ref{lem:hlm-box} plus $2^{2-v}$, is at most $2^{-3e}$ for large $\lambda$, since $\log K=o(e)$ and $v\ge K^{1024}$. This gives~(b) for a fixed host without side data. Side data fixed independently of the tape and of the obfuscator's coins are fixed as advice (Section~\ref{app:hlm-setup}), and for a random host and side data independent of both we average the bound, which the common threshold allows. For~(a), the identity host is admissible at $(v,C_{\rm in})$ by Lemma~\ref{lem:hlm-sched}(c), and with it the two laws of~(b) are those of the keys of $\MGen$ and $\tMGen$.
\end{proof}

\subsection{The form of row 4}\label{sec:hlm-b-2a}

The form of row~4 (Definition~\ref{def:fam2}(a)) has $a=\Theta(h)$, and its map is that of Construction~\ref{con:f2-map} at the parameters of Section~\ref{sec:f2-params}. The internal error of the map is $\eta_{\rm int}=2^{-10h}$, so the schedule takes $h$ as its parameter $e$, and the comparison is against tests of size $2^{Y_\star}$. The index length $hq_\parallel$ of Section~\ref{sec:f2-params} plays no role here.

\begin{lemma}[the schedule of row 4]\label{lem:hlm-2a-sched}\leanref{lem:hlm-2a-sched}
Fix a rational $\delta=r_0/s_0\in(0,1)$ in lowest terms, put $\alpha_0=(1-\delta)/2$ and $H(N)=\lceil2^{72}N^{\alpha_0}\rceil$, and fix a nondecreasing unbounded positive integer function $\rho$ computable in time polynomial in $N$, so that the form is $\LPNt{N^{-\delta}}{2^{H}}{2^{\rho(N)H}}{1-2^{-H}}$. Take the schedule of Section~\ref{sec:f2-params}: $j_0$ the least $j\ge64$ with $2^{(s_0-r_0)j}\ge h$; $n=2^{2s_0j_0}$; $p=n^{-\delta}$; $a=2^{60}n^{\alpha_0}$; $b_0=\lfloor n^{\alpha_0}/2\rfloor$; and $h$ as the parameter $e$. The auxiliary dimension is $u=u_{\rm aux}$, the least $2^{s_0j'}$ with $j'\ge64$ and $u^\nu\ge B_0^4$, where $\nu=(1-\delta)/4$, with the rate $p_u=u^{-\delta}$. The padding is $v=(C+2)^4$, with $C$ the bound $C_{\rm in}$ of Section~\ref{sec:f2-params}, which has $\lambda$ in place of $h$; $Q(v)=(v+2)^{B_O}$; and $Y_\star=H(n)\min(h,\lfloor\sqrt{\rho(n)}\rfloor)$. Then for all large $\lambda$:
\begin{enumerate}[label=(\alph*)]
\item $h\le n^{\alpha_0}<2^{s_0-r_0}h$, $a=2^{60}n^{\alpha_0}\ge2^{60}h$, $H(n)=4096a$, $\log m=O(h)$, and $8n\le m$;
\item this is a schedule of Definition~\ref{def:hlm-schedule}, as in Lemma~\ref{lem:hlm-1b-sched}(b);
\item \ref{hlm-S1}--\ref{hlm-S3} hold, and~\ref{hlm-S4} holds with $e=h$ except for its condition $h=o(a)$: $h\le K$, $\log K=o(h)$, $h=o(r)$ and $64h\le a$;
\item \ref{hlmb-S5p} holds with $e=h$;
\item $h=o(Y_\star)$ and $Y_\star\le K$;
\item $v\ge v_{\rm in}$ and $\log Q(v)=O(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the minimality of $j_0$, $2^{(s_0-r_0)(j_0-1)}<h\le2^{(s_0-r_0)j_0}=n^{\alpha_0}$. So $n=\Theta(h^{1/\alpha_0})$ and $\log n=\Theta(\log h)$. As $n^{\alpha_0}$ is an even integer, $H(n)=2^{72}n^{\alpha_0}=4096a$ and $b_0=n^{\alpha_0}/2$. Then $\log m\le b_0+\log(101n)=O(h)$, and $m\ge2^{b_0}\ge8n$.

(b) As there, with $n=2^{2s_0j_0}$ and $p=2^{-2r_0j_0}$.

(c) $a=\Theta(h)$ and $K=\Theta(n\log n)$ with $n\ge h^{1/\alpha_0}$ and $\alpha_0<1/2$. So $a=o(L)$, $(\log n)^2=o(a)$, $2^{b_0}\ge n^{90}$, $h\le K$, $\log K=O(\log h)=o(h)$ and $h=o(r)$; also $64h\le a$ by~(a). As for row~2, $J\sim4K/a$ and $L/J\sim a/(2^{16}(\log n+1))$. Hence $\log K=o(L/J)$, $J\log K=o(L)$, $J+2\le n$ and $I\le n^6$. Further $t\sim200n^{1-\alpha_0}$, so $-\log\theta\sim400n^{1-\alpha_0-\delta}/\ln2=(400/\ln2)\,n^{\alpha_0}$, as $1-\delta=2\alpha_0$. So $b_*/a\to400/(2^{60}\ln2)<2^{-50}$, which gives \ref{hlm-S3} and $n^c\theta\to0$.

(d) $b_*\sim(400/\ln2)n^{\alpha_0}\ge576h$, so $3h\le2b_*$; $(\log n)^2=o(b_*)$; and $(\log n+1)L/J\sim a/2^{16}\ge2^{19}b_*$.

(e) $\min(h,\lfloor\sqrt{\rho(n)}\rfloor)$ tends to infinity, because $\rho$ is unbounded and nondecreasing. So $Y_\star/h\ge2^{72}\min(h,\lfloor\sqrt{\rho(n)}\rfloor)\to\infty$. Also $Y_\star\le2^{72}n^{\alpha_0}h\le2^{72}n^{2\alpha_0}=o(n)$, and $n\le K$.

(f) As in Lemma~\ref{lem:hlm-1b-sched}(d), using~(a).
\end{proof}

The decision comparisons of row~4 need the grouping of samples, since the form bounds the advantage only by $1-2^{-H}$.

\begin{lemma}[decision comparisons of row 4]\label{lem:hlm-2a-dec}\leanref{lem:hlm-2a-dec}
Under the form of row~4, for all large $\lambda$ the schedule of Lemma~\ref{lem:hlm-2a-sched} satisfies \ref{hlm-D1} with $2^{120a}$ replaced by $2^{2Y_\star}$, and~\ref{hlm-D2}.
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:grouping}, with $c_\oplus\le12$, to a prefix of $m'$ samples in place of its $m$. At $N=n$, take $M=2^{H(n)}$, $m'\le\max(m,8n)$, $t=2^{2Y_\star}$, $\beta=2^{-1024a}=2^{-H(n)/4}$, $\gamma=2^{-H(n)}$ and $S=2^{\rho(n)H(n)}$. By Lemma~\ref{lem:hlm-2a-sched}(a), $\log\max(m,8n)\le n^{\alpha_0}/2+O(\log n)=2^{-73}H(n)+O(\log n)$. So $m'\le M$ and $R=\lfloor M/m'\rfloor\ge2^{H(n)-2^{-72}H(n)}$, hence $\log(R\beta^2/2)\ge H(n)/4$, and $R\beta^2/2\ge(H(n)+1)\ln2=\ln(2/\gamma)$. With $w=H(n)+1$, $Rt+c_\oplus M(n+4w)\le2^{H(n)+2Y_\star+1}\le2^{3Y_\star}$, as $Y_\star\ge2H(n)$ for large $\lambda$; and $3Y_\star\le3H(n)\sqrt{\rho(n)}\le\rho(n)H(n)$ once $\rho(n)\ge9$. The form gives advantage at most $1-\gamma$ against size $S$ on $M$ samples, so every test of size at most $2^{2Y_\star}$ has advantage at most $2^{-1024a}$ on every prefix in~\ref{hlm-D1}.

At $N=u$, which tends to infinity with $\lambda$, at the rate $p_u=u^{-\delta}$, take $M=2^{H(u)}$, $m'\le u^2$, $t=2^{u^\nu}$, $\beta=2^{-u^\nu}$, $\gamma=2^{-H(u)}$ and $S=2^{\rho(u)H(u)}$. As $H(u)\ge2^{72}u^{\alpha_0}=2^{72}u^{2\nu}$, $\log(R\beta^2/2)\ge H(u)-2\log u-2u^\nu-2\ge H(u)/2$, so $R\beta^2/2\ge\ln(2/\gamma)$; and $Rt+c_\oplus M(u+4w)\le2^{H(u)+u^\nu+1}\le2^{2H(u)}\le S$ once $\rho(u)\ge2$. This gives~\ref{hlm-D2}.
\end{proof}

\begin{lemma}[hiding comparison for the form of row 4]\label{lem:hlm-2a}\leanref{lem:hlm-2a}
Assume the form of row~4 of Table~\ref{tab:forms} (Definition~\ref{def:fam2}(a)) and an obfuscator as in Theorem~\ref{thm:F2}(iii). Let the map be that of Construction~\ref{con:f2-map}, with the parameters of Lemma~\ref{lem:hlm-2a-sched} and its padding $v$, as in Lemma~\ref{lem:f2-host}. Then for all large $\lambda$, every test of size at most $2^{Y_\star}$ has advantage at most $2^{-3h}$ between the key $\mk$ produced by $\MGen$, with $V$ discarded, and the key produced by $\tMGen$.
\end{lemma}

\begin{proof}
We apply Corollary~\ref{cor:hlm-box-large} with $Y=Y_\star$, the schedule with $e=h$, and the identity host. Its hypotheses hold by Lemma~\ref{lem:hlm-2a-sched}: $h=o(Y_\star)$ and $Y_\star\le K$ by~(e); \ref{hlm-S1}--\ref{hlm-S4} without $h=o(a)$ by~(c); $v\ge v_{\rm in}$ and $\log Q(v)=O(h)$ by~(f). Lemma~\ref{lem:hlm-2a-dec} gives~\ref{hlm-D2} and~\ref{hlm-D1} at $2^{2Y_\star}$, and the identity host is admissible at $(v,C_{\rm in})$ by Lemma~\ref{lem:hlm-sched}(d). In place of~\ref{hlm-S5}, \ref{hlmb-S5p} holds by~(d), and Lemma~\ref{lem:hlm-seed-int}, in the second case of its setup, gives the replacing condition of the corollary for tests of size at most $2^{Y_\star}$. For all large $\lambda$ the guards of Construction~\ref{con:f2-map} pass. The paragraph after Construction~\ref{con:hlm-maps} identifies the clear maps of Construction~\ref{con:f2-map} with those of Construction~\ref{con:hlm-maps} for this schedule, with $\varpi=\eta_{\rm int}$ and the generator $g_{u_{\rm aux}}$. The written maps $P_\tau$ and $P^{\rm trap}_\tau$ have total size at most the bound $C$ of Lemma~\ref{lem:hlm-2a-sched} (Lemma~\ref{lem:f2-size}), and $3C\le48C\le v$ (Lemma~\ref{lem:f2-pad}). The clear maps $\Cl^{\rm hon}_\tau$ and $\Cl^{\rm cmp}_\tau$ have total size at most $R^{40}\le C_{\rm in}\le\lfloor v/3\rfloor$ (Lemmas~\ref{lem:hlm-sizes} and~\ref{lem:hlm-sched}(d)). So all four fit $v$, all have $K+1$ inputs and $K+4$ outputs, and by the identification above $P_\tau$ and $\Cl^{\rm hon}_\tau$ compute the same function, and so do $P^{\rm trap}_\tau$ and $\Cl^{\rm cmp}_\tau$. So (Obf-eq), with the identity host, for each tape and hence for a uniform tape, replaces the keys $\Ov_v(P_\tau)$ and $\Ov_v(P^{\rm trap}_\tau)$ of $\MGen$ and $\tMGen$ by $\Ov_v(\Cl^{\rm hon}_\tau)$ and $\Ov_v(\Cl^{\rm cmp}_\tau)$, at cost $2^{1-v}$ on each side against tests of size at most $2^{Y_\star}\le2^v$. So the advantage is at most $K(J2^{-30h}+2^{-980a}+4\cdot2^{-80K^2})+2^{2-v}\le2^{-3h}$ for large $\lambda$, since $\log K=o(h)$.
\end{proof}

\subsection{The form of row 6}\label{sec:hlm-b-2c}

The form of row~6 (Definition~\ref{def:fam2}(c)) takes a slowly growing function $F$. Its number of samples is $2^{\hat H}$ with $\hat H=\lceil2^{72}N^{(1-\delta)/2}F\rceil$, and its size bound is $2^{\hat H+\hat H'}$ with $\hat H'=\lceil2^{69}N^{(1-\delta)/2}\sqrt F\rceil$; these are $H$ and $H'$ of Table~\ref{tab:forms}. The map is that of Construction~\ref{con:f2-map} at the parameters of Section~\ref{sec:f2-params}. It uses a shorter prefix of $2^{\psi}$ samples, and $H$ below denotes the exponent of the comparison on that prefix.

\begin{lemma}[the schedule of row 6]\label{lem:hlm-2c-sched}\leanref{lem:hlm-2c-sched}
Fix a rational $\delta=r_0/s_0\in(0,1)$ in lowest terms, put $\alpha_0=(1-\delta)/2$, and fix an integer function $F$ computed by a fixed polynomial-time algorithm, with $F(N)\to\infty$ and $1\le F(N)\le\lceil\log N\rceil$. Put
\[
 \hat H(N)=\lceil2^{72}N^{\alpha_0}F(N)\rceil,\quad \hat H'(N)=\lceil2^{69}N^{\alpha_0}\sqrt{F(N)}\rceil,\quad J_0(N)=2^{\max(0,\hat H(N)-\hat H'(N))},
\]
so that the form is $\LPNt{N^{-\delta}}{2^{\hat H}}{2^{\hat H+\hat H'}}{1-2^{-J_0}}$, and, as in Section~\ref{sec:f2-params},
\[
 \varphi(N)=\lfloor\sqrt{F(N)}\rfloor,\qquad \psi(N)=\lceil N^{\alpha_0}/\varphi(N)\rceil,\qquad H(N)=\lfloor2^{64}N^{1-\delta}/\psi(N)\rfloor .
\]
Take the schedule of Section~\ref{sec:f2-params}: $j_0$ the least $j\ge64$ with $2^{(s_0-r_0)j}\ge h$; $n=2^{2s_0j_0}$; $p=n^{-\delta}$; $e=h\lfloor\sqrt{\varphi(n)}\rfloor$; $a=\lfloor H(n)/1024\rfloor$; $b_0=\max(1,\lfloor\psi(n)/2\rfloor)$; the auxiliary dimension $u=u_{\rm aux}$, $\nu$ and $p_u$ as in Lemma~\ref{lem:hlm-2a-sched}; the padding $v=v_{\rm in}$; and $Q(v)=(v+2)^{B_O}$. Then for all large $\lambda$:
\begin{enumerate}[label=(\alph*)]
\item $\psi(n)=\Theta(h/\varphi(n))$, $H(n)=\Theta(h\varphi(n))$, $(\log n)^c=o(\psi(n))$ for every fixed $c$, and $\max(m,8n)\le2^{\psi(n)}$;
\item this is a schedule of Definition~\ref{def:hlm-schedule}, as in Lemma~\ref{lem:hlm-1b-sched}(b);
\item \ref{hlm-S1}--\ref{hlm-S4} and~\ref{hlmb-S5p} hold;
\item $\log Q(v_{\rm in})=O(\psi(n))=o(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As for row~4, $h\le n^{\alpha_0}<2^{s_0-r_0}h$ and $\log n=\Theta(\log h)$. Since $F(n)\le\log n$, $1\le\varphi(n)\le\sqrt{\log n}$, and $\varphi(n)\to\infty$. So $\psi(n)=\Theta(h/\varphi(n))\ge h/O(\sqrt{\log h})$, which gives $(\log n)^c=o(\psi(n))$. Also $H(n)\sim2^{64}n^{2\alpha_0}/\psi(n)\sim2^{64}n^{\alpha_0}\varphi(n)$. Then $b_0\sim\psi(n)/2$, $\log m\le b_0+\log(101n)\le\psi(n)$ and $8n\le2^{\psi(n)}$.

(b) As there, with $n=2^{2s_0j_0}$ and $p=2^{-2r_0j_0}$.

(c) $a\sim2^{54}n^{\alpha_0}\varphi(n)=O(h\sqrt{\log h})$, so $a=o(L)$ as $n\ge h^2$, and $(\log n)^2=o(a)$. The exponent $e=h\lfloor\sqrt{\varphi(n)}\rfloor$ has $e/a=O(1/\sqrt{\varphi(n)})\to0$, so $64e\le a$ and $h=o(a)$. As for row~2, $L/J\sim a/(2^{16}(\log n+1))$, so $\log K=O(\log h)=o(L/J)$, $J\log K=o(L)$, $J+2\le n$, $I\le n^6$, $\log K=o(h)=o(e)$, $e=o(r)$, and $h\le K$; and $2^{b_0}\ge n^{90}$ by~(a). Further $t\sim200n/\psi(n)$ gives $b_*\sim(400/\ln2)n^{1-\delta}/\psi(n)$, while $a\sim2^{54}n^{1-\delta}/\psi(n)$. So $b_*/a\to400/(2^{54}\ln2)<2^{-44}$, which gives \ref{hlm-S3} and $n^c\theta\to0$. Since $b_*=\Theta(a)$, $(\log n)^2+e=o(b_*)$, so $3e\le2b_*$; and $(\log n+1)L/J\sim a/2^{16}\ge2^{19}b_*$.

(d) In $C_{\rm in}$, $\log m\le\psi(n)$ and the other terms are polynomial in $h$, with logarithm $O(\log h)=o(\psi(n))$. So $\log v_{\rm in}=O(\psi(n))$ and $\log Q(v_{\rm in})=O(\psi(n))=o(h)$.
\end{proof}

\begin{lemma}[decision comparisons of row 6]\label{lem:hlm-2c-dec}\leanref{lem:hlm-2c-dec}
Under the form of row~6, for all large $N$, every test of size at most $2^{H(N)}$ has advantage at most $2^{-H(N)}$ on every prefix of at most $2^{\psi(N)}$ samples at dimension $N$. In particular, for all large $\lambda$ the schedule of Lemma~\ref{lem:hlm-2c-sched} satisfies \ref{hlm-D1} and~\ref{hlm-D2}.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:grouping}, with $c_\oplus\le12$, at $N$, to a prefix of $m'\le2^{\psi}$ samples in place of its $m$, with $M=2^{\hat H}$, $t=2^{H}$, $\beta=2^{-H}$, $\gamma=2^{-J_0}$ and $S=2^{\hat H+\hat H'}$. Since $\psi(N)\ge N^{\alpha_0}/\varphi(N)$ and $\varphi(N)^2\le F(N)$,
\[
 H\le2^{64}N^{\alpha_0}\varphi,\qquad \hat H\ge2^{72}N^{\alpha_0}\varphi^2,\qquad \hat H'\ge2^{69}N^{\alpha_0}\varphi\ge\psi+2H+3,
\]
as $\psi\le N^{\alpha_0}+1$. So $m'\le M$ and $R=\lfloor M/m'\rfloor\ge2^{\hat H-\psi-1}$. As $\hat H/\hat H'\to\infty$, for large $N$ we have $J_0=2^{\hat H-\hat H'}$, and $\ln(2/\gamma)=(J_0+1)\ln2<2^{\hat H-\hat H'+1}\le2^{\hat H-\psi-2H-2}\le R\beta^2/2$. With $w=\hat H+1$, $Rt+c_\oplus M(N+4w)\le2^{\hat H+H}+12\cdot2^{\hat H}(N+4\hat H+4)\le2^{\hat H+H+1}\le S$, since $H+1\le\hat H'$.

At $N=n$, the prefixes of~\ref{hlm-D1} have at most $2^{\psi(n)}$ samples by Lemma~\ref{lem:hlm-2c-sched}(a), and $H(n)\ge1024a$ gives size $2^{H(n)}\ge2^{120a}$ and advantage $2^{-H(n)}\le2^{-1024a}$. At $N=u$, at the rate $p_u=u^{-\delta}$, we have $u^2\le2^{\psi(u)}$ and $u^\nu\le H(u)$, which gives~\ref{hlm-D2}.
\end{proof}

\begin{lemma}[hiding comparison for the form of row 6]\label{lem:hlm-2c}\leanref{lem:hlm-2c}
Assume the form of row~6 of Table~\ref{tab:forms} (Definition~\ref{def:fam2}(c)) and an obfuscator as in Theorem~\ref{thm:F2}(iii). Let the map be that of Construction~\ref{con:f2-map}, with the parameters of Lemma~\ref{lem:hlm-2c-sched} and the padding $v_{\rm in}$, as in Lemma~\ref{lem:f2-host}. Then for every polynomial bound on the size of tests, for all large $\lambda$, every such test has advantage at most $2^{-3e}$ between the key $\mk$ produced by $\MGen$, with $V$ discarded, and the key produced by $\tMGen$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:hlm-2c-sched} and~\ref{lem:hlm-2c-dec}, the schedule satisfies \ref{hlm-S1}--\ref{hlm-S4}, \ref{hlmb-S5p}, \ref{hlm-D1} and~\ref{hlm-D2}, and $\log Q(v_{\rm in})=o(h)$. By Lemma~\ref{lem:hlm-seed-int}, in the first case of its setup, Lemma~\ref{lem:hlm-box} applies with~\ref{hlmb-S5p} in place of~\ref{hlm-S5}, at $v=v_{\rm in}$ and with the identity host. The written maps have total size at most the bound $C_{\rm in}$ of Section~\ref{sec:f2-params} (Lemma~\ref{lem:f2-size}), which in form~(c) is the bound $C_{\rm in}$ of Definition~\ref{def:hlm-schedule}. As in the proof of Lemma~\ref{lem:hlm-2a}, the paragraph after Construction~\ref{con:hlm-maps} identifies the maps, here with $\varpi=\eta_{\rm int}=2^{-10e}$ and the generator $g_{u_{\rm aux}}$; by Remark~\ref{rem:hlm-written}, one step of (Obf-eq) on each side, at cost $2^{1-v_{\rm in}}$, replaces the keys of $\MGen$ and $\tMGen$ by $\Ov_{v_{\rm in}}(\Cl^{\rm hon}_\tau)$ and $\Ov_{v_{\rm in}}(\Cl^{\rm cmp}_\tau)$ for a uniform tape. So the advantage is at most the bound of Lemma~\ref{lem:hlm-box} plus $2^{2-v_{\rm in}}$, which is at most $2^{-3e}$ for large $\lambda$, since $\log K=o(e)$ and $v_{\rm in}\ge K^{1024}$.
\end{proof}

\providecommand{\La}{\ell_{\circ}}
\providecommand{\etab}{\bar\eta}
\providecommand{\Wmin}{W_{\min}}
\providecommand{\Lend}{\Lambda_{\mathrm{end}}}
\providecommand{\Cin}{C_{\mathrm{in}}}
\providecommand{\Rin}{R_{\mathrm{in}}}
\providecommand{\bmap}{b_{\mathrm{map}}}
\providecommand{\Plos}{P^{\mathrm{los}}}
\providecommand{\Pinj}{P^{\mathrm{inj}}}
\providecommand{\flos}{f^{\mathrm{los}}}
\providecommand{\finj}{f^{\mathrm{inj}}}
\providecommand{\Vlos}{V^{\mathrm{los}}}
\providecommand{\Ser}{\mathsf{Ser}}
\providecommand{\Acc}{\mathrm{Acc}}
\providecommand{\aux}{\mathsf{aux}}
\providecommand{\cF}{\mathcal{F}}
\providecommand{\cD}{\mathcal{D}}
\providecommand{\cC}{\mathcal{C}}
\providecommand{\cI}{\mathcal{I}}
\providecommand{\cG}{\mathcal{G}}
\providecommand{\hs}{\hat{\mathbf{s}}}
\providecommand{\Cl}{\mathrm{Cl}}
\providecommand{\can}{\mathrm{can}}

\subsection{Maps that create a random box of frequencies}\label{sec:hlm-c}

This part of the appendix proves two statements. Lemma~\ref{lem:hlm-gp-group} turns a weak bound on the advantage of tests on many LPN samples into a strong bound on fewer samples, by grouping the samples; Lemma~\ref{lem:f2-gp} uses it. Lemma~\ref{lem:hlm-2e} is the hiding comparison for the form of row~7 of Table~\ref{tab:forms} (Definition~\ref{def:fam2}(e)), whose noise rate is the constant $p=2^{-16}$.

The map of row~7 has the outline of the maps of Lemma~\ref{lem:hlm-box}. It is a clear map with hidden input and output permutations, and the proof changes its histogram of class sizes step by step inside an obfuscated circuit. What differs is the parity bias. At a constant rate, the bias of a sampled atom is a product of $t$ block means, of expected value $\theta=(1-2p)^t$, and for a particular matrix it is known only up to a relative error $2^{-b_0/5}$. This error is too large for a comparison at one fixed set of corners, so the map is built differently. It is built in $K-r$ stages, and each stage turns nearly all of its distinguished one-unit classes into pairs. Within a stage we first create a random box of frequencies, one coordinate at a time, by detecting the first $j$-fold collision in a block (Section~\ref{sec:hlm-c-seed}). We then move the mass of the box along shift directions in batches, and correct each batch by the error that the empirical biases left in its predecessor (Section~\ref{sec:hlm-c-transfer}). The corners of the last box of each stage are computed from the parameters alone, so the clear samplers draw the two final maps directly, without any comparison (Section~\ref{sec:hlm-c-maps}). All comparisons take place inside one fixed host, at the padding of Lemma~\ref{lem:f2-host}, and use the permutations, permuted maps and histograms of Section~\ref{app:hlm} unchanged.

Section~\ref{sec:hlm-c-group} derives the grouping statement from Lemma~\ref{lem:grouping}. Section~\ref{sec:hlm-c-params} fixes the parameters of row~7 and proves the decision comparisons and the law of an atom. Section~\ref{sec:hlm-c-rates} estimates the rates of class sizes and the shift directions. Section~\ref{sec:hlm-c-maps} defines the two maps and proves their properties for each tape. Section~\ref{sec:hlm-c-host} states the tools used inside the host. Sections~\ref{sec:hlm-c-seed} and~\ref{sec:hlm-c-transfer} compare the maps within one stage, and Section~\ref{sec:hlm-c-main} proves Lemma~\ref{lem:hlm-2e}.

\subsubsection{Grouping samples}\label{sec:hlm-c-group}

The forms~(b), (d) and~(e) of Definition~\ref{def:fam2} bound the advantage of tests on $M=2^H$ samples only by $1-1/M$, which on its own says little. The next lemma turns such a bound into a small advantage on a shorter prefix of the samples. It is the case of the grouping lemma, Lemma~\ref{lem:grouping}, in which the bound is for $M^3$ gates and advantage $1-1/M$, and its conditions are written in the form in which they are used. Lemma~\ref{lem:f2-gp} uses it with $\tau$ close to $1$, and Lemma~\ref{lem:hlm-2e-decision} below uses it with $\tau=2^{-100a}$.

\begin{lemma}[Grouping samples]\label{lem:hlm-gp-group}\leanref{lem:hlm-gp-group}
Let $p\in(0,1/2)$, let $n,H\ge1$ be integers and $M=2^H$. Suppose that at dimension $n$ and rate $p$, every circuit of size at most $M^3$ distinguishes the two laws of Definition~\ref{def:lpn} with $M$ samples with advantage at most $1-1/M$. Let $1\le m'\le M$, $\tau>0$ and $S\ge1$, and put $R=\lfloor M/m'\rfloor$. If
\[
 R\tau^2/2>(H+1)\ln 2 \qquad\text{and}\qquad \mathcal B(n,S):=2^{12}M^2(n+1)^2(S+1)^2\le M^3,
\]
then at dimension $n$ and rate $p$ every circuit of size at most $S$ distinguishes the two laws with $m'$ samples with advantage at most $\tau$.
\end{lemma}

\begin{proof}
If $\tau\ge1$ there is nothing to prove, since every advantage is at most $1$; so let $\tau<1$. We apply Lemma~\ref{lem:grouping} with the same $p$, $n$, $M$ and $R$, with $m'$ in place of its sample count $m$, with its test bound $t=S$, with $\beta=\tau$ and $\gamma=1/M$, and with $M^3$ in place of its size bound $S$. Its hypothesis is then ours: every circuit of size at most $M^3$ has advantage at most $1-1/M$ with $M$ samples. Its conclusion is the claim. It remains to show its two conditions.

\emph{The first condition.} From $R\tau^2/2>(H+1)\ln2$ we get $2\exp(-R\tau^2/2)<2\cdot2^{-(H+1)}=1/M=\gamma$.

\emph{The second condition.} Here $w=\lceil\log(M+1)\rceil=H+1\le2^H=M$, as $H\ge1$. Also $c_\oplus\le12$ (Section~\ref{sec:fam-grouping}). With $R\le M$,
\[
\begin{aligned}
 RS+c_\oplus M(n+4w)&\le MS+12M(n+4M)\le MS+48M^2(n+1)\\
 &\le49M^2(n+1)(S+1)\le\mathcal B(n,S)\le M^3 .
\end{aligned}
\]
So Lemma~\ref{lem:grouping} applies.
\end{proof}

\subsubsection{Parameters at the constant rate}\label{sec:hlm-c-params}

From now on we fix the form of row~7 with one of its two count functions. All parameters are computed from $h=\lceil\log(\lambda+2)\rceil$ by integer arithmetic.

\begin{definition}[Parameters of row~7]\label{def:hlm-2e-params}\leanref{def:hlm-2e-params}
Let $p=2^{-16}$, and let $H$ be the count function of Definition~\ref{def:fam2}(e): either the \emph{concrete count} $H(N)=\lceil N/2^{\lceil\sqrt{\lceil\log N\rceil}\rceil}\rceil$, or the \emph{power count} $H(N)=\lceil N^\alpha\rceil$ for a rational $\alpha$ with $B_O/(B_O+1)<\alpha<1$, where $B_O$ is the serialization exponent of the obfuscator (Remark~\ref{rem:iOplus-sources}). Put
\[
\begin{aligned}
 &b=\lceil\log(h+2)\rceil,\quad e=hb,\quad a=hb^4,\quad x=\min\{j\ge2:H(2^j)\ge512a\},\quad n=2^x,\quad \La=n+1,\\
 &K=2^{14}\La\lceil\log\La\rceil,\quad r=K/16,\quad J=\lceil4K/a\rceil,\quad I=J-1,\quad k=8K,\\
 &b_0=2^{4\lceil\sqrt x\rceil}\ \text{(concrete count)},\qquad b_0=2^{\lceil(1-\alpha)x\rceil}(x+2)^8\ \text{(power count)},\\
 &t=\lceil100K/b_0\rceil,\quad m=t2^{b_0},\quad d_0=tb_0,\quad \theta=(1-2p)^t,\quad\gamma=2^{-a},\quad\etab=2^{-10e}.
\end{aligned}
\]
The keyed permutations of Construction~\ref{con:hlm-perm}, which Definition~\ref{def:hlm-permuted} uses, are taken with $B_0=2^{20}(K+1)^2$ as in Definition~\ref{def:hlm-par} and with the generator $g_u$ of Lemma~\ref{lem:hlm-doubling} at the auxiliary dimension $u=B_0^8$ and rate $p_u=p$; so their keys have $G(u)=\ell_{\rm st}(u)=8u^2+5u$ bits. Finally put $R_0=2^{16}+h+K+B_0+u$, $\Rin=R_0+m$ and $\Cin=\Rin^{1024}$.
\end{definition}

Here $e$ is a length, unrelated to the noise vector $\mathbf e$, and $m$ is the number of samples of the LPN instances behind the comparisons. The integer $r$ is $2^{10}\La\lceil\log\La\rceil$. The comparisons below use the following relations between the parameters; recall that $o(\cdot)$, $O(\cdot)$ and $\Theta(\cdot)$ refer to $\lambda\to\infty$.

\begin{lemma}[Estimates for row~7]\label{lem:hlm-2e-params}\leanref{lem:hlm-2e-params}
For either count function and all large $\lambda$:
\begin{enumerate}[label=(\alph*),nosep]
\item $512a\le H(n)\le1024a$, $x=\Theta(\log h)$, $h\le K$, and $n$, $K$ and $J$ are at most polynomial in $h$;
\item $e=o(a)$, $a=o(\La)$, $J\log J=o(h)$, and $\La/J\ge100e$;
\item $\log h=o(b_0)$, $J\log K=o(b_0)$, $J\log J=o(b_0)$, $b_0=o(a)$ and $b_0^{B_O}=o(h)$;
\item $\log m=O(b_0)$, $100K\le d_0\le101K$, $\log K=o(t)$ and $-\log\theta=\Theta(t)=o(h)$; in particular $\theta^{-1}=2^{o(h)}$, and $J^c\theta\to0$ for every constant $c$;
\item $(J+1)a\ge4K$ and $\La+J=o(K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} When $j$ grows by one, $H(2^j)$ at most doubles: for the concrete count $H(2^j)=2^{j-\lceil\sqrt j\rceil}$ exactly, and for the power count $\lceil2^{\alpha(j+1)}\rceil\le2\lceil2^{\alpha j}\rceil$. Since $H(4)<512a$ for large $\lambda$, the least $x$ has $H(2^{x-1})<512a$, so $H(n)<1024a$. As $\log a=\log h+4\log b=\Theta(\log h)$, the relation $x-\lceil\sqrt x\rceil=\log H(n)$, respectively $\alpha x\le\log H(n)\le\alpha x+1$, gives $x=\Theta(\log h)$; so $b=\Theta(x)$. Put $\Upsilon=n/H(n)$. In the concrete case $\Upsilon=2^{\lceil\sqrt x\rceil}=h^{o(1)}$, which grows faster than every power of $x$; in the power case $\Upsilon\in[2^{(1-\alpha)x}/2,2^{(1-\alpha)x}]$, so $\Upsilon=\Theta(a^{(1-\alpha)/\alpha})$. In both cases $\Upsilon\to\infty$, and $n=\Upsilon H(n)=\Theta(a\Upsilon)$, $K=\Theta(a\Upsilon x)$ and $J=\Theta(\Upsilon x)$ are polynomial in $h$. Also $K\ge n\ge H(n)\ge a\ge h$.

\emph{(b)} $e/a=b^{-3}\to0$, and $a/\La\le1/(512\Upsilon)\to0$. In the concrete case $J\log J=O(\Upsilon x^2)=h^{o(1)}$. In the power case $(1-\alpha)/\alpha<1/B_O\le1/2$, so $J\log J=O(a^{1/2}x^2)=o(h)$. Finally $\La/J=\Theta(a/x)=\Theta(hb^3)$, while $e=hb$.

\emph{(c)} Concrete case: $b_0=\Upsilon^4\ge2^{4\sqrt x}$, so $\log h=O(x)=o(b_0)$; $J\log K=O(\Upsilon x^2)=o(\Upsilon^4)$; $b_0=h^{o(1)}=o(a)$; and $b_0^{B_O}=2^{O(\sqrt{\log h})}=o(h)$. Power case: $\Upsilon x^8\le b_0\le4\Upsilon(x+2)^8$, so $\log h=O(x)=o(b_0)$ and $J\log K=O(\Upsilon x^2)=o(b_0)$; $b_0=O(a^{(1-\alpha)/\alpha}x^8)=o(a)$; and $b_0^{B_O}=O(a^{B_O(1-\alpha)/\alpha}(x+2)^{8B_O})=o(h)$, because $B_O(1-\alpha)/\alpha<1$ is equivalent to $\alpha>B_O/(B_O+1)$. In both cases $J\log J\le J\log K$.

\emph{(d)} $\log m=\log t+b_0\le\log(101K)+b_0=O(b_0)$ by (c). Next $100K\le d_0=tb_0\le100K+b_0\le101K$, since $b_0\le a\le K$. In the concrete case $t=\Theta(ax/\Upsilon^3)$, which is $o(h)$ because $\Upsilon^3\ge2^{3\sqrt x}$ grows faster than $b^4x=\Theta(x^5)$, and is $h^{1-o(1)}$. In the power case $t=\Theta(a/x^7)=\Theta(h/x^3)$. In both cases $\log K=O(\log h)=o(t)$ and $t=o(h)$. Since $2^{-15}\le-\log(1-2p)\le2^{-14}$, we get $-\log\theta=\Theta(t)$, and $J^c\theta=2^{c\log J-\Theta(t)}\to0$.

\emph{(e)} $(J+1)a\ge(4K/a)a=4K$. And $K\ge2^{14}\La\log\La$ while $J=O(\Upsilon x)=o(n)$.
\end{proof}

Two decision comparisons at the rate of row~7 follow from Lemma~\ref{lem:hlm-gp-group}. Part~(a) is the bound with quasi-polynomially many samples that Hypothesis~\ref{hyp:O2} and the generator of the permutation keys at dimension $u$ (Lemma~\ref{lem:hlm-2e-keys}) use. Part~(b) bounds each comparison of a map built from one matrix (Lemma~\ref{lem:hlm-2e-unsorted}).

\begin{lemma}[Decision comparisons at row~7]\label{lem:hlm-2e-decision}\leanref{lem:hlm-2e-decision}
Assume the form of row~7, with either count function.
\begin{enumerate}[label=(\alph*),nosep]
\item For every constant $c>0$, for all large dimensions $n'$ and every $m'\le2^{(\log n')^c}$, every circuit of size at most $2^{\sqrt{n'}}$ distinguishes the two laws at dimension $n'$, rate $p$ and $m'$ samples with advantage at most $2^{-\sqrt{n'}}$.
\item For all large $\lambda$, at the dimension $n$ of Definition~\ref{def:hlm-2e-params} and $m'\in\{m,8n\}$ samples, every circuit of size at most $2^{120a}$ distinguishes the two laws with advantage at most $2^{-100a}$.
\end{enumerate}
\end{lemma}

\begin{proof}
At every large dimension $n'$ the form gives the hypothesis of Lemma~\ref{lem:hlm-gp-group} with $H=H(n')$. Both count functions have $H(n')\ge n'^{2/3}$ for large $n'$: the power count because $\alpha>B_O/(B_O+1)\ge2/3$ (as $B_O\ge2$), and the concrete count because $2^{\lceil\sqrt{\lceil\log n'\rceil}\rceil}=n'^{o(1)}$.

\emph{(a)} Take $\tau=2^{-\sqrt{n'}}$ and $S=2^{\sqrt{n'}}$. Then $R\ge2^{H(n')}/(2m')$, so $\log(R\tau^2/2)\ge H(n')-(\log n')^c-2\sqrt{n'}-2$, which exceeds $\log((H(n')+1)\ln2)$ for large $n'$. And $\log\mathcal B(n',S)\le12+2H(n')+2\log(n'+1)+2\sqrt{n'}+2<3H(n')$ for large $n'$.

\emph{(b)} Take $\tau=2^{-100a}$ and $S=2^{120a}$. By Lemma~\ref{lem:hlm-2e-params}, $\log m=O(b_0)=o(a)$ and $\log(8n)=O(\log h)$, so $\log R\ge H(n)-o(a)-1\ge512a-o(a)$, and $\log(R\tau^2/2)\ge312a-o(a)>\log((H(n)+1)\ln 2)$. Also $\log\mathcal B(n,S)\le2H(n)+240a+O(\log n)<3H(n)$, since $H(n)\ge512a$.
\end{proof}

The maps of row~7 are built from \emph{atoms}: the sum of one column from each of $t$ blocks of a matrix. The next lemma gives the law of an atom for a typical matrix. On the uniform side the atom is nearly uniform; on the noisy side its law is nearly the uniform law tilted by a parity of bias $\beta$, where $\beta$ is close to $\theta$ in relative terms.

\begin{lemma}[Atoms at row~7]\label{lem:hlm-2e-atoms}\leanref{lem:hlm-2e-atoms}
Let $\mathbf P\in\F^{\La\times m}$ be drawn either from the \emph{biased law}, $\mathbf P=\binom{\mathbf A}{\mathbf s^\top\mathbf A+\mathbf e^\top}$ with $\mathbf A\in\F^{n\times m}$ and $\mathbf s\in\F^n$ uniform and $\mathbf e\leftarrow\Ber_p^m$, all independent, or from the \emph{uniform law}. For a tape $\rho\in\{0,1\}^{d_0}$ let $\cI(\rho)$ be the set of $t$ columns that takes, from the $i$-th block of $2^{b_0}$ consecutive columns, the column indexed by the $i$-th string of $b_0$ bits of $\rho$. For $y\in\F^{\La}$ let $q_y(\mathbf P)=\Pr_\rho[\mathbf P\one_{\cI(\rho)}=y]$ for uniform $\rho$. In the biased law let $\beta$ be the product over the $t$ blocks of the mean of $(-1)^{e_i}$ over the columns $i$ of the block, and let $\hs=(\mathbf s,1)\in\F^{\La}$. For all large $\lambda$ there is an event $\cG$, the \emph{good} event, of probability at least $1-2^{-50K}$ under each law, on which
\[
\begin{aligned}
 &|2^{\La}q_y-1|\le2^{-20K}\ \text{for all $y$} &&\text{(uniform law)},\\
 &|2^{\La}q_y-(1+\beta(-1)^{\langle\hs,y\rangle})|\le2^{-20K}\ \text{for all $y$, and}\ |\beta/\theta-1|\le2^{-b_0/5} &&\text{(biased law)}.
\end{aligned}
\]
In particular $q_y\le2\cdot2^{-\La}$ on $\cG$, and exactly half of the $y$ have $\langle\hs,y\rangle=0$.
\end{lemma}

\begin{proof}
Distinct tapes give distinct nonzero vectors $\one_{\cI(\rho)}$, which are linearly independent over $\F$ in pairs. There are $2^{d_0}$ tapes.

\emph{Uniform law.} For distinct tapes $\rho,\rho'$ the pair $(\mathbf P\one_{\cI(\rho)},\mathbf P\one_{\cI(\rho')})$ is uniform on $\F^{\La}\times\F^{\La}$. So $q_y$ is an average of $2^{d_0}$ pairwise independent indicators of mean $2^{-\La}$, with mean $2^{-\La}$ and variance at most $2^{-d_0-\La}$. By Chebyshev's inequality $|q_y-2^{-\La}|>2^{-\La-20K}$ has probability at most $2^{\La+1+40K-d_0}$.

\emph{Biased law.} Fix $\mathbf s$ and $\mathbf e$. Since $\hs^\top\mathbf P=\mathbf e^\top$, the atom $y=\mathbf P\one_{\cI(\rho)}$ satisfies $\langle\hs,y\rangle=\mathbf e^\top\one_{\cI(\rho)}$, and its first $n$ bits are $\mathbf A\one_{\cI(\rho)}$. A tape gives $y=(\bar y,y_{\La})$ exactly when $\mathbf e^\top\one_{\cI(\rho)}=\langle\hs,y\rangle$ and $\mathbf A\one_{\cI(\rho)}=\bar y$. The blocks choose their columns independently, so $\mathbb E_\rho(-1)^{\mathbf e^\top\one_{\cI(\rho)}}=\beta$, and the first condition holds for a fraction $(1+\beta(-1)^{\langle\hs,y\rangle})/2$ of the tapes. Over $\mathbf A$, the second condition has probability $2^{-n}$ and is pairwise independent across distinct tapes. So $q_y$ has mean $2^{-\La}(1+\beta(-1)^{\langle\hs,y\rangle})$ and variance at most $2^{-d_0-n}$, and Chebyshev's inequality bounds the probability of a deviation above $2^{-\La-20K}$ by $2^{\La+1+40K-d_0}$, as above.

\emph{The bias.} The mean of $(-1)^{e_i}$ over one block has expectation $1-2p$. By Hoeffding's inequality~\cite[Theorem~1]{Hoe63} it differs from $1-2p$ by more than $2^{-b_0/4}$ with probability at most $2\exp(-2^{b_0/2}/2)$. Outside these $t$ events, each factor of $\beta/\theta$ lies in $[1-2^{1-b_0/4},1+2^{1-b_0/4}]$, so $|\beta/\theta-1|\le\exp(2t2^{-b_0/4})-1\le2^{-b_0/5}$, since $\log t=o(b_0)$ (Lemma~\ref{lem:hlm-2e-params}).

\emph{Total.} A union bound over the $2^{\La}$ labels and the $t$ blocks bounds the failure probability by $2^{2\La+1+40K-d_0}+2t\exp(-2^{b_0/2}/2)\le2^{-50K}$, since $d_0\ge100K$, $\La=o(K)$ and $\log K=o(b_0)$. The last sentence holds because $\beta\le\theta(1+2^{-b_0/5})\le1/2$ on $\cG$ for large $\lambda$, and because $y\mapsto\langle\hs,y\rangle$ is a nonzero linear form.
\end{proof}

\subsubsection{Rates and shift directions}\label{sec:hlm-c-rates}

Within a stage the proof moves mass with blocks of $d$ units, each unit labelled by one atom. The next definition gives the expected number of classes of each size per unit under the two ideal atom laws of Lemma~\ref{lem:hlm-2e-atoms}, and the two lemmas after it give the estimates that bound the effect of these moves. Their main point is that the differences of the two rates, after a normalization of each row, form a matrix close to a fixed invertible matrix, so that a small relative change of the bias changes the directions only a little (Lemma~\ref{lem:hlm-2e-directions}).

\begin{definition}[Rates]\label{def:hlm-2e-rates}\leanref{def:hlm-2e-rates}
For $1\le l\le I$ put $\omega_l=l/J$, $d^\star_l=\lfloor2^{\La-a}\omega_l\rfloor$ and $\Gamma_l=d^\star_l2^{-\La}$. For $2\le j\le J$, $1\le l\le I$ and $\beta\in[0,1]$, with $d=d^\star_l$, put
\[
 x_{jl}(\beta)=\frac{2^{\La}}{d}\binom dj2^{-\La j}\cdot\frac12\sum_{\sigma=\pm1}(1+\sigma\beta)^j\bigl(1-2^{-\La}(1+\sigma\beta)\bigr)^{d-j},\qquad x_{jl}=x_{jl}(0),
\]
$\Delta_{jl}(\beta)=x_{jl}(\beta)-x_{jl}$ and $\Delta_{jl}=\Delta_{jl}(\theta)$. Let $\Delta$ be the matrix $(\Delta_{jl})$ with rows $j=2,\dots,J$ and columns $l=1,\dots,I$, and $\Delta_l(\beta)$ the column $(\Delta_{jl}(\beta))_j$. Put $E_j(\beta)=((1+\beta)^j+(1-\beta)^j)/2$, $\kappa_{jl}=(\gamma\omega_l)^{j-1}/j!$, $D_j=(E_j(\theta)-1)\gamma^{j-1}/j!$, $\Phi=\operatorname{diag}(D_j)^{-1}\Delta$, $\Psi_{jl}=\omega_l^{j-1}$, $w=\Delta\one$ (so $w_j=\sum_l\Delta_{jl}$), $w_*=\sum_jjw_j$ and $\varepsilon_1=\gamma+J^32^{a-\La}$. A bias $\beta$ is \emph{allowed} if $|\beta/\theta-1|\le2^{-b_0/5}$. For matrices $\|\cdot\|$ is the largest row sum of absolute values, and for vectors the largest absolute entry.
\end{definition}

Thus $d\,x_{jl}(\beta)$ is the expected number of labels that occur exactly $j$ times among $d$ independent atoms from the law with $2^{\La-1}$ labels of mass $2^{-\La}(1+\beta)$ and $2^{\La-1}$ labels of mass $2^{-\La}(1-\beta)$; this is the uniform law for $\beta=0$. In particular $0\le x_{jl}(\beta)\le1$.

\begin{lemma}[Rate estimates]\label{lem:hlm-2e-rates}\leanref{lem:hlm-2e-rates}
For all large $\lambda$, all $j,l$, and every $\beta$ that is allowed or equal to $\theta$:
\begin{enumerate}[label=(\alph*),nosep]
\item $|x_{jl}/\kappa_{jl}-1|\le4\varepsilon_1$ and $|\Delta_{jl}(\beta)/\kappa_{jl}-(E_j(\beta)-1)|\le10\varepsilon_1$;
\item $\theta^2\le E_j(\theta)-1\le J^2\theta^2$, $\varepsilon_1\le2^{1-a}$ and $\varepsilon_1/\theta^2\le2^{-a+o(a)}$;
\item $\Delta_{jl}(\beta)>0$ and $x_{jl}\le2\Delta_{jl}/\theta^2$;
\item $|\Phi_{jl}-\Psi_{jl}|\le2^{-a/2}$;
\item $\gamma\theta^2/4\le w_*\le J^3\gamma$ and $\sum_{j\ge3}jw_j\le2^{-a/2}w_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $j,l$ and $d=d^\star_l$. Since $\omega_l\ge1/J$, we have $d\ge2^{\La-a}/J-1$ and $\Gamma_l\in[\gamma\omega_l-2^{-\La},\gamma\omega_l]$, so $\Gamma_l\ge\gamma/(2J)$.

\emph{(a)} Write $\binom dj2^{-\La j}2^{\La}/d=\Gamma_l^{j-1}\varpi_d/j!$ with $\varpi_d=\prod_{i<j}(1-i/d)\in[1-J^2/d,1]$. Then $\Gamma_l^{j-1}\varpi_d=(\gamma\omega_l)^{j-1}\zeta_a$ with $\zeta_a\in[1-3J^32^{a-\La},1]$, using $(1-J2^{a-\La})^{j-1}\ge1-J^22^{a-\La}$ and $J^2/d\le2J^32^{a-\La}$. Each factor $(1-2^{-\La}(1\pm\beta))^{d-j}$ lies in $[1-2\Gamma_l,1]\subseteq[1-2\gamma,1]$. Hence $x_{jl}/\kappa_{jl}=\zeta_a\zeta_0$ with $\zeta_0\in[1-\gamma,1]$, which gives the first bound. For the second,
\[
 \Delta_{jl}(\beta)/\kappa_{jl}=\zeta_a\Bigl(\tfrac12\sum_{\sigma}(1+\sigma\beta)^j\zeta_\sigma-\zeta_0\Bigr)=\zeta_a\bigl(E_j(\beta)-1+\epsilon\bigr),
\]
where $\zeta_\sigma\in[1-2\gamma,1]$ and $|\epsilon|\le2\gamma(1+\beta)^j+\gamma\le5\gamma$, since $J\beta\le1/2$. As $\zeta_a\le1$, $|\Delta_{jl}(\beta)/\kappa_{jl}-(E_j(\beta)-1)|\le(1-\zeta_a)(E_j(\beta)-1)+|\epsilon|\le3J^32^{a-\La}+5\gamma\le10\varepsilon_1$, using $E_j(\beta)-1\le J^2\beta^2\le1$, as in (b).

\emph{(b)} For $0\le\beta\le2\theta$, $E_j(\beta)-1=\sum_{i\ge1}\binom j{2i}\beta^{2i}$. The term $i=1$ is at least $\beta^2$. Since $\binom j{2i}\le j^{2i}/(2i)!$ and $J\beta\le1$, the sum is at most $\cosh(J\beta)-1\le J^2\beta^2$. Further $\varepsilon_1\le2^{-a}+2^{-a}$ because $a=o(\La)$ and $J$ is polynomial in $h$, and $\theta^{-2}=2^{o(h)}=2^{o(a)}$ by Lemma~\ref{lem:hlm-2e-params}.

\emph{(c)} For allowed $\beta$, $\beta\ge\theta/2$, so by (a) and (b) $\Delta_{jl}(\beta)\ge\kappa_{jl}(\theta^2/4-10\varepsilon_1)>0$, and $\Delta_{jl}\ge\kappa_{jl}(\theta^2-10\varepsilon_1)\ge\kappa_{jl}(1+4\varepsilon_1)\theta^2/2\ge x_{jl}\theta^2/2$.

\emph{(d)} $\Phi_{jl}=\Delta_{jl}j!/((E_j(\theta)-1)\gamma^{j-1})=\omega_l^{j-1}\Delta_{jl}/(\kappa_{jl}(E_j(\theta)-1))$, so by (a) and (b) $|\Phi_{jl}-\Psi_{jl}|\le\omega_l^{j-1}10\varepsilon_1/\theta^2\le2^{-a/2}$.

\emph{(e)} By (c) all $w_j>0$. Since $\kappa_{2I}=\gamma(J-1)/(2J)\ge\gamma/4$ and $E_2(\theta)-1=\theta^2$, (a) gives $w_*\ge2w_2\ge2\Delta_{2I}\ge2(\gamma/4)(\theta^2-10\varepsilon_1)\ge\gamma\theta^2/4$. By (a) and (b), $\Delta_{jl}\le\kappa_{jl}(J^2\theta^2+10\varepsilon_1)\le\gamma^{j-1}$, so $w_j\le I\gamma^{j-1}$, $w_*\le J^3\gamma$, and $\sum_{j\ge3}jw_j\le J^3\gamma^2\le2^{-a/2}\gamma\theta^2/4$.
\end{proof}

The next lemma is the reason for the normalization. It bounds the inverse of $\Delta$ through $\Phi$, and it bounds the effect of replacing the bias $\theta$ in each column by an allowed bias.

\begin{lemma}[Shift directions]\label{lem:hlm-2e-directions}\leanref{lem:hlm-2e-directions}
For all large $\lambda$, the matrix $\Phi$ is invertible with $\|\Phi^{-1}\|\le2^{b_0/100}$. For all allowed $\beta_1,\dots,\beta_I$, the matrix $\widetilde\Delta$ with columns $\Delta_l(\beta_l)$ satisfies $\|\Delta^{-1}(\widetilde\Delta-\Delta)\|\le2^{-b_0/8}/2$.
\end{lemma}

\begin{proof}
\emph{The matrix $\Psi$.} Write $\Psi=Y\operatorname{diag}(\omega_l)$ with $Y_{il}=\omega_l^{i}$ for $0\le i\le I-1$. For a node $\omega_l$ let $\varrho_l(X)=\prod_{l'\ne l}(X-\omega_{l'})/(\omega_l-\omega_{l'})=\sum_i\varrho_{li}X^i$. Since $\varrho_l(\omega_{l'})$ is $1$ for $l'=l$ and $0$ otherwise, the matrix $(\varrho_{li})$ is $Y^{-1}$. The coefficients of $\prod_{l'\ne l}(X-\omega_{l'})$ have absolute sum at most $2^{I-1}$, and the nodes are at distance at least $1/J$ from each other, so each row of $Y^{-1}$ has absolute sum at most $(2J)^{I-1}$. With $\omega_l\ge1/J$ this gives $\|\Psi^{-1}\|\le J(2J)^{I-1}$.

\emph{The inverse of $\Phi$.} By Lemma~\ref{lem:hlm-2e-rates}(d), $\Xi=\Phi-\Psi$ has $\|\Xi\|\le I2^{-a/2}$, so $\|\Psi^{-1}\Xi\|\le J^2(2J)^{J}2^{-a/2}\le1/2$, because $J\log J=o(a)$. Hence $\Phi=\Psi(\mathrm{Id}+\Psi^{-1}\Xi)$ is invertible, the Neumann series gives $\|(\mathrm{Id}+\Psi^{-1}\Xi)^{-1}\|\le2$, and $\|\Phi^{-1}\|\le2J(2J)^{I-1}\le2^{b_0/100}$, because $J\log J=o(b_0)$ (Lemma~\ref{lem:hlm-2e-params}).

\emph{One changed entry.} Fix $j,l$ and an allowed $\beta=\beta_l$. By Lemma~\ref{lem:hlm-2e-rates}(a), applied at $\beta$ and at $\theta$,
\[
 \frac{|\Delta_{jl}(\beta)-\Delta_{jl}|}{D_j}\le\frac{\kappa_{jl}}{D_j}\bigl(|E_j(\beta)-E_j(\theta)|+20\varepsilon_1\bigr)\le\frac{|E_j(\beta)-E_j(\theta)|+20\varepsilon_1}{\theta^2},
\]
since $\kappa_{jl}/D_j=\omega_l^{j-1}/(E_j(\theta)-1)\le\theta^{-2}$. The derivative $E_j'(\xi)=\frac j2((1+\xi)^{j-1}-(1-\xi)^{j-1})$ is at most $2J^2\xi$ for $0\le\xi\le1/(2J)$, so on the interval between $\theta$ and $\beta\le2\theta$ it is at most $4J^2\theta$, and $|E_j(\beta)-E_j(\theta)|\le4J^2\theta^2 2^{-b_0/5}$. With Lemma~\ref{lem:hlm-2e-rates}(b) the entry bound is at most $4J^22^{-b_0/5}+2^{-a/2}\le2^{-b_0/6}$, since $\log J=o(b_0)$ and $b_0=o(a)$.

\emph{Conclusion.} $\Delta^{-1}=\Phi^{-1}\operatorname{diag}(D_j)^{-1}$, and $\operatorname{diag}(D_j)^{-1}(\widetilde\Delta-\Delta)$ has entries at most $2^{-b_0/6}$, hence norm at most $I2^{-b_0/6}$. So $\|\Delta^{-1}(\widetilde\Delta-\Delta)\|\le2^{b_0/100}I2^{-b_0/6}\le2^{-b_0/8}/2$.
\end{proof}

\subsubsection{The two maps}\label{sec:hlm-c-maps}

This section defines the clear maps of row~7 that Construction~\ref{con:f2-map} obfuscates, and proves the properties of each tape that Proposition~\ref{prop:f2-h14} uses. The lossy map is built in $K-r$ stages. The widths of the random boxes and the corners of each stage are computed from the parameters alone, by the next definition; the masks are read from the tape.

\begin{definition}[Widths, corners and stage counts]\label{def:hlm-2e-corners}\leanref{def:hlm-2e-corners}
For an integer $U\ge1$ and $2\le j\le J$ put
\begin{gather*}
 W_j(U)=2^{\lfloor\log U\rfloor-\sum_{i=1}^j\lceil2\La/i\rceil},\qquad \Wmin(U)=W_J(U),\\
 \Lend(U)=\frac{(1-\etab)U}{w_*},\qquad c^*(U)=W(U)+\Lend(U)\,w,
\end{gather*}
where $W(U)=(W_2(U),\dots,W_J(U))$.
For $d\ge1$ and $q\in[0,1]$ let $T^{(d)}_j(q)=\sum_{i=j}^{k-1}(-1)^{i-j}\binom ij\binom diq^i$. Put $\widehat x_{jl}(\beta)=\frac{2^{\La}}{d}\cdot\frac12\sum_{\sigma=\pm1}T^{(d)}_j(2^{-\La}(1+\sigma\beta))$ at $d=d^\star_l$, $\widehat\Delta_{jl}=\widehat x_{jl}(\theta)-\widehat x_{jl}(0)$, $\widehat w_j=\sum_l\widehat\Delta_{jl}$, $\widehat w_*=\sum_jj\widehat w_j$, and
\[
 \bar c_j(U)=W_j(U)+\max\bigl\{0,\bigl\lfloor(1-\etab)U\widehat w_j/\widehat w_*\bigr\rfloor\bigr\}.
\]
Finally $U_0=2^K$ and $U_{s+1}=\lfloor(1-4\etab)U_s/2\rfloor$ for $0\le s<K-r$.
\end{definition}

All these numbers are rationals with exact finite descriptions, since $\theta=(1-2^{-15})^t$. The next lemma collects their properties: the widths are large but leave room, the computed corners are within one of the floors of the ideal corners $c^*$, every mask gives a feasible stage, and the number of distinguished classes stays close to $2^{K-s}$.

\begin{lemma}[Widths and corners]\label{lem:hlm-2e-corners}\leanref{lem:hlm-2e-corners}
For all large $\lambda$ and every integer $U$ with $2^{r-1}\le U\le2^K$, writing $W_j=W_j(U)$:
\begin{enumerate}[label=(\alph*),nosep]
\item $U^{0.99}\le\Wmin\le W_j\le U2^{-3\La}$, and $W_j/W_i\le2^{-2\La(j-i)/j}$ for $2\le i<j\le J$;
\item $|\bar c_j(U)-\lfloor c^*_j(U)\rfloor|\le1$ for every $j$;
\item for all integers $\mu_j\in[0,W_j)$, the counts $z_j=\bar c_j(U)+\mu_j$ satisfy $\sum_jjz_j\le(1-\etab/2)U$ and $2z_2\ge(1-2\etab)U$;
\item $2^{K-s}(1-s(4\etab+2^{2-r}))\le U_s\le2^{K-s}$ for $0\le s\le K-r$; in particular $U_s\ge2^{r-1}$, and $U_{K-r}2^{-r}\ge1-2^{-e}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} For $j\ge2$ the sum $\sum_{i\le j}\lceil2\La/i\rceil$ is at least $2\La+\La$, so $W_j\le U2^{-3\La}$. Since $J<\La$, it is at most $2\La(1+\ln J)+J\le4\La\lceil\log\La\rceil$, so $\log\Wmin\ge\log U-1-4\La\lceil\log\La\rceil\ge0.99\log U$, because $0.01\log U\ge0.01(r-1)$ and $r=1024\La\lceil\log\La\rceil$. Finally $W_j/W_i=2^{-\sum_{i<i'\le j}\lceil2\La/i'\rceil}$, and each of the $j-i$ terms of the sum is at least $2\La/j$.

\emph{(b)} For $\beta\in\{0,\theta\}$ and $d=d^\star_l$, the exact probability $\binom dj q^j(1-q)^{d-j}$ equals the full alternating sum $\sum_{i=j}^{d}(-1)^{i-j}\binom ij\binom diq^i$. Consecutive terms have ratio $(d-i)q/(i+1-j)\le dq\le2\gamma<1$ for $q\le2\cdot2^{-\La}$, so cutting the sum before $i=k$ costs at most the first omitted term, $\binom kj\binom dkq^k\le(4\gamma)^k$. Summing over $2^{\La}$ labels and dividing by $d$ gives $|\widehat x_{jl}(\beta)-x_{jl}(\beta)|\le2^{\La}(4\gamma)^k\le2^{-6K}$. Hence $|\widehat w_j-w_j|\le2^{-5K}$ and $|\widehat w_*-w_*|\le2^{-4K}$. Let $X=(1-\etab)Uw_j/w_*$ and $\widehat X=(1-\etab)U\widehat w_j/\widehat w_*$. Since $w_*\ge\gamma\theta^2/4\ge2^{-2a}$ (Lemma~\ref{lem:hlm-2e-rates}), we have $\widehat w_*\ge w_*-2^{-4K}\ge2^{-2a-1}$. Writing $w_j/w_*-\widehat w_j/\widehat w_*=(w_j-\widehat w_j)/\widehat w_*+(w_j/w_*)(\widehat w_*-w_*)/\widehat w_*$ and using $w_j\le w_*$ and $(1-\etab)U\le2^K$, we get $|X-\widehat X|\le2^K(2^{-5K}+2^{-4K})2^{2a+1}<1$. As $W_j$ is an integer, $\lfloor c^*_j\rfloor=W_j+\lfloor X\rfloor$; and $|\max\{0,\lfloor\widehat X\rfloor\}-\lfloor X\rfloor|\le1$ since $X\ge0$.

\emph{(c)} By (b), $z_j\le\lfloor c^*_j\rfloor+1+W_j$, so $\sum_jjz_j\le\Lend w_*+2\sum_jjW_j+J^2\le(1-\etab)U+2J^2U2^{-3\La}+J^2\le(1-\etab/2)U$, using (a) and $U\ge2^{r-1}$. Next, $w_*=2w_2+\sum_{j\ge3}jw_j$ and Lemma~\ref{lem:hlm-2e-rates}(e) give $2w_2\ge(1-2^{-a/2})w_*$. So $2z_2\ge2(\Lend w_2-1)\ge(1-\etab)(1-2^{-a/2})U-2\ge(1-2\etab)U$, since $2^{-a/2}\le\etab/2$.

\emph{(d)} The upper bound follows by halving. For the lower bound we use induction; write $\epsilon_s=s(4\etab+2^{2-r})$. If the bound holds at $s<K-r$, then $U_{s+1}\ge(1-4\etab)U_s/2-1\ge2^{K-s-1}((1-4\etab)(1-\epsilon_s)-2^{-r})\ge2^{K-s-1}(1-\epsilon_{s+1})$, using $2^{-(K-s-1)}\le2^{-r}$. As $K(4\etab+2^{2-r})\le2^{-e}$ for large $\lambda$, we get $U_s\ge2^{K-s}(1-2^{-e})\ge2^{r-1}$ and $U_{K-r}2^{-r}\ge1-2^{-e}$.
\end{proof}

We now define the two maps. Recall the clear maps of Definition~\ref{def:hlm-permuted}. For a row map $f\colon\{0,1\}^K\to\{0,1\}^{K+3}$ and keys of the two permutations $\pi_{\rm in}=\Psi_{\rm in}$ of $\{0,1\}^{K+1}$ and $\pi_{\rm out}=\Psi_{\rm out}$ of $\{0,1\}^{K+3}$, we write $C_f$ for the clear map $\Cl_{F_f}$. It maps $x\in\{0,1\}^{K+1}$ to $(1,\pi_{\rm out}(f(i)))$ if $\pi_{\rm in}(x)=(0,i)$, and to the blank output $(0,0^{K+3})$ if the first bit of $\pi_{\rm in}(x)$ is $1$. A label of $K+3$ bits consists of a namespace of $3$ bits and a serial number of $K$ bits. The positions $i\in\{0,1\}^K$ are read as integers, and a \emph{class} of $f$ is the set of positions with one label.

\begin{definition}[The two maps of row~7]\label{def:hlm-2e-maps}\leanref{def:hlm-2e-maps}
A \emph{tape} $\tau$ consists of two keys $\tau_{\rm in},\tau_{\rm out}$ of $G(u)$ bits each and, for $0\le s<K-r$ and $2\le j\le J$, an integer $\mu_{s,j}\in[0,W_j(U_s))$ given by $\log W_j(U_s)$ bits. Its length is $\bmap=2G(u)+\sum_{s<K-r}\sum_{j=2}^J\log W_j(U_s)$.
\begin{itemize}[nosep]
\item \emph{Stages.} For $0\le s<K-r$ put $z_{s,j}=\bar c_j(U_s)+\mu_{s,j}$ for $2\le j\le J$ and $z_{s,1}=U_s-\sum_{j\ge2}jz_{s,j}$. Stage $s$ \emph{freezes} $z_{s,1}$ classes of $2^s$ positions, $z_{s,2}-U_{s+1}$ classes of $2^{s+1}$ positions, and $z_{s,j}$ classes of $j2^s$ positions for $3\le j\le J$. The $U_{K-r}$ classes of $2^{K-r}$ positions left after the last stage are \emph{active}.
\item \emph{The lossy map.} $\flos_\tau(i)=(000,\lfloor i/2^{K-r}\rfloor)$ for $i<U_{K-r}2^{K-r}$. The other positions are cut into segments of frozen classes, in the order of their stage and, within a stage, of their size, and $\flos_\tau(i)=(001,\text{the serial number of the frozen class of }i)$. The lossy map $\Plos_\tau$ is $C_{\flos_\tau}$ with the keys $\tau_{\rm in},\tau_{\rm out}$, and its predicate $\Vlos_\tau$ on $K+3$ bits accepts $y$ exactly when $\pi_{\rm out}^{-1}(y)=(000,i)$ for some $i<U_{K-r}$.
\item \emph{The injective map.} $\finj(i)=(010,i)$, and $\Pinj_\tau$ is $C_{\finj}$ with the keys $\tau_{\rm in},\tau_{\rm out}$; the masks are not used.
\end{itemize}
\end{definition}

For large $\lambda$ the counts of the stages are nonnegative and $z_{s,2}\ge U_{s+1}$ (Lemma~\ref{lem:hlm-2e-corners}(c),(d)), so the definition makes sense. Stage $s$ uses $2^s(z_{s,1}+\sum_{j\ge2}jz_{s,j})=2^sU_s$ positions, of which $U_{s+1}2^{s+1}$ go on to the next stage; so the classes of all stages and the active classes cover the $2^K$ positions exactly. At the finitely many other $\lambda$, Construction~\ref{con:f2-map} uses its fallback.

\begin{lemma}[Properties for each tape]\label{lem:hlm-2e-maps}\leanref{lem:hlm-2e-maps}
For all large $\lambda$ and every tape $\tau$:
\begin{enumerate}[label=(\alph*),nosep]
\item exactly half of the inputs in $\{0,1\}^{K+1}$ of $\Plos_\tau$ and of $\Pinj_\tau$ are nonblank, and $\Pinj_\tau$ is injective on its nonblank inputs;
\item $\Vlos_\tau$ accepts exactly $U_{K-r}\le2^r$ labels;
\item on at least a fraction $1-2^{-e}$ of its nonblank inputs, $\Plos_\tau$ outputs a label that $\Vlos_\tau$ accepts;
\item $\bmap\le2G(u)+K^2J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An input is nonblank exactly when the first bit of $\pi_{\rm in}(x)$ is $0$, and $\pi_{\rm in}$ is a permutation of $\{0,1\}^{K+1}$. On these inputs $\Pinj_\tau$ is the composition of the injective maps $\pi_{\rm in}$, $\finj$ and $\pi_{\rm out}$. (b) $\Vlos_\tau$ accepts the images under $\pi_{\rm out}$ of the $U_{K-r}$ active labels, and $U_{K-r}\le2^r$ by Lemma~\ref{lem:hlm-2e-corners}(d). (c) The nonblank inputs correspond bijectively to the positions, and the active positions are a fraction $U_{K-r}2^{K-r}/2^K\ge1-2^{-e}$ of them, by Lemma~\ref{lem:hlm-2e-corners}(d). (d) Each of the at most $KJ$ widths has $\log W_j(U_s)\le\log U_s\le K$.
\end{proof}

\subsubsection{Comparisons inside one host}\label{sec:hlm-c-host}

The rest of the proof compares obfuscations of one fixed host with different clear maps substituted. This section fixes the host and the test, and states the three tools used inside it: a bound on the sizes of all circuits involved, the sorting of a map into a canonical one with the same histogram, and the replacement of one biased matrix by a uniform one.

\paragraph{Setup.} Let $\Obf$ be the obfuscator of Construction~\ref{con:f2-map}, which satisfies Definition~\ref{def:iOplus} with $c_O=1$, and let $v$ be the padding of Lemma~\ref{lem:f2-host}. Put $w=\lfloor v/3\rfloor$ and $Q=Q(v)$. As in Construction~\ref{con:f2-map}, which takes them from Construction~\ref{con:f1-map}, a circuit $C$ with at most $w$ inputs, outputs and gates has a \emph{typed padding} $\widehat C$ with exactly $w$ inputs, $w$ outputs and $v-2w$ gates, and obfuscations are encoded by the serialization $\Ser_Q$. We use two properties of $v$: $3\Cin\le v$, the guard of Construction~\ref{con:f2-map}, and $\log v=O(b_0)$ (Lemma~\ref{lem:f2-pad}). With Lemma~\ref{lem:hlm-2e-params}(c) the second gives $\log Q=B_O\lceil\log(v+2)\rceil^{B_O}=O(b_0^{B_O})=o(h)$. By the fourfold reserve of Construction~\ref{con:f1-map}, writing $\widehat C$, obfuscating it and serializing the result take at most $Q$ steps each, so time $2^{o(h)}$ in all. Fix a polynomial bound on test size, let $\lambda$ be large, and fix a host $\cC[\cdot]$ admissible at $(v,\Cin)$ (Remark~\ref{rem:hlm-relative}), a string $\aux$ fixed independently of all tapes, keys and matrices below, and a test $\cD$ within the bound. For a map $f\colon\{0,1\}^K\to\{0,1\}^{K+3}$ such that $C_f$ has total size at most $\Cin$ for all keys, put
\[
 \Acc(f)=\Pr\bigl[\cD\bigl(\Ser_Q(\Obf(1^v,\widehat{\cC[C_f]})),\aux\bigr)=1\bigr],
\]
over the two keys and the coins of $\Obf$. The \emph{histogram} of $f$ gives, for each size, the number of classes of that size. For a histogram $\mathfrak{h}$ with at most $K(J+2)$ distinct sizes let $F(\mathfrak{h})=\Acc(f_{\mathfrak{h}})$, where $f_{\mathfrak{h}}=\can(\mathfrak{h})$ is the canonical map of $\mathfrak{h}$ (Definition~\ref{def:hlm-permuted}). So $F$ is the function~\eqref{eq:hlm-F} for the host $\cC$ and the test $\cD$, with $\aux$ as advice.

The maps compared in a stage are \emph{block maps}. A block map at unit size $2^s$ is given by the following fixed data: segments that are runs as in Definition~\ref{def:hlm-permuted}, each with a class size, a count and a fixed serial offset for consecutive labels in namespace $100$; $B$ \emph{blocks} of $d\le2^{\La}$ units each, with $B2^{\La}\le2^K$, which are either copies of one block or pairwise independent (Lemma~\ref{lem:hlm-blocks}); and one-unit classes on the remaining units, also with labels in namespace $100$, after those of the segments. Given a matrix $\mathbf P\in\F^{\La\times m}$ and the block tapes of Lemma~\ref{lem:hlm-blocks}, unit $i'$ of block $b$ gets the label $(101,b2^{\La}+\mathbf P\one_{\cI(\rho_{b,i'})})$, where $\rho_{b,i'}$ is its selector tape. Within one block the selector tapes are $k$-wise independent, so the block's counts of labels obey the identities of Lemma~\ref{lem:hlm-blocks}. The lossy map uses the prefixes $000$ and $001$, the injective map uses $010$, as the trap maps of Constructions~\ref{con:f1-map} and~\ref{con:f2-map} do, and block maps use $100$ and $101$. None of them uses $011$, the prefix of canonical maps. These are the prefixes that Definition~\ref{def:hlm-permuted} reserves.

The lemmas on keyed permutations that we cite, Lemma~\ref{lem:hlm-perm-inverse} and Lemma~\ref{lem:hlm-sort} (which rests on Lemma~\ref{lem:hlm-perm}), assume conditions~\ref{hlm-B7} and~\ref{hlm-B8} of Definition~\ref{def:hlm-par}. These conditions involve only $K$, $B_0$, $q_s$, the padding, the test bound and the generator of the keys, and the next lemma shows them at row~7.

\begin{lemma}[The keys at row~7]\label{lem:hlm-2e-keys}\leanref{lem:hlm-2e-keys}
Let $S_T$ be the fixed polynomial bound on test size. For all large $\lambda$, conditions~\ref{hlm-B7} and~\ref{hlm-B8} hold for the padding $v$, the test bound $S_T$ and the generator $g=g_u$, which is $(t_g,\xi)$-secure with $t_g=2^{\sqrt u-1}$ and $\xi=2^{-\sqrt u/2}$.
\end{lemma}

\begin{proof}
\ref{hlm-B7}: $v\ge3\Cin\ge B_0^4$, $v\ge v_O$ as $v\ge\Cin\ge h$, and $\log(S_T+2Q^3)=O(h)+o(h)\le v$ for large $\lambda$, since $v\ge B_0^4\ge2^{80}K^8$ and $K\ge h$.

\ref{hlm-B8}: First, $\ell_g=G(u)\ge8u^2=8B_0^{16}\ge q_s$, since $q_s\le2^{40}K^6$ by its definition. The rate $p_u=2^{-16}$ is allowed in Lemma~\ref{lem:hlm-doubling}, which asks for $p_u=2^{-d_u}$ with $16\le d_u\le u$. At dimension $u$ and rate $p_u$, Lemma~\ref{lem:hlm-2e-decision}(a), with $c=2$ and $8u\le2^{(\log u)^2}$ samples, bounds the advantage of every test of size at most $2^{\sqrt u}$ by $2^{-\sqrt u}$. As $20\log u\le\sqrt u\le u$, Lemma~\ref{lem:hlm-doubling}(b) with $Y=\sqrt u$ shows that $g_u$ is $(2^{\sqrt u-1},2^{-\sqrt u/2})$-secure. Now $\sqrt u=B_0^4\ge2^{80}K^8$, so $\xi\le2^{-200K^2}$. By Lemma~\ref{lem:hlm-doubling}(a), $s_g\le u^6=B_0^{48}$, so $\log(S_T+2Q^3+B_0^{32}s_g)=O(h)+O(\log K)\le\sqrt u-1=\log t_g$, as $h\le K$.
\end{proof}

\begin{lemma}[Sizes]\label{lem:hlm-2e-sizes}\leanref{lem:hlm-2e-sizes}
For all large $\lambda$ each of the following has total size at most $\Cin$, with at most $K+4$ inputs and outputs: $\Plos_\tau$, $\Pinj_\tau$ and $\Vlos_\tau$ for every tape; $C_f$ for every block map $f$ with at most $K(J+2)$ segments, every matrix and all tapes and keys; $C_{f_{\mathfrak{h}}}$ for every histogram $\mathfrak{h}$ with at most $K(J+2)$ distinct sizes; and, for each of these maps $f$ whose histogram $\mathfrak h(f)$ has at most $K(J+2)$ distinct sizes and for $g=\can(\mathfrak h(f))$, every clear map $\Cl_F$ of a two-row map $F$ named in Lemma~\ref{lem:hlm-sort}, with each permutation given by a key or by a punctured key and a consistent table as there.
\end{lemma}

\begin{proof}
A computation of time $T$ is done by a circuit of $O(T^2)$ gates, as in the proof of Lemma~\ref{lem:padding}. Write $R=\Rin$. (1)~A call of a permutation of Definition~\ref{def:hlm-permuted}, in either direction and with a key, takes at most $B_0^{32}(u+2)^8\le(B_0+u+2)^{40}\le R^{40}$ steps (Lemmas~\ref{lem:hlm-perm-inverse}, \ref{lem:hlm-doubling} and~\ref{lem:hlm-2e-keys}). (2)~All parameters, the widths, the stage counts and the corners $\bar c_j(U_s)$ take time at most $K^{20}$: they use $O(K^2J)$ operations on rationals with $O(K^3)$-bit numerators and denominators, because the masses $2^{-\La}(1\pm\theta)$ have $O(\La+16t)$ bits, the powers in $T^{(d)}_j$ are below $k=8K$, and each binomial has at most $k\La$ bits. (3)~Given these numbers, locate the run of a position under $\flos_\tau$, $\finj$, a canonical map or in the segments of a block map by $O(KJ)$ comparisons and subtractions on $O(K)$-bit integers. Dividing the position within its run by the class size and adding the serial offset gives its label in $O(K^2)$ more steps. (4)~In a block map, the selector tape of a unit takes $O(k)$ multiplications in a field of degree $O(d_0)=O(K)$ (Lemma~\ref{lem:hlm-blocks}), and the atom $\mathbf P\one_{\cI(\rho)}$ is a sum of $t$ selected columns, found in time $O(R^2)$ with $\mathbf P$ stored. Hence each map, with its two permutation calls, and the predicate, with one inverse call, take time at most $R^{41}$, so it has a circuit of $O(R^{82})\le\Cin$ gates. The two-row maps of Lemma~\ref{lem:hlm-sort} add the run list of $g$, a label, two cutoffs and at most $K(J+2)$ counters of $K$ bits, and a transposition adds $O(K)$ gates. A call with a punctured key and a consistent table has a circuit of at most $B_0^{32}(s_g+\ell_g)\le B_0^{32}(u^6+13u^2)\le R^{40}$ gates (Lemmas~\ref{lem:hlm-perm-inverse} and~\ref{lem:hlm-doubling}(a)). So these circuits also stay below $\Cin$.
\end{proof}

The next lemma lets us replace a map by the canonical map of its histogram. It is Corollary~\ref{cor:hlm-canon} for our host.

\begin{lemma}[Sorting inside the host]\label{lem:hlm-2e-sort}\leanref{lem:hlm-2e-sort}
Let $f$ be the lossy map, the injective map or a block map of Lemma~\ref{lem:hlm-2e-sizes}, for any tape, matrix and block tapes, and suppose that its histogram $\mathfrak{h}$ has at most $K(J+2)$ distinct sizes. Then $|\Acc(f)-F(\mathfrak{h})|\le2^{-80K^2}$.
\end{lemma}

\begin{proof}
We apply Corollary~\ref{cor:hlm-canon} with the host $\cC$, the test $\cD$ with $\aux$ as advice, the test bound $S_T$ of Lemma~\ref{lem:hlm-2e-keys}, and the sure event as $G$. The host $\cC$ is admissible at $(v,\Cin)$ in the sense of Definition~\ref{def:hlm-hosts}: it is deterministic, its slot has $K+1$ inputs and $K+4$ outputs, and it is fixed, with $\aux$, before all keys and coins. Conditions~\ref{hlm-B7} and~\ref{hlm-B8} hold by Lemma~\ref{lem:hlm-2e-keys}. The map $f$ uses no label with prefix $011$, and its histogram has at most $K(J+2)\le4KJ$ distinct sizes. And $\cC$ fits $f$: by Lemma~\ref{lem:hlm-2e-sizes} every clear map named in Lemma~\ref{lem:hlm-sort} for $f$ and $f_{\mathfrak h}$ has total size at most $\Cin$, so with it inserted $\cC$ has total size at most $w$. The corollary gives the bound, as $F$ is the function~\eqref{eq:hlm-F} for $\cC$ and $\cD$.
\end{proof}

The last tool is the only place where a stage replaces LPN samples by uniform ones; the LPN form also gives the generator of the keys (Lemma~\ref{lem:hlm-2e-keys}). It replaces a biased matrix by a uniform one in a block map, whatever the rest of the map is.

\begin{lemma}[One matrix inside the host]\label{lem:hlm-2e-unsorted}\leanref{lem:hlm-2e-unsorted}
Fix the data of a block map with at most $K(J+2)$ segments, except possibly for the numbers of classes in the segments, which may be drawn from a law fixed in advance. For $b\in\{1,0\}$ let $G_b$ be the mean of $\Acc(f)$ when $\mathbf P$ is drawn from the biased law ($b=1$) or the uniform law ($b=0$) of Lemma~\ref{lem:hlm-2e-atoms}, these numbers from their law, and the block tapes uniformly, all independent. Then $|G_1-G_0|\le2^{-100a}$.
\end{lemma}

\begin{proof}
We build a test $\cD'$ on $m$ samples $(\mathbf A',\mathbf b')$ at dimension $n$. It puts $\mathbf P=\binom{\mathbf A'^\top}{\mathbf b'^\top}$. If $\mathbf b'=\mathbf A'\mathbf s+\mathbf e$, then $\mathbf P$ has the biased law with $\mathbf A=\mathbf A'^\top$; if $\mathbf b'$ is uniform, $\mathbf P$ is uniform. Then $\cD'$ draws the numbers of classes in the segments, the block tapes, the two keys and the coins of $\Obf$, writes the block map $f$ and the circuit $\cC[C_f]$, obfuscates and serializes it, and applies $\cD$ to the result and $\aux$. Its acceptance probability is $G_1$ on the noisy law and $G_0$ on the uniform law. The random choices are independent of the samples, so we fix them to values with the largest advantage (Section~\ref{sec:conventions}). By Lemma~\ref{lem:hlm-2e-sizes} and admissibility $\cC[C_f]$ has total size at most $w$, so writing its typed padding, obfuscating it and serializing the result take time $2^{o(h)}$, and $\cD'$ has size at most $2^{O(h)}\le2^{120a}$, since $a\ge hb^4$. Lemma~\ref{lem:hlm-2e-decision}(b) bounds its advantage by $2^{-100a}$.
\end{proof}

\paragraph{Setup of a stage.} Fix integers $s$ and $U$ with $0\le s<K-r$ and $2^{r-1}\le U\le2^{K-s}$, and a histogram of \emph{frozen} classes on $2^K-U2^s$ positions with at most $K(J+1)$ distinct sizes. A \emph{unit} is a set of $2^s$ positions. A vector $z=(z_2,\dots,z_J)$ of nonnegative integers is \emph{feasible} if $\sum_jjz_j\le U$. It describes the histogram $\mathfrak{h}(z)$ made of the frozen classes, $z_j$ classes of $j$ units for $2\le j\le J$, and $U-\sum_jjz_j$ classes of one unit; put $F(z)=F(\mathfrak{h}(z))$. Let $W_j=W_j(U)$. For a corner $c\in\mathbb R^{J-1}$, the \emph{box} at $c$ is the law of $z_j=\lfloor c_j\rfloor+\mu_j$, with independent uniform integers $\mu_j\in[0,W_j)$, the \emph{masks}. The box is \emph{feasible} if every choice of masks gives a feasible vector, and then $\cF(c)=\mathbb E_\mu F(z)$. We also use boxes in some of the coordinates, the others being fixed integers.

\begin{lemma}[Translating a box]\label{lem:hlm-2e-boxes}\leanref{lem:hlm-2e-boxes}
If the boxes at $c$ and $c'$ are feasible, then $|\cF(c)-\cF(c')|\le\sum_j|\lfloor c_j\rfloor-\lfloor c'_j\rfloor|/W_j$. For boxes that randomize only some coordinates and agree on every fixed coordinate, sum only over the randomized coordinates.
\end{lemma}

\begin{proof}
A fixed coordinate contributes zero to the distance. In each randomized coordinate $j$ the two laws are uniform on intervals of $W_j$ integers whose left ends differ by $|\lfloor c_j\rfloor-\lfloor c'_j\rfloor|$, so their statistical distance is at most this difference divided by $W_j$. The coordinates are independent, so the statistical distance of the two boxes is at most the sum of these bounds, and $F$ takes values in $[0,1]$.
\end{proof}

\subsubsection{Seeding the box}\label{sec:hlm-c-seed}

A stage starts at $z=0$, with all $U$ units in one-unit classes, and first reaches the box at the corner $W=(W_2,\dots,W_J)$. It introduces the coordinates $j=2,\dots,J$ in turn. One comparison introduces a whole coordinate: many copies of one block, which share their tapes, all show a $j$-fold collision or none does. The next lemma gives the probabilities of a first $j$-fold collision in one block under the two laws; their difference is at least $2^{-32e}$, and the proof divides by it.

\begin{lemma}[A first $j$-fold collision]\label{lem:hlm-2e-first}\leanref{lem:hlm-2e-first}
For $2\le j\le J$ put $d_j=\lfloor2^{(\La(j-1)-30e)/j}\rfloor$ and $\varphi_j=\binom{d_j}j2^{-\La(j-1)}$. Consider one block of $d_j$ atoms with $k$-wise independent selector tapes, let $C_y$ be the number of atoms equal to $y$, $N_i$ the number of labels that occur exactly $i$ times, and $Z=\sum_y\binom{C_y}j$. Let $\psi_1$ and $\psi_0$ be the probabilities of $Z=1$ under the biased and the uniform law. For all large $\lambda$:
\begin{enumerate}[label=(\alph*),nosep]
\item $2^{\La/3}\le d_j<2^{\La}$, $d_j2^{-\La}\le2^{-100e}$ and $2^{-31e}\le\varphi_j\le2^{-30e}$;
\item $\psi_1-\psi_0\ge2^{-32e}$, and $\Pr[Z\ge2]\le2^{-58e}$ under both laws;
\item on the good event, $\mathbb E[N_i\mid\mathbf P]\le2^i2^{\La(1-i/j)}$ for $2\le i<j$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} For $j\ge2$, $(\La(j-1)-30e)/j\ge(\La-30e)/2\ge\La/3+1$, as $\La\ge90e+6$ by Lemma~\ref{lem:hlm-2e-params}(b); so $d_j\ge2^{\La/3}$. Also $d_j\le2^{\La(j-1)/j}$, so $d_j2^{-\La}\le2^{-\La/j}\le2^{-\La/J}\le2^{-100e}$ by Lemma~\ref{lem:hlm-2e-params}(b). Next $\binom{d_j}j=\frac{d_j^j}{j!}\prod_{i<j}(1-i/d_j)$ and $d_j^j\le2^{\La(j-1)-30e}$, so $\varphi_j\le2^{-30e}$. For the lower bound, $d_j^j\ge2^{\La(j-1)-30e}(1-j2^{-\La/3})$, the product is at least $1-J^22^{-\La/3}$, and $j!\le J^J=2^{o(h)}\le2^{e/2}$.

\emph{Moments.} Fix a matrix in the good event; then $q_y\le2\cdot2^{-\La}$. By the identity $\mathbb E\binom{C_y}l=\binom{d_j}lq_y^l$ for $l\le k$ (Lemma~\ref{lem:hlm-blocks}), $\mathbb E[Z\mid\mathbf P]=\binom{d_j}j\sum_yq_y^j$. By Lemma~\ref{lem:hlm-2e-atoms}, $2^{\La}q_y=1+\beta\sigma_y+\epsilon_y$ with signs $\sigma_y$, half of them positive, $|\epsilon_y|\le2^{-20K}$, and $\beta=0$ on the uniform side. Since $|(\xi+\epsilon)^j-\xi^j|\le j2^j|\epsilon|$ for $\xi,\xi+\epsilon\in[0,2]$, we get $\mathbb E[Z\mid\mathbf P]=\varphi_j(E_j(\beta)+\epsilon')$ with $|\epsilon'|\le j2^j2^{-20K}$. As $E_j(\beta)\ge1+\beta^2$ and $\beta\ge\theta/2$, the biased mean exceeds the uniform mean by at least $\varphi_j\theta^2/8$ for any two good matrices. Now $Z(Z-1)$ counts ordered pairs of distinct $j$-sets of atoms, each set with equal values. A disjoint pair has $2j\le k$ independent atoms and contributes at most $(\sum_yq_y^j)^2$, so all disjoint pairs give at most $2^{2j}\varphi_j^2$. A pair whose second set has $l$ atoms outside the first, $1\le l<j$, needs $j+l$ equal values, and there are at most $\binom{d_j}j\binom jl\binom{d_j}l$ such pairs, so they give at most $\varphi_j2^{3j}\sum_{l\ge1}(d_j2^{-\La})^l$. With (a) and $J=o(e)$, $\mathbb E[Z(Z-1)\mid\mathbf P]\le2^{-59e}$.

\emph{(b)} Since $Z\one_{Z\ge2}\le Z(Z-1)$, the conditional probability of $Z=1$ is within $2^{-59e}$ of $\mathbb E[Z\mid\mathbf P]$, and $\Pr[Z\ge2\mid\mathbf P]\le2^{-59e}$. Adding the probability $2^{-50K}$ of the bad event gives $\Pr[Z\ge2]\le2^{-58e}$ and $\psi_1-\psi_0\ge\varphi_j\theta^2/8-2^{1-59e}-2^{1-50K}\ge2^{-32e}$, since $\theta^2=2^{-o(h)}$.

\emph{(c)} $N_i\le\sum_y\binom{C_y}i$, so $\mathbb E[N_i\mid\mathbf P]\le\binom{d_j}i2^{\La}(2\cdot2^{-\La})^i\le2^id_j^i2^{\La(1-i)}\le2^i2^{\La(1-i/j)}$, as $d_j\le2^{\La(j-1)/j}$.
\end{proof}

\begin{lemma}[Seeding a stage]\label{lem:hlm-2e-seed}\leanref{lem:hlm-2e-seed}
In the setup of a stage, the box at $W=(W_2,\dots,W_J)$ is feasible, and $|F(0)-\cF(W)|\le J2^{-24e}$.
\end{lemma}

\begin{proof}
For $2\le j\le J+1$ let $A^{(j)}$ be the mean of $F$ over the box with corner $W_i$ in the coordinates $i<j$, the other coordinates being $0$. So $A^{(2)}=F(0)$ and $A^{(J+1)}=\cF(W)$. Fix $j$; we claim $|A^{(j+1)}-A^{(j)}|\le2^{-24e}$. Fix an integer $g\in[W_j,2W_j)$ and let $A_g$ be the mean of $F$ over the same lower box with $z_j=g$. Since $A^{(j+1)}$ is the mean of $A_g$ over uniform $g$, it suffices to show $|A_g-A^{(j)}|\le2^{-24e}$.

\emph{The block map.} Its segments are the frozen classes and the classes of the lower box, with masks drawn uniformly. It has $g$ copies of one block of $d_j$ units, and one-unit classes elsewhere. There is room: by Lemma~\ref{lem:hlm-2e-corners}(a), the lower box uses at most $\sum_i2iW_i\le2J^2U2^{-3\La}$ units, and the copies use $gd_j\le2U2^{-2\La}$ units and $g2^{\La}\le2^K$ names. All boxes below are feasible for the same reason. Let $G_b$ be as in Lemma~\ref{lem:hlm-2e-unsorted}, so $|G_1-G_0|\le2^{-100a}$.

\emph{The mean on each side.} We claim $|G_b-(1-\psi_b)A^{(j)}-\psi_bA_g|\le\epsilon_2$ with $\epsilon_2=2^{-80K^2}+2^{1-50K}+2^{-58e}+2^{-90e}$. Outside the good event, which has probability at most $2^{-50K}$, we bound $\Acc$ by $1$. Suppose the matrix is good and fix the block tapes. If $Z\le1$, every class of the block has at most $j$ units, so the histogram has at most $K(J+2)$ distinct sizes and Lemma~\ref{lem:hlm-2e-sort} gives $\Acc(f)=F(\mathfrak{h})\pm2^{-80K^2}$. Each label that occurs $i<j$ times in the block gives $g$ classes of $i$ units, and if $Z=1$ the copies give $g$ classes of $j$ units. So $\mathfrak{h}$ is the lower box translated by $gN_i$ in coordinate $i$, with $z_j=g$ if $Z=1$ and $z_j=0$ if $Z=0$. The translation is independent of the masks, so by Lemma~\ref{lem:hlm-2e-boxes} the mean over the masks is within $\sum_{i<j}gN_i/W_i$ of $A_g$, respectively $A^{(j)}$. By Lemmas~\ref{lem:hlm-2e-first}(c) and~\ref{lem:hlm-2e-corners}(a),
\[
 \mathbb E\sum_{i<j}\frac{gN_i}{W_i}\le\sum_{i<j}2\frac{W_j}{W_i}2^i2^{\La(1-i/j)}\le\sum_{i<j}2^{i+1}2^{-\La(j-i)/j}\le2J2^J2^{-\La/J}\le2^{-90e}.
\]
The event $Z\ge2$ has probability at most $2^{-58e}$ (Lemma~\ref{lem:hlm-2e-first}(b)), and there $\Acc$ and $A^{(j)}$ are both in $[0,1]$. This proves the claim.

\emph{Division.} Subtracting the claims for $b=1,0$ gives $(\psi_1-\psi_0)|A_g-A^{(j)}|\le2^{-100a}+2\epsilon_2$. By Lemma~\ref{lem:hlm-2e-first}(b), $|A_g-A^{(j)}|\le2^{32e}(2^{-100a}+2\epsilon_2)\le2^{32e}2^{4-58e}\le2^{-24e}$.
\end{proof}

\subsubsection{Moving the mass of the box}\label{sec:hlm-c-transfer}

From the box at $W$ the stage moves to the box at $c^*(U)=W+\Lend w$, whose pairs use nearly all units. One comparison replaces $T$ one-unit classes by about $T/d^\star_l$ independent blocks of $d^\star_l$ atoms. On the uniform side the expected class counts of the blocks match what was removed; on the biased side they move the corner by $T\Delta_l(\beta)$ for the empirical bias $\beta$ of the matrix. Random masks absorb the fluctuations of the counts. Lemma~\ref{lem:hlm-2e-counts} gives the counts in the blocks, Lemma~\ref{lem:hlm-2e-single} the bound for one comparison, and Lemmas~\ref{lem:hlm-2e-batch-legal} and~\ref{lem:hlm-2e-batch} chain the comparisons in batches.

\begin{lemma}[Counts in the blocks]\label{lem:hlm-2e-counts}\leanref{lem:hlm-2e-counts}
Let $1\le l\le I$ and $d=d^\star_l$. For one block of $d$ atoms with $k$-wise independent selector tapes and a matrix in the good event, $|\mathbb E[N_j\mid\mathbf P]-d\,x_{jl}(\beta)|\le2^{-6K}$ for $2\le j\le J$, with $\beta=0$ on the uniform side and $\beta$ the bias of $\mathbf P$ on the biased side. For at most $2^K$ such blocks, the probability that some label occurs more than $J$ times in one block is at most $2^{-2K}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:hlm-blocks}, $\mathbb E[N_j\mid\mathbf P]$ differs from $\sum_y\binom djq_y^j(1-q_y)^{d-j}$ by at most $2\binom kj\binom dk\sum_yq_y^k\le2^{1+k}d^k2^{\La}(2\cdot2^{-\La})^k\le2^{1+\La+2k}\gamma^k\le2^{-7K}$, using $d2^{-\La}\le\gamma$ and $\gamma^k=2^{-8Ka}$. That sum is the expected number of labels occurring exactly $j$ times among $d$ independent atoms with law $(q_y)$. By Lemma~\ref{lem:hlm-2e-atoms} this law is within statistical distance $2^{-20K}$ of the ideal law of Definition~\ref{def:hlm-2e-rates}, so $d$ independent atoms are within $d2^{-20K}$ of $d$ ideal ones, and as the count is at most $d$, its mean moves by at most $d^22^{-20K}\le2^{-19K}$. With ideal atoms the mean is $d\,x_{jl}(\beta)$. For the second claim, the union bound of Lemma~\ref{lem:hlm-blocks} bounds the probability for one block by $\binom d{J+1}\sum_yq_y^{J+1}\le2^{\La}(2\gamma)^{J+1}$, and $2^K2^{\La}(2\gamma)^{J+1}\le2^{K+\La+J+1-4K}\le2^{-2K}$ by Lemma~\ref{lem:hlm-2e-params}(e).
\end{proof}

\begin{lemma}[One transfer]\label{lem:hlm-2e-single}\leanref{lem:hlm-2e-single}
In the setup of a stage, let $1\le l\le I$, let $c\in\mathbb R^{J-1}$ and let $0\le T\le2U\gamma^2/(100J)$. Suppose that the boxes at $c$ and at $c+T\Delta_l(\beta)$ are feasible for $\beta=\theta$ and every allowed $\beta$, that $c_j\ge Tx_{jl}$ for every $j$, and that every choice of masks at $c$ leaves at least $T$ one-unit classes. Let $\mathbf P$ have the biased law, and let $\beta_{\mathbf P}$ be its bias on the good event and $\theta$ outside it. Then
\[
 \bigl|\cF(c)-\mathbb E_{\mathbf P}\,\cF\bigl(c+T\Delta_l(\beta_{\mathbf P})\bigr)\bigr|\le2^{-90a}.
\]
\end{lemma}

\begin{proof}
Let $d=d^\star_l$ and $B=\lfloor T/d\rfloor$. \emph{The block map.} Its segments are the frozen classes and $\lfloor c_j-Tx_{jl}\rfloor+\mu_j$ classes of $j$ units for $2\le j\le J$, with uniform masks $\mu_j\in[0,W_j)$. These counts are nonnegative and use no more units than the box at $c$ with the same masks, so at least $T\ge Bd$ one-unit classes remain. On $Bd$ of them we put $B$ pairwise independent blocks of $d$ units. They need $B2^{\La}\le T/\Gamma_l\le U\gamma/25\le2^K$ names, since $\Gamma_l\ge\gamma/(2J)$. Let $G_b$ be as in Lemma~\ref{lem:hlm-2e-unsorted}, so $|G_1-G_0|\le2^{-100a}$.

\emph{One side.} Fix $b$ and a matrix in the good event, and let $\nu_j=x_{jl}(\beta)$ with $\beta=0$ for $b=0$ and $\beta=\beta_{\mathbf P}$ for $b=1$. Let $S_j$ be the number of classes of $j$ units in the blocks. Outside an event of probability $2^{-2K}$ (Lemma~\ref{lem:hlm-2e-counts}) no class of the blocks has more than $J$ units. Then the histogram has coordinate $j$ equal to $\lfloor c_j-Tx_{jl}\rfloor+\mu_j+S_j$, and Lemma~\ref{lem:hlm-2e-sort} applies. Compare it with the box at $c'$, $c'_j=c_j-Tx_{jl}+T\nu_j$: the shift in coordinate $j$ is at most $|S_j-T\nu_j|+1$ and is independent of the masks. Given $\mathbf P$, the blocks are pairwise independent and each count lies in $[0,d]$, so $\mathrm{Var}(S_j)\le Bd^2\le Ud$. By Lemma~\ref{lem:hlm-2e-counts} and $0\le T-Bd<d$, $|\mathbb ES_j-T\nu_j|\le B2^{-6K}+d$. So by Lemma~\ref{lem:hlm-2e-boxes} the mean over masks and blocks is within
\[
 \sum_j\frac{\mathbb E|S_j-T\nu_j|+1}{W_j}\le\frac{J(\sqrt{U2^{\La}}+2^{\La}+3)}{\Wmin}\le2^{-100a}
\]
of $\cF(c')$, using $\Wmin\ge U^{0.99}$, $U\ge2^{r-1}$ and $r\gg\La\gg a$. For $b=0$, $c'=c$; for $b=1$, $c'=c+T\Delta_l(\beta_{\mathbf P})$.

\emph{Total.} On each side, the mean $G_b$ differs from the mean of $\cF(c')$ over $\mathbf P$ by at most the sorting error $2^{-80K^2}$, twice the probability $2^{-2K}$ of the excess event, twice the probability $2^{-50K}$ of the bad event (all quantities lie in $[0,1]$), and $2^{-100a}$. With $|G_1-G_0|\le2^{-100a}$ the difference in the lemma is at most $2^{-100a}+2(2^{-80K^2}+2^{1-2K}+2^{1-50K}+2^{-100a})\le2^{-90a}$.
\end{proof}

The comparisons are chained in batches. Within a batch, each column $l$ is used once, with an amount $T_l$ chosen at the start of the batch, so that the corner moves by about $\iota w$ in total. The biases of the matrices leave an error, which we record as a vector $\chi$ and subtract from the amounts of the next batch.

\paragraph{Batches.} In the setup of a stage let $\Lend=\Lend(U)$ and $c^*=c^*(U)$. For $0\le\Lambda<\Lend$ put
\[
 \iota(\Lambda)=\min\Bigl\{\frac{\Wmin+\theta^2\Lambda}{100},\ \frac{U\gamma^2}{100J},\ \frac{\Lend-\Lambda}2\Bigr\}.
\]
Let $\Lambda_0=0$ and $\Lambda_{i+1}=\Lambda_i+\iota(\Lambda_i)$, and let $N_{\rm b}$ be the least $i$ with $\Lend-\Lambda_i\le2^{-10a}\Wmin$. A \emph{bias sequence} is a choice of allowed biases $\beta_{i,l}$ for $0\le i<N_{\rm b}$ and $1\le l\le I$. Given a bias sequence, put $\chi^{(0)}=0\in\mathbb R^I$ and, for $i<N_{\rm b}$, $\iota_i=\iota(\Lambda_i)$, $T_{i,l}=\iota_i-\chi^{(i)}_l$,
\[
 c^{(i,1)}=W+\Lambda_iw+\Delta\chi^{(i)},\qquad c^{(i,l+1)}=c^{(i,l)}+T_{i,l}\Delta_l(\beta_{i,l}),\qquad
 \chi^{(i+1)}=\Delta^{-1}(\widetilde\Delta_i-\Delta)(\iota_i\one-\chi^{(i)}),
\]
where $\widetilde\Delta_i$ has columns $\Delta_l(\beta_{i,l})$. Since $w=\Delta\one$, we have $c^{(i,I+1)}=W+\Lambda_iw+\Delta\chi^{(i)}+\widetilde\Delta_i(\iota_i\one-\chi^{(i)})=c^{(i+1,1)}$. The sequence $\Lambda_i$ does not depend on the biases.

\begin{lemma}[Batches are legal]\label{lem:hlm-2e-batch-legal}\leanref{lem:hlm-2e-batch-legal}
For all large $\lambda$, every $U$ with $2^{r-1}\le U\le2^K$ and every bias sequence:
\begin{enumerate}[label=(\alph*),nosep]
\item $\iota_{i+1}\ge\iota_i/2$, $\iota_i/2\le T_{i,l}\le2\iota_i$ and $\|\chi^{(i+1)}\|\le2^{-b_0/8}\iota_i$;
\item every $(c^{(i,l)},l,T_{i,l})$ satisfies the hypotheses of Lemma~\ref{lem:hlm-2e-single};
\item $|c^{(N_{\rm b},1)}_j-c^*_j|\le2^{1-10a}\Wmin w_j$ for all $j$, and the boxes at $W$ and at $c^*$ are feasible.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} The first two terms of $\iota$ do not decrease as $\Lambda$ grows. The third term at $\Lambda_{i+1}$ is $(\Lend-\Lambda_i-\iota_i)/2\ge(\Lend-\Lambda_i)/4\ge\iota_i/2$. So $\iota_{i+1}\ge\iota_i/2$. Suppose $\|\chi^{(i)}\|\le2^{1-b_0/8}\iota_i$, which holds for $i=0$ and, by the bound below and $\iota_{i}\ge\iota_{i-1}/2$, for every later $i$. Then $T_{i,l}\in[\iota_i/2,2\iota_i]$ and $\|\iota_i\one-\chi^{(i)}\|\le2\iota_i$, so Lemma~\ref{lem:hlm-2e-directions} gives $\|\chi^{(i+1)}\|\le2^{-b_0/8}\iota_i$.

\emph{Lower bounds on the corners.} All entries of every $\Delta_l(\beta)$ are positive (Lemma~\ref{lem:hlm-2e-rates}(c)), so $c^{(i,l)}\ge c^{(i,1)}$. For any vector $\chi$, $|(\Delta\chi)_j|\le\|\chi\|w_j$. For $i\ge1$, $\|\chi^{(i)}\|\le2^{-b_0/8}\iota_{i-1}\le2^{-b_0/8}\Lambda_i$. Hence $c^{(i,l)}\ge W+\Lambda_iw/2$.

\emph{Upper bounds.} Complete the batch $i$ by arbitrary allowed biases at column $l$ and the columns after it; $\theta$ itself is allowed. The corner $c^{(i,l)}$, the corner $c^{(i,l)}+T_{i,l}\Delta_l(\beta)$ and all later corners of the batch are at most the corner after the batch, $W+(\Lambda_i+\iota_i)w+\Delta\chi^{(i+1)}\le W+(\Lambda_i+2\iota_i)w\le c^*$, because $\Lambda_i+2\iota_i\le\Lend$.

\emph{(b)} $T_{i,l}\le2\iota_i\le2U\gamma^2/(100J)$. By Lemma~\ref{lem:hlm-2e-rates}(c) and $x_{jl}\le1$, $T_{i,l}x_{jl}\le2\iota_ix_{jl}\le\Wmin/50+\Lambda_iw_j/25\le c^{(i,l)}_j$. Every corner $c$ between $0$ and $c^*$ gives a feasible box with many one-unit classes: for all masks, $\sum_jj(\lfloor c_j\rfloor+\mu_j)\le\sum_jj(c^*_j+W_j)=(1-\etab)U+2\sum_jjW_j\le(1-\etab/2)U$ by Lemma~\ref{lem:hlm-2e-corners}(a), so at least $\etab U/2\ge2U\gamma^2/(100J)\ge T_{i,l}$ one-unit classes remain.

\emph{(c)} At the last batch $\iota_{N_{\rm b}-1}\le\Lend-\Lambda_{N_{\rm b}}\le2^{-10a}\Wmin$, because $\iota\le(\Lend-\Lambda)/2$. So $\|\chi^{(N_{\rm b})}\|\le2^{-10a}\Wmin$, and $c^*-c^{(N_{\rm b},1)}=(\Lend-\Lambda_{N_{\rm b}})w-\Delta\chi^{(N_{\rm b})}$ gives the bound. The boxes at $W$ and $c^*$ are feasible by the argument in (b).
\end{proof}

\begin{lemma}[From the seeded box to the box at $c^*$]\label{lem:hlm-2e-batch}\leanref{lem:hlm-2e-batch}
In the setup of a stage, $N_{\rm b}\le2^{3.5a}$ and $|\cF(W)-\cF(c^*)|\le2^{-8a}$.
\end{lemma}

\begin{proof}
\emph{Number of batches.} The sequence $\Lambda_i$ is increasing and stays below $\Lend$, since $\iota(\Lambda)\le(\Lend-\Lambda)/2$. We count the batches by the term of $\iota$ that is smallest. If it is the first, $\Lambda+\Wmin/\theta^2$ grows by the factor $1+\theta^2/100$; this quantity never decreases and stays between $\Wmin/\theta^2$ and $\Lend+\Wmin/\theta^2$. By Lemmas~\ref{lem:hlm-2e-rates}(e) and~\ref{lem:hlm-2e-corners}(a), $\Lend\theta^2/\Wmin\le4U/(\gamma\Wmin)\le2^K$, so there are at most $200K\theta^{-2}$ such batches. If it is the second, $\Lambda$ grows by $U\gamma^2/(100J)$, so there are at most $100J\Lend/(U\gamma^2)\le400J\gamma^{-3}\theta^{-2}$ such batches. If it is the third, $\Lend-\Lambda$ halves, and it never increases; it starts at $\Lend\le2^{K+3a}$ and the batches stop once it is at most $2^{-10a}\Wmin$, so there are at most $2K$ such batches. As $\theta^{-2}=2^{o(a)}$ and $J,K=2^{o(a)}$, $N_{\rm b}\le2^{3.5a}$.

\emph{Chaining.} Draw the bias sequence at random: $\beta_{i,l}=\beta_{\mathbf P}$ for a fresh matrix $\mathbf P$ of the biased law, as in Lemma~\ref{lem:hlm-2e-single}, independently for each comparison. These biases are allowed. Order the comparisons $(i,l)$ lexicographically. The corner $c^{(i,l)}$ and the amount $T_{i,l}$ are determined by the earlier biases, and by Lemma~\ref{lem:hlm-2e-batch-legal}(b) they satisfy the hypotheses of Lemma~\ref{lem:hlm-2e-single} for every value of the earlier biases. So, conditional on the earlier biases, the mean of $\cF(c^{(i,l+1)})$ is within $2^{-90a}$ of $\cF(c^{(i,l)})$. Taking means and summing over the $IN_{\rm b}\le2^{3.6a}$ comparisons gives $|\cF(W)-\mathbb E\,\cF(c^{(N_{\rm b},1)})|\le2^{3.6a}2^{-90a}$, since $c^{(0,1)}=W$.

\emph{The last corner.} By Lemmas~\ref{lem:hlm-2e-batch-legal}(c) and~\ref{lem:hlm-2e-boxes}, for every bias sequence
\[
 |\cF(c^{(N_{\rm b},1)})-\cF(c^*)|\le\sum_j\frac{2^{1-10a}\Wmin w_j+1}{W_j}\le2^{1-10a}J^3\gamma+\frac J\Wmin\le2^{-9a},
\]
using $\sum_jw_j\le w_*\le J^3\gamma$. The two bounds sum to at most $2^{-8a}$.
\end{proof}

\subsubsection{The hiding comparison}\label{sec:hlm-c-main}

We now combine the stages. The injective map has the histogram of the first stage, and the lossy map has the histogram reached after the last one. Each stage goes from its start to the box at its computed corner, and freezing does not change the histogram.

\begin{lemma}[Hiding comparison for row~7]\label{lem:hlm-2e}\leanref{lem:hlm-2e}
Let the form of row~7 of Table~\ref{tab:forms} (Definition~\ref{def:fam2}(e)) hold, with either count function. Let $\Obf$, $B_O$ and $Q$ be as in Construction~\ref{con:f2-map}, let $v$ be the padding of Lemma~\ref{lem:f2-host}, and let $\Cin$ be as in Definition~\ref{def:hlm-2e-params}. Write $\widehat C$ for the typed padding at $v$, with $w=\lfloor v/3\rfloor$ inputs and outputs and $v-2w$ gates, and $\Ser_Q$ for the serialization with $Q=Q(v)$, both as in Construction~\ref{con:f1-map}. Let $\Plos_\tau$ and $\Pinj_\tau$ be the maps of Definition~\ref{def:hlm-2e-maps}, each on a fresh uniform tape $\tau$. Fix a polynomial bound on test size. For all large $\lambda$, every host $\cC[\cdot]$ admissible at $(v,\Cin)$ in the sense of Remark~\ref{rem:hlm-relative}, every string $\aux$ fixed independently of the tape, and every test $\cD$ within the bound,
\[
 \Bigl|\Pr\bigl[\cD\bigl(\Ser_Q(\Obf(1^v,\widehat{\cC[\Plos_\tau]})),\aux\bigr)=1\bigr]-\Pr\bigl[\cD\bigl(\Ser_Q(\Obf(1^v,\widehat{\cC[\Pinj_\tau]})),\aux\bigr)=1\bigr]\Bigr|\le2^{-3e},
\]
the probabilities being over the tape and the coins of $\Obf$. Each typed padding exists, since $\cC[\Plos_\tau]$ and $\cC[\Pinj_\tau]$ have total size at most $w$ by admissibility and Lemma~\ref{lem:hlm-2e-sizes}. In particular, for the map of Construction~\ref{con:f2-map} at the parameters of row~7 and the padding $v$ of Lemma~\ref{lem:f2-host}, the two laws of the serialized map, from $\MGen$ and from $\tMGen$, are indistinguishable with gap at most $2^{-3e}$ against every test of polynomial size.
\end{lemma}

\begin{proof}
Fix the polynomial bound, and let $\lambda$, $\cC$, $\aux$ and $\cD$ be as in the setup of Section~\ref{sec:hlm-c-host}. Since $\Pinj_\tau=C_{\finj}$ with fresh keys, the second probability is $\Acc(\finj)$. Its histogram $\mathfrak{h}_0$ has $2^K$ classes of one position, so $|\Acc(\finj)-F(\mathfrak{h}_0)|\le2^{-80K^2}$ by Lemma~\ref{lem:hlm-2e-sort}. The first probability is $\mathbb E_\mu\Acc(\flos_\tau)$ over the masks $\mu$ of the tape. The histogram of $\flos_\tau$ has at most $K(J+1)+1$ distinct sizes, so the same lemma gives $|\mathbb E_\mu\Acc(\flos_\tau)-\mathbb E_\mu F(\mathfrak{h}^{\rm los}(\mu))|\le2^{-80K^2}$, where $\mathfrak{h}^{\rm los}(\mu)$ is that histogram.

For $0\le s\le K-r$ let $\mathfrak{h}_s$ be the histogram made of the classes frozen in the stages before $s$ and of $U_s$ classes of $2^s$ positions; it depends on the masks of those stages. Let $\bar F_s=\mathbb E F(\mathfrak{h}_s)$ over these masks. Then $\bar F_0=F(\mathfrak{h}_0)$, and $\bar F_{K-r}=\mathbb E_\mu F(\mathfrak{h}^{\rm los}(\mu))$ because $\mathfrak{h}_{K-r}$ is the histogram of $\flos_\tau$. We claim $|\bar F_s-\bar F_{s+1}|\le J2^{-24e}+2^{-7a}$ for $s<K-r$.

Fix the masks of the stages before $s$. By Lemma~\ref{lem:hlm-2e-corners}(d), $2^{r-1}\le U_s\le2^{K-s}$, so we are in the setup of a stage with $U=U_s$, and $F(\mathfrak{h}_s)=F(0)$. Lemma~\ref{lem:hlm-2e-seed} gives $|F(0)-\cF(W)|\le J2^{-24e}$ and Lemma~\ref{lem:hlm-2e-batch} gives $|\cF(W)-\cF(c^*)|\le2^{-8a}$. The box at the integer corner $\bar c=\bar c(U_s)$ is feasible by Lemma~\ref{lem:hlm-2e-corners}(c), and by Lemmas~\ref{lem:hlm-2e-corners}(b) and~\ref{lem:hlm-2e-boxes}, $|\cF(c^*)-\cF(\bar c)|\le J/\Wmin\le2^{-8a}$. Finally $\cF(\bar c)$ is the mean over the masks $\mu_{s,j}$ of $F(z)$ with $z_j=\bar c_j+\mu_{s,j}=z_{s,j}$. The histogram $\mathfrak{h}(z)$ has the frozen classes, $z_{s,j}$ classes of $j$ units and $z_{s,1}$ classes of one unit. Stage $s$ of Definition~\ref{def:hlm-2e-maps} freezes all of them except $U_{s+1}$ classes of two units, which become the classes of $2^{s+1}$ positions of $\mathfrak{h}_{s+1}$. Freezing changes no class size, so $\mathfrak{h}(z)=\mathfrak{h}_{s+1}$ and $\cF(\bar c)=\mathbb E_{\mu_s}F(\mathfrak{h}_{s+1})$. Averaging over the earlier masks proves the claim.

Summing over the $K-r$ stages, the gap in the lemma is at most $2\cdot2^{-80K^2}+K(J2^{-24e}+2^{-7a})\le2^{-3e}$, since $K$ and $J$ are polynomial in $h$ and $e=o(a)$.

For the last sentence, take the host $\cC_0$ of Lemma~\ref{lem:f2-host}, which makes one forward call and returns its answer. It is admissible at $(v,\Cin)$ since $\Cin\le w$ by the guard $3\Cin\le v$, and it uses no side data. The circuit $\cC_0[P]$ is $P$ itself, so its typed padding is $\widehat P$, and $\Ser_Q(\Obf(1^v,\widehat P))$ is the key of Construction~\ref{con:f2-map} for the clear map $P$. The tapes of $\MGen$ and $\tMGen$ are uniform, so the two laws are those of the display with $\cC=\cC_0$.
\end{proof}

\section{Proofs for mode hiding at one sample exponent}\label{app:tcf-one}

This appendix proves Lemmas~\ref{lem:tcf-fixed-rank} and~\ref{lem:tcf-fixed-ends}, in the setup of Section~\ref{sec:tcf-fixed}.

\begin{proof}[Proof of Lemma~\ref{lem:tcf-fixed-rank}]
Fix $d$ and $k$, and write $l=l^{d,k}$. Let $I$ be the set of pairs $j$ with $0\le j<M/2$ and $1\le k-2j\le2d$, so that
\[
 I=\bigl[\max\{0,\lceil(k-2d)/2\rceil\},\ \min\{M/2-1,\lfloor(k-1)/2\rfloor\}\bigr]\cap\mathbb Z .
\]
These are the pairs whose first step comes before round $k$ and whose last step does not.

(a) Order the slots as $0,1,\dots,M-1$, then $c_1,\dots,c_{2Q-1}$, then the remaining slots, which have level $0$. For a slot $j$, let $\Sigma(j)$ be the total level of the slots before it in this order. The sampler draws a uniform integer $\mathit{rk}\in[0,2MQ)$. It fails if $\mathit{rk}$ is at least the total level of $l$. Otherwise it finds, by binary search over the order, the slot $j$ with $\Sigma(j)\le\mathit{rk}<\Sigma(j)+l_j$, and outputs $j$ with a uniform $Y\in\F^n$. Each slot $j$ is output with probability $l_j/(2MQ)$, so this is an exact sampler for $4P_l$, provided that the total level is at most $2MQ$ and that a circuit of polynomial size computes $\Sigma$.

We claim the following closed forms. By Lemma~\ref{lem:tcf-schedule}, $l_{2j}+l_{2j+1}=2Q-[j\in I]$, since $x_0+x_1=2Q$. So the first $f$ main pairs have total level $2Qf-|I\cap[0,f-1]|$, and adding slot $2f$ gives $x_0-[k>2f]$ more. The first $f$ extra slots have total level $f(f+1)/2+|\mathcal R_{d,k}\cap[1,f]|$. The map $j\mapsto x_0+k-2j-1$ is a decreasing bijection from $I$ onto $\mathcal R_{d,k}$, so
\[
 |\mathcal R_{d,k}\cap[1,f]|=\bigl|\{j\in I: j\ge(x_0+k-1-f)/2\}\bigr|,
\]
using that every element of $\mathcal R_{d,k}$ is at least $x_0\ge1$. The total level is $(MQ-|I|)+(Q(2Q-1)+|I|)=MQ+Q(2Q-1)$, which is less than $2MQ$ because $2Q\le M$. Each count above is the number of integers in an interval whose ends are computed from $d$, $k$ and $f$ by arithmetic on integers of $O(\psi+\omega)$ bits. So a circuit with $O((\psi+\omega)^2)$ gates computes $\Sigma$, and the binary search makes $O(\psi+\omega)$ evaluations. The sampler therefore has $O(n+(\psi+\omega)^3)$ gates and inputs, which is at most $n^{7/4}$ for large $z$, since $\psi+\omega=O(H)$ by Lemma~\ref{lem:tcf-one-par}(b).

(b) We read the matching off the definition of the steps. A main slot $2j$ is a lower slot exactly in the first step of pair $j$, that is, when $k=2j$; its side is then $-$, its level $x_0$, and its partner $\mathrm{hi}_{x_0}(j)$, which is $2j+1$ if $d=0$ and $c_{x_0}$ otherwise. A main slot $2j+1$ is an upper slot exactly in the last step of pair $j$, when $k=2j+2d$; its side is $+$, its level $x_1$, and its partner $\mathrm{lo}_{x_1}(j)$, which is $2j$ if $d=0$ and $c_{x_1-1}$ otherwise. An extra slot $c_i$ is the upper slot of a step exactly when $x_0\le i<x_1$ and $j=(x_0+k-i)/2$ is an integer with $0\le j<M/2$; then pair $j$ takes step $i$, the side is $+$, the level is $i$, and the partner is $\mathrm{lo}_i(j)$. It is the lower slot of a step exactly when $x_0<i+1\le x_1$ and $j=(x_0+k-i-1)/2$ is an integer with $0\le j<M/2$; then pair $j$ takes step $i+1$, the side is $-$, the level is $i+1$, and the partner is $\mathrm{hi}_{i+1}(j)$. These two cases need opposite parities of $x_0+k-i$, so at most one holds. All other slots are unmatched. Each test is a constant number of comparisons and divisions by two on integers of $O(\psi+\omega)$ bits, so the circuit has $O((\psi+\omega)^2)\le n^{7/4}$ gates for large $z$. \qedhere
\end{proof}

For the proof of Lemma~\ref{lem:tcf-fixed-ends} we use the following notation. All trials in the proof append $i$ uniform bits to a successful label, and we do not repeat this. For a law $P$ of total mass at most $1/2$ with an exact sampler for $2P$, let $[P]$ be the trial that calls this sampler with probability $1/2$ and fails otherwise; so $[P]$ outputs the label $a$ with probability $P(a)$. For a further trial $X$ and a power of two $\theta\le2^{-2\lfloor\omega/2\rfloor}$ that is an integer multiple of $2^{-\ell_x^2}$, let $[P;X,\theta]$ call $X$ with probability $\theta$ on the half of the coins reserved for failure in $[P]$. When both trials have size at most $s_{\mathrm{tr}}(n)$, property~(iii) at $u=\lfloor\omega/2\rfloor$ gives
\begin{equation}\label{eq:tcf-iii}
 \bigl|V([P;X,\theta])-V([P])\bigr|\le\varepsilon_m .
\end{equation}
By property~(ii), changing a trial into another with the same law, after a permutation of the successful labels, computed by a circuit of size at most $s_{\mathrm{tr}}(n)$, that fixes failure, changes its reading by at most $\varepsilon_V$. For twice a law of the schedule, use the sampler of Lemma~\ref{lem:tcf-fixed-rank} with probability $1/2$. The other samplers for twice a law draw a uniform main slot of a given parity and keep it with a dyadic probability. Each trial adds to these samplers at most one further trial and a comparison on $\ell_x^2$ coins. Both gate and coin counts are polynomial in $n$ and fit the bound $s_{\mathrm{tr}}(n)$ of Section~\ref{sec:tcf-tests}, which includes the trials of this proof.

We use four further trials, each of which may fail.
\begin{itemize}
\item $X_{\rm add}$ draws a uniform coarse label $a$ and outputs it with probability $U_K(a)$. With $\theta=\eta=2^{-\omega}$ it adds the mass $(\eta/J)U_K(a)$ at each label $a$.
\item $X_{\rm ext}$ draws a uniform integer $\mathit{rk}\in[0,2Q^2)$. It outputs $c_f$, with a uniform $Y$, if $f(f-1)/2\le\mathit{rk}<f(f+1)/2$ for some $1\le f\le2Q-1$, and fails if $\mathit{rk}\ge Q(2Q-1)$. With $\theta=Q/(4M)=2^{-\omega-2}$ it adds the mass $\theta f/(2Q^2)=f/(8MQ)$ at $c_f$, which is the mass of $c_f$ at level $f$.
\item $X_{\rm even}$ and $X_{\rm odd}$ output a uniform even main slot, respectively a uniform odd main slot, with a uniform $Y$. With $\theta=R_0/(16Q)=2^{-\omega-4}$ each adds the mass $R_0/(8MQ)$ at each main slot of its parity, which is the mass of level $R_0$.
\end{itemize}
The three values of $\theta$ are at most $2^{-\omega}\le2^{-2\lfloor\omega/2\rfloor}$. Their denominator exponents are $\omega$, $\omega+2$ and $\omega+4$, all at most $\ell_x^2$ for large $n$ since $\psi=o(n)$, $\omega=\lceil\sqrt\psi\rceil$ and $\ell_x=n^C$. Thus~\eqref{eq:tcf-iii} applies to each.

\begin{proof}[Proof of Lemma~\ref{lem:tcf-fixed-ends}]
Fix $i$ and a key $K$ of the additions. It suffices to prove the two bounds for the trials at this fixed $K$, since $W_i$ is their average over $K$ and the readings of $B_{r+i}$ and $B_{r+i-1}$ do not depend on $K$.

\emph{The first law.} Write $P_{\rm start}=P_{\rm in}+P_{\rm ext}$, where $P_{\rm in}$ is the part on the main slots, each at level $Q$, and $P_{\rm ext}$ the part on the extra slots. The trial of $W_i(P_{\rm start})$ at key $K$ has the law of $[P_{\rm start};X_{\rm add},\eta]$, and $[P_{\rm start}]$ has the law of $[P_{\rm in};X_{\rm ext},Q/(4M)]$. So~\eqref{eq:tcf-iii} twice and property~(ii) twice relate the reading of the trial of $W_i(P_{\rm start})$ to $V([P_{\rm in}])$ within $2\varepsilon_m+2\varepsilon_V$. The trial $[P_{\rm in}]$ succeeds with probability $M\cdot Q/(8MQ)=1/8$, and its successful output is $0\Vert(j,Y)$ followed by the suffix and the padding, where $j$ is a uniform main slot. As a string of $\log(2M)$ bits, a main slot has first bit $0$ and $\log M$ uniform bits. So $[P_{\rm in}]$ has $\log M+n+i=r+i$ uniform bits after one fixed zero. Moving that zero into the padding is a permutation of polynomial size that fixes failure, and it gives the law of $B_{r+i}$. One more use of property~(ii) gives the first bound.

\emph{The last law.} Write $P_{\rm end}=P_{\rm out}+P_{\rm ext}$, where $P_{\rm out}$ is the part on the main slots, with even slots at level $R_0$ and odd slots at level $2Q-R_0$. Write $P_{\rm out}=P_{\rm hi}+P_{\rm lo}$, where $P_{\rm hi}$ is the part on the odd slots and $P_{\rm lo}$ the part on the even slots. As above, the trial of $W_i(P_{\rm end})$ at key $K$ has the law of $[P_{\rm end};X_{\rm add},\eta]$, $[P_{\rm end}]$ has the law of $[P_{\rm out};X_{\rm ext},Q/(4M)]$, and $[P_{\rm out}]$ has the law of $[P_{\rm hi};X_{\rm even},R_0/(16Q)]$. Three uses of~\eqref{eq:tcf-iii} and three of property~(ii) relate the reading of the trial of $W_i(P_{\rm end})$ to $V([P_{\rm hi}])$ within $3\varepsilon_m+3\varepsilon_V$. One more use of~\eqref{eq:tcf-iii} relates $V([P_{\rm hi}])$ to $V([P_{\rm hi};X_{\rm odd},R_0/(16Q)])$. This last trial puts level $2Q-R_0+R_0=2Q$ on each odd main slot and nothing on the other slots. It succeeds with probability $(M/2)\cdot2Q/(8MQ)=1/8$, with a uniform odd main slot $j$ and a uniform $Y$. As a string of $\log(2M)$ bits, $j$ has first bit $0$, last bit $1$ and $\log M-1$ uniform bits, so there are $r+i-1$ uniform bits in all. Flipping the last bit of $j$ and moving the two fixed bits into the padding is a permutation of polynomial size that fixes failure, and it gives the law of $B_{r+i-1}$. One more use of property~(ii) gives the second bound. \qedhere
\end{proof}

\section{Permutation keys, renaming and counts}\label{app:N128}

\begin{theorem}\label{thm:N128}\leanref{thm:N128}
For the class of classical circuits and for the class $\mathcal Q$ of Definition~\ref{def:q-test}, clauses~\textup{(P)}, \textup{(R)} and~\textup{(C)} of \Hyp{hyp:N128} hold with the constructions and bounds stated there.
\end{theorem}

We prove the clauses in order. In each computational comparison the reduction receives a classical string. It fixes independent auxiliary choices, including any random tape used in its preprocessing, to a choice for which the absolute gap is at least the absolute value of the average signed gap. This is the averaging argument of Section~\ref{sec:conventions}. If the preprocessing has $\sigma$ gates and $\omega$ output bits, a test $D$ gives a test of size at most $|D|+4(\sigma+\omega)$ in either class (Sections~\ref{sec:prf} and~\ref{sec:q-model}). The resulting test runs $D$ once, on the classical output of the preprocessing. We use the fixed slots of Section~\ref{sec:conventions} for strings with variable written lengths. A statistical comparison bounds the advantage of either test class, since its acceptance probability at each string belongs to $[0,1]$.

We use the following size bound for classical computation. For a fixed tape machine with input and output lengths at most $T$ and a clock of $T$ steps, a circuit of at most $C T^2$ gates can compute its output, with $C$ depending on the machine and the gate basis. Use at most $O(T)$ cells on each tape and one head indicator per cell. In each step a scan controlled by the head indicators reads the symbols under the heads. The transition rule has a fixed number of states and symbols. A second scan updates the selected cells and shifts the head indicators, so one step takes $O(T)$ gates. We keep the machine at its final configuration once it halts. The same construction writes the gate list in polynomial time in $T$, by listing the layers and their wire indices. In particular, a polynomial clock gives polynomial bounds both on circuit size and on the time to write a circuit with fixed arguments.

\subsection{Permutation keys}

\begin{proof}[Proof of clause~\textup{(P)}]
We use the algorithms of Section~\ref{sec:q-imports}. The argument follows Theorems~46 and~49 of~\cite{SZ25}, with the split sampler of Lemma~\ref{lem:hypergeom}. Write $N=2^{\ell_\Pi}$ and $L=\ell_{\mathrm{sp}}(3k,2^k)$. At a merge, the support condition of that lemma makes the two child tallies nonnegative, at most their subtree sizes, and of sum equal to the parent tally. Induction from the root therefore gives a string of $N$ leaf bits of the required weight. Matching each block to the positions of its bit in increasing order is a bijection. To invert at a leaf, sum the numbers of occurrences of its bit in the left siblings of the nodes reached by going right. These sibling subtrees partition the preceding leaves. For the forward map, descend according to the number of occurrences of the requested bit in the left child, subtracting that number if going right. These two procedures invert each other. Each reads one path and its siblings.

For a fixed pair of adjacent leaves let $V$ be the internal nodes on their two paths and $H$ the nodes on the paths together with their siblings. Thus $|V|\le 2k$ and $|H|\le 4k+1$, since $H$ consists of the root and the children of $V$. The path encoding in Section~\ref{sec:q-imports} is injective, since its final $1$ is the delimiter. Hence the merge uses distinct points of Construction~\ref{con:ggm} for its different split nodes. If the two leaf bits differ, exchanging them changes the tallies in $H$ by the change in the sum of the bits below each stored node. The subtrees rooted at siblings off the two paths retain their root tallies. Each split strictly below such a root uses the same input tally and the same coins as before, by exact evaluation off $V$ in Lemma~\ref{lem:trees}(a). Induction down these subtrees shows that no other leaf bit changes. Because the positions are adjacent and the two bits differ, the order of the occurrences of each bit is preserved. Consequently the merge represented by the updated key is the old merge followed by the exchange of those two positions. With the original tallies the key represents the old merge. These claims hold on every seed because they use only the support of the split law and exact evaluation of the function.

At a recursive permutation node with more than two positions, the merge follows the two smaller permutations. Inverting the merge at the adjacent positions determines which keys to use. If the two block bits differ, the preceding merge comparison of functions gives the two required functions with both child permutation seeds unchanged. If both block bits are $\beta$, the two ranks in that block are consecutive because a rank between them would have a position between the adjacent leaves. Recursing on those ranks changes just their order in the output of the smaller permutation. The unchanged merge sends them to the requested adjacent positions at the current node. At size two the first key bit determines the exchange, and at size one there is no exchange to make. This proves by induction the forward identities in~(P)(i). The inverse evaluator performs the inverse of each of the operations in reverse order, so it gives the inverses of the same maps.

The ordinary key has $k$ bits. To give a written size bound for converted keys, reserve at most $k+1$ records, one per level of the path of converted keys. A record specifies its type, has slots for up to three $k$-bit seeds, and has room for the merge data. At an expanded level store the two unchanged component seeds and the converted component, with zeros in the unused slots. A converted child permutation occupies the following records. Store $V$ in at most $2k$ slots, $H$ and its tallies in at most $4k+1$ slots, and the GGM frontier seeds in at most $2k(k+1)$ slots by Construction~\ref{con:ggm}. Each slot has a presence bit. Node names and tally values each take $k+1$ bits, and the frontier seed positions are determined by $V$. A record fits in $64(k+1)^3$ bits, including its type and unused slots. The key therefore fits in $64(k+1)^4$ bits. The same format is used for both swap choices.

A permutation evaluation visits at most $k$ recursion levels, with at most $k$ splits per level. Conversion uses two inverse merge queries per level and at most $2k$ additional splits to get the stored tallies at the final merge, for at most $2k^2+2k$ splits. It forms the GGM puncture by listing the prefixes of the at most $2k$ points and expanding their prefix tree, with at most $2k(k+1)$ generator calls. Each split uses at most $k+1+2^b-1$ generator calls for GGM evaluation, where $b$ is the output expansion depth of Construction~\ref{con:ggm}. The sampler runs in time polynomial in $k$ on these inputs. Arithmetic, lookup and copying use binary integers of at most $k+1$ bits and scans of the slots bounded above. This gives polynomial time for the algorithms, including for the same evaluator with a direction bit.

We now give the size and loss of the reductions. From Construction~\ref{con:split}, at $\kappa=3k$ and $M=2^k$ the number of trials is at most $144(k+1)$, $\ell_o\le k+3$, and $\ell_u\le4k+11$, using $\lceil\log(144(k+1))\rceil\le k+8$. Hence $L\le 4096(k+1)^2$, and $2^b\le 2L/k+1\le 2^{15}(k+1)$. Choose $d_0\ge16$ so that the clocks of $G_k$ and the split sampler on the inputs used here are at most $(k+1)^{d_0}$ for all large $k$. Take $d_P=2d_0+40$. The bound $(k+1)^{d_P}$ on gates plus output bits applies to converting a key with a given first triple of seeds, computing $(u,v)\mapsto(u,G_k(v))$, and building a parent record either from a given converted child or from a punctured merge key and the split strings. In the last case the procedure may output a fixed string when the leaf bits coincide. To check the bound, the conversion and all these record operations use at most $(k+1)^8$ calls or list and integer operations for large $k$. The split count is at most $2k^2+2k$ and the calls per split are at most $k+2^b$, with at most $2k(k+1)$ calls for the puncture and at most $k$ calls to the tripling algorithm. For the stored data, one can enumerate the at most $2k(k+1)$ prefixes, remove repetitions by pairwise comparisons, and find the appropriate slots by scans. These loops fit the same operation bound, including the reads of at most $2kL$ split bits and the writes of the fixed slots. The lists and records themselves occupy at most a constant times $(k+1)^4$ bits. An operation on them takes at most a constant times $(k+1)^8$ steps even with a scan for each bit. The two primitive clocks, including the time to copy input and output, and this work per operation all fit in $(k+1)^{d_0+8}$ for large $k$. The simulation at the start of the appendix gives the stated $d_P$ bound from a clock of $(k+1)^{d_0+16}$. This bound also dominates $|V|(k+1+2^b)(s_g+k+1)$ in Lemma~\ref{lem:trees}, because $s_g\le C(k+1)^{2d_0}+1$ by the simulation, allowing one unused gate. All compositions below that use one of these maps add at most $4(k+1)^{d_P}$ to the test size.

For a merge, fix the two positions, the other data in the parent record, and the swap choice. If the bits at the two positions agree, give the test the same fixed string for both swap choices. In the comparison, the contribution of this event to the difference of acceptance probabilities is zero. At this merge all the stored tallies are computed from the $|V|$ split values, using a prefix of the $L$ bits at each point. Apply Lemma~\ref{lem:trees}(c) to replace the full values by independent uniform strings given the punctured key. For each swap choice this costs at most
\[
 |V|\bigl(2(k+1)+2^b-1\bigr)2^{-k^a}.
\]
There are enough bits in each independent string by the monotonicity in Lemma~\ref{lem:hypergeom}. Replace each sampled split by its exact hypergeometric law, in order from the root. At each node, conditional on its already sampled tally, the statistical distance for its left tally is at most $2^{-3k}$. The right tally is determined and subsequent draws are postprocessing, so the total distance is at most $|V|2^{-3k}$ for each swap choice.

In this last experiment the stored tallies have the law obtained from a uniform set of $N_1$ one-positions in the merge domain. Indeed, conditional on a subtree receiving a given count, the split of a uniformly chosen set with that count is hypergeometric, and conditional on the two counts the sets in the subtrees are independently uniform. This argument starts at the root and applies to precisely the nodes of $V$. The set of one-positions in the exact experiment is independent of the punctured key. Exchanging the two positions preserves its law and the event that their bits differ, and makes just the updates given to the swapped key. Thus the final output laws agree, including on the event on which a fixed string is used. The merge contribution to the difference in acceptance probabilities is bounded by
\[
 2|V|\bigl(2(k+1)+2^b-1\bigr)2^{-k^a}+2|V|2^{-3k}.
\]
No security statement conditioned on the bits differing is needed.

For a recursive step, replace the length-tripling output by three independent seeds for each swap choice. For one choice, replacing $(g_0(U_k),g_1(U_k))$ by two uniform seeds and next replacing $G_k$ of the second seed by a uniform $2k$-bit string gives cost $2\cdot 2^{-k^a}$. In the second replacement the first seed is independent and can be fixed by averaging. Thus the cost for both choices is $4\cdot 2^{-k^a}$. Once the three seeds are uniform, the contribution from distinct block bits is the merge comparison just proved, averaged over the fixed child seeds. For the contribution from equal block bits, fix the merge seed, which determines the block and the adjacent ranks. Fix also the other child's seed. The remaining child seed is uniform and independent of these choices. Apply the comparison on that child with the test that inserts its converted key into the parent record. The absolute differences for this case are averaged with total weight at most one, so there is at most one child's bound per level. At size two, flipping one bit of a uniform seed preserves its law, giving zero difference at the base.

For a test of size $2^{k^{a/2}}$, after at most $k$ levels of inserting child records, each test passed to the length-doubling generator has size at most
\[
 2^{k^{a/2}}+(4k+8)(k+1)^{d_P}.
\]
The extra $8(k+1)^{d_P}$ allows both the construction of a test input and the preprocessing in the length-tripling or punctured-tree reduction. This is at most $2^{k^a}$ as soon as $k^a-k^{a/2}\ge1$ and $k^a\ge1+\log((4k+8)(k+1)^{d_P})$. Adding the errors over at most $k$ levels and using $|V|\le 2k$ gives a bound of
\[
 2^{18}(k+1)^3 2^{-k^a}+4k^2 2^{-3k}
 \le 2^{19}(k+1)^3 2^{-k^a}.
\]
Here $k^a\le k$ and $2(k+1)+2^b-1\le(2+2^{15})(k+1)$. If $k^a-k^{a/2}\ge19+3\log(k+1)$, the bound is at most $2^{-k^{a/2}}$. All three inequalities hold eventually for every fixed $a>0$ and are uniform over the domains and swaps. Taking $a'=a/2$ proves~(P)(ii).
\end{proof}

\subsection{Comparing wrapped programs}

We fix the primitives of Definition~\ref{def:N128-setting}(a) and the quasi-polynomial test bound $s_{\mathcal T}$. We first choose bounds on the sizes of circuits and reductions. They apply to both remaining clauses.

For an integer $u\ge1$, the generator on $u$ bits, the GGM function with input and output lengths $u$ made from that generator (including its singleton puncture), and ordinary and converted permutation evaluation at parameter $u$ have polynomial clocks. For ordinary permutation evaluation, one can use the unswapped conversion at the fixed neighbor swap of $0$ and $1$ when the domain has at least two elements. The singleton domain uses the identity. Use the same convention for evaluation of the inverses. Let $B_0$ be a constant such that a comparison, equality test, increment, decrement or bitwise selection on words of $m$ bits takes at most $B_0(m+1)$ gates. For comparison, scan the bits in order and keep the first unequal bit and whether one has been found. For increment and decrement, propagate a single carry or borrow. Selection uses one multiplexing operation per output bit. These are constant gate costs per bit in the paper's fixed basis.

Choose an integer $d\ge16$ with $2^d\ge1024 B_0$, large enough that $(u+1)^d$ bounds the clocks, the gate counts and the times to write the circuits for the generator, GGM and permutation routines just listed. Include the times to generate, convert and encode the permutation keys in this bound. Such a choice follows from their polynomial clocks and the simulation above. The same bound works for generator and GGM parameters below $u$. We can take the polynomial in $S\ge\poly(s)$ and the sufficient padding of the wrapped circuits to be, respectively,
\begin{equation}\label{eq:N128-padding}
 S\ge (s+\ell_x+\ell_y+1)^{d+8},
 \qquad
 \varphi(k)=(k+1)^{d+8}.
\end{equation}
For the first bound, the circuits of~(R) and~(C) exhibited below use at most eight copies in total of the original circuits of size at most $s$, at most eight generator or GGM evaluations at parameters at most $\ell_x$, and at most $128$ word operations on at most $s+\ell_x+\ell_y+1$ bits. With $t=s+\ell_x+\ell_y$, this gives at most $8s+8(\ell_x+1)^d+128B_0(t+2)\le(t+1)^{d+8}$ gates. Indeed $128B_0(t+2)\le(t+1)^d$ for $t\ge1$ by the choice of $d$. We verify the operations used in these circuits below. The second bound in~\eqref{eq:N128-padding} allows any middle circuit of at most $S$ gates, the short circuits used below to split a transposition into neighbor swaps, and three permutation evaluations. The wrapper selects between the two input permutation outputs using $\beta$ and uses one output permutation evaluator. Writing zero padding uses wires. Including the input and output arities, its total size is at most
\[
 2S+1+3(k+1)^d+32B_0(k+2)\le (k+1)^{d+8}.
\]
The word operations here include the two interval shifts described below. Add unused gates to reach the same public total size before each obfuscation. The argument works with any fixed polynomial padding above this sufficient bound, using the obfuscator for that polynomial. Both polynomials in~\eqref{eq:N128-padding} depend only on the primitives and the basis.

For clarity, we give a common clock bound for the reductions with this padding. The classical work before calling the obfuscator is to assemble a constant number of gate lists, sample or convert at most three permutation keys, and append the padding gates. Each list has at most $(k+1)^{d+8}$ gates and fixed-width binary wire indices. The work of copying the lists and shifting their indices fits in $(k+1)^{8(d+8)}$ steps for all large $k$. Even a separate scan of the lists for each gate or output wire, with binary index arithmetic, fits this bound. Larger fixed polynomial padding can be included by increasing the exponent in this clock. Each reduction uses at most one obfuscator call. Let
\[
 T=(k+1)^{8(d+8)}+4\bigl\lceil 2^{(\log k)^{c_O}}\bigr\rceil+1
\]
with the chosen padding, where $c_O$ is the clock exponent for its obfuscator. A preprocessing circuit has at most $T^8$ gates plus output bits for all large $k$. In fact the work other than packing input and output slots takes at most $T$ steps, and reading the slots, writing their length fields and padding to a public clock bound take at most a constant times $T^2$ steps. The tape simulation gives at most a constant times $T^4$ gates, and the lengths fit in the $T^8$ bound. The punctured-tree preprocessing, when used in a count comparison, fits in a second $T^8$ bound by Lemma~\ref{lem:trees}. Direct obfuscator comparisons use $D$ on the output string itself.

For all large $\ell_x$, the resulting test sizes are at most
\begin{equation}\label{eq:N128-test-size}
 s_{\mathcal T}(\ell_x)+8T^8
 \le 2^{(\log\ell_x)^h},
 \qquad h=2+\max\{1,\lceil c_O\rceil,h_{\mathcal T}\},
\end{equation}
where $h_{\mathcal T}$ is an integer with $s_{\mathcal T}(\ell_x)\le 2^{(\log\ell_x)^{h_{\mathcal T}}}$ eventually. To see the inequality, if $S\le\ell_x^{d_S}$ eventually, then $\log k\le d_S\lceil 2/c\rceil\log\ell_x$. The logarithm of the left side of~\eqref{eq:N128-test-size} is therefore at most a constant times $(\log\ell_x)^{\max\{1,\lceil c_O\rceil,h_{\mathcal T}\}}$. For~(R) we use~\eqref{eq:N128-test-size} once $(\log\ell_x)^h\le\ell_x^c$, so the size fits at $k\ge\ell_x$. For~(C) use it once $\ell_x^\epsilon\ge2$ and $(\log\ell_x)^h\le 2^{-c}\ell_x^{\epsilon c}$. Then both $a$ and $\ell_z-1$ are at least $\ell_x^\epsilon/2$, and the size fits also at those parameters and at $\ell_x$. All these thresholds depend only on the fixed functions, constants and primitives. The primitive bounds are uniform in the circuits, keys' puncture points and swaps being compared. For example, if a sequence of admissible obfuscator input pairs and tests violated the bound at arbitrarily large parameters, choosing one such pair and test at each offending parameter would violate Definition~\ref{def:N128-setting}(a). This also justifies fixing auxiliary choices separately in each comparison.

\begin{lemma}\label{lem:N128-transpositions}
Let $g,g'$ be connected as in Definition~7.1 of~\cite{Note128}, with middle circuits of at most $S$ gates and with the input and output arities of Definition~\ref{def:N128-setting}(b) after padding the outputs. Then for all large $\ell_x$,
\[
 \Adv\bigl(\mathcal P(g),\mathcal P(g')\bigr)\le 2^{-S}.
\]
\end{lemma}

\begin{proof}
We follow Lemma~7.2 of~\cite{Note128}. For a neighbor swap $\tau$ in branch $\beta$, first replace the ordinary permutation evaluator for that branch by evaluation with $K_\beta^{\tau,0}$. The wrapped circuit computes the same function. Next use $K_\beta^{\tau,1}$ in its place. Fix the other keys and the obfuscator's tape and run the wrapper generator on the key challenge before applying $D$. Finally return to the ordinary key, composing the middle circuit with the swap of the two inputs in branch $\beta$. The function at this last step is unchanged because the converted key applied $\tau\circ\pi_\beta$. For an output swap, change the output key by the same steps. The identity $(\tau\circ\Pi_K)^{-1}=\sigma\circ\tau$ gives equality of the functions at the last step, where the middle circuit is followed by $\tau$. Thus either neighbor swap costs at most $3\delta(k)$ by the permutation and obfuscator bounds. A step between circuits that compute the same function costs at most $\delta(k)$. In every obfuscator comparison the circuits have identical arities and total size. The reduction sizes fit by~\eqref{eq:N128-test-size}.

For a transposition of $i<j$ in a domain of $m$ bits, use the adjacent swaps with lower indices $i,i+1,\ldots,j-1,j-2,\ldots,i$ in that order. Their product has $2(j-i)-1<2^{m+1}$ factors and exchanges only $i$ and $j$. The increasing part sends $i$ to $j$ and shifts the other points in $[i,j]$ down. The decreasing part restores the interior points and sends the shifted $j$ to $i$. Each prefix is a composition of at most two cyclic shifts of intervals, one from each monotone run. Its inverse also consists of at most two shifts. A shift is implemented by comparisons with the interval ends, a conditional increment or decrement and a selection of the endpoint at wraparound. Composing these shifts on the output, or their inverses on the selected input branch, gives all middle functions for the refinement with one copy of the original circuit. The branch selection uses one additional word selection. These operations fit the $32B_0(k+2)$ allowance in the wrapping bound. Since $m\le S$, each original edge costs at most $6\cdot 2^S\delta(k)$.

A shortest path has no repeated circuit. A size-$S$ circuit with the fixed arities in the lemma has at most $2S+3$ possible wire indices, and at most $32$ possible gate types of fan-in at most two. The number of descriptions of circuits of at most $S$ gates is at most
\[
 (S+1)\bigl(32(2S+3)^2\bigr)^S(2S+3)^S
 \le 2^{16S\log(S+2)}.
\]
The last factor on the left accounts for the output wire list. Summing the edge costs therefore gives $6\cdot 2^{S+16S\log(S+2)-S^2}$, since $k^c\ge S^2$. For $S\ge256$, $\log(S+2)\le S/24$ (it holds at $256$ and the right side increases faster thereafter), and $S^2/3\ge 2S+3$. These inequalities give the claimed bound.
\end{proof}

\begin{proof}[Proof of clause~\textup{(R)}]
Use the sequence of Lemma~8.1 of~\cite{Note128}. Interpret outputs as integers. For $0\le\theta\le2^{\ell_y}$, use the middle circuit with value $g'(\beta,x)+1$ when $g'(\beta,x)<\theta$ and value $g(\beta,x)$ otherwise. It uses the two circuits, a comparison, an increment and a selection. The added $1$ never overflows, because the outputs of $g'$ are even. If $\theta$ is a value of $g'$, its fibre is a single fibre of $g$, so advancing the threshold to $\theta+1$ relabels that fibre alone. Its old label is even and appears nowhere else in the current function. Its new label $\theta+1$ is odd, and is different from the odd labels already in use. The change is an output transposition. If $\theta$ is absent, the function is unchanged. The sequence joins $g$ to $g'+1$. Taking $g=g'$ in the construction gives a second sequence from $g'$ to $g'+1$. Each sequence has $2^{\ell_y}$ steps, and its circuits fit~\eqref{eq:N128-padding}. Lemma~\ref{lem:N128-transpositions} gives the required bound.
\end{proof}

\subsection{Comparing row counts}

\begin{proof}[Proof of clause~\textup{(C)}]
We use the blank rows of Lemma~7.3, the count correction of Lemma~8.2, and the sorting of Theorem~8.3 of~\cite{Note128}. Let $\bot=1^{\ell_y}$ and pad both hats on the right to $\ell_y$ bits. Treat $\bot$ as a value of this output space. If it is also a value of a hat, an exchange or correction between $\bot$ and that value makes no functional change.

\emph{Making two blank rows.} Write a row index as $(\alpha,e)$ with $\alpha$ of length $\ell_z-1$ and $e$ one bit. For either hat, make the output in both branches equal to $\bot$ whenever $G_{\ell_z-1}(\alpha)=G_{\ell_z-1}(\alpha_0)$ for uniform $\alpha_0$, leaving its other values as before. The circuit uses the given hat, one generator call, one comparison and one selection. To bound the change in the wrapped law, replace the hardwired $G_{\ell_z-1}(\alpha_0)$ by a uniform $2(\ell_z-1)$-bit string. This costs $\delta(\ell_z-1)$ by a reduction that writes and wraps the changed circuit. The uniform string is in the generator image with probability at most $2^{-(\ell_z-1)}$. For every choice outside the image, the middle circuit computes the original hat, so the two obfuscator inputs compute the same function. That comparison costs $\delta(k)$ after fixing the string and the permutation keys. Thus each endpoint changes by at most
\[
 \delta(\ell_z-1)+2^{-(\ell_z-1)}+\delta(k)\le 5\delta(\ell_z).
\]
Here $\ell_z\ge2$ eventually, $\ell_z^c-(\ell_z-1)^c\le1$ by concavity, and $k\ge\ell_z$. It suffices to bound the comparison for each fixed $\alpha_0$, since the two laws of modified hats average over the same seed. Denote the two rows $(\alpha_0,0)$ and $(\alpha_0,1)$ by $z_0,z_1$. Other rows may also be blank. The equality test determines all blank rows and remains in every circuit that uses this modification.

\emph{Changing a count using a blank row.} Suppose the two middle functions $h_0,h_1$ both equal $\bot$ on a row $z^*$, differ only on a set $X$ of size $d_X\le2^{\ell_w-2a}$ within a single branch $\beta$, and change $\bot$ to one value $y$ on $X$. We use this comparison for the two threshold circuits below. If $d_X=0$ or $y=\bot$, the functions agree and the direct obfuscator bound applies. Otherwise $X$ is disjoint from $z^*$ in that branch. In the selected branch of row $z^*$ write $w=\alpha\Vert r$, $|\alpha|=a$, and let $U=2^{\ell_w-a}$, so $0\le r<U$. Draw $\alpha^*$ uniformly on $a$ bits. With a uniform independent key $J$, use the GGM function of Construction~\ref{con:ggm} at parameter $\ell_x$, with input and output lengths $\ell_x$, read at $\alpha\Vert 0^{\ell_x-a}$. Use the first $\ell_w-a$ output bits as a threshold. This choice keeps the function's input and output lengths fixed at its parameter. Its security follows from the generator in Definition~\ref{def:N128-setting}(a).

For each of $h_0,h_1$ make the following three changes. First, output $y$ also at those points in the selected branch and blank row for which $G_a(\alpha)=G_a(\alpha^*)$ and $r$ is below the threshold. Replacing the hardwired string $G_a(\alpha^*)$ by a uniform string costs $\delta(a)$. The uniform string belongs to the generator image with probability at most $2^{-a}$. For each string outside the image the modified circuit computes the original function, so the obfuscator comparison there costs $\delta(k)$. Hence adding this rule costs at most $\delta(a)+2^{-a}+\delta(k)$.

Next replace $J$ by its key punctured at $\alpha^*\Vert 0^{\ell_x-a}$ and put its threshold at that point in the circuit. Test for the punctured point before evaluating the function, so off-point correctness makes this an obfuscator comparison of equal functions, at cost $\delta(k)$. Finally, replace the hardwired threshold by a uniform integer $t_0$ in $[0,U-1]$. Fix $\alpha^*$ and the other independent choices. The reduction on the punctured-key challenge truncates the value and writes the resulting circuit. Lemma~\ref{lem:trees}(c), with one point, output expansion depth zero and generator parameter $\ell_x$, gives cost at most $2\ell_x\delta(\ell_x)\le\delta(a)$. The latter inequality holds once $(1-2^{-c})\ell_x^c\ge1+\log\ell_x$, since $a\le\ell_x/2$. In total, each endpoint changes by at most $5\delta(a)$. The reductions fit by~\eqref{eq:N128-test-size}. The two rules use one generator evaluation for the trigger, one GGM evaluation, and comparisons and selections on $\beta,z,\alpha,r$ and their stored constants.

Fix $\alpha^*$ and the punctured key for both modified functions. On the block with $\alpha=\alpha^*$ in the selected branch of $z^*$ they output $y$ below $t_0$ and $\bot$ elsewhere. Elsewhere, all values, including any at other preimages of the trigger, are independent of $t_0$. Compare $h_0$ modified at threshold $(t_0+d_X)\bmod U$ to $h_1$ modified at threshold $t_0$. The first threshold is uniform since it is a translate modulo $U$. The event $t_0+d_X\ge U$ has probability $d_X/U\le2^{-a}$. On its complement, list the points of $X$ as $x_1<\cdots<x_{d_X}$ in integer order of the full input. Starting from the first modified circuit, exchange $x_i$ with the point at $r=t_0+d_X-i$ in the selected block, for $i=1,\ldots,d_X$. Each exchange preserves the branch, sends one $y$ to $X$, and decreases the threshold of the block by one. After the $i$th exchange the function off the blank-row rule can be computed by using $h_1$ on inputs at most $x_i$ and $h_0$ on other inputs. Indeed outside $X$ the two agree, and the rule on the blank row overrides that choice independently of $x_i$. This adds one comparison and a selection, with two copies of the threshold circuits described below and one copy of the blank-row rule. The threshold in the block is simply the hardwired integer $t_0+d_X-i$. The two modified functions are therefore connected by the transpositions of Lemma~\ref{lem:N128-transpositions}. The probability of wraparound and the cost of this path give at most $2^{-a}+2^{-S}$. Including the endpoint costs, the count comparison costs at most $12\delta(a)$, since $2^{-a},2^{-S}\le\delta(a)$. For a change in the reverse direction use the same bound with the two circuits exchanged.

\emph{Sorting a row.} Fix the seed $\alpha_0$ chosen for the blank rows. Process the nonblank pairs $(\beta,z)$ in increasing order. For the current pair, use the first branch value $[z\Vert f_0(\beta,w)]_{\ell_y}$ in row $z$ when $(f_0(\beta,w),w)\ge\theta_0$, and $\bot$ there otherwise. In row $z_0$, in the same branch, use the second value $[z\Vert f_1(\beta,w)]_{\ell_y}$ when $(f_1(\beta,w),w)<\theta_1$, and $\bot$ there otherwise. On other inputs return $\bot$ on blank rows, use the second padded hat for prior pairs, and the first for later pairs. This gives two evaluations of the original circuits and one generator evaluation. The tests for the two distinguished locations, blank rows, the order of pairs, and the two thresholds, together with selection of the outputs, take at most $16$ of the word operations counted above. In particular both circuits in a count comparison together use at most four copies of the original circuits and two generator evaluations. Adding the blank-row rule and the input threshold in that comparison keeps all the middle circuits within the allowances of~\eqref{eq:N128-padding}. The restoring step below uses the same evaluations with a single threshold on $w$ in place of the tests on pairs of values.

Start at $\theta_0=\theta_1=(0,0)$. For each value $y$ of the $\ell_f$-bit output space in increasing order, start with both thresholds at $(y,0)$. Pair the $j$th smallest preimage of $y$ under $f_0(\beta,\cdot)$ in row $z$ with the $j$th under $f_1(\beta,\cdot)$ in row $z_0$, as long as both exist. Exchange the two inputs in each pair. If their positions are $w_j,w'_j$, set the thresholds to $(y,w_j+1)$ and $(y,w'_j+1)$. The new cuts lie just after the exchanged points in their respective lists. The thresholds use binary integers wide enough to include $2^{\ell_w}$ or $2^{\ell_f}$ at the ends of the lists. The test receives the positions and thresholds as fixed advice.

When one list is exhausted, the remaining list has at most $2^{\ell_w-2a}$ entries by the assumption on the probabilities. Raising both thresholds to $(y+1,0)$ changes only those entries, from the padded value to $\bot$ in row $z$ or from $\bot$ to the padded value in row $z_0$. Row $z_1$ is still blank in both functions, so this is one count comparison with $z^*=z_1$. If there are no remaining entries the two threshold descriptions compute the same function. At the end row $z$ has only $\bot$ and row $z_0$ has the padded values of $z\Vert f_1(\beta,w)$. Exchange the two row inputs in this branch for each $w$ in order. The threshold on $w$ records which positions have been exchanged, and the other rows stay unchanged. This restores row $z_0$ and finishes row $z$. All circuits are of the bounded size described above, including the endpoint representations and the cases where the output length of the original hat is smaller than $\ell_y$.

For each of the at most $M$ pairs $(\beta,y)$ with a discrepancy, each row index needs at most one count comparison, giving at most $2^{\ell_z}M$ in total. Between these comparisons and at the beginning and end there are at most $2^{\ell_z}M+1$ paths of input transpositions and equal functions. Lemma~\ref{lem:N128-transpositions} bounds each such path by $2^{-S}$. Combining the costs for the blank rows, the corrections and the paths gives
\[
 10\delta(\ell_z)+12\cdot 2^{\ell_z}M\,\delta(a)+(2^{\ell_z}M+1)2^{-S}
 \le 13\bigl(\delta(\ell_z)+2^{\ell_z}M\,\delta(a)\bigr),
\]
because $S\ge\ell_x\ge\max(\ell_z,a)$ and $0<c<1$. This bound includes $M=0$ and is uniform in the circuits. It proves~(C) and completes the proof of Theorem~\ref{thm:N128}.
\end{proof}

\end{document}